\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7in,paperheight=10in,margin=.75in,headheight=20pt]{geometry}
\usepackage[OT2,X2,LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,french,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{multirow}
\usepackage{booktabs}
\usepackage{calc}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\newcommand{\DepositEntry}[3]{\par\noindent\ifnum#1<0 \medskip\textbf{\hyperlink{#3}{#2}}\else\hspace*{1.6em}\hyperlink{#3}{#2}\fi\dotfill\zref[abspage]{#3}\par}
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume VIII (1900): Supplements to Volumes I-IV, original Latin and German text with English and modern German translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\input{glyphtounicode}
\pdfglyphtounicode{tfm:wncyr10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyr10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyr10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyr10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyr10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyr10/J}{0408}
\pdfglyphtounicode{tfm:wncyr10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyr10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyr10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyr10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyr10/A}{0410}
\pdfglyphtounicode{tfm:wncyr10/B}{0411}
\pdfglyphtounicode{tfm:wncyr10/V}{0412}
\pdfglyphtounicode{tfm:wncyr10/G}{0413}
\pdfglyphtounicode{tfm:wncyr10/D}{0414}
\pdfglyphtounicode{tfm:wncyr10/E}{0415}
\pdfglyphtounicode{tfm:wncyr10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyr10/Z}{0417}
\pdfglyphtounicode{tfm:wncyr10/I}{0418}
\pdfglyphtounicode{tfm:wncyr10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyr10/K}{041A}
\pdfglyphtounicode{tfm:wncyr10/L}{041B}
\pdfglyphtounicode{tfm:wncyr10/M}{041C}
\pdfglyphtounicode{tfm:wncyr10/N}{041D}
\pdfglyphtounicode{tfm:wncyr10/O}{041E}
\pdfglyphtounicode{tfm:wncyr10/P}{041F}
\pdfglyphtounicode{tfm:wncyr10/R}{0420}
\pdfglyphtounicode{tfm:wncyr10/S}{0421}
\pdfglyphtounicode{tfm:wncyr10/T}{0422}
\pdfglyphtounicode{tfm:wncyr10/U}{0423}
\pdfglyphtounicode{tfm:wncyr10/F}{0424}
\pdfglyphtounicode{tfm:wncyr10/H}{0425}
\pdfglyphtounicode{tfm:wncyr10/C}{0426}
\pdfglyphtounicode{tfm:wncyr10/Q}{0427}
\pdfglyphtounicode{tfm:wncyr10/X}{0428}
\pdfglyphtounicode{tfm:wncyr10/W}{0429}
\pdfglyphtounicode{tfm:wncyr10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyr10/Y}{042B}
\pdfglyphtounicode{tfm:wncyr10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyr10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyr10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyr10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyr10/a}{0430}
\pdfglyphtounicode{tfm:wncyr10/b}{0431}
\pdfglyphtounicode{tfm:wncyr10/v}{0432}
\pdfglyphtounicode{tfm:wncyr10/g}{0433}
\pdfglyphtounicode{tfm:wncyr10/d}{0434}
\pdfglyphtounicode{tfm:wncyr10/e}{0435}
\pdfglyphtounicode{tfm:wncyr10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyr10/z}{0437}
\pdfglyphtounicode{tfm:wncyr10/i}{0438}
\pdfglyphtounicode{tfm:wncyr10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyr10/k}{043A}
\pdfglyphtounicode{tfm:wncyr10/l}{043B}
\pdfglyphtounicode{tfm:wncyr10/m}{043C}
\pdfglyphtounicode{tfm:wncyr10/n}{043D}
\pdfglyphtounicode{tfm:wncyr10/o}{043E}
\pdfglyphtounicode{tfm:wncyr10/p}{043F}
\pdfglyphtounicode{tfm:wncyr10/r}{0440}
\pdfglyphtounicode{tfm:wncyr10/s}{0441}
\pdfglyphtounicode{tfm:wncyr10/t}{0442}
\pdfglyphtounicode{tfm:wncyr10/u}{0443}
\pdfglyphtounicode{tfm:wncyr10/f}{0444}
\pdfglyphtounicode{tfm:wncyr10/h}{0445}
\pdfglyphtounicode{tfm:wncyr10/c}{0446}
\pdfglyphtounicode{tfm:wncyr10/q}{0447}
\pdfglyphtounicode{tfm:wncyr10/x}{0448}
\pdfglyphtounicode{tfm:wncyr10/w}{0449}
\pdfglyphtounicode{tfm:wncyr10/hard}{044A}
\pdfglyphtounicode{tfm:wncyr10/y}{044B}
\pdfglyphtounicode{tfm:wncyr10/soft}{044C}
\pdfglyphtounicode{tfm:wncyr10/ze}{044D}
\pdfglyphtounicode{tfm:wncyr10/yu}{044E}
\pdfglyphtounicode{tfm:wncyr10/ya}{044F}
\pdfglyphtounicode{tfm:wncyr10/yo}{0451}
\pdfglyphtounicode{tfm:wncyr10/dj}{0452}
\pdfglyphtounicode{tfm:wncyr10/ye}{0454}
\pdfglyphtounicode{tfm:wncyr10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyr10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyr10/j}{0458}
\pdfglyphtounicode{tfm:wncyr10/lj}{0459}
\pdfglyphtounicode{tfm:wncyr10/nj}{045A}
\pdfglyphtounicode{tfm:wncyr10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyr10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyr10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyr10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyr10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyr10/fita}{0473}
\pdfglyphtounicode{tfm:wncyr10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyr10/izhitsa}{0475}
\pdfglyphtounicode{tfm:wncyi10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyi10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyi10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyi10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyi10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyi10/J}{0408}
\pdfglyphtounicode{tfm:wncyi10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyi10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyi10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyi10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyi10/A}{0410}
\pdfglyphtounicode{tfm:wncyi10/B}{0411}
\pdfglyphtounicode{tfm:wncyi10/V}{0412}
\pdfglyphtounicode{tfm:wncyi10/G}{0413}
\pdfglyphtounicode{tfm:wncyi10/D}{0414}
\pdfglyphtounicode{tfm:wncyi10/E}{0415}
\pdfglyphtounicode{tfm:wncyi10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyi10/Z}{0417}
\pdfglyphtounicode{tfm:wncyi10/I}{0418}
\pdfglyphtounicode{tfm:wncyi10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyi10/K}{041A}
\pdfglyphtounicode{tfm:wncyi10/L}{041B}
\pdfglyphtounicode{tfm:wncyi10/M}{041C}
\pdfglyphtounicode{tfm:wncyi10/N}{041D}
\pdfglyphtounicode{tfm:wncyi10/O}{041E}
\pdfglyphtounicode{tfm:wncyi10/P}{041F}
\pdfglyphtounicode{tfm:wncyi10/R}{0420}
\pdfglyphtounicode{tfm:wncyi10/S}{0421}
\pdfglyphtounicode{tfm:wncyi10/T}{0422}
\pdfglyphtounicode{tfm:wncyi10/U}{0423}
\pdfglyphtounicode{tfm:wncyi10/F}{0424}
\pdfglyphtounicode{tfm:wncyi10/H}{0425}
\pdfglyphtounicode{tfm:wncyi10/C}{0426}
\pdfglyphtounicode{tfm:wncyi10/Q}{0427}
\pdfglyphtounicode{tfm:wncyi10/X}{0428}
\pdfglyphtounicode{tfm:wncyi10/W}{0429}
\pdfglyphtounicode{tfm:wncyi10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyi10/Y}{042B}
\pdfglyphtounicode{tfm:wncyi10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyi10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyi10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyi10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyi10/a}{0430}
\pdfglyphtounicode{tfm:wncyi10/b}{0431}
\pdfglyphtounicode{tfm:wncyi10/v}{0432}
\pdfglyphtounicode{tfm:wncyi10/g}{0433}
\pdfglyphtounicode{tfm:wncyi10/d}{0434}
\pdfglyphtounicode{tfm:wncyi10/e}{0435}
\pdfglyphtounicode{tfm:wncyi10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyi10/z}{0437}
\pdfglyphtounicode{tfm:wncyi10/i}{0438}
\pdfglyphtounicode{tfm:wncyi10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyi10/k}{043A}
\pdfglyphtounicode{tfm:wncyi10/l}{043B}
\pdfglyphtounicode{tfm:wncyi10/m}{043C}
\pdfglyphtounicode{tfm:wncyi10/n}{043D}
\pdfglyphtounicode{tfm:wncyi10/o}{043E}
\pdfglyphtounicode{tfm:wncyi10/p}{043F}
\pdfglyphtounicode{tfm:wncyi10/r}{0440}
\pdfglyphtounicode{tfm:wncyi10/s}{0441}
\pdfglyphtounicode{tfm:wncyi10/t}{0442}
\pdfglyphtounicode{tfm:wncyi10/u}{0443}
\pdfglyphtounicode{tfm:wncyi10/f}{0444}
\pdfglyphtounicode{tfm:wncyi10/h}{0445}
\pdfglyphtounicode{tfm:wncyi10/c}{0446}
\pdfglyphtounicode{tfm:wncyi10/q}{0447}
\pdfglyphtounicode{tfm:wncyi10/x}{0448}
\pdfglyphtounicode{tfm:wncyi10/w}{0449}
\pdfglyphtounicode{tfm:wncyi10/hard}{044A}
\pdfglyphtounicode{tfm:wncyi10/y}{044B}
\pdfglyphtounicode{tfm:wncyi10/soft}{044C}
\pdfglyphtounicode{tfm:wncyi10/ze}{044D}
\pdfglyphtounicode{tfm:wncyi10/yu}{044E}
\pdfglyphtounicode{tfm:wncyi10/ya}{044F}
\pdfglyphtounicode{tfm:wncyi10/yo}{0451}
\pdfglyphtounicode{tfm:wncyi10/dj}{0452}
\pdfglyphtounicode{tfm:wncyi10/ye}{0454}
\pdfglyphtounicode{tfm:wncyi10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyi10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyi10/j}{0458}
\pdfglyphtounicode{tfm:wncyi10/lj}{0459}
\pdfglyphtounicode{tfm:wncyi10/nj}{045A}
\pdfglyphtounicode{tfm:wncyi10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyi10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyi10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyi10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyi10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyi10/fita}{0473}
\pdfglyphtounicode{tfm:wncyi10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyi10/izhitsa}{0475}
\pdfglyphtounicode{tfm:wncyb10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyb10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyb10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyb10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyb10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyb10/J}{0408}
\pdfglyphtounicode{tfm:wncyb10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyb10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyb10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyb10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyb10/A}{0410}
\pdfglyphtounicode{tfm:wncyb10/B}{0411}
\pdfglyphtounicode{tfm:wncyb10/V}{0412}
\pdfglyphtounicode{tfm:wncyb10/G}{0413}
\pdfglyphtounicode{tfm:wncyb10/D}{0414}
\pdfglyphtounicode{tfm:wncyb10/E}{0415}
\pdfglyphtounicode{tfm:wncyb10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyb10/Z}{0417}
\pdfglyphtounicode{tfm:wncyb10/I}{0418}
\pdfglyphtounicode{tfm:wncyb10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyb10/K}{041A}
\pdfglyphtounicode{tfm:wncyb10/L}{041B}
\pdfglyphtounicode{tfm:wncyb10/M}{041C}
\pdfglyphtounicode{tfm:wncyb10/N}{041D}
\pdfglyphtounicode{tfm:wncyb10/O}{041E}
\pdfglyphtounicode{tfm:wncyb10/P}{041F}
\pdfglyphtounicode{tfm:wncyb10/R}{0420}
\pdfglyphtounicode{tfm:wncyb10/S}{0421}
\pdfglyphtounicode{tfm:wncyb10/T}{0422}
\pdfglyphtounicode{tfm:wncyb10/U}{0423}
\pdfglyphtounicode{tfm:wncyb10/F}{0424}
\pdfglyphtounicode{tfm:wncyb10/H}{0425}
\pdfglyphtounicode{tfm:wncyb10/C}{0426}
\pdfglyphtounicode{tfm:wncyb10/Q}{0427}
\pdfglyphtounicode{tfm:wncyb10/X}{0428}
\pdfglyphtounicode{tfm:wncyb10/W}{0429}
\pdfglyphtounicode{tfm:wncyb10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyb10/Y}{042B}
\pdfglyphtounicode{tfm:wncyb10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyb10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyb10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyb10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyb10/a}{0430}
\pdfglyphtounicode{tfm:wncyb10/b}{0431}
\pdfglyphtounicode{tfm:wncyb10/v}{0432}
\pdfglyphtounicode{tfm:wncyb10/g}{0433}
\pdfglyphtounicode{tfm:wncyb10/d}{0434}
\pdfglyphtounicode{tfm:wncyb10/e}{0435}
\pdfglyphtounicode{tfm:wncyb10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyb10/z}{0437}
\pdfglyphtounicode{tfm:wncyb10/i}{0438}
\pdfglyphtounicode{tfm:wncyb10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyb10/k}{043A}
\pdfglyphtounicode{tfm:wncyb10/l}{043B}
\pdfglyphtounicode{tfm:wncyb10/m}{043C}
\pdfglyphtounicode{tfm:wncyb10/n}{043D}
\pdfglyphtounicode{tfm:wncyb10/o}{043E}
\pdfglyphtounicode{tfm:wncyb10/p}{043F}
\pdfglyphtounicode{tfm:wncyb10/r}{0440}
\pdfglyphtounicode{tfm:wncyb10/s}{0441}
\pdfglyphtounicode{tfm:wncyb10/t}{0442}
\pdfglyphtounicode{tfm:wncyb10/u}{0443}
\pdfglyphtounicode{tfm:wncyb10/f}{0444}
\pdfglyphtounicode{tfm:wncyb10/h}{0445}
\pdfglyphtounicode{tfm:wncyb10/c}{0446}
\pdfglyphtounicode{tfm:wncyb10/q}{0447}
\pdfglyphtounicode{tfm:wncyb10/x}{0448}
\pdfglyphtounicode{tfm:wncyb10/w}{0449}
\pdfglyphtounicode{tfm:wncyb10/hard}{044A}
\pdfglyphtounicode{tfm:wncyb10/y}{044B}
\pdfglyphtounicode{tfm:wncyb10/soft}{044C}
\pdfglyphtounicode{tfm:wncyb10/ze}{044D}
\pdfglyphtounicode{tfm:wncyb10/yu}{044E}
\pdfglyphtounicode{tfm:wncyb10/ya}{044F}
\pdfglyphtounicode{tfm:wncyb10/yo}{0451}
\pdfglyphtounicode{tfm:wncyb10/dj}{0452}
\pdfglyphtounicode{tfm:wncyb10/ye}{0454}
\pdfglyphtounicode{tfm:wncyb10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyb10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyb10/j}{0458}
\pdfglyphtounicode{tfm:wncyb10/lj}{0459}
\pdfglyphtounicode{tfm:wncyb10/nj}{045A}
\pdfglyphtounicode{tfm:wncyb10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyb10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyb10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyb10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyb10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyb10/fita}{0473}
\pdfglyphtounicode{tfm:wncyb10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyb10/izhitsa}{0475}
\ifdefined\GaussDrawFigures
  \def\GaussFigure#1{}
\else
\expandafter\def\csname GaussFig:o01-001\endcsname{{onlyoriginal}{1}{22365000}{14058000}{0}{3276800}}
\expandafter\def\csname GaussFig:o01-002\endcsname{{sharedA}{1}{20840130}{9633645}{0}{3276800}}
\expandafter\def\csname GaussFig:o02-001\endcsname{{sharedA}{2}{20514000}{13128960}{0}{3276800}}
\expandafter\def\csname GaussFig:o02-002\endcsname{{sharedA}{3}{26264040}{26045880}{0}{3276800}}
\expandafter\def\csname GaussFig:o02-003\endcsname{{onlyoriginal}{2}{14185015}{12422380}{0}{3276800}}
\expandafter\def\csname GaussFig:o03-001\endcsname{{sharedA}{4}{9350667}{8160538}{0}{3276800}}
\expandafter\def\csname GaussFig:o03-002\endcsname{{sharedA}{5}{11158891}{9962859}{0}{3276800}}
\expandafter\def\csname GaussFig:o03-003\endcsname{{sharedA}{6}{18780569}{16406433}{0}{3276800}}
\expandafter\def\csname GaussFig:o03-004\endcsname{{sharedA}{7}{15272086}{15909717}{0}{3276800}}
\expandafter\def\csname GaussFig:o03-005\endcsname{{sharedA}{8}{15441462}{14770566}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-001\endcsname{{sharedA}{9}{10749710}{11698746}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-002\endcsname{{sharedA}{10}{14202821}{6795751}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-003\endcsname{{sharedA}{11}{17981192}{6038101}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-004\endcsname{{sharedA}{12}{16266532}{10270239}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-005\endcsname{{sharedA}{13}{11840160}{5716940}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-006\endcsname{{sharedA}{14}{9403988}{11736245}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-007\endcsname{{sharedA}{15}{7628005}{12292684}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-008\endcsname{{sharedA}{16}{9591428}{9455540}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-009\endcsname{{sharedA}{17}{7623480}{6666000}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-010\endcsname{{sharedA}{18}{7987465}{10787620}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-011\endcsname{{sharedA}{19}{16879570}{7113302}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-012\endcsname{{sharedA}{20}{6522721}{6029282}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-013\endcsname{{sharedA}{21}{7252192}{6238884}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-014\endcsname{{sharedA}{22}{8324207}{6361196}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-015\endcsname{{sharedA}{23}{5592996}{6783682}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-016\endcsname{{sharedA}{24}{5052877}{7385736}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-017\endcsname{{sharedA}{25}{5693319}{8442445}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-018\endcsname{{sharedA}{26}{10898953}{7670876}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-019\endcsname{{sharedA}{27}{9032567}{10103141}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-020\endcsname{{sharedA}{28}{5304562}{9097675}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-021\endcsname{{sharedA}{29}{7638252}{6894799}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-022\endcsname{{sharedA}{30}{7071876}{6743094}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-023\endcsname{{sharedA}{31}{9328942}{6761145}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-024\endcsname{{sharedA}{32}{10499329}{7726320}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-025\endcsname{{sharedA}{33}{19135994}{8439547}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-026\endcsname{{sharedA}{34}{15882828}{10084750}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-027\endcsname{{sharedA}{35}{16771500}{9591706}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-028\endcsname{{sharedA}{36}{14518055}{9512667}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-029\endcsname{{sharedA}{37}{13906242}{8020002}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-030\endcsname{{sharedA}{38}{14627550}{8014282}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-031\endcsname{{sharedA}{39}{18218345}{5850823}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-032\endcsname{{sharedA}{40}{13786952}{4706075}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-033\endcsname{{sharedA}{41}{14864722}{5645537}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-034\endcsname{{sharedA}{42}{9961994}{2816356}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-035\endcsname{{sharedA}{43}{16319609}{5128595}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-036\endcsname{{sharedA}{44}{18793356}{7638633}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-037\endcsname{{sharedA}{45}{16547136}{9919400}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-038\endcsname{{sharedA}{46}{16109065}{12278996}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-039\endcsname{{sharedA}{47}{19182856}{9678078}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-040\endcsname{{sharedA}{48}{16073204}{8400053}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-041\endcsname{{sharedA}{49}{3721874}{14887496}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-042\endcsname{{sharedA}{50}{7687332}{3762576}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-043\endcsname{{sharedA}{51}{3135732}{3516282}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-044\endcsname{{sharedA}{52}{6410066}{11882229}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-045\endcsname{{sharedA}{53}{18749880}{9535891}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-046\endcsname{{sharedA}{54}{6879236}{6696159}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-047\endcsname{{sharedA}{55}{13945828}{4966366}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-048\endcsname{{sharedA}{56}{20350084}{8236492}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-049\endcsname{{sharedA}{57}{13501957}{11962349}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-050\endcsname{{sharedA}{58}{14543607}{9642022}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-051\endcsname{{sharedA}{59}{5199512}{4819359}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-052\endcsname{{sharedA}{60}{9501990}{3915349}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-053\endcsname{{sharedA}{61}{12359875}{12504500}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-054\endcsname{{sharedA}{62}{8427852}{8389500}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-055\endcsname{{sharedA}{63}{12799170}{11006485}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-056\endcsname{{sharedA}{64}{6724154}{5554922}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-057\endcsname{{sharedA}{65}{15007910}{11320686}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-058\endcsname{{sharedA}{66}{9385105}{4334160}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-059\endcsname{{sharedB}{1}{11019678}{5374888}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-060\endcsname{{sharedB}{2}{12581958}{9440725}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-061\endcsname{{sharedB}{3}{15823095}{10182516}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-062\endcsname{{sharedB}{4}{6996671}{10655452}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-063\endcsname{{sharedB}{5}{10384731}{9621562}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-064\endcsname{{sharedB}{6}{20087396}{16684592}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-065\endcsname{{sharedB}{7}{9238077}{11948348}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-066\endcsname{{sharedB}{8}{13978095}{12120690}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-067\endcsname{{sharedB}{9}{7103320}{15264970}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-068\endcsname{{sharedB}{10}{11252352}{7236549}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-069\endcsname{{sharedB}{11}{12434208}{8392128}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-070\endcsname{{sharedB}{12}{4265520}{11659744}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-071\endcsname{{sharedB}{13}{8963764}{12136315}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-072\endcsname{{sharedB}{14}{12136276}{4308729}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-073\endcsname{{sharedB}{15}{3872392}{9224330}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-074\endcsname{{sharedB}{16}{12422398}{5175501}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-075\endcsname{{sharedB}{17}{11400906}{4690994}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-076\endcsname{{sharedB}{18}{6831024}{10696370}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-077\endcsname{{sharedB}{19}{13676601}{9641425}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-078\endcsname{{sharedB}{20}{13253056}{12705347}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-079\endcsname{{sharedB}{21}{13237696}{11354390}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-080\endcsname{{sharedB}{22}{13147048}{11501019}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-081\endcsname{{sharedB}{23}{14356106}{10263778}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-082\endcsname{{sharedB}{24}{4883844}{10244227}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-083\endcsname{{sharedB}{25}{10004036}{11007938}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-084\endcsname{{sharedB}{26}{6284317}{12463299}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-085\endcsname{{sharedB}{27}{15084914}{5874050}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-086\endcsname{{sharedB}{28}{5367152}{7246624}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-087\endcsname{{sharedB}{29}{10105884}{7282710}{0}{3276800}}
\expandafter\def\csname GaussFig:o06-088\endcsname{{sharedB}{30}{14308488}{9922392}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-001\endcsname{{sharedB}{31}{63700992}{38076416}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-002\endcsname{{sharedB}{32}{21037056}{21626880}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-003\endcsname{{sharedB}{33}{27852800}{16449536}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-004\endcsname{{sharedB}{34}{38666240}{28442624}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-005\endcsname{{sharedB}{35}{23330816}{19398656}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-006\endcsname{{sharedB}{36}{22151168}{20512768}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-007\endcsname{{sharedB}{37}{71696384}{63176704}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-008\endcsname{{sharedB}{38}{58064896}{31326208}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-009\endcsname{{sharedB}{39}{65404928}{34734080}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-010\endcsname{{sharedB}{40}{16384000}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-011\endcsname{{sharedB}{41}{15269888}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-012\endcsname{{sharedB}{42}{14548992}{17104896}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-013\endcsname{{sharedB}{43}{14221312}{17891328}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-014\endcsname{{sharedB}{44}{15269888}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:o07-015\endcsname{{sharedB}{45}{16384000}{14548992}{0}{3276800}}
\expandafter\def\csname GaussFig:o08-001\endcsname{{sharedB}{46}{71761920}{38600704}{0}{3276800}}
\expandafter\def\csname GaussFig:o08-002\endcsname{{sharedB}{47}{78315520}{39714816}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-001\endcsname{{sharedB}{48}{55705600}{48496640}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-002\endcsname{{sharedB}{49}{54067200}{50135040}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-003\endcsname{{sharedB}{50}{105840640}{47185920}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-004\endcsname{{sharedB}{51}{19005440}{16711680}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-005\endcsname{{sharedB}{52}{18087936}{16973824}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-006\endcsname{{sharedB}{53}{61014016}{26214400}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-007\endcsname{{sharedB}{54}{41222144}{38207488}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-008\endcsname{{sharedB}{55}{59899904}{36765696}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-009\endcsname{{sharedB}{56}{41353216}{38010880}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-010\endcsname{{sharedB}{57}{78512128}{34668544}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-011\endcsname{{sharedB}{58}{32571392}{34406400}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-012\endcsname{{sharedB}{59}{58261504}{39714816}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-013\endcsname{{sharedB}{60}{56950784}{33947648}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-014\endcsname{{sharedB}{61}{58654720}{31653888}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-015\endcsname{{sharedB}{62}{21626880}{22282240}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-016\endcsname{{sharedB}{63}{44761088}{46989312}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-017\endcsname{{sharedB}{64}{58261504}{41484288}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-018\endcsname{{sharedB}{65}{105250816}{64815104}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-019\endcsname{{sharedB}{66}{50266112}{47710208}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-020\endcsname{{sharedB}{67}{57540608}{48037888}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-021\endcsname{{sharedB}{68}{85917696}{79757312}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-022\endcsname{{sharedB}{69}{37879808}{68419584}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-023\endcsname{{sharedB}{70}{31326208}{49479680}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-024\endcsname{{sharedB}{71}{48103424}{35323904}{0}{3276800}}
\expandafter\def\csname GaussFig:o09-025\endcsname{{sharedB}{72}{35323904}{35323904}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-001\endcsname{{onlyoriginal}{3}{32768000}{36044800}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-002\endcsname{{sharedB}{73}{4015494}{7436100}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-003\endcsname{{sharedB}{74}{6543768}{3271884}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-004\endcsname{{sharedB}{75}{4833465}{6692490}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-005\endcsname{{sharedB}{76}{7064295}{6989934}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-006\endcsname{{sharedB}{77}{7733544}{7436100}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-007\endcsname{{sharedB}{78}{10782345}{6023241}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-008\endcsname{{sharedB}{79}{10187457}{6395046}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-009\endcsname{{sharedB}{80}{111418}{458752}{203202}{3480002}}
\expandafter\def\csname GaussFig:o10-010\endcsname{{sharedB}{81}{7976710}{4097625}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-011\endcsname{{sharedB}{82}{7648900}{4206895}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-012\endcsname{{sharedB}{83}{7321090}{4534705}{0}{3276800}}
\expandafter\def\csname GaussFig:o10-013\endcsname{{sharedB}{84}{8747508}{6626900}{0}{3276800}}
\expandafter\def\csname GaussFig:e01-001\endcsname{{onlyenglish}{1}{22365000}{14058000}{0}{3276800}}
\expandafter\def\csname GaussFig:e01-002\endcsname{{sharedA}{1}{20840130}{9633645}{0}{3276800}}
\expandafter\def\csname GaussFig:e02-001\endcsname{{sharedA}{2}{20514000}{13128960}{0}{3276800}}
\expandafter\def\csname GaussFig:e02-002\endcsname{{sharedA}{3}{26264040}{26045880}{0}{3276800}}
\expandafter\def\csname GaussFig:e02-003\endcsname{{onlyenglish}{2}{14185015}{12422380}{0}{3276800}}
\expandafter\def\csname GaussFig:e03-001\endcsname{{sharedA}{4}{9350667}{8160538}{0}{3276800}}
\expandafter\def\csname GaussFig:e03-002\endcsname{{sharedA}{5}{11158891}{9962859}{0}{3276800}}
\expandafter\def\csname GaussFig:e03-003\endcsname{{sharedA}{6}{18780569}{16406433}{0}{3276800}}
\expandafter\def\csname GaussFig:e03-004\endcsname{{sharedA}{7}{15272086}{15909717}{0}{3276800}}
\expandafter\def\csname GaussFig:e03-005\endcsname{{sharedA}{8}{15441462}{14770566}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-001\endcsname{{sharedA}{9}{10749710}{11698746}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-002\endcsname{{sharedA}{10}{14202821}{6795751}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-003\endcsname{{sharedA}{11}{17981192}{6038101}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-004\endcsname{{sharedA}{12}{16266532}{10270239}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-005\endcsname{{sharedA}{13}{11840160}{5716940}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-006\endcsname{{sharedA}{14}{9403988}{11736245}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-007\endcsname{{sharedA}{15}{7628005}{12292684}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-008\endcsname{{sharedA}{16}{9591428}{9455540}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-009\endcsname{{sharedA}{17}{7623480}{6666000}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-010\endcsname{{sharedA}{18}{7987465}{10787620}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-011\endcsname{{sharedA}{19}{16879570}{7113302}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-012\endcsname{{sharedA}{20}{6522721}{6029282}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-013\endcsname{{sharedA}{21}{7252192}{6238884}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-014\endcsname{{sharedA}{22}{8324207}{6361196}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-015\endcsname{{sharedA}{23}{5592996}{6783682}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-016\endcsname{{sharedA}{24}{5052877}{7385736}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-017\endcsname{{sharedA}{25}{5693319}{8442445}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-018\endcsname{{sharedA}{26}{10898953}{7670876}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-019\endcsname{{sharedA}{27}{9032567}{10103141}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-020\endcsname{{sharedA}{28}{5304562}{9097675}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-021\endcsname{{sharedA}{29}{7638252}{6894799}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-022\endcsname{{sharedA}{30}{7071876}{6743094}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-023\endcsname{{sharedA}{31}{9328942}{6761145}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-024\endcsname{{sharedA}{32}{10499329}{7726320}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-025\endcsname{{sharedA}{33}{19135994}{8439547}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-026\endcsname{{sharedA}{34}{15882828}{10084750}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-027\endcsname{{sharedA}{35}{16771500}{9591706}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-028\endcsname{{sharedA}{36}{14518055}{9512667}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-029\endcsname{{sharedA}{37}{13906242}{8020002}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-030\endcsname{{sharedA}{38}{14627550}{8014282}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-031\endcsname{{sharedA}{39}{18218345}{5850823}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-032\endcsname{{sharedA}{40}{13786952}{4706075}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-033\endcsname{{sharedA}{41}{14864722}{5645537}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-034\endcsname{{sharedA}{42}{9961994}{2816356}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-035\endcsname{{sharedA}{43}{16319609}{5128595}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-036\endcsname{{sharedA}{44}{18793356}{7638633}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-037\endcsname{{sharedA}{45}{16547136}{9919400}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-038\endcsname{{sharedA}{46}{16109065}{12278996}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-039\endcsname{{sharedA}{47}{19182856}{9678078}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-040\endcsname{{sharedA}{48}{16073204}{8400053}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-041\endcsname{{sharedA}{49}{3721874}{14887496}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-042\endcsname{{sharedA}{50}{7687332}{3762576}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-043\endcsname{{sharedA}{51}{3135732}{3516282}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-044\endcsname{{sharedA}{52}{6410066}{11882229}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-045\endcsname{{sharedA}{53}{18749880}{9535891}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-046\endcsname{{sharedA}{54}{6879236}{6696159}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-047\endcsname{{sharedA}{55}{13945828}{4966366}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-048\endcsname{{sharedA}{56}{20350084}{8236492}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-049\endcsname{{sharedA}{57}{13501957}{11962349}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-050\endcsname{{sharedA}{58}{14543607}{9642022}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-051\endcsname{{sharedA}{59}{5199512}{4819359}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-052\endcsname{{sharedA}{60}{9501990}{3915349}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-053\endcsname{{sharedA}{61}{12359875}{12504500}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-054\endcsname{{sharedA}{62}{8427852}{8389500}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-055\endcsname{{sharedA}{63}{12799170}{11006485}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-056\endcsname{{sharedA}{64}{6724154}{5554922}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-057\endcsname{{sharedA}{65}{15007910}{11320686}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-058\endcsname{{sharedA}{66}{9385105}{4334160}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-059\endcsname{{sharedB}{1}{11019678}{5374888}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-060\endcsname{{sharedB}{2}{12581958}{9440725}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-061\endcsname{{sharedB}{3}{15823095}{10182516}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-062\endcsname{{sharedB}{4}{6996671}{10655452}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-063\endcsname{{sharedB}{5}{10384731}{9621562}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-064\endcsname{{sharedB}{6}{20087396}{16684592}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-065\endcsname{{sharedB}{7}{9238077}{11948348}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-066\endcsname{{sharedB}{8}{13978095}{12120690}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-067\endcsname{{sharedB}{9}{7103320}{15264970}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-068\endcsname{{sharedB}{10}{11252352}{7236549}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-069\endcsname{{sharedB}{11}{12434208}{8392128}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-070\endcsname{{sharedB}{12}{4265520}{11659744}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-071\endcsname{{sharedB}{13}{8963764}{12136315}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-072\endcsname{{sharedB}{14}{12136276}{4308729}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-073\endcsname{{sharedB}{15}{3872392}{9224330}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-074\endcsname{{sharedB}{16}{12422398}{5175501}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-075\endcsname{{sharedB}{17}{11400906}{4690994}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-076\endcsname{{sharedB}{18}{6831024}{10696370}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-077\endcsname{{sharedB}{19}{13676601}{9641425}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-078\endcsname{{sharedB}{20}{13253056}{12705347}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-079\endcsname{{sharedB}{21}{13237696}{11354390}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-080\endcsname{{sharedB}{22}{13147048}{11501019}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-081\endcsname{{sharedB}{23}{14356106}{10263778}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-082\endcsname{{sharedB}{24}{4883844}{10244227}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-083\endcsname{{sharedB}{25}{10004036}{11007938}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-084\endcsname{{sharedB}{26}{6284317}{12463299}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-085\endcsname{{sharedB}{27}{15084914}{5874050}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-086\endcsname{{sharedB}{28}{5367152}{7246624}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-087\endcsname{{sharedB}{29}{10105884}{7282710}{0}{3276800}}
\expandafter\def\csname GaussFig:e06-088\endcsname{{sharedB}{30}{14308488}{9922392}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-001\endcsname{{sharedB}{31}{63700992}{38076416}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-002\endcsname{{sharedB}{32}{21037056}{21626880}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-003\endcsname{{sharedB}{33}{27852800}{16449536}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-004\endcsname{{sharedB}{34}{38666240}{28442624}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-005\endcsname{{sharedB}{35}{23330816}{19398656}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-006\endcsname{{sharedB}{36}{22151168}{20512768}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-007\endcsname{{sharedB}{37}{71696384}{63176704}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-008\endcsname{{sharedB}{38}{58064896}{31326208}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-009\endcsname{{sharedB}{39}{65404928}{34734080}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-010\endcsname{{sharedB}{40}{16384000}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-011\endcsname{{sharedB}{41}{15269888}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-012\endcsname{{sharedB}{42}{14548992}{17104896}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-013\endcsname{{sharedB}{43}{14221312}{17891328}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-014\endcsname{{sharedB}{44}{15269888}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:e07-015\endcsname{{sharedB}{45}{16384000}{14548992}{0}{3276800}}
\expandafter\def\csname GaussFig:e08-001\endcsname{{sharedB}{46}{71761920}{38600704}{0}{3276800}}
\expandafter\def\csname GaussFig:e08-002\endcsname{{sharedB}{47}{78315520}{39714816}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-001\endcsname{{sharedB}{48}{55705600}{48496640}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-002\endcsname{{sharedB}{49}{54067200}{50135040}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-003\endcsname{{sharedB}{50}{105840640}{47185920}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-004\endcsname{{sharedB}{51}{19005440}{16711680}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-005\endcsname{{sharedB}{52}{18087936}{16973824}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-006\endcsname{{sharedB}{53}{61014016}{26214400}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-007\endcsname{{sharedB}{54}{41222144}{38207488}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-008\endcsname{{sharedB}{55}{59899904}{36765696}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-009\endcsname{{sharedB}{56}{41353216}{38010880}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-010\endcsname{{sharedB}{57}{78512128}{34668544}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-011\endcsname{{sharedB}{58}{32571392}{34406400}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-012\endcsname{{sharedB}{59}{58261504}{39714816}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-013\endcsname{{sharedB}{60}{56950784}{33947648}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-014\endcsname{{sharedB}{61}{58654720}{31653888}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-015\endcsname{{sharedB}{62}{21626880}{22282240}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-016\endcsname{{sharedB}{63}{44761088}{46989312}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-017\endcsname{{sharedB}{64}{58261504}{41484288}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-018\endcsname{{sharedB}{65}{105250816}{64815104}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-019\endcsname{{sharedB}{66}{50266112}{47710208}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-020\endcsname{{sharedB}{67}{57540608}{48037888}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-021\endcsname{{sharedB}{68}{85917696}{79757312}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-022\endcsname{{sharedB}{69}{37879808}{68419584}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-023\endcsname{{sharedB}{70}{31326208}{49479680}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-024\endcsname{{sharedB}{71}{48103424}{35323904}{0}{3276800}}
\expandafter\def\csname GaussFig:e09-025\endcsname{{sharedB}{72}{35323904}{35323904}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-001\endcsname{{onlyenglish}{3}{32768000}{36044800}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-002\endcsname{{sharedB}{73}{4015494}{7436100}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-003\endcsname{{sharedB}{74}{6543768}{3271884}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-004\endcsname{{sharedB}{75}{4833465}{6692490}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-005\endcsname{{sharedB}{76}{7064295}{6989934}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-006\endcsname{{sharedB}{77}{7733544}{7436100}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-007\endcsname{{sharedB}{78}{10782345}{6023241}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-008\endcsname{{sharedB}{79}{10187457}{6395046}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-009\endcsname{{sharedB}{80}{111418}{458752}{203202}{3480002}}
\expandafter\def\csname GaussFig:e10-010\endcsname{{sharedB}{81}{7976710}{4097625}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-011\endcsname{{sharedB}{82}{7648900}{4206895}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-012\endcsname{{sharedB}{83}{7321090}{4534705}{0}{3276800}}
\expandafter\def\csname GaussFig:e10-013\endcsname{{sharedB}{84}{8747508}{6626900}{0}{3276800}}
\expandafter\def\csname GaussFig:g01-001\endcsname{{onlygerman}{1}{22365000}{14058000}{0}{3276800}}
\expandafter\def\csname GaussFig:g01-002\endcsname{{sharedA}{1}{20840130}{9633645}{0}{3276800}}
\expandafter\def\csname GaussFig:g02-001\endcsname{{sharedA}{2}{20514000}{13128960}{0}{3276800}}
\expandafter\def\csname GaussFig:g02-002\endcsname{{sharedA}{3}{26264040}{26045880}{0}{3276800}}
\expandafter\def\csname GaussFig:g02-003\endcsname{{onlygerman}{2}{14185015}{12422380}{0}{3276800}}
\expandafter\def\csname GaussFig:g03-001\endcsname{{sharedA}{4}{9350667}{8160538}{0}{3276800}}
\expandafter\def\csname GaussFig:g03-002\endcsname{{sharedA}{5}{11158891}{9962859}{0}{3276800}}
\expandafter\def\csname GaussFig:g03-003\endcsname{{sharedA}{6}{18780569}{16406433}{0}{3276800}}
\expandafter\def\csname GaussFig:g03-004\endcsname{{sharedA}{7}{15272086}{15909717}{0}{3276800}}
\expandafter\def\csname GaussFig:g03-005\endcsname{{sharedA}{8}{15441462}{14770566}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-001\endcsname{{sharedA}{9}{10749710}{11698746}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-002\endcsname{{sharedA}{10}{14202821}{6795751}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-003\endcsname{{sharedA}{11}{17981192}{6038101}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-004\endcsname{{sharedA}{12}{16266532}{10270239}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-005\endcsname{{sharedA}{13}{11840160}{5716940}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-006\endcsname{{sharedA}{14}{9403988}{11736245}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-007\endcsname{{sharedA}{15}{7628005}{12292684}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-008\endcsname{{sharedA}{16}{9591428}{9455540}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-009\endcsname{{sharedA}{17}{7623480}{6666000}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-010\endcsname{{sharedA}{18}{7987465}{10787620}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-011\endcsname{{sharedA}{19}{16879570}{7113302}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-012\endcsname{{sharedA}{20}{6522721}{6029282}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-013\endcsname{{sharedA}{21}{7252192}{6238884}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-014\endcsname{{sharedA}{22}{8324207}{6361196}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-015\endcsname{{sharedA}{23}{5592996}{6783682}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-016\endcsname{{sharedA}{24}{5052877}{7385736}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-017\endcsname{{sharedA}{25}{5693319}{8442445}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-018\endcsname{{sharedA}{26}{10898953}{7670876}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-019\endcsname{{sharedA}{27}{9032567}{10103141}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-020\endcsname{{sharedA}{28}{5304562}{9097675}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-021\endcsname{{sharedA}{29}{7638252}{6894799}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-022\endcsname{{sharedA}{30}{7071876}{6743094}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-023\endcsname{{sharedA}{31}{9328942}{6761145}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-024\endcsname{{sharedA}{32}{10499329}{7726320}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-025\endcsname{{sharedA}{33}{19135994}{8439547}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-026\endcsname{{sharedA}{34}{15882828}{10084750}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-027\endcsname{{sharedA}{35}{16771500}{9591706}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-028\endcsname{{sharedA}{36}{14518055}{9512667}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-029\endcsname{{sharedA}{37}{13906242}{8020002}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-030\endcsname{{sharedA}{38}{14627550}{8014282}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-031\endcsname{{sharedA}{39}{18218345}{5850823}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-032\endcsname{{sharedA}{40}{13786952}{4706075}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-033\endcsname{{sharedA}{41}{14864722}{5645537}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-034\endcsname{{sharedA}{42}{9961994}{2816356}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-035\endcsname{{sharedA}{43}{16319609}{5128595}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-036\endcsname{{sharedA}{44}{18793356}{7638633}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-037\endcsname{{sharedA}{45}{16547136}{9919400}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-038\endcsname{{sharedA}{46}{16109065}{12278996}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-039\endcsname{{sharedA}{47}{19182856}{9678078}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-040\endcsname{{sharedA}{48}{16073204}{8400053}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-041\endcsname{{sharedA}{49}{3721874}{14887496}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-042\endcsname{{sharedA}{50}{7687332}{3762576}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-043\endcsname{{sharedA}{51}{3135732}{3516282}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-044\endcsname{{sharedA}{52}{6410066}{11882229}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-045\endcsname{{sharedA}{53}{18749880}{9535891}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-046\endcsname{{sharedA}{54}{6879236}{6696159}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-047\endcsname{{sharedA}{55}{13945828}{4966366}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-048\endcsname{{sharedA}{56}{20350084}{8236492}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-049\endcsname{{sharedA}{57}{13501957}{11962349}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-050\endcsname{{sharedA}{58}{14543607}{9642022}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-051\endcsname{{sharedA}{59}{5199512}{4819359}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-052\endcsname{{sharedA}{60}{9501990}{3915349}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-053\endcsname{{sharedA}{61}{12359875}{12504500}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-054\endcsname{{sharedA}{62}{8427852}{8389500}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-055\endcsname{{sharedA}{63}{12799170}{11006485}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-056\endcsname{{sharedA}{64}{6724154}{5554922}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-057\endcsname{{sharedA}{65}{15007910}{11320686}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-058\endcsname{{sharedA}{66}{9385105}{4334160}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-059\endcsname{{sharedB}{1}{11019678}{5374888}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-060\endcsname{{sharedB}{2}{12581958}{9440725}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-061\endcsname{{sharedB}{3}{15823095}{10182516}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-062\endcsname{{sharedB}{4}{6996671}{10655452}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-063\endcsname{{sharedB}{5}{10384731}{9621562}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-064\endcsname{{sharedB}{6}{20087396}{16684592}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-065\endcsname{{sharedB}{7}{9238077}{11948348}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-066\endcsname{{sharedB}{8}{13978095}{12120690}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-067\endcsname{{sharedB}{9}{7103320}{15264970}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-068\endcsname{{sharedB}{10}{11252352}{7236549}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-069\endcsname{{sharedB}{11}{12434208}{8392128}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-070\endcsname{{sharedB}{12}{4265520}{11659744}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-071\endcsname{{sharedB}{13}{8963764}{12136315}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-072\endcsname{{sharedB}{14}{12136276}{4308729}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-073\endcsname{{sharedB}{15}{3872392}{9224330}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-074\endcsname{{sharedB}{16}{12422398}{5175501}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-075\endcsname{{sharedB}{17}{11400906}{4690994}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-076\endcsname{{sharedB}{18}{6831024}{10696370}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-077\endcsname{{sharedB}{19}{13676601}{9641425}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-078\endcsname{{sharedB}{20}{13253056}{12705347}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-079\endcsname{{sharedB}{21}{13237696}{11354390}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-080\endcsname{{sharedB}{22}{13147048}{11501019}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-081\endcsname{{sharedB}{23}{14356106}{10263778}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-082\endcsname{{sharedB}{24}{4883844}{10244227}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-083\endcsname{{sharedB}{25}{10004036}{11007938}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-084\endcsname{{sharedB}{26}{6284317}{12463299}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-085\endcsname{{sharedB}{27}{15084914}{5874050}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-086\endcsname{{sharedB}{28}{5367152}{7246624}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-087\endcsname{{sharedB}{29}{10105884}{7282710}{0}{3276800}}
\expandafter\def\csname GaussFig:g06-088\endcsname{{sharedB}{30}{14308488}{9922392}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-001\endcsname{{sharedB}{31}{63700992}{38076416}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-002\endcsname{{sharedB}{32}{21037056}{21626880}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-003\endcsname{{sharedB}{33}{27852800}{16449536}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-004\endcsname{{sharedB}{34}{38666240}{28442624}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-005\endcsname{{sharedB}{35}{23330816}{19398656}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-006\endcsname{{sharedB}{36}{22151168}{20512768}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-007\endcsname{{sharedB}{37}{71696384}{63176704}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-008\endcsname{{sharedB}{38}{58064896}{31326208}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-009\endcsname{{sharedB}{39}{65404928}{34734080}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-010\endcsname{{sharedB}{40}{16384000}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-011\endcsname{{sharedB}{41}{15269888}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-012\endcsname{{sharedB}{42}{14548992}{17104896}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-013\endcsname{{sharedB}{43}{14221312}{17891328}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-014\endcsname{{sharedB}{44}{15269888}{18219008}{0}{3276800}}
\expandafter\def\csname GaussFig:g07-015\endcsname{{sharedB}{45}{16384000}{14548992}{0}{3276800}}
\expandafter\def\csname GaussFig:g08-001\endcsname{{sharedB}{46}{71761920}{38600704}{0}{3276800}}
\expandafter\def\csname GaussFig:g08-002\endcsname{{sharedB}{47}{78315520}{39714816}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-001\endcsname{{sharedB}{48}{55705600}{48496640}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-002\endcsname{{sharedB}{49}{54067200}{50135040}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-003\endcsname{{sharedB}{50}{105840640}{47185920}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-004\endcsname{{sharedB}{51}{19005440}{16711680}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-005\endcsname{{sharedB}{52}{18087936}{16973824}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-006\endcsname{{sharedB}{53}{61014016}{26214400}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-007\endcsname{{sharedB}{54}{41222144}{38207488}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-008\endcsname{{sharedB}{55}{59899904}{36765696}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-009\endcsname{{sharedB}{56}{41353216}{38010880}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-010\endcsname{{sharedB}{57}{78512128}{34668544}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-011\endcsname{{sharedB}{58}{32571392}{34406400}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-012\endcsname{{sharedB}{59}{58261504}{39714816}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-013\endcsname{{sharedB}{60}{56950784}{33947648}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-014\endcsname{{sharedB}{61}{58654720}{31653888}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-015\endcsname{{sharedB}{62}{21626880}{22282240}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-016\endcsname{{sharedB}{63}{44761088}{46989312}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-017\endcsname{{sharedB}{64}{58261504}{41484288}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-018\endcsname{{sharedB}{65}{105250816}{64815104}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-019\endcsname{{sharedB}{66}{50266112}{47710208}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-020\endcsname{{sharedB}{67}{57540608}{48037888}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-021\endcsname{{sharedB}{68}{85917696}{79757312}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-022\endcsname{{sharedB}{69}{37879808}{68419584}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-023\endcsname{{sharedB}{70}{31326208}{49479680}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-024\endcsname{{sharedB}{71}{48103424}{35323904}{0}{3276800}}
\expandafter\def\csname GaussFig:g09-025\endcsname{{sharedB}{72}{35323904}{35323904}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-001\endcsname{{onlygerman}{3}{32768000}{36044800}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-002\endcsname{{sharedB}{73}{4015494}{7436100}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-003\endcsname{{sharedB}{74}{6543768}{3271884}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-004\endcsname{{sharedB}{75}{4833465}{6692490}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-005\endcsname{{sharedB}{76}{7064295}{6989934}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-006\endcsname{{sharedB}{77}{7733544}{7436100}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-007\endcsname{{sharedB}{78}{10782345}{6023241}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-008\endcsname{{sharedB}{79}{10187457}{6395046}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-009\endcsname{{sharedB}{80}{111418}{458752}{203202}{3480002}}
\expandafter\def\csname GaussFig:g10-010\endcsname{{sharedB}{81}{7976710}{4097625}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-011\endcsname{{sharedB}{82}{7648900}{4206895}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-012\endcsname{{sharedB}{83}{7321090}{4534705}{0}{3276800}}
\expandafter\def\csname GaussFig:g10-013\endcsname{{sharedB}{84}{8747508}{6626900}{0}{3276800}}

  \long\def\GaussFigure#1#2{\expandafter\expandafter\expandafter\GaussPlaceFigure\csname GaussFig:#1\endcsname}
  \def\GaussPlaceFigure#1#2#3#4#5#6{\leavevmode\raisebox{0pt}[#4sp][#5sp]{\makebox[#3sp][l]{\kern-3276800sp\raisebox{-#6sp}[0pt][0pt]{\includegraphics[page=#2]{gauss_werke_08_figures_#1.pdf}}}}}
\fi
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume VIII\par}
\vspace{0.6em}
{\large G\"ottingen, 1900\par}
\vspace{2em}
{\large Supplements to Volumes I--IV: arithmetic and algebra, analysis,\\ numerical calculation, probability, the foundations of geometry,\\ \emph{Geometria situs}, elementary geometry, complex quantities\\ in geometry and the theory of curved surfaces\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (Latin and German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription and editable figures: GPT-6 Astra (6.0), OpenAI Codex, reasoning effort max. Translations: GPT-6.1 Sol, OpenAI Codex, reasoning effort max. Second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode. This one-document form: Claude Opus 5.5 (Anthropic), effort max; assembled from the corrected sources by Claude Fable 5.2 (Anthropic), effort max.\par\medskip
Gauss's text and the editors' remarks are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Verlagsanzeige}{part-orig}
\DepositEntry{0}{Titelblätter und Porträt}{orig01-div-2-0}
\DepositEntry{0}{Arithmetik und Algebra}{orig01-div-8-0}
\DepositEntry{0}{Analysis}{orig01-div-40-0}
\DepositEntry{0}{Numerisches Rechnen}{orig04-div-126-0}
\DepositEntry{0}{Wahrscheinlichkeitsrechnung}{orig05-div-138-0}
\DepositEntry{0}{Grundlagen der Geometrie}{orig06-div-164-0}
\DepositEntry{0}{Geometria Situs}{orig07-div-276-0}
\DepositEntry{0}{Aufgaben und Lehrsätze der elementaren Geometrie angehörig}{orig08-div-294-0}
\DepositEntry{0}{Verwendung complexer Grössen für die Geometrie}{orig09-div-308-0}
\DepositEntry{0}{Theorie der krummen Flächen}{orig10-div-370-0}
\DepositEntry{0}{Bemerkungen}{orig11-div-460-0}
\DepositEntry{0}{Berichtigungen}{orig11-div-461-0}
\DepositEntry{0}{Inhalt}{orig11-div-462-0}
\DepositEntry{0}{Verlagsanzeige}{orig11-div-467-0}
\DepositEntry{-1}{Publisher’s notice}{part-en}
\DepositEntry{0}{Historical titles and portrait}{en01-div-2-0}
\DepositEntry{0}{Arithmetic and algebra}{en01-div-8-0}
\DepositEntry{0}{Analysis and theory of functions}{en01-div-40-0}
\DepositEntry{0}{Numerical calculation}{en04-div-126-0}
\DepositEntry{0}{Probability theory}{en05-div-138-0}
\DepositEntry{0}{Foundations of geometry}{en06-div-164-0}
\DepositEntry{0}{Geometria Situs}{en07-div-276-0}
\DepositEntry{0}{Elementary geometry}{en08-div-294-0}
\DepositEntry{0}{Complex quantities in geometry}{en09-div-308-0}
\DepositEntry{0}{Theory of curved surfaces}{en10-div-370-0}
\DepositEntry{0}{Remarks on Volume VIII}{en11-div-460-0}
\DepositEntry{0}{Corrections and additions}{en11-div-461-0}
\DepositEntry{0}{Contents}{en11-div-462-0}
\DepositEntry{0}{Publisher’s notice}{en11-div-467-0}
\DepositEntry{-1}{Verlagsanzeige}{part-de}
\DepositEntry{0}{Historische Titelblätter und Porträt}{de01-div-2-0}
\DepositEntry{0}{Arithmetik und Algebra}{de01-div-8-0}
\DepositEntry{0}{Analysis und Funktionentheorie}{de01-div-40-0}
\DepositEntry{0}{Numerisches Rechnen}{de04-div-126-0}
\DepositEntry{0}{Wahrscheinlichkeitsrechnung}{de05-div-138-0}
\DepositEntry{0}{Grundlagen der Geometrie}{de06-div-164-0}
\DepositEntry{0}{Geometria Situs}{de07-div-276-0}
\DepositEntry{0}{Elementare Geometrie}{de08-div-294-0}
\DepositEntry{0}{Komplexe Größen in der Geometrie}{de09-div-308-0}
\DepositEntry{0}{Theorie der krummen Flächen}{de10-div-370-0}
\DepositEntry{0}{Bemerkungen zum achten Band}{de11-div-460-0}
\DepositEntry{0}{Berichtigungen und Zusätze}{de11-div-461-0}
\DepositEntry{0}{Inhalt}{de11-div-462-0}
\DepositEntry{0}{Verlagsanzeige}{de11-div-467-0}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~VIII of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~VIII}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1900), the supplements to the earlier volumes, holds Gauss's Nachlass and letters in nine divisions: arithmetic and algebra; analysis and function theory, with the fragments on elliptic modular functions and on the \emph{Pentagramma mirificum}; numerical calculation; probability; the foundations of geometry; \emph{Geometria situs}; elementary geometry; complex quantities in geometry; and the theory of curved surfaces; with the editors' remarks, errata and additions, the contents and the publisher's advertisement. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, Latin and German, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1900 volume at the G\"ottinger Digitalisierungszentrum, PPN236010751 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236010751}); the right-hand text of printed page 95, cut off in that scan, follows the photograph of the Kyushu University Library copy (\url{https://hdl.handle.net/2324/410995}).

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription and its editable figures: OpenAI Codex, GPT-6 Astra (6.0) at reasoning effort max (October--November 2026);
\item the English and modern German translations: OpenAI Codex, GPT-6.1 Sol at reasoning effort max (October--November 2026);
\item the second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode (12--14 December 2026);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 7~December 2026; assembled from the corrected sources by Claude Fable~5.2 (Anthropic) at effort max, 15~December 2026. The three editions were typeset as separate books; here they are set with pdfLaTeX in Latin Modern, on one page size, with the editions' words unchanged. The publisher's list at the end, wider than the line, is scaled down to its width; the Russian titles, in pre-reform spelling, are set in the Washington Cyrillic fonts of the American Mathematical Society.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The Codex sessions worked in bounded, non-overlapping assignments. Their returns were spot-checked against the scan, each observed error was recorded, and the working instructions were revised and tested again on fresh pages. Historical wording, spellings, numerical irregularities and printed references keep the source's sequence; the historical errata stay separate from the passages they correct.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. Terminology and usage follow named human references (listed below). Passages that Gauss or his editors wrote in German appear in modern German in the German translation, with the historical originals in Part I; historical editorial contributions keep their authorship and signatures.

\section*{Check state}
The editions were spot-checked against the scan on 9--10 November 2026. In December 2026 the 176 places of this volume that the first pass had marked as doubtful were checked against the scans a second time, each change with an independent second reading, and damaged print was settled from a second copy where one exists (GPT-6 Astra (OpenAI), ChatGPT Pro mode, 12--14 December 2026). Not every page was read a second time. Corrections are welcome.

\section*{Human work used}
The translations credit H.~Maser; James Caddall Morehead and Adam Miller Hiltebeitel; and Paul Taylor and Bernard Leak, with the other terminology references below, for their stated roles. Our translations are not attributed to them.

\section*{Rights}
Gauss's text and the editors' remarks are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

{\raggedright

\selectlanguage{english}
\section*{Translation sources and terminology}
These English and German texts are translated from Gauss's original-language editions. Earlier translations are consulted to standardize mathematical terminology and usage; they are not reproduced as this edition's running text. The original mathematical formulations remain those of Gauss's source.
\begin{itemize}
\item H. Maser, German editor and translator, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Reference for German arithmetical terminology and corresponding passages. \url{https://archive.org/details/carlfriedrichga00gausgoog}
\item James Caddall Morehead and Adam Miller Hiltebeitel, translators, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856. Reference for English mathematical terminology and usage. \url{https://www.gutenberg.org/ebooks/36856}
\item Paul Taylor with Bernard Leak, English translation of Gauss's second proof of the fundamental theorem of algebra, 1983. Reference for English mathematical terminology and usage. \url{https://www.paultaylor.eu/misc/gauss.html}
\item Ulrich Görtz, \emph{Algebra}, Wintersemester 2021/22, Section 3.1; \emph{Lineare Algebra II}, Sommersemester 2021, Section 18.4. References for contemporary German terminology. \url{https://math.ug/a-ws2122/sect0006.html} and \url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\item Nikolay Moshchevitin, \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Reference for German quadratic-form terminology. \url{https://arxiv.org/abs/1510.06214v3}
\end{itemize}
The geometrical and algebraic references are used for language in their respective subjects. They do not supply replacement text or proofs for these arithmetic papers.
\selectlanguage{ngerman}
\section*{Quellen und Terminologie der Übersetzungen}
Die englischen und deutschen Texte sind aus Gauss' originalsprachlichen Ausgaben übersetzt. Frühere Übersetzungen dienen dem Abgleich der mathematischen Terminologie und des Sprachgebrauchs; ihr Wortlaut wird nicht als fortlaufender Text dieser Ausgabe übernommen. Die mathematischen Formulierungen bleiben die der Originalvorlage. Die oben genannten Übersetzer und Autoren werden für diese terminologische Nutzung gewürdigt.

}

\clearpage
\markboth{}{}
\pagenumbering{arabic}\pagestyle{plain}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\HistoricalNote}[3]{#1\begingroup\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}



\pdfbookmark[0]{Titelblätter und Porträt}{orig01-div-2-0}\hypertarget{orig01-div-2-0}{}\zlabel{orig01-div-2-0}\SourceLeaf{2}
\thispagestyle{empty}
\begin{center}
\vspace*{1em}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{2em}
{\LARGE WERKE\par}
\vspace{2em}
{\large\textls[180]{ACHTER BAND}\par}
\vspace{5em}
HERAUSGEGEBEN\par
\medskip
VON DER\par
\medskip
KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par
\medskip
ZU\par
\medskip
\textls[180]{GÖTTINGEN}\par
\vfill
IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG\par
\medskip
1900.
\end{center}
\clearpage

\SourceLeaf{3}

\SourceLeaf{4}
\thispagestyle{empty}
\vspace*{12em}
\begin{center}
{\Large CARL FRIEDRICH GAUSS WERKE\par}
\vspace{2em}
\textls[120]{BAND VIII.}
\end{center}
\clearpage

\SourceLeaf{5}

\SourceLeaf{6}
\thispagestyle{empty}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{1em}
{\LARGE WERKE\par}
\vspace{1em}
{\large\textls[180]{ACHTER BAND.}\par}
\medskip
\includegraphics[width=1.6in]{orig01_portrait006.png}\par
\medskip
HERAUSGEGEBEN\par
\smallskip
VON DER\par
\smallskip
KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par
\smallskip
ZU\par
\smallskip
\textls[180]{GÖTTINGEN.}\par
\medskip
IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG.\par
\medskip
1900.
\end{center}
\clearpage

\SourceLeaf{7}

\pdfbookmark[0]{Arithmetik und Algebra}{orig01-div-8-0}\hypertarget{orig01-div-8-0}{}\zlabel{orig01-div-8-0}\SourceLeaf{8}
\thispagestyle{empty}
\vspace*{12em}
\begin{center}
{\Large ARITHMETIK UND ALGEBRA.\par}
\vspace{2em}
NACHTRÄGE ZU BAND I--III.
\end{center}
\clearpage

\SourceLeaf{9}

\SourceLeaf{10}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
[ZWEI NOTIZEN ÜBER DIE AUFLÖSUNG DER CONGRUENZ
\[
xx+yy+zz\equiv 0\quad(\mathrm{mod.}\ p).]
\]
\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{\parindent}Jede Zerlegung einer durch die Primzahl $p$ theilbaren Zahl in vier Quadrate $=aa+bb+cc+dd$ entspricht einer Auflösung der Congruenz
\[
xx+yy+zz\equiv 0\quad(\mathrm{mod.}\ p).
\]
\noindent Zusammen giebt es $pp$ solcher Auflösungen. Die Eine $x\equiv0$, $y\equiv0$, $z\equiv0$ davon weggenommen, zerfallen die übrigen $pp-1$ in $p+1$ Classen, wenn man $x=\xi$, $y=\eta$, $z=\zeta$ mit $x\equiv k\xi$, $y\equiv k\eta$, $z\equiv k\zeta$ zu Einer Classe zählt.

Es sind nämlich proportional
\[
\begin{array}{c|c|c|c}
x & aa+bb & -ad-bc & bd-ac\\
y & ac+bd & ab-cd & aa+dd\\
z & ad-bc & aa+cc & -ab-cd
\end{array}
\]
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}Alle Auflösungen der Congruenz
\[
1+xx+yy\equiv0\quad(\mathrm{mod.}\ p)
\]
\noindent zu finden.
\clearpage

\SourceLeaf{11}
Es sind zugleich die Auflösungen der Congruenz
\[
1+(x+iy)^{p+1}\equiv0\quad\text{für}\quad p\equiv3\quad(\mathrm{mod.}\ 4).
\]
\par\indent Aus einem Werthe $x+iy$ folgen alle, indem man für $u$ alle Werthe\\
$0,1,2,3,\, .\, .\, .,p-1$ substituirt, vermöge der Formel\HistoricalNote{[*)]}{[*)}{Neben dieser Entwickelung stehen im Manuscript die Formeln:]
\[
1-xx\equiv yy,\qquad x=1-uy,\qquad 2u-uuy=y
\]
\[
\frac{1-uu}{1+uu}=x,\qquad\frac{2u}{1+uu}=y,
\]
\noindent [welche die Rolle des Zusatzfactors $\dfrac{uu-1+2iu}{uu+1}$ erläutern.]}
\[
(x+iy)\left(\frac{uu-1+2iu}{uu+1}\right)\quad\text{oder}\quad\frac{(x+iy)(u+i)}{u-i}.
\]
\par\indent Für $p\equiv1\ (\mathrm{mod.}\ 4)=aa+bb$ enthält die Formel $\dfrac{b}{a}.\dfrac{u+i}{u-i}$ alle Werthe von $x+iy$, wo nur für $u$ die Werthe $\dfrac{a}{b}$ und $\dfrac{b}{a}$ auszuschliessen sind.

\clearpage\SourceLeaf{12}
\begin{center}\bfseries [NOTIZEN ÜBER CUBISCHE UND BIQUADRATISCHE RESTE.]\end{center}
\begin{center}[1.]\par\smallskip Observatio venustissima inductione facta.\end{center}
\noindent\hspace*{\parindent}2 est Residuum vel non residuum cubicum numeri primi $p$ formae $3n+1$, prout $p$ repraesentabilis est per formam
\[xx+27yy\qquad\text{vel}\qquad4xx+2xy+7yy.\]
\par\noindent\hspace*{\parindent}3 est Residuum vel non residuum, prout $p$ repraesentabilis est per
\[\begin{aligned} &xx+243yy\quad\text{aut}\quad4xx+2xy+61yy\\
\text{vel}\quad&7xx+6xy+36yy\quad\text{aut}\quad9xx+6xy+28yy.\end{aligned}\]
\par\noindent\hspace*{\parindent}5 est $\left.
\begin{array}{l}\text{Residuum}\\\text{Nonresiduum}\end{array}\right\}$ si $p$ repraesentatur
\begingroup\small
\[\text{per }\left\{\begin{array}{l}(1,0,675),\ (25,0,27),\ (13,1,52),\ (4,1,169)\\
(7,2,97),\ (9,3,76),\ (19,3,36),\ (25,5,28),\ (25,10,31),\ (27,9,28).\end{array}\right.\]
\endgroup
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}Criterium, per quod diiudicatur, utrum numerus $m$ sit residuum cubicum numeri primi $p$ formae $3n+1$.

Fiat
\[4p=aa+27bb\]

\noindent\unskip\SourceLeaf{13}Tunc erit
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlll@{}}
& &$m\ R\ p$&$m\ N\ p$\\
1)&$m=2$, si&$b$ par&$b$ impar\\
2)&$m=3$&$b$ divis. per 3&\\
3)&\multicolumn{3}{l}{$m={}$ primus alius, si $\dfrac{a+b\sqrt{-27}}{a-b\sqrt{-27}}$ Res. cub. ipsius $m$}\\[5pt]
4)&\multicolumn{3}{l}{$m=6$, si aut $2b$ aut $a+b$ aut $a-b$ per 12 divis.}\\
5)&\multicolumn{3}{l}{$m=10$, si aut $2b$ aut $2a$ aut $a\pm3b$ aut $a\pm9b$ per 20 divis.}\\
6)&$m=12$&\multicolumn{2}{l}{$2b,\qquad a+5b,\qquad a-5b$ per 12}\\
7)&$m=15$&\multicolumn{2}{l}{$b,\qquad 3a+5b,\qquad a\pm b,\qquad a\pm2b$ per 15}\\
8)&$m=20$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm b,\qquad a\pm7b$ per 20}\\
9)&$m=45$&\multicolumn{2}{l}{$b,\qquad3a+5b,\qquad a\pm4b,\qquad a\pm7b$ per 15}\\
10)&$m=14$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm5b,\qquad a\pm11b$ per 28}\\
11)&$m=28$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm3b,\qquad a\pm9b$ per 28.}
\end{tabular}\end{center}
\medskip
\par\noindent\hspace*{\parindent}Criterium, per quod diiudicari potest, utrum numerus $m$ sit residuum biquadraticum numeri primi $p$ formae $4n+1$.

Fiat
\[p=aa+4bb\]
\Needspace{17\baselineskip}
\noindent Tunc erit $m\ R\ p$, si
\begin{center}\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rlll@{}}
1)&$m=-1$ si&$b$ par&$\pm4$ si $b$ par\\
2)&$m=\pm2$ si&$b$ per 4 divisib.&$-4$ generaliter\\
3)&$m=+3$ si&$b$ aut $a+3b$ per 6&\\
4)&$m=-3$ si&$b$ per 3&\\
5)&$m=+5$ si&$b$ per 5&\\
6)&$m=-5$ si&$b$ aut $a+5b$ per 10&\\
7)&$m=+6$&\multicolumn{2}{l}{$b,\qquad2a+3b,\qquad a\pm b$ per 12}\\
8)&$m=-6$&\multicolumn{2}{l}{$b,\qquad2a+3b,\qquad a\pm5b$ per 12}\\
9)&$m=+7$&\multicolumn{2}{l}{$2a+7b,\qquad b,\qquad a\pm5b$ per 14}
\end{tabular}\end{center}

\SourceLeaf{14}
\begin{center}\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rll@{}}
10)&$m=-7$&$a,\qquad b$ per 7\\
11)&$m=+10$ si&$2a+5b,\qquad b,\qquad a\pm7b$ per 20\\
12)&$m=-10$&$2a+5b,\qquad b,\qquad a\pm3b$ per 20\\
13)&$m=+11$&$2a+11b,\qquad b,\qquad2a\pm3b,\qquad a\pm b$ per 22\\
14)&$m=-11$&$b,\qquad a\pm4b$ per 11.
\end{tabular}\end{center}
\begin{center}[3.]\par\smallskip Die cubischen Reste.\end{center}
\noindent\hspace*{\parindent}$p$ eine Primzahl der Form $3m+1$
\[4p=aa+27bb,\]
\par\noindent\hspace*{\parindent}$q$ eine andere Primzahl der Form $3n\pm1$
\[(a+3b\sqrt{-3})^{\frac{q\mp1}{3}}\equiv A\pm B\sqrt{-3}.\]
\par\noindent\hspace*{\parindent}Nun gibt es drei Fälle
\[\begin{array}{rlll}
\text{I.}&B\equiv0\quad\;(\mathrm{mod.}\ q).&\text{Dann ist }q^{\frac{p-1}{3}}\equiv1&\;(\mathrm{mod.}\ p).\\[5pt]
\text{II.}&B\equiv A\quad\;(\mathrm{mod.}\ q).&\text{Dann ist }q^{\frac{p-1}{3}}\equiv-\tfrac12-\tfrac12\dfrac{a}{3b}&\;(\mathrm{mod.}\ p).\\[5pt]
\text{III.}&B\equiv-A\quad\;(\mathrm{mod.}\ q).&\text{Dann ist }q^{\frac{p-1}{3}}\equiv-\tfrac12+\tfrac12\dfrac{a}{3b}&\;(\mathrm{mod.}\ p).
\end{array}\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Erstes Beispiel.\qquad $\begin{array}[t]{ll}p=13,&q=5\\a=5,&b=1\end{array}$
\[(5+3\sqrt{-3})^2=-2+30\sqrt{-3},\quad B\equiv0\ \mathrm{mod.}\ 5\ \text{also Casus I}\]
\[5^4=625\equiv1.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Zweites Beispiel.\qquad $\begin{array}[t]{ll}p=19,&q=5\\a=7,&b=1\end{array}$
\[(7+3\sqrt{-3})^2=22+42\sqrt{-3},\quad B\equiv-A\ \text{also Casus III}\]
\[5^6\equiv7\quad\mathrm{mod.}\ 19,\qquad42\equiv-3+7\quad\mathrm{mod.}\ 19.\]

\Needspace{9\baselineskip}
\noindent\SourceLeaf{15}\hspace*{\parindent}Drittes Beispiel.\qquad $\begin{array}[t]{ll}p=7,&q=5\\a=1,&b=1\end{array}$
\[(1+3\sqrt{-3})^2=-26+6\sqrt{-3},\quad B\equiv+A\quad\mathrm{mod.}\ 5\quad\text{Casus II}\]
\[5^2\equiv4,\qquad24\equiv-3-1\quad\mathrm{mod.}\ 7.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Viertes Beispiel.\qquad $p=13,\qquad q=11$
\[(5+3\sqrt{-3})^4=-2696-120\sqrt{-3},\quad A\equiv-1,\quad B=120\equiv-1\]
\[11^4\equiv3,\qquad18+3\equiv-5\quad\mathrm{mod.}\ 13\quad\text{Casus II.}\]
\begin{center}Die biquadratischen Reste.\end{center}
\noindent\hspace*{\parindent}$p$ eine Primzahl von der Form $4n+1$
\[p=aa+4bb,\]
\par\noindent\hspace*{\parindent}$q$ eine Primzahl der Form $4n\pm1$
\[(a+2b\sqrt{-1})^{\frac{q\mp1}{4}}=A\pm B\sqrt{-1}.\]
\par\noindent\hspace*{\parindent}Nun gibt es vier Fälle
\[\begin{array}{rll}
\text{I.}&B\equiv0\ (\mathrm{mod.}\ q),&(\pm q)^{\frac{p-1}{4}}\equiv1\ (\mathrm{mod.}\ p).\\[4pt]
\text{II.}&A\equiv0&(\pm q)^{\frac{p-1}{4}}\equiv-1.\\[4pt]
\text{III.}&A\equiv B&(\pm q)^{\frac{p-1}{4}}\equiv-\dfrac{a}{2b}.\\[8pt]
\text{IV.}&A\equiv-B&(\pm q)^{\frac{p-1}{4}}\equiv\dfrac{a}{2b}.
\end{array}\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Erstes Beispiel.\qquad $\begin{array}[t]{ll}p=13,&q=5\\a=3,&b=1\end{array}$
\[(3+2\sqrt{-1})^1=3+2\sqrt{-1},\quad A\equiv-B\quad\text{Casus IV}\]
\[5^3\equiv8\equiv\dfrac{3}{2.b}.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Zweites Beispiel.\qquad $p=13,\qquad q=7$
\[(3+2\sqrt{-1})^2=5+12\sqrt{-1},\quad A\equiv-B\quad\text{Casus IV}\]
\[(-7)^3\equiv8\equiv\dfrac{3}{2.b}.\]

\Needspace{9\baselineskip}
\noindent\SourceLeaf{16}\hspace*{\parindent}Drittes Beispiel.\qquad $p=13,\qquad q=11$
\[(3+2\sqrt{-1})^3=-9+46\sqrt{-1},\quad A\equiv-B\quad\text{Casus IV}\]
\[(-11)^3\equiv8\equiv\dfrac{3}{2.b}.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Viertes Beispiel.\qquad $p=17,\qquad q=11$
\[(1+4\sqrt{-1})^3=-47-52\sqrt{-1},\quad-47=A,\quad+52=B\]
\[A\equiv B\quad\text{Casus III}\]
\[(-11)^4\equiv4\equiv-\tfrac14.\]
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}Es sei $p$ eine Primzahl, $n$ eine Primzahl $=3m+1$, $R$ Wurzel der Gleichung $x^3-1=0$, $r$ Wurzel der Gleichung $r^n-1=0$, $g$ Radix primitiva für mod. $n$.
\[r+Rr^g+R^2r^{g^2}+R^3r^{g^3}+\ldots+R^{n-2}r^{g^{n-2}}=P,\]
\[P^3=\tfrac12 n(M+N\sqrt{-27}),\]
\noindent wo
\[M\equiv1\ (\mathrm{mod.}\ 3),\qquad0\equiv M+3N(g^m-g^{2m})\ (\mathrm{mod.}\ n)\]
\[3k=M+2\]
\[a=\tfrac19(n+1+M)\]
\[b-c=N.\]
\[P^{pp}\equiv r^{pp}+Rr^{ppg}+\ldots\equiv P(R^{\mathrm{ind.}\,p})\]
\begingroup\footnotesize
\[\begin{array}{r@{}l|c}
&1&0\\[3pt]
\{\tfrac12 n(M+N\sqrt{-27})\}^{\frac13(pp-1)}\equiv{}&-\tfrac12+\tfrac12\sqrt{-3}\ (\mathrm{mod.}\ p)&\mathrm{ind.}\ p\equiv1\ (\mathrm{mod.}\ 3)\\[3pt]
&-\tfrac12-\tfrac12\sqrt{-3}&2
\end{array}\]
\endgroup
\[4n=(M+N\sqrt{-27})(M-N\sqrt{-27})\]
\[\dfrac{M}{3N}\equiv g^{2m}-g^m,\qquad-1\equiv g^{2m}+g^m\]
\begingroup\footnotesize
\[\begin{array}{r@{}l|c}
&1&1\\[3pt]
\left\{\dfrac{M-N\sqrt{-27}}{M+N\sqrt{-27}}\right\}^{\frac13(pp-1)}\equiv{}&-\tfrac12+\tfrac12\sqrt{-3}\ (\mathrm{mod.}\ p)&p^{\frac13(n-1)}\equiv-\tfrac12-\tfrac12\dfrac{M}{3N}\ (\mathrm{mod.}\ n)\\[5pt]
&-\tfrac12-\tfrac12\sqrt{-3}&-\tfrac12+\tfrac12\dfrac{M}{3N}
\end{array}\]
\endgroup

\SourceLeaf{17}
\[P^4\equiv PR^{\mathrm{ind.}\,2}\]
\[\tfrac12 M+\tfrac32 N(R-R^2)=\tfrac12(M+3N)+3NR\]
\[\begin{array}{r@{}l|cc}
&1&\tfrac12(M+3N)\ \text{impar}&3N\ \text{par}\\[4pt]
2^{\frac13(n-1)}\equiv{}&-\tfrac12+\tfrac12\dfrac{M}{3N}\ (\mathrm{mod.}\ n)&\text{impar}&\text{impar}\\[5pt]
&-\tfrac12-\tfrac12\dfrac{M}{3N}&\text{par}&\text{impar.}
\end{array}\]
\begin{center}Für den cubischen Rest 3.\end{center}
\[\begin{aligned}
p^3&=m(a-1)+\{m+(a-1)^2+bb+cc\}p\\
&\qquad+\{(a-1)b+bc+ac\}p^{\prime}\\
&\qquad+\{(a-1)c+ab+bc\}p^{\prime\prime}\\
&=A+Bp+Cp^{\prime}+Dp^{\prime\prime}.
\end{aligned}\]
\noindent Nun ist
\[\begin{array}{rl}1)&aa+bb+cc=ab+ac+bc+a\\2)&a+b+c=m\\3)&3k-2=M\\4)&4a=kk+3NN\\5)&4n=(3k-2)^2+27NN\\6)&4m=3kk-4k+9NN.\end{array}\]
\noindent Hieraus folgt
\[\begin{aligned}A&\equiv0\quad\;(\mathrm{mod.}\ 3)\\ B&=\tfrac13(mm-a)-a+m+1\\ C&=\tfrac13(mm-a)-b\\D&=\tfrac13(mm-a)-c\end{aligned}\]
\[\begin{aligned}\tfrac43(mm-a)&\equiv-2k^3+kk-NN\quad\;(\mathrm{mod.}\ 3)\\
&\equiv kk+k-NN\quad\;(\mathrm{mod.}\ 3)\\
&\equiv4a-4m-NN\quad\;(\mathrm{mod.}\ 3).\end{aligned}\]

\noindent\unskip\SourceLeaf{18}Also
\[\begin{aligned}B&\equiv-NN+1\equiv-(b-c)^2+1\\C&\equiv-NN+b-c\equiv-(b-c)^2+b-c\\D&\equiv-NN-(b-c)\equiv-(b-c)^2-(b-c)\end{aligned}\]
\[\begin{array}{rrrr}
b-c\equiv0&B\equiv1&C\equiv0&D\equiv0\\1&0&0&1\\2&0&1&0.
\end{array}\]
\par\noindent\hspace*{\parindent}Ist also 3 Res. $n$, so ist $N$ durch 3 theilbar.
\Needspace{10\baselineskip}
\begingroup\small
\begin{center}BEMERKUNGEN ZU DEN VORSTEHENDEN NOTIZEN ÜBER CUBISCHE UND BIQUADRATISCHE RESTE.\end{center}
\noindent\hspace*{\parindent}Die Notiz [1] ist von \textsc{Gauss} auf das Vorsatzblatt des Einbandes seines Handexemplars der Disquisitiones arithmeticae geschrieben. Die Angaben unter [2] finden sich in einem mit der Überschrift »Uraniae sacrum« versehenen Hefte, und ebenda folgen zwei Seiten später die beiden allgemeinen Sätze [3]. Die Entwicklungen unter [4] sind einigen losen Zetteln entnommen.

\textsc{Gauss} giebt zu Beginn seiner Commentatio prima über die Theorie der biquadratischen Reste an, dass er mit dem Jahre 1805 begonnen habe, die Theorie der cubischen und biquadratischen Reste zu durchforschen. Die hier unter [2] und [3] gegebenen Entwicklungen folgen in dem genannten Hefte unmittelbar auf Notizen, welche das Datum 1804 tragen. Die »Observatio venustissima« [1], welche weniger weit greifend ist, als die »Criterien« [2] und [3], kann zeitlich nicht wohl später liegen als letztere. Man wird es demnach hier mit den ältesten \textsc{Gauss}'schen Untersuchungen und damit überhaupt mit den ältesten Urkunden über die höheren Reciprocitätsgesetze zu thun haben.

Wie die Observatio so sind vermuthlich auch die Criterien Inductionsresultate. Es ist aber sehr bemerkenswerth, dass schon hier bei den Criterien die Zerlegung der quadratischen Form $aa+27bb$ in ihre beiden complexen Factoren und damit der Zahl $p$ in ihre beiden complexen Primtheiler auftritt. Es war bereits hiermit die Bahn gewonnen, auf welcher \textsc{Gauss} späterhin wenigstens das biquadratische Reciprocitätsgesetz in seine einfachste Gestalt kleidete. Bei gewissen Beweisansätzen des allgemeinen cubischen Reciprocitätssatzes (siehe die gleich folgenden Notizen), welche jedenfalls vor 1809 liegen, ist übrigens \textsc{Gauss} wenigstens am Beginn allein vom Gebrauch rationaler Zahlen ausgegangen.

Die zu Anfang von [2] unter 3) gemachte Angabe lässt sich als Specialfall aus dem ersten allgemeinen Satze unter [3] entnehmen. Letzterer liefert direct den Reciprocitätssatz in der allgemeinsten und einfachsten Gestalt, falls $p=3m+1$ und $q=3n-1$ ist. Der cubische Charakter des Primtheiler $\pi_1=\dfrac{a+3b\sqrt{-3}}{2}$ in Bezug auf $q$ ist nämlich durch
\[\left[\frac{\pi_1}{q}\right]\equiv(A-B\sqrt{-3})^{q-1}\quad\;(\mathrm{mod.}\ q)\]

\noindent\unskip\SourceLeaf{19}angegeben, ein Ausdruck, der entweder mit 1, $\rho$ oder $\rho^2$ mod. $q$ congruent ist, unter $\rho$ die Einheitswurzel
$\dfrac{-1+i\sqrt{3}}{2}$ verstanden. Da nun im Gebiete der aus $\rho$ zu bildenden ganzen complexen Zahlen die Lösungen
der Congruenz $x^{q-1}\equiv 1\;(\mathrm{mod.}\ q)$ die $(q-1)$ von 0 verschiedenen rationalen ganzen Reste mod. $q$ sind,
so kommt die von \textsc{Gauss} vermöge der Congruenzen $B\equiv 0$, $B\equiv A$, $B\equiv -A\;(\mathrm{mod.}\ q)$ vollzogene Dreitheilung darauf hinaus, dass der cubische Charakter $\left[\dfrac{\pi_1}{q}\right]$ gleich 1 bez. $\rho$, $\rho^2$ ist. Im anderen Falle $q=3n+1$
ist hier der einfachste Ausdruck des Reciprocitätssatzes deshalb noch nicht erreicht, weil die Zerlegung von
$q$ in seine Primtheiler noch nicht vollzogen ist. Die Beziehung des \textsc{Gauss}'schen Theorems zum Reciprocitätsgesetze ist die folgende:

Sind die Zerlegungen der rationalen Primzahlen $p, q$ in ihre primären Primfactoren gegeben durch:
\[ p=\pi_1.\pi_2,\qquad q=\varkappa_1.\varkappa_2,\qquad \pi_k^{\prime}=2\pi_k=a\pm 3b\sqrt{-3}, \]
so hat man zu setzen:
\[
\left.\begin{array}{l}
\left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho^{\varepsilon_1}\equiv {\pi_1^{\prime}}^{\frac{q-1}{3}}\equiv A+B\rho-B\rho^2 \\[2mm]
\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right]=\rho^{\varepsilon_2}\equiv {\pi_2^{\prime}}^{\frac{q-1}{3}}\equiv A-B\rho+B\rho^2
\end{array}\right\}(\mathrm{mod.}\ \varkappa_1).
\]

\noindent Die \textsc{Gauss}'sche Dreitheilung kommt dann mit der folgenden überein:
\[
\text{I.}\quad \varepsilon_1\equiv \varepsilon_2 (\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
\[
\text{II.}\quad \varepsilon_1\equiv \varepsilon_2+1\;(\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
\[
\text{III.}\quad \varepsilon_1\equiv \varepsilon_2-1\;(\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho^2\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
wobei in den drei letzten Gleichungen offenbar auch $\pi_k$ an Stelle von $\pi_k^{\prime}$ treten kann. Liegt nämlich z.\,B.
der Fall II vor, so folgt durch Addition und Subtraction obiger Congruenzen in Bezug auf den Modul $\varkappa_1$:
\[
2A\equiv \rho^{\varepsilon_2}(1+\rho)\equiv -\rho^{\varepsilon_2-1},\qquad 2B\equiv -\rho^{\varepsilon_2-1}\qquad\;(\mathrm{mod.}\ \varkappa_1),
\]
so dass $(A-B)$ durch $\varkappa_1$ und als rationale Zahl demnach auch durch $q$ theilbar ist. Man hat also wirklich $B\equiv A\;(\mathrm{mod.}\ q)$. Das Reciprocitätsgesetz liefert nun:
\[
\left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\pi_1}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\varkappa_1}{\pi_1}\right],
\]
\[
\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\pi_2}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\varkappa_1}{\pi_2}\right],
\]
so dass man für den Fall II weiter gewinnt:
\[
\left[\dfrac{\varkappa_1}{\pi_1}\right]=\rho\left[\dfrac{\varkappa_1}{\pi_2}\right]=\rho\left[\dfrac{\varkappa_2}{\pi_1}\right]^2,\qquad
\left[\dfrac{\varkappa_1}{\pi_1}\right].\left[\dfrac{\varkappa_2}{\pi_1}\right]=\left[\dfrac{q}{\pi_1}\right]=\rho,
\]
\[
\left[\dfrac{q}{\pi_1}\right]\equiv q^{\frac{p-1}{3}}\equiv -\tfrac12+\tfrac12\sqrt{-3}\equiv -\tfrac12-\tfrac12\dfrac{a}{3b}\qquad\;(\mathrm{mod.}\ \pi_1).
\]
Soll aber die rationale Zahl $q^{\frac{p-1}{3}}+\tfrac12+\tfrac12\dfrac{a}{3b}\equiv 0 \mathrm{mod.}\ \pi_1$ sein, so ist sie auch durch $\pi_2$ und also durch $p$
theilbar. Hiermit ist die unter II von \textsc{Gauss} angegebene Congruenz in Bezug auf den Modul $p$ gewonnen.
Ebenso erledigen sich die Fälle I und III.

\SourceLeaf{20}

Die Umkehrung der vorstehenden Entwicklung lehrt, dass man aus den \textsc{Gauss}'schen Angaben im
Falle $q=3n+1$ zunächst auf die Proportion:
\[
\left[\dfrac{\varkappa_1}{\pi_1}\right]:\left[\dfrac{\pi_1}{\varkappa_1}\right]=\left[\dfrac{\varkappa_1}{\pi_2}\right]:\left[\dfrac{\pi_2}{\varkappa_1}\right]
\]
schliessen kann. Unter nochmaliger Benutzung des in dieser Proportion ausgesprochenen Gesetzes findet man:
\[
\dfrac{\left[\dfrac{\varkappa_1}{\pi_1}\right]}{\left[\dfrac{\pi_1}{\varkappa_1}\right]}=\dfrac{\left[\dfrac{\varkappa_2}{\pi_1}\right]}{\left[\dfrac{\pi_1}{\varkappa_2}\right]}=\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]^2}{\left[\dfrac{\pi_2}{\varkappa_1}\right]^2}
\quad\text{und also}\quad
\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]}{\left[\dfrac{\pi_2}{\varkappa_1}\right]}=\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]^3}{\left[\dfrac{\pi_2}{\varkappa_1}\right]^2}.
\]
Da hieraus $\left[\dfrac{\varkappa_1}{\pi_2}\right]=\left[\dfrac{\pi_2}{\varkappa_1}\right]$ hervorgeht, so ist auch für $q=3n+1$ in \textsc{Gauss}' Angaben das allgemeine Reciprocitätsgesetz in seiner einfachsten Form implicite enthalten.

Unter [4] sind diejenigen Aufzeichnungen gesammelt, durch welche \textsc{Gauss} seine cubischen Reciprocitätstheoreme bewiesen hat. Da diese Aufzeichnungen mehreren losen Zetteln ohne Datumangabe entnommen sind, so lässt sich die Entstehungszeit der fraglichen Beweise nicht mit Sicherheit angeben. Es ist
aber wahrscheinlich, dass die Entwicklungen alsbald nach Gewinnung der »Observatio« und der »Criterien«
durchgeführt sind; sie schliessen sich nämlich im Gedankengang sehr eng an die ersten Angaben unter [2]
und übrigens an den Art. 358 der Disquisitiones arithmeticae an, und andererseits ist \textsc{Gauss} zufolge seiner
eigenen Aussage\HistoricalNote{\textsuperscript{*)}}{*)}{Siehe den Art. 33 der am 24. August 1808 der Göttinger Societät vorgelegten Abhandlung »Summatio quarumdam serierum singularium«.} jedenfalls vor Mitte des Jahres 1808 im Besitze des sechsten Beweises des quadratischen
Reciprocitätsgesetzes gewesen, welcher mit den hier gemeinten Beweisen am nächsten verwandt ist.

Dem \textsc{Gauss}'schen Beweise des cubischen Reciprocitätssatzes liegt die Kreistheilung zu Grunde. Die
einzelnen Formeln unter [4] können entweder unmittelbar aus Art. 358 der Disquisitiones arithmeticae entnommen werden, oder sie lassen sich doch mit sehr geringer Mühe aus den dortigen Entwicklungen ableiten.
Die Congruenz:
\[
P^{pp}\equiv r^{pp}+Rr^{ppg}+\ldots\equiv P(R^{\mathrm{ind.}\,p})
\]
bezieht sich auf den Modul $p$ und entspringt aus dem Umstande, dass alle von 1 verschiedenen Polynomialcoefficienten der Potenz $pp$ durch $p$ theilbar sind. Die Fallunterscheidung
\[
\left\{\dfrac{M-N\sqrt{-27}}{M+N\sqrt{-27}}\right\}^{\frac13(pp-1)}\equiv 1,\quad -\tfrac12+\tfrac12\sqrt{-3},\quad -\tfrac12-\tfrac12\sqrt{-3}\qquad\;(\mathrm{mod.}\ p)
\]
correspondirt sowohl für $p=3m-1$ wie $p=3m+1$ genau der oben unter I, II und III getroffenen
Unterscheidung $B\equiv 0\;(\mathrm{mod.}\ q)$, etc. Die Zuordnung jener drei Congruenzen zu den folgenden
\[
p^{\frac13(n-1)}\equiv 1,\quad -\tfrac12-\tfrac12\dfrac{M}{3N},\quad -\tfrac12+\tfrac12\dfrac{M}{3N}\qquad\;(\mathrm{mod.}\ n),
\]
wie sie in [4] entwickelt wird, enthält demnach bereits einen vollständigen Beweis der \textsc{Gauss}'schen Angaben
und damit implicite des allgemeinen cubischen Reciprocitätssatzes.

Die weiteren Ausführungen unter [4] betreffen die Criterien über die cubischen Reste 2 und 3.
Wegen des cubischen Restes 3 bemerke man nur, dass (unter Benutzung der in [4] gebrauchten Bezeichnung)
$p^3\equiv p, p^{\prime}$ oder $p^{\prime\prime}\;(\mathrm{mod.}\ 3)$ zutrifft, je nachdem ind.\,$3\equiv 0, 1$ oder $2\;(\mathrm{mod.}\ 3)$ stattfindet. Die Bedingung
$N\equiv 0\;(\mathrm{mod.}\ 3)$, damit 3 cubischer Rest von $n$ ist, ergiebt sich daraufhin unmittelbar aus den Schlussangaben von [4].

\SourceLeaf{21}

Die Observatio kann aus den Criterien leicht abgeleitet werden. Z.\,B. war für den cubischen Rest 3
soeben die Bedingung $N\equiv 0\;(\mathrm{mod.}\ 3)$ gewonnen und unter [2] ebenso angegeben. Sind nun $M$ und $N$
gerade, so setze man:
\[ M=2x,\qquad N=6y, \]
so dass aus $4n=M^2+27N^2$ die Darstellbarkeit von $n$ in der quadratischen Form der Determinante $-243$:
\[ n=x^2+243y^2 \]
vermöge ganzzahliger $x, y$ entspringt. Umgekehrt folgt bei der Möglichkeit einer solchen Darstellung von $n$
die Gültigkeit der Congruenz $N\equiv 0\;(\mathrm{mod.}\ 3)$. Sind $M$ und $N$ ungerade, so setze man unter richtiger Auswahl des Vorzeichens:
\[ M\pm\dfrac{N}{3}=4x,\qquad \mp\dfrac{N}{3}=y, \]
woraus man die Darstellung gewinnt:
\[ n=4x^2+2xy+61y^2. \]
Aus dieser Formel würde umgekehrt folgen $N\equiv 0\;(\mathrm{mod.}\ 3)$, so dass 3 stets und nur dann cubischer Rest
von $n$ ist, wenn $n$ durch eine der Formen $(1,0,243)$, $(4,1,61)$, darstellbar ist.

Durch Herrn R. \textsc{Dedekind}, dem ich mehrere für mich sehr förderliche Unterhaltungen über die in
Rede stehenden Gegenstände verdanke, bin ich darauf aufmerksam gemacht, dass für den Fall des cubischen
Nichtrestes 3 von $n$ \textsc{Gauss}' Angaben nicht ganz vollständig sind. Es giebt insgesammt neun Classen ursprünglicher Formen erster Art der Determinante $D=-243$, deren reducirte Formen die folgenden sind:
\[ (1,0,243),\quad (4,\pm1,61),\quad (13,\pm2,19),\quad (7,\pm3,36),\quad (9,\pm3,28). \]
Es fehlen in [1] die Formen $(13,\pm2,19)$. Das Theorem muss demnach so lauten, dass 3 stets und nur
dann cubischer Nichtrest von $n$ ist, wenn $n$ eine Darstellung in einer der Formen gestattet:
\[ n=13xx+4xy+19yy, \]
\[ n=7xx+6xy+36yy, \]
\[ n=9xx+6xy+28yy. \]
Diese Darstellungen erreicht man immer unter richtiger Fixirung des Vorzeichens durch folgende Transformationen:
\[ \text{I. Wenn } M\equiv N\equiv 1\;(\mathrm{mod.}\ 2),\quad M\pm 7N\equiv 0\;(\mathrm{mod.}\ 12), \]
\[ M=5x+7y,\qquad \pm N=x-y. \]
\[ \text{II. Wenn } M\equiv N\equiv 1\;(\mathrm{mod.}\ 2),\quad M\pm 7N\equiv 6\;(\mathrm{mod.}\ 12), \]
\[ M=x+6y,\qquad \mp N=x. \]
\[ \text{III. Wenn } M\equiv N\equiv 0\;(\mathrm{mod.}\ 2),\quad M\pm N\equiv 0\;(\mathrm{mod.}\ 3), \]
\[ M=6x+2y,\qquad \mp N=2y. \]
\par\noindent\hspace*{\parindent}Die über die Zahl 5 unter 1 gemachten Angaben folgen in ähnlicher Weise aus dem Restcriterium
$MN\equiv 0\;(\mathrm{mod.}\ 5)$.

Übrigens sei noch bemerkt, dass sich im Original der Notiz [1] eine bis 223 fortgesetzte Tabelle derjenigen Primzahlen $p=3n+1$ findet, von denen die Zahlen 2, 3, 5, 7 cubische Reste sind.

\hfill \textsc{Fricke.}

\endgroup

\clearpage\SourceLeaf{22}
\begin{center}
\bfseries ZUR THEORIE DER CUBISCHEN RESTE.
\end{center}

\begin{center}
[1.]
\end{center}

\[ p=mm+3nn \text{ eine Primzahl.} \]

\noindent\hspace*{\parindent}Man setze für irgend eine ganze durch $p$ nicht theilbare Zahl $x$
\[
\left[\dfrac{2mx}{p}\right]=\alpha,\qquad \left[\dfrac{(3n-m)x}{p}\right]=\beta,\qquad \left[\dfrac{(-3n-m)x}{p}\right]=\gamma.
\]
\noindent Hieraus wird, wie man leicht sieht,
\[
\dfrac{2mx}{p}-\alpha+\dfrac{(3n-m)x}{p}-\beta+\dfrac{(-3n-m)x}{p}-\gamma
\]
die Summe aus drei echten Brüchen, und muss daher exclusive zwischen den
Grenzen 0 und 3 liegen; da aber offenbar dieselbe Summe $=-\alpha-\beta-\gamma$, also
eine ganze Zahl ist, so kann sie keinen andern Werth als $+1$ und $+2$ haben.
Es ist also entweder
\[ \alpha+\beta+\gamma=-1\quad\text{oder}\quad \alpha+\beta+\gamma=-2. \]

\noindent Hieraus folgt ferner, dass die Grössen $\alpha, \beta, \gamma$ nicht alle drei unter einander
nach dem Modulus 3 congruent sein können; unter den Differenzen $\alpha-\beta$, $\beta-\gamma$,
$\gamma-\alpha$ wird also wenigstens Eine (und eben deswegen wenigstens noch eine,
%
\SourceLeaf{23}
weil die Summe von allen $=0$) sein, die nicht $\equiv 0$ ist. Ebenso wenig
aber können die Grössen $\alpha, \beta, \gamma$ alle unter einander
incongruent sein, weil sie sonst, gleichviel in welcher Ordnung, den Zahlen
$0, 1, 2$ congruent sein und also ihre Summe durch $3$ theilbar sein
müsste; es wird folglich unter den Differenzen $\alpha-\beta$,
$\beta-\gamma$, $\gamma-\alpha$ gewiss Eine, aber auch nur Eine sein, die
$\equiv 0$ ist. Es gibt mithin drei Fälle, die einander ausschliessen:

\[
\text{I.} \quad \text{Wenn } \beta \equiv \gamma \quad(\mathrm{mod.}\ 3)
\]
\[
\text{II.} \quad \text{Wenn } \gamma \equiv \alpha \quad(\mathrm{mod.}\ 3)
\]
\[
\text{III.} \quad \text{Wenn } \alpha \equiv \beta \quad(\mathrm{mod.}\ 3).
\]

Welcher dieser drei Fälle statthat, hängt von $x$ ab; wir werden daher nach
Maassgabe dieser drei Fälle sämmtliche durch $p$ nicht theilbare Zahlen in
drei Classen theilen, in die erste nämlich diejenigen setzen, wo der
erste; in die zweite die, wo der zweite; in die dritte die, wo der dritte
Fall stattfindet.

\textls[100]{Erstes Theorem:} Alle nach dem Modulus $p$ congruente Zahlen gehören in
Einerlei Classe.

\textls[100]{Zweites Theorem:} Gleiche, aber mit entgegengesetzten Zeichen afficirte
Zahlen gehören in Eine Classe.

Hieraus ist klar, dass man bloss die Zahlen $1, 2, 3, \ldots,
\frac{1}{2}(p-1)$ zu classificiren braucht, um sofort alle übrigen
classificiren zu können.

\textls[100]{Drittes Theorem:} Die Zahlen $(3n-m)x$, $2mx$ gehören in zwei auf einander
folgende Classen.

\textls[100]{Viertes Theorem:} Also wenn $\dfrac{2n-m}{3m} \equiv f$, also

\[
1+f+ff \equiv 0 \quad(\mathrm{mod.}\ p), \qquad 1 \equiv f^3 \quad(\mathrm{mod.}\ p),
\]
\noindent so gehören $x$ und die Reste von $fx$, $ffx$ in drei in umgekehrter
Ordnung auf einander folgende Classen.

%
\clearpage\SourceLeaf{24}
\begin{center}\textls[100]{Beispiele der Abtheilungen.}\end{center}

\begingroup\small
\[p = 7 = 4+3, \qquad 4,\quad 1,\quad -5\]
\begin{center}
}
\end{center}
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}1. Jede ganze Function $\equiv \alpha+\beta x \quad(\mathrm{mod.}\ 1+x+xx)$.

2. Zusammengesetzte und Primfunctionen nach dem Modulus $(1+x+xx)$.

3. $P \equiv Q \quad(\mathrm{mod.}\ 1+x+xx,\ R)$,
wenn $P-Q$ in die Summe zweier Vielfachen von $1+x+xx$ und $R$ zerlegbar.

4. Wenn $R \equiv R^{\prime} \quad(\mathrm{mod.}\ 1+x+xx)$, so gelten alle Congruenzen für
Modulus $1+x+xx$, $R$ auch für Modulus $1+x+xx$, $R^{\prime}$.

5. Ist dann $R^{\prime} = \alpha+\beta x$, so muss der kleinste Rest von
$(P-Q)(\alpha+\beta xx)$ mod. $(1+x+xx)$ durch $(\alpha\alpha-\alpha\beta+\beta\beta)$
theilbar sein.

6. Regel für Prim- und zusammengesetzte Functionen.

7. Es gibt in allem $\alpha\alpha-\alpha\beta+\beta\beta$ incongruente
Functionen mod. $(1+x+xx,\ \alpha+\beta x)$, die den Zahlen $1, 2, \ldots,
\alpha\alpha-\alpha\beta+\beta\beta$ congruent sind.

8. Gemeinschaftliche Theiler mod. $(1+x+xx)$.

9. Numerus $\alpha\alpha-\alpha\beta+\beta\beta$ Determinans functionum,
quae sunt $\equiv \alpha+\beta x$ (mod. $1+x+xx$).

%
\SourceLeaf{26}
10. Wenn $\xi$ eine Primfunction mod. $(1+x+xx)$ und ihr Determinant $=D$,
so ist allgemein

\[
\zeta^D \equiv \zeta \quad(\mathrm{mod.}\ 1+x+xx,\ \xi).
\]

11. Quadratische, cubische Reste Modulus $\ldots$

12. Ist $P$ cubischer Rest von $\xi$, so ist:

\[
P^{\frac{1}{3}(D-1)} \equiv 1 \quad(\mathrm{mod.}\ 1+x+xx,\ \xi).
\]

\Needspace{8\baselineskip}\begingroup\small
\begin{center}
\textbf{BEMERKUNGEN UBER DIE ENTWICKELUNGEN »ZUR THEORIE DER CUBISCHEN} 
\textbf{RESTE«.}
\end{center}
\noindent\hspace*{\parindent}\textsc{Gauss} hat hier den Versuch gemacht, seinen dritten Beweis des
quadratischen Reciprocitätsgesetzes auf die cubischen Reste zu
übertragen. Der erste Ansatz bezieht sich allein auf das Gebiet der
rationalen ganzen Zahlen und benutzt folgenden Grundgedanken:

Ist die Primzahl $p \equiv 1 \quad(\mathrm{mod.}\ 3)$, so hat die Congruenz $x^3 \equiv 1
\quad(\mathrm{mod.}\ p)$ drei verschiedene Wurzeln, unter denen eine von $1$ verschiedene
$f$ heisse. In dem System aller $p-1$ modulo $p$ incongruenten und gegen
$p$ primen ganzen Zahlen bilden dann die drei Zahlen $1, f, f^2$
gegenüber Multiplication eine Gruppe des Index $\dfrac{p-1}{3}$, für
welche wir auf irgend eine der mannigfachen möglichen Arten ein
Repräsentantensystem $S$, bestehend aus den Zahlen $\alpha_1, \alpha_2,
\ldots, \alpha_{\frac{p-1}{3}}$, ausgewählt denken. Bei diesen Zahlen ist
charakteristisch, dass die Congruenz $\alpha_i \equiv f^{\pm1}\alpha_k
\quad(\mathrm{mod.}\ p)$ für keine zwei Indices $i, k$ bestehen kann. Definirt man
übrigens die Systeme $S^{\prime}$ und $S^{\prime\prime}$ zu je $\dfrac{p-1}{3}$ Zahlen
$\beta, \gamma$ durch

\[
\beta_i \equiv f\alpha_i, \qquad \gamma_i \equiv f^2\alpha_i \quad(\mathrm{mod.}\ p),
\]
\noindent so erschöpfen die $(p-1)$ Zahlen $\alpha, \beta, \gamma$ gerade das
gesammte Restsystem\hfill\\
$1, 2, \ldots, {p-1} \quad(\mathrm{mod.}\ p)$.

Ist $a$ eine beliebige durch $p$ nicht theilbare Zahl, so ist

\[
a^{\frac{p-1}{3}} \equiv f^{\lambda} \equiv \left[\frac{a}{p}\right] \quad(\mathrm{mod.}\ p)
\]
\noindent der »cubische Charakter« von $a$ in Bezug auf $p$, und es ist hierbei
$\lambda = 0, 1$ oder $2$.

Um einen Satz über diesen cubischen Charakter zu gewinnen, bilde man die
$\dfrac{p-1}{3}$ Producte $a\alpha_1, a\alpha_2, \ldots
a\alpha_{\frac{p-1}{3}}$. Diese Zahlen bilden offenbar wieder ein
Repräsentantensystem, da aus der Congruenz $a\alpha_i \equiv
f^{\pm1}a\alpha_k$ sofort $\alpha_i \equiv f^{\pm1}\alpha_k \quad(\mathrm{mod.}\ p)$
folgen würde. Gehören nun $\mu$ unter den Zahlen $a\alpha_i$ dem System
$S^{\prime}$, $\nu$ dem System $S^{\prime\prime}$ an, so ist offenbar ihr Product mod. $p$ mit
$f^{\mu+2\nu}. \alpha_1\alpha_2\ldots\alpha_{\frac{p-1}{3}}$
congruent; man gewinnt also als Ergebniss:

\[
\left[\frac{a}{p}\right] \equiv a^{\frac{p-1}{3}} \equiv f^{\mu+2\nu} \quad(\mathrm{mod.}\ p),
\]
\noindent welches das genaue Analogon zu dem bekannten Lemma ist, das \textsc{Gauss} seinem
dritten Beweise des quadratischen Reciprocitätsgesetzes zu Grunde legte.

%
\SourceLeaf{27}
\textsc{Gauss}' eigene Auseinandersetzungen beziehen sich auf eine specielle Eintheilung der
$(p-1)$ Reste mod.\ $p$ in drei Classen $S$, $S^{\prime}$, $S^{\prime\prime}$, wobei die Darstellung von $p$ in der
Form $(mm+3nn)$ benutzt wird. Vermuthlich haben aber die mit dieser Bestimmung der Zahl $f$
verbundenen Umständlichkeiten \textsc{Gauss} davon abgehalten, auf dem hier betretenen Wege
weiterzugehen. In der That wird an dieser Stelle die Nothwendigkeit der Erweiterung des
Zahlgebietes auf die complexen ganzen Zahlen $(a+b\rho)$, wo alsdann an Stelle von $f$ die
Einheitswurzel
$\rho = \frac{-1+i\sqrt{3}}{2}$
selbst tritt, ganz besonders überzeugend.

Die fraglichen Untersuchungen sind jedenfalls in der Zeit vor 1809 ausgeführt und haben sich
wahrscheinlich unmittelbar an die genannten Entwicklungen über quadratische Reste angeschlossen,
welche im Januar 1808 der Gött. Gesellsch. d. Wiss. vorgelegt sind. Nach Notizen in einem von
\textsc{Gauss} seit Ende März 1796 während einer längeren Reihe von Jahren über seine
Untersuchungen geführten Tagebuche\HistoricalNote{\textsuperscript{*)}}{*)}{Über dieses höchst werthvolle Tagebuch sollen in
Bd.\ 9 der ges. Werke nähere Angaben gemacht werden.} ist derselbe Mitte Februar 1807
ausführlicher an die Theorie der cubischen und biquadratischen Reste herangegangen. Andererseits
aber hat sich auch der Ersatz von $f$ durch $\rho$ wahrscheinlich unmittelbar daran
angeschlossen, wie aus der Urschrift der hier vorstehend mitgetheilten Notizen hervorgeht. Man
darf demnach annehmen, dass \textsc{Gauss} bereits um die bezeichnete Zeit (1808) den so
folgenreichen Schritt der Einführung der ganzen complexen Zahlen definitiv vollzogen hat.

\textsc{Gauss} hat auch für die complexen Primzahlen $2-\rho$ und $3-\rho$ die drei Classen $S$,
$S^{\prime}$, $S^{\prime\prime}$ aufgestellt (die oben reproducirt sind) sowie gleichfalls noch für den Primtheiler
$3-2\rho$ von 19. Besonders interessant ist, dass \textsc{Gauss} diese Ueberlegungen (wie
entsprechend auch bei den biquadratischen Resten) in geometrische Gestalt kleidete. Die ganzen
complexen Zahlen $a+b\rho$ liefern Punkte der Ebene, welche ein rhombisches Punktgitter
darstellen. Die Gitterpunkte eines einzelnen Systems $S$ lassen sich dabei in einen Bereich
eingrenzen, welcher (im neueren Sinne gesprochen) als Discontinuitätsbereich einer unendlichen
Gruppe linearer Substitutionen aufgefasst werden kann. \textsc{Gauss} hat für verschiedene Fälle
Zeichnungen angefertigt; die für die Primzahl $6-\rho$ ist oben mitgetheilt. Es würde sich hier
um die Gruppe handeln:
\[
u^{\prime} = \rho^{\nu} u + (a+b\rho),
\]
wo $u$ eine complexe Variabele bedeutet, $\nu = 1, 2, 3$ zu setzen ist und $a+b\rho$ alle der
Congruenz
\[
a+b\rho \equiv 0 \quad(\mathrm{mod.}\ 6-\rho)
\]
genügende ganze Zahlen zu durchlaufen hat. Die in der \textsc{Gauss}'schen Figur angegebenen
Bereiche beziehen sich auf die durch Zusatz der Substitution $u^{\prime} = \pm u$ erweiterte Gruppe, Die
Willkür
in der Auswahl des Repräsentantensystems $S$ läuft jetzt auf die Willkür in der Auswahl der
Bereichgrenzen hinaus. Welche Absicht \textsc{Gauss} mit der von ihm gewählten Gestalt dieser
Grenzen befolgt hat, ist leider nicht angegeben.

Die am Schlusse der obigen Notizen unter [2] zusammengestellten zwölf Thesen folgen in der
Urschrift direct auf die Betrachtungen der Zahlen $a+b\rho$. Das System aller ganzen complexen
Zahlen $a+b\rho$ erscheint hier eindeutig ersetzt durch das mod.\ $(1+x+xx)$ reducirte System
aller ganzen Functionen von $x$ mit ganzen rationalen Coefficienten.
\par\nobreak\noindent\hfill\textsc{Fricke}.\par
\endgroup
%
\clearpage
\SourceLeaf{28}
\begin{center}\large [FRAGMENTE ZUR THEORIE DER AUS EINER CUBIKWURZEL ZU BILDENDEN GANZEN ALGEBRAISCHEN ZAHLEN.]\end{center}

\begin{center}[1.]\end{center}\par\noindent\hspace*{\parindent}Es sei
\[
a+b\nu+c\nu\nu = t, \qquad \nu^3 = n,
\]
\noindent so setzen wir
\[
a^3+nb^3+nnc^3-3nabc = \varphi t,
\]
\[
(bb-ac)\nu\nu+(ncc-ab)\nu+(aa-nbc) = Ft.
\]
\noindent\textls{Theorem I.}
\[
tFt = \varphi t,
\]
\[
\left.\begin{aligned}
\varphi kt &= k^3 \varphi t \\
Fkt &= kk\,Ft
\end{aligned}\right\}\ \text{wenn } k \text{ eine Zahl}
\]
\[
\varphi tu = \varphi t . \varphi u, \qquad Ftu = Ft . Fu,
\]
\[
\varphi(Ft) = (\varphi t)^2, \qquad F(Ft) = (\varphi t)\,t.
\]

Wenn die Coefficienten in $t$ keinen gemeinschaftlichen Theiler haben, hingegen die in $Ft$ den
gemeinschaftlichen Theiler $k$ und $Ft = kt^{\prime}$ gesetzt wird, so ist
\[
F(Ft) = kk\,Ft^{\prime} = t\varphi t
\]%
%
\SourceLeaf{29}\noindent also nothwendig $\varphi t$ durch $kk$ theilbar und die Coefficienten in $Ft^{\prime}$ durch
$\dfrac{\varphi t}{kk}$ theilbar.

Es sei $k$ der grösste gemeinschaftliche Theiler der Coefficienten in $Ft$ und $Ft = ku$. Es sei
$l$ der grösste gemeinschaftliche Theiler der Coefficienten in $Fu$, so ist
\[
Fu = lt, \qquad \varphi t = kkl, \qquad \varphi u = kll, \qquad tu = kl.
\]

Ferner werden die Coefficienten von $\nu\nu$ in $t$, $u$ respective Primzahlen sein zu $k$, $l$.
Man setze $au \equiv v (\mathrm{mod.}\ l)$, wo man $a$ so annehmen kann, dass der Coefficient von $\nu\nu$
in $v$ gleich 1 wird und der Zahlwerth von $v < \tfrac{1}{2} l$. Alsdann ist
\[
tv \equiv atu \equiv akl \equiv 0 (\mathrm{mod.}\ l);
\]
\noindent man macht also
\[
\frac{tv}{l} = t^{\prime},
\]
\noindent wo
\[
\varphi t^{\prime} = \frac{kk\,\varphi v}{ll}
\]
\noindent wird und der Zahlwerth $t^{\prime} < \tfrac{1}{2} t$.
\begingroup\small
\[
\begin{array}{llll}
t=1,& \varphi t = 1 & & \\
t^{\prime}=v,& \varphi t^{\prime} = A^{\prime}, & l^{\prime} = \frac{A^{\prime}}{(\mathrm{Div.}\,Ft^{\prime})^2}, &
v^{\prime} \equiv a^{\prime}\,\frac{Ft^{\prime}}{\mathrm{Div.}} (\mathrm{mod.}\ l^{\prime}), \\
t^{\prime\prime}=\frac{t^{\prime}v^{\prime}}{l^{\prime}}, & \varphi t^{\prime\prime} = A^{\prime\prime}, & l^{\prime} = \frac{A^{\prime\prime}}{(\mathrm{Div.}\,Ft^{\prime\prime})^2}, & \\
t^{\prime\prime\prime}=\frac{t^{\prime\prime}v^{\prime\prime}}{l^{\prime\prime}}, & \varphi t^{\prime\prime\prime} = A^{\prime\prime\prime}, & l^{\prime\prime\prime} = \frac{A^{\prime\prime\prime}}{(\mathrm{Div.}\,Ft^{\prime\prime\prime})^2}, &
\end{array}
\]
\endgroup
etc.

\Needspace{11\baselineskip}\begin{center}[2.]\end{center}
\[
\begin{gathered}
a^3+nb^3+nnc^3-3nabc = D, \\
n = \nu^3, \\
a+b\nu+c\nu\nu = \Delta,
\end{gathered}
\]
\[
\begin{array}{lll}
bb-ac = A, & C-\nu\nu A = (a-\nu b)\Delta, & CC-nAB = aD, \\
ncc-ab = B, & \nu A - B = (b-\nu c)\Delta, & nAA-BC = bD, \\
aa-nbc = C, & \nu B - C = (\nu\nu c - a)\Delta, & BB-AC = cD.
\end{array}
\]

%
\SourceLeaf{30}
\[
D = \Delta(\nu\nu A+\nu B+C) = aC+nbA+ncB,
\]
\[
aA+bB+cC = 0 = aB+ncA+bC.
\]
\[
nA^3-B^3 = (bA-cB)D = (b^3-nc^3)D,
\]
\[
nB^3-C^3 = (ncB-aC)D = (nnc^3-a^3)D,
\]
\[
C^3-nnA^3 = (aC-nbA)D = (a^3-nb^3)D.
\]
\[
\Delta^3-3a\Delta^2+3C\Delta-D = 0,
\]
\[
\Delta^3-3\nu b\Delta^2+3\nu\nu A\Delta-D = 0,
\]
\[
\Delta^3-3\nu\nu c\Delta^2+3\nu B\Delta-D = 0.
\]
\[
\begin{aligned}\frac{B}{A} + \frac{C}{B} + \frac{nA}{C} &= 3\nu\\ &\quad + \frac{\Delta\Delta}{ABC}
\Bigl\{a(aA-bB)+\nu b(bB-cC)+\nu\nu c(cC-aA)\Bigr\}.\end{aligned}
\]

\Needspace{8\baselineskip}\begin{center}[3.]\end{center}\par\noindent\hspace*{\parindent}Wenn eine Zahl $A$ oder ein Vielfaches derselben in der Form
\[
x^3+ny^3+nnz^3-3nxyz
\]
\noindent enthalten ist, so ist $n$ ein cubischer Rest von $A$ und der Werth des Ausdrucks
\[
\sqrt[3]{n} (\mathrm{mod.}\ A) \equiv \frac{xx-nyz}{nzz-xy} \equiv \frac{nyy-nxz}{xx-nyz} \equiv
\frac{nzz-xy}{yy-xz}.
\]

\Needspace{18\baselineskip}\begin{center}[4.]\end{center}

\[n=2,\quad D=1\]

\[
\begin{array}{ccc|ccc}
a & b & c & A & B & C \\
-1 & 1 & 0 & 1 & 1 & 1 \\
1 & -2 & 1 & 3 & 4 & 5 \\
1 & 3 & -3 & 12 & 15 & 19 \\
-7 & -2 & 6 & 46 & 58 & 73 \\
19 & -5 & -8 & 177 & 223 & 281 \\
-35 & 24 & 3 & 681 & 858 & 1081 \\
41 & -59 & 21 & 2620 & 3301 & 4159 \\
1 & 100 & -80 & 10080 & 12700 & 16001 \\
-161 & -99 & 180 & 38781 & 48861 & 61561 \\
\end{array}
\]
%
\Needspace{22\baselineskip}\SourceLeaf{31}
\[
\begin{array}{r|rrr}
n & a & b & c \\
\hline
2 & -1 & 1 & 0 \\
3 & 2 & 0 & -1 \\
4 & 1 & 1 & -1 \\
5 & 1 & -4 & 2 \\
6 & 1 & -6 & 3 \\
7 & 1 & -1 & 0 \\
8 & -2 & 0 & 1 \\
9 & -2 & 0 & 1 \\
10 & 1 & 6 & -3 \\
11 & 1 & 4 & -2 \\
12 & -107 & 33 & 6 \\
13 & 4 & 3 & -2 \\
14 & 1 & 2 & -1 \\
15 & 1 & -30 & 12 \\
16 & 1 & 50 & -20 \\
17 & 18 & -7 & 0 \\
19 & -8 & 3 & 0 \\
37 & 10 & -3 & 0 \\
\end{array}
\]

\Needspace{12\baselineskip}
\begingroup\small

\begin{center}\textbf{BEMERKUNGEN ÜBER DIE FRAGMENTE ZUR THEORIE DER AUS EINER CUBIKWURZEL
ZU BILDENDEN GANZEN ALGEBRAISCHEN ZAHLEN.}\end{center}\par\noindent\hspace*{\parindent}Die hier reproducirten Entwicklungen stammen ungefähr aus derselben Zeit wie
die voraufgehenden »Zur Theorie der cubischen Reste«. Nach einer
Tagebuchnotiz hat \textsc{Gauss} im speciellen die Untersuchung über Auflösung der
Gleichung $x^3+ny^3+nnz^3-3nxyz=1$ am 23. Dec. 1808 begonnen. Es liegt damit
ein neues Zeugniss für das so frühzeitige Auftreten ganzer algebraischer
Zahlen vor.

Im Sinne der neueren Zahlentheorie handelt es sich hier um ganze Zahlen
desjenigen reellen cubischen Körpers, der durch die reine Gleichung $x^3=n$
definirt ist. Es bedeutet $t$ eine ganze Zahl dieses Körpers, $\varphi t$ die
Norm von $t$ und $Ft$ das gleichfalls im Körper enthaltene Product der mit
$t$ conjugirten Zahlen, welche etwa $t_1$, $t_2$ heissen mögen:

\[
\varphi t = t t_1 t_2, \qquad Ft = t_1 t_2.
\]
%
\SourceLeaf{32}\noindent\hspace*{\parindent}Die unter [1] als »Theorem I« angegebenen Formeln sind hiernach leicht
ersichtlich; und es ist freilich nicht gewiss, aber sehr wahrscheinlich, dass
\textsc{Gauss} dieselben unter Benutzung der complexen Factoren $t_1$, $t_2$
aufgestellt hat.

Welche Absicht \textsc{Gauss} mit der Bildung der Zahlenreihe $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$,
.\,.\,. gehabt hat, ist nicht angegeben.

In den weiter folgenden Entwicklungen sind an Stelle von $t$, $\varphi t$,
$Ft$ die Bezeichnungen $\Delta$, $D$, $\nu\nu A+\nu B+C$ getreten. Es handelt
sich darum, die gegenseitige Beziehung der beiden Zahlen $a+b\nu+c\nu\nu$ und
$\nu\nu A+\nu B+C$ weiter zu verfolgen. Nach handschriftlichen Aufzeichnungen
\textsc{Scherings} kann man diese Formeln unmittelbar aus den Gleichungen des
»Theorems I« ablesen. Setzt man z.\,B. in

\[
F(Ft) = (\varphi t)\,t
\]

\noindent die jetzige Bedeutung von $t$, $\varphi t$ und $Ft$ ein, so folgt:

\[
F(Ft) = (BB-AC)\nu\nu + (nAA-BC)\nu + (CC-nAB)
\]
\[
(\varphi t)\,t = D(c\nu\nu+b\nu+a),
\]

\noindent sowie aus der Identität beider Ausdrücke:

\[
CC-nAB = Da, \qquad nAA-BC = Db, \qquad BB-AC = Dc.
\]

In \textsc{Gauss}' Handschrift findet sich bei der Notiz [2] noch die Angabe:

\begin{center}\textit{Correction von $\nu$ à peu près} $= -\dfrac{D^2}{9BCC},$\end{center}

\noindent sowie der unvollendete Satz:

\begin{center}\textit{Forma ternaria per subst.}\end{center}
\[
\begin{aligned}
x &= ax^{\prime}+by^{\prime}+cz^{\prime}, \\
y &= ncx^{\prime}+ay^{\prime}+bz^{\prime}, \\
z &= nbx^{\prime}+ncy^{\prime}+az^{\prime},
\end{aligned}
\]

\Needspace{9\baselineskip}\noindent welcher dahin zu deuten ist, dass die ternäre Form

\[
nnx^3+ny^3+z^3-3nxyz
\]

\noindent vermöge jener Substitution übergeht in

\[
D(nnx^{\prime3}+ny^{\prime3}+z^{\prime3}-3nx^{\prime}y^{\prime}z^{\prime}).
\]

Der Satz [3] über cubische Reste entspringt direct aus den durch die
voraufgehenden Formeln begründeten Congruenzen:

\[
nA^3-B^3 \equiv 0, \qquad nB^3-C^3 \equiv 0, \qquad C^3-nnA^3 \equiv 0 (\mathrm{mod.}\ D).
\]

Endlich liefern die beiden numerischen Tabellen am Schlusse der Fragmente,
abgesehen von der für $n=8$ angegebenen Zahl $-2+\sqrt[3]{64}$ und den beiden
für $n=7$ und $n=9$ gemachten Angaben, bei denen indess nur Schreibfehler
vorzuliegen scheinen, lauter Zahlen $a+b\nu+c\nu\nu$ von der Norm $\pm 1$,
d.\,i. lauter Einheiten. In der ersten Tabelle, derjenigen für $n=2$, ist
$1+\sqrt[3]{2}+\sqrt[3]{4}$ die Fundamentaleinheit des Körpers, deren erste
neun Potenzen sammt ihren reciproken Einheiten berechnet werden. Einer
brieflichen%
%
\SourceLeaf{33} Mittheilung von Herrn \textsc{Mehmke} danke ich die Kenntniss, dass \textsc{Gauss} auch in der
zweiten Tabelle (abgesehen von den drei genannten Fällen) für das System
derjenigen Einheiten, welche mit Hülfe ganzzahliger $a$, $b$, $c$ in der
Gestalt $a+b\nu+c\nu\nu$ darstellbar sind, jedesmal die zur
Fundamentaleinheit reciproke Einheit angegeben hat. In der Mehrzahl der
Fälle handelt es sich auch um die Fundamentaleinheit des Körpers.
Ausnahmen von dieser Regel liegen vor bei $n=16$, wo die achte Potenz der
Fundamentaleinheit angegeben ist, und bei $n=10$ und $n=19$, wo die
reciproken Fundamentaleinheiten die folgenden sind:

\[
\frac{7+\sqrt[3]{10}-2\sqrt[3]{100}}{3}, \qquad
\frac{2+2\sqrt[3]{19}-\sqrt[3]{19^2}}{3}.
\]

\par\noindent\hfill\textsc{Fricke.}\par\endgroup
%
\clearpage
\SourceLeaf{34}

\begin{center}\large BEWEIS DER IRRATIONALITÄT DER TANGENTEN RATIONALER BÖGEN IN EINER NEUEN GESTALT.\end{center}

\noindent\hspace*{\parindent}Die unendlichen Reihen

\[
P = 1-\frac{1}{2} . \frac{mm}{nn}+\frac{1}{2.4} . \frac{1}{1.3} . \frac{m^4}{n^4}-\frac{1}{2.4.6} . \frac{1}{1.3.5} . \frac{m^6}{n^6}+\text{u.\,s.\,w.}
\]
\[
\begin{aligned}
P_1 &= \frac{m}{n}-\frac{1}{2} . \frac{1}{1.3} . \frac{m^2}{n^3}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5} . \frac{m^5}{n^5}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7} . \frac{m^7}{n^7}+\text{u.\,s.\,w.}
\end{aligned}
\]
\[
\begin{aligned}
P_2 &= \frac{1}{1.3} . \frac{m^3}{n.n}-\frac{1}{2} . \frac{1}{1.3.5} . \frac{m^5}{n^4}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5.7} . \frac{m^7}{n^6}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7.9} . \frac{m^9}{n^8}+\text{u.\,s.\,w.}
\end{aligned}
\]
\[
\begin{aligned}
P_3 &= \frac{1}{1.3.5} . \frac{m^5}{n^3}-\frac{1}{2} . \frac{1}{1.3.5.7} . \frac{m^7}{n^5}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5.7.9} . \frac{m^9}{n^7}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7.9.11} . \frac{m^{11}}{n^9}+\text{u.\,s.\,w.}
\end{aligned}
\]

\noindent und allgemein, von $\theta = 1$ an,

\[
\begin{aligned}
P_\theta = {}& \frac{1}{1.3.5\ldots(2\theta-1)} . \frac{m^{2\theta-1}}{n^\theta}
-\frac{1}{2} . \frac{1}{1.3.5\ldots(2\theta+1)} . \frac{m^{2\theta+1}}{n^{\theta+2}}
\\ &\,+\frac{1}{2.4} . \frac{1}{1.3.5\ldots(2\theta+3)} . \frac{m^{2\theta+3}}{n^{\theta+4}}
-\frac{1}{2.4.6} . \frac{1}{1.3.5\ldots(2\theta+5)} . \frac{m^{2\theta+5}}{n^{\theta+6}}+\text{u.\,s.\,w.},
\end{aligned}
\]

\noindent wo $m$, $n$ zunächst beliebige gegebene positive Grössen bedeuten, sind
offenbar alle, wenn nicht vom Anfange an, doch nach hinlänglich weiter
Fortsetzung convergent, und zwar mehr als jede fallende geometrische
Progression. Es hat daher jede einen endlichen bestimmten Zahlenwerth.

Ist schon das zweite Glied von $P_\theta$ kleiner als das erste, oder auch
nur diesem gleich, so wird von selbst das dritte kleiner als das zweite, das
vierte kleiner als das dritte u.\,s.\,w. In diesem Falle, wozu nur gefordert
wird, dass $2\theta+1$ nicht kleiner ist als $\dfrac{mm}{2nn}$, wird der
Werth von $P_\theta$ jedenfalls positiv, kleiner als das erste Glied, und
grösser als die Summe der beiden ersten sein.
%
\SourceLeaf{35}

Es wird dann folglich der Werth des Bruchs $\dfrac{P_\theta}{P_{\theta+1}}$ zu klein
gefunden, wenn man im Zähler die beiden ersten Glieder, und im Nenner nur das erste in
Rechnung bringt, oder mit anderen Worten, der wahre Werth jenes Bruches ist grösser als
$(2\theta+1) . \dfrac{n}{mm}\left\{1-\dfrac{1}{2(2\theta+1)}\dfrac{mm}{nn}\right\}$ oder
$\dfrac{n}{mm}(2\theta+1)-\dfrac{1}{2n}$. 
Es folgt hieraus, dass $P_\theta, P_{\theta+1}, P_{\theta+2}$ u.\,s.\,w. eine stets
abnehmende unendliche Reihe von Grössen bilden, wenn nur $2\theta+1$ nicht kleiner ist als
$\dfrac{mm}{n}+\dfrac{mm}{2nn}$. Es ist also unmöglich, dass sämmtliche Glieder der Reihe
$P, P_1, P_2, P_3$ u.\,s.\,w. ganzen Zahlen proportional seien. Diess würde aber
nothwendig der Fall sein, wenn man annimmt, dass $m$ und $n$ ganze Zahlen sind und
zugleich die beiden ersten Glieder jener Reihe $P, P_1$ zu einander in einem rationalen
Verhältniss stehen. Man hat nemlich:

\[
\begin{aligned}
P_2 &= nP_1 - mP\\
P_3 &= 3nP_2 - mmP_1\\
P_4 &= 5nP_3 - mmP_2\\
P_5 &= 7nP_4 - mmP_3\\
&\text{u.\,s.\,w.,}
\end{aligned}
\]
\noindent allgemein, von der zweiten Formel an,

\[
P_{\theta+2} = (2\theta+1)nP_{\theta+1} - mmP_\theta.
\]

Offenbar kann man in diesen Formeln anstatt der Grössen $P, P_1, P_2$ u.\,s.\,w. auch
ihnen proportionale setzen. Wären aber von diesen die zwei ersten ganze Zahlen, so würden
auch alle folgenden ganze Zahlen sein, was, wie eben gezeigt wurde, unmöglich ist.

Es kann folglich, wenn $m, n$ ganze Zahlen bedeuten, der Werth des Bruchs
$\dfrac{P_1}{P}$, welcher nichts anderes ist als die Tangente des Bogens
$\dfrac{m}{n}$, nicht rational sein.
%
\SourceLeaf{36}

\Needspace{8\baselineskip}
\begin{center}\small
BEMERKUNGEN ZU DEM AUFSATZE »BEWEIS DER IRRATIONALITÄT DER TANGENTEN
RATIONALER BÖGEN IN EINER NEUEN GESTALT«.
\end{center}
\par\noindent\hspace*{\parindent}Der erste einwandfreie Beweis, dass $\operatorname{tg}\dfrac{m}{n}$ für ganze Zahlen
$m, n$ irrational ist, wurde von \textsc{Legendre} in der vierten Note seiner »Éléments
de géométrie« (1794) entwickelt. Die \textsc{Gauss}'schen Ausführungen weichen in den
Grundgedanken nicht von dem \textsc{Legendre}schen Beweise ab. Neu ist die Art, wie
\textsc{Gauss} direct aus den Potenzreihen der $P_\theta$ die unbegrenzte Abnahme dieser
Grössen bei wachsendem $\theta$ nachweist. Über die hier in Betracht kommenden
Untersuchungen \textsc{Lamberts} und \textsc{Legendres}, sowie namentlich über die vom
letzteren a.\,a.\,O. gegebene Darstellung hat übrigens \textsc{Gauss} eine kritische
Besprechung aufgezeichnet, die jedoch hier nicht abgedruckt ist.

Eine andere Entwicklung, welche gleichfalls nicht abgedruckt ist, leitet aus den
Recursionsformeln der $P_\theta$ angenäherte Darstellungen von $\operatorname{tg} m$
durch Quotienten ganzer rationaler Functionen von $m$ ab. \textsc{Gauss} benutzt diese
Darstellungen zur Berechnung von Näherungswerthen von $\tfrac{1}{2}\pi$.

\begin{flushright}
\textsc{Fricke}.
\end{flushright}
%
\clearpage
\SourceLeaf{37}

\begin{center}
\large [NOTIZ ÜBER AUFLÖSUNG EINES SPECIELLEN SYSTEMS
LINEARER GLEICHUNGEN.]
\end{center}

\begin{center}
Aufgabe.
\end{center}

\noindent\hspace*{\parindent}Vermittelst der fünf Gleichungen

\[
\begin{aligned}
aP + bQ + cR + dS + eT &= A,\\[3pt]
bP + cQ + dR + eS + aT &= B,\\[3pt]
cP + dQ + eR + aS + bT &= C,\\[3pt]
dP + eQ + aR + bS + cT &= D,\\[3pt]
eP + aQ + bR + cS + dT &= E,
\end{aligned}
\]

\noindent die unbekannten $P, Q, R, S, T$ aus den übrigen zu finden.

\Needspace{13\baselineskip}
\begin{center}
Auflösung.
\end{center}

\noindent\hspace*{\parindent}Man bestimme $p, q, r, s, t$ so, dass

\[
\begin{aligned}
ap + bq + cr + ds + et &= 1,\\[3pt]
bp + cq + dr + es + at &= 0,\\[3pt]
cp + dq + er + as + bt &= 0,\\[3pt]
dp + eq + ar + bs + ct &= 0,\\[3pt]
ep + aq + br + cs + dt &= 0,
\end{aligned}
\]

%
\SourceLeaf{38}

\noindent werde. Dann ist

\[
\begin{aligned}
P &= Ap + Bq + Cr + Ds + Et,\\[3pt]
Q &= Aq + Br + Cs + Dt + Ep,\\[3pt]
R &= Ar + Bs + Ct + Dp + Eq,\\[3pt]
S &= As + Bt + Cp + Dq + Er,\\[3pt]
T &= At + Bp + Cq + Dr + Es.
\end{aligned}
\]

\Needspace{19\baselineskip}Das Geforderte wird auf folgende Art geleistet. Es sei $\varepsilon$ eine Wurzel der
Gleichung $x^5=1$. Man mache

\[
\begin{aligned}
p+q+r+s+t &= \frac{1}{a+b+c+d+e},\\[3pt]
p+q\varepsilon+r\varepsilon\varepsilon+s\varepsilon^3+t\varepsilon^4
  &= \frac{1}{a+b\varepsilon^4+c\varepsilon^3+d\varepsilon\varepsilon+e\varepsilon},\\[3pt]
p+q\varepsilon\varepsilon+r\varepsilon^4+s\varepsilon+t\varepsilon^3
  &= \frac{1}{a+b\varepsilon^3+c\varepsilon+d\varepsilon^4+e\varepsilon\varepsilon},\\[3pt]
p+q\varepsilon^3+r\varepsilon+s\varepsilon^4+t\varepsilon\varepsilon
  &= \frac{1}{a+b\varepsilon\varepsilon+c\varepsilon^4+d\varepsilon+e\varepsilon^3},\\[3pt]
p+q\varepsilon^4+r\varepsilon^3+s\varepsilon\varepsilon+t\varepsilon
  &= \frac{1}{a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4},
\end{aligned}
\]

\noindent woraus $p, q, r, s, t$ leicht abgeleitet werden.

\Needspace{16\baselineskip}Man setze nemlich

\[
\begin{aligned}
&(a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4)
(a+b\varepsilon\varepsilon+c\varepsilon^4+d\varepsilon+e\varepsilon^3)\\
&\quad(a+b\varepsilon^3+c\varepsilon+d\varepsilon^4+e\varepsilon\varepsilon)
\\
&= \mathfrak{A}+\mathfrak{B}\varepsilon+\mathfrak{C}\varepsilon\varepsilon
  +\mathfrak{D}\varepsilon^3+\mathfrak{E}\varepsilon^4,
\end{aligned}
\]
\[
\begin{aligned}
\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\mathfrak{D}+\mathfrak{E} &= \mathfrak{M},\\[3pt]
a+b+c+d+e &= m,\\[3pt]
\mathfrak{A}a+\mathfrak{B}b+\mathfrak{C}c+\mathfrak{D}d+\mathfrak{E}e &= M,\\[3pt]
\frac{M-m\mathfrak{M}}{m(5M-m\mathfrak{M})} &= n.
\end{aligned}
\]

\Needspace{14\baselineskip}Dann ist

\[
\begin{aligned}
p &= \frac{4\mathfrak{A}}{5M-m\mathfrak{M}} + n,\\[3pt]
q &= \frac{4\mathfrak{B}}{5M-m\mathfrak{M}} + n,\\[3pt]
r &= \frac{4\mathfrak{C}}{5M-m\mathfrak{M}} + n,\\[3pt]
s &= \frac{4\mathfrak{D}}{5M-m\mathfrak{M}} + n,\\[3pt]
t &= \frac{4\mathfrak{E}}{5M-m\mathfrak{M}} + n.
\end{aligned}
\]

%
\clearpage
\SourceLeaf{39}

\begin{center}
\textbf{[MECHANISCHER SATZ ÜBER DIE WURZELN EINER GANZEN
FUNCTION $f(x)$ UND IHRER ABLEITUNG $f^{\prime}(x)$.]}
\end{center}

\noindent\hspace*{\parindent}Sind $\begin{array}{c}a,\,b,\,c,\,.\,.,\,m,\,n\\ a^{\prime},\,b^{\prime},\,c^{\prime},\,.\,.,\,m^{\prime}\end{array}$ die
Wurzeln der Gleichung $\begin{array}{c}f\,x=0\\ f^{\prime}\,x=0,\end{array}$ wo $f^{\prime}x=\dfrac{d\,f\,x}{d\,x}$,
und werden durch dieselben Buchstaben die entsprechenden Punkte in plano bezeichnet, so ist, wenn
man sich in $a,\,b,\,c,\,.\,.,\,m,\,n$ gleiche abstossende oder anziehende Massen denkt, die im
umgekehrten Verhältniss der Entfernung wirken, in $a^{\prime},\,b^{\prime},\,c^{\prime},\,.\,.,\,m^{\prime}$ Gleichgewicht.

\Needspace{9\baselineskip}
\begin{center}
\textbf{BEMERKUNGEN ZU DEN BEIDEN VORSTEHENDEN ALGEBRAISCHEN NOTIZEN.}
\end{center}

\noindent\hspace*{\parindent}Die erste der beiden mitgetheilten Notizen stammt wahrscheinlich aus den Jahren 1826--28. Sie
bezweckt die Auflösung eines Systems von fünf linearen Gleichungen mit besonders einfach und zwar
symmetrisch gebauter Determinante vermittelst der fünften Einheitswurzeln. Beim Beweise der
schliesslich herauskommenden Darstellungen für die fünf Grössen $p,\,q,\,r,\,s,\,t$ beachte man,
dass die Norm der complexen Zahl $a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4$
sich in der Gestalt $\frac{1}{4}(5M-m\mathfrak{M})$ darstellen lässt. 

Die zweite Notiz hat \textsc{Gauss} wahrscheinlich im Jahre 1846 aufgezeichnet. Zum Beweise
orientire man die Ebene so, dass eine der Lösungen von $f^{\prime}(x)=0$ in den Nullpunkt zu liegen kommt.
Dann ist:

\[
\begin{aligned}
\frac{1}{a}+\frac{1}{b}+\frac{1}{c}+\cdots+\frac{1}{n}&=0,\\[3pt]
\frac{a_0}{a\,a_0}+\frac{b_0}{b\,b_0}+\frac{c_0}{c\,c_0}+\cdots+\frac{n_0}{n\,n_0}&=0,
\end{aligned}
\]

\noindent wo $a_0$ zu $a$, $b_0$ zu $b$, etc. conjugirt complex sein sollen. Die mechanische Deutung der
letzten Gleichung liefert den \textsc{Gauss}’schen Satz.
\par\nobreak\hfill\textsc{Fricke.}\par

%
\clearpage
\pdfbookmark[0]{Analysis}{orig01-div-40-0}\hypertarget{orig01-div-40-0}{}\zlabel{orig01-div-40-0}\SourceLeaf{40}

\vspace*{4cm}
\begin{center}
\textbf{\Large ANALYSIS UND FUNCTIONENTHEORIE.}

\vspace{1em}
\textbf{NACHTRÄGE ZU BAND III.}
\end{center}
\clearpage
%
\SourceLeaf{41}
%
\pdfbookmark[1]{De integratione formulae differentialis}{orig01-div-42-0}\SourceLeaf{42}

\begin{center}
\textbf{NACHLASS.}
\end{center}

\begin{center}
\textbf{DE INTEGRATIONE FORMULAE DIFFERENTIALIS}\\
$(1+n\cos\varphi)^{\nu}. d\varphi.$
\end{center}

\noindent\hspace*{\parindent}\textls{Prooemium.} Maxima pars Calculi, qui Integralis vocatur, serierum evolutione et
tractatione absolvitur. Unica nimirum methodus, quam in illo praeter tentamina et
differentiatione in memoriam revocata invenies, hoc agit, ut data quantitas differentialis
in seriem expandatur terminorum, quorum singulus quilibet facile ad integrationem
perducitur. In serie finita hoc modo ad expressionem omnibus numeris absolutam
pervenitur; series infinita, licet incognitarum relationem quaesitam minus perfecte
exhibeat, modo ita procedat, ut adproximationi locus detur, id quod plurimis casibus apta
tractatione obtinebitur, ad vulgares usus sufficere et aequationi, si qua talis revera
inter variabiles propositas detur, aequipollere recte censetur. Est autem plerumque
propter terminorum seriem ingredientium prolixitatem et adparentem anomaliam arduum sane
negotium, legem istarum expressione generali circumscribere, circumscriptam
demonstratione munire; utrumque imminens erroris, irrepentis ex sola coniectura producto
calculo ad verisimilitatem elata, periculum et scientiae dignitas postulant. Exemplum
eiusmodi disquisitionis sistet dissertatiuncula proposita, quae in formulae
$d\varphi(1+n\cos\varphi)^{\nu}$, existentibus $n$ et $\nu$ numeris definitis pro lubitu
adsumtis, integratione per series absolvenda versatur. Formula haec, cuius eximius est in
Astronomia physica usus, adeo gravis Ill. \textsc{Eulero} visa fuit, ut illi integrum
Institutionum Calculi Integralis caput\HistoricalNote{*)}{*)}{Cap. VI T. I.} di%
%
\SourceLeaf{43}care nullus dubitaverit. Legem ibi, licet non summa generalitate expressam,
signis concinnioribus circumscribere, et ex genuino fonte rigida demonstratione
derivare, operae pretium mihi visum est.

Praemonenda autem ante omnia quaedam, de novo signo in exhibendis serierum
terminis generalibus utilissimo, brevibus exponam. In seriebus nimirum,
imprimis complicatioribus saepe accidit, ut aliam termini impares, aliam
pares legem sequi videantur, et tunc in binas, a se invicem seiunctas dirimi
soleant. Quod, cum non sine prolixitate fieri possit et, ut ita dicam,
unitatem expressionis, qua sola tractabilis redditur series indefinita,
tollat, nisi aliqua ratione medela adferatur, serierum usum arctis
circumscribet limitibus. Sponte autem ex methodo, qua simplicissima quae
dari potest inter terminos seriei pares et impares discrepantia, ut nimirum
alteri positivi, alteri negativi sint, in ipsum terminum generalem infertur,
generalior ista, quam nunc proponere conor, sese offerre videtur. Sit
terminus seriei alicuius generalis $m^{\text{tus}} = Q$; si illum positivum
velis existente $m$ pari, negativum $m$ impari, hoc praefixo factore
$(-1)^m$; sin contrario ordine procedere signa malis, praeposito
$(-1)^{m+1}$ exhibeo\HistoricalNote{*)}{*)}{Adsensum huic signo non recusare dignatus est, cum ipsi de illo
proponerem, Ill.\ \textsc{Kaestnerus}. Qua auctoritate fretus saepius iam in
disquisitionibus analyticis idem illud adhibui.}. Simili ratione, sit expressio generalis termini
$m^{\text{ti}}$ existente $m$ pari $= P$, existente impari $= Q$, ita, ut
$P$ aliam prorsus, quam $Q$ legem sequatur. Dico fore generatim terminum
$m^{\text{tum}}$ $\frac{1-(-1)^m}{2}Q+\frac{1-(-1)^{m+1}}{2}P$. Ex hac enim
expressione, si fuerit $m$ numerus par, ob $(-1)^m=1$, evadente
$\frac{1-(-1)^m}{2}=0$, et ob $(-1)^{m+1}=-1$, evadente
$\frac{1-(-1)^{m+1}}{2}=1$, eliditur pars prima, fitque altera uti fas est
$=P$. Sin vero $m$ fuerit impar, cum sit $(-1)^{m+1}=1$, adeoque
$\frac{1-(-1)^{m+1}}{2}=0$, et simul $(-1)^m=-1$ et inde
$\frac{1-(-1)^m}{2}=1$, evanescente parte posteriore restat prior ut
assumta fuit $=Q$. Ut unicum tantum exemplum adferam, ex quo notae utilitas
elucescat, sumam, quod infra demonstrabitur, posse potestatem indefinitam
cosinus dati cuiusdam anguli v.\,g.\ $\cos\varphi^n$ semper in seriem
secundum cosinus multiplorum eiusdem anguli expandi, ea tamen lege, ut ista,
existente $n$ pari, secundum multipla paria procedat, sitque adeo terminus
illius $r^{\text{tus}}$, misso coefficiente, $\cos 2r\varphi$; existente
autem $n$ impari secundum multipla imparia, sitque tunc terminus
eiusdem $r^{\text{tus}} = \cos(2r+1)\varphi$. Tunc expressio generalis sic
adornari potest: fore seriei in quam $\cos\varphi^n$ evol%
%
\SourceLeaf{44}vitur, terminum generalem $r^{\text{tum}} = \cos\left(2r+\frac{1-(-1)^n}{2}\right)\varphi$.
Manifesto enim existente $n$ pari contrahitur haec forma in $\cos 2r\varphi$,
existente impari abit in $\cos(2r+1)\varphi$.

In dissertatiuncula ipsa generalem hunc notandi modum nonnisi in formula
finitima (\S\,11) adhibui. Licet enim iam in disquisitionibus quibus ad
istam pervenitur cum fructu adplicari possit, abstinendum ipso censui, ne
propter addenda quaedam de transmutationibus eiusmodi signorum, si in
calculos ipsos ingrediantur, ad nimiam prolixitatem abreptus,
dissertatiunculae limites excederem. Satius mihi visum est, notarum
eiusmodi tractationem, si calculos subeant prolixos termini, quos
adficiunt, et artificia, quibus ad servandam in illis concinnitatem opus
est, singulari disquisitione complecti.

1. Formulae propositae integratio initio quidem facillime perfici posse
videtur. Potest enim quantitas data $(1+n\cos\varphi)^\nu$ secundum
theorema binomiale in seriem per successivas ipsius $\cos\varphi$
potestates integras procedentem converti. Quo facto singuli eius termini,
in $d\varphi$ ducti, et ad integrationem revocati, quaesitum exhibebunt.
Recte hoc quidem, verum hac via incedendo ad expressiones complicatissimas
deducimur; quaelibet enim quaesitae integralis particula serie continebitur
haud parum prolixa. Praestat igitur aliam sequi rationem, in eo fundatam,
quod ex Trigonometriae analyticae praeceptis quaelibet ipsius $\cos\varphi$
potestas exponentis integri positivi possit in seriem valde concinnam, per
terminos qui solummodo cosinus multiplorum ipsius $\varphi$ continent,
progredientem evolvi. Ita igitur absolvetur negotium propositum, ut primo
quidem $(1+n\cos\varphi)^\nu$ per seriem, secundum potestates ipsius
$\cos\varphi$ procedentem, exhibeatur, mox vero, ex lege generali, antea
stabilita, quilibet eius terminus in seriem novam, per cosinus multiplorum
progredientem mutetur, atque colligantur demum ex omnibus hisce seriebus
membra, qui eiusdem anguli cosinum contineant. Series nova, eaque rite
ordinata, quae, peractis hisce laboribus exsurgit, in $d\varphi$ ducta
statim ad integrationem poterit perduci.

2. Ante omnia igitur lex, qua potestas aliqua cosinus dati per angulorum
multiplorum cosinus exhibetur, scrutanda erit. Huic disquisitioni
fundamento est formula trigonometrica elementaris\HistoricalNote{*)}{*)}{\textsc{Kaestner}, Astron. Abh., Erste Sammlung, I, 10.}, esse
%
\SourceLeaf{45}
\[ \cos a \cos b = \tfrac12\cos(a-b)+\tfrac12\cos(a+b). \]

\par\noindent\hspace*{\parindent}Sumatur iam $\cos\varphi$, quae, in $\cos\varphi$ ducta, dabit
$\cos\varphi . \cos\varphi$, quod productum tum, si revera multiplicemus,
per $\cos\varphi^2$, tum si per formulam modo expositam in summam
solvamus, per $\tfrac12+\tfrac12\cos 2\varphi$ exhibebitur. Est igitur
$\cos\varphi^2 = \tfrac12+\tfrac12\cos 2\varphi$. Simili ratione ad
potestates altiores provecti, sensim formulas eruimus sequentes

\[ \cos\varphi^3 = \tfrac34\cos\varphi + \tfrac14\cos 3\varphi ; \]
\[ \cos\varphi^4 = \tfrac38 + \tfrac48\cos 2\varphi + \tfrac18\cos 4\varphi ; \]
\[ \cos\varphi^5 = \tfrac{10}{16}\cos\varphi + \tfrac{5}{16}\cos 3\varphi + \tfrac{1}{16}\cos 5\varphi ; \]
\[ \cos\varphi^6 = \tfrac{10}{32} + \tfrac{15}{32}\cos 2\varphi + \tfrac{6}{32}\cos 4\varphi + \tfrac{1}{32}\cos 6\varphi ; \]
\[ \cos\varphi^7 = \tfrac{35}{64}\cos\varphi + \tfrac{21}{64}\cos 3\varphi + \tfrac{7}{64}\cos 5\varphi + \tfrac{1}{64}\cos 7\varphi ; \]
\[ \cos\varphi^8 = \tfrac{35}{128} + \tfrac{56}{128}\cos 2\varphi + \tfrac{28}{128}\cos 4\varphi + \tfrac{8}{128}\cos 6\varphi + \tfrac{1}{128}\cos 8\varphi . \]

\par\noindent Facile ex his calculis lex generalis eruitur. In potestatibus $\cos\varphi$
paribus non nisi parium ipsius $\varphi$ multiplorum, quorum maximum dato
exponente definitur, cosinus adparent, in imparibus eadem lege multiplorum
imparium cosinus. Sed pares non eandem omnino quam impares legem sequuntur.

$\alpha$. Terminus initialis in paribus, in $\cos 0\varphi = 1$ ductus,
coefficiente gaudet, cuius denominator, ut ceterorum omnium, est ipsius 2
potestas, cuius exponens unitate exceditur ab exponente propositae
potestatis. Numerator est fere coefficiens binomialis ad potestatem
propositam pertinens, et quidem, si illos suo ordine evolutos concipias,
mediorum inter illos dimidius. Cetera membra, multiplum ipsius $\varphi$,
indicis membri duplum, in coefficiente adiecto eundem quem initiale
denominatorem, pro numeratore autem coefficientem binomialem eiusdem
potestatis, illo quem initiale gerit tot gradibus posteriorem, quot index
membri indicat, continent. Quae lex ita generatim exponi potest: fore
$\cos\varphi^{2m}$ seriem, cuius terminus initialis\HistoricalNote{*)}{*)}{Expressio legis huius \textsc{Euler}iana, ad coefficientes
binomiales non revocata, cum proposita si ipsa congruit, sed non aeque
concinna videtur.

Ceterum coefficientes binomiales a me semper more \textsc{Hindenburg}iano
notari, et serierum terminos, duce Ill.\ \textsc{Kaestnero}, semper in
initialem et sequentes distingui, vix est quod moneam.}

\[ \frac{1}{2^{2m-1}} . \frac{{}^{2m}\mathfrak{B}^{(m)}}{2}, \]
%
\par\noindent\SourceLeaf{46}%
terminus generalis $r^{\text{tus}}$

\[ = \frac{1}{2^{2m-1}}{}^{2m}\!\mathfrak{B}^{(m+r)}\! . \cos 2r\varphi. \]

$\beta$. Potestates impares eidem legi subiectae inveniuntur, nisi quod
\noindent terminus initialis in numeratore, coefficientium binomialium, ad
potestatem datam pertinentium medium posteriorem (quippe bini in exponente
impari occurrunt et medii et aequales) totum contineat. Lex seriei
generalis igitur haec erit: esse $\cos\varphi^{2m-1}$ seriem, cuius
\noindent terminus initialis

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi, \]

\noindent terminus generalis $r^{\text{tus}}$

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi. \]

3. Sumamus igitur primo loco legem propositam in indefinita aliqua
potestate impari, v.\,g.\ $(2m-1)^{\text{ta}}$ valere, adeoque esse

\[
\begin{aligned}
\cos\varphi^{2m-1} & = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\cos 3\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+2)}\cos 5\varphi + \text{etc.},
\end{aligned}
\]

\noindent obtinebitur potestas par unitate maior, utramque aequationis partem per
$\cos\varphi$ multiplicando. Quodlibet serie membrum hoc pacto productum
binorum cosinuum continet, nec difficulter ex theoremate noto in summam
binorum cosinuum solvetur. Sic fiet

\[
\begin{aligned}
\cos\varphi^{2m} & = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi . \cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\cos 3\varphi . \cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+2)}\cos 5\varphi . \cos\varphi + .\,.\,.
\end{aligned}
\]

\noindent Evadet igitur, quia

\[ \cos\varphi\cos\varphi = \tfrac12+\tfrac12\cos 2\varphi, \]

\noindent terminus initialis

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)} . \tfrac12 +
\frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\frac{\cos 2\varphi}{2}, \]

\noindent eademque lege terminus primus

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)} . \frac{\cos 2\varphi}{2} +
\frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\frac{\cos 4\varphi}{2}. \]
%
\par\noindent\SourceLeaf{47}%
\hspace*{\parindent}Initio patet ex solo termino initiali in summam soluto eventurum terminum in
$\cos 0\varphi = 1$ ductum, h.\,e. novae seriei terminum initialem; ceteri enim
termini in utraque summae ex illis provenientis parte cosinum multipli alicuius
paris ipsius $\varphi$ continent. Est igitur novae seriei terminus initialis
\[
\frac{1}{2^{2m-2}} . \frac{1}{2}\,{}^{2m-1}\mathfrak{B}^{(m)}
= \frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m)}.
\]

\par\noindent Haec vero expressio, cum sit hic coefficiens binomialis inter ceteros suae
potestatis mediorum posterior, adeoque cum altero mediorum, cui aequalis est,
addendo iunctus potestatis uno gradu altioris coefficientem eiusdem indicis
producat, sitque hac ratione
\[
{}^{2m-1}\mathfrak{B}^{(m)} .  2 = {}^{2m}\mathfrak{B}^{(m)},
\]
sic poterit exhiberi: esse terminum initialem
\[
= \frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}.
\]

\par\noindent Ad legem terminorum reliquorum generalem enodandam sumatur\hfill\mbox{}\linebreak $\cos\varphi^{2m-1} . \cos\varphi$
terminus generalis $r^{\text{tus}}$
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi . \cos\varphi.
\]
Hic, cum sit
\[
\cos(2r+1)\varphi . \cos\varphi = \tfrac{1}{2}\cos 2r\varphi + \tfrac{1}{2}\cos(2r+2)\varphi,
\]
solvetur in partes:
\[
\frac{1}{2^{2m-2}} . \frac{1}{2} . {}^{2m-1}\mathfrak{B}^{(m+r)}\cos 2r\varphi
+ \frac{1}{2^{2m-2}} . \frac{1}{2} . {}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+2)\varphi.
\]

Ex quo adparet, ex quolibet multiplo impari hac transformatione bina paria,
alterum proxime maius, alterum proxime minus dato impari enasci. Sic nonnisi
cosinus multiplorum parium in nova serie occurrunt, quorum quilibet coefficientem
ex binis seriei adsumtae coefficientibus contiguis conflatum obtinebit. Patet
enim ex transformatione in termino $r^{\text{to}}$ ipsius
\[
\cos\varphi^{2m-1} . \cos\varphi
\]
instituta, non solum huius partem primam, quae iam ante inventa fuit
\[
\frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos 2r\varphi,
\]
%
\SourceLeaf{48}
sed quoque antecedentis $(r-1)^{\text{ti}}$ posteriorem
\[
= \frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m+r-1)}\cos 2r\varphi,
\]
esse in $\cos 2r\varphi$ ductam, ex ceteris terminis vero multipla aut minora
aut maiora proficisci. Iunctis igitur terminis hisce habebitur novae seriei
pro $\cos\varphi^{2m}$ terminus generalis $r^{\text{tus}}$, qui, cum sit
\[
{}^{2m-1}\mathfrak{B}^{(m+r)} + {}^{2m-1}\mathfrak{B}^{(m+r-1)} = {}^{2m}\mathfrak{B}^{(m+r)},
\]
induet formam
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \cos 2r\varphi.
\]

\par\noindent Haec expressio legi infra pro potestatibus paribus adsumtae prorsus
consentanea est, ex quo sequitur, valituram illam pro potestati pari, simulac
impari proxime minori demonstrata fuerit.

4. Denuo igitur derivata modo pro $\cos\varphi^{2m}$ series:
\[
\cos\varphi^{2m} = \frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\cos 2\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+2)}\cos 4\varphi + .\,.\,.
\]
\[
{} + \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi + .\,.\,.
\]
in $\cos\varphi$ ducatur, ut habeatur ex una parte $\cos\varphi^{2m+1}$, ex
altera, excepto initiali, in quolibet termino binorum cosinuum productum, ut
antea in binas partes dirimendum. Dabit sic terminus primus
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\cos 2\varphi\cos\varphi
\]
partes
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\frac{1}{2}\cos\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\frac{1}{2}\cos 3\varphi.
\]

\par\noindent Pars eius prima, cum unica, quam terminus initialis praebet
\[
\frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}\cos\varphi,
\]
in summam collecta, dabit novae seriei initialem
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+1)}\cos\varphi.
\]
%
\par\noindent\SourceLeaf{49}%
\hspace*{\parindent}Terminus generalis $r^{\text{tus}}$
\[
= \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi\cos\varphi,
\]
\par\noindent in partes diremptus, dabit
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \frac{1}{2}\cos(2r-1)\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \frac{1}{2}\cos(2r+1)\varphi.
\]

\par\noindent Igitur sola multipla imparia hic occurrunt, quorum bina contigua ex quolibet
datae seriei termino generantur. Si igitur velim novae seriei terminum
$(r-1)^{\text{tum}}$, quem in $\cos(2r-1)\varphi$ ductum fore adparet, ex
evolutae seriei termino $(r-1)^{\text{to}}$ partem posteriorem
\[
= \frac{1}{2^{2m}}\,{}^{2m}\mathfrak{B}^{(m+r-1)}\cos(2r-1)\varphi,
\]
ex $r^{\text{to}}$ autem partem priorem
\[
\frac{1}{2^{2m}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos(2r-1)\varphi
\]
iungendo, obtinerem:
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+r)}\cos(2r-1)\varphi.
\]

\par\noindent Sic evadet ipsius $\cos\varphi^{2m+1}$ terminus generalis $(r-1)^{\text{tus}}$
qualis hic propositus est, aut, si malis, pro $r$ substituendo $r+1$, terminus
$r^{\text{tus}}$
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+1+r)}\cos(2r+1)\varphi.
\]

\par\noindent Atque iam adparet hanc legem, ipsius $\cos\varphi^{2m+1}$ terminum
$r^{\text{tum}}$ sistentem, cum adsumta illa pro $\cos\varphi^{2m-1}$ termino
$r^{\text{to}}$
\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi,
\]
ita congruere, ut, simulac in hac loco $m$ substituatur $m+1$, illa sponte
prodeat.

\par\noindent\hspace*{\parindent}Esse igitur legem tam pro paribus quam pro imparibus ipsius $\cos\varphi$
potestatibus generalem, hoc progressu indefinito demonstratione munito, per se
patet.

5. Quamvis ad disquisitionem propositam haud pertineat, liceat hoc loco
monere, ex lege pro cosinuum potestatibus per dati anguli multiplos exhibitis
similem pro sinuum potestatibus statim exsurgere, idque sola observatione esse
$\cos(90^{0}-\varphi) = \sin\varphi$.
%
\par\noindent\SourceLeaf{50}%
\hspace*{\parindent}Cum sit igitur $\cos\varphi^{2m-1}$ series, cuius terminus initialis
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\cos\varphi
\]
erit, substituendo $90^{0}-\varphi$ in locum ipsius $\varphi$, $\sin\varphi^{2m-1}$
terminus initialis
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\sin\varphi
\]
et generatim, eadem substitutione $\sin\varphi^{2m-1}$ terminus $r^{\text{tus}}$
\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)(90^{0}-\varphi).
\]
Est autem
\[
\begin{aligned}
\cos(2r+1)(90^{0}-\varphi) &= \cos\big((2r+1)90^{0} - (2r+1)\varphi\big)\\
&= \cos(2r+1)90^{0} . \cos(2r+1)\varphi\\&\quad + \sin(2r+1)90^{0} . \sin(2r+1)\varphi.
\end{aligned}
\]
Iam vero, cum sit
\[
\sin(2r+1)90^{0} = (-1)^r, \qquad \cos(2r+1)90^{0} = 0,
\]
fiet haec quantitas
\[
= (-1)^r\sin(2r+1)\varphi,
\]
et terminus ipsius $\sin\varphi^{2m-1}$ generalis $r^{\text{tus}}$
\[
= \frac{(-1)^r}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\sin(2r+1)\varphi.
\]

Si vero in serie $\cos\varphi^{2m}$ exhibente in locum ipsius $\varphi$
substituas $90^{0}-\varphi$, terminus initialis non afficitur, generalis
$r^{\text{tus}}$, qui est
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi,
\]
mutatur ita, ut
\[
\begin{aligned}
\cos 2r(90^{0}-\varphi) &= \cos(2r\,90^{0} - 2r\varphi)\\
&= \cos 2r\,90^{0} . \cos 2r\varphi + \sin 2r\,90^{0} . \sin 2r\varphi
\end{aligned}
\]
contineat. Est autem
\[
\sin 2r\,90^{0} = 0, \qquad \cos 2r\,90^{0} = (-1)^r,
\]
qua re mutatur ista expressio in $(-1)^r\cos 2r\varphi$, fitque ipsius
$\sin\varphi^{2m}$ terminus $r^{\text{tus}}$
\[
\frac{(-1)^r}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi.
\]
%
\par\noindent\SourceLeaf{51}%
\hspace*{\parindent}6. Nunc sine mora ad finem propositum accedere licet. Nimirum evolvatur per theorema binomiale $(1+n\cos\varphi)^{\nu}$ in seriem per potestates ipsius $\cos\varphi$ progredientem, solvatur deinde quodlibet huius seriei membrum in novam seriem secundum cosinus multiplorum anguli dati procedentem, seligantur ex his seriebus termini in eiusdem anguli cosinum ducti, hique in unum terminum cogantur. Cognita terminorum sic provenientium lege totum negotium tantum non perfectum erit. In serie fundamentali

\[
\begin{aligned}
(1+n\cos\varphi)^{\nu} & = 1 + {}^{\nu}\mathfrak{B}^{(1} n\cos\varphi + {}^{\nu}\mathfrak{B}^{(2)} n^{2}\cos\varphi^{2} \\&\quad + {}^{\nu}\mathfrak{B}^{(3)} n^{3}\cos\varphi^{3} + .\,. + {}^{\nu}\mathfrak{B}^{(q)} n^{q}\cos\varphi^{q} + .\,.
\end{aligned}
\]

\noindent omnes ipsius $\cos\varphi$ potestates ex ordine occurrunt, pares et impares. Ex paribus, si evolvantur, nonnisi cosinus multiplorum parium, ex imparibus nonnisi imparium prodeunt, quare ad has, si de cosinu multipli imparis, ad illas si de cosinu multipli paris agitur, recurrendum est.

A) Habebitur seriei quaesitae terminus initialis, si ex omnibus propositae terminis, illorum, qui evoluti a $\cos 0\varphi = 1$ ordiuntur, initialia membra ordine suo servato uniantur. Sunt vero solae potestates ipsius $\cos\varphi$ pares, quae evolutae eiusmodi membrum initiale praebeant. Quaelibet harum partem huc pertinentem praebet; $h^{\text{ta}}$ igitur pars ex seriei fundamentalis termino $2h^{\text{to}}$, qui est ${}^{\nu}\mathfrak{B}^{(2h)} n^{2h}\cos\varphi^{2h}$, proficiscitur. Est autem $\cos\varphi^{2h}$ terminus initialis, qui solus huc pertinet

\[
= \frac{1}{2^{2h-1}} \frac{{}^{2h}\mathfrak{B}^{(h)}}{2} = \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)};
\]

\noindent adeoque adiecto ipsius $\cos\varphi^{2h}$ coefficiente pars $h^{\text{ta}}$ seriei in $\cos 0\varphi = 1$ ductae

\[
\frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h}.
\]

\noindent Sic inventus est terminus generalis $h^{\text{tus}}$ seriei, quae terminum initialem eius constituit, quam $(1+n\cos\varphi)^{\nu}$ secundum cosinus angulorum multiplorum evolvendo adipiscimur. Esse terminum eius initialem $=1$ per se patet. Quod si ponamus esse

\[
(1+n\cos\varphi)^{\nu} = A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.,
\]

\noindent erit

\[
A = 1 + \frac{1}{2^{2}} {}^{2}\mathfrak{B}^{(1)}  .  {}^{\nu}\mathfrak{B}^{(2)} n^{2} + \frac{1}{2^{4}} {}^{4}\mathfrak{B}^{(2)}  .  {}^{\nu}\mathfrak{B}^{(4)} n^{4} + .\,.\,. + \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h} + .\,.\,.
\]

\noindent sive

\[
A = 1 + \frac{1}{2^{2}}  .  \frac{2}{1} \frac{\nu.\nu-1}{1.2} n^{2} + \frac{1}{2^{4}}  .  \frac{4.3}{1.2}  .  \frac{\nu.\nu-1.\nu-2.\nu-3}{1.2.3.4} n^{4} + \text{etc.}
\]
%
\par\noindent\SourceLeaf{52}%
\hspace*{\parindent}B) Quaeramus iam generatim legem coefficientis, quam cosinus multipli alicuius imparis v. g. $\cos(2q-1)\varphi$ nanciscitur. Inter terminos seriei $(1+n\cos\varphi)^{\nu}$ secundum potestates ipsius $\cos\varphi$ procedentis primus ille, qui $\cos\varphi^{2q-1}$ continet, secundum cosinus multiplorum evolutus, in termino suo $(q-1)^{\text{to}}$ multiplum requisitum continet. Est nimirum ex lege antea $(2,\beta)$ exposita, ipsius $\cos\varphi^{2q-1}$ terminus $(q-1)^{\text{tus}}$

\[
= \frac{1}{2^{2q-2}} {}^{2q-1}\mathfrak{B}^{(2q-1)} \cos(2q-1)\varphi,
\]

\noindent sive, cum sit ${}^{2q-1}\mathfrak{B}^{(2q-1)} = 1$,

\[
\frac{1}{2^{2q-2}} \cos(2q-1)\varphi..
\]

\noindent Erat autem in serie fundamentali terminus $\cos\varphi^{2q-1}$ continens ductus in ${}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}$. Quo factore adiecto habebitur pars prima coefficientis, qui ad $\cos(2q-1)\varphi$ pertinet, sive terminus initialis seriei, qua coefficiens ille exhibetur

\[
= \frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}.
\]

\noindent Iam vero quaelibet ipsius $\cos\varphi$ potestas impar, cuius exponens $2q-1$ excedit, si per cosinus multiplorum exprimatur, praebebit terminum in $\cos(2q-1)$ ductum; estque horum $h^{\text{tus}}$, qui ex $h^{\text{ta}}$ post $\cos\varphi^{2q-1}$ potestate impari, cuius igitur exponens est $2q+2h-1$, originem trahit. Sumitur autem ex quantitate

\[
{}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1} \cos\varphi^{2q+2h-1}
\]

\noindent secundum cosinus multiplorum evoluta terminus $(q-1)^{\text{tus}}$; fit autem ille (cum sit ex lege cognita, ipsius $\cos\varphi^{2q+2h-1}$ terminus $(q-1)^{\text{tus}}$

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)} \cos(2q-1)) 
\]

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1} \cos(2q-1)\varphi.
\]

\noindent Huius igitur quantitatis coefficiens est $h^{\text{tus}}$ illorum, quos ex successiva partium seriei fundamentalis evolutione adsumta $\cos(2q-1)\varphi$ sortitur. Quare si, uti fas est, in nova serie condenda istarum partium summam pro uno habeamus coefficiente, fiet ipsius $\cos(2q-1)\varphi$ coefficiens seriei aequalis, cuius terminus initialis

\[
= \frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}
\]
%
\par\noindent\SourceLeaf{53}%
et generalis $h^{\text{tus}}$

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1}.
\]

C) Eadem ratione lex coefficientis in cosinum multipli alicuius paris cadentis, v. g. in $\cos 2q\varphi$, eruitur. In solis enim potestatibus ipsius $\cos\varphi$ paribus, inde ab illa, cuius exponens est $2q$, eiusmodi multipli cosinus occurrit. Quare seriei, qua coefficiens ipsius $\cos 2q\varphi$ exprimitur, terminus initialis ex eo seriei fundamentalis membro, quo $\cos\varphi^{2q}$ continetur, i. e. ex ${}^{\nu}\mathfrak{B}^{(2q)} n^{2q}\cos\varphi^{2q}$, et quidem ex huius termino $q^{\text{to}}$ sumetur, fietque (cum sit $\cos\varphi^{2q}$ term. $q^{\text{tus}}$

\[
= \frac{1}{2^{2q-1}} {}^{2q}\mathfrak{B}^{(2q)} \cos 2q\varphi = \frac{1}{2^{2q-1}} \cos 2q\varphi) \qquad = \frac{1}{2^{2q-1}} {}^{\nu}\mathfrak{B}^{(2q)} n^{2q}.
\]

\noindent Generatim ex $h^{\text{to}}$ post hoc primum seriei fundamentalis membro pari, adeoque ex quantitate ${}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h} \cos\varphi^{2q+2h}$ proveniet coefficientis, ad $\cos 2q\varphi$ pertinentis, pars $h^{\text{ta}}$. Est autem ipsius $\cos\varphi^{2q+2h}$, si evolvatur, terminus $q^{\text{tus}}$

\[
= \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)} \cos 2q\varphi.
\]

\noindent Sic igitur provenit coefficientis, ad $\cos 2q\varphi$ pertinentis terminus post primum $h^{\text{tus}}$

\[
= \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h}.
\]

D) Perfectum revera est negotium propositum. Non solum enim seriei ex $(1+n\cos\varphi)^{\nu}$, dum pro quavis potestate series cosinuum multiplorum substituitur, rite ordinatae terminus initialis (cf. A), verum etiam pro utroque genere terminorum, qui in illa occurrere possunt, quorum alteri continent cosinum multipli alicuius imparis, $\cos(2q-1)\varphi$ (cf. B), alteri cosinum multipli alicuius paris $\cos 2q\varphi$ (conf. C), debiti coefficientis terminus initialis et generalis rite exhibitus est. Sed haec delineatio legis inventae contrahitur observatione prorsus eandem esse legem, quae in coefficientibus cosinuum parium, et quae in imparium valet. Quod sic perspicitur. Erat coefficientis ad $\cos(2q-1)\varphi$ pertinentis terminus initialis

\[
\frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1},
\]

\noindent terminus generalis $h^{\text{tus}}$

\[
\frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1}.
\]
%
\par\noindent\SourceLeaf{54}%
Sit in hac expressione $(2q-1) = r$, habebimus hac substitutione ipsius $\cos r\varphi$ (existente $r$ impari) coefficientem ita constitutum, ut sit eius terminus initialis

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r},
\]

\noindent terminus $h^{\text{tus}}$

\[
= \frac{1}{2^{r+2h-1}} {}^{r+2h}\mathfrak{B}^{(r+h)}  .  {}^{\nu}\mathfrak{B}^{(r+2h)} n^{r+2h}.
\]

\noindent Erat porro coefficientis ad $\cos 2q\varphi$ pertinentis terminus initialis

\[
\frac{1}{2^{2q-1}} {}^{\nu}\mathfrak{B}^{(2q)} n^{2q}, \qquad h^{\text{tus}} = \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h}.
\]

\noindent Sit eadem ratione $2q = r$, veniet hac substitutione pro coefficiente ipsius $\cos r\varphi$ (existente $r$ pari) expressio ita comparata, ut sit eius terminus initialis

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r},
\]

\noindent generalis $h^{\text{tus}}$

\[
= \frac{1}{2^{r+2h-1}} {}^{r+2h}\mathfrak{B}^{(r+h)}  .  {}^{\nu}\mathfrak{B}^{(r+2h)} n^{r+2h}.
\]

\noindent Identitas expressionum, quas, sive par sit sive impar assumtus $r$, pro coefficiente ipsius $\cos r\varphi$ adipiscimur, identitatem legis arguit, quam igitur, pro omnibus ipsius $(1+n\cos\varphi)^{\nu}$ terminis unam eandemque, concinnius finitima hac formula designabimus.

Est igitur quantitas nostra $(1+n\cos\varphi)^{\nu}$ seriei aequalis, quae sic procedit, ut sit

\[
A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.\,. + A^{(r)}\cos r\varphi + .\,.\,.
\]

\noindent ea coefficientium lege, ut initialis $A$ aequetur seriei, cuius terminus initialis $=1$, generalis $h^{\text{tus}}$

\[
= \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h};
\]

\noindent cuius coefficiens indefinitus $r^{\text{tus}}$ $A^{(r)}$ contineatur serie, cuius terminus initialis

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r};
\]

\noindent coefficiens termini in eadem serie $h^{\text{ti}}$

\[
= \frac{1}{2^{r+2h-1}} {}^{\nu}\mathfrak{B}^{(r+2h)}  .  {}^{r+2h}\mathfrak{B}^{(r+h)} n^{r+2h}.
\]
%
\par\noindent\SourceLeaf{55}%
\hspace*{\parindent}Sic per coefficientes binomiales brevissime exprimi posse videtur lex complicatissima.
Licet enim, evolutis, ut fieri potest, in producta his coefficientibus, factores alterius
nonnulli tollantur ab alterius factoribus, tamen expressio finitima longe prolixior fit,
ac prior fuerat. Sic enim, ut facto rei veritas comprobetur, brevissime exhibetur illa
ratione coefficientis indefiniti $r^{\text{ti}}$ terminus generalis $h^{\text{tus}}$

\[
\frac{\nu.(\nu-1).\,.\,.(\nu-(r+2h-1))}{1.2^2.3^2.\,.\,. h^2} . \frac{1}{(h+1)(h+2).\,.\,.(h+r)}\frac{1}{2^{r+2h-1}}n^{r+2h}.
\]

\textls[120]{Adnotatio.} 
Eiusmodi formulam sortietur, qui ex seriebus pro coefficientibus aliquot initialibus ab
\textsc{Eulero}\HistoricalNote{*)}{*)}{\textsc{Euler} l. c. Probl. 36.} propositis legem generalem abstrahere velit. Licet via, quam ad scrutandam
legem istam indicat Auctor Illustris, ad obtinendas series iamiam expositas minus
directa ac facilis videatur, alio tamen respectu praeclara, et minime negligenda videtur.
Omne artificium in eo consistit, ut ficta pro quantitate $(1+n\cos\varphi)^{\nu}$ serie

\[
A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.
\]

\noindent per differentiationem eruatur scala recursionis, qua istius coefficientes a se invicem
pendent. Quae, cum tantummodo tripartita sit, per binos quosvis antecedentes
coefficientem quemvis exhibet, ut igitur, modo priores bini finiti fuerint, ceteri omnes
forma finita exhiberi queant. Quae mutua coefficientium relatio, licet ex seriebus
iamiam inventis erui possit, facilius tamen artificio \textsc{Euler}iano evincitur.

\Needspace{8\baselineskip}
7. Sit, ut antea

\[
(1+n\cos\varphi)^{\nu}=A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.+A^{(h)}\cos h\varphi+.\,.\,.
\]

\noindent Sumtis ab utraque parte logarithmorum differentialibus, habebitur, remoto divisione
ipso $d\varphi$

\[
\frac{\nu n\sin\varphi}{1+n\cos\varphi}=\frac{A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+3A^{(3)}\sin3\varphi+.\,.\,.+hA^{(h)}\sin h\varphi+.\,.\,.}{A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.+A^{(h)}\cos h\varphi+.\,.\,.}
\]

$\alpha$) Sublatis multiplicando utrimque divisoribus habetur ex una parte

\[
\begin{aligned}
&\nu n\sin\varphi\bigl(A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.+A^{(h)}\cos h\varphi\\&\quad+A^{(h+1)}\cos(h+1)\varphi+A^{(h+2)}\cos(h+2)\varphi+.\,.\,.\,.\bigr).
\end{aligned}
\]
%
\par\noindent\SourceLeaf{56}%
Quae series, ducta in factorem praefixum, ex formula nota, esse

\[
\sin\varphi\cos\lambda\varphi=\frac{1}{2}\sin(\lambda+1)\varphi-\frac{1}{2}\sin(\lambda-1)\varphi,
\]

\noindent solvetur in terminos, secundum sinus multiplorum procedentes. Quodlibet membrum
praeter initiale et primum in bina sic dirimitur, quorum alterum multiplum proxime
minus, alterum vero multiplum proxime maius, quam illud, cuius cosinum continet, quod
dirimitur, sortietur. Sic v. g. membrum

\[
\nu n . \sin\varphi\,A^{(2)}\cos2\varphi
\]

\noindent praebet

\[
-\nu\frac{nA^{(2)}}{2}\sin\varphi+\nu\frac{nA^{(2)}}{2}\sin3\varphi;
\]

\noindent quorum primum, adiectum illi, quod ex initiali gignitur $\nu nA\sin\varphi$, praebet seriei
evolutae terminum initialem

\[
=\left(\nu nA-\nu\frac{nA^{(2)}}{2}\right)\sin\varphi.
\]

Generatim si quaeram coefficientem, quem in serie evoluta nanciscitur $\sin(h+1)\varphi$;
soli sunt in data termini $\nu nA^{(h)}\sin\varphi\cos h\varphi$ (eiusque evoluti pars prior

\[
+\nu\frac{nA^{(h)}}{2}\sin(h+1)\varphi)
\]

\noindent ac $\nu n.A^{(h+2)}\sin\varphi\cos(h+2)\varphi$ (huius vero evoluti pars posterior

\[
-\nu\frac{nA^{(h+2)}}{2}\sin(h+1)\varphi),
\]

\noindent ex quibus membra, requisitum continentia ipsius $\varphi$ multiplum, oriri queant, estque
adeo in hac serie ipsius $\sin(h+1)\varphi$ coefficiens completus

\[
=\nu\frac{n.A^{(h)}}{2}-\nu\frac{nA^{(h+2)}}{2}.
\]

\Needspace{8\baselineskip}
$\beta$) Ex altera vero parte habebitur

\[
(1+n\cos\varphi)\left(A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.+hA^{(h)}\sin h\varphi+.\,.\,.\,.\,.\right)
\]

\noindent ex qua forma, si explicetur, duplex series originem trahit. Altera est

\[
A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.\,.+(h+1)A^{(h+1)}\sin(h+1)\varphi+.\,.\,.\,.
\]

\noindent nullo negotio prodiens.
%
\par\noindent\SourceLeaf{57}%
\hspace*{\parindent}Altera vero

\[
\begin{aligned}
&n\cos\varphi\bigl(A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.\\&\quad+hA^{(h)}\sin h\varphi+(h+1)A^{(h+1)}\sin(h+1)\varphi+.\,.\,.\bigr),
\end{aligned}
\]

\noindent ut cum priore in unam summam conflari possit, cum in singulis terminis productum ex
$\cos\varphi$ in sinum multipli alicuius ipsius $\varphi$ contineat, ex nota formula

\[
\cos\varphi\sin\lambda\varphi=\frac{1}{2}\sin(\lambda+1)\varphi+\frac{1}{2}\sin(\lambda-1)\varphi,
\]

\noindent mutationem subeat necesse est. Sic in ista membrum, quo $\sin\varphi$ contineatur, ex
termino

\[
n\cos\varphi.2A^{(2)}\sin2\varphi
\]

\noindent procedens, fit $n.A^{(2)}\sin\varphi$. Si generatim ex illa quaesiveris membra, quibus
$\sin(h+1)\varphi$ contineatur, sumendus terminus

\[
hA^{(h)}\sin h\varphi.n\cos\varphi
\]

\noindent (eiusque pars prior

\[
\frac{nhA^{(h)}}{2}\sin(h+1)\varphi)
\]

\noindent cum termino

\[
(h+2)A^{(h+2)}\sin(h+2)\varphi.n\cos\varphi
\]

\noindent (ex hoc autem evoluto pars posterior

\[
\frac{n(h+2)A^{(h+2)}}{2}\sin(h+1)\varphi);
\]

\noindent quo facto evadit ipsius $\sin(h+1)\varphi$ in serie quaesita coefficiens

\[
\frac{nhA^{(h)}}{2}+\frac{n(h+2)A^{(h+2)}}{2}.
\]

$\gamma$) Iam vero, cum series ab una parte ($\alpha$) aequalis sit seriebus ab altera positis
($\beta$), coefficientes homologi, i. e. hoc loco in eiusdem anguli sinum ducti aequales
sint oportet. Sic est ex una parte ipsius $\sin\varphi$ coefficiens

\[
=\nu nA-\nu\frac{nA^{(2)}}{2}
\]

\noindent ex altera autem $A^{(1)}+nA^{(2)}$. Quibus aequatis habebitur:

\[
\nu nA-\nu\frac{nA^{(2)}}{2}=A^{(1)}+nA^{(2)},\qquad\mbox{unde}\qquad A^{(2)}=\frac{2(\nu nA-A^{(1)})}{(\nu+2)n}.
\]

%
\SourceLeaf{58}
\noindent Generalibus via etiam hic iam strata est. Si enim ab utraque parte, quae in
$\sin(h+1)\varphi$ ducta reperiuntur, aequalia, uti fas est, ponantur, eveniet:

\[
\frac{\nu nA^{(h)}}{2}-\frac{\nu nA^{(h+2)}}{2}=(h+1)A^{(h+1)}+\frac{nhA^{(h)}}{2}+\frac{n(h+2)A^{(h+2)}}{2}.
\]

\noindent Soluta aequatione habebitur

\[
A^{(h+2)}=\frac{n(\nu-h)A^{(h)}-2(h+1)A^{(h+1)}}{n(\nu+h+2)},
\]

\noindent qua formula generali, excepto, quod veniret pro $h=0$, $A^{(2)}$, antea iam singulari
disquisitione inventa, continetur lex cuiuslibet coefficientis in serie nostra fictitia,
quatenus nimirum ille per binos antecedentes facili eruitur calculo. Sic, ut exemplum
adsit

\[
A^{(2)}=\frac{2(\nu nA-A^{(1)})}{n(\nu+2)};\qquad A^{(3)}=\frac{n(\nu-1)A^{(1)}-4A^{(2)}}{n(\nu+3)};
\]

\[
A^{(4)}=\frac{n(\nu-2)A^{(2)}-6A^{(3)}}{n(\nu+4)};\quad\mbox{etc.}
\]

$\delta$) Fieri autem potest, existente $\nu$ numero aliquo negativo, ut coefficiens
aliquis, evanescente denominatore, non definiatur; tunc ad series infinitas ante
exhibitas recurrendum est. Idem hoc fieri oportet in coefficientibus binis prioribus $A$
et $A^{(1)}$, quos ut cognitos scala recursionis iamiam supponit. Potest vero singulari
artificio $A^{(1)}$ per $A$ exhiberi. Erat enim

\[
A=1+.\,.\,.\,.+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}n^{2h}+.\,.\,.,
\]

\[
A^{(1)}={}^{\nu}\mathfrak{B}^{(1)}n+.\,.\,.+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h+1)}.{}^{2h+1}\mathfrak{B}^{(h+1)}n^{2h+1}+.\,.\,..
\]

\noindent Est, si sumamus $2nA+A^{(1)}$, huius seriei terminus initialis

\[
=({}^{\nu}\mathfrak{B}^{(1)}+2)n=(\nu+2)n,
\]

\noindent generalis $h^{\text{tus}}$

\[
2n . \frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}n^{2h}+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h+1)}.{}^{2h+1}\mathfrak{B}^{(h+1)}n^{2h+1},
\]

\noindent qui, cum sit

\[
{}^{\nu}\mathfrak{B}^{(2h+1)}={}^{\nu}\mathfrak{B}^{(2h)} . \frac{\nu-2h}{2h+1}\qquad\mbox{et}\qquad {}^{2h+1}\mathfrak{B}^{(h+1)}={}^{2h}\mathfrak{B}^{(h)} . \frac{2h+1}{h+1},
\]

\noindent sic contrahitur

\[
\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}\left(2+\frac{\nu-2h}{2h+1} . \frac{2h+1}{h+1}\right)n^{2h+1}
\]

%
\par\noindent\SourceLeaf{59}%
sive brevius
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{\nu+2}{h+1}\,n^{2h+1}.
\]
Sumatur porro, posita $n$ variabili, $\int An\,\mathrm{d}n$, cuius terminus initialis $=\frac{1}{2}nn$, terminus generalis $h^{\text{tus}}$
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{1}{2h+2}\,n^{2h+2}.
\]
Quae nova series, si per
\[
\frac{2(\nu+2)}{n}
\]
multiplicetur, dabit initialem $=(\nu+2)n$, generalem $h^{\text{tum}}$
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{\nu+2}{h+1}\,n^{2h+1}.
\]
Consentientibus igitur ab utraque parte terminis, fit
\[
2n .  A + A^{(1)} = \frac{2 . (\nu+2)}{n}\int An\,\mathrm{d}n,
\]
sumto sine addita constante integrali. Fluit inde, esse
\[
A^{(1)} = \frac{2 . (\nu+2)}{n}\int An\,\mathrm{d}n - 2n .  A.
\]
\noindent\hspace*{\parindent}Hac igitur formula $A^{(1)}$ ad inventam $A$ reducitur, atque haec sola restat ex genesi seriei ipsius, ut antea factum est, derivanda.

8. Confectis quae in problemate generalissime proposito sperari poterant, superest, ut ad casus speciales animum advertamus; in illis enim contrahere formulas universales nonnunquam licet. Cuius rei exemplum praebet casus, quo est $\nu$ numerus integer positivus. Tunc enim quaelibet serierum, antea ad coefficientes ipsius $(1+n\cos\varphi)^{\nu}$ exprimendos inventarum, cum coefficientes binomiales ad exponentem $\nu$ pertinentes, suo ordine quilibet, contineant, abrumpatur necesse est, et finita evadit pro quavis expressio. Simili ratione eo casu, quo $\nu$ est numerus integer negativus, ad expressiones finitas singulorum coefficientium pervenire licet. Cum ad hunc casum formulae usus plurimum revocetur, e re erit in illo enucleando paulum morari. Artificium, quo in hac disquisitione opus est, duabus absolvitur partibus; prima, ut pro coefficientibus, existente $\nu=-1$, eruantur expressiones finitae; altera, ut via monstretur, qua, concessis ipsius $(1+n\cos\varphi)^{\nu}$ coefficientibus, potestatis uno gradu inferioris
%
\SourceLeaf{60}
$(1+n\cos\varphi)^{\nu-1}$ coefficientes derivari queant. Sic enim ab ipsa $(1+n\cos\varphi)^{-1}$ transire licebit ad potestates negativas altiores, vitatis seriebus pro singulo coefficiente infinitis.

$\alpha$) Ad scrutandam, cui subiecta est, posito $\nu=-1$, coefficiens initialis $A$, legem, in expressione indefinita termini eiusdem $h^{\text{ti}}$ ponamus $\nu=-1$, provenietque, ob
\[
{}^{-1}\mathfrak{B}^{(2h)} = 1, \qquad \text{ille} \qquad = \frac{1}{2^{2h}}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h}.
\]
Est autem
\[
\frac{1}{2^{2h}}\,{}^{2h}\mathfrak{B}^{(h)} = \frac{1}{2^{2h}}\,\frac{2h.(2h-1).\,.\,.\,.(h+1)}{1.2.\,.\,.\,. h}
\]
\[
= \frac{1}{2^{2h}} . \frac{2h.(2h-1).\,.\,.\,. 1}{1.2.\,.\,.\,.\,. h} . \frac{1}{h.(h-1).\,.\,. 1}
\]
\[
= \frac{1}{2^{2h}}\,\frac{(2h-1)(2h-3).\,.\,.\,. 1}{1.2.\,.\,. h} . \frac{2h.(2h-2).\,.\,. 2}{h.(h-1).\,.\,.\,.\,. 1}
\]
\[
= \frac{1}{2^{h}} . \frac{(2h-1)(2h-3).\,.\,. 1}{1.2.\,.\,.\,. h},
\]
fitque his transformationibus terminus ille $h^{\text{tus}}$
\[
= \frac{1}{2^{h}}\,\frac{(2h-1).(2h-3).\,.\,. 1}{1.2.\,.\,.\,. h} .  n^{2h}.
\]
Quare, cum haec expressio sit manifesto quantitatis $(1-nn)^{-\frac{1}{2}}$, in seriem evolutae, terminus $h^{\text{tus}}$, sequitur, fore ipsam $A$, casu quo $\nu=-1$,
\[
= (1-nn)^{-\frac{1}{2}}
\]
\par\noindent\hspace*{\parindent}$\beta$) Coefficiens post initialem primus $A^{(1)}$ definitur relatione ante demonstrata (7, $\delta$)
\[
A^{(1)} = \frac{2.(\nu+2)}{n}\int An\,\mathrm{d}n - 2n.A,
\]
quae hic, ob $\nu=-1$, mutatur in
\[
A^{(1)} = \frac{2}{n}\int An\,\mathrm{d}n - 2nA = \frac{2}{n}\int(1-nn)^{-\frac{1}{2}}n\,\mathrm{d}n - 2n(1-nn)^{-\frac{1}{2}}.
\]
Peracta integratione (sic instituenda, ut cum $n$ et integrale evanescat) habebitur
\[
A^{(1)} = -\frac{2}{n}(1-nn)^{\frac{1}{2}} + \frac{2}{n} - 2n(1-nn)^{-\frac{1}{2}},
\]
sive brevius
\[
A^{(1)} = \frac{2}{n}\bigl(1-(1-nn)^{-\frac{1}{2}}\bigr).
\]

%
\SourceLeaf{61}
$\gamma$) His praecognitis facile coefficientium reliquorum expressiones finitae per scalam recursionis ante erutam deducuntur. Erat illa
\[
A^{(h+2)} = \frac{n(\nu-h)A^{(h)} - 2(h+1)A^{(h+1)}}{n(\nu+h+2)}
\]
adeoque h.\,l.\ ob $\nu=-1$
\[
A^{(h+2)} = \frac{-n(h+1)A^{(h)} - 2(h+1)A^{(h+1)}}{n(h+1)}
\]
sive
\[
A^{(h+2)} = -\Bigl(A^{(h)} + \frac{2}{n}A^{(h+1)}\Bigr).
\]
Si per hanc scalam calculos instituas, occurret lex simplicissima\HistoricalNote{*)}{*)}{Falsa est, vitio forsan typothetae, legis huius apud \textsc{Eulerum} l. c. \S\,275 expressio.}, fore
\[
A^{(h)} = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h}.
\]
Ut illa demonstratione firmetur, sumamus valere ipsam pro coefficientibus usque ad $h^{\text{tum}}$, eritque per scalam recursionis
\[
\begin{aligned}
A^{(h+1)} & = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\\&\quad + (-1)^{h+1}\,\frac{2}{n}\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h}
\end{aligned}
\]
sive, separato factore communi
\[
(-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\left\{1-\frac{2}{n}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)\right\}.
\]
Est factor, uncinis inclusus
\[
\begin{aligned}
&= \frac{nn-2+2\BareRoot{(1-nn)}}{nn}\\&= -\frac{(1-nn)-2\BareRoot{(1-nn)}+1}{nn}\\&= -\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{2},
\end{aligned}
\]
quo adiecto habebitur
\[
\begin{aligned}
A^{(h+1)} & = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\\&\quad .  -\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{2}\\&= (-1)^{h+1} . \frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h+1},
\end{aligned}
\]
unde legis universalitas perspicitur.

%
\SourceLeaf{62}
Pars prima negotii propositi confecta est, circumscriptis formula finita ipsius $(1+n\cos\varphi)^{-1}$ coefficientibus. Restat altera, ut videamus, qua ratione a potestatis alicuius coefficientibus datis transire liceat ad quaesitos potestatis proxime inferioris.

$\delta$) Facillime hoc negotium ita perficitur, ut in expressionibus, quibus tum coefficiens seriei indefinitae pro $(1+n\cos\varphi)^{\nu}$ initialis, tum generalis exhibentur, in locum ipsius $\nu$ substituatur $\nu-1$, et tunc eliciatur resultantium cum anterioribus relatio.

I. Erat (6) ipsius coefficientis initialis $A$, in seriem evoluti, terminus initialis $1$, qui igitur substitutione non adficitur. Erat generalis $h^{\text{tus}}$
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,n^{2h},
\]
qui, substituendo $\nu-1$ loco $\nu$, mutatur in:
\[
\frac{1}{2^{2h}}\,{}^{\nu-1}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,n^{2h}.
\]
Manifesto igitur nascetur ex priore posterior, si in
\[
\frac{\nu-2h}{\nu} = 1-\frac{2h}{\nu}
\]
ducatur ille; adeoque, cum idem sit, terminum generalem ipsius $A$ $h^{\text{tum}}$ in $\frac{2h}{\nu}$ ducere, ac eundem, secundum $n$ differentiatum, per $\nu\,\mathrm{d}n$ dividere et per $n$ multiplicare, habebimus, si vocetur $B$ ipsius $(1+n\cos\varphi)^{\nu-1}$ terminus initialis, generatim
\[
B = A - \frac{n\,{}^{*}\!\mathrm{d}A}{\nu\,\mathrm{d}n}.
\]
\par\noindent\hspace*{\parindent}II. Erat coefficientis indefiniti ad $(1+n\cos\varphi)^{\nu}$ pertinentis $A^{(r)}$ terminus initialis
\[
\frac{1}{2^{r-1}}\,{}^{\nu}\mathfrak{B}^{(r)}\,n^{r},
\]
fit itaque, si vocetur $B^{(r)}$ qui, ad $(1+n\cos\varphi)^{\nu-1}$ pertinens, elicitur substituendo in istum $\nu-1$ loco $\nu$, huius terminus initialis
\[
\frac{1}{2^{r-1}}\,{}^{\nu-1}\mathfrak{B}^{(r)}\,n^{r}.
\]
Hic vero, cum obtineatur illum per $\frac{\nu-r}{\nu}$ multiplicando sive, quod idem est,
%
\SourceLeaf{63}
per $\left(1-\dfrac{r}{\nu}\right)$, et multiplicatio per $\dfrac{r}{\nu}$ ita confici possit, ut
ille, secundum $n$ differentiatus, denuo in $n$ ducatur et per $\nu\,\mathrm{d}n$ dividatur,
relationem sequentem praebet: esse $B^{(r)}$ term. init.
\[
= A^{(r)}\text{ term. init.} - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}\text{ term. init.}}{\nu\,\mathrm{d}n}.
\]
Prorsus eadem est relatio, quae in terminis generalibus obtinet. Est nimirum ipsius
$A^{(r)}$ terminus $h^{\mathrm{tus}}$
\[
= \frac{1}{2^{r+2h-1}}\,{}^{r+2h}\mathfrak{B}^{(r+h)} . {}^{\nu}\mathfrak{B}^{(r+2h)}\,n^{r+2h}.
\]
Fit igitur, mutato $\nu$ in $\nu-1$, ipsius $B^{(r)}$ terminus $h^{\mathrm{tus}}$
\[
= \frac{1}{2^{r+2h-1}}\,{}^{r+2h}\mathfrak{B}^{(r+h)} . {}^{\nu-1}\mathfrak{B}^{(r+2h)}\,n^{r+2h},
\]
qui solo factore
\[
\frac{\nu-(r+2h)}{\nu} = 1 - \frac{r+2h}{\nu}
\]
ad priorem expressionem adiecto, ex ista sponte procedit. Cum autem idem sit, ipsius
$A^{(r)}$ terminum $h^{\mathrm{tum}}$ per $\dfrac{r+2h}{\nu}$ multiplicare, ac eundem, secundum
$n$ differentiatum, per $\nu\,\mathrm{d}n$ dividere et in $n$ denuo ducere, habebimus
\[
B^{(r)}\text{ term. }h = A^{(r)}\text{ term. }h - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}\text{ term. }h}{\nu\,\mathrm{d}n},
\]
quae relatio, cum pro omnibus sine discrimine membris obtineat, praebet aequationem
\[
B^{(r)} = A^{(r)} - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}}{\nu\,\mathrm{d}n}.
\]
\par\noindent\hspace*{\parindent}$\varepsilon$) Per hanc igitur scalam relationis $(1+n\cos\varphi)^{\nu-1}$ ad $(1+n\cos\varphi)^{\nu}$
ita reducitur, ut ex istius coefficientibus, qui in hanc expressionem cadant, differentiatione
facillime eliciantur. Licet adeo, cum ipsius $(1+n\cos\varphi)^{-1}$ coefficientes formulis
finitis circumscripti in potestate sint, ad exponentes negativos maiores sensim adscendere,
eoque omnino potestates negativas easque integras coefficientibus finitis exhibere.

Non tamen series infinitae, pro coefficientibus hisce ante inventae, inutiles sunt. Est iis
locus, simulac $\nu$ fuerit numerus fractus, quo casu, ex \textsc{Euleri} iudicio, in his
speculationibus gravissimo, formulae finitae nulla ratione sperari
%
\SourceLeaf{64}
possunt. Tunc igitur necessarium est, ut sit $n$ numerus fractus, isque verus, sin minus
series omnes, cum divergant, usu prorsus destituuntur.

9. Hucusque, in sola evolutione seriei $(1+n\cos\varphi)^{\nu}$ morati, integrationem formulae
propositae $\mathrm{d}\varphi\,(1+n\cos\varphi)^{\nu}$ negleximus. Illa autem, inventa serie ipsa,
nullo absolvitur negotio. Si enim fuerit:
\[
(1+n\cos\varphi)^{\nu} = A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.\,. + A^{(r)}\cos r\varphi + .\,.\,.\,.
\]
fiet
\[
\int \mathrm{d}\varphi\,(1+n\cos\varphi)^{\nu} = A\varphi + A^{(1)}\sin\varphi + \tfrac{1}{2}A^{(2)}\sin 2\varphi + .\,.\,. + \frac{1}{r}A^{(r)}\sin r\varphi + .\,.\,.\,.,
\]
cuius seriei coefficientes ex praecedentibus noti sunt.

10. Subiunxit in fine Cap. VI \textsc{Eulerus} integrationem formulae
\[
\mathrm{d}\varphi\,\log(1+n\cos\varphi),
\]
quam ut priorem ita perficit, ut peculiari artificio $\log(1+n\cos\varphi)$ in seriem secundum
cosinus angulorum multiplorum evolvat, antequam integrationem ipsam adgrediatur. Revera autem
haec series, ut casus specialis, iam in illa continetur, quam pro $(1+n\cos\varphi)^{\nu}$
invenimus. Opus est in hoc negotio nota propositione: esse
\[
\log(1+x) = \frac{(1+x)^{0}-1}{0},
\]
cui consentienter
\[
\log(1+n\cos\varphi) = \frac{(1+n\cos\varphi)^{0}-1}{0}.
\]
\par\noindent\hspace*{\parindent}In expressione igitur generali pro $(1+n\cos\varphi)^{\nu}$ coefficiens initialis unitate
mulctetur, dein in illo et ceteris omnibus ponatur $\nu=0$, et dividatur quivis per ipsam $0$.

$\alpha$) Est ipsius $A$, coefficientis initialis ad seriem $(1+n\cos\varphi)^{\nu}$ pertinentis, et
termino suo initiali, qui est $=1$, iamiam mulctati, generalis $h^{\mathrm{tus}}$
\[
= \frac{1}{2^{2h}} . {}^{2h}\mathfrak{B}^{(h)} . {}^{\nu}\mathfrak{B}^{(2h)}\,n^{2h}.
\]
Quodsi in illo ponatur $\nu=0$, fiet
\[
\frac{1}{2^{2h}} . \frac{0.(-1).(-2).\,.(-2h+1)}{1.2.\,.\,.\,. 2h} . {}^{2h}\mathfrak{B}^{(h)}\,n^{2h},
\]

%
\par\noindent\SourceLeaf{65}%
quo per $0$ diviso restat
\[
\frac{1}{2^{2h}}(-1)^{2h-1}\frac{1.2.\,.\,.\,.(2h-1)}{1.2.\,.\,.\,. 2h}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h} = (-1)^{2h-1}\frac{1}{2^{2h}} . \frac{1}{2h}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h}
\]
\[
= \frac{1}{2^{2h}}(-1)^{2h-1} . \frac{(2h-1)(2h-2).\,.\,.(h+1)}{1.2.\,.\,. h}\,n^{2h}
\]
\[
= \frac{1}{2^{h}}(-1)^{2h-1}\frac{1.3.5.\,.\,.(2h-1)}{1.2.3.\,.\,.\,. h.}\,\frac{n^{2h}}{2h}
\]
sive cum $(-1)^{2h-1}$, quidquid fuerit $h$, sit negativum
\[
= -\frac{1}{2^{h}}\frac{1.3.5.\,.\,.(2h-1)}{1.2.3.\,.\,. h}\,\frac{n^{2h}}{2h}.
\]
Differentiata hac expressione secundum $n$, provenit, abiecto $\mathrm{d}n$,
\[
-\frac{1}{2^{h}}\frac{1.3.5.\,.(2h-1)}{1.2.3.\,.\,. h}\,n^{2h-1},
\]
quae est manifesto quantitatis
\[
\frac{-(1-nn)^{-\frac{1}{2}}}{n}
\]
terminus $h^{\mathrm{tus}}$. Quare, cum hic non adsit, qui in illa terminus initialis
$\dfrac{-1}{n}$, illa mulctata formulae nostrae aequalis fiet, adeoque si ponatur ipsius
$\log(1+n\cos\varphi)$ coefficiens initialis $=C$ habebitur
\[
\frac{n\,{}^{*}\!\mathrm{d}C}{\mathrm{d}n} = -(1-nn)^{-\frac{1}{2}}+1.
\]
Qua aequatione, sic expressa
\[
{}^{n}\mathrm{d}C = \frac{\mathrm{d}n}{n}\bigl(1-(1-nn)^{-\frac{1}{2}}\bigr),
\]
fit integrando
\[
C = \log n - \log\frac{1-(1-nn)^{\frac{1}{2}}}{n} + \mathrm{const};
\]
est vero, cum evanescere debeat posito $n=0$, expressio const. $=\log\tfrac{1}{2}$. Quare
\[
C = \log\left(\frac{nn}{(1-\sqrt{1-nn})2}\right),
\]
aut, si malis,
\[
C = -\log\left(\frac{2(1-\sqrt{1-nn})}{nn}\right).
\]

%
\SourceLeaf{66}
$\beta$) Coefficiens, qui initialem excipit, $C^{(1)}$ vocemus, ex scala relationis antea
tradita inveniri potest. Est nimirum
\[
C^{(1)} .  n = -2\int nn\,\mathrm{d}C + nn,
\]
quo substituto et ad calculos revocato, fit
\[
C^{(1)}n = 2\bigl(1-(1-nn)^{\frac{1}{2}}\bigr),
\]
adeoque
\[
C^{(1)} = 2\,\frac{1-\BareRoot{(1-nn)}}{n}.
\]
\par\noindent\hspace*{\parindent}$\gamma$) Ceteros coefficientes ex scala relationis ante evicta una formula generali
circumscribere licet, quae sic enuntiari potest, fore, si ipsius $\log(1+n\cos\varphi)$ in
seriem evolutae coefficiens $h^{\mathrm{tus}} = C^{(h)}$, hunc
\[
= (-1)^{h+1}\,\frac{2}{h}\left(\frac{1-\sqrt{1-nn}}{n}\right)^{h}.
\]
\par\noindent\hspace*{\parindent}Sumamus, legem valere pro $h$ primis, erit tunc ex scala generali, posito $\nu=0$, (7, $\gamma$)
\[
C^{(h+1)} = \frac{-n(h-1)C^{(h-1)}-2h.\,C^{(h)}}{n(h+1)}, 
\]
fit substituendo debitos valores
\[
C^{(h+1)} = -\frac{\begin{gathered}n.(h-1)(-1)^{h}\dfrac{2}{h-1}\left(\dfrac{1-\sqrt{1-nn}}{n}\right)^{h-1}\\{}+2h(-1)^{h+1}\dfrac{2}{h}\left(\dfrac{1-\BareRoot{1-nn}}{n}\right)^{h}\end{gathered}}{n.(h+1)},
\]
sive, separato factore communi
\[
C^{(h+1)} = -\frac{(-1)^{h}2\left(\dfrac{1-\sqrt{1-nn}}{n}\right)^{h-1}}{n(h+1)}\left(n-\frac{2(1-\sqrt{1-nn})}{n}\right).
\]
Est vero factor uncinis inclusus
\[
= \frac{nn-2+2\sqrt{1-nn}}{n} = -\frac{(1-\BareRoot{(1-nn)})^{2}}{n}.
\]
Si igitur alter per illum revera multiplicetur, fit
\[
C^{(h+1)} = (-1)^{h+2}\,\frac{2}{h+1}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h+1},
\]
unde perspicitur legis generalitas.

%
\SourceLeaf{67}
$\delta$) Est igitur, si ponatur

\[
\left(\frac{1-\BareRoot{(1-nn)}}{n}\right) = a,
\]

\[
\begin{aligned}
\log(1+n\cos\varphi) & = -\log\frac{2a}{n} + \frac{2}{1}a\cos\varphi - \frac{2}{2}a^2\cos2\varphi +\\
&{} + \frac{2}{3}a^3\cos3\varphi + .\,.\,.\,. + (-1)^{h+1}\frac{2}{h}a^h\cos h\varphi + .\,.\,.\,.
\end{aligned}
\]

\textls[140]{Adnotatio.} Formula haec ad functionum trigonometricarum logarithmos obtinendos summi
usus est.

Sit enim $n=1$, fiet $a=1$, et habebitur

\[
\log(1+\cos\varphi) = -\log 2 + \frac{2}{1}\cos\varphi - \frac{2}{2}\cos2\varphi + \frac{2}{3}\cos3\varphi - \frac{2}{4}\cos4\varphi + .\,.\,.,
\]

\noindent quae series, cum sit $1+\cos\varphi = 2\cos\frac{1}{2}\varphi^2$, 
dat quoque

\[
\log\cos\tfrac{1}{2}\varphi = -\log 2 + \cos\varphi - \tfrac{1}{2}\cos2\varphi + \tfrac{1}{3}\cos3\varphi - \tfrac{1}{4}\cos4\varphi + .\,.\,.
\]

\noindent adeoque, substituendo $2\varphi$ in locum ipsius $\varphi$

\[
\log\cos\varphi = -\log 2 + \cos2\varphi - \tfrac{1}{2}\cos4\varphi + \tfrac{1}{3}\cos6\varphi - \tfrac{1}{4}\cos8\varphi + .\,.\,.\,.
\]

\noindent Similiter, si ponatur $n=-1$, ut fiat $a=-1$, habebitur

\[
\log(1-\cos\varphi) = -\log 2 - \frac{2}{1}\cos\varphi - \frac{2}{2}\cos2\varphi - \frac{2}{3}\cos3\varphi - \frac{2}{4}\cos4\varphi - .\,.\,.\,.
\]

\noindent adeoque, cum sit $1-\cos\varphi = 2\sin\tfrac{1}{2}\varphi^2$, 

\[
\log\sin\tfrac{1}{2}\varphi = -\log 2 - \cos\varphi - \tfrac{1}{2}\cos2\varphi - \tfrac{1}{3}\cos3\varphi - \tfrac{1}{4}\cos4\varphi - .\,.\,.\,.
\]

\noindent aut, ut antea, $2\varphi$ in locum ipsius $\varphi$ substituendo

\[
\log\sin\varphi = -\log 2 - \cos2\varphi - \tfrac{1}{2}\cos4\varphi - \tfrac{1}{3}\cos6\varphi - \tfrac{1}{4}\cos8\varphi - .\,.\,.\,.
\]

\noindent Sequitur ex his, cum sit $\log\operatorname{tang}\varphi = \log\sin\varphi - \log\cos\varphi$

\[
\log\operatorname{tang}\varphi = -2\left(\cos2\varphi + \tfrac{1}{3}\cos6\varphi + \tfrac{1}{5}\cos10\varphi + \tfrac{1}{7}\cos14\varphi + .\,.\,.\right)
\]

\noindent et ex eodem fonte ceterarum functionum trigonometricarum logarithmi, licet per series
non celeriter convergentes, habebuntur.

$\varepsilon$) Cum sit

\[
\log(1+n\cos\varphi) = -\log\frac{2a}{n} + \frac{2}{1}a\cos\varphi - \frac{2}{2}a^2\cos2\varphi + \frac{2}{3}a^3\cos3\varphi - .\,.\,.\,.\,.,
\]

\noindent integratio formulae $\log(1+n\cos\varphi).\,d\varphi$ in aperto est, fitque

\[
\int d\varphi\,\log(1+n\cos\varphi) = -\left(\log\frac{2a}{n}\right)\varphi + \frac{2}{1}a\sin\varphi - \frac{2}{4}a^2\sin2\varphi + \frac{2}{9}a^3\sin3\varphi - .\,.\,. 
\]

%
\SourceLeaf{68}
Confectum est igitur, quatenus per series fieri potuit, negotium propositum.

Cognata est disquisitio, quam Ill. \textsc{Kl\"ugel} (de functione potentiali

\[
(1-2x\cos\varphi+xx)^{-m}
\]

\noindent in Commentat. Societatis huius Tom. XII) exhibuit. Forma, quam ille contemplatus
est, abludit quidem ab illa, quae ducente \textsc{Eulero} in hac dissertatiuncula in censum
vocata fuit, verum difficile non foret, alteram ex altera deducere. Ne igitur acta
omnino egisse videar, moneam, omnem disquisitionem eum in finem a me institutam,
ut serierum infinitarum tractationem per terminos generales nulla difficultate laborare
et facilius saepe, ac artificia singularia, ad eruendas leges generales perducere,
exemplo aliquo ostenderem. Non igitur in principali dissertatiunculae parte usus sum
via, qua VV. Ill. \textsc{Euler} et \textsc{Kl\"ugel} incessere; in ceteris omnia ad expressiones generales
revocare et demonstratione ubicunque munire conatus.

\textls[140]{Corollarium.}

11. Occurrere in Analysi altiore series, sive finitas, sive infinitas, quarum termini
non unam eandemque legem primo obtutu sequi videntur, imprimis eiusmodi, in
quibus termini indicis paris aliter ac imparis constructi sunt, notissimum est. Solent
tunc singulari lege hi, singulari illi circumscribi. Praeter prolixitatem autem eiusmodi
definitionum, inest illis aliquid contra naturam ac vim Analyseos. In eo enim ipso
huius consistit dignitas, ut valores unius quantitatis, si eiusmodi fuerint, diversissimos
sub una expressione generali comprehendat, et ex hac expressione cunctos derivare
doceat. Sic, si in problemate aliquo geometrico solvendo plures una quantitate
solutionem praestent, hae omnes in aequatione, qua datarum cum quaesita relationem
circumscribimus, involutae reperiuntur. Simile quid ab expressionibus, quibus serierum
termini generales sistuntur, postulari potest. Si fuerit igitur inter terminos pares et
impares aliqua diversitas, ita comparata sit oportet, si perfecta fuerit, termini generalis
formula, ut alios valores sumto pro termini indice numero indefinito pari, alios pro
impari praebeat. Quod qua ratione praestari possit, iam in prooemio dissertatiunculae
exposui. Est nimirum $(-1)^m$ existente $m$ pari $=+1$, existente impari $=-1$; estque adeo
%
\SourceLeaf{69}
\[
\begin{array}{rcccccc}
\dfrac{1-(-1)^m}{2}&\text{existente }m&\text{pari}&=0,&\text{existente}&\text{impari}&=1\\[5pt]
\dfrac{1-(-1)^{m+1}}{2}&\text{—}&\text{—}&=1,&\text{—}&\text{—}&=0
\end{array}
\]

\noindent et sic per eiusmodi factorem adiectum quaesitum semper praestari poterit.

Luculentum, in quo adplicari potuisset hoc notandi genus, exemplum dissertatio ipsa
praebet. Si nimirum potestas aliqua cosinus dati per cosinus multiplorum exhibenda
sit, notum est aliam legem in serie pro potestatibus paribus, aliam pro imparibus
servari. Videamus igitur, qua ratione haec discrepantia sub formulam unam generalem
cogi queat.

Lex pro potestatibus paribus v.\,g. $\cos\varphi^{2m}$, ut antea demonstratum est, ita se
habet, ut seriei, secundum cosinus multiplorum parium procedentis, terminus initialis
sit

\[
\frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2};
\]

\noindent terminus generalis $h^{\text{tus}}$

\[
= \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+h)}\cos2h\varphi.
\]

Lex potestatum imparium, quarum termini solis multiplis imparibus adficiuntur, ita
constituta est, ut sit seriei pro $\cos\varphi^{2m-1}$ terminus initialis

\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\cos\varphi,
\]

\noindent terminus generalis $h^{\text{tus}}$

\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+h)}\cos(2h+1)\varphi.
\]

His expressionibus consentienter erit seriei pro $\cos\varphi^r$ (ubi $r$ sine discrimine
numerus par imparve esse potest) terminus initialis

\[
\left(1-\frac{1-(-1)^{r+1}}{4}\right)\frac{1}{2^{r-1}} . {}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)}\cos\frac{1-(-1^r}{2}\varphi.
\]

\noindent Sit enim $r=2m$, fiet

\[
\frac{1}{2^{r-1}} = \frac{1}{2^{2m-1}},
\]

\noindent atque cum sit index coefficientis binomialis

\[
\tfrac{1}{2}r+\frac{1-(-1)^r}{4} = m,\qquad {}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)}\cos\frac{1-(-1)^r}{2}\varphi = {}^{2m}\mathfrak{B}^{(m)},
\]

\noindent ut antea.

%
\SourceLeaf{70}
Sit $r=2m-1$; fiet

\[
\frac{1}{2^{r-1}} = \frac{1}{2^{2m-2}},
\]

\noindent et ob

\[
\frac{1-(-1)^r}{4} = \frac{1-(-1)^{2m-1}}{4} = +\frac{1}{2},
\]

\[
{}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)} = {}^{2m-1}\mathfrak{B}^{\left(\frac{1}{2}(2m-1)+\frac{1}{2}\right)} = {}^{2m-1}\mathfrak{B}^{(m)},
\]

\noindent tandem

\[
\cos\frac{1-(-1)^r}{2}\varphi = \cos\frac{1-(-1)^{2m-1}}{2}\varphi = \cos\varphi.
\]

Tandem factor praefixus fit, existente $r$ numero impari, $=1$, existente pari,
$=1-\tfrac{2}{4}=\tfrac{1}{2}$, uti fas est.

Similiter, dico fore ipsius $\cos\varphi^r$ terminum indefinitum $h^{\text{tum}}$

\[
= \frac{1}{2^{r-1}}\,{}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}+h\right)}\cos\left(2h+\frac{1-(-1)^r}{2}\right)\varphi.
\]

Existente enim $r$ pari $=2m$, ob

\[
\frac{1-(-1)^r}{2} = 0,
\]

\noindent fit expressio

\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+h)}\cos2h\varphi;
\]

\noindent existente impari $=2m-1$, cum sit tunc

\[
\frac{1-(-1)^{2m-1}}{2} = 1,
\]

\noindent fiet eadem

\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+h)}\cos(2h+1)\varphi,
\]

\noindent ut oportet.

Ad vitandam in scribendo molestiam pro quantitate simplici

\[
\frac{1-(-1)^r}{2}
\]

\noindent signum unicum v.\,g. $=a$, ut in analysi solet fieri, usurpari posset. Haberetur tunc,
contracta expressione
%
\SourceLeaf{71}
\[
\cos\varphi^r=(1+a)\frac{1}{2^r}.{}^{r}\mathfrak{B}^{(\frac12(r+a))}\cos a\varphi+.\,.\,.+\frac{1}{2^{r-1}}\mathfrak{B}^{(\frac12(r+a)+h)}\cos(2h+a)\varphi+.\,.\,.,
\]

\noindent atque sic binae series, quae primo adspectu diversissimae videbantur, sub una expressione, eaque satis simplici, comprehendi possunt.

\Needspace{10\baselineskip}\par\smallskip\hrulefill\smallskip\par

\begin{center}\textbf{BEMERKUNGEN.}\end{center}

Das Manuscript der vorliegenden »Dissertatiuncula« wurde 1893 von Herrn Prof. \textsc{Wilhelm Meyer} (Göttingen) in den Acten der Königl. Gesellschaft der Wissenschaften zu Göttingen gefunden und ist von E. \textsc{Schering} mit einer Reihe erläuternder Bemerkungen in den »Göttinger Nachrichten« von 1893 No.\,15 veröffentlicht. Es fehlt in der Urschrift der Name des Verfassers und ebenso auch eine Angabe über Ort und Zeit der Abfassung. Indessen beseitigte der Vergleich sonstiger Manuscripte von \textsc{Gauss} mit der vorliegenden Handschrift jeden Zweifel, welcher sonst vielleicht an \textsc{Gauss}' Autorschaft bestehen könnte.

Sachlich ist zu bemerken, dass \textsc{Gauss} vermuthlich schon zu der Zeit, als er das Collegium Carolinum zu Braunschweig besuchte (1792 bis 1795), die Werke von \textsc{Lagrange} und \textsc{Euler} studirte. Es finden sich im Nachlass (wahrscheinlich aus dieser Zeit stammend) verschiedene Auszüge aus Werken von \textsc{Lagrange} und \textsc{Euler}, und darunter insbesondere solche aus \textsc{Euler}s Institutiones calculi integralis, Theil I Kapitel 6, an welche die Dissertatiuncula unmittelbar anknüpft.

Ist hiernach auch sachlich \textsc{Gauss}' Verfasserschaft unzweifelhaft, so wird man gleichwohl die fast vollständige Abhängigkeit der ganzen Entwicklung von \textsc{Euler} nur mit der Annahme vereinigen können, dass die Entstehung der fraglichen Untersuchung entweder in den ersten Anfang der Göttinger Studienzeit von \textsc{Gauss} (Herbst 1795 bis 1798) oder auch noch vor diese Zeit fällt. Es löst nämlich \textsc{Euler} die Aufgabe der Entwicklung von $(1+n\cos\varphi)^\nu$ in die Reihe

\[
A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + A^{(3)}\cos 3\varphi + .\,.\,.
\]

\noindent so, dass er nur $A$ und $A^{(1)}$ direct angiebt, sich aber wegen der weiter folgenden Coefficienten auf eine Recursionsformel beruft, welche durch einen naheliegenden Kunstgriff gewonnen wird. Unter Vermeidung des letzteren giebt \textsc{Gauss} auch die höheren Coefficienten $A^{(2)}$,\,.\,. durch directe Betrachtung, reproducirt aber übrigens alle Ansätze und Weiterentwicklungen \textsc{Euler}s.

Die Citate auf \textsc{Kästner} sprechen dafür, dass die definitive Abfassung der Dissertatiuncula in den Beginn der Göttinger Studienzeit fällt. Die gegen Ende von No.\,10 genannte Abhandlung \textsc{Klügel}s gehört den mathematischen Commentationen der Göttinger Societät von 1793 und 94 an. Dieselben sind als Gesammtband allerdings erst 1796 ausgegeben; doch sind \textsc{Gauss} die einzelnen Abhandlungen wahrscheinlich schon früher zugänglich gewesen.

Für die Annahme, dass die Entstehung der Dissertatiuncula spätestens Anfang 1796 anzusetzen ist, würde auch der Umstand sprechen, dass in dem Ende März 1796 beginnenden wissenschaftlichen Tagebuche keine Notiz über diese Abhandlung gefunden wird.

\Needspace{10\baselineskip}
Eine Einzelbemerkung erfordert noch die Entwicklung unter Nr.\,8, $\gamma$. Der Vorwurf eines Fehlers bei \textsc{Euler} ist nicht berechtigt; vielmehr hat sich \textsc{Gauss} versehen, indem er bei der Berechnung der Gleichungen für $A^{(h)}$, $A^{(h+1)}$ rechter Hand den Factor $\frac{2}{\BareRoot{(1-nn)}}$ übersah. Indem \textsc{Schering} in der von ihm veranstalteten Ausgabe diesen Factor zufügte, stellte er die Übereinstimmung mit \textsc{Euler} her. Der vorliegende Abdruck gibt gleichfalls die berichtigten Formeln.\hfill\textsc{Fricke}.

\par\smallskip\hrulefill\smallskip\par

%
\pdfbookmark[1]{Beweis eines von Euler aufgestellten Satzes über exacte Differentialausdrücke}{orig01-div-72-0}\SourceLeaf{72}
\Needspace{14\baselineskip}\begin{center}\textbf{[BEWEIS EINES VON EULER AUFGESTELLTEN SATZES ÜBER EXACTE DIFFERENTIALAUSDRÜCKE.]}\end{center}

\noindent\hspace*{\parindent}Supponendo $dW = Vdx$, designante $W$ functionem ipsarum $x, y, p, q, r, s,$ erit

\[
\begin{aligned}V ={}&\left(\frac{\partial W}{\partial x}\right) + p\left(\frac{\partial W}{\partial y}\right) + q\left(\frac{\partial W}{\partial p}\right) \\ &{}+ r\left(\frac{\partial W}{\partial q}\right) + s\left(\frac{\partial W}{\partial r}\right) + t\left(\frac{\partial W}{\partial s}\right).
\end{aligned}
\]

\par\noindent Hinc

\[
N = \left(\frac{\partial V}{\partial y}\right) = \frac{d\left(\frac{\partial W}{\partial y}\right)}{dx},
\]
\[
P = \left(\frac{\partial V}{\partial p}\right) = \left(\frac{\partial W}{\partial y}\right) + \frac{d\left(\frac{\partial W}{\partial p}\right)}{dx},
\]
\[
Q = \left(\frac{\partial V}{\partial q}\right) = \left(\frac{\partial W}{\partial p}\right) + \frac{d\left(\frac{\partial W}{\partial q}\right)}{dx},
\]
\[
R = \left(\frac{\partial V}{\partial r}\right) = \left(\frac{\partial W}{\partial q}\right) + \frac{d\left(\frac{\partial W}{\partial r}\right)}{dx},
\]
\[
S = \left(\frac{\partial V}{\partial s}\right) = \left(\frac{\partial W}{\partial r}\right) + \frac{d\left(\frac{\partial W}{\partial s}\right)}{dx},
\]
\[
T = \left(\frac{\partial V}{\partial t}\right) = \left(\frac{\partial W}{\partial s}\right).
\]

%
\SourceLeaf{73}
Hinc sponte sequitur

\[
S - \frac{dT}{dx} = \left(\frac{\partial W}{\partial r}\right),
\]
\[
R - \frac{dS}{dx} + \frac{d^2T}{dx^2} = \left(\frac{\partial W}{\partial q}\right),
\]
\[
Q - \frac{dR}{dx} + \frac{d^2S}{dx^2} - \frac{d^3T}{dx^3} = \left(\frac{\partial W}{\partial p}\right),
\]
\[
P - \frac{dQ}{dx} + \frac{d^2R}{dx^2} - \frac{d^3S}{dx^3} + \frac{d^4T}{dx^4} = \left(\frac{\partial W}{\partial y}\right),
\]
\[
N - \frac{dP}{dx} + \frac{d^2Q}{dx^2} - \text{etc.} = 0.
\]

Ex iisdem principiis theorema inversum nullo negotio demonstrare licet.

\noindent (Sept.\ 1800.)

\par\smallskip\hrulefill\smallskip\par

\Needspace{10\baselineskip}\noindent\hspace*{\parindent}Den Beweis des Satzes, dass die Bedingungsgleichung

\[
\left[N - \frac{dP}{dx} + \frac{d^2Q}{dx^2} - \frac{d^3R}{dx^3} + .\,.\,. = 0\right]
\]

\noindent statthat, wenn $Vdx$ ein vollständiges Differential ist, habe ich in meinem Exemplar von \textsc{Euler}s Integralrechnung [Band III, Seite 518] gegeben. Der Beweis des [umgekehrten] Satzes beruht auf folgenden Momenten.

Da der Ausdruck $N - \frac{dP}{dx} + \frac{ddQ}{dx^2} - \text{etc.}$ auf eine ganz bestimmte Art aus der Natur der Function $V$ abgeleitet wird, so bezeichnen wir ihn durch $fV$, und eben so $P - \frac{dQ}{dx} + \frac{ddR}{dx^2} - \text{etc.}$ durch $f^{\prime}V$ u.\,s.\,w.

Man setze $\int f^{\prime}V  .  dy = W^{0}$, so integrirt, dass bloss $y$ als veränderlich betrachtet wird, und das vollständige Differential $dW^{0} = V^{0}dx$. Dann wird\HistoricalNote{*)}{*)}{Diese beiden Schlüsse hängen mit dem Beweise a.\,a.\,O.\ in \textsc{Euler}'s Integralrechnung zusammen, wonach, $W^{0}$ statt $W$ gesetzt, $f^{\prime}V^{0} = \dfrac{\partial W^{0}}{\partial y}$ also $= f^{\prime}V$ wird, und $fV^{0} = 0$ also $= fV$.}

\[
\left.\begin{array}{l}
f^{\prime}V^{0} = f^{\prime}V \\
fV^{0} = fV
\end{array}\right\}
\text{ und daher }
\begin{array}{l}
f^{\prime}(V - V^{0}) = 0, \\
f(V - V^{0}) = 0.
\end{array}
\]

\noindent Da nun

\[
\frac{\partial(V - V^{0})}{\partial y} = f(V - V^{0}) + \frac{df^{\prime}(V - V^{0})}{dx}
\]

\noindent [gilt,. so ist auch $\dfrac{\partial(V - V^{0})}{\partial y} = 0$] und $V - V^{0}$ enthält kein $y$.

%
\SourceLeaf{74}
\Needspace{8\baselineskip}
Man setze ferner

\[
\int f^{\prime\prime}(V - V^{0})\,dp = W^{\prime},
\]

\noindent die Integration so gemeint, dass bloss $p$ als variabel (d.\,i. $x, q, r$ etc. als constant) betrachtet werden, und

\[
dW^{\prime} = V^{\prime}dx.
\]

\noindent Dann ist, weil $W^{\prime}$ kein $y$ enthält,

\[
fV^{\prime} = 0, \qquad f^{\prime}V^{\prime} = 0, \qquad f^{\prime\prime}V^{\prime} = f^{\prime\prime}(V - V^{0}),
\]

\noindent also auch

\[
{}^{\prime}f(V - V^{0} - V^{\prime}) = 0, \qquad f^{\prime}(V - V^{0} - V^{\prime}) = 0, \qquad f^{\prime\prime}(V - V^{0} - V^{\prime}) = 0,
\]

\noindent und $V - V^{0} - V^{\prime}$ wird weder $y$ noch $p$ enthalten.

\Needspace{8\baselineskip}
Man setze ferner

\[
\int f^{\prime\prime\prime}(V - V^{0} - V^{\prime})\,dq = W^{\prime\prime} \qquad \text{und} \qquad dW^{\prime\prime} = V^{\prime\prime}dx,
\]

\noindent so wird ebenso

\[
\begin{aligned}f(V - V^{0} - V^{\prime} - V^{\prime\prime}) &={} f^{\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime})\\ &={} f^{\prime\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime})\\ &={} f^{\prime\prime\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime}) = 0,\end{aligned}
\]

\noindent und $V - V^{0} - V^{\prime} - V^{\prime\prime}$ enthält weder $y$ noch $p$ noch $q$, sondern bloss $x, r, s$ etc.

Ebenso enthält

\[
V - V^{0} - V^{\prime} - V^{\prime\prime} - V^{\prime\prime\prime} \text{ bloss } x, s, t,
\]
\[
V - V^{0} - V^{\prime} - V^{\prime\prime} - V^{\prime\prime\prime} - V^{\mathrm{IV}} \text{ bloss } x, t,
\]
\[
V - V^{0} - V^{\prime} - .\,.\,. - V^{\mathrm{V}} \text{ bloss } x.
\]

\noindent Es sei nun

\[
\int (V - V^{0} - V^{\prime} - .\,.\,. - V^{\mathrm{V}})\,dx = \Omega,
\]

\noindent so ist

\[
\int V dx = \Omega + W^{0} + W^{\prime} + W^{\prime\prime} + .\,. + W^{\mathrm{V}},
\]

\noindent welches zu beweisen war.

%
\SourceLeaf{75}
\Needspace{10\baselineskip}\begin{center}
\textbf{BEMERKUNGEN ZU DEN BEIDEN VORSTEHENDEN FRAGMENTEN ÜBER EINEN EULERSCHEN SATZ.}
\end{center}

\noindent\hspace*{\parindent}Das hier von \textsc{Gauss} behandelte \textsc{Euler}sche Theorem besagt folgendes: »Die Function
$V(x, y, p, q, r, s, .\,.\,.)$ von $x, y, p=\dfrac{dy}{dx}$, $q=\dfrac{dp}{dx}$, $r=\dfrac{dq}{dx}$, $s=\dfrac{dr}{dx}$, $.\,.\,.$
liefert stets und nur unter der Bedingung:
\[
N-\dfrac{dP}{dx}+\dfrac{d^2Q}{dx^2}-\dfrac{d^3R}{dx^3}+\dfrac{d^4S}{dx^4}-.\,.\,.=0
\]
ein exactes Differential $Vdx$, wenn hierbei unter $N, P, Q, R, S, .\,.\,.$ die partiellen Ableitungen
\[
\begin{aligned}N=\dfrac{\partial V}{\partial y},\quad P=\dfrac{\partial V}{\partial p},\quad Q=\dfrac{\partial V}{\partial q},\\ R=\dfrac{\partial V}{\partial r},\quad S=\dfrac{\partial V}{\partial s},\ .\,.\,.
\end{aligned}
\]
von $V$ verstanden werden«. \textsc{Euler} hat diesen Satz sowie auch seine Umkehrung im dritten Theile
seiner »Institutiones calculi integralis« und zwar in \S\,92 des die Variationsrechnung behandelnden
Anhanges ausgesprochen und aus den vorangehenden Entwickelungen der Variationsrechnung bewiesen.
\textsc{Gauss} hat seinen vorstehend reproducirten directen Beweis des genannten Satzes in sein
Handexemplar von \textsc{Euler}s Institutiones calculi integralis an der betreffenden Stelle
aufgezeichnet. Den im zweiten Fragmente entwickelten Beweis der Umkehrung hat \textsc{Gauss} in sein
Exemplar von \textsc{Klügels} Lexicon Bd.\,I eingeschrieben.

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

%
\clearpage
\pdfbookmark[1]{Vier Notizen über Inversion der Potenzreihen}{orig01-div-76-0}\SourceLeaf{76}
\Needspace{10\baselineskip}\begin{center}
\textbf{[VIER NOTIZEN ÜBER INVERSION DER POTENZREIHEN.]}
\end{center}

\Needspace{10\baselineskip}\begin{center}
\textsc{Gauss} an \textsc{Olbers}, 12.\ December 1813.
\end{center}

\noindent\hspace*{\parindent}.\,.\,.\,.\,.\,.\ Heute habe ich einen artigen kleinen Fund gemacht, den ich Ihnen doch mittheilen
will. Es ist ein specieller sehr kurzer Beweis für die Umkehrungsformel der Reihen: man kann sie zwar
als einen einzelnen Fall sehr leicht aus der allgemeinen \textsc{Lagrang}ischen Umkehrungsformel
ableiten; aber es ist doch angenehm, sie mit wenigen Federstrichen unabhängig von dieser ableiten zu
können.

\noindent\hspace*{\parindent}Ich setze
\[
\begin{array}{l}
x+\alpha xx+\beta x^3+\gamma x^4+\text{etc.}=X,\\[4pt]
y+\alpha yy+\beta y^3+\gamma y^4+\text{etc.}=Y,\\[4pt]
\log\Bigl(1-\dfrac{x}{y}\Bigr)-\log\Bigl(1-\dfrac{X}{Y}\Bigr)=\Omega,\\[4pt]
Y^{-n}=y^{-n}\bigl(1+(n,1)y+(n,2)yy+(n,3)y^3+\text{etc.}\bigr).
\end{array}
\]

\noindent Man hat erstlich:
\[
\begin{array}{l}
\Omega=\dfrac{X}{Y}+\dfrac{X^2}{2Y^2}+\dfrac{X^3}{3Y^3}+\text{etc.}\\[6pt]
\hphantom{\Omega=}-\dfrac{x}{y}-\dfrac{x^2}{2y^2}-\dfrac{x^3}{3y^3}-\text{etc.}\\[6pt]
=\dfrac{X}{y}+(1,1)X+(1,2)Xy+.\,.\,.\,.\\[6pt]
\hphantom{=}+\dfrac{X^2}{2yy}+(2,1)\dfrac{X^2}{2y}+(2,2)\dfrac{X^2}{2}+(2,3)\dfrac{X^2y}{2}+.\,.\,.\,.\\[6pt]
\hphantom{=}+\dfrac{X^3}{3y^3}+(3,1)\dfrac{X^3}{3yy}+(3,2)\dfrac{X^3}{3y}+(3,3)\dfrac{X^3}{3}+(3,4)\dfrac{X^3y}{3}+.\,.\,.\,.\\[6pt]
.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[6pt]
.\,.\,.\,.\,.-\dfrac{x^3}{3y^3}-\dfrac{xx}{2yy}-\dfrac{x}{y}.
\end{array}
\]

%
\SourceLeaf{77}
\noindent\hspace*{\parindent}Zweitens hat man aber auch:
\[
\begin{aligned}\Omega &=-\log\Bigl(\dfrac{Y-X}{y-x} . \dfrac{y}{Y}\Bigr)\\ &=-\log\left\{\dfrac{1+\alpha(y+x)+\beta(yy+yx+xx)+\text{etc.}}{1+\alpha y+\beta yy+\gamma y^3+\text{etc.}}\right\}
\end{aligned}
\]
\[
=-\log\left\{1+\dfrac{\alpha x+\beta(yx+xx)+\gamma(yyx+yxx+x^3)+\text{etc.}}{1+\alpha y+\beta yy+\gamma y^3+\text{etc.}}\right\}.
\]

\noindent\hspace*{\parindent}Dieser zweite Ausdruck zeigt, dass $\Omega$ gar keine Potenzen von $y$ mit negativen Exponenten
enthält; es muss also
\[
\dfrac{X}{y}+(2,1)\dfrac{X^2}{2y}+(3,2)\dfrac{X^3}{3y}+\text{etc.}-\dfrac{x}{y}
\]
\noindent identisch $=0$ werden oder
\[
x=X+\tfrac{1}{2}(2,1)X^2+\tfrac{1}{3}(3,2)X^3+\text{etc.},
\]
\noindent welches die Reversionsformel ist.

Eben so folgen hieraus die Coefficienten der Reihen, die $x^2$, $x^3$ etc. oder jede positive ganze
Potenz von $x$ durch $X$ ausdrücken, und durch leichte Kunstgriffe kann man es auch auf gebrochene
Exponenten ausdehnen. Für negative Exponenten müssten noch andere etwas künstlichere Betrachtungen
\mbox{hinzukommen. .\,.\,.\,.\,.\,.\,.}

\Needspace{10\baselineskip}\begin{center}
\textbf{REVERSIO SERIERUM.}
\end{center}

\[
x-a^{\prime}xx-a^{\prime\prime}x^3-a^{\prime\prime\prime}x^4-a^{\mathrm{IV}}x^5-.\,.\,.\,.=y
\]
\[
\begin{aligned}x^m={}&\sum a^{\prime\lambda^{\prime}}a^{\prime\prime\lambda^{\prime\prime}}a^{\prime\prime\prime\lambda^{\prime\prime\prime}}.\,.\,. y^{m+\nu}\,\\
&\dfrac{m(\mu+\nu+m-1)(\mu+\nu+m-2)(\mu+\nu+m-3).\,.\,.(\nu+m+1)}
{1.2.3.\,.\,.\lambda^{\prime}.1.2.3.\,.\,.\lambda^{\prime\prime}.1.2.3.\,.\,.\lambda^{\prime\prime\prime}\,\text{etc.}}\,,
\end{aligned}
\]

\noindent wo
\[
\begin{array}{l}
\mu=\lambda^{\prime}+\lambda^{\prime\prime}+\lambda^{\prime\prime\prime}+\text{etc.}\\[4pt]
\nu=\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}+\text{etc.}
\end{array}
\]

\noindent und $\lambda^{\prime}$, $\lambda^{\prime\prime}$, $\lambda^{\prime\prime\prime}$ etc. alle möglichen Combinationen von Werthen erhalten,
die weder gebrochen noch negativ sind.

%
\SourceLeaf{78}
\Needspace{10\baselineskip}\begin{center}
\textbf{DIE UMKEHRUNG DER REIHEN.}
\end{center}

\noindent\hspace*{\parindent}Es sei
\[
\begin{array}{l}
x+axx+bx^3+cx^4+\text{etc.}=y,\\[4pt]
u+axuu+bxxu^3+cx^3u^4+\text{etc.}=z,\\[4pt]
-\log\Bigl(1-\dfrac{xz}{y}\Bigr)=\Omega,\\[4pt]
\dfrac{1}{y}=\dfrac{1}{x}\bigl(1+(1,1)x+(1,2)xx+(1,3)x^3+\text{etc.}\bigr),\\[4pt]
\dfrac{1}{yy}=\dfrac{1}{xx}\bigl(1+(2,1)x+(2,2)xx+(2,3)x^3+\text{etc.}\bigr),\\[4pt]
\dfrac{1}{y^3}=\dfrac{1}{x^3}\bigl(1+(3,1)x+(3,2)xx+(3,3)x^3+\text{etc.}\bigr),\\[4pt]
\text{u.\,s.\,w.,\ \ oder allgemein}\\[4pt]
y^{-m}=x^{-m}\bigl(1+(m,1)x+(m,2)xx+(m,3)x^3+\text{etc.}\bigr).
\end{array}
\]

\noindent Dadurch wird
\[
\begin{array}{l}
\Omega=z+(1,1)xz+(1,2)xxz+(1,3)x^3z+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{2}zz+\tfrac{1}{2}(2,1)xzz+\tfrac{1}{2}(2,2)xxzz+\tfrac{1}{2}(2,3)x^3zz+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{3}z^3+\tfrac{1}{3}(3,1)xz^3+\tfrac{1}{3}(3,2)xxz^3+\tfrac{1}{3}(3,3)x^3z^3+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{4}z^4+\tfrac{1}{4}(4,1)xz^4+\tfrac{1}{4}(4,2)xxz^4+\tfrac{1}{4}(4,3)x^3z^4+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\text{etc.}
\end{array}
\]

Nehmen wir an, dass die Substitution des Werthes $z$ in diesem Ausdrucke gebe
\[
\begin{array}{l}
\Omega=u+[1,1]xu+[1,2]xxu+[1,3]x^3u+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{2}uu+[2,1]xuu+[2,2]xxuu+[2,3]x^3uu+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{3}u^3+[3,1]xu^3+[3,2]xxu^3+[3,3]x^3u^3+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{4}u^4+[4,1]xu^4+[4,2]xxu^4+[4,3]x^3u^4+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\text{etc.,}
\end{array}
\]
\noindent so wird sein
\[
\begin{aligned}\text{I.}\quad &u+[2,1]xuu+[3,2]xxu^3+[4,3]x^3u^4+\text{etc.}=\\ &z+\tfrac{1}{2}(2,1)xzz+\tfrac{1}{3}(3,2)xxz^3+\tfrac{1}{4}(4,3)x^3z^4+\text{etc.,}
\end{aligned}
\]

%
\SourceLeaf{79}
\[
\begin{aligned}
\text{II.}\quad & \tfrac12 uu+[3,1]xu^3+[4,2]xxu^4+[5,3]x^3u^5+\text{etc.} = \\
& \tfrac12 zz+\tfrac13(3,1)xz^3+\tfrac14(4,2)xxz^4+\tfrac15(5,3)x^3z^5+\text{etc.,}\\[6pt]
\text{III.}\quad & \tfrac13 u^3+[4,1]xu^4+[5,2]xxu^5+[6,3]x^3u^6+\text{etc.} = \\
& \tfrac13 z^3+\tfrac14(4,1)xz^4+\tfrac15(5,2)xxz^5+\tfrac16(6,3)x^3z^6+\text{etc.,}\\[6pt]
\text{IV.}\quad & \tfrac14 u^4+[5,1]xu^5+[6,2]xxu^6+[7,3]x^3u^7+\text{etc.} = \\
& \tfrac14 z^4+\tfrac15(5,1)xz^5+\tfrac16(6,2)xxz^6+\tfrac17(7,3)x^3z^7+\text{etc.,}
\end{aligned}
\]

\noindent u.\,s.\,w.

Nun aber ist auch

\[
\begin{aligned}\Omega ={}& -\log(1-u)\\ &-\log\left(1+\frac{\begin{gathered}axu+bx^2(u+uu)+cx^3(u+uu+u^3)\\ {}+dx^4(u+uu+u^3+u^4)+.\,.\,.\,.\end{gathered}}{1+ax+bxx+cx^3+dx^4+\text{etc.}}\right).
\end{aligned}
\]

Der erste Theil gibt

\[
u+\tfrac12 uu+\tfrac13 u^3+\tfrac14 u^4+\text{etc.,}
\]

\noindent der andere giebt nur solche Theile, die $u$ und $x$ zugleich als Factoren enthalten, und zwar $x$ mit gleichem oder gr\"osserem Exponenten als $u$. Hieraus folgt:

\[
\begin{aligned}
& [2,1]=0,\\
& [3,1]=0,\quad [3,2]=0,\\
& [4,1]=0,\quad [4,2]=0,\quad [4,3]=0
\end{aligned}
\]

\noindent u.\,s.\,w.

Hierdurch fallen also in den ersten Gliedern der Gleichungen I, II, III, IV etc. alle Theile nach dem ersten aus, und man hat, wenn man dieselben mit $x$, $2xx$, $3x^3$, $4x^4$ u.\,s.\,w. resp. multiplicirt und dann $u=1$ setzt,

\[\text{I.}\quad x = y + \tfrac12(2,1)yy+\tfrac13(3,2)y^3+\tfrac14(4,3)y^4+\text{etc.,}\]

\[\text{II.}\quad xx = yy+\tfrac23(3,1)y^3+\tfrac24(4,2)y^4+\tfrac25(5,3)y^5+\text{etc.,}\]

\[\text{III.}\quad x^3 = y^3+\tfrac34(4,1)y^4+\tfrac35(5,2)y^5+\tfrac36(6,3)y^6+\text{etc.,}\]

\[\text{IV.}\quad x^4 = y^4+\tfrac45(5,1)y^5+\tfrac46(6,2)y^6+\tfrac47(7,3)y^7+\text{etc.}\]

\noindent u.\,s.\,w., oder allgemein

\[
\begin{aligned}x^m ={}&y^m + \frac{m}{m+1}(m+1,1)y^{m+1}+\frac{m}{m+2}(m+2,2)y^{m+2}\\ &{}+\frac{m}{m+3}(m+3,3)y^{m+3}+\text{etc.}
\end{aligned}
\]

%
\SourceLeaf{80}
\noindent oder

\[
\frac{x^m\,\text{Coeff.}\,y^n}{m} = \frac{y^{-n}\,\text{Coeff.}\,x^{-m}}{n}.
\]

1820 Jun. 22.

\Needspace{10\baselineskip}\begin{center}
ALLGEMEINE UMKEHRUNG DER REIHEN.
\end{center}

\noindent\hspace*{\parindent}Es sei vorgegeben die Gleichung

\[
p^m = q^n+aq^{n+\nu}+bq^{n+2\nu}+cq^{n+3\nu}+\text{etc.} = Q.
\]

\noindent Man w\"unscht $q^\theta$ als Function von $p$ darzustellen.

Aufl\"osung: Man setze

\[
q^\nu = x,\qquad (1+ax+bxx+cx^3+\text{etc.})^{-\frac{\nu}{n}} = fx,\qquad p^{\frac{\nu m}{n}} = u,
\]

\noindent so wird die vorgegebene Gleichung $x = u\,.\,fx$ und gew\"unscht wird

\[
q^\theta = x^{\frac{\theta}{\nu}} = u^{\frac{\theta}{\nu}}fx^{\frac{\theta}{\nu}}.
\]

Man setze zuv\"orderst

\[
x = t+u\,.\,fx,
\]

\noindent so wird aus \textsc{Lagranges} Lehrsatz

\[
\begin{aligned}fx^\lambda ={}& ft^\lambda + \frac{\lambda u}{\lambda+1}\frac{dft^{\lambda+1}}{dt} \\ &{}+ \frac{\lambda uu}{(\lambda+2)\,1.2}\frac{d^2ft^{\lambda+2}}{dt^2} \\ &{}+ \frac{\lambda u^3}{(\lambda+3)\,1.2.3}\frac{d^3ft^{\lambda+3}}{dt^3}+.\,.\,.,
\end{aligned}
\]

\noindent welches, da nach den Differentiationen $t=0$ gesetzt werden soll, auch so ausgedr\"uckt werden kann:

\[
\begin{aligned}fx^\lambda ={}& [ft^\lambda]_{\text{Coeff}\,t^{0}}\\ &{}+ \frac{\lambda u}{\lambda+1}[ft^{\lambda+1}]_{\text{Coeff}\,t}\\ &{}+ \frac{\lambda uu}{\lambda+2}[ft^{\lambda+2}]_{\text{Coeff}\,tt}+\text{etc.}
\end{aligned}
\]

Hier kann statt $t$ auch jeder andere Buchstabe z.\,B. $q^\nu$ gesetzt werden, also, da $fq^\nu = \left(\dfrac{Q}{q^n}\right)^{-\frac{\nu}{n}} = q^\nu Q^{-\frac{\nu}{n}}$,

\[
\begin{aligned}fx^\lambda ={}& \left[q^{\nu\lambda}Q^{-\frac{\lambda\nu}{n}}\right]_{\text{Coeff}\,q^{0}}\\ &{}+ \frac{\lambda u}{\lambda+1}\left[q^{\nu(\lambda+1)}Q^{-\frac{(\lambda+1)\nu}{n}}\right]_{\text{Coeff}\,q^\nu}\\ &{}+ \frac{\lambda uu}{\lambda+2}\left[q^{\nu(\lambda+2)}Q^{-\frac{(\lambda+2)\nu}{n}}\right]_{\text{Coeff}\,q^{2\nu}}+\text{etc.}
\end{aligned}
\]

%
\SourceLeaf{81}
\noindent oder auch

\[
\begin{aligned}fx^\lambda ={}& \left[Q^{-\frac{\lambda\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}\\ &{}+ \frac{\lambda u}{\lambda+1}\left[Q^{-\frac{(\lambda+1)\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}\\ &{}+ \frac{\lambda uu}{\lambda+2}\left[Q^{-\frac{(\lambda+2)\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}+.\,.\,.\,..
\end{aligned}
\]

\noindent Mithin, $\lambda = \dfrac{\theta}{\nu}$ gesetzt,

\[
\begin{aligned}q^\theta ={}& u^{\frac{\theta}{\nu}}\left[Q^{-\frac{\theta}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+\nu} .  u^{\frac{\theta+\nu}{\nu}}\left[Q^{-\frac{\theta+\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+2\nu} .  u^{\frac{\theta+2\nu}{\nu}}\left[Q^{-\frac{\theta+2\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}+.\,.\,.\,.
\end{aligned}
\]

\noindent oder

\[
\begin{aligned}q^\theta ={}& p^{\frac{\theta m}{n}}\left[Q^{-\frac{\theta}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+\nu} .  p^{\frac{(\theta+\nu)m}{n}}\left[Q^{-\frac{\theta+\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+2\nu} .  p^{\frac{(\theta+2\nu)m}{n}}\left[Q^{-\frac{\theta+2\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}+.\,.\,.\,..
\end{aligned}
\]

\Needspace{7\baselineskip}Setzt man also $q^\theta = P$, so ist

\[
[P]_{\text{Coeff}\,p^\mu} = \frac{\theta m}{\mu n}\left[Q^{-\frac{\mu}{m}}\right]_{\text{Coeff}\,q^{-\theta}}.
\]

\noindent Man kann dies Resultat auch so ausdr\"ucken: $\dfrac{dP}{dp}$ ist dasjenige Glied in der Entwicklung von

\[
\frac{m\theta\left(\dfrac{p^m}{Q}\right)^{\frac{\theta}{n}}q^\theta}{np\left(1-\left(\dfrac{p^m}{Q}\right)^{\frac{\nu}{n}}\right)}
\]

\noindent nach Potenzen von $q$, welches kein $q$ enth\"alt.

Hiernach w\"are die allgemeine Aufgabe diese: Die Relation zwischen $p$ und $q$ ist durch die Gleichung gegeben:

\[
P = Q,
\]

\noindent wo $P$ Function von $p$, $Q$ eine Function von $q$ von der Form

\[
q^n+aq^{n+\nu}+bq^{n+2\nu}+cq^{n+3\nu}+\text{etc.}
\]

\noindent ist. Man w\"unscht $fq$ durch eine Function von $p$ darzustellen.

%
\SourceLeaf{82}
\noindent\hspace*{\parindent}Es sei $\mathfrak{P}$ die verlangte Function, so ist:

\[
\begin{aligned}\left(\frac{d\mathfrak{P}}{dP}\right) ={}& \text{pars absoluta sive a } q \text{ libera in }\\ &\frac{q\,.\,f^{\prime}q\,.\,f\dfrac{P^{\frac1n}}{Q}}{nP\left(1-\left(\dfrac{P}{Q}\right)^{\frac{\nu}{n}}\right)}.
\end{aligned}
\]

\Needspace{28\baselineskip}\begin{center}
BEMERKUNGEN ZU DEN NOTIZEN \"UBER REIHENINVERSION.
\end{center}

\noindent\hspace*{\parindent}Die erste Notiz ist aus einem Briefe an \textsc{Olbers} vom 12.\,Dec. 1813 entnommen. Der daselbst symbolisch durch $(n,\nu)$ bezeichnete Entwicklungscoefficient stellt sich auf Grund des polynomischen Lehrsatzes explicit dar in der Gestalt:

\[
(n,\nu) = \sum_\lambda \frac{(n+\mu-1)(n+\mu-2).\,.\,.(n+1)n}{\lambda^{\prime}!\,\lambda^{\prime\prime}!\,\lambda^{\prime\prime\prime}!\,.\,.\,.\,.}\, a^{\prime\lambda^{\prime}}a^{\prime\prime\lambda^{\prime\prime}}a^{\prime\prime\prime\lambda^{\prime\prime\prime}}.\,.\,.,
\]

\noindent wenn hierbei $a^{\prime}=-\alpha$, $a^{\prime\prime}=-\beta$, $a^{\prime\prime\prime}=-\gamma$, .\,.\,. gesetzt wird; die Summe bezieht sich auf alle Systeme ganzer, nicht-negativer Zahlen $\lambda^{\prime}$, $\lambda^{\prime\prime}$, .\,.\,., welche die Gleichung $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}+.\,.\,.=\nu$ befriedigen, und es ist $\mu=\lambda^{\prime}+\lambda^{\prime\prime}+\lambda^{\prime\prime\prime}+.\,.\,.$.

Die zweite Notiz, welche \textsc{Gauss} in sein Exemplar von »\textsc{Hobert} und \textsc{Ideler}, trigonometrische Tafeln« (erste Seite des Umschlages) geschrieben hat, giebt in expliciter Gestalt die am Schlusse der ersten Notiz angedeutete Verallgemeinerung. Man wird die fragliche Inversionsformel mit H\"ulfe des eben entwickelten Ausdrucks f\"ur $(n,\nu)$ leicht best\"atigen.

In der dritten Notiz, welche sich auf einem einzelnen Zettel findet, und welche das Datum 1820 Jun.\,22 tr\"agt, ist nach einer geringf\"ugig abge\"anderten Methode gleichfalls die Verallgemeinerung der ersten Notiz f\"ur beliebige Potenzen von $x$ explicit entwickelt. Dem Schlusse von den beiden Darstellungen des $\Omega$ auf die Gleichungen I, II, .\,.\,. liegt eine Homogeneit\"atsbetrachtung zu Grunde.

Die vierte Entwicklung stammt vermuthlich aus dem Jahre 1816 und findet sich in einem Handbuche. Unter dem Symbol $[Fx]_{\text{Coeff.}\,x^n}$ ist hier der Coefficient von $x^n$ in der Entwicklung von $F(x)$ nach Potenzen von $x$ verstanden. \hfill\textsc{Fricke.}

%
\clearpage
\pdfbookmark[1]{Neuer Beweis des Lagrangischen Lehrsatzes}{orig01-div-83-0}\SourceLeaf{83}
\Needspace{10\baselineskip}\begin{center}
\textbf{NEUER BEWEIS DES LAGRANGISCHEN LEHRSATZES.}
\end{center}

\noindent\hspace*{\parindent}Der wichtige Lehrsatz des Herrn \textsc{de la Grange}, wonach jede Function von
$x$ durch eine Reihe nach den Potenzen von $u$ dargestellt wird, wenn $x=t+uX$,
ist schon von dem Erfinder auf eine scharfsinnige Art bewiesen worden\HistoricalNote{*)}{*)}{Hist.\ de l'Ac.\ de Berlin T.\ XXIV, Année 1768 (Berlin 1770), p.\ 275. Man findet die ganze Abhandlung übersetzt in dem dritten Bande, womit Hr.\ \textsc{Michelsen Eulers} Analysis des Unendlichen begleitet hat. Auch hat neuerlich Hr.\ D.\ \textsc{Murhard} diesen Beweis in einem eignen Programme durch einen gedrängten Auszug bekannter zu machen gesucht.}.
Allein da dieser Beweis sich darauf gründet, dass $X$ die Gestalt habe
\begin{center}
$\displaystyle ax^2+bx^3+cx^4+.\,.\,.\,.$\HistoricalNote{**)}{**)}{Eben das gilt von der Umkehrungsformel, die Hr.\ \textsc{Eschenbach} für sich erfunden und Hr.\ M.\ \textsc{Rothe} bewiesen hat, und die sich leicht mit dem \textsc{Lagrange}schen Satze verbinden lässt.}
\end{center}
\noindent und zugleich etwas weitläuftig ist, so haben verschiedene Geometer gesucht,
den Satz bloss aus der Natur der Functionen herzuleiten\HistoricalNote{***)}{***)}{\textsc{Lexell}, Comm.\ nov.\ Petr., T.\ XVI (1772), p.\ 230.\par
\textsc{Condorcet}, Miscell.\ Taurin., T.\ V (1770--73), Classe Math.\ p.\ 7.\par
\textsc{Cousin}, Astronomie physique, p.\ 15 (Paris 1787).\par
\textsc{Pfaff}, Archiv der r.\ u.\ a.\ M., 1.\ Band (1795), S.\ 81.}.
Von allen diesen Bemühungen ist indess bloss der Beweis des Hrn.\ Prof.\ \textsc{Pfaff}
völlig streng; die übrigen sind im Grunde blosse Induction. Ich hoffe, es werde
manchem Leser nicht unangenehm sein, hier einen andern gleichfalls strengen
Beweis zu finden, der mit dem des Hrn.\ Prof.\ \textsc{Pfaff} nichts gemein hat. Die
Hauptidee ist eigentlich wie in dem \textsc{Cousin}schen, aber die Ausführung scheint
mir neu und einfach. Verschiedenheit der Methoden dient immer, mehr Licht über
eine Wahrheit zu verbreiten, und gegenwärtiger Satz scheint unter uns bisher
weniger bekannt zu sein, als er es verdient.

%
\Needspace{35\baselineskip}\SourceLeaf{84}

\begin{center}
I.
\end{center}

\noindent\hspace*{\parindent}Da für $u = 0$, $x = t$ wird, so ist nach \textsc{Taylor}s Lehrsatze

\[
\varphi x = \varphi t + u \frac{d\varphi x}{du} + \frac{uu}{1.2}\frac{d^2\varphi x}{du^2}
+ \frac{u^3}{1.2.3}\frac{d^3\varphi x}{du^3} + \text{etc.},
\]

\Needspace{23\baselineskip}\noindent wo der Werth der Grössen $\dfrac{d\varphi x}{du}$, $\dfrac{d^2\varphi x}{du^2}$ etc.\ für
$u = 0$ zu nehmen ist. Allein es ist allgemein

\[
\frac{d\varphi x}{du} = X\frac{d\varphi x}{dt},
\]

\[
\frac{d^2\varphi x}{du^2} = \frac{dX^2 \frac{d\varphi x}{dt}}{dt},
\]

\[
\frac{d^3\varphi x}{du^3} = \frac{d^2X^3 \frac{d\varphi x}{dt}}{dt^2},
\]

\[
\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot,
\]

\noindent wie ich sogleich beweisen werde. Ferner wird man leicht einsehen, dass für $u = 0$, d.\,i.\
$x = t$ diese Ausdrücke

\[
X\frac{d\varphi x}{dt},\quad \frac{dX^2 \frac{d\varphi x}{dt}}{dt},\quad
\text{etc.\ in}\quad X\frac{d\varphi x}{dx},\quad \frac{dX^2 \frac{d\varphi x}{dx}}{dx},\quad \text{etc.}
\]

\noindent übergehen, worin dann $x = t$ zu setzen ist. Dadurch wird also

\[
\varphi x = \varphi t + uX\frac{d\varphi x}{dx} + \frac{uu}{1.2}\frac{dX^2 \frac{d\varphi x}{dx}}{dx}
+ \frac{u^3}{1.2.3}\frac{d^2X^3 \frac{d\varphi x}{dx}}{dx^2} + \cdot\,\cdot\,\cdot,
\]

\noindent wo $x = t$ zu setzen ist, und dieses ist die Formel des Herrn \textsc{de la Grange}.

\medskip

\Needspace{10\baselineskip}\begin{center}
II.
\end{center}

\noindent\hspace*{\parindent}Die hierbei gebrauchten Verwandlungen beweise ich so:

\noindent\hspace*{\parindent}Ich differentiire die vorgegebene Gleichung $x = t + uX$ nach $t$ und nach $u$,
woraus ich erhalte

\[
\frac{dx}{dt} = 1 + u\frac{dX}{dt} = 1 + u\frac{dX}{dx}\frac{dx}{dt},
\]

\[
\frac{dx}{du} = X + u\frac{dX}{du} = X + u\frac{dX}{dx}\frac{dx}{du}.
\]
%
\Needspace{7\baselineskip}\SourceLeaf{85}

\noindent
Hieraus $\dfrac{dX}{dx}$ eliminirt gibt

\[
\frac{dx}{du} = X\frac{dx}{dt}.
\]

\noindent
Da nun

\[
\frac{d\varphi x}{dt} = \frac{d\varphi x}{dx}\frac{dx}{dt} \qquad \text{und} \qquad
\frac{d\varphi x}{du} = \frac{d\varphi x}{dx}\frac{dx}{du},
\]

\noindent
so wird:

\begin{equation}\tag{1}
\frac{d\varphi x}{du} = X\frac{d\varphi x}{dt},
\end{equation}

\noindent
folglich auch, wenn man statt $\varphi x$ $X$ setzt (welches erlaubt ist)

\begin{equation}\tag{2}
\frac{dX}{du} = X\frac{dX}{dt},
\end{equation}

\Needspace{12\baselineskip}\noindent
Differentiirt man aufs neue (1) nach $t$ und $u$, so erhält man

\begin{equation}\tag{3}
\frac{d^2\varphi x}{dt\,du}=\frac{dX}{dt}\frac{d\varphi x}{dt}+X\frac{d^2\varphi x}{dt^2},
\end{equation}
\[
\frac{d^2\varphi x}{du^2}=\frac{dX}{du}\frac{d\varphi x}{dt}+X\frac{d^2\varphi x}{dt\,du},
\]

\noindent
Hierin die gefundenen Werthe von $\dfrac{d^2\varphi x}{dt\,du}$ und $\dfrac{dX}{du}$
substituirt gibt

\[
\frac{d^2\varphi x}{du^2} = 2X\frac{dX}{dt}\frac{d\varphi x}{dt} + X^2\frac{d^2\varphi x}{dt^2}
\]

\noindent
oder

\begin{equation}\tag{4}
\frac{d^2\varphi x}{du^2} = \frac{dX^2 \frac{d\varphi x}{dt}}{dt}.
\end{equation}

\noindent
Differentiirt man wiederum diese Gleichung nach $u$, so wird

\[
\frac{d^3\varphi x}{du^3} = \frac{d^2X^2 \frac{d\varphi x}{dt}}{dt\,du}.
\]

\noindent\hspace*{\parindent}Da es aber bekanntlich gleichgültig ist, ob man $X^2\dfrac{d\varphi x}{dt}$ erst nach
$t$ und dann nach $u$ differentiirt oder in umgekehrter Ordnung, und

\[
\frac{dX^2 \frac{d\varphi x}{dt}}{du}\mathord{\cdot} = 2X\frac{dX}{du}\frac{d\varphi x}{dt} + X^2\frac{d^2\varphi x}{dt\,du}
\]

\noindent
oder, wenn man die Werthe von $\dfrac{dX}{du}$, $\dfrac{d^2\varphi x}{dt\,du}$ aus
(2) und (3) substituirt,
%
\Needspace{6\baselineskip}\SourceLeaf{86}

\[
= X^3\frac{d^2\varphi x}{dt\,du} + 3X^2\frac{dX}{dt}\frac{d\varphi x}{dt}
= \frac{dX^3 \frac{d\varphi x}{dt}}{dt},
\]

\noindent
so folgt

\begin{equation}\tag{5}
\frac{d^3\varphi x}{du^3} = \frac{d^2X^3 \frac{d\varphi x}{dt}}{dt^2}.
\end{equation}

\noindent\hspace*{\parindent}Man findet ebenso

\[
\frac{d^4\varphi x}{du^4} = \frac{d^3X^4 \frac{d\varphi x}{dt}}{dt^3} \quad \text{u.\,s.\,f.}
\]

\Needspace{9\baselineskip}\noindent\hspace*{\parindent}\textls{Allgemein aber} gibt $X^n\dfrac{d\varphi x}{dt}$ nach $u$ differentiirt durch die
Substitutionen (3) und (4)

\begin{equation}\tag{6}
\frac{dX^n \frac{d\varphi x}{dt}}{du} = \frac{dX^{n+1} \frac{d\varphi x}{dt}}{dt}.
\end{equation}

\noindent
Ist also das Gesetz bis auf das $n^{\text{te}}$ Glied richtig oder

\[
\frac{d^n\varphi x}{du^n} = \frac{d^{n-1}X^n \frac{d\varphi x}{dt}}{dt^{n-1}},
\]

\noindent
so wird, nach $u$ differentiirt,

\[
\frac{d^{n+1}\varphi x}{du^{n+1}} = \frac{d\,d^{n-1}X^n\frac{d\varphi x}{dt}}{du . dt^{n-1}}
= \frac{d^{n-1}dX^n\frac{d\varphi x}{dt}}{dt^{n-1}du},
\]

\noindent
[also] nach (6)

\begin{equation}\tag{7}
\frac{d^{n+1}\varphi x}{du^{n+1}} = \frac{d^nX^{n+1} \frac{d\varphi x}{dt}}{dt^n},
\end{equation}

\noindent
d.\,i.\ [die Regel gilt] auch für das nächstfolgende Glied.

\noindent\hspace*{\parindent}Aus den Gleichungen (1), (4), (5) folgen also die obigen Verwandlungen für die drei ersten
Glieder, und aus (6) ihre Richtigkeit für alle folgenden.

\medskip

\Needspace{10\baselineskip}\begin{center}
\textbf{BEMERKUNG ZUM AUFSATZE »NEUER BEWEIS DES LAGRANGISCHEN LEHRSATZES«.}
\end{center}

\noindent\hspace*{\parindent}Zufolge einer Notiz in dem S. 20 erwähnten Tagebuche hat \textsc{Gauss} am 27. December 1796 einen
Beweis des Lehrsatzes von \textsc{Lagrange} gefunden. Der vorstehend abgedruckte Aufsatz ist zwar
ohne jede Datumangabe auf einem einzelnen Zettel aufgezeichnet; indessen ist nicht zu
bezweifeln, dass es sich hier um die Entwicklung handelt, welche \textsc{Gauss} Ende 1796 auffand.
Die Veröffentlichung wurde seiner Zeit nur durch verschiedene Zufälligkeiten verhindert
(Vgl.\ \textsc{Sartorius von Waltershausen}, Gauss zum Gedächtniss, S. 22).

\begin{flushright}
\textsc{Fricke}.
\end{flushright}
%
\clearpage
\pdfbookmark[1]{Lagranges Lehrsatz, auf möglich lichtvollste Art abgeleitet}{orig01-div-87-0}\SourceLeaf{87}%

\begin{center}
\large LAGRANGES LEHRSATZ,\\ AUF MÖGLICH LICHTVOLLSTE ART ABGELEITET.
\end{center}

\Needspace{8\baselineskip}
\begin{center}\textls[90]{I. Specieller Fall.}\end{center}

\noindent Grundgleichung: \quad $x = t + u x^{\lambda},$

\noindent Gesucht: \quad $x^n = t^n + T_1 u + T_2 uu + T_3 u^3 + \text{u.\,s.\,w.}$

\noindent Hier sind $T_1$, $T_2$, $T_3$, u.\,s.\,w. Functionen von $t$, die in $\Theta_1$, $\Theta_2$, $\Theta_3$, u.\,s.\,w. übergehen mögen, wenn man anstatt $n$, soweit es in ihnen vorkommt, $n+\lambda$ schreibt. Man hat also offenbar:

\[ x^{n+\lambda} = t^{n+\lambda} + \Theta_1 u + \Theta_2 uu + \Theta_3 u^3 + \text{u.\,s.\,w.} \]

Allgemein ist für irgend eine Function $Fx$ von $x$

\[ \frac{dFx}{du} = x^{\lambda} \mathord{.} \frac{dFx}{dt}, \]

\noindent also

\[ \frac{dx^n}{du} = \frac{x^{\lambda} dx^n}{dt} = \frac{n}{n+\lambda} \frac{dx^{n+\lambda}}{dt} \]

\noindent und folglich:

\[\begin{aligned}
T_1 + 2 T_2 u + 3 T_3 uu + \text{u.\,s.\,w.}
&= \frac{n}{n+\lambda}\Bigl\{(n+\lambda)t^{n+\lambda-1}+\frac{d\Theta_1}{dt}u\\
&\quad+\frac{d\Theta_2}{dt}uu+\frac{d\Theta_3}{dt}u^3+\text{u.\,s.\,w.}\Bigr\}.
\end{aligned}\]

\noindent Man hat also $T_1 = n t^{n+\lambda-1}$, und hieraus, wenn man $n+\lambda$ statt $n$ schreibt,

\[ \Theta_1 = (n+\lambda)\, t^{n+2\lambda-1}; \]
%
\SourceLeaf{88}%

\noindent sodann

\[ T_2 = \frac{1}{2}\mathord{.}\frac{n}{n+\lambda}\frac{d\Theta_1}{dt} = \frac{n(n+2\lambda-1)}{2}\, t^{n+2\lambda-2} \]

\noindent und auf ähnliche Weise hieraus

\[ \Theta_2 = \frac{(n+\lambda)(n+3\lambda-1)}{2}\, t^{n+3\lambda-2}, \]
\[ T_3 = \frac{1}{3}\frac{n}{n+\lambda}\frac{d\Theta_2}{dt} = \frac{n(n+3\lambda-1)(n+3\lambda-2)}{2.3}\, t^{n+3\lambda-3}, \]
\[ \Theta_3 = \frac{(n+\lambda)(n+4\lambda-1)(n+4\lambda-2)}{2.3}\, t^{n+4\lambda-3}, \]
\[ T_4 = \frac{1}{4}\frac{n}{n+\lambda}\frac{d\Theta_3}{dt} = \frac{n(n+4\lambda-1)(n+4\lambda-2)(n+4\lambda-3)}{2.3.4}\, t^{n+4\lambda-4}, \]

\noindent wo das Fortschreitungsgesetz klar ist.

\Needspace{8\baselineskip}
\begin{center}\textls[90]{II. Allgemein.}\end{center}

\noindent Grundgleichung: \quad $x = t + u\,\psi x,$

\noindent Gesucht: \quad $fx = ft + T_1 u + T_2 uu + T_3 u^3 + \text{u.\,s.\,w.};$

\noindent $\psi x$, $fx$ sind gegebene Functionen von $x$, hingegen $T_1$, $T_2$, $T_3$ u.\,s.\,w. erst noch zu bestimmende Functionen von $t$, und zwar wird ihre Bestimmung von der Beschaffenheit der Functionen $\psi x, fx$ abhängig sein. Die derivirte Function $\dfrac{dfx}{dx}$ soll mit $Fx$ bezeichnet werden.

Es sei nun $\varphi x$ eine andere Function von $x$ und $\Phi x = \dfrac{d\varphi x}{dx}$ ihre derivirte. Es wird mithin auch gesetzt werden können:

\[ \varphi x = \varphi t + \Theta_1 u + \Theta_2 uu + \Theta_3 u^3 + \text{u.\,s.\,w.}, \]

\noindent wo $\Theta_1, \Theta_2, \Theta_3$ u.\,s.\,w. gleichfalls Functionen von $t$ sein werden, die von der Natur der Functionen $\psi, \varphi$ ebenso abhängen werden, wie $T_1, T_2, T_3$ u.\,s.\,w. von $\psi, f$. Sollte sich zeigen, dass in letzterer Abhängigkeit die Function $f$ selbst nicht vorkommt, sondern nur $F$, so werden, da $\psi$ bei beiden die gleiche Rolle spielt, $T_1, T_2, T_3$ u.\,s.\,w. übergehen in $\Theta_1, \Theta_2, \Theta_3$ u.\,s.\,w., wenn man in dem Ausdruck der ersteren Function, soweit $Ft$ darin vorkommt, an die Stelle davon setzt $\Phi t$.
%
\SourceLeaf{89}%

Nehmen wir nun an, die Functionen $fx$ und $\varphi x$ stehen in einem solchen Zusammenhange mit einander, dass

\[ \Phi x = \psi x \mathord{.} Fx \]

\noindent oder, was dasselbe ist, dass

\[ \varphi x = \int \psi x \mathord{.} \frac{dfx}{dx}\,dx, \]

\noindent und überlegen, dass

\[ \frac{dfx}{du} = \psi x\,\frac{dfx}{dt}, \]

\noindent so wird

\[ \frac{dfx}{du} = \frac{d\varphi x}{dt}. \]

\noindent Mithin [folgt], da

\[ \frac{d\varphi t}{dt} = \Phi t = \psi t \mathord{.} Ft, \]

\[\begin{aligned}
T_1 + 2 T_2 u + 3 T_3 uu + \text{u.\,s.\,w.}
&= \psi t\mathord{.}Ft+\frac{d\Theta_1}{dt}u\\
&\quad+\frac{d\Theta_2}{dt}uu+\frac{d\Theta_3}{dt}u^3+\text{u.\,s.\,w.}
\end{aligned}\]

\noindent Wir haben demnach zuvörderst

\[ T_1 = \psi t \mathord{.} Ft. \]

\noindent Mithin, da nach obiger Bemerkung $T_1$ in $\Theta_1$ übergehen muss, wenn man in dem Ausdruck für jene Function an die Stelle von $Ft$ treten lässt $\Phi t$, d.\,i. $\psi t \mathord{.} Ft$, so wird

\[ \Theta_1 = (\psi t)^2 \mathord{.} Ft. \]

\noindent Hienach wird ferner

\[ T_2 = \frac{1}{2}\,\frac{d(\psi t)^2 Ft}{dt}, \]

\noindent und dann abermals, kraft der obigen Bemerkung,

\[ \Theta_2 = \frac{1}{2}\,\frac{d(\psi t)^3 Ft}{dt}. \]

\noindent Sodann

\[ T_3 = \frac{1}{2.3}\,\frac{dd(\psi t)^3 Ft}{dt^2}, \]
\[ \Theta_3 = \frac{1}{2.3}\,\frac{dd(\psi t)^4 Ft}{dt^2}, \]
\[ T_4 = \frac{1}{2.3.4}\,\frac{d^3(\psi t)^4 Ft}{dt^3}, \]

\begin{center}u.\,s.\,w.\end{center}
%
\SourceLeaf{90}%

Als Endresultat haben wir also

\[\begin{aligned}
fx={}&ft+\psi t\mathord{.}\frac{dft}{dt}\mathord{.}u
+\frac{1}{2}\frac{d(\psi t)^2\mathord{.}\frac{dft}{dt}}{dt}\mathord{.}uu\\
&+\frac{1}{2.3}\frac{dd(\psi t)^3\mathord{.}\frac{dft}{dt}}{dt^2}\mathord{.}u^3
+\frac{1}{2.3.4}\frac{d^3(\psi t)^4\frac{dft}{dt}}{dt^3}u^4+\text{u.\,s.\,w.},
\end{aligned}\]

\noindent welches der \textsc{Lagrang}ische Lehrsatz in seiner ganzen Allgemeinheit ist.

1847 Mai 13.
%
\clearpage
\pdfbookmark[1]{Entwicklung in eine Cosinusreihe}{orig01-div-91-0}\SourceLeaf{91}%

\begin{center}
\large ENTWICKLUNG VON $\dfrac{1}{(h-\cos\varphi)^{\frac{3}{2}}}$ IN DIE REIHE
\end{center}

\[
A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+2A^{(3)}\cos3\varphi+\text{etc.}
\]

Wir setzen

\[
h=\tfrac{1}{2}\Bigl(t+\frac{1}{t}\Bigr)\quad\text{oder}\quad t=h-\BareRoot{(hh-1)},
\]

\[
a=\frac{(1-tt)^2}{(2t)^{\frac{5}{2}}}=\frac{b}{\BareRoot{(1-tt)}},\qquad
b=\Bigl(\frac{1-tt}{2t}\Bigr)^{\frac{3}{2}},\qquad
c=\tfrac{1}{4}t,
\]

\[
a^{\prime}=\tfrac{1}{2}(a+b),\qquad b^{\prime}=\sqrt{ab},\qquad c^{\prime}=\Bigl(\frac{ac}{a^{\prime}}\Bigr)^{2},
\]

\[
a^{\prime\prime}=\tfrac{1}{2}(a^{\prime}+b^{\prime}),\qquad b^{\prime\prime}=\sqrt{a^{\prime}b^{\prime}},\qquad c^{\prime\prime}=\Bigl(\frac{a^{\prime}c^{\prime}}{a^{\prime\prime}}\Bigr)^{2},
\]

\[
a^{\prime\prime\prime}=\tfrac{1}{2}(a^{\prime\prime}+b^{\prime\prime}),\qquad b^{\prime\prime\prime}=\sqrt{a^{\prime\prime}b^{\prime\prime}},\qquad c^{\prime\prime\prime}=\Bigl(\frac{a^{\prime\prime}c^{\prime\prime}}{a^{\prime\prime\prime}}\Bigr)^{2}\quad\text{etc.}
\]

Man setze ferner

\[
u=2c\Bigl(1+2c^{\prime}\Bigl(1+2c^{\prime\prime}\Bigl(1+2c^{\prime\prime\prime}(1+\cdots\Bigr\},
\]

\noindent und $a^{(\infty)}$ sei die gemeinschaftliche Grenze von $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc.\ und
$b,b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ etc. Sodann ist

\[
A^{(0)}=\frac{h-u}{a^{(\infty)}},\qquad A^{(1)}=\frac{1-hu}{a^{(\infty)}}.
\]

Wir setzen ferner

\[
\frac{A^{(1)}}{A^{(0)}}=B^{(0)},\qquad
\frac{A^{(2)}}{A^{(1)}}=B^{(1)},\qquad
\frac{A^{(3)}}{A^{(2)}}=B^{(2)}\quad\text{etc.;}
\]
%
\Needspace{10\baselineskip}
\SourceLeaf{92}%
\noindent man hat so folgende Gleichungen
\[
\begin{aligned}
B^{(0)}&=\frac{\frac{3}{2}}{2h-\frac{1}{2}B^{(1)}},\qquad
B^{(1)}=\frac{\frac{5}{4}}{2h-\frac{3}{4}B^{(2)}},\\[6pt]
B^{(2)}&=\frac{\frac{7}{6}}{2h-\frac{5}{6}B^{(3)}},\qquad
B^{(3)}=\frac{\frac{9}{8}}{2h-\frac{7}{8}B^{(4)}}\quad\text{u.\,s.\,w.}
\end{aligned}
\]

\Needspace{27\baselineskip}
Man bedient sich dieser Formeln, um die Grössen $B^{(0)}$, $B^{(1)}$,
$B^{(2)}$, $B^{(3)}$ u.\,s.\,w.\ in verkehrter Ordnung aus einer vom
Anfang entferntern, etwa der letzten, welche man nöthig hat, abzuleiten. Diese zu finden
dient die Formel

\[
B^{(k)}=\frac{2k+3}{2k+2}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{3}{(2k+2)(2k+4)}\,tt}{1-\cfrac{\dfrac{(2k+1)(2k+5)}{(2k+4)(2k+6)}\,tt}{1-\cfrac{\dfrac{1.5}{(2k+6)(2k+8)}\,tt}{1-\cfrac{\dfrac{(2k+3)(2k+7)}{(2k+8)(2k+10)}\,tt}{1-\cfrac{\dfrac{3.7}{(2k+10)(2k+12)}\,tt}{1-\text{etc.}}}}}}},
\]

\Needspace{27\baselineskip}
\noindent also z.\,B.
\[
B^{(9)}=\tfrac{21}{20}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{3}{440}\,tt}{1-\cfrac{\dfrac{437}{528}\,tt}{1-\cfrac{\dfrac{5}{624}\,tt}{1-\cfrac{\dfrac{75}{104}\,tt}{1-\cfrac{\dfrac{1}{40}\,tt}{1-\cfrac{\dfrac{207}{320}\,tt}{1-\cfrac{\dfrac{45}{1088}\,tt}{1-\text{etc.}}}}}}}}}
\]
\[
B^{(11)}=\tfrac{25}{24}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{1}{208}\,tt}{1-\cfrac{\dfrac{621}{728}\,tt}{1-\cfrac{\dfrac{1}{168}\,tt}{1-\cfrac{\dfrac{145}{192}\,tt}{1-\cfrac{\dfrac{21}{1088}\,tt}{1-\cfrac{\dfrac{93}{136}\,tt}{1-\cfrac{\dfrac{5}{152}\,tt}{1-\text{etc.}}}}}}}}}.
\]
%
\Needspace{12\baselineskip}
\SourceLeaf{93}%

\begin{center}
BEMERKUNGEN ZUR »ENTWICKLUNG VON $(h-\cos\varphi)^{-\frac{3}{2}}$
IN DIE REIHE $A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+\cdots$«.
\end{center}

Diese Entwicklung von $(h-\cos\varphi)^{-\frac{3}{2}}$ stammt vermuthlich aus der Zeit um
1813. Das besondere Interesse derselben ist in ihren mehrfachen Beziehungen zu sonstigen
Untersuchungen von \textsc{Gauss} begründet.

Für die beiden ersten Coefficienten $A^{(0)}$, $A^{(1)}$ hat man
zunächst die folgenden Integraldarstellungen:

\[
A^{(0)}=\int_{0}^{2\pi}\frac{d\varphi}{2\pi(h-\cos\varphi)^{\frac{3}{2}}},\qquad
A^{(1)}=\int_{0}^{2\pi}\frac{\cos\varphi\,d\varphi}{2\pi(h-\cos\varphi)^{\frac{3}{2}}}.
\]

\noindent Substituirt man hier $\varphi=2T$ und setzt $h-1=m^{2}$, $h+1=n^{2}$, so ergiebt sich:

\[
A^{(0)}=\int_{0}^{2\pi}\frac{dT}{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}},
\]

\[
A^{(1)}=\int_{0}^{2\pi}\frac{(\cos^{2}T-\sin^{2}T)\,dT}{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}.
\]

\noindent Die Berechnung von $A^{(0)}$ und $A^{(1)}$ aus $m$ und $n$ durch den
Algorithmus des arithmetisch-geometrischen Mittels hat \textsc{Gauss} in den Artikeln 16 ff.\
seiner Abhandlung »Determinatio attractionis etc.« (ges. Werke III p.\,331 ff.)
geleistet. Die daselbst in Art.\,19 mit $P$ und $Q$ bezeichneten Integrale liefern:

\[
A^{(0)}=P+Q,\qquad A^{(1)}=P-Q.
\]

\Needspace{10\baselineskip}
\noindent Um die damaligen mit den hier vorliegenden (bei Berechnung des
arithmetisch-geometrischen Mittels benutzten) Bezeichnungen in Einklang zu setzen, hat
man an $m^{2}=h-1$, $n^{2}=h+1$ anzuknüpfen und findet in $t$:

\[
m=\frac{1-t}{\sqrt{2t}},\qquad n=\frac{1+t}{\sqrt{2t}}.
\]

\noindent Die Zahlen $a$, $b$, von denen hier das Mittel $a^{(\infty)}$ gebildet ist, sind
demnach:

\[
a=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}m^{\prime},\qquad b=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}n^{\prime},
\]

\noindent und es gilt:

\[
a^{(\infty)}=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}\mu,
\]

\noindent wo $\mu$, wie a.\,a.\,O., das arithmetisch-geometrische Mittel zwischen $m$ und $n$ ist.
Die am Schlusse von Art.\,17 der genannten Abhandlung angegebene Gleichung für $\nu$
schreibt sich auf Grund der ebenda nächst voraufgehenden Relationen:

\[
\nu=2\frac{\lambda^{\prime}}{m^{\prime}}\Bigl(1+2\frac{\lambda^{\prime\prime}}{m^{\prime\prime}}\Bigl(1+2\frac{\lambda^{\prime\prime\prime}}{m^{\prime\prime\prime}}(1+\cdots\Bigr\}.
\]
%
\Needspace{8\baselineskip}
\SourceLeaf{94}%
\noindent Die Definitionsgleichung für $\lambda^{\prime}$ liefert nach kurzer Umrechnung\hfill\\
zunächst \mbox{$\bigl(\frac{\lambda^{\prime}}{m^{\prime}}\bigr)^{2}=c^{2}$}; hier hat man:

\[
\frac{\lambda^{\prime}}{m^{\prime}}=-c,\quad\text{jedoch weiter}\quad
\frac{\lambda^{\prime\prime}}{m^{\prime\prime}}=c^{\prime},\qquad \frac{\lambda^{\prime\prime\prime}}{m^{\prime\prime\prime}}=c^{\prime\prime},\ \ldots
\]

\noindent zu setzen, um die Formeln der vorliegenden Notiz zu gewinnen. Folglich bestehen die
Gleichungen.

\[
\nu=-u,\qquad P=\frac{(1+t)^{2}}{4t}\,\frac{1-u}{a^{(\infty)}},\qquad
Q=\frac{(1-t)^{2}}{4t}\,\frac{1+u}{a^{(\infty)}},
\]

\noindent wie aus den Schlussformeln in Art.\,19 a.\,a.\,O.\ hervorgeht. Durch Addition und
Subtraction dieser letzten beiden Formeln findet man:

\[
A^{(0)}=\frac{h-u}{a^{(\infty)}},\qquad A^{(1)}=\frac{1-hu}{a^{(\infty)}}.
\]

Für’s zweite subsumirt sich die hier gelöste Aufgabe der Entwicklung von
$(h-\cos\varphi)^{-\frac{3}{2}}$ dem allgemeinen in der Dissertatiuncula (p.\,35 ff.)
behandelten Probleme. Es werden daselbst unter Nr.\,7 die dreigliedrigen \textsc{Euler}schen
Relationen aufgestellt, vermöge deren man aus den beiden ersten Coefficienten
$A^{(0)}$, $A^{(1)}$ successive alle folgenden $A^{(2)}$,
$A^{(3)}$, $\ldots$\ berechnen kann. Für die Quotienten $B^{(k)}$ der
$A$ entspringen aus den \textsc{Euler}schen Recursionsformeln die hier von \textsc{Gauss} aufgestellten
Formeln zwischen $B^{(k)}$ und $B^{(k+1)}$.

\Needspace{20\baselineskip}
Es ist endlich noch erwähnenswerth, dass sich der für $B^{(k)}$ angegebene
Kettenbruch direct der allgemeinen Formel [25] in Art.\,12 der »Disquisitiones
generales circa seriem infinitam etc.« (ges. Werke III p.\,134) unterordnet, in welcher
der Quotient zweier hypergeometrischen Functionen in einen Kettenbruch entwickelt wird.
In den daselbst erklärten Bezeichnungen würde sich die Formel für $B^{(k)}$
folgendermassen schreiben:

\[
B^{(k)}=\frac{k+\frac{3}{2}}{k+1}\,t\mathord{.} G\bigl(-\tfrac{1}{2},k-\tfrac{1}{2},k+1;t^{2}\bigr)
\]

\noindent oder auch:

\[
B^{(k)}=\frac{k+\frac{3}{2}}{k+1}\,t\mathord{.}
\frac{F\bigl(-\tfrac{1}{2},k+\tfrac{1}{2},k+2;t^{2}\bigr)}{F\bigl(-\tfrac{1}{2},k-\tfrac{1}{2},k+1;t^{2}\bigr)}.
\]

\begin{flushright}
\textsc{Fricke.}
\end{flushright}
%
\clearpage
\pdfbookmark[1]{Schönes Theorem der Wahrscheinlichkeitsrechnung}{orig01-div-95-0}\SourceLeaf{95}%

\begin{center}
\large SCH\"ONES THEOREM DER WAHRSCHEINLICHKEITSRECHNUNG.
\end{center}

\noindent\hspace*{\parindent}Wenn [man setzt]:
\[
\int e^{itu}\varphi t\,dt = \psi u \mathord{.} \sqrt{2\pi},
\]
\noindent das Integral von $t=-\infty$ bis $t=+\infty$ ausgedehnt, so ist
\[
\int e^{-itu}\psi u\,du = \varphi t \mathord{.} \sqrt{2\pi},
\]
\noindent das Integral ebenso genommen.

Die Begr\"undung dieses Satzes ist in der Formel enthalten:
\[
\Sigma\,\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \frac{\omega}{2\pi}\Sigma\, e^{-ikt\omega}\int \varphi\theta\mathord{.} d\theta\mathord{.} e^{ik\theta\omega},
\]
\noindent wo das Integralzeichen die Ausdehnung $\theta=-\infty$ bis $\theta=+\infty$ voraussetzt, und das $\Sigma$-Zeichen sich auf alle ganzen positiven und negativen Werthe von $k$ bezieht, indem man darin nur $\omega$ unendlich abnehmen zu lassen braucht.

\Needspace{14\baselineskip}
\begin{center}
BEMERKUNGEN ZUM THEOREM DER WAHRSCHEINLICHKEITSRECHNUNG.
\end{center}

\noindent\hspace*{\parindent}Das vorliegende Theorem hat \textsc{Gauss} in den Einbanddeckel eines Buches eingetragen, welches den Titel »Opuscula mathematica, 1799---1813« tr\"agt. Eine genaue Zeitangabe, wann der Satz gefunden wurde, ist nicht vorhanden.

Man kann dem Theorem durch leichte Umrechnung auch die v\"ollig gleichwerthige Gestalt verleihen:
\[
2\pi\varphi(t) = \int^{+\infty}_{-\infty}\!\left(du\int^{+\infty}_{-\infty}\!\cos u(t-x)\mathord{.}\varphi(x)\,dx\right).
\]
%
\SourceLeaf{96}%

\noindent Es handelt sich also um eines aus der Reihe jener Theoreme, welche \textsc{Fourier} seit 1807 auffand und 1822 in der »Théorie analytique de la chaleur« ausf\"uhrlich bekannt gab. Die von \textsc{Gauss} zum Beweise des Theorems angegebene Summenformel liefert f\"ur $\operatorname{lim.}\,\omega=0$ direct die \textsc{Fourier}sche Integralformel. Man wolle nur bemerken, dass die Gleichung $\mathop{\mathrm{lim.}}\limits_{x=\pm\infty}\varphi(x)=0$ hier g\"ultig sein muss, eine Bedingung, welche thats\"achlich f\"ur die von \textsc{Gauss} in der Wahrscheinlichkeitsrechnung benutzte Function $\varphi(x)$ zutrifft (cf. »Theoria combinationis observationum etc.« Art. 4, ges. Werke IV p. 5).

\Needspace{17\baselineskip}
Was die \textsc{Gauss}'sche Summenformel selbst angeht, so l\"asst sich dieselbe zun\"achst durch Spaltung des rechtsseitigen Integrals in die Gestalt setzen:
\[
\sum^{+\infty}_{k=-\infty}\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \frac{\omega}{2\pi}\sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\sum^{+\infty}_{k=-\infty}\int^{\frac{2(k+1)\pi}{\omega}}_{\frac{2k\pi}{\omega}}\varphi(\theta)\mathord{.} e^{il\theta\omega}\,d\theta\right).
\]
\Needspace{15\baselineskip}
\noindent F\"uhrt man hier eine neue Integrationsvariabele $x$ durch $\theta\omega = x+2k\pi$ ein und ordnet rechter Hand die Reihenfolge der Summationen um, so entspringt als neue Gestalt der Summenformel:
\[
\sum^{\infty}_{k=-\infty}\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \sum^{+\infty}_{k=-\infty}\sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\frac{1}{2\pi}\int^{2\pi}_{0}\varphi\!\left(\frac{x+2k\pi}{\omega}\right)e^{ilx}\,dx\right).
\]
\Needspace{12\baselineskip}
\noindent Die Richtigkeit dieser Formel geht aber direct hervor aus der \textsc{Fourier}schen Reihe:
\[
\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\frac{1}{2\pi}\int^{2\pi}_{0}\varphi\!\left(\frac{x+2k\pi}{\omega}\right)e^{ilx}\,dx\right).
\]

\begin{flushright}
\textsc{Fricke}.
\end{flushright}
%
\clearpage
\pdfbookmark[1]{Über das Wesen und die Definition der Functionen}{orig01-div-97-0}\SourceLeaf{97}%

\begin{center}
\large [\"UBER DAS WESEN UND DIE DEFINITION DER FUNCTIONEN.]
\end{center}

\begin{center}
\textsc{Gauss} an \textsc{Bessel}, 18. December 1811.
\end{center}

\noindent\hspace*{\parindent}$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ Zuv\"orderst w\"urde ich jemand, der eine neue Function in die Analyse einf\"uhren will, um eine Erkl\"arung bitten, ob er sie schlechterdings bloss auf reelle Gr\"ossen (reelle Werthe des Arguments der Function) angewandt wissen will, und die imagin\"aren Werthe des Arguments gleichsam nur als ein \"Uberbein ansieht --- oder ob er meinem Grundsatze beitrete, dass man in dem Reiche der Gr\"ossen die imagin\"aren $a+b\sqrt{-1}=a+bi$ als gleiche Rechte mit den reellen geniessend ansehen m\"usse. Es ist hier nicht von practischem Nutzen die Rede, sondern die Analyse ist mir eine selbst\"andige Wissenschaft, die durch Zur\"ucksetzung jener fingirten Gr\"ossen ausserordentlich an Sch\"onheit und Rundung verlieren und alle Augenblick Wahrheiten, die sonst allgemein gelten, h\"ochst l\"astige Beschr\"ankungen beizuf\"ugen gen\"othigt sein w\"urde. $\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ Was soll man sich nun bei $\int \varphi x\mathord{.} dx$ f\"ur $x=a+bi$ denken? Offenbar, wenn man von klaren Begriffen ausgehen will, muss man annehmen, dass $x$ durch unendlich kleine Incremente (jedes von der Form $a+\beta i$) von demjenigen Werthe, f\"ur welchen das Integral 0 sein soll, bis zu $x=a+bi$ \"ubergeht und dann alle $\varphi x\mathord{.} dx$ \textls{summirt}. So ist der Sinn vollkommen festgesetzt. Nun aber kann der \"Ubergang auf unendlich viele Arten geschehen: so wie man sich das \textls{ganze Reich aller reellen Gr\"ossen} durch eine unendliche gerade Linie denken kann, so kann man das \textls{ganze Reich aller} Gr\"ossen, reeller und
%
\SourceLeaf{98}%
imagin\"arer Gr\"ossen sich durch eine unendliche Ebene sinnlich machen, worin jeder Punkt, durch Abscisse $=a$, Ordinate $=b$ bestimmt, die Gr\"osse $a+bi$ gleichsam repr\"asentirt. Der stetige \"Ubergang von einem Werthe von $x$ zu einem andern $a+bi$ geschieht demnach durch eine Linie und ist mithin auf unendlich viele Arten m\"oglich. Ich behaupte nun, dass das Integral $\int \varphi x\mathord{.} dx$ nach zweien verschiednen \"Uberg\"angen immer einerlei Werth erhalte, wenn innerhalb des zwischen beiden die \"Uberg\"ange repr\"asentirenden Linien eingeschlossenen Fl\"achenraumes nirgends $\varphi x = \infty$ wird. Dies ist ein sehr sch\"oner Lehrsatz\HistoricalNote{\textsuperscript{*})}{*)}{Eigentlich ist hiebei noch angenommen, dass $\varphi x$ selbst eine einf\"ormige Function von $x$ ist, oder wenigstens f\"ur deren Werthe innerhalb jenes ganzen Fl\"achenraumes nur Ein System von Werten ohne Unterbrechung der Stetigkeit angenommen wird.}, dessen eben nicht schweren Beweis ich bei einer schicklichen Gelegenheit geben werde. Er h\"angt mit sch\"onen andern Wahrheiten, die Entwicklungen in Reihen betreffend, zusammen. Der \"Ubergang nach jedem Punkte l\"asst sich immer ausf\"uhren, ohne jemals eine solche Stelle wo $\varphi x=\infty$ wird zu ber\"uhren. Ich verlange daher, dass man solchen Punkten ausweichen soll, wo offenbar der urspr\"ungliche Grundbegriff von $\int \varphi x\mathord{.} dx$ seine Klarheit verliert und leicht auf Widerspr\"uche f\"uhrt. \"Ubrigens ist zugleich hieraus klar, wie eine durch $\int \varphi x\mathord{.} dx$ erzeugte Function f\"ur einerlei Werthe von $x$ mehrere Werthe haben kann, indem man nemlich beim \"Ubergange dahin um einen solchen Punkt wo $\varphi x=\infty$ entweder gar nicht, oder einmal, oder mehreremale herumgehen kann. Definirt man z.\,B. $\log x$ durch $\int \frac{1}{x}\,dx$, von $x=1$ anzufangen, so kommt man zu $\log x$ entweder ohne den Punkt $x=0$ einzuschliessen oder durch ein- oder mehrmaliges Umgehen desselben; jedesmal kommt dann die Constante $+2\pi i$ oder $-2\pi i$ hinzu: so sind die vielfachen Logarithmen von jeder Zahl ganz klar. Kann $\varphi x$ nie f\"ur einen endlichen Werth von $x$ unendlich werden, so ist das Integral immer nur eine einf\"ormige Function. Diess ist z.\,B. der Fall f\"ur $\varphi x = \dfrac{e^x-1}{x}$, so dass $\int \dfrac{e^x-1}{x}\,dx$ gewiss eine einf\"ormige Function von $x$ ist, deren Werth durch die \textls{immer} convergirende, also immer einen und nur \textls{Einen} Sinn habende Reihe dargestellt wird
\[
x+\tfrac{1}{4}xx+\tfrac{1}{18}x^3+\tfrac{1}{96}x^4+\text{etc.}
\]
\noindent Ich wollte, Herr \textsc{Soldner} h\"atte, da er doch einmal eine neue Function ein%
%
\SourceLeaf{99}%
führen wollte, statt seines li~$x = \int \frac{dx}{\log x}$ lieber jene gewählt, da eine
einförmige Function immer ohne Vergleich als classischer und einfacher anzusehen ist als
eine vielförmige, zumal da $\log x$ selbst schon eine vielförmige Function ist. $\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$

$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ Übrigens glaube ich, dass die Ausdehnung der Untersuchungen auf imaginäre
Argumente zu höchst interessanten Resultaten Anlass geben wird. Doch möchte ich aus den
oben angeführten Gründen lieber die Function $\int \frac{e^x-1}{x}\,dx$ als
$\int \frac{dx}{\log x}$ wählen, weil ich vermuthe, dass erstere concinnere Resultate geben
wird. So zum Beispiel möchte ich sehr gern wissen, ob jene Function oder, was dasselbe ist,
die Reihe

\[
x + \tfrac14 xx + \tfrac{1}{18}x^3 + \text{etc.}
\]

\noindent für gewisse endliche Werthe von $x$ von der Form $a+bi$ wohl $0$ werden kann. Mit
Gewissheit kann ich es noch nicht behaupten, obwohl es mir sehr wahrscheinlich ist. Gibt es
solche Werthe (dann gewiss unendlich viele), so werden diess sehr merkwürdige Grössen sein,
und die ganze Reihe wird sich in unendliche Factoren der Form $(1+2ax+\beta xx)$ zerlegen
lassen. ---

$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$

\Needspace{14\baselineskip}
\begin{center}
BEMERKUNG.
\end{center}

\noindent\hspace*{\parindent}Diese principielle Erörterung über die Theorie der Functionen einer complexen Variabelen
ist, wie aus dem Texte hervorgeht, einem Briefe an \textsc{Bessel} vom 18.\ December 1811
entnommen, der bereits in dem »Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}«
(Leipzig, 1880) veröffentlicht worden ist. Es ist übrigens wahrscheinlich, dass die von
\textsc{Gauss} hier entwickelte Auffassung ihm bereits lange vor Abfassung des fraglichen
Briefes geläufig war. Eben auf Grund dieser Anschauungen wird \textsc{Gauss} z.\,B.\ die
vermuthlich einer weit früheren Periode angehörenden Untersuchungen in der zweiten Hälfte
des Art.\ 12 vom »Arithmetisch-geometrischen Mittel« (ges.\ Werke III p.\ 378) angestellt
haben. \hfill \textsc{Fricke}.
%
\clearpage
\pdfbookmark[1]{Untersuchungen über die transcendenten Functionen}{orig01-div-100-0}\SourceLeaf{100}%

\begin{center}
\large UNTERSUCHUNGEN\\
ÜBER DIE TRANSCENDENTEN FUNCTIONEN, DIE AUS DEM\\
INTEGRAL $\displaystyle\int \frac{dx}{\BareRoot{(1+x^3)}}$ IHREN URSPRUNG HABEN.
\end{center}

\noindent\hspace*{\parindent}Man bezeichne den Werth des Integrals $\int \frac{dx}{\BareRoot{(1+x^3)}}$ von $x=-1$ bis zu
$x=z$ allgemein durch $\Pi z$; umgekehrt, wenn $\Pi z=y$, setze man $z=\boldsymbol{P}y$.
Dann ist $\boldsymbol{P}$ eine einförmige und zwar periodische Function von $y$, welche
durch folgendes Schema sinnlich gemacht werden kann:

\begin{center}
\GaussFigure{o01-002}{
}
\end{center}

\noindent $y$ sind die Abscissen, $\boldsymbol{P}y$ die Ordinaten.

Den Werth von $\Pi z$, $z=0$ gesetzt, bezeichnen wir durch $\psi$ (näherungsweise
$=1{,}402186$). Dann ist $6\psi$ allgemein die Grösse der Periode, d.\,i.\
$\boldsymbol{P}\varphi=\boldsymbol{P}(\varphi+6k\psi)$, wenn $k$ irgend eine ganze Zahl
bedeutet.
%
\clearpage
\SourceLeaf{101}%

\[
\boldsymbol{P}(0)=-1,\qquad \boldsymbol{P}\varphi=\boldsymbol{P}(-\varphi),\qquad
\boldsymbol{P}\psi=0,\qquad \boldsymbol{P}(2\varphi)=2,\qquad \boldsymbol{P}(3\psi)=\infty,
\]
\[
\boldsymbol{P}(\varphi+3\psi)=\frac{2-\boldsymbol{P}(\varphi)}{1+\boldsymbol{P}(\varphi)},
\qquad \boldsymbol{P}(1\tfrac12\psi)=\sqrt{3}-1.
\]

\noindent Wenn
\[
\boldsymbol{P}\varphi=s,\qquad \boldsymbol{P}(\varphi+2\psi)=c,
\]
\noindent so ist
\[
s\,s\,c\,c=4s+4c,\qquad c=\frac{2(1+\sqrt{1+s^3})}{s\,s},
\]
\[
\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})=
\frac{2+s s^{\prime}(s+s^{\prime})-\tfrac12(c s s-2)(c^{\prime} s^{\prime} s^{\prime}-2)}{(s-s^{\prime})^2},
\]
\[
\boldsymbol{P}(3\psi+\varphi-\varphi^{\prime})=
\frac{2+s s^{\prime}(s+s^{\prime})+\tfrac12(c s s-2)(c^{\prime} s^{\prime} s^{\prime}-2)}{(s-s^{\prime})^2}.
\]

\Needspace{10\baselineskip}
Die vorigen Sätze gelten für die angezeigte Bedeutung unserer Begriffe. Allein lassen wir
$\Pi z$ den Werth des Integrals $\int \frac{dx}{\BareRoot{(1+x^3)}}$ von $x=-1$ bis $x=z-1$
bedeuten (welches sinnlich gemacht wird, wenn man die Abscissenlinie um 1 herunterrückt),
so wird:

\[
\boldsymbol{P}(0)=0,\quad \boldsymbol{P}\psi=1,\quad \boldsymbol{P}(2\psi)=3,\quad
\boldsymbol{P}(3\psi)=\infty,\quad \boldsymbol{P}(3\psi-\varphi)=\frac{3}{\boldsymbol{P}(\psi)},
\]
\[
\boldsymbol{P}(2\varphi)=
\frac{12\boldsymbol{P}\varphi\left(\boldsymbol{P}(\varphi)^2-3\boldsymbol{P}\varphi+3\right)}
{\left(\boldsymbol{P}(\varphi)^2-3\right)^2},
\]
\[
\boldsymbol{P}(\varphi+\varphi^{\prime})=
\frac{\begin{gathered}3(s+s^{\prime})s s^{\prime}-18 s s^{\prime}+9(s+s^{\prime})\\{}+6\sqrt{(s^3-3ss+3s)(s^{\prime3}-3s^{\prime}s^{\prime}+3s^{\prime})}\end{gathered}}{(ss^{\prime}-3)^2}.
\]

\Needspace{5\baselineskip}
\[
\Pi(1+z)=\psi+z-\frac14\cdot\frac12 z^4+\frac17\cdot\frac{1.3}{2.4}z^7
-\frac{1}{10}\cdot\frac{1.3.5}{2.4.6}z^{10}+\cdots,
\]
\[
\Pi(1+z)=3\psi-2\sqrt{z}\left(\frac1z-\frac17\cdot\frac12\frac{1}{z^4}
+\frac{1}{13}\cdot\frac{1.3}{2.4}\cdot\frac{1}{z^7}-\cdots\right),
\]
\[
\psi=1{,}4021822
\]
\[
\log\psi=0{,}1468045
\]
\[
\log\mathrm{hyp}\,\psi=0{,}3380399.
\]

%
\Needspace{14\baselineskip}
\SourceLeaf{102}%
\begin{center}
BEMERKUNGEN ZU DEN UNTERSUCHUNGEN ÜBER DIE AUS DEM INTEGRAL
$\displaystyle\int\frac{dx}{\BareRoot{(1+x^3)}}$ ENTSPRINGENDEN FUNCTIONEN.
\end{center}

\noindent\hspace*{\parindent}Zufolge einer Tagebuchnotiz hat \textsc{Gauss} die Inversion des hier behandelten
Integrals in die am Schlusse gewonnene Potenzreihe bereits am 9.\ September 1796 durchgeführt.

Der entwickelte Ansatz steht zur \textsc{Weierstrass}’schen Theorie in entsprechender
Beziehung, wie die Untersuchung des lemniscatischen Integrals zur \textsc{Jacobi}schen
Theorie. Liefert letzteres Integral den sogen. »harmonischen« Fall des elliptischen
Gebildes, so hat man es hier mit dem »aequianharmonischen« Falle zu thun.

Die \textsc{Gauss}’schen Angaben gehen sämmtlich leicht aus dem Additionstheorem
für $\boldsymbol{P}(\varphi)$ hervor, d.\,i. aus der oben für
$\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})$ gegebenen Formel, welche, etwas anders geschrieben, so lautet:
\[
\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})=
\frac{\begin{gathered}\boldsymbol{P}(\varphi)\boldsymbol{P}(\varphi^{\prime})
(\boldsymbol{P}(\varphi)+\boldsymbol{P}(\varphi^{\prime}))\\{}
+2-2\sqrt{1+\boldsymbol{P}(\varphi)^3}\sqrt{1+\boldsymbol{P}(\varphi^{\prime})^3}\end{gathered}}
{(\boldsymbol{P}(\varphi)-\boldsymbol{P}(\varphi^{\prime}))^2},
\]
\noindent und welche \textsc{Gauss} zweifellos auf dem auch beim Lemniscatenintegral befolgten
Wege, d.\,i. vermöge des ursprünglichen \textsc{Euler}schen Gedankenganges gewonnen hat.
Übrigens kommt diese Formel unmittelbar auf das Additionstheorem der
\textsc{Weierstrass}’schen Function $\wp(u)$ für $g_2=0$, $g_3=-4$ zurück.

\Needspace{12\baselineskip}
Aus dem Additionstheorem ergeben sich leicht die Formeln:
\[
\boldsymbol{P}(2\varphi+3\psi)=\frac{\boldsymbol{P}(\varphi)(\boldsymbol{P}(\varphi)^3-8)}
{4(\boldsymbol{P}(\varphi)^3+1)},
\]
\[
\boldsymbol{P}(3\varphi)=\frac{\boldsymbol{P}(\varphi)^9-96\boldsymbol{P}(\varphi)^6+48\boldsymbol{P}(\varphi)^3+64}
{9\boldsymbol{P}(\varphi)^2(\boldsymbol{P}(\varphi)^3+4)^2}.
\]
\noindent Mit Hülfe dieser Gleichungen entwickelt man von $\boldsymbol{P}(0)=-1$,
$\boldsymbol{P}(\psi)=0$ aus ohne Mühe die weiteren \textsc{Gauss}’schen Angaben.\hfill\textsc{Fricke.}
%
\clearpage
\pdfbookmark[1]{Inversion des elliptischen Integrals erster Gattung}{orig01-div-103-0}\SourceLeaf{103}%

\begin{center}
\large [INVERSION DES ELLIPTISCHEN INTEGRALS ERSTER GATTUNG.]
\end{center}

\bigskip

\noindent\hspace*{\parindent}De functione transcendente $\displaystyle\int\frac{dx}{\BareRoot{(1-xx)(1-\mu xx)}}=\varphi$, ubi statuimus \mbox{$x=f\varphi$}.

Ponendo $\log x = y$, habemus

\[ \frac{x\,dy}{d\varphi} = \BareRoot{(1-xx)(1-\mu xx)}, \]

\[ \frac{ddy}{d\varphi^2} = -\frac{dx}{x\,d\varphi}\cdot\frac{dy}{d\varphi} - \frac{x\,dx}{(1-xx)\,d\varphi}\cdot\frac{dy}{d\varphi} - \frac{\mu x\,dx}{(1-\mu xx)\,d\varphi}\cdot\frac{dy}{d\varphi}, \]

\[ \frac{ddy}{d\varphi^2} = -\frac{(1-xx)(1-\mu xx)}{xx} - (1-\mu xx) - \mu(1-xx), \]

\[ \frac{ddy}{d\varphi^2} = -\frac{1}{xx} + \mu xx. \]

\noindent Sit

\[ \int\frac{d\varphi}{xx} = t, \qquad \int \mu xx\,d\varphi = u, \]

\noindent eritque

\[ \frac{dy}{d\varphi} = u - t. \]

\noindent Sit porro

\[ \int u\,d\varphi = v, \qquad \int t\,d\varphi = w, \]

\noindent eritque

\[ y = v - w. \]

\noindent Faciemus

\[ e^{-w} = P\varphi, \qquad e^{-v} = Q\varphi, \]

\[ PP^{\prime\prime} = P^{\prime}P^{\prime} - QQ, \qquad QQ^{\prime\prime} = Q^{\prime}Q^{\prime} - \mu PP. \]

\[ P = \varphi - \tfrac{1}{6}(1+\mu)\varphi^3 + \tfrac{1}{120}(1+4\mu+\mu\mu)\varphi^5 - \cdots, \]

\[\begin{aligned} Q &= 1+\ast-\tfrac{1}{12}\mu\varphi^4+\tfrac{1}{90}(\mu+\mu\mu)\varphi^6\\&\quad-\tfrac{1}{10080}(8\mu+17\mu\mu+8\mu^3)\varphi^8-\cdots.\end{aligned}\]

\bigskip

%
\Needspace{16\baselineskip}
\SourceLeaf{104}%

\begin{center}
BEMERKUNGEN ZUR INVERSION DES ELLIPTISCHEN INTEGRALS ERSTER GATTUNG.
\end{center}

\noindent\hspace*{\parindent}Diese Notiz, deren Entstehungszeit man vermuthlich nach einer Tagebuchangabe vom 6.\ Mai 1800 »Theoriam quantitatum transcendentium $\int\frac{dx}{\BareRoot{(1-a xx)(1-\beta xx)}}$ ad summam universalitatem perduximus« wird festsetzen dürfen, gehört zu den interessantesten Entwicklungen, welche \textsc{Gauss} im Gebiete der elliptischen Functionen angestellt hat. Im Hinblick auf Problemstellung und Bezeichnungsweise schliesst sich dieselbe an die Untersuchungen »Elegantiores integralis $\int\frac{dx}{\BareRoot{(1-x^4)}}$ proprietates« (ges. Werke III p.\,404 ff.) an, welche der frühesten Periode der Beschäftigung mit den lemniscatischen Functionen angehören. Andrerseits hat sich \textsc{Gauss} 1799 mit der Inversion des allgemeinen Integrals erster Gattung $\int\frac{du}{\BareRoot{(1+\mu\mu\sin u^2)}}$ beschäftigt.

Sachlich wird die hier vorliegende Entwicklung durch den oben abgedruckten Brief von \textsc{Gauss} an \textsc{Bessel} in sehr interessanter Weise beleuchtet. \textsc{Gauss} betont daselbst wiederholt die Bedeutung der ganzen transcendenten Functionen. Hier wird in eleganter Entwicklung die Function $f\varphi$, welche später von \textsc{Jacobi} mit $\sin\mathrm{am}\,\varphi$ bezeichnet wurde, als Quotient zweier Functionen $P\varphi$ und $Q\varphi$ dargestellt, welche \textsc{Gauss} unzweifelhaft in ihrer Eigenschaft als \textls{ganze} transcendente Functionen gekannt hat.

Es sei noch die Bemerkung gestattet, dass die Functionen $P, Q$, welche \textsc{Gauss} hier einführt, keine anderen sind als diejenigen, welche späterhin \textsc{Weierstrass} in Anknüpfung an \textsc{Abel}s Arbeiten mit der Bezeichnung $\mathrm{Al}(\varphi)_1$ und $\mathrm{Al}(\varphi)_0$ belegte.

\hfill \textsc{Fricke}.

\bigskip

%
\clearpage
\pdfbookmark[1]{Theorema elegantissimum}{orig01-div-105-0}\SourceLeaf{105}%

\begin{center}
\large THEOREMA ELEGANTISSIMUM.
\end{center}

\bigskip

\noindent\hspace*{\parindent}Sit

\[ 1+\tfrac{1}{2}\cdot\tfrac{1}{2}xx+\tfrac{1}{2}\cdot\tfrac{1}{2}\cdot\tfrac{3}{4}\cdot\tfrac{3}{4}x^4+\tfrac{1}{2}\cdot\tfrac{1}{2}\cdot\tfrac{3}{4}\cdot\tfrac{3}{4}\cdot\tfrac{5}{6}\cdot\tfrac{5}{6}x^6+\text{etc.} = fx, \]

\[ \tfrac{1}{2}x+\tfrac{1}{2}\cdot\tfrac{3}{2}\cdot\tfrac{3}{4}x^3+\tfrac{1}{2}\cdot\tfrac{3}{2}\cdot\tfrac{3}{4}\cdot\tfrac{5}{4}\cdot\tfrac{5}{6}x^5+\text{etc.} = f^{\prime}x, \]

\noindent eritque

\[ \sin\varphi\, f\sin\varphi\, f^{\prime}\cos\varphi + \cos\varphi\, f\cos\varphi\, f^{\prime}\sin\varphi = \frac{2}{\pi\sin\varphi\cos\varphi}. \]

\bigskip

\bigskip

\begin{center}
BEMERKUNGEN ZUM »THEOREMA ELEGANTISSIMUM«.
\end{center}

\noindent\hspace*{\parindent}Dieses Theorem hat \textsc{Gauss} auf die letzte Seite seines Handexemplars von »\textsc{Euler}, Methodus inveniendi curvas Maximi Minimive proprietate gaudentes« geschrieben. Der Satz fand hier Aufnahme wegen der eleganten Gestalt der Schlussformel, welche offenbar \textsc{Gauss} selbst frappirte. In der Sache handelt es sich um eine der einfachsten Differentialrelationen aus der Theorie des arithmetisch-geometrischen Mittels, wie sich mit Hülfe einiger weniger Formeln aus Art.\,13 und 14 des »Arithmetisch-geometrischen Mittels« (cf. ges. Werke III p.\,379 ff.) zeigen lässt. Es erweist sich nämlich $fx$ als die \textsc{Gauss}ische Reihe $F(\tfrac{1}{2},\tfrac{1}{2},1;x^2)$, so dass man auf Grund der beiden letzten Formeln p.\,381 l.\,c. setzen kann:

\[ x=\sin\varphi=\frac{b}{a}, \qquad \sqrt{1-x^2}=\cos\varphi=\frac{c}{a}, \]

\[ f\sin\varphi=\frac{a}{M( a,c)}, \qquad f\cos\varphi=\frac{a}{M( a,b)}. \]

\noindent Das hier aufgestellte Theorem kleidet sich daraufhin nach einer einfachen Zwischenrechnung in die Gestalt:

\[ \frac{b^2\mathord{.} d\log\dfrac{a}{M( a,b)}}{d\log\dfrac{c}{a}} - \frac{c^2\mathord{.} d\log\dfrac{a}{M( a,c)}}{d\log\dfrac{a}{b}} = \frac{2}{\pi}\,M( a,b)\,M( a,c), \]

\noindent eine Formel, die eine einfache Folge der ersten Gleichungen p.\,380 l.\,c. ist.

\hfill \textsc{Fricke}.

\bigskip

\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_original_02}
\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\GaussNewcommand{\thefootnote}{*)}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\StepDown}[2]{\raisebox{-#1em}{$\displaystyle #2$}}
\GaussNewcommand{\TriLetter}[1]{\tikz[baseline=-.55ex,x=1ex,y=1ex,line width=.35pt]{\draw (0,0)--(2.1,2.1)--(4.2,0)--cycle;\node[inner sep=0pt] at (2.1,.65) {$\scriptstyle #1$};}}
\GaussNewcommand{\Arc}[1]{\overset{\frown}{#1}}
\GaussNewcommand{\HistAngle}{\mathord{\tikz[baseline=-.3ex,x=1ex,y=1ex,line width=.35pt]{\draw (1.35,1.0)--(0,.5)--(1.35,0);\draw (.18,1.18) .. controls (.85,.95) and (.85,.05) .. (.18,-.18);}}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[1]{Weitere Fragmente über das Pentagramma mirificum}{orig03-div-113-0}\SourceLeaf{113}

\begin{center}\textbf{[WEITERE FRAGMENTE ÜBER DAS PENTAGRAMMA MIRIFICUM.]}\end{center}

\begin{center}\rule{1.5cm}{.4pt}\end{center}

\begin{center}[9.]\end{center}

Die Exponenten der Verjüngung der Hauptaxen der centralen Projectionsellipse sind:

\[
\sqrt{\dfrac{G^{\prime}-1}{G^{\prime}}} = \dfrac{2G^{\prime}-1}{\sqrt{\alpha\beta\gamma\delta\varepsilon}} \quad \text{für die erste Axe } \dfrac{1}{\sqrt{G^{\prime}}},
\]
\[
\sqrt{\dfrac{G^{\prime\prime}-1}{G^{\prime\prime}}} = \dfrac{2G^{\prime\prime}-1}{\sqrt{\alpha\beta\gamma\delta\varepsilon}} \quad \text{für die zweite Axe } \dfrac{1}{\sqrt{G^{\prime\prime}}},
\]
oder weil

\[
GG^{\prime}G^{\prime\prime} = -\tfrac14 \alpha\beta\gamma\delta\varepsilon,
\]
\[
(G-1)(G^{\prime}-1)(G^{\prime\prime}-1) = -\tfrac14,
\]
\[
(2G-1)(2G^{\prime}-1)(2G^{\prime\prime}-1) = -\alpha\beta\gamma\delta\varepsilon
\]
[gilt], die Verjüngung der projicirten Axen $= \dfrac{1}{1-2G}$.

Es ist vortheilhaft, neben den vorigen Grössen $G$, $G^{\prime}$, $G^{\prime\prime}$ auch die Wurzeln der Gleichung:

\[
\frac{u^3+u}{uu-1} = \sqrt{\alpha\beta\gamma\delta\varepsilon}
\]
einzuführen. Sind dieselben $\xi$, $\eta$, $\zeta$, so ist:

\[
\xi+\eta+\zeta = -\xi\eta\zeta = \sqrt{\alpha\beta\gamma\delta\varepsilon},
\]
\[
\xi\eta+\eta\zeta+\zeta\xi = 1,
\]

\SourceLeaf{114}
\[
G = \frac{\zeta\zeta}{\zeta\zeta-1} \quad \text{oder} \quad \zeta = \sqrt{\frac{G}{G-1}},
\]
\[
G^{\prime} = \frac{\xi\xi}{\xi\xi-1} \quad \text{oder} \quad \xi = \sqrt{\frac{G^{\prime}}{G^{\prime}-1}},
\]
\[
G^{\prime\prime} = \frac{\eta\eta}{\eta\eta-1} \quad \text{oder} \quad \eta = \sqrt{\frac{G^{\prime\prime}}{G^{\prime\prime}-1}}.
\]

\Needspace{8\baselineskip}Auf das innere Pentagon (das sphärische) beziehen sich die Coordinaten:

\[
\frac{\dfrac{x}{\xi}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}}, \quad
\frac{\dfrac{y}{\eta}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}}, \quad
\frac{\dfrac{z}{\zeta}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}};
\]
auf das folgende innere würde sich beziehen:

\[
\frac{\dfrac{x}{\xi\xi}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}, \quad
\frac{\dfrac{y}{\eta\eta}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}, \quad
\frac{\dfrac{z}{\zeta\zeta}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}
\]
u.\,s.\,f. Für das äussere hingegen sind die Coordinaten:

\[
\frac{\xi x}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}}, \quad
\frac{\eta y}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}}, \quad
\frac{\zeta z}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}},
\]
u.\,s.\,f.

Für unser Beispiel, wo $\alpha\beta\gamma\delta\varepsilon = 20$ ist, sind die Zahlwerthe:

\[
\xi = 3{,}9276268 \qquad \eta = 1{,}3735071 \qquad \zeta = -0{,}8289980.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\Needspace{12\baselineskip}\begin{center}[10.]\end{center}

$\lambda$, $\mu$ Verjüngungscoefficienten (negative Brüche).

\[
\begin{aligned}
a,\; a\lambda,\; a\lambda\lambda,\; a\lambda^3,\; \ldots \\
b,\; b\mu,\; b\mu\mu,\; b\mu^3,\; \ldots
\end{aligned}
\Bigg\} \begin{gathered}\text{successive Hauptaxen}\\\text{der Projectionsellipsen.}\end{gathered}
\]

$a\xi+b\eta i$, $a\xi^{\prime}+b\eta^{\prime} i$ u.\,s.\,w. die fünf Polygonpunkte (in Sternform).

$\lambda$, $\mu$, $\nu$ Wurzeln der Gleichung

\[
\frac{\lambda\lambda+1}{\lambda^3-\lambda} = \frac{\mu\mu+1}{\mu^3-\mu} = \frac{\nu\nu+1}{\nu^3-\nu} = \sqrt{\alpha\beta\gamma\delta\varepsilon} = \frac{1}{\omega}.
\]

\SourceLeaf{115}

\[
\lambda+\mu+\nu=\lambda\mu\nu=\omega,
\]
\[
\lambda\mu+\mu\nu+\nu\lambda+1=0,
\]
\[
\lambda\lambda+\mu\mu+\nu\nu=\omega\omega+2.
\]
\[
\lambda=\operatorname{tang}\boldsymbol{L}, \qquad \mu=\operatorname{tang}\boldsymbol{M}, \qquad \nu=\operatorname{tang}\boldsymbol{N},
\]
\[
\boldsymbol{L}+\boldsymbol{M}+\boldsymbol{N}=0.
\]

In unserm Beispiele:
\[
\boldsymbol{L}=-14^{0}17^{\prime}4^{\prime\prime}, \qquad \boldsymbol{M}=-36^{0}3^{\prime}26^{\prime\prime}, \qquad \boldsymbol{N}=50^{0}20^{\prime}30^{\prime\prime}.
\]
\[
G^{\prime}=\frac{1}{1-\lambda\lambda}=\frac{\cos \boldsymbol{L}^{2}}{\cos 2\boldsymbol{L}},
\]
\[
G^{\prime\prime}=\frac{1}{1-\mu\mu}=\frac{\cos \boldsymbol{M}^{2}}{\cos 2\boldsymbol{M}},
\]
\[
G\phantom{^{\prime}}=\frac{1}{1-\nu\nu}=\frac{\cos \boldsymbol{N}^{2}}{\cos 2\boldsymbol{N}},
\]
\[
(1-\lambda\lambda)\xi\xi^{\prime}+(1-\mu\mu)\eta\eta^{\prime}+(1-\nu\nu)=0,
\]
\[
\left(\lambda+\frac{1}{\lambda}\right)\xi\xi^{\prime}+\left(\mu+\frac{1}{\mu}\right)\eta\eta^{\prime}+\left(\nu+\frac{1}{\nu}\right)=0,
\]
\[
\left(\lambda-\frac{1}{\lambda}\right)\xi\xi^{\prime\prime}+\left(\mu-\frac{1}{\mu}\right)\eta\eta^{\prime\prime}+\left(\nu-\frac{1}{\nu}\right)=0,
\]
\[
\frac{\lambda\lambda+1}{\lambda\lambda}\,\xi\xi^{\prime\prime}+\frac{\mu\mu+1}{\mu\mu}\,\eta\eta^{\prime\prime}+\frac{\nu\nu+1}{\nu\nu}=0,
\]
\[
\frac{\xi\xi^{\prime}}{\sin 2\boldsymbol{L}}+\frac{\eta\eta^{\prime}}{\sin 2\boldsymbol{M}}+\frac{1}{\sin 2\boldsymbol{N}}=0,
\]
\[
\frac{\xi\xi^{\prime\prime}}{\operatorname{tang} 2\boldsymbol{L}}+\frac{\eta\eta^{\prime\prime}}{\operatorname{tang} 2\boldsymbol{M}}+\frac{1}{\operatorname{tang} 2\boldsymbol{N}}=0.
\]

Die vier Punkte $\lambda\xi+\mu\eta i$, $\xi^{\prime}+\eta^{\prime}i$, $\xi^{\prime\prime}+\eta^{\prime\prime}i$, $\lambda\xi^{\prime\prime\prime}+\mu\eta^{\prime\prime\prime}i$ liegen in einer geraden
Linie, und ebenso vier andere Combinationen von je vier anderen Punkten.

\[
\frac{\lambda\lambda+1}{\lambda}(\xi^{\prime\prime\prime}-\xi)\xi^{\prime\prime\prime\prime}=\frac{\mu\mu+1}{\mu}(\eta-\eta^{\prime\prime\prime})\eta^{\prime\prime\prime\prime},
\]
\[
\frac{\lambda\lambda+1}{\lambda\lambda}(\xi^{\prime}-\xi^{\prime\prime})\xi^{\prime\prime\prime\prime}=\frac{\mu\mu+1}{\mu\mu}(\eta^{\prime\prime}-\eta^{\prime})\eta^{\prime\prime\prime\prime}.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\SourceLeaf{116}

\clearpage\begin{center}[11.]\end{center}

\noindent\begin{minipage}[t]{.46\textwidth}
\vspace{0pt}
\[
\begin{gathered}
\beta+\varepsilon+\lambda=\boldsymbol{A}, \\
\gamma+\alpha+\lambda=\boldsymbol{B}, \\
\delta+\beta+\lambda=\boldsymbol{C}, \\
\varepsilon+\gamma+\lambda=\boldsymbol{D}, \\
\alpha+\delta+\lambda=\boldsymbol{E},
\end{gathered}
\]

\[
\begin{gathered}
\gamma+\delta+\lambda=\boldsymbol{A}^{\prime}, \\
\delta+\varepsilon+\lambda=\boldsymbol{B}^{\prime}, \\
\varepsilon+\alpha+\lambda=\boldsymbol{C}^{\prime}, \\
\alpha+\beta+\lambda=\boldsymbol{D}^{\prime}, \\
\beta+\gamma+\lambda=\boldsymbol{E}^{\prime},
\end{gathered}
\]

\end{minipage}\hfill\begin{minipage}[t]{.50\textwidth}
\vspace{0pt}
\begin{center}\resizebox{5.1cm}{!}{
\GaussFigure{o03-001}{\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\coordinate (A) at (177,347);
\coordinate (B) at (522,101);
\coordinate (C) at (894,390);
\coordinate (D) at (739,738);
\coordinate (E) at (232,706);
\draw (A) -- (B);
\draw (B) -- (C);
\draw (C) -- (D);
\draw (D) -- (E);
\draw (E) -- (A);
\draw (A) -- (C);
\draw (A) -- (D);
\draw (B) -- (E);
\draw (B) -- (D);
\draw (C) -- (E);
\node at (135,347) {$A$};
\node at (517,70) {$B$};
\node at (922,385) {$C$};
\node at (760,756) {$D$};
\node at (195,738) {$E$};
\node at (360,272) {$d$};
\node at (510,280) {$\beta$};
\node at (666,286) {$e$};
\node at (302,384) {$\alpha$};
\node at (706,424) {$\gamma$};
\node at (508,456) {$\lambda$};
\node at (248,493) {$c$};
\node at (356,566) {$\varepsilon$};
\node at (756,533) {$a$};
\node at (626,588) {$\delta$};
\node at (480,655) {$b$};
\end{tikzpicture}}
}\end{center}

\[
\begin{gathered}
c+d+\alpha=\mathfrak{A}, \\
d+e+\beta=\mathfrak{B}, \\
e+a+\gamma=\mathfrak{C}, \\
a+b+\delta=\mathfrak{D}, \\
b+c+\varepsilon=\mathfrak{E},
\end{gathered}
\]
\end{minipage}

\[
a+b+c+d+e=s,
\]
\[
\alpha+\beta+\gamma+\delta+\varepsilon=\sigma,
\]
\[
\boldsymbol{A}+\boldsymbol{B}+\boldsymbol{C}+\boldsymbol{D}+\boldsymbol{E}=\boldsymbol{S}=\boldsymbol{A}^{\prime}+\boldsymbol{B}^{\prime}+\boldsymbol{C}^{\prime}+\boldsymbol{D}^{\prime}+\boldsymbol{E}^{\prime},
\]
\[
\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\mathfrak{D}+\mathfrak{E}=\mathfrak{S},
\]
\[
\boldsymbol{S}=2\sigma+5\lambda=\boldsymbol{S}^{\prime},
\]
\[
\mathfrak{S}=\sigma+2s, \qquad \omega=s+\sigma+\lambda.
\]

Proportionalitäten:
\[
a\boldsymbol{A}=(e+\gamma)(b+\delta),
\]
\[
b\boldsymbol{B}=(a+\delta)(c+\varepsilon),
\]
\[
c\boldsymbol{C}=(b+\varepsilon)(d+\alpha),
\]
\[
d\boldsymbol{D}=(c+\alpha)(e+\beta),
\]
\[
e\boldsymbol{E}=(d+\beta)(a+\gamma),
\]

\SourceLeaf{117}
alle aus dem Princip, dass die Producte aus den von einander abgekehrten (bloss
gemeinschaftliche Spitze habenden, oder noch concinner, keine gemeinschaftliche Seite
habenden) Dreiecken, in welche ein Viereck durch die Diagonalen zerlegt wird, gleich sind.

Die allgemeine barycentrische Gleichung zwischen vier Punkten, z.\,B. $(A)$, $(B)$, $(C)$,
$(D)$ ist:
\[
\TriLetter{A}\,(A)+\TriLetter{B}\,(B)+\TriLetter{C}\,(C)+\TriLetter{D}\,(D)=0,
\]
wo $\TriLetter{A}$ das Dreieck $BCD$, $\TriLetter{B}$ das Dreieck $CDA$
u.\,s.\,w. (mit Rücksicht auf [das] Zeichen) vorstellt. In unserm Fall wird, wenn man zu
obigen Bezeichnungen noch setzt:
\[
\boldsymbol{A}^{*}=\alpha+\gamma+\delta+a+\lambda, \quad \text{u.\,s.\,w.}
\]
\[
\boldsymbol{A}^{*}=\omega-\mathfrak{B}-\mathfrak{E}, \quad \text{u.\,s.\,w.},
\]
der Typus der Gleichung zwischen vier Punkten:
\[
\mathfrak{C}(A)+\boldsymbol{D}^{*}(C)=\boldsymbol{A}^{*}(B)+\mathfrak{B}(D),
\]
wo $(A)$ den betreffenden Eckpunkt des äussern Pentagons ausdrückt, oder:
\[
\begin{gathered}\mathfrak{C}(A)+(\omega-\mathfrak{E}-\mathfrak{C})(C)\\=(\omega-\mathfrak{B}-\mathfrak{E})(B)+\mathfrak{B}(D)\\=(\omega-\mathfrak{E})(e),\end{gathered}
\]
wo $(e)$ den betreffenden Punkt des inneren Pentagons ausdrückt.

\begin{center}\rule{3cm}{.4pt}\end{center}

\begin{center}\resizebox{7cm}{!}{
\GaussFigure{o03-002}{\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\small}]
\coordinate (A) at (158,408);
\coordinate (B) at (673,96);
\coordinate (C) at (1039,413);
\coordinate (D) at (784,885);
\coordinate (E) at (258,787);
\draw (A) -- (B);
\draw (B) -- (C);
\draw (C) -- (D);
\draw (D) -- (E);
\draw (E) -- (A);
\draw (A) -- (C);
\draw (A) -- (D);
\draw (B) -- (E);
\draw (B) -- (D);
\draw (C) -- (E);
\node at (118,400) {$A$};
\node at (662,65) {$B$};
\node at (1071,403) {$C$};
\node at (803,916) {$D$};
\node at (213,814) {$E$};
\node at (415,330) {$\delta$};
\node at (604,339) {$\scriptstyle b-\delta-\varepsilon$};
\node at (797,337) {$\varepsilon$};
\node at (332,443) {$\scriptstyle a-\gamma-\delta$};
\node at (819,445) {$\scriptstyle c-\varepsilon-\alpha$};
\node at (565,522) {$\lambda$};
\node at (267,596) {$\gamma$};
\node at (414,666) {\scalebox{.86}[1]{$\scriptstyle e-\beta-\gamma$}};
\node at (491,747) {$\beta$};
\node at (636,681) {$\scriptstyle d-\alpha-\beta$};
\node at (834,612) {$\alpha$};
\end{tikzpicture}}
}\end{center}

\[
\boldsymbol{A}c\varepsilon+\boldsymbol{C}c(b-\varepsilon)=\boldsymbol{B}b(c-\varepsilon)+\boldsymbol{D}b\varepsilon,
\]
\[
\boldsymbol{B}d\alpha+\boldsymbol{D}d(c-\alpha)=\boldsymbol{C}c(d-\alpha)+\boldsymbol{E}c\alpha,
\]
\[
\boldsymbol{C}e\beta+\boldsymbol{E}e(d-\beta)=\boldsymbol{D}d(e-\beta)+\boldsymbol{A}d\beta,
\]
\[
\boldsymbol{D}a\gamma+\boldsymbol{A}a(e-\gamma)=\boldsymbol{E}e(a-\gamma)+\boldsymbol{B}e\gamma,
\]
\[
\boldsymbol{E}b\delta+\boldsymbol{B}b(a-\delta)=\boldsymbol{A}a(b-\delta)+\boldsymbol{C}a\delta,
\]

\SourceLeaf{118}

\[
\lambda\alpha=(c-\alpha)(d-\alpha)-(e+b-\beta-\gamma-\delta-\varepsilon)\alpha,
\]
\[
\lambda \beta=(d-\beta)(e-\beta)-(a+c-\gamma-\delta-\varepsilon-\alpha)\beta,
\]
\[
\lambda \gamma=(e-\gamma)(a-\gamma)-(b+d-\delta-\varepsilon-\alpha-\beta)\gamma,
\]
\[
\lambda \delta=(a-\delta)(b-\delta)-(c+e-\varepsilon-\alpha-\beta-\gamma)\delta,
\]
\[
\lambda \varepsilon=(b-\varepsilon)(c-\varepsilon)-(d+a-\alpha-\beta-\gamma-\delta)\varepsilon,
\]
oder in den folgenden Zeichen
\[
\lambda(0)=(8+9)(1+2)-0(3+7)
\]
oder, wenn
\[
\alpha+\beta+\gamma+\delta+\varepsilon=\sigma, \qquad a+b+c+d+e=s
\]
gesetzt wird,
\[
cd=(s+\lambda-\sigma-a)\alpha,
\]
\[
de=(s+\lambda-\sigma-b)\beta,
\]
\[
ea=(s+\lambda-\sigma-c)\gamma,
\]
\[
ab=(s+\lambda-\sigma-d)\delta,
\]
\[
bc=(s+\lambda-\sigma-e)\varepsilon.
\]

Also [ergibt sich]
\[
\lambda=\omega-s+\frac{cd}{\omega-a}+\frac{de}{\omega-b}+\frac{ea}{\omega-c}+\frac{ab}{\omega-d}+\frac{bc}{\omega-e},
\]
\[
=\frac{acd}{\omega\omega-\omega a}+\frac{bde}{\omega\omega-\omega b}+\frac{cea}{\omega\omega-\omega c}+\frac{dab}{\omega\omega-\omega d}+\frac{ebc}{\omega\omega-\omega e}.
\]

Folglich, $ab+bc+cd+de+ea=\boldsymbol{S}$ und $a\alpha+b\beta+c\gamma+d\delta+e\varepsilon=\Sigma$ gesetzt,
\[
\boldsymbol{S}=\sigma(s+\lambda-\sigma)-\Sigma.
\]

Der Inhalt des äussern Polygons ist $=s+\lambda-\sigma=\omega$; also
\[
\boldsymbol{S}=\sigma\omega-\Sigma.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage\SourceLeaf{119}
\begin{center}\bfseries BEMERKUNGEN ZU DEN ELF\\PENTAGRAMM-FRAGMENTEN.\end{center}

Die zahlreichen Entwicklungen und Notizen über das »Pentagramma mirificum«, welche sich in
\textsc{Gauss}' Nachlass vorgefunden haben, stammen aus sehr verschiedenen Zeiten und zeigen eine
vielfach wechselnde Bezeichnungsweise. Dem entsprechen die vielen verschiedenartigen
Standpunkte, von denen aus das Pentagramm von \textsc{Gauss} betrachtet wurde. Neben den acht in
Bd. III der ges. Werke p. 481 ff. veröffentlichten Fragmenten kommen in dieser Hinsicht noch
zwei Auffassungen in Betracht, welche in den drei hier vorstehend abgedruckten Fragmenten die
Grundlage abgeben. Einige weitere nicht publicirte Entwicklungen enthalten theils
Wiederholungen theils ausführliche numerische Rechnungen zu dem von \textsc{Gauss} immer wieder
herangezogenen Beispiele mit $\alpha\beta\gamma\delta\varepsilon = 20$:

Um eine sachliche Erläuterung der Fragmente [9] bis [11] zu geben, ist es nöthig auf die
Fragmente [1] bis [8] zurückzugreifen.

Als »Pentagramma mirificum« bezeichnet \textsc{Gauss} ein bereits von \textsc{Neper}\footnote{Da die
fraglichen \textsc{Neper}schen Untersuchungen verhältnissmässig wenig bekannt sind, so sei es erlaubt
hier ein paar Bemerkungen über dieselben einzuschalten. Sie sind enthalten im Liber II,
Caput IV
von \textsc{Neper}s »Mirifici Logarithmorum canonis descriptio« (Lugduni 1619) und
gipfeln in dem heute als »\textsc{Neper}sche Regel« bezeichneten Theorem: Sind $h$ die Hypothenuse,
$a, b$ die Katheten eines rechtwinkligen sphärischen Dreiecks, und sind $\alpha, \beta$ die
$a$ bez. $b$ gegenüberliegenden Winkel, so sind mit $a, b, h, \alpha, \beta$ stets auch
\[
a^{\prime} = \frac{\pi}{2}-h, \qquad b^{\prime} = \frac{\pi}{2}-\beta, \qquad h^{\prime} = \frac{\pi}{2}-b, \qquad
\alpha^{\prime} = \frac{\pi}{2}-a, \qquad \beta^{\prime} = \alpha
\]
fünf Bestimmungsstücke eines rechtwinkligen sphärischen Dreiecks. Dabei ist der Übergang
vom ersten zum zweiten Dreieck eine Operation, welche sich nach fünfmaliger Wiederholung
von selbst schliesst, insofern man alsdann zu den ursprünglichen Bestimmungsstücken
$a, b, h, \alpha, \beta$ zurückgelangt. Von dieser Regel sagt \textsc{Neper} selbst, sie gehe
handgreiflich hervor aus der Figur eines Fünfecks, wie es eben auch \textsc{Gauss} in den in Rede
stehenden Fragmenten studirt. In der That ertheilen wir in der sogleich im Texte näher zu
beschreibenden Figur dem Dreieck $P_1P_2Q_4$, auf der Kugel gedacht, die Bestimmungsstücke
$\Arc{P_1Q_4}=a$, $\Arc{P_2Q_4}=b$, $\Arc{P_1P_2}=h$, etc., so ist es gerade das
benachbarte rechtwinklige Dreieck $P_2P_3Q_5$, welches die vorhin mit $a^{\prime}, b^{\prime}, h^{\prime}, \alpha^{\prime},
\beta^{\prime}$ bezeichneten Bestimmungsstücke bekommt. Man kann hiernach geradezu ein einzelnes
rechtwinkliges sphärisches Dreieck zum Ausgangspunkt nehmen und von ihm aus durch
Verlängern zweier Seiten um ihre Complemente u.\,s.\,w. zu den übrigen vier Dreiecken der
Figur und damit zum Pentagramm gelangen. ---} bei seinen Untersuchungen über das rechtwinklige sphärische Dreieck benutztes sphärisches
Fünfeck ohne einspringende Winkel, in welchem jede einzelne Ecke den Pol der Gegenseite
darstellt, und in dem hiernach die fünf Diagonalen Quadranten der Kugel sind. Alle diese
offenbar sich selbst polaren Fünfecke bilden ein zweifach unendliches Continuum. Die
beigefügte Figur liefert (in stereographischer Projection) ein Pentagramm
$P_1P_2P_3P_4P_5$.

\begin{center}
\GaussFigure{o03-003}{
}
\end{center}

Dasselbe ist begleitet von zwei weiteren zwei- bez. dreifach gewundenen Fünfecken
$Q_1Q_3Q_5Q_2Q_4$ und $R_1R_4R_2R_5R_3$. Zufolge der Grundeigenschaft des Pentagramma sind
die Winkel dieser beiden letzteren Fünf\SourceLeaf{120}ecke durchweg rechte; sind $s_k$ die Seitenlängen des Pentagramms $P_1\ldots P_5$ (den
Kugelradius gleich 1 gesetzt), so findet man die Seiten der weiteren Fünfecke aus:

\[
\Arc{P_kQ_{k+2}} = \frac{\pi}{2} - s_{k-2}, \qquad \Arc{P_kQ_{k-2}} = \frac{\pi}{2} - s_{k+2},
\]
\[
\Arc{Q_kR_{k+2}} = s_{k+1}, \qquad \Arc{Q_kR_{k-2}} = s_{k-1}.
\]

Unter den Pentagrammen befindet sich insbesondere ein reguläres. Dieses hat die Seitenlänge
$s = \operatorname{arc\,sin}\sqrt{\dfrac{-1+\sqrt{5}}{2}}$ und lässt sich aus dem sphärischen Dreieck der
Winkel $\dfrac{2\pi}{5}, \dfrac{\pi}{2}, \dfrac{\pi}{4}$ durch Reproduction um die Ecke des
ersten Winkels erzeugen.

Die soeben am allgemeinen Pentagramm aufgewiesenen geometrischen Relationen lassen sich
vermöge der Grundformeln des rechtwinkligen sphärischen Dreiecks in Gestalt einer Reihe von
Gleichungen ansetzen; dies ist in den Fragmenten [1] und [3] ausgeführt. ---

Projicirt man das Pentagramm aus dem Kugelmittelpunkt auf eine Tangentialebene mit einem im
Pentagramm gelegenen Berührungspunkt $O$, so entsteht ein ebenes Fünfeck, in dem die fünf
Geraden $\overline{OP_k}$ die Höhen liefern. Das ebene Fünfeck hat somit die beiden,
übrigens für dasselbe bestimmenden, Eigenschaften:

1) die fünf Höhen laufen alle durch einen und denselben Punkt $O$;

2) die einzelne Höhe wird durch $O$ in zwei Stücke getheilt, deren Product für alle Höhen
gleich (und zwar gleich dem Quadrat des Kugelradius) ist.

Die Projectionsebene macht \textsc{Gauss} nun zur Trägerin der complexen Zahlen (cf. Fragment [2])
und wählt insbesondere $O$ als Nullpunkt. Die weiterhin im Fragmente [2] gegebenen
Entwicklungen haben folgenden Sinn. Auf fünf von $O$ ausziehenden Strahlen werden fünf
Punkte $p, p^{\prime}, \ldots, p^{\prime\prime\prime\prime}$ willkürlich gewählt; die von \textsc{Gauss} angegebene Verschiebung
dieser Punkte je auf ihren Strahlen bis in die Lagen $q, q^{\prime}, \ldots, q^{\prime\prime\prime\prime}$ liefert alsdann
in diesen letzten Punkten die Ecken eines Pentagramms unserer Art. ---

Ist $M$ der Kugelmittelpunkt, so lässt sich durch die fünf nach den Pentagrammecken $P_k$
ziehenden Strahlen $\overline{MP_k}$ ein eindeutig bestimmter Kegel zweiten Grades legen.
Der letztere und namentlich die Trans\SourceLeaf{121}formation desselben auf seine Hauptaxen spielen in den weiteren \textsc{Gauss}'schen Entwicklungen
eine grundlegende Rolle. Die cubische Gleichung dieser Hauptaxentransformation, welche
allein vom Product der fünf Tangenten der Pentagrammseiten abhängt, wird auch nach ihrer
numerischen Seite in [5] behandelt. Will man übrigens die zahlreichen Relationen der
Fragmente [5] und [6] beweisen, so knüpft man am besten an die wohlbekannten neueren
Grundformeln für die Hauptaxentransformation eines Kegels an. Bei dem von \textsc{Gauss} zunächst
ausgewählten Coordinatensystem $x, y, z$ kann man aus jenen Grundformeln die Gleichungen
der genannten Fragmente fast ohne Rechnung ableiten. ---

Die Entwicklungen unter [7] und [8], welche das Datum 1843 April 20 tragen, begründen die
Beziehung des Pentagramms zur Fünftheilung der elliptischen Functionen. Es ist
unzweifelhaft, dass \textsc{Gauss} diese Beziehung auf Anregung von \textsc{Jacobis} Abhandlung »Über die
Anwendung der elliptischen Transcendenten auf ein bekanntes Problem der
Elementargeometrie«\footnote{\textsc{Crelles} Journal Bd. 3 (1828).} erkannt hat. \textsc{Jacobi} studirt
daselbst Fünfecke, deren einzelnes einem Kreise eingeschrieben und zugleich einem zweiten
Kreise umschrieben ist, und weist deren Beziehung zu den elliptischen Functionen auf.

Um den Übergang vom Pentagramm zum \textsc{Jacobi}schen Fünfeck zu bewerkstelligen, projicire man
ersteres vom Kugelmittelpunkt auf diejenige Tangentialebene der Kugel, deren
Berührungspunkt der Durchschnittspunkt der Kugel mit der Kegelaxe ist. Der Kegel wird von
dieser Projectionsebene in einer Ellipse geschnitten, welcher das projicirte Pentagramm
eingeschrieben ist. Die hierneben in der Figur angedeutete affine Transformation liefert in
$P_1^{\prime}P_2^{\prime}\,..\,P_5^{\prime}$ ein \textsc{Jacobi}sches Fünfeck.

\begin{center}
\GaussFigure{o03-004}{\begin{tikzpicture}[x=.009cm,y=-.009cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\draw (41,480) .. controls (41,232) and (246,31) .. (499,31) .. controls (748,31) and (949,232) .. (949,480) .. controls (949,729) and (748,931) .. (499,931) .. controls (246,931) and (41,729) .. cycle;
\draw (41,480) .. controls (41,428.851) and (85.182,379.65) .. (130,355) .. controls (241.436,293.71) and (371.821,258) .. (499,258) .. controls (583.138,258) and (668.88,273.752) .. (747,305) .. controls (829.716,338.086) and (949,390.913) .. (949,480) .. controls (949,524.365) and (919.197,570.822) .. (882,595) .. controls (769.994,667.804) and (632.589,713) .. (499,713) .. controls (462.875,713) and (426.725,709.359) .. (391,704) .. controls (282.267,687.69) and (164.746,653.746) .. (87,576) .. controls (61.909,550.909) and (41,515.484) .. (41,480);
\draw (41,481)--(949,481);
\draw (498,481)--(746,108);
\draw (746,108)--(746,481);
\draw (498,481)--(130,218);
\draw (130,218)--(130,481);
\draw (498,481)--(87,674);
\draw (87,674)--(87,481);
\draw (498,481)--(391,919);
\draw (391,919)--(391,481);
\draw (498,481)--(882,714);
\draw (882,714)--(882,481);
\draw[line width=1.6pt] (747,305)--(130,355)--(87,576)--(391,704)--(882,595)--cycle;
\node at (772,78) {$P_1^{\prime}$};
\node at (175,213) {$P_2^{\prime}$};
\node at (133,691) {$P_3^{\prime}$};
\node at (389,956) {$P_4^{\prime}$};
\node at (911,727) {$P_5^{\prime}$};
\node at (787,284) {$P_1$};
\node at (156,386) {$P_2$};
\node at (123,551) {$P_3$};
\node at (418,665) {$P_4$};
\node at (827,581) {$P_5$};
\node at (544,457) {$O$};
\end{tikzpicture}}
\end{center}

Die Richtigkeit dieser Angaben geht aus der Übereinstimmung der \textsc{Gauss}'schen Formeln in [7]
und [8] mit den von \textsc{Jacobi} a.\,a.\,O. entwickelten Gleichungen hervor. Zum Beweise der
\textsc{Gauss}'schen Relationen kann man so verfahren:

Benutzt man in der Projectionsebene die Hauptaxen der Ellipse als Axen $x, y$ und setzt den
Kugelradius gleich 1, so liegt der Kugelmittelpunkt senkrecht zur Ebene unter $O$ in der
Entfernung 1. Die Grundeigenschaft des Pentagramms, dass nämlich
$\HistAngle P_{k-1}MP_{k+1} = \dfrac{\pi}{2}$ ist, liefert die fünf Gleichungen:

\[
x_{k-1}x_{k+1} + y_{k-1}y_{k+1} + 1 = 0,\tag{1}
\]
\SourceLeaf{122}wenn $x_k, y_k$ die Coordinaten von $P_k$ sind. Das einzelne Paar $x_k, y_k$ kommt in zwei
Gleichungen vor, durch deren Auflösung man findet:

\[
x_k = \dfrac{y_{k+2}-y_{k-2}}{x_{k+2}y_{k-2}-x_{k-2}y_{k+2}}, \qquad
y_k = \dfrac{x_{k-2}-x_{k+2}}{x_{k+2}y_{k-2}-x_{k-2}y_{k+2}}.\tag{2}
\]

Ist nun, wie bei \textsc{Gauss}, $\varphi_k$ die excentrische Anomalie von $P_k$, so sind die
Coordinaten von $P_k^{\prime}$ offenbar $\cos\varphi_k, \sin\varphi_k$, und man findet als
Coordinaten von $P_k$:

\[
x_k = \sqrt{\dfrac{-G}{G^{\prime}}}\cos\varphi_k, \qquad y_k = \sqrt{\dfrac{-G}{G^{\prime\prime}}}\sin\varphi_k,
\]

$G, G^{\prime}$ und $G^{\prime\prime}$ im Sinne von \textsc{Gauss} gebraucht. Durch Eintragung dieser Werthe in die
Gleichungen (2) ergeben sich die ersten unter [7] angegebenen \textsc{Gauss}'schen Gleichungen:

\[
\dfrac{\cos\frac{1}{2}(\varphi_{k+2}+\varphi_{k-2})}{\cos\frac{1}{2}(\varphi_{k+2}-\varphi_{k-2})}
= \dfrac{G}{G^{\prime}}\cos\varphi_k, \qquad
\dfrac{\sin\frac{1}{2}(\varphi_{k+2}+\varphi_{k-2})}{\cos\frac{1}{2}(\varphi_{k+2}-\varphi_{k-2})}
= \dfrac{G}{G^{\prime\prime}}\sin\varphi_k.
\]

Eliminirt man hier $\varphi_k$ und schreibt hernach $k$ statt $k+2$, so folgt:

\[
G^{\prime2}\cos^2\tfrac{1}{2}(\varphi_k+\varphi_{k+1}) + G^{\prime\prime2}\sin^2\tfrac{1}{2}(\varphi_k+\varphi_{k+1})
= G^2\cos^2\tfrac{1}{2}(\varphi_k-\varphi_{k+1}),
\]
\[
G^2\cos(\varphi_{k+1}-\varphi_k) + (G^{\prime\prime2}-G^{\prime2})\cos\varphi_{k+1}+\varphi_k) = G^{\prime2}+G^{\prime\prime2}-G^2.
\]

Durch Entwicklung der Cosinus und Einführung der Coordinaten der Punkte $P_k$ folgt weiter:

\[
(G^2-G^{\prime2}+G^{\prime\prime2})G^{\prime}x_kx_{k+1} + (G^2+G^{\prime2}-G^{\prime\prime2})G^{\prime\prime}y_ky_{k+1} +
(-G^2+G^{\prime2}+G^{\prime\prime2})G = 0.\tag{3}
\]

Nun sind die $G, G^{\prime}, G^{\prime\prime}$ Wurzeln der Gleichung

\[
G(2G-1)^2 = \alpha\beta\gamma\delta\varepsilon(G-1).
\]

Es ergibt sich demnach für das Absolutglied der letzten Gleichung:

\[
(G^2+G^{\prime2}+G^{\prime\prime2}-2G^2)G = \left(\dfrac{1+\alpha\beta\gamma\delta\varepsilon}{2} - 2G^2\right)G
= \dfrac{\alpha\beta\gamma\delta\varepsilon}{2}\cdot\dfrac{1}{2G-1},
\]

und man findet analoge Ausdrücke für die Coefficienten der beiden ersten Glieder der
Gleichung (3), so dass jene Gleichung übergeht in:

\[
\dfrac{x_kx_{k+1}}{2G^{\prime}-1} + \dfrac{y_ky_{k+1}}{2G^{\prime\prime}-1} + \dfrac{1}{2G-1} = 0.\tag{4}
\]

Indem man diese Gleichung ebenso behandelt wie (1), ergeben sich die weiteren im Fragmente
[7] zusammengestellten Relationen.

Die vorstehenden Angaben über die Beziehung zwischen \textsc{Gauss} und \textsc{Jacobi} werden in ein neues
Licht durch die Bemerkung gesetzt, dass jedes beliebige gewöhnliche Fünfeck ohne
einspringende Winkel collinear in ein \textsc{Jacobi}sches und also auch in ein \textsc{Gauss}'sches
Pentagramm transformirt werden kann. Dem gegebenen Fünfeck lässt sich nämlich eine
bestimmte Ellipse einschreiben und ein gleichfalls bestimmter Kegelschnitt umschreiben. Man
hat nur nöthig, dieses Kegelschnittpaar in ein Kreispaar collinear zu überführen, was nach
heute wohlbekannten Methoden keine Schwierigkeit hat.

Diese Bemerkung ist auch für die Entwicklungen in den Fragmenten [9] bis [11] von
Wichtigkeit. \textsc{Gauss} construirt hier zunächst durch fortgesetztes Diagonalenziehen bez.
Seitenverlängern eine nach beiden
\SourceLeaf{123}Seiten hin unendliche Kette von Fünfecken und erkennt, dass dieses Netz einander umschliessender Fünfecke

\begin{center}
\GaussFigure{o03-005}{\begin{tikzpicture}[x=.01cm,y=-.01cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\coordinate (Q5) at (392,534);
\coordinate (Q4) at (863,403);
\coordinate (Q3) at (1219,767);
\coordinate (Q2) at (859,1194);
\coordinate (Q1) at (413,887);
\coordinate (P2) at (668.717,611.962);
\coordinate (P1) at (861.668,666.325);
\coordinate (P5) at (860.89,820.317);
\coordinate (P4) at (619.971,856.186);
\coordinate (P3) at (542.909,747.276);
\draw (Q5)--(Q4);
\draw (Q4)--(Q3);
\draw (Q3)--(Q2);
\draw (Q2)--(Q1);
\draw (Q1)--(Q5);
\draw (Q5)--(Q3);
\draw (Q3)--(Q1);
\draw (Q1)--(Q4);
\draw (Q4)--(Q2);
\draw (Q2)--(Q5);
\draw (P2)--(P5);
\draw (P5)--(P3);
\draw (P3)--(P1);
\draw (P1)--(P4);
\draw (P4)--(P2);
\draw[line width=1.6pt] (P2)--(P1)--(P5)--(P4)--(P3)--cycle;
\draw[line width=1.6pt] (646.984,720.845)--(745.96,695.71)--(778.856,731.376)--(709.811,785.614)--(637.377,768.975)--cycle;
\node at (480,534) {$Q_5$};
\node at (895,490) {$Q_4$};
\node at (1155,800) {$Q_3$};
\node at (890,1110) {$Q_2$};
\node at (500,905) {$Q_1$};
\node at (700,602) {$P_2$};
\node at (900,650) {$P_1$};
\node at (902,844) {$P_5$};
\node at (672,880) {$P_4$};
\node at (538,783) {$P_3$};
\end{tikzpicture}}
\end{center}

durch die Collineation:

\[
x^{\prime} = \dfrac{2\,G-1}{2\,G^{\prime}-1}\,x, \qquad y^{\prime} = \dfrac{2\,G-1}{2\,G^{\prime\prime}-1}\,y\tag{5}
\]

in sich transformirt wird. Zur Erläuterung vergl. man die beigefügte Figur; \textsc{Gauss} hat selber Zeichnungen dieser Art angefertigt, in denen die Fünfecknetze noch viel weiter fortgesetzt sind. Die in (5) rechter Hand stehenden Coefficienten sind die »Exponenten« oder »Coefficienten der Verjüngung«, welche in [9] und [10] auftreten. Es liegt sehr nahe, das hier vorliegende Sachverhältniss im Sinne der modernen Theorie der discontinuirlichen Substitutionsgruppen aufzufassen. Der Nullpunkt $O$ erscheint dabei als der innere Grenzpunkt des Pentagrammnetzes und ist einer der drei Grenzpunkte der aus (5) entspringenden cyclischen Collineationsgruppe.

Zufolge der voraufgesandten Bemerkung findet die gleiche Sachlage bei jedem Fünfeck mit einspringenden Winkeln statt. Diese Verhältnisse sind in der neueren Litteratur wohlbekannt.

Die Richtigkeit der \textsc{Gauss}'schen Angaben kann man so bestätigen: Das an $P_1P_2\,..\,P_5$ sich zunächst anschliessende äussere Fünfeck $Q_1Q_2\,..\,Q_5$ ist dasselbe, welches aus dem so benannten sphärischen Fünfeck bei der Projection entsteht. Hat $Q_k$ die Coordinaten $x^{\prime}_k$, $y^{\prime}_k$, so gelten, da $\HistAngle\,Q_kMP_{k+1} = \dfrac{\pi}{2}$ ist, die fünf Gleichungen:

\[
x^{\prime}_k x_{k+1} + y^{\prime}_k y_{k+1} + 1 = 0.
\]

Der Vergleich mit den fünf Gleichungen (4) lässt für alle Indices $k$ die Formeln (5) als richtig erscheinen.

\SourceLeaf{124}
Dass \textsc{Gauss} den projectiven Charakter seiner zuletzt besprochenen Entwicklungen gekannt hat, macht namentlich das Fragment [11] wahrscheinlich. \textsc{Gauss} wendet hier die Grundsätze von \textsc{Moebius}' barycentrischem Calcul auf die Figur des geradlinigen Pentagramms an; man wird die \textsc{Gauss}'schen Formeln im Sinne dieses Calculs ohne Mühe verstehen. Dem projectiven Charakter des letzteren entsprechend wird hier an ein beliebiges Fünfeck angeknüpft. Zufolge eines Briefes an \textsc{Schumacher} vom 15. Mai 1843 hat \textsc{Gauss} erst am 14. Mai dieses Jahres das (1827 erschienene) \textsc{Moebius}'sche Werk über den barycentrischen Calcul kennen gelernt und zwar vermuthlich aus Anlass der Aufgabe, den Mittelpunkt eines durch fünf Punkte gegebenen Kegelschnitts durch Construction zu finden. Für die speciellen Fünfecknetze, auf welche sich die Formeln der Fragmente [5] bis [10] beziehen, würde jene Aufgabe identisch sein mit dem Problem, den inneren Grenzpunkt des einzelnen Netzes zu construiren. Übrigens stammt die Entwicklung der Fragmente [7] und [8] aus dem April 1843, und diejenige des Fragmentes [11] schliesst sich (wahrscheinlich unmittelbar) an den 14. Mai 1843. Hiernach wird man annehmen dürfen, dass die in [9] und [10] aufgenommenen Untersuchungen in den zwischen beiden Daten gelegenen Wochen ausgeführt sind.

\hfill\textsc{Fricke}.

\noindent\hrulefill\par

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Numerisches Rechnen}{orig04-div-126-0}\hypertarget{orig04-div-126-0}{}\zlabel{orig04-div-126-0}\SourceLeaf{126}
\thispagestyle{empty}
\vspace*{.22\textheight}
\begin{center}
{\Large NUMERISCHES RECHNEN.}\par\bigskip
{\large NACHTRÄGE ZU BAND III.}
\end{center}
\clearpage
%
\SourceLeaf{128}
\begin{center}
\textbf{ANZEIGE.}
\end{center}

\medskip
\noindent\rule{\linewidth}{.3pt}

\noindent Allgemeine Literatur-Zeitung vom Jahre 1808. Halle-Leipzig 1808. Nr.\,45. Februar 12. S.\,353--358.

\noindent\rule{\linewidth}{.3pt}
\medskip

Dresden, in der Waltherschen Hofbuchhandlung: \textsc{Leonellis} \emph{logarithmische Supplemente, als ein Beitrag, Mängel der gewöhnlichen Logarithmentafeln zu ersetzen. Aus dem Französischen nebst einigen Zusätzen von} \textsc{Gottfried Wilhelm Leonhardi}, \emph{Souslieutenant beim kurfürstl. sächsischen Feldartilleriecorps.} 1806. 88 S. in Octav.

Diese kleine Schrift enthält zwei von einander unabhängige Abhandlungen, die indessen in so fern einen gemeinschaftlichen Zweck haben, als beide etwas zu leisten bestimmt sind, was sich mit den gewöhnlichen logarithmischen Tafeln ohne anderweitige Hülfsmittel entweder nicht so vollkommen, oder nicht so bequem erreichen lässt. Die eine soll nemlich dazu dienen, vermittelst einiger sehr geschmeidiger, hier zugleich mitgelieferter, Hülfstafeln, zu jeder gegebenen Zahl ohne zu grosse Mühe den Logarithmen auf mehrere Decimalen, als die gewöhnlichen Tafeln verstatten, zu berechnen. Die andere entwickelt die Idee einer besondern Tafel, vermittelst welcher die Logarithmen von Summen oder Differenzen zweier bloss durch ihre Logarithmen gegebenen Grössen durch eine einzige Operation mit einer Bequemlichkeit sollen bestimmt werden können, wie sie bei andern Verfahrungsarten nicht Statt findet; und zwar, des Vfs. Plane nach, gleichfalls mit einer ungewöhnlich grossen Anzahl von Decimalen (14); von dieser Tafel ist jedoch nur erst eine Probe beigefügt. Da das Numerische der Logarithmen und jede sich darauf beziehende Erleichterung jedem, der viel mit Zahlenrechnungen zu thun hat, von grosser Wichtigkeit ist: so wird es sich wohl der Mühe verlohnen, diesen Untersuchungen eine nicht
%
\SourceLeaf{129}
bloss oberflächliche Aufmerksamkeit zu widmen, um besonders den praktischen Werth der davon zu hoffenden Vortheile würdigen zu können.

Der Vf. hatte seine Schrift dem französischen Nationalinstitute zur Beurtheilung vorgelegt; der Bericht, welchen \textsc{Delambre} darüber abgestattet und welchen das Institut gebilligt hat, ist der Schrift selbst beigefügt. \textsc{Leonelli} ist damit nicht ganz zufrieden gewesen, und äussert in seinen gleichfalls angehängten Gegenbemerkungen seine Empfindlichkeit einigemal mit vieler Lebhaftigkeit. Wir werden nicht umhin können, auch \textsc{Delambres} Bericht und \textsc{Leonellis} Beantwortung mit zu berühren, da beide nun einen Theil des Buchs selbst ausmachen.

Bei der in der \emph{ersten} Abtheilung vorgetragenen Methode, den Logarithmen jeder vorgegebenen Grösse $A$ zu berechnen, liegt die Hauptidee zum Grunde, dass diese Grösse in ein Product von der Form
\[
10^{\mu} a \left(1+\frac{1}{10} b\right)\left(1+\frac{1}{100} c\right)\left(1+\frac{1}{1000} d\right)\ldots
\]
verwandelt werde, so dass $a$, $b$, $c$, $d\ldots$ einfache ganze Zahlen bedeuten. Man sieht erstlich, dass die Logarithmen dieser einzelnen Factoren eine abnehmende Reihe bilden werden, von denen man sich mit einer gewissen grössern oder kleinern Zahl begnügen kann, je nachdem man den Logarithmen des Products mit mehr oder weniger Decimalstellen verlangt; zweitens dass man alle jene einzelnen Logarithmen sogleich in einer ein für allemal berechneten Tafel vorräthig haben kann. Eine solche Tafel liefert \textsc{Leonelli} hier zuerst für die Briggischen Logarithmen auf 20 Decimalstellen. Diese enthält zuerst die Logarithmen der ganzen Zahlen von 2 bis 9; sodann die Logarithmen für alle $1+\frac{1}{10} b$, d.\,i. für 1,1; 1,2; 1,3 bis 1,9; nachher für alle $1+\frac{1}{100} c$ u.\,s.\,w. Ausser den 8 ganzen Zahlen kommen also, für jede Ordnung der gebrochenen, 9 Logarithmen; weiter als bis zur 11$^{\mathrm{ten}}$ Ordnung brauchte aber die Tafel nicht ausgedehnt zu werden, da bei der zwölften die Logarithmen mit den Logarithmen der eilften einerlei bedeutende Ziffern haben, und so bei den folgenden. Auf diese Weise umfasst die Tafel nur 107 Logarithmen, welche hinreichen, um den Logarithmen jedes Products der obigen Form auf 18 oder 19 Ziffern durch blosse Addition zu berechnen; die 20$^{\mathrm{ste}}$ Stelle bleibt dabei offenbar immer schwankend. Für die hyperbolischen Logarithmen hat \textsc{Leonelli} eine ähnliche Tafel von demselben Umfange beigefügt.

%
\SourceLeaf{130}
Wie sich übrigens jede Zahl $A$ unter obige Form bringen lasse, wird man leicht übersehen; $\mu$ und $a$ ergeben sich sogleich von selbst; macht man dann $A = 10^{\mu} a B$: so ist $b$ die Ziffer in der ersten Decimalstelle von $B$; setzt man ferner $B = \left(1+\frac{1}{10} b\right) C$, so ist $c$ die Ziffer in der zweiten Decimalstelle von $C$ u.\,s.\,w. Bei näherer Untersuchung findet sich, dass man noch bequemer $\frac{1}{A}$, ohne diesen Quotienten wirklich zu berechnen, unter die obige Form bringen kann, indem man successive $10^{\mu} a A = B$, $\left(1+\frac{1}{10} b\right) B = C$ u.\,s.\,w. macht, wo man also $B$ aus $A$, $C$ aus $B$ u.\,s.\,w. durch Multiplication erhält, indem bei der ersten Methode Division nöthig ist. \textsc{Leonelli} hat indessen den Calcul bei beiden Methoden durch Reduction auf einen bestimmten Mechanismus noch abgekürzt; wer häufigen Gebrauch von diesen Tafeln zu machen denkt, thut wohl, sich mit demselben vertraut zu machen. Nach einiger Übung wird man es dann gewiss bald dahin bringen, sich die anzuwendende Aufmerksamkeit mechanisch zu machen, und wir halten daher mit \textsc{Leonelli} den Vorwurf \textsc{Delambres} für übereilt, dass eine ermüdende Aufmerksamkeit nöthig sei, wenn man nicht jedesmal alle die vielen überflüssigen Nullen aufschreibe.

Man sieht leicht, dass man auf ähnliche Weise auch $A$ oder $\frac{1}{A}$ unter die Form
\[
10^{\mu} a \left(1+\frac{1}{100} b\right)\left(1+\frac{1}{10000} c\right)\ldots
\]
setzen könne, so dass $a$, $b$, $c\ldots$ lauter ganze Zahlen unter 100 bedeuten. Bei jedem einzelnen Falle wird man dann nur halb so viele Glieder nöthig haben; dagegen wird die Hülfstafel zwar auch nur halb so viel Ordnungen, aber in jeder 99 Logarithmen enthalten, also einen fast fünfmal so grossen Umfang haben müssen. \textsc{Leonelli} hat auch eine solche Hülfstafel, aber nur für die Briggischen Logarithmen, und nur auf 15 Decimalen beigefügt; sie enthält 485 Logarithmen. Es ist schade, dass nicht auch diese Tafel für 20 Decimalen eingerichtet ist.

Für die umgekehrte Aufgabe, zu einem gegebenen Logarithmen die Zahl zu finden, sind \textsc{Leonellis} Tafeln nicht weniger anwendbar. Durch Zerlegung des gegebenen Logarithmen in seine in den Tafeln befindlichen Bestandtheile erhält man die Factorenreihe der Zahl, und durch deren Multiplication (wofür sich leicht ein geschmeidiger Algorithmus findet) die Zahl selbst.

%
\SourceLeaf{131}
Wo man übrigens mit sieben oder zehn Decimalen ausreicht, gewähren freilich die gewöhnlichen oder die \textsc{Vlacq}schen, auch von \textsc{Vega} herausgegebenen Tafeln bei weitem mehr Bequemlichkeit, als die \textsc{Leonelli}schen. Und in der That sind jene auch bei den allerfeinsten astronomischen oder sonst auf die Körperwelt sich beziehenden Rechnungen, ohne Ausnahme, überflüssig genau. Bei analytischen Rechnungen, oder auch bei der primitiven Construction von Tafeln, kommt man jedoch öfters in den Fall, wo man eine grössere Schärfe wünscht, und dann, wenn man anders nicht noch mehr als 13 oder 18 Ziffern verlangt, sind \textsc{Leonellis} Tafeln unstreitig das Brauchbarste und Bequemste, was man zu diesem Behufe anwenden kann.

Dem \textsc{Delambre}schen Berichte zufolge hat übrigens \textsc{Brigg} ganz dieselbe Methode in seiner \emph{arithmetica logarithmica} vorgetragen, und eine ähnliche Hülfstafel auf 14 Decimalen berechnet; allein die französischen Geometer selbst haben von diesem seltenen Werke nur Ein Exemplar auftreiben können, worin gerade dieser Theil gefehlt hat. Das Verdienst der eigenen Erfindung und eigenen Berechnung bleibt also \textsc{Leonelli} immer ungeschmälert, und es ist billig, dass wir ihm besonders für letztere den gebührenden Dank zollen.

Den Zweck der zweiten Abhandlung haben wir bereits oben angezeigt; wir wollen nun sehen, wie \textsc{Leonelli} denselben erreichen will. Er schlägt eine aus drei Columnen bestehende Tafel vor; um uns kürzer zu fassen, wollen wir, anstatt \textsc{Leonellis} schwerfällige und unnöthige Terminologie zu gebrauchen, die zusammengehörigen Glieder dieser drei Columnen durch $P$, $Q$, $R$ bezeichnen. Diese Grössen sollen so von einander abhängen, dass, wenn man die Zahl, deren Logarithm $P$ ist, durch $x$ bezeichnet,
\[
Q = \log\left(1+\frac{1}{x}\right), \qquad R = \log(1+x)
\]
sei; daher immer $R = P+Q$ sein wird; ferner soll diese Tafel nicht nach $x$, sondern nach $P$ geordnet sein, oder $P$ soll gleichförmig wachsen, und zwar von Null bis ins Unendliche, oder vielmehr bis $Q$ als verschwindend betrachtet werden kann. Der Gebrauch einer solchen Tafel lässt sich leicht übersehen. Soll aus $\log a$ und $\log b$ der Logarithm von $a+b$ bestimmt werden: so geht man (wenn man voraussetzt, dass $a$ grösser ist als $b$) mit $\log a - \log b$ in die erste Columne ein, oder setzt diese Differenz $= P$: dann ist offenbar
\[
\log(a+b) = Q + \log a = R + \log b.
\]

%
\SourceLeaf{132}
Soll man hingegen den Logarithmen der Differenz bestimmen: so wird man $\log a - \log b$ entweder in der zweiten oder dritten Columne finden, je nachdem diese Differenz kleiner oder grösser ist, als $\log 2$. Im ersten Falle, wenn man $\log a - \log b = Q$ macht, wird $\log(a-b) = \log b - P = \log a - R$ sein; im zweiten hingegen, wenn man $\log a - \log b = \log R$ setzt, wird der gesuchte Logarithm
\[
= \log b + P = \log a - Q.
\]
Sonderbar ist’s, dass \textsc{Leonelli} diese Art, den Logarithmen der Differenz zu bestimmen, wenn die Differenz der Logarithmen kleiner als $\log 2$ ist, nicht gleich bemerkt hat; in der Schrift selbst gibt er für diesen Fall ein anderes verwickelteres Verfahren, und erst durch die Rüge dieser Unvollkommenheit in dem \textsc{Delambre}schen Berichte ist er auf die doch so nahe liegende Art, die Tafel zu benutzen, geführt, welche er in seinen Bemerkungen über diesen Bericht mit vieler Weitschweifigkeit erklärt.

Obgleich wir \textsc{Leonellis} Gedanken, durch eine solche Tafel die logarithmischen Rechnungen zu erleichtern, im Ganzen genommen unsern Beifall nicht versagen können, sondern vielmehr die wirkliche Ausführung einer solchen Tafel für wünschenswerth halten: so können wir doch allem übrigen, was \textsc{Leonelli} über diesen Gegenstand sagt, nur wenig Werth beilegen. Seine Entwickelung des Gebrauchs ist für einen so elementarischen Gegenstand mit unnöthiger Weitläuftigkeit vorgetragen. Auch nur etwas tiefere Untersuchungen über das Gesetz des Fortganges der Tafeln und der Differenzen, welche doch zur Bestimmung des ihnen zu gebenden Umfanges sehr nöthig wären, findet man gar nicht, wohl aber einige bloss hingeworfene, und zum Theil ziemlich verworren ausgedrückte Äusserungen, aus denen sich schliessen lässt, dass \textsc{Leonelli} dergleichen gar nicht, oder doch ganz unrichtig angestellt hat. Dahin gehört z.\,B. die grundfalsche Behauptung, dass, wenn $P$ immer um die Differenz 0,0005 zunimmt und sich dem Werth 6 nähert, die ersten Differenzen von $Q$ nur noch eine oder zwei bedeutende Ziffern haben sollen, wenn $Q$ mit 14 Decimalen ausgedrückt wird. Eine leichte Rechnung zeigt, dass diese Differenzen bis dahin wenigstens fünf bedeutende Ziffern behalten; noch weniger verschwinden sie, wenn $P$ den Werth 6 übersteigt, sondern erst für $P = 10,7$ werden sie bis auf eine Einheit in der vierzehnten Decimale abge\SourceLeaf{133}%
%
nommen haben; bis dahin hätte aber die Tafel über 21000 Glieder. Was aber noch wichtiger ist: man darf keinesweges die dritten Differenzen überall als verschwindend betrachten, wie \textsc{Leonelli} sich einbildet, der nur auf die zweiten Rücksicht zu nehmen für hinreichend hält. Zu diesem Irrthume scheint ihn die von ihm berechnete Probe des Anfangs der Tafel verleitet zu haben, wo freilich die dritten Differenzen verschwinden; allein eine leichte Rechnung zeigt, dass diese dritten Differenzen weiterhin \emph{zunehmen} und allerdings bedeutend werden können, wenn man 14 Decimalen geben, und keine kleinern Differenzen bei $P$, als 0,0005 gebrauchen will: für $x = 2+\BareRoot{3}$, oder für $P = 0,5719$, wo die dritten Differenzen ihr Maximum erreichen, finden wir unter obigen Voraussetzungen ihren Werth $= 6377$ Einheiten in der vierzehnten Decimale. Weit entfernt also, dass \textsc{Leonelli} mit weniger als 5000 Gliedern ausreichen könnte, müsste die Tafel, wenn die zweiten Differenzen überall hinlänglich sein sollen, eine so grosse Ausdehnung erhalten, dass ihre Berechnung die Mühe keinesweges belohnen würde. Allein wozu auch vierzehn Decimalen? Rechnungen, wo eine solche Schärfe nöthig wäre, kommen ja nur höchst selten vor, und für einen so seltenen Fall eine doch nicht sehr bedeutende Abkürzung der Arbeit zu erhalten, daran ist wenig gelegen. Hingegen für Rechnungen, die täglich vorkommen, und wo sieben Decimalen völlig hinreichen, würde eine, wenn auch nur mässige, aber oft wiederkommende Erleichterung der Arbeit allerdings schätzbar sein. Dann müsste aber die Tafel, um auch die nöthige Bequemlichkeit zu gewähren, so eingerichtet werden, dass überall auch die zweiten Differenzen verschwinden; mit etwas mehr als 15000 Gliedern liesse sich diess bequem erreichen, die nur ein mässiges Bändchen machen würden. Doch zu einer weitern Ausführung ist hier nicht der Ort.

Noch eine Probe, wie oberflächlich \textsc{Leonelli} seinen Gegenstand behandelt hat, gibt die S.\,60 vorgetragene Formel, für einen vorgegebenen Werth von $R$, der zwischen zwei der Tafel fällt, den entsprechenden von $Q$ mit Rücksicht auf die zweiten Differenzen zu finden. Diese Formel, deren Deduction dem Übersetzer, seinem Geständnisse zufolge, so viele vergebliche Mühe gemacht hat, ist ganz falsch; statt
\[
2\delta(r^{\prime}n - n) \quad \text{sollte nemlich stehen} \quad \frac{(D+d)\delta rn}{d}.
\]
%
\Needspace{17\baselineskip}
\SourceLeaf{134}
\noindent Übrigens bemerken wir noch, dass, wenn man die Zahlen der ersten Columne als die doppelten Logarithmen von Tangenten betrachtet, die Zahlen der zweiten und dritten die doppelten Complemente der Logarithmen der dazu gehörigen Sinus und Cosinus sein werden. Man kann daher mit den gewöhnlichen trigonometrischen Tafeln den vorgesetzten Zweck ganz auf dieselbe Art erreichen, als mit den von \textsc{Leonelli} vorgeschlagenen; nur erspart theils die letztere die Division und Multiplication mit 2 (die aber doch ein mässig geübter Rechner leicht im Kopfe macht), theils gibt sie, wenn sie auf dieselbe Zahl von Decimalen berechnet ist, doppelt so viele Schärfe. Sonderbar ist es, dass die sich hierauf gründende Art, die trigonometrischen Tafeln zu gleicher Absicht anzuwenden, von \textsc{Delambre} nicht erwähnt wird, da er doch eine andere weit weniger bequeme anführt. \textsc{Leonelli} hat sehr Recht, sich zu beschweren, dass man ein solches Verfahren dem seinigen an die Seite setzen wollte.\par\medskip\begin{center}\rule{.24\linewidth}{.3pt}\end{center}

%

\clearpage\SourceLeaf{135}

\begin{center}
\textbf{NACHLASS.}
\end{center}

\begin{center}
[I.]
\end{center}

\begin{center}
\textbf{VORSCHRIFTEN, UM DEN LOGARITHMEN DES SINUS EINES
KLEINEN BOGENS ZU FINDEN.}
\end{center}

\[
\log\mathrm{hyp}\sin\varphi = \log\varphi - \tfrac{1}{6}\varphi\varphi - \tfrac{1}{180}\varphi^4 - \tfrac{1}{2835}\varphi^6 - \tfrac{1}{37800}\varphi^8 - \ldots
\]
\[
\log\mathrm{brigg}\sin n^{\prime\prime} = 4{,}6855748.668 + \log n^{\prime\prime} - An^{\prime\prime}n^{\prime\prime};
\]
\[
\log A\ \mathrm{proxime} = -\left\{\!
\!\right\}{,}7692172 + \tfrac{1}{5}n^{\prime\prime}n^{\prime\prime}\left\{A+\tfrac{17}{42}(A-A^{\prime})\right\}.
\]

Hiernach findet man den Log. bis über $30^{0}$ auf die letzte Ziffer [7. Decimale] genau.

\[
\log\mathrm{hyp}\cos\varphi = -\tfrac{1}{2}\varphi\varphi - \tfrac{1}{12}\varphi^4 - \tfrac{1}{45}\varphi^6 - \ldots
\]
\[
\log\mathrm{brigg}\cos n^{\prime\prime} = -Bn^{\prime\prime}n^{\prime\prime};
\]
\[
\log B\ \mathrm{proxime}\ = -\left\{\!%
\!\right\}{,}4681872 + \tfrac{7}{10}n^{\prime\prime}n^{\prime\prime}\left\{C-\tfrac{599}{2058}(C-C^{\prime})\right\}. 
\]
%
\clearpage\SourceLeaf{136}
\begin{center}
[II.]

\medskip
\textbf{[INTERPOLATION DER COTANGENTEN UND COSECANTEN KLEINER BÖGEN.]}
\end{center}

Zur Interpolation der Cotangenten und Cosecanten kleiner Bögen sind
folgende Formeln die brauchbarsten:

Es gehören
\begin{center}
\begin{tabular}{cc}
zu den Bögen & die Cotangenten (oder Cosecanten) \\
$a$ & $\theta$ \\
$x$ & $y$ \\
$a^{\prime}$ & $\theta^{\prime}$, \\
\end{tabular}
\end{center}
so ist
\[
\begin{aligned}
\mathrm{I.}\quad x &= a+\frac{(\theta-y)a(a^{\prime}-a)}{(\theta-y)a+(y-\theta^{\prime})a^{\prime}}
=a+\frac{(\theta-y)(a^{\prime}-a)}{\theta-\theta^{\prime}+\dfrac{a^{\prime}-a}{a}(y-\theta^{\prime})}\\[5pt]
&=a^{\prime}-\frac{(y-\theta^{\prime})a^{\prime}(a^{\prime}-a)}{(\theta-y)a+(y-\theta^{\prime})a^{\prime}}
=a^{\prime}-\frac{(y-\theta^{\prime})(a^{\prime}-a)}{\theta-\theta^{\prime}+\dfrac{a^{\prime}-a}{a^{\prime}}(y-\theta)}.
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad y&=\frac{a^{\prime}\theta^{\prime}-a\theta}{a^{\prime}-a}+\frac{(\theta-\theta^{\prime})aa^{\prime}}{(a^{\prime}-a)x}
=\theta-\frac{(\theta-\theta^{\prime})(x-a)a^{\prime}}{(a^{\prime}-a)x}\\[5pt]
&=\theta^{\prime}+\frac{(\theta-\theta^{\prime})(a^{\prime}-x)a}{(a^{\prime}-a)x}\,.
\end{aligned}
\]

Beispiel zu II.\quad Man sucht $\mathrm{cotg}\,0{,}060335$.
\begin{center}\small
\begin{tabular}{r@{\;}r@{\quad}l@{\;}l}
$\theta=$ & $10{,}5259499$ &&\\
$\theta^{\prime}=$ & $10{,}5084181$ &&\\\cline{2-2}
$\theta-\theta^{\prime}=$ & $175318$ & $\log\; .\ .\ .\ .\ .\ .\ .$ & $8{,}2438265-10$\\
$x-a=$ & $0{,}000035$ & $\log\; .\ .\ .\ .\ .\ .\ .$ & $5{,}5440680-10$\\
\multicolumn{2}{r}{$[a^{\prime}=0{,}0604]$} & $\log\; .\ .\ .\ .\ .\ .\ .$ & $8{,}7810369-10$\\
&& $\mathrm{Compl.}\;\log x(a^{\prime}-a)\; .\ .$ & $5{,}2194307$\\\cline{3-4}
\multicolumn{4}{r}{$0{,}00614274\; .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\;7{,}7883621-10$}\\
&$10{,}5259499$&&\\\cline{2-2}
&$10{,}5198072$&&
\end{tabular}
\end{center}
%
\clearpage\SourceLeaf{137}
\begin{center}
[III.]

\medskip
\textbf{MUSTERRECHNUNG, UM AUS $A=p\cos P$, $B=p\sin P$\\
$p$ UND $P$ ZU FINDEN.}
\end{center}

\begin{center}\small
\begin{tabular}{l@{\;}l@{\qquad\hspace{.8em}}l}
$B\; .\ .\ .\ .\ .\ .$ & $9{,}56905\;69225\,n$ &\\
$A\; .\ .\ .\ .\ .\ .$ & $0{,}28523\;04177\,n$ &\\\cmidrule(r{1.4em}){1-2}
$\mathrm{tg}\,P\; .\ .\ .\ .\ .$ & $9{,}28382\;65048$ & $P=190^{0}\,52^{\prime}\,52^{\prime\prime}{,}913567$\\
$\mathrm{tg}\,P^*\; .\ .\ .\ .$ & $9{,}28379\;34121$ & $P^*=190\;52\;50$\\\cmidrule(r{1.4em}){1-2}
$\cos P^*\; .\ .\ .$ & $9{,}99212\;15841\,n$ &\\
& $-11792$ & $5{,}5197322\; .\ .\ .\ .\ .\;3\;30927$\\
$\cos P\; .\ .\ .\ .$ & $9{,}99212\;04049\,n$ & $\underline{9{,}9842419}\; .\ .\ .\ .\;\cos P\cos P^*$\\\cmidrule(r{1.4em}){1-2}
$p\; .\ .\ .\ .\ .\ .\ .$ & $0{,}29311\;00128$ & $5{,}5039741$
\end{tabular}
\end{center}

\begin{center}\small
\GaussNewcommand{\arraystretch}{1.35}
\begin{tabular}{r@{\;}l@{\;}l}
\multirow{2}{*}{$11792\Bigg\{$}&$9{,}2838100\; .\ .\ .\ .\;\BareRoot{(\mathrm{tg}\,P\mathrm{tg}\,P^*)}$&\\
&$\overline{4{,}7877841}$&\multirow{2}{*}{$\Bigg\}\;2^{\prime\prime}{,}913567.$}\\
$\left[-\log\frac{\mathrm{Mod.}}{206264{,}8}\right]=\mathrm{Const.}\; .\ .\ .$&$-4{,}3233592$&
\end{tabular}
\end{center}

\medskip
\begin{center}\textbf{BEMERKUNGEN.}\end{center}

Dass die Anzeige, S. 121--127, von \textsc{Gauss} herrührt, geht aus einem Briefe von
\textsc{Gauss} an \textsc{Olbers} vom 3. December 1808 hervor, worin es heisst:

\begin{quotation}\itshape
„So wünschte ich z. B. sehr, dass eine solche Tafel, wie \textup{\textsc{Leonelli}}
vorgeschlagen hat (meine Anzeige: Hallische L.Z. 1808 vom 12. Febr.), ausgeführt würde.
Für bloss 5 Decimalen habe ich selbst einmal einen Anfang gemacht. Bei solchen
Rechnungen, wo sehr viele Logarithmen von Summen oder Differenzen gesucht
werden (wie z. B. bei meiner Methode die Störungen zu berechnen), würde eine
solche Tafel eine bedeutende Erleichterung geben«.
\end{quotation}

Die Notiz [I.] ist einem Handbuch entnommen; [II.] und [III.] finden sich auf Blättern,
die den Büchern der \textsc{Gauss}-Bibliothek: \textsc{Hobert} und \textsc{Ideler},
Trigonometrische Tafeln, und \textsc{Vega}, Thesaurus Logarithmorum, angeheftet sind.
\hfill \textsc{Börsch, Krüger}.

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\HistoricalNote}[3]{\begingroup\GaussNewcommand{\thefootnote}{#1}\footnotemark\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\providecommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Wahrscheinlichkeitsrechnung}{orig05-div-138-0}\hypertarget{orig05-div-138-0}{}\zlabel{orig05-div-138-0}\SourceLeaf{138}
\thispagestyle{empty}
\vspace*{.27\textheight}
\begin{center}
{\Large WAHRSCHEINLICHKEITSRECHNUNG.}\par\bigskip
NACHTRÄGE ZU BAND IV.
\end{center}
\clearpage
%
\SourceLeaf{140}
\begin{center}
NACHLASS UND BRIEFWECHSEL.
\end{center}

\begin{center}
[I.]
\end{center}

\begin{center}
[AUFGABE AUS DER WAHRSCHEINLICHKEITSRECHNUNG.]
\end{center}

\bigskip
\hrule
\bigskip

Es sei $\mu$ die Wahrscheinlichkeit eines bestimmten Erfolges $E$ aus einem
einfachen Versuche, mithin $1-\mu$ die Wahrscheinlichkeit des Ausbleibens dieses
Erfolges.

Die Wahrscheinlichkeit, dass unter $n$ von einander unabhängigen Versuchen $k$
den Erfolg $E$ geben, ist

\[
\frac{n(n-1)(n-2)....(n-k+1)}{1.2.3....k}(1-\mu)^{n-k}\mu^k = \varphi k.
\]

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lllllcl}
Der & mittlere & Werth & von & $k$ & ist & $n\mu$, \\
» & » & » & » & $k(k-1)$ & » & $n(n-1)\mu\mu$, \\
» & » & » & » & $k(k-1)(k-2)$ & » & $n(n-1)(n-2)\mu^3$, \\
\multicolumn{7}{c}{u.\,s.\,w.}\\
» & » & » & » & $(k-n\mu)^2$ & » & $n\mu(1-\mu)$. \\
\end{tabular}
\end{center}

\bigskip
\hrule
%
\clearpage
\SourceLeaf{141}
\begin{center}
[II.]
\end{center}

\begin{center}
AUFGABE.
\end{center}

\bigskip
\hrule
\bigskip

Es sind $p$ Plätze vorhanden, auf welchen $m$ Gegenstände vertheilt werden,
ganz nach Zufall, wobei angenommen wird, für jeden Gegenstand habe jeder
Platz gleiche Wahrscheinlichkeit.

Die Wahrscheinlichkeit, dass die Anzahl der so besetzten Plätze $= m-n$
sein werde, bezeichnen wir mit $(m,n)$ und setzen $\dfrac{1}{p}=x$.

Man hat dann:

\[
\begin{array}{l}
(2,0) = 1-x \\
(2,1) = x \\
(3,0) = (1-x)(1-2x) \\
(3,1) = 3x(1-x) \\
(3,2) = xx \\
(4,0) = (1-x)(1-2x)(1-3x) \\
(4,1) = 6x(1-x)(1-2x) \\
(4,2) = 7xx(1-x) \\
(4,3) = x^3 \\
(5,0) = (1-x)(1-2x)(1-3x)(1-4x) \\
(5,1) = 10x(1-x)(1-2x)(1-3x) \\
(5,2) = 25xx(1-x)(1-2x) \\
(5,3) = 15x^3(1-x) \\
(5,4) = x^4.
\end{array}
\]
\begin{center}
Coefficienten für die folgenden Werthe\\
von $m$:

\smallskip
\begin{tabular}{c||c|c|c|c|c}
$n$ & 5 & 6 & 7 & 8 & 9 \\ \hline\hline
0 & 1 & 1 & 1 & 1 & 1 \\ \hline
1 & 10 & 15 & 21 & 28 & 36 \\ \hline
2 & 25 & 65 & 140 & 266 & 462 \\ \hline
3 & 15 & 90 & 350 & 1050 & 2646 \\ \hline
4 & 1 & 31 & 301 & 1701 & 6951 \\ \hline
5 & & 1 & 63 & 966 & 7770 \\ \hline
6 & & & 1 & 127 & 3025 \\ \hline
7 & & & & 1 & 255 \\ \hline
8 & & & & & 1 \\
\end{tabular}

\end{center}
%
\clearpage
\SourceLeaf{142}
Es ist der mittlere Werth von $n$ [für $m=5$ und $6$]

\[
(5,1)+2(5,2)+3(5,3)+4(5,4)
\]
\[
= 10x-10xx+5x^3-x^4,
\]
\[
(6,1)+2(6,2)+3(6,3)+4(6,4)+5(6,5)
\]
\[
= 15x-20xx+15x^3-6x^4+x^5
\]

und allgemein

\[
(m,1)+2(m,2)+3(m,3)+\cdots = \frac{(1-x)^m-(1-mx)}{x}.
\]

Bezeichnet man die Zahlencoefficienten zum Beispiel von $(8,5)$ mit
$C^{8.5}$, so ist z.\,B. $3C^{8.5}+C^{8.6}=C^{9.6}$,
[und allgemein

\[
(m-n)C^{m.n}+C^{m.n+1}=C^{m+1.n+1}.
\]

Ferner ist] allgemein

\[
(m-n)x(m,n)+(1-(m-n-1)x)(m,n+1)=(m+1,n+1).
\]

Hieraus folgt leicht, wenn man

\[
(m,1)+2(m,2)+3(m,3)+4(m,4)+\cdots = S_m
\]

setzt, und sich erinnert, dass

\[
(m,0)+(m,1)+(m,2)+(m,3)+\cdots = 1
\]

ist,

\[
S_{m+1} = (1-x)S_m+mx,
\]

und daraus der oben angegebene Werth

\[
\frac{(1-x)^m-(1-mx)}{x}.
\]

\bigskip
\hrule
%
\clearpage
\SourceLeaf{143}
\begin{center}
[III.]

{[ZUR GESCHICHTE DER ENTDECKUNG DER METHODE DER\\
KLEINSTEN QUADRATE.]}
\end{center}

\begin{center}
Allgemeine Geographische Ephemeriden. Herausgegeben von F.\ \textsc{von Zach}.\\
Vierter Band. 4. Stück. October 1799. S.\,378. Weimar, 1799.
\end{center}

Erlauben Sie, dass ich einen im Julius-St.\ der A.\,G.\,E. bemerkten Druckfehler anzeige. S.\,xxxv der Einleitung, bei der Angabe des Bogens zwischen dem Panthéon und Évaux, muss statt 76545,74 stehen 76145,74. Die Summe ist richtig, und der Fehler kann auf kein anderes als dieses Stück fallen\HistoricalNote{*)}{*)}{Dieser Druckfehler hat seine Richtigkeit, und ist auch aus dem beigesetzten Decimal-Grade $2^{\SourceUncertain{0}{\circ,o}}\!,66868$ zu erkennen. v.\,Z.}. Ich entdeckte diesen Fehler, indem ich meine Methode, von der ich Ihnen eine Probe gegeben habe\HistoricalNote{**)}{**)}{Hiervon ein andermal. v.\,Z.}, anwandte, um bloss aus diesen vier gemessenen Stücken die Ellipse zu bestimmen, und $\frac{1}{150}$ Abplattung fand; nach Verbesserung jenes Fehlers fand ich $\frac{1}{187}$, und den ganzen Quadranten 2565006 Modulen (nemlich ohne Rücksicht auf den Grad in Peru). Der Unterschied von $\frac{1}{150}$ und $\frac{1}{187}$ ist in diesem Falle eben nicht erheblich, da die End-Punkte zu nahe liegen.

\bigskip
\noindent Braunschweig, den 24. Aug.\ 1799. \hfill C.\,F.\,\textsc{Gauss}.

%
\clearpage
\SourceLeaf{144}
\begin{center}
Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde. Herausgegeben von F.\ \textsc{von Zach}.\\
Erster Band. S.\,193. Gotha, 1800.
\end{center}

\begin{center}
\textls{Verbesserungen zum IV. Bande der Allg.\ Geogr.\ Ephemer.}
\end{center}

\begin{center}
. . . . . . . . . .
\end{center}

Ebendaselbst S.\,378 Nr.\,3 Zeile 9 statt $\frac{1}{150}$ Abplattung muss es heissen $\frac{1}{50}$ Abplattung. Zeile 12 statt der Worte »\emph{Der Unterschied von $\frac{1}{150}$ und $\frac{1}{187}$ ist in diesem Falle eben nicht erheblich}« kann man zu mehrerer Verständlichkeit folgendes setzen »\emph{Der Unterschied von $\frac{1}{150}$, [welche Abplattung] die Französischen Grad-Messer (A.\,G.\,E. IV.\,B.\ S.\,XXXVII der Einleitung und S.\,42) und $\frac{1}{187}$, die ich gefunden habe, ist in diesem Falle eben nicht erheblich}«.

\bigskip
\begin{center}
[\textsc{Schumacher} \emph{an} \textsc{Gauss}. \emph{Altona, 30. November 1831.}]
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

\{Ich glaube Ihnen schon einmal gesagt zu haben, dass \textsc{Zach} in den Geographischen Ephemeriden (1799, October.\ p.\,378) einen Brief von Ihnen hat abdrucken lassen, in dem Sie offenbar die Methode der kleinsten Quadrate erwähnen, die Sie also damals schon \textsc{Zach} mitgetheilt haben. Sie sprechen von der französischen Gradmessung:

\begin{quote}
»Ich entdeckte diesen Fehler, indem ich meine Methode, von der ich \textls{Ihnen eine Probe gegeben habe}, anwandte« u.\,s.\,w.
\end{quote}

\textsc{Zach} bemerkt dabei: »Hiervon ein andermal«, das andere Mal ist aber nie gekommen. Da Sie die Resultate Ihrer Rechnung geben, so scheint es mir, ist es leicht zu zeigen, dass diese durch die Methode der kleinsten Quadrate abgeleitet sind. \textsc{Zach} lebt zudem noch, und hat gewiss Ihren Brief aufgehoben. Finden Sie es nicht der Mühe werth, endlich die Sache einmal, selbst gegen die mir vor allen widerlichen \textls{höflichen} Zweifel der Franzosen, unwidersprechlich abzumachen?\}

\begin{center}
. . . . . . . . . . . . .
\end{center}
%
\clearpage
\SourceLeaf{145}
\begin{center}
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 3. December 1831.
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

Die von Ihnen erwähnte Stelle in \textsc{Zachs} A.\,G.\,E. ist mir wohl bekannt; die Anwendung der M. der kl. Q., deren dort Erwähnung geschieht, betrifft einen früher in derselben Zeitschrift abgedruckten Auszug aus \textsc{Ulugh Beighs} Zeitgleichungs-Tafel, die zu manchen ganz curiosen Resultaten geführt hatte. Diese Resultate hatte ich \textsc{Zach} mitgetheilt mit der Bemerkung, dass ich dabei eine mir eigenthümliche seit Jahren gebrauchte Methode benutzt habe, Grössen, die zufällige Fehler involviren, auf eine willkürfreie consequente Art zu combiniren, ohne ihm jedoch das Wesen der Methode selbst mitzutheilen. Ich glaube Ihnen schon einmal geschrieben zu haben, dass ich auf keinen Fall diese Stelle, worin die Methode zum erstenmale öffentlich angedeutet ist, releviren werde, auch nicht wünsche, dass einer meiner Freunde mit meiner Zustimmung es thue. Diess hiesse \textls{anerkennen, als bedürfe} meine Anzeige (Theoria Motus Corporum Coelestium), dass ich seit 1794 diese Methode vielfach gebraucht habe, einer Rechtfertigung, und dazu werde ich mich nie verstehen. Als \textsc{Olbers} attestirte\HistoricalNote{[*)]}{[*)}{In seiner Abhandlung: Über den veränderlichen Stern im Halse des Schwans; v.\,\textsc{Lindenau} und \textsc{Bohnenberger}, Zeitschrift für Astronomie. Band II. Seite 192. September-October 1816.]}, dass ich ihm 1802\HistoricalNote{[**)]}{[**)}{Sollte heissen »1803«.]} die ganze Methode mitgetheilt habe, war diess zwar gut gemeint; hätte er mich aber vorher gefragt, so würde ich es hautement gemissbilligt haben.

\begin{center}
. . . . . . . . . . . . . . .
\end{center}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Braunschweig, 30. Juli 1806.
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

Hr.\ \textsc{von Zach} schreibt mir noch, dass Sie Sich zur Recension von \textsc{Legendres} Werk über die Kometenbahnen erboten hätten. Mit Vergnügen werde ich Ihnen also das mir von Hrn.\ \textsc{von Zach} zugeschickte Exemplar nach Bremen
%
\SourceLeaf{146}
senden, doch erlauben Sie wohl, dass ich es erst noch einige Wochen behalte. Bei vorläufigem Durchblättern scheint es mir sehr viel Schönes zu enthalten. Vieles von dem, was ich in meiner Methode besonders in ihrer ersten Gestalt Eigenthümliches hatte, finde ich auch in diesem Buche wieder. Es scheint mein Schicksal zu sein, fast in allen meinen theoretischen Arbeiten mit \textsc{Legendre} zu concurriren. So in der höhern Arithmetik, in den Untersuchungen über transcendente Functionen, die mit der Rectification der Ellipse zusammenhangen, bei den ersten Gründen der Geometrie und nun wieder hier. So ist z.\,B.\ auch das von mir seit 1794 gebrauchte Princip, dass man, um mehrere Grössen, die man nicht alle genau darstellen kann, am besten darzustellen, die Summe der Quadrate zu einem Minimum machen müsse, auch in \textsc{Legendres} Werke gebraucht und recht wacker ausgeführt.

\begin{center}
. . . . . . . . . . . . .
\end{center}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 4. October 1809.
\end{center}

. . . . . . . . . Erinnern Sie sich wohl noch, liebster Freund, dass ich bei meiner ersten Anwesenheit in Bremen 1803 mit Ihnen über das Princip gesprochen habe, dessen ich mich bediente, Beobachtungen am genauesten darzustellen, dass nemlich bei gleichem Werthe der Beobachtungen die Summe der Quadrate der Differenzen ein Kleinstes sein muss? Dass wir darüber 1804 in Rehburg gesprochen haben, davon sind mir noch alle Umstände gegenwärtig. Es ist mir daran gelegen, diess zu wissen. Über die Ursache der Frage ein andermal.

\begin{center}
. . . . . . . . . . . . . . .
\end{center}
%
\clearpage
\SourceLeaf{147}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 24. Januar 1812.
\end{center}

\noindent . . . . . . . . . . . Hr.\ \textsc{Delambre} soll, wie ich höre, im franz.\ Moniteur eine ad modum suum sehr weitläuftige Chrie über die moindres carrés gegeben haben; ich lese den Moniteur nicht, welcher auch nur in jährlichen Lieferungen hierher kommt. Vielleicht finden Sie einmal Gelegenheit, \textls{öffentlich} zu bezeugen, dass ich Ihnen schon bei unserer ersten persönlichen Bekanntschaft im Jahr 1803 die Hauptmomente davon declarirt habe. Unter meinen Papieren finde ich, dass ich im Junius 1798, wo mir jene Methode eine \textls{längst} angewandte Sache war, zuerst \textsc{Laplaces} Methode gesehen und die Unverträglichkeit derselben mit den Grundsätzen der Wahrscheinlichkeitsrechnung in einem kurzen Notizen-Journal\HistoricalNote{[*)]}{[*)}{In dem auf Seite 20 bereits erwähnten Tagebuche von \textsc{Gauss} findet sich aus dem Jahre 1798 die Notiz: »\emph{Calculus probabilitatis contra La Place defensus. Gott. Jun. 17}«.]} über meine mathematischen Beschäftigungen angezeigt habe. Im Herbst 1802 habe ich die \textsc{viii}\textsuperscript{ten} Cereselemente in meinem Astronomischen Brouillonbuche nach der Methode der kleinsten Quadrate gefunden eingetragen. Die Papiere, worin ich in frühern Jahren, z.\,B.\ im Frühjahr 1799, auf \textsc{Ulugh Beighs} Zeitgleichungstafel jene Methode angewandt habe, sind verloren gegangen. Das einzige, worüber man sich wundern kann, ist, dass dieses Princip, was sich so leicht von selbst darbietet, dass man auf den Gedanken allein gar keinen besondern Werth legen kann, nicht schon 50 oder 100 Jahr früher von andern, z.\,B.\ \textsc{Euler} oder \textsc{Lambert} oder \textsc{Halley} oder \textsc{Tobias Mayer} angewandt ist, obwohl es ja sehr leicht sein kann, dass z.\,B.\ letzterer so etwas angewandt hat, ohne es zu proclamiren, so wie jeder Rechner nothwendig sich selbst eine Menge Vortheile und Methoden schafft, die er nur gelegentlich durch mündliche Tradition fortpflanzt.

\noindent . . . . . . . . . . . . .

%
\clearpage
\SourceLeaf{148}
\begin{center}
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 6. Juli 1840.
\end{center}

\noindent . . . . . . . . . . .

Sie wissen, dass ich selbst auf das von mir seit 1794 gebrauchte Verfahren, dem später der Name Méthode des moindres quarrés beigelegt ist, niemals grossen Werth gelegt habe. Verstehen Sie mich recht; nicht in Beziehung auf den grossen Nutzen, den sie leistet, der ist klar genug, aber danach taxire ich die Dinge nicht. Sondern deshalb oder in so fern legte ich nicht viel Werth darauf, als vom ersten Anfang an der Gedanke mir so natürlich, so äusserst nahe liegend schien, dass ich nicht im Geringsten zweifelte, viele Personen, die mit Zahlenrechnung zu verkehren gehabt, müssten von selbst auf einen solchen Kunstgriff gekommen sein, und ihn gebraucht haben, ohne deswegen es der Mühe werth zu halten, viel Aufhebens von einer so natürlichen Sache zu machen. Namentlich fiel mir vor allen \textsc{Tobias Mayer} ein, und ich erinnere mich sehr bestimmt, dass ich \textls{oft}, wo ich mit andern von meiner Methode sprach (wie z.\,B.\ während meiner Studirzeit 1795--1798 wirklich vielfach geschehen ist), geäussert habe, ich wolle die allergrösste Wette eingehen, dass \textsc{Tobias Mayer} bei seinen Rechnungen dieselbe Methode schon gebraucht habe. Ich weiss nun jetzt aus jenen Papieren, dass ich jene Wette \textls{verloren} haben würde. In der That enthalten sie Eliminationen, z.\,B.\ von 3 unbekannten Grössen aus 4 oder 5 Gleichungen, aber so, wie es der ordinärste Rechner machen würde, ohne alle Spur irgend einer subtilern Kunst.

\noindent . . . . . . . . . . . .

%
\clearpage
\SourceLeaf{149}
\begin{center}
[IV.]

{\large [KRITISCHE BEMERKUNGEN ZUR METHODE DER KLEINSTEN QUADRATE.]}
\end{center}

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 22. Februar 1819.
\end{center}

\noindent . . . . . . . . . . . Auch bin ich jetzt mit einer neuen Begründung der sogenannten Methode der kleinsten Quadrate beschäftigt. Meine erste Begründung setzt voraus, dass die Wahrscheinlichkeit des Beobachtungsfehlers $x$ durch $e^{-hhxx}$ dargestellt werde, wo denn jene Methode nach aller Strenge und in allen Fällen die wahrscheinlichsten Resultate gibt. Ist das Gesetz der Fehler unbekannt, so ist es \textls{unmöglich} die wahrscheinlichsten Resultate aus \textls{schon gemachten} Beobachtungen anzugeben. \textsc{Laplace} hat die Sache von einer verschiedenen Seite angesehen und ein Princip gewählt, welches auch auf die M.\,d.\,kl.\,Q.\ führt\HistoricalNote{*)}{*)}{und zwar unabhängig von dem Fehlergesetz.}, wenn die Anzahl der Beobachtungen unendlich gross ist. Allein bei einer mässigen Anzahl Beobachtungen bleibt man, wenn das Fehlergesetz unbekannt, ganz im Dunkeln, und \textsc{Laplace} weiss auch selbst für diesen Fall nichts besseres zu sagen, als dass man die Meth.\ der kl.\ Quadrate auch hier anwenden möge, weil sie bequeme Rechnung gewähre. Ich habe jetzt gefunden, dass bei der Wahl eines etwas andern Princips als das \textsc{Laplace}sche (und zwar eines solchen, wo \textls{niemand} in Abrede stellen kann, dass man wenigstens eben so gut zu dessen Annahme befugt sei als zu dem von \textsc{Laplace}, und welches, meiner Meinung nach, \textls{jeder nicht im Voraus Eingenommene} für natürlicher erklären muss als das \textsc{Laplace}sche) man alle jene Vor%
%
\SourceLeaf{150}theile vereinigt geniesst, nemlich die M.\,d.\,kl.\,Q.\ wird in allen Fällen und bei jedem Fehlergesetz die absolut-vortheilhafteste, und die Vergleichung der Genauigkeit der Resultate mit der der Beobachtungen, die ich in meiner Theoria auf das Fehlergesetz $e^{-hhxx}$ gegründet hatte, bleibt allgemein gültig. Zugleich hat man den Vortheil, dass alles durch sehr klare einfache analytische Entwickelungen bewiesen und aufgelöst wird, was bei \textsc{Laplaces} Princip und Behandlung keinesweges der Fall zu sein scheint, so wie namentlich die Generalisirung seines Schlusses von 2 unbekannten Grössen auf jede Anzahl noch nicht die nöthige Evidenz zu haben scheint.

\noindent . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 2. Februar 1825.
\end{center}

\noindent . . . . . . . . . . Die sogenannten wahrscheinlichen Fehler wünsche ich eigentlich, als von Hypothese abhängig, ganz proscribirt; man mag sie aber berechnen, indem man die mittlern mit 0,6744897 multiplicirt.

\noindent . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 15. März 1827.
\end{center}

\noindent Ich bin Ihnen sehr verpflichtet, mein allertheuerster Freund, für die gefällige Übersendung der drei Hefte des Philosophical Magazine. Ich habe die Aufsätze von \textsc{Ivory} durchgesehen, und ich würde sagen müssen, dass ich dadurch sehr befremdet sei, wenn ich nicht durch die Abhandlung in den Philosophical Transactions (1824), deren ich in meinem letzten Briefe erwähnte, schon vorbereitet gewesen wäre. Ich hatte Herrn I.\ längst als einen scharfsinnigen Mathematiker geschätzt, der im Calcul grosse Gewandtheit hat: von \textls{diesem} Urtheil gehe ich auch noch nicht ab; allein rücksichtlich des Hauptpunkts in der erwähnten Abhandlung vermisse ich den logischen Zusammen%
%
\SourceLeaf{151}hang, und erkenne darin nichts weiter als eine baare Petitio principii. Sie werden mich nicht missverstehen. Ich lege wenig Werth auf eine streng logische Einkleidung, die, in Schriften für Männer und Kenner, oft nur Pedanterie sein würde; aber der streng logische Zusammenhang muss sich, wo es nur gefordert wird, überall nachweisen lassen, diess ist eine unerlässliche Bedingung eines guten Vortrags. Wenn ich einen Mathematiker sehr hochschätze, und hierin etwas vermisse, so denke ich immer zuerst, dass es \textls{bloss} im Vortrag liegt, und gehe schwer daran, anzunehmen, dass der Gedanke selbst leer ist. Aber bei Herrn \textsc{Ivorys} drei Aufsätzen bin ich leider dazu genöthigt.

Die Abhandlung über die Kleinsten Quadrate ist denn doch wirklich unter aller Kritik. Welche Verworrenheit, Unklarheit und völliger Mangel logischer Bündigkeit! Aber darüber könnte man noch wegsehen, wenn wirklich ein reeller Gedanke zum Grunde läge. Allein das ist durchaus nicht der Fall. Wie ist es möglich, dass das Geschwätz p. 163 und 164 uns als ein \textls{proof} that this principle leads \textls{necessarily} to the method of the least squares venditirt wird!

In der That weit entfernt, dass daraus eine \textls{Nothwendigkeit} der M. der kl. Q. folge, kann man dieses Ganze\HistoricalNote{*)}{*)}{Versteht sich mit Ausnahme der Folge, dass $\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\cdots$ ein Minimum wird; aber diess soll ja eben nicht \textls{Axiom} sein, sondern bewiesen werden.} auf \textls{jede beliebige} andere Behandlung der vorgegebenen Gleichungen anwenden; z. B. wenn, anstatt sie mit $a$, $a^{\prime}$, $a^{\prime\prime}$ zu multipliciren, man sie mit irgend einer Potenz dieser Coefficienten multiplicirte, oder auch sie dividirte. Die Abhandlung scheint in der That halb im Schlafe geschrieben zu sein, und Sie erlassen mir wohl noch mehrere einzelne Stellen anzustechen, die Sie sogleich selbst bemerken werden, sobald Sie nur nicht von einer vorgefassten Meinung ausgehen, dass irgend etwas daran ist.

Wenig besser scheint mir der andere Aufsatz über die Pendellängen; die Vorwürfe, die er der Anwendung der M. der kl. Q. macht, zeigen nur, dass ihr Geist dem Hrn. I. ganz fremd ist. Ich finde, dass Hr. \textsc{Sabine} diese Methode im Wesentlichen ganz richtig angewandt hat (— die Form der Anwendung ist allerdings nicht die zweckmässigste, und ich habe, unter uns gesagt, eigentlich \textsc{Sabine}, \textsc{Paucker} und \textsc{Muncke} in der neuen Ausgabe von \textsc{Gehler}, bei meiner
%
\SourceLeaf{152}
Anmerkung in den A. N. Nr. 110, p. 230\HistoricalNote{[*)]}{[*)}{Vgl. Band VI, S. 457.]}, mit im Sinn gehabt —); aber darin hat er gefehlt, dass er den mittlern zu befürchtenden Fehler in den Resultaten nicht mit berechnet hat, und dass er durch einen Umstand, welchen Herr \textsc{Ivory} mit Recht tadelt, nemlich durch die Zusammenstellung der verschiedenen Resultate aus verschiedenen Combinationen, wobei immer seine Beobachtungen in der Nähe des Äquators einen überwiegenden Einfluss behalten müssen, den Schein einer viel grössern Genauigkeit der Endresultate hervorbringt, als diese wirklich haben. In der That ist es damit gewissermassen so, obwohl lange nicht in dem Masse, wie der verstorbene \textsc{Ende} zuweilen Polhöhenbestimmungen nach \textsc{Douwes}’ Methode machte, indem er immer \textls{dieselbe} Höhe in der Nähe des Mittags mit \textls{verschiedenen} weit davon entfernten verband und dann Resultate fand, die innerhalb $0^{\prime\prime},01$ übereinstimmten.

Einzeln widerlegen kann man diesen Aufsatz von \textsc{Ivory} eben so schwer, da darin eben so wenig logische Ordnung ist; ich finde auch nicht den allerkleinsten Grund gegen die Zweckmässigkeit der M. der kl. Q. darin, aber was soll man von dem Verfahren sagen, welches \textsc{Ivory} dafür substituiren will, indem er die kleinste Pendellänge mit vielen in grosser Breite combinirt, das ist ja eines verständigen Mathematikers ganz unwürdig und eigentlich das \textsc{Ende}sche Verfahren\HistoricalNote{[**)]}{[**)}{Die vorstehende Kritik bezieht sich auf folgende Arbeiten J. \textsc{Ivorys}:
\par\hangindent1.5em 1. On the method of least squares. Phil. Mag. (Tilloch), \textsc{lxviii}, 1826, S. 161—165.
\par\hangindent1.5em 2. On the Ellipticity of the Earth, as deduced from Experiments made with the Pendulum. Phil. Mag. (Tilloch), \textsc{lxviii}, 1826, S. 3—10, 92—101, 241—245, 246—251, 321—326, 350—353.]}. . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} an \textsc{Encke}. Göttingen, 23. August 1831.\end{center}

. . . . . . . . . . . . . .

Nicht ohne Interesse habe ich aus Ihrem Briefe den Gang gesehen, den Sie zur Rechtfertigung des Verfahrens, das arithmetische Mittel zu nehmen, eingeschlagen haben. Ich finde diesen Gang sehr beifallswerth, in so fern auf die Frage, was zu thun sei, eine von allen Betrachtungen der Wahrscheinlich%
%
\SourceLeaf{153}keitsrechnung ganz unabhängige Antwort gegeben werden soll. Nur kann ich nicht wohl einräumen, das, was man auf diese Art erhält, den \textls{wahrscheinlichsten} Werth zu nennen. In der That ist die Aufgabe, den wahrscheinlichsten Werth zu finden, eine mathematisch ganz bestimmte, die aber ihrer Natur nach die Kenntniss des Fehlergesetzes voraussetzt und \textls{nur} in dem einzigen Falle, wo diess durch die Form $e^{-kkxx}$ ausgedrückt wird, auf die arithmetischen Mittel führt. Allgemein zu reden ist die Wahrscheinlichkeit des wahrscheinlichsten Werths auch nur unendlich klein, nemlich wenn $a$ der wahrscheinlichste Werth aus einer \textls{stetigen} Gesammtheit ist, so bedeutet diess im Grunde nur so viel, dass

\Needspace{7\baselineskip}
\begin{quote}
die Wahrscheinlichkeit, der wahre Werth liege zwischen $a-\omega$ und $a+\omega$, grösser ist als die Wahrscheinlichkeit, der wahre Werth liege zwischen irgend einem andern Paar eben so weiter Grenzen, in so fern $\omega$ unendlich klein ist.
\end{quote}

Genau besehen hat aber eben deshalb solcher wahrscheinlichster Werth nur wenig praktisches Interesse, viel weniger als derjenige Werth, wobei der zu befürchtende Irrthum im Durchschnitt am wenigsten schädlich ist, daher ich (ausser andern freilich eben so wichtigen oder noch viel wichtigern Gründen) dieses zweite mit dem ersten ja nicht zu verwechselnde Princip vorgezogen habe.

. . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} an \textsc{Bessel}. Göttingen, 28. Februar 1839.\end{center}

. . . . . . . . . . . . . . . .

Ihren Aufsatz in den Astronomischen Nachrichten über die Annäherung des Gesetzes für die Wahrscheinlichkeit aus zusammengesetzten Quellen entspringender Beobachtungsfehler an die Formel $e^{-\frac{xx}{hh}}$ habe ich mit grossem Interesse gelesen; doch bezog sich, wenn ich aufrichtig sprechen soll, dieses Interesse weniger auf die Sache selbst, als auf Ihre Darstellung. Denn jene ist mir seit vielen Jahren familiär, während ich selbst niemals dazu gekommen bin, die Entwickelung vollständig auszuführen.

%
\SourceLeaf{154}
Dass ich übrigens die in der Theoria Motus Corporum Coelestium angewandte Metaphysik für die Methode der kleinsten Quadrate späterhin habe fallen lassen, ist vorzugsweise auch aus einem Grunde geschehen, den ich selbst öffentlich nicht erwähnt habe. Ich muss es nemlich in alle Wege für weniger wichtig halten, denjenigen Werth einer unbekannten Grösse auszumitteln, dessen Wahrscheinlichkeit die grösste ist, die ja doch immer nur unendlich klein bleibt, als vielmehr denjenigen, an welchen sich haltend man das am wenigsten nachtheilige Spiel hat; oder wenn $fa$ die Wahrscheinlichkeit des Werths $a$ für die Unbekannte $x$ bezeichnet, so ist weniger daran gelegen, dass $fa$ ein Maximum werde, als daran, dass $\int fx \cdot F(x-a)\,dx$, ausgedehnt durch alle möglichen Werthe des $x$, ein Minimum werde, indem für $F$ eine Function gewählt wird, die immer positiv und für grössere Argumente auf eine schickliche Art immer grösser wird. Dass man dafür das Quadrat wählt, ist rein willkürlich und diese Willkürlichkeit liegt in der Natur der Sache. Ohne die bekannten ausserordentlich grossen Vortheile, die die Wahl des Quadrats gewährt, könnte man jede andere jenen Bedingungen entsprechende wählen und thut es auch in ganz singulären Fällen. Ich weiss aber nicht, ob ich mich hinlänglich klar über das, was ich eigentlich mit dieser Distinction meine, ausgedrückt habe, und bitte im entgegengesetzten Fall um gütige Entschuldigung.

. . . . . . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 25. November 1844.\end{center}

. . . . . . . . . . . .

Beim mündlichen Vortrage der Lehre von der Methode der kleinsten Quadrate pflege ich gerade den umgekehrten Weg von demjenigen zu nehmen, den in einer gedruckten Abhandlung einzuschlagen verständig ist. Ich lehre nemlich \textls{zuerst} die Art sie anzuwenden, nach Massgabe der Umstände, mehr oder weniger von den feinern Kunstgriffen einmischend. Dann erst nehme ich, soweit dazu Zeit übrig bleibt, die verschiedenen Begründungsarten vor,
%
\SourceLeaf{155}
welche kennen zu lernen erst für den ein lebhaftes Interesse haben kann, der
die Methoden schon zu gebrauchen versteht. Ich pflege drei Begründungsarten
vorzutragen:

\begin{enumerate}
\item[1)] eine bloss auf Principien der Zweckmässigkeit basirte, die sich, sehr
einleuchtend, leicht machen lässt,
\item[2)] die in der Th. M. C. C. gelehrte Anknüpfungsart an die
Wahrscheinlichkeitsrechnung,
\item[3)] die davon \textls{durchaus verschiedene} Anknüpfungsart an die
Wahrscheinlichkeitsrechnung, welche in der Theoria Combinationis
Observationum vorgetragen, und nach meiner Überzeugung die ausschliesslich
einzige zulässige ist.
\end{enumerate}

Für jeden, der mit dieser Lehre noch ganz unbekannt ist, halte ich diese
Reihefolge für die zweckmässigste. Fremde Darstellungen kenne ich aber
keine, die ich empfehlen könnte. Was aber No. 1) betrifft, so kann Herr
\textsc{Warensdorf} diess aus unzähligen Büchern lernen (was das A. B. C. der Sache
betrifft) und es ist ziemlich einerlei, welches er wählt, wenn er nur das,
was fast bei allen schlecht ist, nachher Gelegenheit nimmt bei sich zu
verbessern. So z. B. legen diese Bücher keinen hinlänglichen Druck darauf,
dass man auch dann, wenn die beobachteten Grössen schon linearische
Functionen von den unbekannten Elementen sind (wie bei der Pendellänge
$x+y\sin\varphi^2$), man doch nicht diese Elemente als die unbekannten
Grössen der Aufgabe betrachten, sondern dazu die an schon bekannte
\textls{möglichst genäherte} Werthe anzubringenden Correctionen wählen soll, u. s. w.

. . . . . . . . . . . .
%
\clearpage
\SourceLeaf{156}
\begin{center}
[V.]

{\large [KLEINERE BEITRÄGE\\
ZUR METHODE DER KLEINSTEN QUADRATE.]}
\end{center}

$A,\ B,\ B^{\prime},\ \ldots\ B^{(n-1)}$ seien linearische Functionen von $x$ und
andern unbekannten Grössen.
\[
\begin{array}{rl}
A&=\alpha x+\cdots\\
B&=\beta x+\cdots\\
B^{\prime}&=\beta^{\prime} x+\cdots\\
.&\hphantom{=} .\\[-.6em]
.&\hphantom{=} .\\
B^{(n-1)}&=\beta^{(n-1)}x+\cdots.
\end{array}
\]
\[
\Omega = (\lambda A)^2+(\mu B)^2+(\mu^{\prime} B^{\prime})^2+(\mu^{\prime\prime} B^{\prime\prime})^2+\cdots
\]
soll ein Minimum werden.

Man setze
\[
\frac{\alpha}{\beta}=l,\qquad \frac{\mu}{\lambda l}=\mathrm{tang}\,\varphi,\qquad
\frac{\mu\,\mathrm{tang}\,\varphi}{\lambda}=k,
\]
\[
A+kB=A^{\prime},\qquad A-lB=C,
\]
\[
\lambda\cos\varphi=\lambda^{\prime},\qquad \lambda\sin\varphi=\nu,
\]
so ist
\[
(\lambda^{\prime} A^{\prime})^2+(\nu C)^2=(\lambda A)^2+(\mu B)^2,
\]
und $C$ von $x$ frei.

Der Coefficient von $x$ in $A^{\prime}$ wird $=\dfrac{\alpha}{\cos\varphi^2}$.

%
\SourceLeaf{157}
Fährt man auf dieselbe Art weiter fort, so erhält $\Omega$ die Gestalt
\[
\Omega = (\nu C)^2+(\nu^{\prime} C^{\prime})^2+(\nu^{\prime\prime} C^{\prime\prime})^2+\cdots+(\nu^{(n-1)} C^{(n-1)})^2+(\beta^{(n)} B^{(n)})^2,
\]
wo alle $C$ von $x$ frei sind.

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 14. April 1819.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . .
\end{center}

Eben so ist mir Ihre Erinnerung gegen die richtige Formel für das Gewicht
des Resultats einer Combination von 2 Bestimmungen, deren Gewichte $p$, $q$
sind, nemlich $\dfrac{pq}{p+q}$, nicht recht erklärlich, es sei denn, dass
Sie meinen Brief nicht mit der Stelle bei \textsc{Littrow} zusammengehalten haben.
Allerdings setze ich voraus, dass die partiellen Resultate von einander
\textls{unabhängig} sind. Aber es kommt darauf an, von \emph{was für} Combinationen
die Rede ist, und da ist in dem \emph{vorliegenden Fall} der Umstand, dass
$\dfrac{pq}{p+q}$ immer $<p$ und $<q$ wird, nicht ungereimt, sondern das
Gegentheil würde ungereimt sein. Nehmen wir einen andern ganz ähnlichen
Fall. \textsc{Schumacher} hat die Absicht einen Längengradbogen zu messen. Es seien
seine äussersten Punkte $A$ und $C$. Er kann dieselben, d. h. seine
Raketen, nicht unmittelbar vergleichen, sondern bedarf eines
Zwischenpunkts $B$; vergleicht er zuerst $A$ mit $B$ 100mal, und nachher
$C$ mit $B$ auch 100mal, so haben die partiellen Längenunterschiede
$B-A$, $C-B$ eine grosse, und gleich grosse Zuverlässigkeit, deren Gewicht
durch $100=p$, $100=q$ angezeigt wird. Allein die aus der Verbindung von
beiden abgeleitete Differenz der Örter $C$, $A$ wird ja offenbar weniger
zuverlässig sein, als wenn sie aus 100 unmittelbaren Vergleichungen
abgeleitet wäre. Wie viel das Gewicht des Resultats aus dieser Combination
geringer sei, kann nur die Wahrscheinlichkeitstheorie lehren. Sie ergibt,
dass dieses \textls{geschlossene} Resultat nur so genau sei, als das Mittel
aus 50 directen Vergleichungen. Nur wenn $q=\infty$, also $C-B$ absolut
genau, wird das \textls{geschlossene} Resultat für $C-A$ eben so genau, wie
das benutzte $B-A$ war, wie es ja auch die Natur der Sache mit sich
bringt. \textsc{Littrows} falsche Formel würde für $q=\infty$ das absurde Resultat
$4p$ geben. --- Ich vermuthe, dass \textsc{Littrow} dadurch irre geleitet ist, dass der
%
\SourceLeaf{158}Bestimmung der Polhöhe aus $p$ untern und $q$ obern Culminationen das
Gewicht $\dfrac{4pq}{p+q}$ beigelegt wird, welches auch ganz richtig ist;
aber die Polhöhe ist nicht die Summe, sondern nur die \textls{halbe} Summe der
Zenith-Distanzen in oberer und unterer Culmination. Der Fall ist also ganz
verschieden. Allgemein lässt sich zeigen, \textls{ohne viele Mühe} aus den
Grundsätzen meiner Theoria, und \textls{äusserst leicht} bei meiner neuen
Begründung, dass, --- wenn eine Grösse $w$ aus der Combination der Grössen
$x,y,z$ etc. entsteht, so dass $w=\alpha x+\beta y+\gamma z+\text{etc.}$;
wenn dann ferner die Werthe von $x,y,z$ etc. unabhängig von einander so
ausgemittelt sind, dass diesen Bestimmungen resp. die Gewichte $p,q,r$ etc.
beizulegen sind, --- dass dann der hieraus hervorgehende Werth von $w$
eine solche Zuverlässigkeit habe, deren Gewicht durch $\frac{1}{\dfrac{\alpha\alpha}{p}+\dfrac{\beta\beta}{q}+\dfrac{\gamma\gamma}{r}+\text{etc.}} $ ausgedrückt wird.

(Gewicht ist übrigens immer dem Quadrate der Genauigkeit
direct, oder dem Quadrate des sogenannten wahrscheinlichen Fehlers
umgekehrt proportional; welches aber kein Lehrsatz, sondern bloss die
\textls{Definition} des Worts Gewicht ist.)

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 25. Februar 1825.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

P. S. Die Vertheilung der Fehler in Gruppen, um die Summe der Quadrate zu
finden, hat \textls{allemal} die Wirkung, diese zu klein, also die Genauigkeit
scheinbar grösser zu machen, als sie ist.

Es seien die Fehler
\[
\begin{array}{lll}
a,\ a^{\prime},\ a^{\prime\prime}\ .\ .\ .\ .\ ., & \text{Anzahl}=\alpha, & \text{Mittel}=A, \\
b,\ b^{\prime},\ b^{\prime\prime}\ .\ .\ .\ .\ ., & \text{»}\ \ \beta, & \text{»}\ \ B, \\
c,\ c^{\prime},\ c^{\prime\prime}\ .\ .\ .\ .\ ., & \text{»}\ \ \gamma, & \text{»}\ \ C, \\
& \text{etc.,} &
\end{array}
\]
so ist genau
\[
aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}\ldots=\alpha A^2+(a-A)^2+(a^{\prime}-A)^2+(a^{\prime\prime}-A)^2+\text{etc.}
\]
\[
bb+b^{\prime}b^{\prime}+b^{\prime\prime}b^{\prime\prime}\ldots=\beta B^2+(b-B)^2+(b^{\prime}-B)^2+(b^{\prime\prime}-B)^2+\text{etc.}
\]
\[
cc+c^{\prime}c^{\prime}+c^{\prime\prime}c^{\prime\prime}\ldots=\gamma C^2+(c-C)^2+(c^{\prime}-C)^2+(c^{\prime\prime}-C)^2+\text{etc.}
\]
\[
\text{etc.}
\]

%
\SourceLeaf{159}
Indem man also für die Summe $\alpha A^2+\beta B^2+\gamma C^2+\cdots$ annimmt, vernachlässigt
man alle $(a-A)^2+(a^{\prime}-A)^2+\cdots$, $(b-B)^2+(b^{\prime}-B)^2+\cdots$, $\cdots$, die alle positiv sind.

Der Beweis ist leicht: nemlich
\[
\begin{aligned}
aa &= [A+(a-A)]^2 = AA+2A(a-A)+(a-A)^2\\
a^{\prime}a^{\prime} &= [A+(a^{\prime}-A)]^2 = AA+2A(a^{\prime}-A)+(a^{\prime}-A)^2\\
a^{\prime\prime}a^{\prime\prime} &= [A+(a^{\prime\prime}-A)]^2 = AA+2A(a^{\prime\prime}-A)+(a^{\prime\prime}-A)^2
\end{aligned}
\]
\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}
\[
\Sigma aa = \alpha AA+2A\Sigma(a-A)+\Sigma(a-A)^2
\]
oder da $\Sigma(a-A)=\Sigma a-\alpha A=0,$
\[
\Sigma aa = \alpha AA+\Sigma(a-A)^2.
\]
\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 3. Mai 1827.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

Zu einer erfolgreichen Anwendung der Wahrscheinlichkeitsrechnung auf Beobachtungen ist
allemal umfassende \textls{Sach}kenntniss von höchster Wichtigkeit. Wo diese fehlt, ist das
Ausschliessen wegen grösserer Differenz immer misslich, wenn nicht die Anzahl der
vorhandenen Beobachtungen sehr gross ist. Alle einzelnen Bestandtheile des
Beobachtungsfehlers, deren Vermeidung ausser unserer Gewalt liegt, haben gewiss Grenzen,
wenn wir auch nicht im Stande sind, sie scharf anzugeben. Es gibt sehr viele Fälle, wo wir
mit Gewissheit sagen können, dass ein vorgekommener grosser Fehler ausserhalb der Grenzen
der Möglichkeit solcher Fehler liegt, und ein ausserordentliches Versehen begangen sein
muss. Die muss man natürlich ausschliessen. So lange man sich aber die Möglichkeit denken
kann, dass der Fehler durch unglückliche Conspiration der Bestandtheile hervorgegangen ist,
soll man nicht ausschliessen. Zuweilen kann es freilich auch Fälle geben, wo man
zweifelhaft ist, ob man sie zur ersten oder zweiten Classe zählen soll; da halte man es wie
man will,
%
\SourceLeaf{160}mache sich aber zum Gesetz, nichts zu verschweigen, damit andere nach Gefallen auch anders
rechnen können. Die Zahlwerthe der Resultate werden, man halte es, wie man wolle, gleiche
Brauchbarkeit haben, aber ihre Zuverlässigkeit riskirt man für zu gross auszugeben, wenn man
mit dem Ausschliessen zu schnell bei der Hand ist. Geschäfte dieser Art scheinen mir schon
mehr Analogie mit dem \textls{Handeln im Leben} zu haben, wo man selten oder nie mathematische
Strenge und Gewissheit hat und wo man sich begnügen muss, nach bester überlegter Einsicht
zu verfahren.

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 2. April 1840.
\end{center}

. . . . . . . . . . In Beziehung auf den wissenschaftlichen Inhalt Ihres Briefes will ich bloss auf die
Bedenklichkeit, die Sie Sich, unnöthigerweise, wegen Heterogeneität von Winkel- und
Linien-Messungen machen, ein Paar Worte erwiedern.

Sind $q, q^{\prime}, q^{\prime\prime}, q^{\prime\prime\prime}$ etc. überhaupt durch Beobachtung gefundene Grössen, homogen oder
heterogen ist ganz gleichgültig, und bezeichnet man mit $dq, dq^{\prime}, dq^{\prime\prime}\ldots$ die
Differenzen zwischen Beobachtung und Rechnung nach irgend einem System von Elementen, so
ist das Princip der Methode der kleinsten Quadrate \textls{durchaus nicht}, dass
\[
dq^2+dq^{\prime2}+dq^{\prime\prime2}+\text{etc.}
\]
ein Minimum werden soll, sondern dass
$\left(\dfrac{dq}{m}\right)^2+\left(\dfrac{dq^{\prime}}{m^{\prime}}\right)^2+\left(\dfrac{dq^{\prime\prime}}{m^{\prime\prime}}\right)^2+$etc.
ein Minimum werde, wo $m, m^{\prime}, m^{\prime\prime}\ldots$ die respectiven bei den einzelnen Daten zu
befürchtenden mittlern Fehler bedeuten. Nur dadurch, dass in der Praxis so überwiegend oft
solche Fälle vorkommen, wo $m=m^{\prime}=m^{\prime\prime}=m^{\prime\prime\prime}$ etc. gesetzt werden kann oder muss, wird man
verleitet, das erste Énoncé gelten zu lassen und zu vergessen, dass nur das zweite das
allgemein gültige ist.

Um von diesem Princip Gebrauch machen zu können, muss man, wenn auch nicht genau, doch
einigermassen genähert, wenn auch nicht die Grössen
%
\SourceLeaf{161}$m, m^{\prime}, m^{\prime\prime}, m^{\prime\prime\prime}$ etc. selbst, doch ihr Verhältniss (i. e. das Verhältniss der Zahlen,
wodurch sie ausgedrückt werden, indem im Fall der Heterogeneität beliebig Einheiten für
jedes zum Grunde gelegt werden) kennen. Mittel zu einiger Schätzung wenigstens wird man bei
Mutterwitz fast immer finden; wo aber alle Kenntniss gänzlich fehlt, da liegt es doch
wahrhaftig nicht an der Methode selbst, dass sie ihre Dienste versagen muss. \textls{Sachkenntniss}
kann bei Anwendung der M. d. kl. Q. niemals erlassen werden. So wird es also eben von der
\textls{Sachkenntniss} jedesmal abhängen, in wie fern man bei \textls{Linearmessungen} den zu befürchtenden
mittlern Fehler für kleinere und grössere Distanzen gleich oder ungleich, und im letztern
Falle, wie man ihn von der Grösse abhängig setzen soll. Exempli gratia bei kleinen
Distanzen, wo z. B. mit einer 3 Meter langen Messruthe gemessen ist, wird, wenn die Distanz
selbst nur \textls{sehr wenige} Meter beträgt, der Fehler ganz oder fast allein von der Theilung
abhängen; muss aber der Massstab viele hundert male umgeschlagen werden, so tritt eine ganz
verschiedene Fehlerquelle ins Spiel.

\begin{center}
. . . . . . . . . . . .
\end{center}
%
\clearpage
\SourceLeaf{162}
\begin{center}
[VI.]

{\large [EINE AUSGLEICHSFORMEL FÜR\\ MORTALITÄTSTAFELN.]}
\end{center}

Das reine Resultat der Erfahrungen über die Tontinen ist folgendes:

$a$ Anzahl der zu Anfang des $3^{\text{ten}}$, $\dfrac{a}{x}$ Anzahl der zu Anfang des
$n^{\text{ten}}$ Jahres Lebenden:

\begin{center}
\begin{tabular}{cc|cc}
$n$ & $\log x$ & $n$ & $\log x$ \\
3 & 0 & 52 & 0,24220 \\
7 & 0,03547 & 57 & 0,28735 \\
12 & 0,06075 & 62 & 0,34577 \\
17 & 0,07687 & 67 & 0,42323 \\
22 & 0,09718 & 72 & 0,54021 \\
27 & 0,11871 & 77 & 0,72623 \\
32 & 0,14038 & 82 & 1,02073 \\
37 & 0,16404 & 87 & 1,43402 \\
42 & 0,18579 & 92 & 2,09812 \\
47 & 0,21004 & 97 & 3,17730 \\
\end{tabular}
\end{center}

Befriedigend wird $\log x$ dargestellt durch die Formel
\[
\log x = A+Bb^n-Cc^n,
\]
%
\SourceLeaf{163}wo
\[
\begin{array}{rl}
A &= 0{,}48213\\
\log B &= 6{,}66231 - 10\\
\log C &= 9{,}67925 - 10\\
\log b &= 0{,}03909.7 \\
\log c &= -0{,}00422.25
\end{array}
\]

Der Werth von $A$ ergibt sich aus
\[
\begin{array}{r@{\quad}l|r@{\quad}l}
n=3 & 0{,}46347 & n=52 & 0{,}48081\\
7 & 0{,}48097 & 57 & 0{,}48409\\
12 & 0{,}48459 & 62 & 0{,}48527\\
17 & 0{,}47976 & 67 & 0{,}48097\\
22 & 0{,}47966 & 72 & 0{,}47736\\
27 & 0{,}48097 & 77 & 0{,}48150\\
32 & 0{,}48224 & 82 & 0{,}49766\\
37 & 0{,}48463 & 87 & 0{,}48097\\
42 & 0{,}48325 & 92 & 0{,}47698\\
47 & 0{,}48097 & 97 & 0{,}51417
\end{array}
\]

\Needspace{7\baselineskip}
\begin{center}
BEMERKUNGEN.
\end{center}

Die Aufgaben [I.] und [II.] sowie die erste Notiz unter [V.], S.\,149/150, sind ein und demselben Handbuch entnommen. [VI.] befindet sich auf einem Blatte am Ende des Buchs der \textsc{Gauss}-Bibliothek: Essai sur les probabilités de la durée de la vie humaine. Par M. \textsc{Deparcieux}. Paris, 1746.

\hfill \textsc{Börsch}, \textsc{Krüger}.

\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_original_06}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_original_07}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_original_08}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_original_09}
\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\HistoricalNote}[3]{\begingroup\GaussNewcommand{\thefootnote}{#1}\footnotemark\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\GaussNewcommand{\EqualsOverGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\kern1pt\hbox{$>$}}}}
\providecommand{\CyrillicFont}{\fontencoding{OT2}\fontfamily{wncyr}\selectfont}
\GaussNewcommand{\gausscyr}[1]{{\CyrillicFont #1}}
\GaussNewcommand{\TripleParallel}{\mathrel{\rotatebox{-12}{$\vert$}\mkern-2mu\rotatebox{-12}{$\vert$}\mkern-2mu\rotatebox{-12}{$\vert$}}}
\GaussNewcommand{\FourRingCross}{\mathord{\tikz[baseline=-.12em,x=1em,y=1em,line width=.035em]{\draw (-.30,0)--(.30,0) (0,-.30)--(0,.30);\draw (-.40,0) circle (.10);\draw (.40,0) circle (.10);\draw (0,-.40) circle (.10);\draw (0,.40) circle (.10);}}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Theorie der krummen Flächen}{orig10-div-370-0}\hypertarget{orig10-div-370-0}{}\zlabel{orig10-div-370-0}\SourceLeaf{370}%
\begin{center}
\vspace*{2in}
{\Large THEORIE DER KRUMMEN FLÄCHEN.\par}
\vspace{1cm}
NACHTRÄGE ZU BAND IV.
\end{center}
\clearpage
%
\SourceLeaf{372}%
\begin{center}
{\large NACHLASS UND BRIEFWECHSEL.\par}
\bigskip
PRAECEPTA GENERALISSIMA\\
PRO INVENIENDIS CENTRIS CIRCULI OSCULANTIS AD QUODVIS CURVAE DATAE PUNCTUM DATUM.
\end{center}

Definiatur situs puncti cuiusvis in plano dato per duas variabiles $x,y$ (sive sint distantiae a punctis sive lineis datis sive anguli etc.), sintque
\[
P=0,\qquad P^{\prime}=0
\]
aequationes duarum curvarum, designantibus $P,P^{\prime}$ functiones quascunque ipsarum $x,y$; porro sit
\[
\begin{aligned}
dP&=p\,dx+q\,dy,&dP^{\prime}&=p^{\prime}\,dx+q^{\prime}\,dy,\\
d^2P&=r\,dx^2+2s\,dx\,dy+t\,dy^2,&d^2P^{\prime}&=r^{\prime}\,dx^2+2s^{\prime}\,dx\,dy+t^{\prime}\,dy^2.
\end{aligned}
\]
Tunc curvae punctum per
\[
x=\xi,\qquad y=\eta
\]
definitum commune habebunt, si pro hisce valoribus
\[
P=P^{\prime};
\]
praeterea in hoc puncto eandem tangentem habebunt, si insuper
\[
pq^{\prime}=p^{\prime}q;
\]
%
\SourceLeaf{373}%
denique etiam eundem circulum osculantem habebunt, si insuper
\[
\frac{rqq-2spq+tpp}{r^{\prime}q^{\prime}q^{\prime}-2s^{\prime}p^{\prime}q^{\prime}+t^{\prime}p^{\prime}p^{\prime}}=\frac{p^3}{p^{\prime3}}=\frac{q^3}{q^{\prime3}}.
\]
Hinc facile est circulum osculantem determinare, si altera curvarum circulum denotare supponitur.

Ita si $x,y$ sunt coordinatae orthogonales, centrum circuli osculantis definietur per aequationes
\[
\begin{aligned}
x&=\xi+\frac{p(pp+qq)}{rqq-2spq+tpp}\\[5pt]
y&=\eta-\frac{q(pp+qq)}{rqq-2spq+tpp}.
\end{aligned}
\]
\needspace{7\baselineskip}
\begin{center}BEMERKUNG.\end{center}

Die vorstehende Notiz findet sich auf dem Umschlage des Werkes: \textit{Elementorum analyseos infinitorum Joanni Andreae Segneri Pars I.} Halle 1761 und stammt höchst wahrscheinlich aus dem Ende des achtzehnten Jahrhunderts.\par\nobreak\hfill\textsc{Stäckel.}\par
%
\clearpage
\SourceLeaf{374}%
\begin{center}{\large [DIE OBERFLÄCHE DES ELLIPSOIDS.]\par}\end{center}
\begin{center}[1.]\end{center}

Wenn jeder Punkt einer Fläche durch denjenigen Punkt einer Kugelfläche mit Halbmesser 1 repräsentirt wird, dessen Radius mit der Normale des ersten Punkts parallel ist, und ein Element der Kugelfläche $d\sigma$ einem Element der Fläche $ds$ correspondirt, so ist
\[
\frac{d\sigma}{ds}=\frac{\dfrac{ddz}{dx^2}\dfrac{ddz}{dy^2}-\left(\dfrac{ddz}{dx\,dy}\right)^2}{\left(1+\left(\dfrac{dz}{dx}\right)^2+\left(\dfrac{dz}{dy}\right)^2\right)^2}=\frac1{rr^{\prime}},
\]
wenn $r$ und $r^{\prime}$ die beiden äussersten Krümmungshalbmesser sind.
\begin{center}[2.]\end{center}

Wenn $d\sigma$ den Raum auf der Himmelskugel bedeutet, welcher dem Elemente $ds$ der Oberfläche des Ellipsoids
\[
\left[\frac{xx}{aa}+\frac{yy}{bb}+\frac{zz}{cc}=1\right]
\]
entspricht, so wird
\[
ds=aabbcc\left(\frac{xx}{a^4}+\frac{yy}{b^4}+\frac{zz}{c^4}\right)^2d\sigma.
\]
Sind hier $\xi,\eta,\zeta$ die Coordinaten des Punktes der Himmelskugel, so wird
%
\SourceLeaf{375}%
\[
\begin{gathered}
\xi=\frac{rx}{aa},\qquad\eta=\frac{ry}{bb},\qquad\zeta=\frac{rz}{cc},\\[4pt]
rr=aa\xi\xi+bb\eta\eta+cc\zeta\zeta,
\end{gathered}
\]
also
\[
ds=\frac{aabbcc\,d\sigma}{{(aa\xi\xi+bb\eta\eta+cc\zeta\zeta}^{2}}.
\]
\needspace{14\baselineskip}

Soll die ganze Oberfläche des Sphäroids bestimmt werden, so ist
\[
d\sigma=\cos\varphi\,.\,d\varphi\,.\,d\lambda
\]
zu setzen und die doppelte Integration von $\lambda=0$ bis $\lambda=360^{0}$ und von $\varphi=-90^{0}$ bis $\varphi=+90^{0}$ auszuführen. Die erstere ist leicht und man hat dann, $\sin\varphi=x$ gesetzt, die ganze Oberfläche
\[
=\int\frac{\pi aabbcc\,.(aa+bb-(aa+bb-2cc)xx)\,dx}{(aa-(aa-cc)xx)^{\frac32}\,.(bb-(bb-cc)xx)^{\frac32}}
\]
von $x=-1$ bis $x=+1$.

Dieses Integral verwandelt sich leicht in folgendes (allgemein)
\[
\begin{aligned}
&\pi aabbcc\,\frac{\left(\dfrac1{aa}+\dfrac1{bb}-\dfrac1{cc}\right)x+\left(\dfrac{(aa-cc)(bb-cc)}{aabbcc}\right)x^3}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\\[7pt]
&\quad+\pi aabbcc\int\frac{\dfrac1{cc}-\dfrac{(aa-cc)(bb-cc)}{aabbcc}xx}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\,dx,
\end{aligned}
\]
also von $x=-1$ bis $x=+1$ in folgenden Werth
\[
2\pi cc+2\pi\int\frac{aabb-(aa-cc)(bb-cc)xx}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\,dx,
\]
das Integral von $x=0$ bis $x=1$ genommen.
%
\SourceLeaf{376}%
\needspace{10\baselineskip}
\begin{center}BEMERKUNGEN.\end{center}

\textsc{Gauss} hat die vorstehende Notiz auf dem Einsatzblatte eines Sammelbandes niedergeschrieben, der einige seiner Abhandlungen aus den Jahren 1799 bis 1813 enthält.

Die Integration nach $\lambda$ beruht auf der bekannten Formel:
\[
\int_0^\pi\frac{d\psi}{(u+v\cos\psi)^2}=\frac{\pi u}{(u+v)^{\frac32}(u-v)^{\frac32}};
\]
dabei ist
\[
\begin{aligned}
\psi&=2\lambda\\
u&=\tfrac12(a^2+b^2)\cos\varphi^2+c^2\sin\varphi^2\\
v&=\tfrac12(a^2+b^2)\cos\varphi^2
\end{aligned}
\]
zu setzen, was der Substitution
\[
\xi=\cos\varphi\cos\lambda,\qquad\eta=\cos\varphi\sin\lambda,\qquad\zeta=\sin\varphi
\]
entspricht.\par\nobreak\hfill\textsc{Stäckel.}\par
%
\clearpage
\SourceLeaf{377}%
\begin{center}\large [CONFORME ABBILDUNG. KRÜMMUNGSMASS.]\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 5. Juli 1816.\end{center}

\mbox{. . . . . . .} Das Programm mit der Preisfrage Ihrer Societät ist mir noch nicht zu Gesichte gekommen. Mit \textsc{Lindenau} habe ich auch über eine Preisfrage conferirt, die in der neuen Zeitschrift mit dem Preise von 100 Ducaten aufgegeben werden soll. Mir war eine interessante Aufgabe eingefallen, nemlich:
\begin{quote}
\noindent »\textbf{allgemein} eine gegebene Fläche so auf einer andern (gegebenen) zu\\
»projiciren (abzubilden), dass das Bild dem Original in den kleinsten\\
»Theilen ähnlich werde«.
\end{quote}

Ein specieller Fall ist, wenn die erste Fläche eine Kugel, die zweite eine Ebene ist. Hier sind die stereographische und die merkatorische Projectionen particuläre Auflösungen. Man will aber die \textls[120]{allgemeine} Auflösung, worunter alle particulären begriffen sind, für jede Arten von Flächen.

Es soll darüber in dem Journal philomathique bereits von \textsc{Monge} und \textsc{Ponsot} gearbeitet sein (wie \textsc{Burckhardt} an \textsc{Lindenau} geschrieben hat), allein da ich nicht genau weiss wo, so habe ich noch nicht nachsuchen können, und weiss daher nicht, ob jener Herren Auflösungen ganz meiner Idee entsprechen und die Sache erschöpfen. Im entgegengesetzten Fall schiene mir diess einmal eine schickliche Preisfrage für eine Societät zu sein. Bei der hiesigen kommt die Reihe des Aufgebens nur alle 12 Jahre an mich. \mbox{. . . . . . .}
%
\SourceLeaf{378}%
\needspace{8\baselineskip}
\begin{center}[2.]\end{center}

Die allgemeine Auflösung der Aufgabe, eine krumme Fläche in den kleinsten Theilen ähnlich auf eine Ebene zu entwerfen, scheint folgende zu sein:

Es sei $V=0$ die Gleichung der krummen Fläche und
\[
dV=p\,dx+q\,dy+r\,dz.
\]
Man integrire die Gleichung
\[
q\,dx-p\,dy+\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0,
\]
indem man sie mit $V=0$ verbindet. Das Integral sei
\[
W=\mathrm{Const.}
\]
Eben so sei das Integral von
\[
q\,dx-p\,dy-\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0:
\]
\[
W^{\prime}=\mathrm{Const.}
\]
Alsdann ist die vollständige Auflösung:
\[
\begin{aligned}
\xi+\BareRoot{-1}\,.\,\eta&=f(W)\\
\xi-\BareRoot{-1}\,.\,\eta&=f^{\prime}(W),
\end{aligned}
\]
wo $f,f^{\prime}$ willkürliche Functionen bedeuten; oder vielmehr die Integration von
\[
q\,dx-p\,dy+\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0
\]
gebe
\[
T+U\BareRoot{-1}=\mathrm{Const.},
\]
sodann ist
\[
\xi\pm\BareRoot{-1}\,.\,\eta=\mathrm{funct.}\,(T\pm U\BareRoot{-1}).
\]

Es sei das Integral von
\[
dx^2+dy^2+dz^2=0
\]
mit $V=0$ verbunden:
\[
T+U\BareRoot{-1}=\mathrm{Const.},
\]
so findet das obige Resultat statt.
%
\SourceLeaf{379}%
\needspace{12\baselineskip}
\begin{center}[3.]\end{center}

Die allgemeinste Auflösung der Aufgabe, alle Gestalten zu bestimmen, die eine gegebene krumme Fläche annehmen kann, beruht auf folgendem. Es sei $P$ der Punkt der Himmelskugel, welchem die Normale auf der Oberfläche der Superficies in einer Gestalt entspricht, $Q$ der demselben Punkt in einer andern Gestalt entsprechende; eben so correspondiren die Punkte $P^{\prime},P^{\prime\prime},P^{\prime\prime\prime}$ etc. für eine Gestalt den Punkten $Q^{\prime},Q^{\prime\prime},Q^{\prime\prime\prime}$ [etc.] für die andere. Dann besteht die Auflösung darin, dass jede geschlossene Figur $PP^{\prime}P^{\prime\prime}P^{\prime\prime\prime}\, .\, .\, .$ auf der Kugelfläche mit der correspondirenden $QQ^{\prime}Q^{\prime\prime}Q^{\prime\prime\prime}\, .\, .\, .$ einerlei Inhalt habe.

\textls[120]{Spätere Anmerkung.} Dieses schöne Theorem ist zwar vollkommen richtig, aber zur Auflösung nicht hinreichend.

\needspace{8\baselineskip}
\begin{center}BEMERKUNGEN.\end{center}

Die Notizen [2] und [3] finden sich in dem Handbuche »Den astronomischen Wissenschaften gewidmet«, das \textsc{Gauss} im November 1801 begonnen hat; sie stammen vermuthlich ungefähr aus derselben Zeit, wie der unter [1] abgedruckte Brief von \textsc{Gauss} an \textsc{Schumacher}.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\SourceLeaf{380}%
\begin{center}\large\bfseries [FLÄCHENTREUE ABBILDUNG EINER EBENE\\ AUF EINE ANDERE EBENE.]\end{center}

Aufgabe. Die Punkte in der Ebene so in eine zweite Ebene zu übertragen, dass jeder unendlich kleinen Figur in der einen Ebene eine von gleichem Inhalt in der andern entspreche.

Es seien die Coordinaten in der einen Ebene $x$ und $y$,\\
\hspace*{1.6em}die correspondirenden in der andern $\xi$ und $\eta$.

\noindent Die \textls[120]{allgemeine} Auflösung ist dann folgende.

Es sei $u$ eine willkürliche Function von $x$ und $\xi$; man mache
\[
y=\frac{\partial u}{\partial x},\qquad \eta=-\frac{\partial u}{\partial\xi}.
\]

\indent Diese Auflösung ist vollkommen richtig und allgemein, und lässt sich leicht geometrisch versinnlichen.

$u$ bedeutet nemlich den hier gezeichneten Flächenraum:
\begin{center}
\resizebox{7.2cm}{!}{%
\GaussFigure{o10-001}{
}%
}
\end{center}

Bei der Kugelfläche darf man nur Polarcoordinaten $(\theta,r)$ anwenden und $\theta,\ \cos r$ statt $x,y$ substituiren, so lässt sich leicht eine Kugelfläche auf die andere oder auf die Ebene übertragen etc.

\needspace{6\baselineskip}
\begin{center}BEMERKUNG.\end{center}

Die vorstehende Notiz steht in einem Handbuche und darf in die Zeit von 1820 bis 1822 gesetzt werden.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\SourceLeaf{381}%
\begin{center}\large\bfseries STAND MEINER UNTERSUCHUNG\\ ÜBER DIE UMFORMUNG DER FLÄCHEN.\end{center}
\begin{center}Dec. 13. 1822.\end{center}
\begin{center}[1.]\end{center}

[Es seien
\begin{description}
\item[$x,y,z$] die rechtwinkligen Coordinaten eines Punktes der Fläche,
\item[$A,B,C$] die Cosinus der Winkel, welche die Normale der Fläche in diesem Punkte mit den Coordinatenaxen bildet. Dann ist:]
\end{description}
\begin{equation}\tag*{[1]} A\,dx+B\,dy+C\,dz=0\end{equation}
\begin{equation}\tag*{[2]} AA+BB+CC=1.\end{equation}

[Die Coordinaten $x,y,z$ mögen durch zwei unabhängige Veränderliche $t,u$ ausgedrückt werden. Man setze:]
\begin{equation}\tag*{[3]}
\left\{\begin{array}{lll}
A^{\prime}=\dfrac{\partial A}{\partial t},&B^{\prime}=\dfrac{\partial B}{\partial t},&C^{\prime}=\dfrac{\partial C}{\partial t},\\[6pt]
A^{\prime\prime}=\dfrac{\partial A}{\partial u},&B^{\prime\prime}=\dfrac{\partial B}{\partial u},&C^{\prime\prime}=\dfrac{\partial C}{\partial u};
\end{array}\right.
\end{equation}
\begin{equation}\tag*{[4]}
\left\{\begin{array}{lll}
a=\dfrac{\partial x}{\partial t},&b=\dfrac{\partial y}{\partial t},&c=\dfrac{\partial z}{\partial t},\\[6pt]
\alpha=\dfrac{\partial x}{\partial u},&\beta=\dfrac{\partial y}{\partial u},&\gamma=\dfrac{\partial z}{\partial u};
\end{array}\right.
\end{equation}
%
\SourceLeaf{382}%
\begin{equation}\tag*{[5]}
\left\{\begin{array}{lll}
a^{\prime}=\dfrac{\partial\partial x}{\partial t^2},&b^{\prime}=\dfrac{\partial\partial y}{\partial t^2},&c^{\prime}=\dfrac{\partial\partial z}{\partial t^2},\\[6pt]
a^{\prime\prime}=\dfrac{\partial\partial x}{\partial t\partial u},&b^{\prime\prime}=\dfrac{\partial\partial y}{\partial t\partial u},&c^{\prime\prime}=\dfrac{\partial\partial z}{\partial t\partial u};\\[6pt]
[\alpha^{\prime}=\dfrac{\partial\partial x}{\partial u\partial t},&\beta^{\prime}=\dfrac{\partial\partial y}{\partial u\partial t},&\gamma^{\prime}=\dfrac{\partial\partial z}{\partial u\partial t},\\[6pt]
\alpha^{\prime\prime}=\dfrac{\partial\partial x}{\partial u^2},&\beta^{\prime\prime}=\dfrac{\partial\partial y}{\partial u^2},&\gamma^{\prime\prime}=\dfrac{\partial\partial z}{\partial u^2}.
\end{array}\right.
\end{equation}
\indent Dann ergibt sich aus den Relationen:]
\begin{equation}\tag*{[6]}
\left\{\begin{aligned}aA+bB+cC&=0\\ \alpha A+\beta B+\gamma C&=0,\end{aligned}\right.
\end{equation}
[dass]
\begin{equation}\tag*{[7]}
\left\{\begin{array}{ll}
\alpha=cB-bC&[a=\beta C-\gamma B]\\
\beta=aC-cA&[b=\gamma A-\alpha C]\\
\gamma=bA-aB&[c=\alpha B-\beta B]
\end{array}\right.
\end{equation}
[ist, vorausgesetzt, dass man die Veränderlichen $t$ und $u$ derart wählt, dass]
\begin{equation}\tag*{[8]}aa+bb+cc=\alpha\alpha+\beta\beta+\gamma\gamma=mm\end{equation}
\begin{equation}\tag*{[9]}[a\alpha+b\beta+c\gamma=0\end{equation}
wird.

Vermöge der Gleichungen 7 erhält man:]
\begin{equation}\tag*{[10]}
\left\{\begin{aligned}
a^{\prime\prime}&=cB^{\prime}-bC^{\prime}+Bc^{\prime}-Cb^{\prime}\\
b^{\prime\prime}&=aC^{\prime}-cA^{\prime}+Ca^{\prime}-Ac^{\prime}\\
c^{\prime\prime}&=bA^{\prime}-aB^{\prime}+Ab^{\prime}-Ba^{\prime}
\end{aligned}\right.
\end{equation}
[und umgekehrt ist wegen der Gleichungen 2 und 6:]
\begin{equation}\tag*{[11]}
\left\{\begin{aligned}
a^{\prime}&=A(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Bc^{\prime\prime}+Cb^{\prime\prime}\\
b^{\prime}&=B(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Ca^{\prime\prime}+Ac^{\prime\prime}\\
c^{\prime}&=C(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Ab^{\prime\prime}+Ba^{\prime\prime}.
\end{aligned}\right.
\end{equation}
\indent Man hat ferner hieraus
\[
Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime}=-\alpha A^{\prime}-\beta B^{\prime}-\gamma C^{\prime},
\]
%
\SourceLeaf{383}%
\noindent und aus der Differentiation von
\[
aA+bB+cC=0
\]
folgt
\[
Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime}=-aA^{\prime\prime}-bB^{\prime\prime}-cC^{\prime\prime},
\]
also
\[
aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime}=\alpha A^{\prime}+\beta B^{\prime}+\gamma C^{\prime}
\]
oder
\[
0=a(A^{\prime\prime}+BC^{\prime}-CB^{\prime})+b(B^{\prime\prime}+CA^{\prime}-AC^{\prime})+c(C^{\prime\prime}+AB^{\prime}-BA^{\prime}),
\]
welches verbunden mit
\[
0=aA+bB+cC
\]
leicht folgendes gibt:
\begin{equation}\tag*{[12]}
\left\{\begin{aligned}
na&=A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime}\\
nb&=B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime}\\
nc&=C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime},
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[13]}
\left\{\begin{aligned}
n\alpha&=A^{\prime\prime}+BC^{\prime}-CB^{\prime}\\
n\beta&=B^{\prime\prime}+CA^{\prime}-AC^{\prime}\\
n\gamma&=C^{\prime\prime}+AB^{\prime}-BA^{\prime},
\end{aligned}\right.
\end{equation}
wo
\begin{equation}\tag*{[14]}
\begin{aligned}
mmnn={}&A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}\\
&+2A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+2B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+2C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime}).
\end{aligned}
\end{equation}
\indent Wir haben ferner aus der Differentiation von $a\alpha+b\beta+c\gamma=0$:
\[
a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0
\]
oder
\[
aa^{\prime\prime}+bb^{\prime\prime}+cc^{\prime\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0
\]
oder
\[
mm^{\prime\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0.
\]
Diess verbunden mit
\[
\begin{aligned}
aa^{\prime}+bb^{\prime}+cc^{\prime}&=mm^{\prime}\\
Aa^{\prime}+Bb^{\prime}+Cc^{\prime}&=-aA^{\prime}-bB^{\prime}-cC^{\prime}
\end{aligned}
\]
%
\SourceLeaf{384}%
\noindent gibt, wenn man resp. mit
\[
\alpha,\qquad a,\qquad mmA
\]
multiplicirt und addirt:
\begin{equation}\tag*{[15]}
\left\{\begin{aligned}
a^{\prime}&=\frac{am^{\prime}-\alpha m^{\prime\prime}}{m}-A(aA^{\prime}+bB^{\prime}+cC^{\prime})\\
b^{\prime}&=\frac{bm^{\prime}-\beta m^{\prime\prime}}{m}-B(aA^{\prime}+bB^{\prime}+cC^{\prime})\\
c^{\prime}&=\frac{cm^{\prime}-\gamma m^{\prime\prime}}{m}-C(aA^{\prime}+bB^{\prime}+cC^{\prime}).
\end{aligned}\right.
\end{equation}
[Aus 6 und 8 folgt nemlich:
\[
\begin{aligned}
mmA&=b\gamma-c\beta\\
mmB&=c\alpha-a\gamma\\
mmC&=a\beta-b\alpha,
\end{aligned}
\]
und es gelten ferner die Identitäten:
\[
\begin{aligned}
m^4&=(b\gamma-c\beta)^2+mm(\alpha\alpha+aa)\\
0&=(b\gamma-c\beta)(c\alpha-a\gamma)+mm(\alpha\beta+ab)\\
0&=(b\gamma-c\beta)(a\beta-b\alpha)+mm(\alpha\gamma+ac).
\end{aligned}
\]
\indent Vermöge der Gleichungen 15 erhält man ferner aus den Gleichungen 10:]
\begin{equation}\tag*{[16]}
\left\{\begin{aligned}
a^{\prime\prime}&=\frac{\alpha m^{\prime}+am^{\prime\prime}}{m}+cB^{\prime}-bC^{\prime}\\
b^{\prime\prime}&=\frac{\beta m^{\prime}+bm^{\prime\prime}}{m}+aC^{\prime}-cA^{\prime}\\
c^{\prime\prime}&=\frac{\gamma m^{\prime}+cm^{\prime\prime}}{m}+bA^{\prime}-aB^{\prime},
\end{aligned}\right.
\end{equation}
[und aus diesen Gleichungen folgt:]
\begin{equation}\tag*{[17]}
a^{\prime\prime}A^{\prime}+b^{\prime\prime}B^{\prime}+c^{\prime\prime}C^{\prime}=-\frac{\theta m^{\prime}}{m}+\frac{m^{\prime\prime}}{m}(aA^{\prime}+bB^{\prime}+cC^{\prime}),
\end{equation}
[wo $\theta$ den Ausdruck
\[
-(\alpha A^{\prime}+\beta B^{\prime}+\gamma C^{\prime})=-(aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime})
\]
bezeichnet. In entsprechender Weise folgt aus den Gleichungen 15:]
\begin{equation}\tag*{[18]}
a^{\prime}A^{\prime\prime}+b^{\prime}B^{\prime\prime}+c^{\prime}C^{\prime\prime}=-\frac{\theta m^{\prime}}{m}-\frac{m^{\prime\prime}}{m}(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime}).
\end{equation}
%
\SourceLeaf{385}%
[Weiter ergibt sich aus den Gleichungen 16:]
\begin{equation}\tag*{[19]}
\left\{\begin{aligned}
Bc^{\prime\prime}-Cb^{\prime\prime}&=\frac{-am^{\prime}+\alpha m^{\prime\prime}}{m}\\
Ca^{\prime\prime}-Ac^{\prime\prime}&=\frac{-bm^{\prime}+\beta m^{\prime\prime}}{m}\\
Ab^{\prime\prime}-Ba^{\prime\prime}&=\frac{-cm^{\prime}+\gamma m^{\prime\prime}}{m}.
\end{aligned}\right.
\end{equation}
[Durch Vertauschung von $t$ und $u$ erhält man aus 15:
\[
\left\{\begin{aligned}
\alpha^{\prime\prime}&=\frac{\alpha m^{\prime\prime}-am^{\prime}}{m}-A(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
\beta^{\prime\prime}&=\frac{\beta m^{\prime\prime}-bm^{\prime}}{m}-B(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
\gamma^{\prime\prime}&=\frac{\gamma m^{\prime\prime}-cm^{\prime}}{m}-C(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})
\end{aligned}\right.
\]
und leitet hieraus leicht die Relationen ab:]
\begin{equation}\tag*{[20]}
\left\{\begin{aligned}
a^{\prime}+\alpha^{\prime\prime}&=-Ammn\\
b^{\prime}+\beta^{\prime\prime}&=-Bmmn\\
c^{\prime}+\gamma^{\prime\prime}&=-Cmmn.
\end{aligned}\right.
\end{equation}
[Werden nunmehr in den Gleichungen 15 und 16 für $a,b,c$; $\alpha,\beta,\gamma$ die Werthe aus den Gleichungen 12 und 13 eingesetzt, so findet man:]
\begin{equation}\tag*{[21]}
\left\{\begin{aligned}
na^{\prime}&=\left(\frac{m^{\prime}}m-AA^{\prime}\right)(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})-AB^{\prime}(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})\\
&\quad-AC^{\prime}(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})-\frac{m^{\prime\prime}}m(A^{\prime\prime}+BC^{\prime}-CB^{\prime}),\\[4pt]
nb^{\prime}&=\left(\frac{m^{\prime}}m-BB^{\prime}\right)(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})-BC^{\prime}(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})\\
&\quad-BA^{\prime}(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})-\frac{m^{\prime\prime}}m(B^{\prime\prime}+CA^{\prime}-AC^{\prime}),\\[4pt]
nc^{\prime}&=\left(\frac{m^{\prime}}m-CC^{\prime}\right)(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})-CA^{\prime}(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})\\
&\quad-CB^{\prime}(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})-\frac{m^{\prime\prime}}m(C^{\prime\prime}+AB^{\prime}-BA^{\prime})
\end{aligned}\right.
\end{equation}
[und]
\begin{equation}\tag*{[22]}
\left\{\begin{aligned}
na^{\prime\prime}&=\frac{m^{\prime}}m(A^{\prime\prime}+BC^{\prime}-CB^{\prime})+\frac{m^{\prime\prime}}m(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})\\
&\quad-A(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})\\[4pt]
nb^{\prime\prime}&=\frac{m^{\prime}}m(B^{\prime\prime}+CA^{\prime}-AC^{\prime})+\frac{m^{\prime\prime}}m(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})\\
&\quad-B(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})\\[4pt]
nc^{\prime\prime}&=\frac{m^{\prime}}m(C^{\prime\prime}+AB^{\prime}-BA^{\prime})+\frac{m^{\prime\prime}}m(C^{\prime}+BA^{\prime\prime}-AC^{\prime\prime})\\
&\quad-C(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime}),
\end{aligned}\right.
\end{equation}
%
\SourceLeaf{386}%
\noindent [so dass jetzt die zweiten Ableitungen der Coordinaten $x,y,z$ nach $t$ und $u$ allein durch $m,A,B,C$ und deren Ableitungen nach $t$ und $u$ ausgedrückt sind.]
\Needspace{16\baselineskip}\begin{center}[2.]\end{center}
\noindent\hspace*{1.2em} Die Formel
\[
\frac{\partial a^{\prime}}{\partial u}=\frac{\partial a^{\prime\prime}}{\partial t}
\]
gibt uns folgende Gleichung:
\[
\begin{aligned}
&a\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)+\frac{m^{\prime\prime}}m\left(a^{\prime}+\frac{\partial\partial x}{\partial u^2}\right)\\
&\quad+A^{\prime\prime}(aA^{\prime}+bB^{\prime}+cC^{\prime})+A(a^{\prime\prime}A^{\prime}+b^{\prime\prime}B^{\prime}+c^{\prime\prime}C^{\prime})+c^{\prime}B^{\prime}-b^{\prime}C^{\prime}\\
&\quad+A\left(a\frac{\partial\partial A}{\partial t\partial u}+b\frac{\partial\partial B}{\partial t\partial u}+c\frac{\partial\partial C}{\partial t\partial u}\right)\\
&\quad+c\frac{\partial\partial B}{\partial t^2}-b\frac{\partial\partial C}{\partial t^2}=0.
\end{aligned}
\]
Und eben so [liefern uns die Formeln
\[
\begin{aligned}
\frac{\partial b^{\prime}}{\partial u}&=\frac{\partial b^{\prime\prime}}{\partial t}\\
\frac{\partial c^{\prime}}{\partial u}&=\frac{\partial c^{\prime\prime}}{\partial t}]
\end{aligned}
\]
zwei andere ganz ähnliche [Gleichungen]; multiplicirt man sie respective mit $\alpha,\beta,\gamma$ und addirt, so erhält man
\[
\begin{aligned}
&mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)\\
&\quad+(aA^{\prime}+bB^{\prime}+cC^{\prime})(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})+\Sigma\alpha(c^{\prime}B^{\prime}-b^{\prime}C^{\prime})\\
&\quad+\Sigma\alpha\left(c\frac{\partial\partial B}{\partial t^2}-b\frac{\partial\partial C}{\partial t^2}\right)=0.
\end{aligned}
\]
\par\indent Die beiden letzten Theile sind
\[
=\frac{\partial\Sigma\alpha(cB^{\prime}-bC^{\prime})}{\partial t}-\Sigma a^{\prime\prime}(cB^{\prime}-bC^{\prime}).
\]
Nun aber ist [wegen 12]:
\begin{equation}\tag*{[23]}
\left\{\begin{aligned}
cB^{\prime}-bC^{\prime}&=A\theta\\
aC^{\prime}-cA^{\prime}&=B\theta\\
bA^{\prime}-aB^{\prime}&=C\theta,
\end{aligned}\right.
\end{equation}
[und hierin darf man, wiederum nach 12, setzen:]
%
\SourceLeaf{387}%
\[
\theta=-\frac{A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime}}{n},
\]
also [ist]
\[
\Sigma\alpha(cB^{\prime}-bC^{\prime})=0,
\]
folglich auch dessen Differential $=0$. Ferner
\[
\begin{aligned}
\Sigma a^{\prime\prime}(cB^{\prime}-bC^{\prime})&=\theta(Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime})\\
&=-\theta(aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime})\\
&=+\theta\theta.
\end{aligned}
\]
\par\indent Wir haben folglich:
\[
\begin{aligned}
mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)
&=-(aA^{\prime}+bB^{\prime}+cC^{\prime})(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
&\quad+\frac{(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})^2}{nn}.
\end{aligned}
\]
\par\indent Setzt man also
\[
A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})=\Delta,
\]
so wird
\[
\begin{aligned}
&mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)\\
&\quad=-\frac{\begin{gathered}(A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+\Delta)(A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}+\Delta)\\[-2pt]{}-(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})^2\end{gathered}}{nn},
\end{aligned}
\]
[oder]
\begin{equation}\tag*{[24]}
\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}=-\Delta.
\end{equation}
Wir bemerken noch, dass
\begin{equation}\tag*{$(\FourRingCross)$}
\left\{\begin{aligned}
B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime}&=A\Delta\\
C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime}&=B\Delta\\
A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime}&=C\Delta.
\end{aligned}\right.
\end{equation}
\par\indent Auch haben wir uns überzeugt, dass in den Bedingungsgleichungen
\[
\frac{\partial a^{\prime}}{\partial u}=\frac{\partial\alpha^{\prime}}{\partial t},\quad\text{etc.}
\]
nichts weiter liegt als dieses Resultat [nemlich die Gleichung 24].

[Die Gleichung 24 hat folgende geometrische Bedeutung. Wird das Flächenelement
\[
mm\,dt\,du
\]
%
\SourceLeaf{388}%
\noindent mittelst paralleler Normalen auf die Kugel vom Radius 1 abgebildet und entspricht ihm dort ein Flächenelement der Grösse
\[
A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})\,dt\,du=\Delta\,dt\,du,
\]
so ist das Krümmungsmass der Fläche im Punkte $t,u$:
\[
K=\frac{\Delta}{mm}.
\]
Vermöge der Gleichung 24 wird alsdann:
\begin{equation}\tag*{[25]}
K=-\frac1{mm}\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right),
\end{equation}
$K$ lässt sich also allein durch $m$ und die Ableitungen davon ausdrücken, oder \textls[120]{das Krümmungsmass behält denselben Werth bei allen Umformungen der Fläche, die deren Linienelement}
\[
\BareRoot{\{mm(dt^2+du^2)\}}
\]
\textls[120]{unverändert lassen.}]
\Needspace{10\baselineskip}\begin{center}[3.]\end{center}
\noindent\hspace*{1.2em} Die Differentiation von $na$ und $n\alpha$ gibt:
\[
\begin{aligned}
na^{\prime\prime}+an^{\prime\prime}&=\frac{\partial\partial A}{\partial t\partial u}+C\frac{\partial\partial B}{\partial u^2}-B\frac{\partial\partial C}{\partial u^2}=A^{(3)}+CB^{(4)}-BC^{(4)}\\
na^{\prime\prime}+\alpha n^{\prime}&=\frac{\partial\partial A}{\partial t\partial u}+B\frac{\partial\partial C}{\partial t^2}-C\frac{\partial\partial B}{\partial t^2}=A^{(3)}+BC^{(2)}-CB^{(2)}.
\end{aligned}
\]
[Mithin ist]
\[
an^{\prime\prime}-\alpha n^{\prime}=C(B^{(2)}+B^{(4)})-B(C^{(2)}+C^{(4)}),
\]
[und ebenso:
\[
\begin{aligned}
bn^{\prime\prime}-\beta n^{\prime}&=A(C^{(2)}+C^{(4)})-C(A^{(2)}+A^{(4)})\\
cn^{\prime\prime}-\gamma n^{\prime}&=B(A^{(2)}+A^{(4)})-A(B^{(2)}+B^{(4)}).]
\end{aligned}
\]
Hieraus [folgt mit Hülfe von 7, 8 und 9]
\[
\begin{aligned}
mmn^{\prime\prime}&=\alpha(A^{(2)}+A^{(4)})+\beta(B^{(2)}+B^{(4)})+\gamma(C^{(2)}+C^{(4)})\\
mmn^{\prime}&=a(A^{(2)}+A^{(4)})+b(B^{(2)}+B^{(4)})+c(C^{(2)}+C^{(4)}).
\end{aligned}
\]
Nun ist ferner:
\[
mmn^{\prime}+mnm^{\prime}=aA^{(2)}+bB^{(2)}+cC^{(2)}+\alpha A^{(3)}+\beta B^{(3)}+\gamma C^{(3)}.
\]
%
\SourceLeaf{389}%
[Differentiirt man nemlich die beiden Seiten der Identität
\[
\begin{aligned}
mmnn&=A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}\\
&\quad+2A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+2B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+2C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})
\end{aligned}
\]
nach $t$ und ordnet rechts nach $A^{(2)},B^{(2)},C^{(2)}$; $A^{(3)},B^{(3)},C^{(3)}$, so werden vermöge der Gleichungen 12 und 13 die Coefficienten der Reihe nach gleich $2na,2nb,2nc$; $2n\alpha,2n\beta,2n\gamma$. Entsprechend ergibt sich durch Differentiation nach $u$:]
\[
mmn^{\prime\prime}+mnm^{\prime\prime}=aA^{(3)}+bB^{(3)}+cC^{(3)}+\alpha A^{(4)}+\beta B^{(4)}+\gamma C^{(4)},
\]
also [wird]
\begin{equation}\tag*{$(\odot)$}
\left\{\begin{aligned}
mnm^{\prime}&=\alpha A^{(3)}+\beta B^{(3)}+\gamma C^{(3)}-aA^{(4)}-bB^{(4)}-cC^{(4)}\\
mnm^{\prime\prime}&=-\alpha A^{(2)}-\beta B^{(2)}-\gamma C^{(2)}+aA^{(3)}+bB^{(3)}+cC^{(3)}.
\end{aligned}\right.
\end{equation}
\par\indent Noch verdient bemerkt zu werden [dass aus der Differentiation von 12 und 13 unter Benutzung der Gleichungen $\FourRingCross$ hervorgeht:]
\[
\begin{aligned}
na^{\prime}+an^{\prime}&=A^{(2)}-A\Delta+CB^{(3)}-BC^{(3)}\\
n\alpha^{\prime\prime}+\alpha n^{\prime\prime}&=A^{(4)}-A\Delta+BC^{(3)}-CB^{(3)},
\end{aligned}
\]
also
\[
n^{\prime}a+n^{\prime\prime}\alpha+n(\alpha^{\prime\prime}+a^{\prime})=A^{(2)}+A^{(4)}-2A\Delta,
\]
oder
\[
\begin{aligned}
A^{(2)}+A^{(4)}&=n^{\prime}a+n^{\prime\prime}\alpha+(2\Delta-mmnn)A\\
B^{(2)}+B^{(4)}&=n^{\prime}b+n^{\prime\prime}\beta+(2\Delta-mmnn)B\\
C^{(2)}+C^{(4)}&=n^{\prime}c+n^{\prime\prime}\gamma+(2\Delta-mmnn)C.
\end{aligned}
\]
\Needspace{10\baselineskip}\begin{center}[4.]\end{center}
\noindent\hspace*{1.2em} Für die [auf die Ebene] abwickelungsfähige Fläche findet man aus anderweitigen Betrachtungen, dass, wenn $Q,Q^{\prime}$ willkürliche Functionen von $q$ bedeuten und aus der Auflösung [der] Gleichung
\[
qt+Qu=1
\]
%
\SourceLeaf{390}%
\noindent hervorgeht:
\[
Q^{\prime}=F(t,u)=P,
\]
$A,B$ und $C$ Functionen von $P$ sein müssen.

[Aus der Gleichung $qt+Qu=1$ findet man durch Differentiation nach $t$ und $u$:
\[
\begin{aligned}
q+\left(t+\frac{dQ}{dq}u\right)q^{\prime}&=0\\
Q+\left(t+\frac{dQ}{dq}u\right)q^{\prime\prime}&=0\\
\left(2+\frac{ddQ}{dq^2}q^{\prime}u\right)q^{\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(2)}&=0\\
\frac{dQ}{dq}q^{\prime}+q^{\prime\prime}+\frac{ddQ}{dq^2}u q^{\prime}q^{\prime\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(3)}&=0\\
\left(2\frac{dQ}{dq}+\frac{ddQ}{dq^2}q^{\prime\prime}u\right)q^{\prime\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(4)}&=0
\end{aligned}
\]
und hieraus folgen die Identitäten:
\[
q^{\prime\prime}q^{\prime\prime}q^{(2)}-2q^{\prime\prime}q^{\prime}q^{(3)}+q^{\prime}q^{\prime}q^{(4)}=0
\]
und
\[
P^{\prime\prime}P^{\prime\prime}P^{(2)}-2P^{\prime\prime}P^{\prime}P^{(3)}+P^{\prime}P^{\prime}P^{(4)}=0.]
\]
\par\indent Diess gibt
\[
A^{\prime\prime}A^{\prime\prime}A^{(2)}-2A^{\prime}A^{\prime\prime}A^{(3)}+A^{\prime}A^{\prime}A^{(4)}=0;
\]
allein man sieht noch nicht, wie diese Gleichung lediglich vermittelst des Obigen aus $m=1$ abgeleitet werden könnte.
\Needspace{10\baselineskip}\begin{center}[5.]\end{center}
\noindent\hspace*{1.2em} 15. Dec. Diess ist nunmehro abgemacht, obwohl man dadurch für den Fall, wo $m$ nicht constant ist, nichts zu gewinnen vermag.

Es wird nemlich [wenn $m=1$ ist]
\[
\BareRoot{\{(A^{\prime}dt+A^{\prime\prime}du)^2+(B^{\prime}dt+B^{\prime\prime}du)^2+(C^{\prime}dt+C^{\prime\prime}du)^2\}}
\]
ein Binomium von der Form $p^{\prime}dt+p^{\prime\prime}du$ und ein vollständiges Differential, welches wir $=dq$ setzen. Diess scheint am einfachsten aus $\Delta=0$ und $\FourRingCross$ zu folgen.
%
\par\SourceLeaf{391}%
Die zweiten Differentialquotienten von $q$ sollen $p^{(2)},p^{(3)},p^{(4)}$ sein. Diess vorausgesetzt, sind $A,B,C$ Functionen von $q$, und so setzen wir
\[
\frac{dA}{dq}=\mathfrak{A}^{\prime},\qquad\frac{d\mathfrak{A}^{\prime}}{dq}=\mathfrak{A}^{\prime\prime},\qquad\frac{dB}{dq}=\mathfrak{B}^{\prime},\quad\text{etc.}
\]
und haben
\[
\begin{gathered}
A^{\prime}=p^{\prime}\mathfrak{A}^{\prime},\qquad A^{\prime\prime}=p^{\prime\prime}\mathfrak{A}^{\prime},\qquad B^{\prime}=p^{\prime}\mathfrak{B}^{\prime},\quad\text{etc.}\\
\begin{aligned}
A^{(2)}&=p^{\prime}p^{\prime}\mathfrak{A}^{\prime\prime}+p^{(2)}\mathfrak{A}^{\prime}\\
A^{(3)}&=p^{\prime}p^{\prime\prime}\mathfrak{A}^{\prime\prime}+p^{(3)}\mathfrak{A}^{\prime}\\
A^{(4)}&=p^{\prime\prime}p^{\prime\prime}\mathfrak{A}^{\prime\prime}+p^{(4)}\mathfrak{A}^{\prime}.
\end{aligned}
\end{gathered}
\]
[Dadurch gehen die Gleichungen 12 und 13 über in die folgenden]
\[
\begin{aligned}
na&=p^{\prime}\mathfrak{A}^{\prime}+p^{\prime\prime}(C\mathfrak{B}^{\prime}-B\mathfrak{C}^{\prime})\\
nb&=p^{\prime}\mathfrak{B}^{\prime}+p^{\prime\prime}(A\mathfrak{C}^{\prime}-C\mathfrak{A}^{\prime})\\
nc&=p^{\prime}\mathfrak{C}^{\prime}+p^{\prime\prime}(B\mathfrak{A}^{\prime}-A\mathfrak{B}^{\prime})\\[4pt]
n\alpha&=p^{\prime\prime}\mathfrak{A}^{\prime}-p^{\prime}(C\mathfrak{B}^{\prime}-B\mathfrak{C}^{\prime})\\
n\beta&=p^{\prime\prime}\mathfrak{B}^{\prime}-p^{\prime}(A\mathfrak{C}^{\prime}-C\mathfrak{A}^{\prime})\\
n\gamma&=p^{\prime\prime}\mathfrak{C}^{\prime}-p^{\prime}(B\mathfrak{A}^{\prime}-A\mathfrak{B}^{\prime}).
\end{aligned}
\]
[Aus diesen Relationen folgt auch, da $m=1$ ist:]
\[
nn=p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime}.
\]
\par\indent Die obigen beiden Formeln $\odot$ geben jetzt [da $m^{\prime}=m^{\prime\prime}=0$ ist]:
\[
\begin{aligned}
0&=p^{\prime\prime}p^{(3)}-p^{\prime}p^{(4)}+p^{\prime\prime}(p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime})\Sigma A(\mathfrak{B}^{\prime}\mathfrak{C}^{\prime\prime}-\mathfrak{C}^{\prime}\mathfrak{B}^{\prime\prime})\\
0&=p^{\prime\prime}p^{(2)}-p^{\prime}p^{(3)}+p^{\prime}(p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime})\Sigma A(\mathfrak{B}^{\prime}\mathfrak{C}^{\prime\prime}-\mathfrak{C}^{\prime}\mathfrak{B}^{\prime\prime})
\end{aligned}
\]
und hieraus
\[
p^{\prime\prime}p^{\prime\prime}p^{(2)}-2p^{\prime\prime}p^{\prime}p^{(3)}+p^{\prime}p^{\prime}p^{(4)}=0
\]
und hieraus auch
\[
A^{\prime\prime}A^{\prime\prime}A^{(2)}-2A^{\prime\prime}A^{\prime}A^{(3)}+A^{\prime}A^{\prime}A^{(4)}=0
\]
etc.
%
\SourceLeaf{392}%
\Needspace{9\baselineskip}
\begin{center}\bfseries Bemerkungen.\end{center}
\noindent\hspace*{1.2em} Am 11. December 1822 hatte \textsc{Gauss} als Beantwortung einer von der Königlichen Societät der Wissenschaften in Copenhagen aufgegebenen Preisfrage seine Abhandlung \textit{Allgemeine Auflösung der Aufgabe: die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird} (Bd. IV. S. 189 bis 216) an \textsc{Schumacher} abgesandt. Die vorstehenden Aufzeichnungen vom 13. bis 15. December 1822, die auf einem einzelnen Blatte gemacht sind, beweisen, dass er ihr mit voller Absicht \textsc{Newtons} stolzes Motto »Ab his via sternitur ad maiora« auf den Weg gegeben hatte, denn die Darstellung des Quadrates des Linienelementes einer beliebigen Fläche in der Form
\[
mm(dt^2+du^2)
\]
hatte ihm den Zugang zu der Lösung des Problems eröffnet, das Krümmungsmass, dessen Unveränderlichkeit gegenüber Biegungen er schon früh erkannt hatte (vergl. S. 372), durch die Coefficienten des Linienelementes, also hier durch $mm$, und die Ableitungen davon auszudrücken, und damit war die Grundlage für die \textit{Disquisitiones generales circa superficies curvas} gewonnen.

Auf denselben Gegenstand bezieht sich eine Notiz in einem Handbuche, die vermuthlich ungefähr aus derselben Zeit, wie die bereits S. 373 abgedruckte Aufzeichnung stammt

{\itshape »Wahrscheinlich findet folgendes höchst zierliche allgemeine Theorem statt:

Ist $n=e^\nu$, so wird
\[
\begin{aligned}
\frac{\partial\partial\nu}{\partial x^2}+\frac{\partial\partial\nu}{\partial y^2}
&=\frac{n\left(\frac{\partial\partial n}{\partial x^2}+\frac{\partial\partial n}{\partial y^2}\right)-\left\{\left(\frac{\partial n}{\partial x}\right)^2+\left(\frac{\partial n}{\partial y}\right)^2\right\}}{nn}\\
&=\frac1{rr^{\prime}nn}=\frac{d\Sigma}{dS.nn}=\frac{d\Sigma}{ds},
\end{aligned}
\]
wenn $r$ und $r^{\prime}$ die beiden äussersten Krümmungshalbmesser, die auf einander senkrecht,

\noindent [bedeuten und] wenn
\begin{center}
\begin{tabular}{ccccc}
$d\Sigma$&Raum&auf&der&Himmelskugel\\
$dS$&,,&,,&,,&krummen Fläche\\
$ds$&,,&\multicolumn{3}{l}{in der Ebene}
\end{tabular}
\end{center}
[und $ds=nn\,dS$ ist.]«\par}
\begin{flushright}\textsc{Stäckel.}\end{flushright}
%
\clearpage
\SourceLeaf{393}%
\begin{center}\bfseries [DIE SEITENKRÜMMUNG.]\end{center}
\begin{center}\bfseries [1.]\end{center}
\noindent\hspace*{1.2em}Die Bestimmenden [eines Punktes $x,y,z$] der Fläche [seien] $t,\theta$ [und die Differentiale der Coordinaten $x,y,z$]:
\begin{equation}\tag*{[1]}
\left\{\begin{aligned}
dx&=a\,dt+\alpha\,d\theta\\
dy&=b\,dt+\beta\,d\theta\\
dz&=c\,dt+\gamma\,d\theta
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[2]}
dx^2+dy^2+dz^2=P\,dt^2+2Q\,dt\,d\theta+R\,d\theta^2.
\end{equation}
[Bezeichnen ferner] $X,Y,Z$ [die] der Normale angehörigen Richtungscosinus, so ist]
\begin{equation}\tag*{[3]}
\left\{\begin{aligned}
\sigma X&=b\gamma-c\beta\\
\sigma Y&=c\alpha-a\gamma\\
\sigma Z&=a\beta-b\alpha.
\end{aligned}\right.
\end{equation}

[Jetzt betrachte man eine Curve auf der Fläche.] Es seien [also] $t$ und $\theta$ Functionen von $u$. [Dann gelten für die Richtungscosinus
\[
\begin{array}{cl}
\xi,\ \eta,\ \zeta&\text{der Tangente}\\
\xi^{\prime},\ \eta^{\prime},\ \zeta^{\prime}&\text{der Hauptnormale}\\
\xi^{\prime\prime},\ \eta^{\prime\prime},\ \zeta^{\prime\prime}&\text{der Binormale}
\end{array}
\]
folgende Gleichungen. Erstens ist:]
%
\SourceLeaf{394}%
\begin{equation}\tag*{[4]}
\left\{\begin{aligned}
\frac{dx}{du}&=s\xi\\
\frac{dy}{du}&=s\eta\\
\frac{dz}{du}&=s\zeta;
\end{aligned}\right.
\end{equation}
[dabei wird $s$ bestimmt durch die Formel:
\begin{equation}\tag*{[5]}
ss=P\left(\frac{dt}{du}\right)^2+2Q\frac{dt}{du}\frac{d\theta}{du}+R\left(\frac{d\theta}{du}\right)^2.
\end{equation}
Zweitens ist:]
\begin{equation}\tag*{[6]}
\left\{\begin{aligned}
\frac{d\xi}{du}&=\tau\xi^{\prime}\\
\frac{d\eta}{du}&=\tau\eta^{\prime}\\
\frac{d\zeta}{du}&=\tau\zeta^{\prime};
\end{aligned}\right.
\end{equation}
[dabei wird $\tau$ bestimmt durch die Formel:
\begin{equation}\tag*{[7]}
\tau\tau=\left(\frac{d\xi}{du}\right)^2+\left(\frac{d\eta}{du}\right)^2+\left(\frac{d\zeta}{du}\right)^2.
\end{equation}
Drittens hat man:]
\begin{equation}\tag*{[8]}
\left\{\begin{aligned}
\eta\zeta^{\prime}-\zeta\eta^{\prime}&=\xi^{\prime\prime}\\
\zeta\xi^{\prime}-\xi\zeta^{\prime}&=\eta^{\prime\prime}\\
\xi\eta^{\prime}-\eta\xi^{\prime}&=\zeta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
\par Dann ist:
\begin{equation}\tag*{[9]}
\left\{\begin{aligned}
X\xi+Y\eta+Z\zeta&=0\\
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}&=-\cos\psi\\
X\xi^{\prime\prime}+Y\eta^{\prime\prime}+Z\zeta^{\prime\prime}&=+\sin\psi.
\end{aligned}\right.
\end{equation}

[Bei diesen Bezeichnungen ist]
\begin{center}
}

\end{center}
%
\SourceLeaf{395}%
\Needspace{10\baselineskip}
\begin{center}\bfseries [2.]\end{center}
\noindent\hspace*{1.2em}[Setzt man
\begin{equation}\tag*{[10]}
\left\{\begin{aligned}
\frac{dt}{du}&=t^{\prime},&\frac{d\theta}{du}&=\theta^{\prime},\\
\frac{ddt}{du^2}&=t^{\prime\prime},&\frac{dd\theta}{du^2}&=\theta^{\prime\prime},
\end{aligned}\right.\qquad \frac{ds}{du}=s^{\prime},
\end{equation}
\begin{equation}\tag*{[11]}
\left\{\begin{aligned}
da&=x^{(2)}dt+x^{(3)}d\theta,&d\alpha&=x^{(3)}dt+x^{(4)}d\theta,\\
db&=y^{(2)}dt+y^{(3)}d\theta,&d\beta&=y^{(3)}dt+y^{(4)}d\theta,\\
dc&=z^{(2)}dt+z^{(3)}d\theta,&d\gamma&=z^{(3)}dt+z^{(4)}d\theta,
\end{aligned}\right.
\end{equation}
so wird:]
\[
\begin{aligned}
s\xi&=at^{\prime}+\alpha\theta^{\prime}\\
s\eta&=bt^{\prime}+\beta\theta^{\prime}\\
s\zeta&=ct^{\prime}+\gamma\theta^{\prime},
\end{aligned}
\]
[und daraus erhält man durch Differentiation nach $u$:]
\begin{equation}\tag*{[12]}
\left\{\begin{aligned}
s^{\prime}\xi+\xi^{\prime}s\tau&=a^{\prime}t^{\prime}+\alpha^{\prime}\theta^{\prime}+at^{\prime\prime}+\alpha\theta^{\prime\prime}\\
s^{\prime}\eta+\eta^{\prime}s\tau&=b^{\prime}t^{\prime}+\beta^{\prime}\theta^{\prime}+bt^{\prime\prime}+\beta\theta^{\prime\prime}\\
s^{\prime}\zeta+\zeta^{\prime}s\tau&=c^{\prime}t^{\prime}+\gamma^{\prime}\theta^{\prime}+ct^{\prime\prime}+\gamma\theta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
[Werden diese Gleichungen der Reihe nach mit $X,Y,Z$ multiplicirt und addirt, so ergibt sich wegen der Identitäten
\[
\begin{aligned}
aX+bY+cZ&=0\\
\alpha X+\beta Y+\gamma Z&=0,
\end{aligned}
\]
die aus der Gleichung 3 folgen:]
\begin{equation}\tag*{[13]}
\left\{\begin{aligned}
-\tau s\cos\psi&=t^{\prime}t^{\prime}(Xx^{(2)}+Yy^{(2)}+Zz^{(2)})\\
&\quad+2t^{\prime}\theta^{\prime}(Xx^{(3)}+Yy^{(3)}+Zz^{(3)})\\
&\quad+\theta^{\prime}\theta^{\prime}(Xx^{(4)}+Yy^{(4)}+Zz^{(4)}),
\end{aligned}\right.
\end{equation}
[und durch diese Gleichung ist die Normalkrümmung bestimmt.]
%
\SourceLeaf{396}%
\Needspace{8\baselineskip}
\begin{center}\bfseries [3.]\end{center}
\noindent\hspace*{1.2em}Für das Mass der Seitenkrümmung der Linie, für die $\theta$ constant ist, [stellen wir folgende Betrachtung an.

In diesem Falle sei $t=u$, also
\[
t^{\prime}=1,\qquad \theta^{\prime}=0.
\]
Alsdann wird der Reihe nach:]
\begin{equation}\tag*{[$5^{\prime}$]}
aa+bb+cc=ss,\qquad ss^{\prime}=aa^{\prime}+bb^{\prime}+cc^{\prime}
\end{equation}
\begin{equation}\tag*{[$4^{\prime}$]}
\left\{\begin{aligned}s\xi&=a\\s\eta&=b\\s\zeta&=c\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[$12^{\prime}$]}
\left\{\begin{aligned}
\tau s\xi^{\prime}+\xi s^{\prime}&=a^{\prime}\\
\tau s\eta^{\prime}+\eta s^{\prime}&=b^{\prime}\\
\tau s\zeta^{\prime}+\zeta s^{\prime}&=c^{\prime}
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[$8^{\prime}$]}
\left\{\begin{aligned}
\eta c^{\prime}-\zeta b^{\prime}&=\tau s\xi^{\prime\prime}\\
\zeta a^{\prime}-\xi c^{\prime}&=\tau s\eta^{\prime\prime}\\
\xi b^{\prime}-\eta a^{\prime}&=\tau s\zeta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
[Werden die letzten drei Gleichungen der Reihe nach mit $\sigma sX,\ \sigma sY,\ \sigma sZ$ multiplicirt und addirt, so ergibt sich wegen 9:
\[
\begin{aligned}
\sigma\tau ss\sin\psi=\sigma s\{&a^{\prime}(Y\zeta-Z\eta)+b^{\prime}(Z\xi-X\zeta)\\
&+c^{\prime}(X\eta-Y\xi)\}.
\end{aligned}
\]
Es ist aber:
\[
\sigma s(Y\zeta-Z\eta)=(c\alpha-a\gamma)c-(a\beta-b\alpha)b,
\]
also]
\[
\sigma s(Y\zeta-Z\eta)=(aa+bb+cc)\alpha-a(a\alpha+b\beta+c\gamma)
\]
[oder
\[
=P\alpha-Qa.
\]
Mithin wird:]
\[
\sigma s^3.\frac{\tau}{s}\sin\psi=P(\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime})-Q(aa^{\prime}+bb^{\prime}+cc^{\prime}).
\]
%
\SourceLeaf{397}%
\noindent [Vorher wurde gesetzt:]
\[
\begin{aligned}
aa+bb+cc&=P\\
a\alpha+b\beta+c\gamma&=Q\\
\alpha\alpha+\beta\beta+\gamma\gamma&=R,
\end{aligned}
\]
[mithin wird:]
\[
\frac{\partial Q}{\partial t}=a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma+\tfrac12\frac{\partial P}{\partial\theta}.
\]

[Setzt man nun ein für allemal
\[
\begin{aligned}
\frac{\partial P}{\partial t}&=P^{\prime},&\frac{\partial P}{\partial\theta}&=P^{\prime\prime},\\
\frac{\partial Q}{\partial t}&=Q^{\prime},&\frac{\partial Q}{\partial\theta}&=Q^{\prime\prime},\\
\frac{\partial R}{\partial t}&=R^{\prime},&\frac{\partial R}{\partial\theta}&=R^{\prime\prime},
\end{aligned}
\]
so wird:
\[
\sigma s^3.\frac{\tau}{s}\sin\psi=P(Q^{\prime}-\tfrac12P^{\prime\prime})-\tfrac12QP^{\prime}.
\]
Nun ist
\[
\frac{\tau}{s}\sin\psi.s\,du=\tau\sin\psi\,du
\]
das Differential der Seitenkrümmung, also ergibt sich, dass]
\[
(P(Q^{\prime}-\tfrac12P^{\prime\prime})-\tfrac12QP^{\prime})dt
\]
gleich $\sigma ss$ mal dem Differential der Seitenkrümmung [ist. Es war aber]
\[
\begin{aligned}
\sigma\sigma&=PR-QQ\\
ss&=P;
\end{aligned}
\]
[demnach erhält man schliesslich die Formel:]
\begin{equation}\tag*{[14]}
\text{Diff. d. Seitenkr.}=\frac{(PQ^{\prime}-\tfrac12PP^{\prime\prime}-\tfrac12QP^{\prime})dt}{\BareRoot{(PR-QQ)}.P}.
\end{equation}
\Needspace{7\baselineskip}
\begin{center}\bfseries [4.]\end{center}
\noindent\hspace*{1.2em}Allgemein ist [das] Differential der Seitenkrümmung
\[
\begin{aligned}
df&=\tau\,du.\sin\psi\\
&=\tau\,du\{\xi^{\prime}(Y\zeta-Z\eta)+\eta^{\prime}(Z\xi-X\zeta)+\zeta^{\prime}(X\eta-Y\xi)\},
\end{aligned}
\]
%
\SourceLeaf{398}%
\noindent [also nach 12:]
\[
\begin{aligned}
s\frac{df}{du}={}&t^{\prime}\{a^{\prime}(Y\zeta-Z\eta)+b^{\prime}(Z\xi-X\zeta)+c^{\prime}(X\eta-Y\xi)\}\\
&+\theta^{\prime}\{\alpha^{\prime}(Y\zeta-Z\eta)+\beta^{\prime}(Z\xi-X\zeta)+\gamma^{\prime}(X\eta-Y\xi)\}\\
&+t^{\prime\prime}\{a(Y\zeta-Z\eta)+b(Z\xi-X\zeta)+c(X\eta-Y\xi)\}\\
&+\theta^{\prime\prime}\{\alpha(Y\eta-Z\eta)+\beta(Z\xi-X\zeta)+\gamma(X\eta-Y\xi)\}.
\end{aligned}
\]
[Setzt man]
\[
\frac{\partial\partial x}{\partial t^2}=a^{(2)},\quad
\frac{\partial\partial x}{\partial t\,\partial\theta}=a^{(3)},\quad
\left[\frac{\partial\partial x}{\partial\theta^2}=a^{(4)},\right]
\]
[so wird]
\[
\begin{aligned}
a^{\prime}&=a^{(2)}t^{\prime}+a^{(3)}\theta^{\prime}\\
\alpha^{\prime}&=a^{(3)}t^{\prime}+a^{(4)}\theta^{\prime}\\
&\text{etc.}
\end{aligned}
\]
[und wegen der Identität $\frac{\partial a}{\partial\theta}=\frac{\partial\alpha}{\partial t}$:]
\begin{equation}\tag*{[15]}
\left\{\begin{aligned}
aa^{\prime}&=\tfrac12\frac{\partial(aa)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(aa)}{\partial\theta}.\theta^{\prime}\\
a\alpha^{\prime}&=\tfrac12\frac{\partial(aa)}{\partial\theta}.t^{\prime}+\frac{\partial(a\alpha)}{\partial\theta}.\theta^{\prime}-\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.\theta^{\prime}\\
\alpha a^{\prime}&=-\tfrac12\frac{\partial(aa)}{\partial\theta}.t^{\prime}+\frac{\partial(a\alpha)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.\theta^{\prime}\\
\alpha\alpha^{\prime}&=\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(\alpha\alpha)}{\partial\theta}.\theta^{\prime}.
\end{aligned}\right.
\end{equation}
[Ferner war]
\[
\begin{aligned}s\xi&=at^{\prime}+\alpha\theta^{\prime}\\s\eta&=bt^{\prime}+\beta\theta^{\prime}\\s\zeta&=ct^{\prime}+\gamma\theta^{\prime}\end{aligned}
\]
[und]
\[
\begin{aligned}
\sigma X&=b\gamma-c\beta\\
\sigma Y&=c\alpha-a\gamma\\
\sigma Z&=a\beta-b\alpha.
\end{aligned}
\]
[Mithin ist:]
\[
\begin{aligned}
s\sigma(Y\zeta-Z\eta)&=t^{\prime}(\alpha P-aQ)+\theta^{\prime}(\alpha Q-aR)\\
s\sigma(Z\xi-X\zeta)&=t^{\prime}(\beta P-bQ)+\theta^{\prime}(\beta Q-bR)\\
s\sigma(X\eta-Y\xi)&=t^{\prime}(\gamma P-cQ)+\theta^{\prime}(\gamma Q-cR)
\end{aligned}
\]
%
\SourceLeaf{399}%
\noindent [oder auch
\[
\begin{aligned}
s\sigma(Y\zeta-Z\eta)&=\alpha(t^{\prime}P+\theta^{\prime}Q)-a(t^{\prime}Q+\theta^{\prime}R)\\
s\sigma(Z\xi-X\zeta)&=\beta(t^{\prime}P+\theta^{\prime}Q)-b(t^{\prime}Q+\theta^{\prime}R)\\
s\sigma(X\eta-Y\xi)&=\gamma(t^{\prime}P+\theta^{\prime}Q)-c(t^{\prime}Q+\theta^{\prime}R).
\end{aligned}
\]
Werden diese Werthe von $Y\zeta-Z\eta,\ Z\xi-X\zeta,\ X\eta-Y\xi$ in dem Ausdrucke für $s\frac{df}{du}$ substituirt, so erhält man vermöge 15:]
\[
\begin{aligned}
ss\sigma\frac{df}{du}={}&-(t^{\prime\prime}\theta^{\prime}-\theta^{\prime\prime}t^{\prime})(PR-QQ)\\
&+(Pt^{\prime}+Q\theta^{\prime})\{(-\tfrac12P^{\prime\prime}t^{\prime}+Q^{\prime}t^{\prime}+\tfrac12R^{\prime}\theta^{\prime})t^{\prime}\\
&\hspace{5em}+(\tfrac12R^{\prime}t^{\prime}+\tfrac12R^{\prime\prime}\theta^{\prime})\theta^{\prime}\}\\
&-(Qt^{\prime}+R\theta^{\prime})\{(\tfrac12P^{\prime}t^{\prime}+\tfrac12P^{\prime\prime}\theta^{\prime})t^{\prime}\\
&\hspace{5em}+(\tfrac12P^{\prime\prime}t^{\prime}+Q^{\prime\prime}\theta^{\prime}-\tfrac12R^{\prime}\theta^{\prime})\theta^{\prime}\}.
\end{aligned}
\]
[Mithin ergibt sich schliesslich für $\frac{df}{du}$ die Gleichung]
\begin{equation}\tag*{[16]}
\left\{\begin{aligned}
&(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.\frac{df}{du}\\
&\quad=(t^{\prime}\theta^{\prime\prime}-\theta^{\prime}t^{\prime\prime})(PR-QQ)\\
&\qquad+\tfrac12(Pt^{\prime}+Q\theta^{\prime})(-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime})\\
&\qquad-\tfrac12(Qt^{\prime}+R\theta^{\prime})(P^{\prime}t^{\prime}t^{\prime}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}),
\end{aligned}\right.
\end{equation}
[in der ausser $t^{\prime}=\frac{dt}{du}$, $t^{\prime\prime}=\frac{ddt}{du^2}$, $\theta^{\prime}=\frac{d\theta}{du}$, $\theta^{\prime\prime}=\frac{dd\theta}{du^2}$ nur die Coefficienten $P,Q,R$ von $ss$ und deren erste Ableitungen nach $t$ und $\theta$ vorkommen.]
\Needspace{9\baselineskip}
\begin{center}\bfseries [5.]\end{center}
\noindent\hspace*{1.2em}Um den Ausdruck $\left[\text{für }\frac{df}{du}\right]$ einfacher zu machen, führe man ein [den Winkel $\chi$, den die Tangente der Curve mit der Tangente der Linie $\theta=\text{const.}$ in dem betrachteten Punkte der Fläche bildet. Dann ist:]
\begin{equation}\tag*{[17]}
\left\{\begin{aligned}
\operatorname{tang}\chi&=\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{Pt^{\prime}+Q\theta^{\prime}}\\
\cos\chi&=\frac{Pt^{\prime}+Q\theta^{\prime}}{\BareRoot{P}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}\\
\sin\chi&=\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{\BareRoot{P}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}.
\end{aligned}\right.
\end{equation}
[Ferner sei $\omega$ der Winkel zwischen den Linien $t=\text{const.}$ und $\theta=\text{const.}$,
%
\SourceLeaf{400}%
\noindent also]
\begin{equation}\tag*{[18]}
\left\{\begin{aligned}
Q&=\BareRoot{PR}.\cos\omega\\
\BareRoot{(PR-QQ)}&=\BareRoot{PR}.\sin\omega\\
\operatorname{tg}\omega.d\omega&=\tfrac12\frac{dP}{P}-\frac{dQ}{Q}+\tfrac12\frac{dR}{R},
\end{aligned}\right.
\end{equation}
[und wenn]
\[
h=\BareRoot{(PR-QQ)}
\]
[gesetzt wird:]
\begin{equation}\tag*{[$18^{\prime}$]}
2d\omega.h=Q\left(\frac{dP}{P}-2\frac{dQ}{Q}+\frac{dR}{R}\right).
\end{equation}
[Endlich hat man, da der Winkel zwischen der Curventangente und der Linie $t=\text{const.}$ gleich $\omega-\chi$ ist:]
\begin{equation}\tag*{[19]}
\left\{\begin{aligned}
\sin(\omega-\chi)&=\frac{t^{\prime}\BareRoot{(PR-QQ)}}{\BareRoot{R}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}\\
\cos(\omega-\chi)&=\frac{Qt^{\prime}+R\theta^{\prime}}{\BareRoot{R}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}.
\end{aligned}\right.
\end{equation}
[Aus der Gleichung
\[
\frac{\sin\chi}{\sin(\omega-\chi)}=\frac{\theta^{\prime}}{t^{\prime}}.\frac{\BareRoot{R}}{\BareRoot{P}}
\]
erhält man durch logarithmische Differentiation nach $u$:]
\[
\begin{aligned}
\frac{\theta^{\prime\prime}}{\theta^{\prime}}-\frac{t^{\prime\prime}}{t^{\prime}}={}&\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&-\cot(\omega-\chi)\left(\frac{d\omega}{du}-\frac{d\chi}{du}\right)+\cot\chi.\frac{d\chi}{du}
\end{aligned}
\]
[oder]
\begin{equation}\tag*{[20]}
\begin{aligned}
\frac{\theta^{\prime\prime}}{\theta^{\prime}}-\frac{t^{\prime\prime}}{t^{\prime}}={}&\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&-\cot(\omega-\chi).\frac{d\omega}{du}+\frac{ss}{t^{\prime}\theta^{\prime}\BareRoot{(PR-QQ)}}.\frac{d\chi}{du}.
\end{aligned}
\end{equation}
[Nunmehr ergibt sich mit Hülfe von 17, 19 und 20]
\[
\begin{aligned}
hss\frac{df}{du}={}&\tfrac12hht^{\prime}\theta^{\prime}\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)+hss\frac{d\chi}{du}\\
&+\tfrac12\cot\chi.\theta^{\prime}h\{-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime}\}\\
&-\tfrac12\cot(\omega-\chi).t^{\prime}h\{2\theta^{\prime}\frac{d\omega}{du}h+P^{\prime}t^{\prime}t^{\prime}\\
&\hspace{8em}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}\};
\end{aligned}
\]
[mithin wird:
\begin{equation}\tag*{[21]}
\left\{\begin{aligned}
\frac{df}{du}={}&\frac{d\chi}{du}+\tfrac12\frac{ht^{\prime}\theta^{\prime}}{ss}\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&+\tfrac12\cot\chi.\frac{\theta^{\prime}}{ss}\{-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime}\}\\
&-\tfrac12\cot(\omega-\chi).\frac{t^{\prime}}{ss}\{2\theta^{\prime}\frac{d\omega}{du}h+P^{\prime}t^{\prime}t^{\prime}\\
&\hspace{8em}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}\}.]
\end{aligned}\right.
\end{equation}
%
\SourceLeaf{401}%
\Needspace{10\baselineskip}
\begin{center}\bfseries [6.]\end{center}
\noindent\hspace*{1.2em}Ist $df$ das Differential der Seitenkrümmung, welches dem Differential $du$ entspricht, so ist in den Zeichen der Entwickelung:
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.df\\
&\quad=2(PR-QQ)(t^{\prime}d\theta^{\prime}-\theta^{\prime}dt^{\prime})\\
&\qquad+t^{\prime3}(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})du\\
&\qquad+t^{\prime}t^{\prime}\theta^{\prime}(-RP^{\prime}+2QQ^{\prime}+2PR^{\prime}-3QP^{\prime\prime})du\\
&\qquad+t^{\prime}\theta^{\prime}\theta^{\prime}(3QR^{\prime}-2RP^{\prime\prime}-2QQ^{\prime\prime}+PR^{\prime\prime})du\\
&\qquad+\theta^{\prime3}(RR^{\prime}-2RQ^{\prime\prime}+QR^{\prime\prime})du.
\end{aligned}
\]
Wenn man bloss das erste Glied des zweiten Theils der Gleichung berücksichtigt, ist das Integral
\[
f=\operatorname{Arc\,tang}\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{Pt^{\prime}+Q\theta^{\prime}}+\text{const.}=\chi+\text{const.}
\]
Aus der vollständigen Differentiation von $\chi$ erhält man aber (weil
\[
2\BareRoot{b}(cc+aab).d\chi=2bc.da+ac.db-2ab.dc,
\]
\[
\operatorname{tang}\chi=\frac{a\BareRoot{b}}{c}\quad\text{gesetzt,)}
\]
[die Gleichung:
\[
\begin{aligned}
&2P(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}d\chi\\
&=2(PR-QQ)(Pt^{\prime}+Q\theta^{\prime})d\theta^{\prime}+\theta^{\prime}(Pt^{\prime}+Q\theta^{\prime})d(PR-QQ)\\
&\quad-2\theta^{\prime}(PR-QQ)d(Pt^{\prime}+Q\theta^{\prime})
\end{aligned}
\]
oder]
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}d\chi\\
&\quad=2(PR-QQ)(t^{\prime}d\theta^{\prime}-\theta^{\prime}dt^{\prime})\\
&\qquad+((2QQ-PR)t^{\prime}\theta^{\prime}+QR\theta^{\prime}\theta^{\prime}).\frac{dP}{P}\\
&\qquad-2(Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime}).dQ\\
&\qquad+(Pt^{\prime}\theta^{\prime}+Q\theta^{\prime}\theta^{\prime}).dR.
\end{aligned}
\]
%
\SourceLeaf{402}%
\noindent Diess substituirt, erhalten wir
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.(df-d\chi)\\
&\quad=t^{\prime3}(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})du\\
&\qquad+t^{\prime}t^{\prime}\theta^{\prime}(PR^{\prime}-3QP^{\prime\prime}-\frac{2QQ}{P}P^{\prime}+4QQ^{\prime})du\\
&\qquad+t^{\prime}\theta^{\prime}\theta^{\prime}(2QR^{\prime}-\frac{2QQ}{P}P^{\prime\prime}-\frac{RQ}{P}P^{\prime}+2RQ^{\prime}-RP^{\prime\prime})du\\
&\qquad+\theta^{\prime3}\left(RR^{\prime}-\frac{QR}{P}P^{\prime\prime}\right)du.
\end{aligned}
\]
[Die rechte Seite ist aber identisch]
\[
\begin{aligned}
=(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\{&\left(-\frac QP P^{\prime}+2Q^{\prime}-P^{\prime\prime}\right)t^{\prime}du\\
&+\left(R^{\prime}-\frac QP P^{\prime\prime}\right)\theta^{\prime}du\}.
\end{aligned}
\]

Wir haben also:
\begin{equation}\tag*{[22]}
\begin{aligned}
&2P\BareRoot{(PR-QQ)}(df-d\chi)\\
&\quad=\{(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})t^{\prime}+(PR^{\prime}-QP^{\prime\prime})\theta^{\prime}\}du\\
&\quad=-QdP+(2PQ^{\prime}t^{\prime}+PR^{\prime}\theta^{\prime})du-PP^{\prime\prime}t^{\prime}du,
\end{aligned}
\end{equation}
[wofür man auch schreiben kann:]
\begin{equation}\tag*{[23]}
\begin{aligned}
&2\BareRoot{(PR-QQ)}(df-d\chi)\\
&\quad=\frac{-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime}}{P}dt-\frac{-RR^{\prime}+2RQ^{\prime\prime}-QR^{\prime\prime}}{R}d\theta\\
&\qquad-Q\left(\frac{P^{\prime\prime}}{P}-2\frac{Q^{\prime}}{Q}+\frac{R^{\prime\prime}}{R}\right)d\theta.
\end{aligned}
\end{equation}
\Needspace{8\baselineskip}
\begin{center}\bfseries Bemerkungen.\end{center}
\noindent\hspace*{1.2em}In \S\ 13 der \textit{Disquisitiones generales circa superficies curvas} stellt \textsc{Gauss} die Veröffentlichung weiterer Untersuchungen über die »absoluten« Eigenschaften krummer Flächen in Aussicht, die wie das Krümmungsmass und die geodätischen Linien gegenüber Biegungen der Flächen invariant sind. Als Vorarbeit hierzu ist die vorstehende Notiz aufzufassen, die höchst wahrscheinlich aus der Zeit zwischen 1822 und 1825 stammt. Sie ist auf einzelne Zettel geschrieben, augenscheinlich in grosser Eile. Daher kommt es wohl, dass \textsc{Gauss} die »Bestimmenden der Fläche« bald $t,u$, bald $t,\theta$ nennt, während hier durchgängig $t,\theta$ gesetzt worden ist; ebenso, dass er die Buchstaben $\sigma$ und $\psi$, die in den Gleichungen 3 und 9 vorkommen, später auch für die Grössen verwendet, die hier mit $\tau$ (Gleichung 6) und $\chi$ (Gleichung 17) bezeichnet worden sind. Auch sonst
%
\SourceLeaf{403}%
finden sich zahlreiche Flüchtigkeiten, die verbessert werden mussten; so fehlt im Besondern in der Formel 20 das erste Glied $\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)$. Vielleicht rührt das daher, dass \textsc{Gauss}, wie eine ausgestrichene Stelle zeigt, ursprünglich die Variabeln $t,\theta$ so gewählt hatte, dass
\[
\begin{aligned}
P&=aa+bb+cc=1\\
R&=\alpha\alpha+\beta\beta+\gamma\gamma=1
\end{aligned}
\]
ist, sodass also die Linien $t=\text{const.}$ und $\theta=\text{const.}$ geodätische Linien werden. In diesem Falle nimmt die Gleichung 21 die einfache Form an:
\[
\frac{df}{du}=\frac{d\chi}{du}+\frac{\theta^{\prime}t^{\prime}}{ss}\left\{\cot\chi.Q^{\prime}t^{\prime}-\cot(\omega-\chi)\left(\frac{d\omega}{du}h+Q^{\prime\prime}\theta^{\prime}\right)\right\}.
\]
\begin{flushright}\textsc{Stäckel.}\end{flushright}
%
\clearpage
\SourceLeaf{404}
\begin{center}\large [GENERALISIRUNG DES LEGENDRESCHEN THEOREMS.]\end{center}
\begin{center}[I.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 9. October 1825.\end{center}
\indent\mbox{. . . . . . . . . .} Ich habe dieser Tage angefangen, in Beziehung auf mein künftiges Werk über Höhere Geodäsie, einen (sehr) kleinen Theil dessen, was die krummen Flächen betrifft, in Gedanken etwas zu ordnen. Allein ich überzeuge mich, dass ich bei der Eigenthümlichkeit meiner ganzen Behandlung des Zusammenhanges wegen gezwungen bin, \textls{sehr weit auszuholen}, so dass ich sogar meine Ansicht über die Krümmungshalbmesser bei \textls{planen} Curven vorausschicken muss. Ich bin darüber fast zweifelhaft geworden, ob es nicht gerathener sein wird, einen Theil dieser Lehren, der ganz rein geometrisch (in analytischer Form) ist und Neues mit Bekanntem gemischt in neuer Form enthält, erst besonders auszuarbeiten, es vielleicht von dem Werke abzutrennen und als eine oder zwei Abhandlungen in unsere Commentationen einzurücken. Indessen kann ich noch vorerst die Form der Bekanntmachung auf sich beruhen lassen, und werde einstweilen in dem zu Papier bringen fortfahren. \mbox{. . .}
%
\par\Needspace{7\baselineskip}\SourceLeaf{405}
\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 30. October 1825.\end{center}
\indent\mbox{. . . . . . . . . .} Über meine Bedenklichkeiten rücksichtlich der Anordnung meines künftig auszuarbeitenden Werks über Höhere Geodäsie muss ich mich in meinem Briefe wohl nicht deutlich ausgedrückt haben. In der That ist der Gegenstand meiner Bedenklichkeiten nicht die Frage, ob ich meine Ansicht über die Krümmungshalbmesser aufnehmen soll oder nicht, sondern ob ich die mir immer mehr unter den Händen wachsenden ganz allgemeinen Untersuchungen über die krummen Flächen, die darauf gebildeten Figuren, die Natur der kürzesten und nicht kürzesten Linien und eine Menge anderer Gegenstände, die ich hier nicht anführen kann, weil die Begriffe davon noch nicht gangbar sind und selbst noch keine Namen dafür existiren --- ob ich diess alles mit aufnehmen soll oder nicht, zumal da ich täglich mehr Materien finde, auf die ich auch noch zurückgehen muss, weil sie meines Wissens nicht aus dem Gesichtspunkte bisher betrachtet sind, wie es zur Verkettung des Ganzen nöthig ist; zu diesen gehörte (als ein unbedeutendes Beispiel) selbst die Lehre von den Krümmungshalbmessern in Plano.

Ich hätte auch die Lehre von dem Flächeninhalt der Figuren überhaupt nennen können, die ich gleichfalls seit 30 und mehrern Jahren aus einem von mir bisher für neu gehaltenen Gesichtspunkt betrachtet habe. Dieses letztere ist aber zum Theil ein Irrthum: in der That habe ich erst vor kurzem eine Abhandlung von \textsc{Meister} (einem meiner Meinung nach sehr genialen Kopf) im ersten Bande der Novi Commentarii Gotting. kennen gelernt, worin die Sache fast ganz auf gleiche Art betrachtet und sehr schön entwickelt wird.

Allein diese treffliche Abhandlung ist den Mathematikern fast ganz unbekannt: auch würde es nicht zureichen, mich darauf zu beziehen, da sie doch nur die ersten Grundbegriffe hat. In so fern man nemlich geometrische Relationen analytisch behandelt, hat man zwar längst Linien von positivem und negativem Werth recht wohl verstanden, und eingesehen, dass dabei immer explicite oder implicite ein gewisser Sinn (sens, Richtung) zum Grunde liege, nach welcher die Linien als wachsend angesehen werden etc. Allein in so fern man Flächen (areas) durch Formeln ausdrückt, muss natürlich auch ein nega%
%
\SourceLeaf{406}%
tiver Werth seine gute verschiedene Bedeutung haben, und der Begriff der Area muss also so festgesetzt werden, dass diess klar einleuchte. Allein dann muss man noch einen Schritt weiter gehen und Figuren betrachten, deren Umfang sich selbst einmal oder mehreremale schneidet, z. B.
\begin{center}
\GaussFigure{o10-003}{
}
\quad etc.
\end{center}
\noindent Man kommt dann auf einen Gesichtspunkt, aus welchem z. B. der Inhalt
\begin{center}\begin{tabular}{ll}
von 1: entweder &$a-b$ oder $b-a$\\
der von 2: &$a+2b$\\
der von 3: &$a-d$ oder $d-a$
\end{tabular}\end{center}
\noindent etc. wird.

Alles diess gibt eine völlig consequente Theorie, die bei allgemeiner Behandlung solcher Gegenstände unerlässlich nöthig ist, auch auf krumme Flächen angewandt werden kann, aber die noch mehrerer Modificationen oder Bestimmungen bedarf, wenn die krumme Fläche eine geschlossene ist. Sie sehen, dass selbst dieses Capitel schon etwas sehr weitschichtiges ist, und doch muss diess und manches andere mitgenommen werden, um z. B. zu einer befriedigenden Darstellung von der \textls{allgemeinsten Generalisirung} der \textsc{Legendre}schen Methode (die Kugeldreiecke zu berechnen) zu gelangen, worin die Seiten den Sinussen der um $\frac13$ des sphärischen Excesses verminderten Winkel proportional gesetzt werden, welche Generalisirung ich besitze und die als ein Theil der Höhern Geodäsie nöthig ist.

So wie die mathematische Seite einer Arbeit mir gewöhnlich die interessanteste ist, so kann ich auch von der andern Seite nicht leugnen, dass ich, um an einer so ausgedehnten Arbeit Freude zu haben, doch am Ende ein schön organisirtes Ganzes muss hervorgehen sehen, was durch ein zu buntscheckiges Ansehen nicht verunstaltet wird. Diess ist die Ursache meiner Bedenklichkeit, über die aber wohl nicht eher recht gründlich geurtheilt werden
%
\SourceLeaf{407}%
kann, bis ich alle Materialien zu jenen Sachen zusammenhabe. Es wird aber damit so geschwind nicht gehen, theils wegen der Menge der Gegenstände, theils wegen der vielen immer vermehrt und neu erscheinenden Schwierigkeiten. Das Nachdenken darüber wird jetzt auch wieder durch einiges Collegienlesen gestört werden.
\par\Needspace{8\baselineskip}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 21. November 1825.\end{center}
\indent\mbox{. . . . . . .} Ich habe seit einiger Zeit angefangen, einen Theil der allgemeinen Untersuchungen über die krummen Flächen wieder vorzunehmen, die die Grundlage meines projectirten Werks über Höhere Geodäsie werden sollen. Es ist ein eben so reichhaltiger als schwieriger Gegenstand, vor dem ich jetzt zu andern Arbeiten gar nicht kommen kann. Ich finde leider, dass ich dabei \textls{sehr weit} werde ausholen müssen, da auch das Bekannte in einer andern, den neuen Untersuchungen anpassenden Form entwickelt werden muss. Man muss den Baum zu allen seinen Wurzelfäden verfolgen, und manches davon kostet mir wochenlanges angestrengtes Nachdenken. Vieles davon gehört sogar in die Geometria situs, ein noch fast ganz unbearbeitetes Feld. Der Wunsch, den ich immer bei meinen Arbeiten gehabt habe, ihnen eine solche Vollendung zu geben, ut nihil amplius desiderari possit, erschwert sie mir freilich ausserordentlich, eben so wie die Notwendigkeit, heterogener Sachen wegen oft davon abspringen zu müssen. Wenn ich meinen Kopf voll davon habe, stellen Sie Sich schwerlich vor, wie angreifend es manchmal für mich ist, Vormittags nach einer schlaflosen Nacht, die ich leider jetzt häufig habe, mich mit Frische in die Sachen hineinzudenken, die ich meinen Zuhörern vorzutragen habe, und nachher wieder mit Lebendigkeit gleich wieder in meinen Meditationen zu Hause zu sein. Doch werde ich mitunter noch durch manchen glücklichen neuen Fund belohnt. So habe ich z. B. die Generalisirung des \textsc{Legendre}schen Theorems, dass auf der Kugel die Seiten proxime den Sinus der
%
\SourceLeaf{408}%
um $\frac13$ des sphärischen Excesses verminderten Winkel proportional sind, auf krumme Flächen \textls{jeder} Art (wo die Vertheilung \textls{ungleich} geschehen muss), welche ich der Materie nach schon seit vielen Jahren besessen, aber noch nicht zur möglichen Mittheilung an andere entwickelt hatte, jetzt in eine überaus elegante Gestalt gebracht. \mbox{. . . . . . .}
\par\Needspace{15\baselineskip}
\begin{center}[II.]\end{center}
\begin{center}[1.]\end{center}
\begin{center}EINFACHSTER BEWEIS VON LEGENDRES LEHRSATZ DIE SPHÄRISCHEN DREIECKE BETREFFEND.\end{center}
\begin{center}\begin{tabular}{ll}
$3\omega$ & Sphärischer Excess\\
$A+\omega,B+\omega,C+\omega$ & Winkel\\
$a,b,c$ & Seiten\\
\multicolumn{2}{c}{$A+B+C=180^{0}.$}
\end{tabular}\end{center}
\noindent\hspace*{1.2em}Man hat dann nach aller Schärfe
\[
\begin{aligned}
\sin\tfrac12 a^2&=\frac{\sin\tfrac32\omega.\sin(A-\tfrac12\omega)}{\sin(B+\omega).\sin(C+\omega)}\\
\cos\tfrac12 a^2&=\frac{\sin(B-\tfrac12\omega).\sin(C-\tfrac12\omega)}{\sin(B+\omega).\sin(C+\omega)}
\end{aligned}
\]
\[
\frac{\sin\frac12 a^6}{\cos\frac12 a^2}=\frac{\sin\frac32\omega^3.\sin(A+\omega)^2.\sin(A-\frac12\omega)^4}{\begin{gathered}\sin(A+\omega)^2.\sin(A-\frac12\omega).\sin(B+\omega)^2\\.\sin(B-\frac12\omega).\sin(C+\omega)^2.\sin(C-\frac12\omega)\end{gathered}}
\]
\[
\frac{\sin\frac12 a^3}{\cos\frac12 a}.\frac{\cos\frac12 b}{\sin\frac12 b^3}=\frac{\sin(A+\omega).\sin(A-\frac12\omega)^2}{\sin(B+\omega).\sin(B-\frac12\omega)^2}
\]
\[
\begin{aligned}
\frac ab=\frac{\sin A}{\sin B}\mkern6mu{}^3\mkern-4mu\BareRoot{\Biggl(}&\frac{a^3\cos\frac12 a}{8\sin\frac12 a^3}.\frac{8\sin\frac12 b^3}{b^3\cos\frac12 b}\\
&.\frac{\sin(A+\omega).\sin(A-\frac12\omega)^2}{\sin A^3}.\frac{\sin B^3}{\sin(B+\omega).\sin(B-\frac12\omega)^2}\Biggr)
\end{aligned}
\]
\noindent oder
\[
\log\frac{a\sin B}{b\sin A}=\frac{b^4-a^4}{180}+.\, .\, .+\frac{\omega\omega}{4}\left(\frac{1}{\sin B^2}-\frac{1}{\sin A^2}\right).
\]
\noindent Auch ist hinreichend scharf
%
\SourceLeaf{409}%
\[
aa=\frac{4\sin\frac32\omega.\sin A^2}{\sin(A+\frac12\omega).\sin(B+\frac12\omega).\sin(C+\frac12\omega)}
\]
\[
\log\frac{a\sin B}{b\sin A}=\frac{(bb-aa)(4aa+4bb-5cc)}{720}
\]
\[
\begin{aligned}
\log\frac{3\omega}{\frac12 ab\sin C}&=\tfrac12\omega\{\operatorname{cotg}A+\operatorname{cotg}B+\operatorname{cotg}C\}\\
&=\tfrac12\omega\frac{1+\cos A\cos B\cos C}{\sin A\sin B\sin C}.
\end{aligned}
\]
\par\Needspace{9\baselineskip}\begin{center}[2.]\end{center}
\noindent\hspace*{1.2em}Die allgemeine Untersuchung der Dreiecke auf krummen Flächen hat uns folgendes wichtige Resultat gegeben.

Es seien $\BareRoot{\frac1\alpha}$, $\BareRoot{\frac1\beta}$, $\BareRoot{\frac1\gamma}$ die Halbmesser der Kugeln, die dieselbe Krümmung haben wie die krumme Fläche resp. an den Punkten $A,B,C$: dann ist
\[
\begin{aligned}
\log\frac{b\sin C}{c\sin B}&=\tfrac1{24}(bb-cc)\alpha+\tfrac1{48}(-aa+3bb-3cc)\beta\\
&\quad+\tfrac1{48}(aa+3bb-3cc)\gamma\\
A+B+C&=180^{0}+\tfrac16(\alpha+\beta+\gamma)bc\sin A,
\end{aligned}
\]
\noindent und wenn man
\[
\begin{aligned}
dA&=\frac{bc\sin A}{24}(2\alpha+\beta+\gamma)\\
dB&=\frac{bc\sin A}{24}(\alpha+2\beta+\gamma)\\
dC&=\frac{bc\sin A}{24}(\alpha+\beta+2\gamma)
\end{aligned}
\]
\noindent macht, so wird
\[
\frac{\sin(A-dA)}a=\frac{\sin(B-dB)}b=\frac{\sin(C-dC)}c.
\]
\indent Es ist unnöthig zu bemerken, dass hier $A,B,C$ die Winkel des sphäroidischen Dreiecks selbst bedeuten.

Hiernach finden sich z. B. in unserm grössten Dreiecke zwischen Hohe\-hagen---Brocken---Inselsberg die Winkelcorrectionen
\begin{center}\begin{tabular}{lrr}
Inselsberg & $-4\overset{\prime\prime}{,}95247$ & $4\overset{\prime\prime}{,}95119$\\
Hohehagen & $-4{,}95264$ & $4{,}95102$\\
Brocken & $-4{,}95273$ & $4{,}95093$\\
Summe & $-14{,}85784$ & $14{,}85314.$
\end{tabular}\end{center}
%
\par\SourceLeaf{410}\Needspace{10\baselineskip}\begin{center}[3.]\end{center}
\noindent\hspace*{1.2em}Hauptmomente des Beweises der vorstehenden Lehrsätze sind folgende.

Es sei $r$ die Länge einer vom Punkt $A$ auslaufenden kürzesten Linie auf der krummen Fläche, $\theta$ der Winkel, den sie mit einer ähnlichen festen Linie macht, $\BareRoot{\frac1f}$ Halbmesser der Kugel, die dieselbe Krümmung hat, wie die krumme Fläche am Endpunkte von $r$, $\rho d\theta$ das Linearelement zwischen zwei Punkten, denen $r,\theta$ und $r,\theta+d\theta$ zugehören. Es werden demnach sowohl $f$ als $\rho$ Functionen von $r$ und $\theta$ sein und man hat
\[
\frac{\partial\partial\rho}{\partial r^2}=-f\rho.
\]
\indent Es sei $dt$ ein Element einer zweiten kürzesten Linie und $\zeta$ sein Winkel mit dem zugehörigen $r$. Man hat dann
\[
dr=dt.\cos\zeta,\quad\rho d\theta=dt.\sin\zeta,\quad d\zeta=-\frac{\partial\rho}{\partial r}.d\theta.
\]
\noindent Setzt man
\[
f=F+F^{\prime}r+F^{\prime\prime}rr+.\, .\, .,
\]
\noindent so wird
\[
\begin{aligned}
\rho={}&r+*-\tfrac16Fr^3-\tfrac1{12}F^{\prime}r^4-(\tfrac1{20}F^{\prime\prime}-\tfrac1{120}FF)r^5\\
&-(\tfrac1{30}F^{\prime\prime\prime}-\tfrac1{120}FF^{\prime})r^6+.\, .\, .\\
\rho={}&r+*-\tfrac1{12}(F+f)r^3+*+(\tfrac1{30}F^{\prime\prime}+\tfrac1{120}FF)r^5\\
&+(\tfrac1{20}F^{\prime\prime\prime}+\tfrac1{120}FF^{\prime})r^6+.\, .\, .
\end{aligned}
\]
\[
\begin{aligned}
d\log\sin\zeta&=-\frac{\partial\rho}{\partial r}\frac1\rho dr\\
&=-\frac{dr}r+rdr\Bigl\{\tfrac13F+\tfrac14F^{\prime}r+(\tfrac15F^{\prime\prime}+\tfrac1{45}FF)rr\\
&\qquad+(\tfrac16F^{\prime\prime\prime}+\tfrac1{36}FF^{\prime})r^3+.\, .\, .\Bigr\},
\end{aligned}
\]
\[
\begin{aligned}
d\log(r\sin\zeta)={}&\tfrac1{12}(F+3f)rdr-(\tfrac1{20}F^{\prime\prime}-\tfrac1{45}FF)r^3dr\\
&-(\tfrac1{12}F^{\prime\prime\prime}-\tfrac1{36}FF^{\prime})r^4dr+.\, .\, .
\end{aligned}
\]
\indent Man hat nun [in dem geodätischen Dreieck $ABC$] für $\theta=0$:
\[
\zeta=180^{0}-B,\quad r=c,\quad f=\beta,\quad F=\alpha,\quad t=0
\]
\noindent [und für] $\theta=A$:
\[
\zeta=C,\quad r=b,\quad f=\gamma,\quad t=a.
\]
\begin{center}
\GaussFigure{o10-006}{
}
\end{center}
\noindent\hspace*{1.2em}[Ferner ist] allgemein
%
\SourceLeaf{411}%
\[
rr=cc+tt-2tc\cos B,\quad[rdr=(t-c\cos B)dt]
\]
\noindent [und]
\[
f=\beta+\frac{t(\gamma-\beta)}a;
\]
\noindent [folglich erhält man durch Integration der Formel für $d\log(r\sin\zeta)$ nach $t$ von $0$ bis $a$:]
\[
\begin{aligned}
\log\frac{b\sin C}{c\sin B}&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac14(\gamma-\beta)\int\frac{tt-tc\cos B}a\,dt\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac1{24}(\gamma-\beta)(2aa-3ac\cos B)\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac1{48}(\gamma-\beta)(aa+3bb-3cc)\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac1{48}\beta(-aa+3bb-3cc)\\
&\quad+\tfrac1{48}\gamma(aa+3bb-3cc).
\end{aligned}
\]
\begin{flushright}W. Z. B. W.\end{flushright}
\par\Needspace{9\baselineskip}\begin{center}\textbf{Bemerkungen.}\end{center}
\noindent\hspace*{1.2em}Die Notiz [II] findet sich in einem Handbuche und zwar kurz vor einer S. 444 abgedruckten, 1825. Dec. 4 datirten Aufzeichnung. Man wird daher annehmen dürfen, dass sie von \textsc{Gauss} bei der Abfassung der unter [I] abgedruckten Briefe an \textsc{Olbers} und \textsc{Schumacher} niedergeschrieben ist. Den Inhalt des ersten Abschnittes der Notiz [II] hat \textsc{Gauss} im Jahre 1841 in \textsc{Crelle}s Journal veröffentlicht; der Vollständigkeit wegen ist diese kleine, in den vierten Band der Werke nicht aufgenommene Abhandlung S. 451 bis 452 dieses Bandes ebenfalls abgedruckt worden.

In den \textit{Disquisitiones generales circa superficies curvas} § 28 sind die Winkelcorrectionen S. 402 folgendermassen angegeben:
\begin{center}\begin{tabular}{lr}
Inselsberg & $4\overset{\prime\prime}{,}95131$\\
Hohehagen & $4{,}95113$\\
Brocken & $4{,}95104$\\
Summe & $14{,}85348$
\end{tabular}\end{center}
\noindent\hspace*{1.2em}Die Figur auf S. 403 ist dem Texte hinzugefügt worden.
\begin{flushright}Stäckel.\end{flushright}
%
\clearpage
\SourceLeaf{412}
\begin{center}\large ZUR TRANSFORMATION DER FLÄCHEN.\end{center}
\noindent\hspace*{1.2em}Die Punkte einer an sich gegebenen Fläche, deren Form aber noch unbestimmt bleibt, werden durch $r$ und $\theta$ bestimmt, wo $r$ die Entfernung von einem gegebenen Punkt, gemessen in kürzester Linie, und $\theta$ den Winkel dieser kürzesten Linie mit einer constanten andern, gleichfalls durch jenen Punkt gehenden [kürzesten Linie] bedeutet. Jede Linie, für die $\theta$ constant ist, wird dann von jeder andern, für die $r$ constant ist, unter einem rechten Winkel geschnitten. Setzt man ein Element der letztern $=md\theta$, so ist $m$ bloss von der Natur der Fläche, aber nicht von ihrer Form abhängig, und also eine gegebene Function von $r$ und $\theta$.

Sobald man der Fläche eine bestimmte Form gegeben, findet folgendes statt für eine Linie, für die $\theta$ constant ist.

Es seien $x,y,z$ indefinite Coordinaten eines Punkts derselben, ferner
\[
\begin{array}{lll}
\displaystyle\frac{\partial x}{\partial r}=\xi,&\displaystyle\frac{\partial y}{\partial r}=\eta,&\displaystyle\frac{\partial z}{\partial r}=\zeta,\\[6pt]
\displaystyle\frac{\partial\xi}{\partial r}=pX,&\displaystyle\frac{\partial\eta}{\partial r}=pY,&\displaystyle\frac{\partial\zeta}{\partial r}=pZ,
\end{array}
\]
\noindent wo
\[
p=\BareRoot{\left(\frac{\partial\xi^2}{\partial r^2}+\frac{\partial\eta^2}{\partial r^2}+\frac{\partial\zeta^2}{\partial r^2}\right)},
\]
\noindent also $\dfrac1p$ Krümmungshalbmesser und
\[
XX+YY+ZZ=1.
\]
%
\SourceLeaf{413}%
\noindent Es bezeichnet dann $X,Y,Z$ die Richtung der Normale auf die Oberfläche und es ist ferner
\begin{equation}\tag{1}
\begin{aligned}
\frac{\partial x}{\partial\theta}&=m(\eta Z-\zeta Y),&\frac{\partial y}{\partial\theta}&=m(\zeta X-\xi Z),\\
\frac{\partial z}{\partial\theta}&=m(\xi Y-\eta X).
\end{aligned}
\end{equation}
\indent Man sieht hieraus, dass wenn man Einer Linie constanter $\theta$ eine bestimmte Lage im Raume angewiesen hat, die ganze Fläche eine bestimmte Lage bekommt.

Die Differentiation von (1) gibt:
\begin{equation}\tag{2}
\left\{\begin{aligned}
\frac{\partial\xi}{\partial\theta}&=\frac{\partial m}{\partial r}(\eta Z-\zeta Y)+m\left(\eta\frac{\partial Z}{\partial r}-\zeta\frac{\partial Y}{\partial r}\right)\\
\frac{\partial\eta}{\partial\theta}&=\frac{\partial m}{\partial r}(\zeta X-\xi Z)+m\left(\zeta\frac{\partial X}{\partial r}-\xi\frac{\partial Z}{\partial r}\right)\\
\frac{\partial\zeta}{\partial\theta}&=\frac{\partial m}{\partial r}(\xi Y-\eta X)+m\left(\xi\frac{\partial Y}{\partial r}-\eta\frac{\partial X}{\partial r}\right)\\
\xi.\frac{\partial m}{\partial r}&=\frac{Y\partial\zeta-Z\partial\eta}{\partial\theta}\\
\eta.\frac{\partial m}{\partial r}&=\frac{Z\partial\xi-X\partial\zeta}{\partial\theta}\\
\zeta.\frac{\partial m}{\partial r}&=\frac{X\partial\eta-Y\partial\xi}{\partial\theta}\\
\frac{\partial m}{\partial r}&=\BareRoot{\Biggl\{}\frac{\partial\xi^2+\partial\eta^2+\partial\zeta^2}{\partial\theta^2}\\
&\quad-\left(X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta}\right)^2\Biggr\}.
\end{aligned}\right.
\end{equation}
\indent Die abermalige Differentiation gibt, $\dfrac{\partial X}{\partial r}=X^{\prime}$, $\dfrac{\partial X^{\prime}}{\partial r}=X^{\prime\prime}$ etc. gesetzt:
\begin{equation}\tag{3}
\left\{\begin{aligned}
X.\frac{\partial p}{\partial\theta}+p.\frac{\partial X}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\eta Z-\zeta Y)\\
&\quad+2\frac{\partial m}{\partial r}(\eta Z^{\prime}-\zeta Y^{\prime})\\
&\quad+m(\eta Z^{\prime\prime}-\zeta Y^{\prime\prime})+mp(YZ^{\prime}-ZY^{\prime})\\
Y.\frac{\partial p}{\partial\theta}+p.\frac{\partial Y}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\zeta X-\xi Z)\\
&\quad+2\frac{\partial m}{\partial r}(\zeta X^{\prime}-\xi Z^{\prime})\\
&\quad+m(\zeta X^{\prime\prime}-\xi Z^{\prime\prime})+mp(ZX^{\prime}-XZ^{\prime})\\
Z.\frac{\partial p}{\partial\theta}+p.\frac{\partial Z}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\xi Y-\eta X)\\
&\quad+2\frac{\partial m}{\partial r}(\xi Y^{\prime}-\eta X^{\prime})\\
&\quad+m(\xi Y^{\prime\prime}-\eta X^{\prime\prime})+mp(XY^{\prime}-YX^{\prime}).
\end{aligned}\right.
\end{equation}
\indent Hieraus:
\[
\begin{aligned}
\xi.\frac{\partial X}{\partial\theta}+\eta.\frac{\partial Y}{\partial\theta}+\zeta.\frac{\partial Z}{\partial\theta}
&=m(\xi YZ^{\prime}+\eta ZX^{\prime}+\zeta XY^{\prime}\\
&\quad-\xi ZY^{\prime}-\eta XZ^{\prime}-\zeta YX^{\prime})
\end{aligned}
\]
\noindent [oder, da]
\[
\eta Z^{\prime}-\zeta Y^{\prime}=qX,\quad\zeta X^{\prime}-\xi Z^{\prime}=qY,\quad\xi Y^{\prime}-\eta X^{\prime}=qZ
\]
%
\SourceLeaf{414}%
\noindent [ist:]
\begin{equation}\tag{4}
\xi.\frac{\partial X}{\partial\theta}+\eta.\frac{\partial Y}{\partial\theta}+\zeta.\frac{\partial Z}{\partial\theta}=-mq
\end{equation}
\noindent [und]
\begin{equation}\tag{5}
\begin{aligned}
(YZ^{\prime}-ZY^{\prime})\frac{\partial X}{\partial\theta}+(ZX^{\prime}-XZ^{\prime})\frac{\partial Y}{\partial\theta}&\\
+(XY^{\prime}-YX^{\prime})\frac{\partial Z}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}.
\end{aligned}
\end{equation}
\indent Die Bedeutung der Gleichung (4) kann so versinnlicht werden. Es sind $dr$ und $md\theta$ zwei auf einander senkrechte Linearelemente auf der Fläche. Auf der Himmelskugel stellen $Q,Q^{\prime},Q^{\prime\prime}$ resp. die Normalen in $P,P^{\prime},P^{\prime\prime}$ vor. $QR^{\prime}$ stellt vor die Verticalebene durch $PP^{\prime}$, $QR^{\prime\prime}$ die Verticalebene durch $PP^{\prime\prime}$. Dann bedeutet:
\begin{center}
\GaussFigure{o10-007}{
}
\end{center}
\noindent\hspace*{1.2em}Gleichung (5), dass die Fläche
\[
2QQ^{\prime}Q^{\prime\prime}=\frac{\partial\partial m}{m\partial r^2}PP^{\prime}.PP^{\prime\prime}.
\]
\par\Needspace{9\baselineskip}\begin{center}\textbf{BEMERKUNG.}\end{center}
\noindent\hspace*{1.2em}Die vorstehende Notiz findet sich in einem Handbuche. Sie stammt vermuthlich aus dem Jahre 1825 und enthält Ergebnisse der Forschungen, die \textsc{Gauss} in den nachfolgend abgedruckten \textit{Neuen allgemeinen Untersuchungen über die krummen Flächen} ausführlich darzustellen begonnen hat.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\SourceLeaf{415}%
\begin{center}\large NEUE ALLGEMEINE UNTERSUCHUNGEN\\[4pt] ÜBER\\[4pt] DIE KRUMMEN FLÄCHEN.\\[7pt] [1825.]\end{center}
\noindent\hspace*{1.2em}Wenn gleich der Zweck dieses Werks eigentlich in der Ausführung neuer seinen Gegenstand betreffender Lehren besteht, so werden wir doch anfangs auch das schon Bekannte entwickeln, theils des Zusammenhanges und der Vollständigkeit wegen, theils weil die Art unserer Behandlung von der bisherigen verschieden ist. Wir werden sogar zuerst einiges die Curven in der Ebene betreffende aus denselben Gründen vorausschicken.

\begin{center}1.\end{center}
\noindent\hspace*{1.2em}Um die verschiedenen Richtungen von geraden Linien in Einer Ebene bequem unter einander vergleichen zu können, denke man sich in derselben Ebene um einen beliebigen Mittelpunkt einen Kreis mit dem Halbmesser $1$ beschrieben; die Lage des mit einer vorgegebenen Linie parallel gezogenen Radius dieses Kreises versinnlicht dann die Lage von jener, und die Neigung zweier geraden Linien gegen einander wird durch den Winkel der beiden repräsentirenden Radien, oder durch den Bogen zwischen ihren Endpunkten gemessen. Es versteht sich, dass, wo genaue Bestimmung nöthig ist, bei jeder
%
\SourceLeaf{416}%
geraden Linie zugleich angegeben werde, in welchem Sinn sie als beschrieben gedacht wird: ohne eine solche Unterscheidung würde die Richtung einer geraden Linie immer zweien einander entgegengesetzten Radien entsprechen.

\begin{center}2.\end{center}
\noindent\hspace*{1.2em}In dem Hülfskreise nimmt man einen beliebigen Radius als den ersten, oder seinen Endpunkt in der Peripherie als den Anfangspunkt an, und entschliesst sich über den Sinn, in welchem man von diesem aus die Bögen als positiv fortzählen will (ob von der Linken nach der Rechten oder umgekehrt); nach der entgegengesetzten Seite werden die Bögen also als negativ betrachtet. So wird also jede Richtung einer geraden Linie durch Grade etc. oder auch durch eine Zahl ausgedrückt, die dieselben in Theilen des Halbmessers angibt.

Solche Angaben, die um $360^{0}$ oder ein Vielfaches davon verschieden sind, beziehen sich also eigentlich auf gleiche Richtungen, und können, allgemein zu reden, als gleichgültig betrachtet werden; in solchen Fällen jedoch, wo die Entstehungsart einer veränderlichen Neigung mit in Betracht gezogen wird, kann es nöthig sein, dergleichen Angaben sorgfältig zu unterscheiden.

Hat man z. B. sich bestimmt, die Bögen von der Linken zur Rechten zu zählen, und entsprechen zweien geraden Linien $l,l^{\prime}$ die Richtungen $L,L^{\prime}$, so ist $L^{\prime}-L$ die Neigung jener geraden Linien, und man sieht leicht, dass, in so fern $L^{\prime}-L$ zwischen $-180^{0}$ und $+180^{0}$ fällt, der positive oder negative Werth zugleich anzeigt, dass vom Durchschnittspunkte aus $l^{\prime}$ rechts oder links von $l$ liegt; allgemein wird diess durch das Zeichen von $\sin(L^{\prime}-L)$ entschieden.

Es sei $aa^{\prime}$ ein Stück einer krummen Linie und es entsprechen den Tangenten in $a,a^{\prime}$ resp. die Richtungen $\alpha,\alpha^{\prime}$, durch welche Buchstaben nemlich die betreffenden Punkte des Hülfskreises, so wie deren Bogenentfernungen vom Anfangspunkte durch $A,A^{\prime}$ bezeichnet werden sollen. Die Grösse des Kreisbogens $\alpha\alpha^{\prime}$ oder $A^{\prime}-A$ heisst die \textls[100]{Amplitudo} von $aa^{\prime}$.

Die Vergleichung der Amplitudo des Bogens $aa^{\prime}$ mit seiner Länge wird uns den Begriff von Krümmung geben. Es sei $l$ indefinite ein Punkt des Bo%
%
\SourceLeaf{417}%
gens $aa^{\prime}$ und in Beziehung auf denselben seien $\lambda,\Lambda$ dasselbe, was $\alpha,A$ und $\alpha^{\prime},A^{\prime}$ in Beziehung auf $a$ und $a^{\prime}$ sind. Ist nun $\alpha\lambda$ oder $\Lambda-A$ dem Stück des Bogens $al$ proportional, so werden wir sagen, dass $aa^{\prime}$ in seiner ganzen Länge gleichförmig gekrümmt sei und
\[
\frac{\Lambda-A}{al}
\]
das Krümmungsmass oder schlechtweg die Krümmung nennen; man sieht leicht, dass diess nur dann eintrifft, wenn $aa^{\prime}$ wirklich ein Kreisbogen ist, und dass dann nach unserer Definition seine Krümmung $=\pm\dfrac1r$ sein wird, wenn $r$ den Halbmesser bedeutet. In so fern man immer $r$ als positiv ansieht, wird das obere oder untere Zeichen gelten, je nachdem das Centrum rechts oder links vom Bogen $aa^{\prime}$ liegt ($a$ als Anfangs-, $a^{\prime}$ als Endpunkt betrachtet, und die Richtungen im Hülfskreise von der Linken zur Rechten gezählt); die Veränderung Einer dieser Bedingungen ändert das Zeichen, die Veränderung von zweien stellt es wieder her.

Ist hingegen $\Lambda-A$ dem $al$ nicht proportional, so nennen wir den Bogen ungleichförmig gekrümmt und der Quotient
\[
\frac{\Lambda-A}{al}
\]
kann dann seine mittlere Krümmung heissen. Krümmung geradezu hingegen setzt immer die Bestimmung der Stelle voraus und wird durch die mittlere Krümmung eines Elements an dieser Stelle erklärt, ist also
\[
=\frac{d\Lambda}{dal}.
\]
Man sieht also, dass Bogen, Amplitudo und Krümmung in einem solchen Verhältniss zu einander stehen, wie Zeit, Bewegung und Geschwindigkeit, oder Volumen, Masse und Dichtigkeit. Das Reciprokum der Krümmung, nemlich
\[
\frac{dal}{d\Lambda}
\]
heisst der Krümmungshalbmesser an der Stelle $l$, und nach obigen Voraussetzungen heisst die Curve an dieser Stelle concav nach der Rechten, convex nach der Linken, wenn der Werth der Krümmung oder des Krümmungshalbmessers positiv ausfällt; bei einem negativen verhält es sich umgekehrt.
%
\par\SourceLeaf{418}%
\begin{center}3.\end{center}
\noindent\hspace*{1.2em}Wenn wir die Lage der Punkte in der Ebene auf zwei auf einander senkrechte Coordinatenaxen beziehen, denen die Richtungen $0$ und $90^{0}$ entsprechen, so dass die erste Coordinate den nach der Richtung der ersten Axe gemessenen Abstand von der zweiten Axe, die zweite Coordinate hingegen den nach der Richtung der zweiten Axe gemessenen Abstand von der ersten Axe vorstellen; wenn ferner $x,y$ unbestimmt die Coordinaten eines Punktes der krummen Linie, $s$ deren Länge von einem beliebigen Anfangspunkte an bis zu diesem gezählt, $\varphi$ die Richtung der Tangente an demselben, $r$ den Krümmungshalbmesser ausdrücken, so wird
\[
\begin{aligned}
dx&=\cos\varphi.ds\\
dy&=\sin\varphi.ds\\
r&=\frac{ds}{d\varphi}.
\end{aligned}
\]

Wird die Natur der krummen Linie durch die Gleichung $V=0$ vorgestellt, wo $V$ eine Function von $x$ und $y$ ist, und setzt man
\[
dV=pdx+qdy,
\]
so wird in der krummen Linie
\[
pdx+qdy=0
\]
sein; also
\[
p\cos\varphi+q\sin\varphi=0,
\]
woraus also
\[
\operatorname{tang}\varphi=-\frac pq.
\]
Es ist ferner
\[
\cos\varphi.dp+\sin\varphi.dq-(p\sin\varphi-q\cos\varphi)d\varphi=0.
\]
Setzt man also nach einem bekannten Lehrsatz
\[
\begin{aligned}
dp&=Pdx+Qdy\\
dq&=Qdx+Rdy,
\end{aligned}
\]
%
\SourceLeaf{419}%
\noindent so wird
\[
(P\cos\varphi^2+2Q\cos\varphi\sin\varphi+R\sin\varphi^2)ds=(p\sin\varphi-q\cos\varphi)d\varphi,
\]
also
\[
\frac1r=\frac{P\cos\varphi^2+2Q\cos\varphi\sin\varphi+R\sin\varphi^2}{p\sin\varphi-q\cos\varphi}
\]
oder, da
\[
\cos\varphi=\frac{\mp q}{\BareRoot{(pp+qq)}},\qquad\sin\varphi=\frac{\pm p}{\BareRoot{(pp+qq)}}:
\]
\[
\pm\frac1r=\frac{Pqq-2Qpq+Rpp}{(pp+qq)^{\frac32}}.
\]

\begin{center}4.\end{center}
\noindent\hspace*{1.2em}Das zweideutige Zeichen in der letzten Formel könnte anfangs auffallen, findet sich jedoch bei näherer Betrachtung ganz in der Ordnung. In der That, da dieser Ausdruck bloss von den partiellen Differentialien von $V$ abhängt und die Function $V$ an sich bloss die Natur der krummen Linie darstellt, ohne zugleich den Sinn anzugeben, in welchem sie als beschrieben gedacht wird, so muss die Frage, ob die Curve nach der rechten oder linken Seite convex ist, so lange unentschieden bleiben, bis dieser Sinn anders woher bestimmt ist. Eben so verhält es sich mit der Bestimmung von $\varphi$ durch seine Tangente, wobei für sich eine Unbestimmtheit von $180^{0}$ zurückbleibt. Die Angabe, in welchem Sinn die Curve beschrieben wird, kann auf verschiedene Arten gemacht werden.

I. Durch das Zeichen der Veränderung von $x$. Ist $x$ im Zunehmen, so muss $\cos\varphi$ positiv sein; die obern Zeichen gelten daher, wenn $q$ einen negativen, die untern, wenn $q$ einen positiven Werth hat; beim Abnehmen von $x$ ist es umgekehrt.

II. Durch das Zeichen der Veränderung von $y$. Ist $y$ im Zunehmen, so schreibt ein positiver Werth von $p$ die obern, ein negativer die untern vor; umgekehrt bei abnehmendem $y$.

III. Durch das Zeichen des Werths, welchen die Function $V$ erhält, wenn man die Curve verlässt. Es seien die Variationen von $x,y$, wenn man die Curve senkrecht auf die Tangente nach der Rechten, also in der Richtung $\varphi+90^{0}$, verlässt, $\delta x,\delta y$, und die Grösse dieser Normale $=\delta\varrho$; man hat dann
%
\SourceLeaf{420}%
offenbar
\[
\begin{aligned}
\delta x&=\delta\varrho.\cos(\varphi+90^{0})\\
\delta y&=\delta\varrho.\sin(\varphi+90^{0})
\end{aligned}
\]
oder
\[
\begin{aligned}
\delta x&=-\delta\varrho.\sin\varphi\\
\delta y&=+\delta\varrho.\cos\varphi.
\end{aligned}
\]
Da nun, wenn $\delta\varrho$ unendlich klein ist,
\[
\begin{aligned}
\delta V&=p\delta x+q\delta y\\
&=(-p\sin\varphi+q\cos\varphi)\delta\varrho\\
&=\mp\delta\varrho\BareRoot{(pp+qq)}
\end{aligned}
\]
und $V$ in der Curve selbst $=0$, werden die obern Zeichen gelten, wenn $V$ beim Durchgange durch die Curve von der Linken zur Rechten aus dem positiven ins negative übergeht und umgekehrt; verbindet man diess mit dem, was am Ende des 2. Art. gesagt ist, so folgt, dass die Curve immer nach der Seite convex ist, nach welcher $V$ das Zeichen erhält, welches
\[
Pqq-2Qpq+Rpp
\]
hat.

Ist z. B. die Curve ein Kreis und setzt man
\[
V=xx+yy-aa,
\]
so wird
\[
\begin{gathered}
p=2x,\qquad q=2y,\\
P=2,\qquad Q=0,\qquad R=2,\\
Pqq-2Qpq+Rpp=8yy+8xx=8aa,\\
(pp+qq)^{\frac32}=8a^3,\\
r=\pm a
\end{gathered}
\]
und die Curve nach der Seite convex, wo
\[
xx+yy>aa,
\]
wie gehörig.
%
\par\SourceLeaf{421}%
\noindent\hspace*{1.2em}Die Seite, nach welcher die Curve convex, oder die Zeichen in obigen Formeln werden also beim Fortgehen in der Curve so lange immer ungeändert bleiben als
\[
\frac{\delta V}{\delta\varrho}
\]
sein Zeichen nicht ändert. In so fern $V$ eine stetige Function ist, kann eine solche Änderung des Zeichens nur nach einem Durchgang durch den Werth $0$ erfolgen; dieser aber setzt nothwendig voraus, dass zugleich $p$ und $q=0$ werden. An einer solchen Stelle wird der Krümmungshalbmesser unendlich gross, oder die Krümmung verschwindet und in so fern dann, allgemein zu reden, hier
\[
-p\sin\varphi+q\cos\varphi
\]
sein Zeichen ändern wird, findet hier ein Wendungspunkt statt.

\begin{center}5.\end{center}
\noindent\hspace*{1.2em}Der Fall, wo die Natur der Curve dadurch ausgedrückt wird, dass $y$ einer gegebenen Function von $x$ gleich gesetzt wird, nemlich $y=X$, ist in dem vorigen enthalten, wenn man
\[
V=X-y
\]
setzt. Macht man
\[
dX=X^{\prime}dx,\qquad dX^{\prime}=X^{\prime\prime}dx,
\]
so wird
\[
\begin{gathered}
p=X^{\prime},\qquad q=-1,\\
P=X^{\prime\prime},\qquad Q=0,\qquad R=0,
\end{gathered}
\]
also
\[
\pm\frac1r=\frac{X^{\prime\prime}}{(1+X^{\prime}X^{\prime})^{\frac32}}.
\]
Da hier $q$ negativ ist, so gilt für wachsende $x$ das obere Zeichen. Man kann sich also hier kurz so ausdrücken, dass bei einem positiven $X^{\prime\prime}$ die Curve nach derselben Seite ihre Concavität hat, nach welcher die Axe der $y$ gegen die Axe der $x$ liegt; während bei negativem $X^{\prime\prime}$ die Curve nach dieser Seite zu convex ist.
%
\SourceLeaf{422}%
\begin{center}6.\end{center}
\noindent\hspace*{1.2em}Wenn man $x$ und $y$ als Functionen von $s$ betrachtet, so fallen die Formeln noch zierlicher aus. Man setze
\[
\begin{aligned}
\frac{dx}{ds}&=x^{\prime},&\qquad \frac{dx^{\prime}}{ds}&=x^{\prime\prime},\\
\frac{dy}{ds}&=y^{\prime},&\frac{dy^{\prime}}{ds}&=y^{\prime\prime}.
\end{aligned}
\]
Es ist dann
\[
\begin{aligned}
x^{\prime}&=\cos\varphi,&\qquad y^{\prime}&=\sin\varphi,\\
x^{\prime\prime}&=-\frac{\sin\varphi}{r},&y^{\prime\prime}&=\frac{\cos\varphi}{r},
\end{aligned}
\]
oder
\[
y^{\prime}=-rx^{\prime\prime},\qquad x^{\prime}=ry^{\prime\prime}
\]
oder auch
\[
1=r(x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}),
\]
so dass
\[
x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}
\]
die Krümmung und
\[
\frac{1}{x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}}
\]
den Krümmungshalbmesser vorstellt.

\begin{center}7.\end{center}
\noindent\hspace*{1.2em}Wir schreiten jetzt zur Betrachtung der krummen Flächen fort. Zur Versinnlichung der Richtungen von geraden Linien im Raume nach seinen drei Dimensionen betrachtet denken wir uns um einen beliebigen Mittelpunkt eine Kugelfläche mit dem Halbmesser $1$ beschrieben; ein Punkt derselben repräsentirt demnach die Richtung aller mit dem Radius, an dessen Endpunkt er liegt, parallelen geraden Linien. So wie die Lagen aller Punkte im Raume durch die senkrechten Abstände $x,y,z$ von dreien auf einander senkrechten Ebenen bestimmt werden, so soll die Richtung der drei Hauptaxen, welche auf diese Hauptebenen senkrecht sind, auf der Oberfläche der Hülfskugel
%
\SourceLeaf{423}%
durch die $3$ Punkte $(1),(2),(3)$ bezeichnet werden, die also je $90^{0}$ von einander entfernt sind, und zugleich den Sinn bezeichnen sollen, in welchem die Coordinaten als wachsend betrachtet werden. Wir stellen hier einige bekannte Sätze, von denen beständig Gebrauch gemacht werden wird, zusammen.

1) Der Winkel zweier sich schneidenden geraden Linien wird durch den Bogen [des grössten Kreises] zwischen den Punkten gemessen, die auf der Kugelfläche ihre Richtung vorstellen.

2) Die Lage einer jeden Ebene kann auf der Kugelfläche durch den grössten Kreis vorgestellt werden, in welchem jene von einer mit ersterer Ebene parallel durch den Mittelpunkt der Kugel gelegten Ebene geschnitten wird.

3) Der Winkel zweier Ebenen ist gleich dem Winkel der grössten Kreise, die die Lage von jenen repräsentiren, und wird also auch durch den Winkel zwischen den Polen der grössten Kreise gemessen.

4) Sind $x,y,z$; $x^{\prime},y^{\prime},z^{\prime}$ die Coordinaten zweier Punkte, $r$ ihre Entfernung von einander und $L$ der Punkt der Kugelfläche, der die Richtung der geraden Linie vom ersten zum zweiten vorstellt, so ist
\[
\begin{aligned}
x^{\prime}&=x+r\cos(1)L\\
y^{\prime}&=y+r\cos(2)L\\
z^{\prime}&=z+r\cos(3)L.
\end{aligned}
\]
\par\noindent\hspace*{1.2em}5) Es folgt hieraus leicht, dass allemal
\[
\cos(1)L^{2}+\cos(2)L^{2}+\cos(3)L^{2}=1
\]
[und] auch, wenn $L^{\prime}$ irgend ein anderer Punkt der Kugelfläche ist,
\[
\cos(1)L.\cos(1)L^{\prime}+\cos(2)L.\cos(2)L^{\prime}+\cos(3)L.\cos(3)L^{\prime}=\cos LL^{\prime}.
\]

Wir fügen noch ein anderes Theorem bei, welches unseres Wissens sonst nirgends vorkommt und öfters mit Nutzen gebraucht werden kann.

Es seien $L,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ vier Punkte der Kugelfläche, und $A$ der Winkel, welchen $LL^{\prime\prime\prime}$, $L^{\prime}L^{\prime\prime}$ an ihrem Durchschnittspunkte bilden. [Dann hat man]
\[
\cos LL^{\prime}.\cos L^{\prime\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime}.\cos L^{\prime}L^{\prime\prime\prime}=\sin LL^{\prime\prime\prime}.\sin L^{\prime}L^{\prime\prime}.\cos A.
\]
%
\par\SourceLeaf{424}%
\noindent\hspace*{1.2em}Der Beweis ist leicht so zu führen. Es sei
\[
AL=t,\quad AL^{\prime}=t^{\prime},\quad AL^{\prime\prime}=t^{\prime\prime},\quad AL^{\prime\prime\prime}=t^{\prime\prime\prime};
\]
man hat dann
\[
\begin{aligned}
\cos LL^{\prime}&=\cos t\cos t^{\prime}+\sin t\sin t^{\prime}\cos A\\
\cos L^{\prime\prime}L^{\prime\prime\prime}&=\cos t^{\prime\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime\prime}\sin t^{\prime\prime\prime}\cos A\\
\cos LL^{\prime\prime}&=\cos t\cos t^{\prime\prime}+\sin t\sin t^{\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime\prime}\cos A.
\end{aligned}
\]
Also
\[
\begin{aligned}
&\cos LL^{\prime}\cos L^{\prime\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime}\cos L^{\prime}L^{\prime\prime\prime}\\
&=\cos A\{\cos t\cos t^{\prime}\sin t^{\prime\prime}\sin t^{\prime\prime\prime}+\cos t^{\prime\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime}\\
&\qquad\qquad-\cos t\cos t^{\prime\prime}\sin t^{\prime}\sin t^{\prime\prime\prime}-\cos t^{\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime\prime}\}\\
&=\cos A(\cos t\sin t^{\prime\prime\prime}-\cos t^{\prime\prime\prime}\sin t)(\cos t^{\prime}\sin t^{\prime\prime}-\cos t^{\prime\prime}\sin t^{\prime})\\
&=\cos A\sin(t^{\prime\prime\prime}-t)\sin(t^{\prime\prime}-t^{\prime})\\
&=\cos A\sin LL^{\prime\prime\prime}.\sin L^{\prime}L^{\prime\prime}.
\end{aligned}
\]

Da jeder der beiden grössten Kreise von $A$ aus in zwei entgegengesetzten Richtungen ausläuft, so bilden sich daselbst zwei einander zu $180^{0}$ ergänzende Winkel; man sieht aber aus unserer Analyse, dass man diejenigen Schenkel wählen muss, die in dem Sinn von $L$ nach $L^{\prime\prime\prime}$ und von $L^{\prime}$ nach $L^{\prime\prime}$ laufen.

Statt des Winkels $A$ kann man auch die Distanz des Pols des grössten Kreises $LL^{\prime\prime\prime}$ vom Pol des grössten Kreises $L^{\prime}L^{\prime\prime}$ nehmen; da jedoch jeder grösste Kreis zwei Pole hat, so sieht man, dass man diejenigen verbinden muss, um welche resp. die grössten Kreise von $L$ nach $L^{\prime\prime\prime}$ und von $L^{\prime}$ nach $L^{\prime\prime}$ in einerlei Sinn laufen.

Die Ausführung des speciellen Falls, wo von den Bögen $LL^{\prime\prime\prime}$, $L^{\prime}L^{\prime\prime}$ einer oder beide $90^{0}$ gross sind, überlassen wir dem Leser.

6) Noch ein nützlicher Satz ergibt sich aus folgender Analyse. Es seien $L,L^{\prime},L^{\prime\prime}$ drei Punkte auf der Kugelfläche und
\[
\begin{aligned}
\cos L(1)&=x,&\quad\cos L(2)&=y,&\quad\cos L(3)&=z,\\
\cos L^{\prime}(1)&=x^{\prime},&\cos L^{\prime}(2)&=y^{\prime},&\cos L^{\prime}(3)&=z^{\prime},\\
\cos L^{\prime\prime}(1)&=x^{\prime\prime},&\cos L^{\prime\prime}(2)&=y^{\prime\prime},&\cos L^{\prime\prime}(3)&=z^{\prime\prime}.
\end{aligned}
\]
%
\par\SourceLeaf{425}%
\noindent\hspace*{1.2em}Wir nehmen an, dass die Punkte so geordnet sind, dass sie in demselben Sinn um das von ihnen eingeschlossene Dreieck laufen, wie die Punkte $(1),(2),(3)$; es sei ferner $\lambda$ derjenige Pol des grössten Kreises $L^{\prime}L^{\prime\prime}$, welcher auf derselben Seite liegt wie $L$. Man hat dann aus unserm vorigen Lemma
\[
\begin{aligned}
y^{\prime}z^{\prime\prime}-z^{\prime}y^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(1)\\
z^{\prime}x^{\prime\prime}-x^{\prime}z^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(2)\\
x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(3).
\end{aligned}
\]
Multiplicirt man also diese Gleichungen mit $x,y,z$ und addirt die Producte, so wird
\[
xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z=\sin L^{\prime}L^{\prime\prime}.\cos\lambda L,
\]
wofür man nach den bekannten Lehren der sphärischen Trigonometrie auch
\[
\begin{aligned}
&\sin L^{\prime}L^{\prime\prime}.\sin LL^{\prime\prime}.\sin L^{\prime}\\
&=\sin L^{\prime}L^{\prime\prime}.\sin LL^{\prime}.\sin L^{\prime\prime}\\
&=\sin L^{\prime}L^{\prime\prime}.\sin L^{\prime}L^{\prime\prime}.\sin L
\end{aligned}
\]
schreiben kann, wenn $L,L^{\prime},L^{\prime\prime}$ die drei Winkel des sphärischen Dreiecks $LL^{\prime}L^{\prime\prime}$ bedeuten. Man überzeugt sich zugleich leicht, dass diese Grösse der sechste Theil der Pyramide ist, die zwischen dem Centrum der Kugel und den Punkten $L,L^{\prime},L^{\prime\prime}$ gebildet wird (und zwar \textls[100]{positiv}, wenn etc.).

\begin{center}8.\end{center}
\noindent\hspace*{1.2em}Die Natur einer krummen Fläche wird durch eine Gleichung zwischen den Coordinaten ihrer Punkte dargestellt, die wir durch
\[
f(x,y,z)=0
\]
vorstellen; es sei das vollständige Differential von $f(x,y,z)$
\[
=Pdx+Qdy+Rdz,
\]
wo $P,Q,R$ Functionen von $x,y,z$ sein werden. Wir werden immer an der Fläche zwei Seiten unterscheiden, wovon wir die eine die obere, die andere die untere nennen wollen; allgemein zu reden wird beim Durchgang durch
%
\SourceLeaf{426}%
die Fläche der Werth von $V$ sein Zeichen ändern, so dass, so lange die Stetigkeit nicht unterbrochen wird, auf der einen Seite die positiven, auf der andern die negativen [Werthe] stattfinden.

Die Richtung der Normale auf die Fläche nach derjenigen Seite zu, die wir als obere betrachten, werde auf der Hülfskugel durch den Punkt $L$ bezeichnet und es sei
\[
\cos L(1)=X,\qquad\cos L(2)=Y,\qquad\cos L(3)=Z.
\]
Es sei ferner $ds$ eine unendlich kleine Linie auf der Fläche, und indem deren Richtung auf der Hülfskugel durch den Punkt $\lambda$ bezeichnet wird, sei
\[
\cos\lambda(1)=\xi,\qquad\cos\lambda(2)=\eta,\qquad\cos\lambda(3)=\zeta.
\]
Wir haben dann
\[
dx=\xi ds,\qquad dy=\eta ds,\qquad dz=\zeta ds,
\]
also
\[
P\xi+Q\eta+R\zeta=0
\]
und, da $\lambda L=90^{0}$ sein muss, auch
\[
X\xi+Y\eta+Z\zeta=0.
\]
Da $P,Q,R,X,Y,Z$ bloss von der Stelle der Fläche abhängen, von wo man das Element ausgehen lässt, und diese Gleichungen für jede Richtung des Elements in der Fläche richtig sind, so sieht man leicht, dass $P,Q,R$ den $X,Y,Z$ proportional sein müssen, also
\[
P=X\mu,\qquad Q=Y\mu,\qquad R=Z\mu,
\]
also, da
\[
XX+YY+ZZ=1
\]
wird:
\[
\mu=PX+QY+RZ
\]
und
\[
\mu\mu=PP+QQ+RR
\]
oder
\[
\mu=\pm\BareRoot{(PP+QQ+RR)}.
\]

Entfernt man sich von der Fläche in der Richtung nach der Normale um
%
\SourceLeaf{427}%
das Element $\delta\varrho$, so wird:
\[
\delta x=X\delta\varrho,\qquad\delta y=Y\delta\varrho,\qquad\delta z=Z\delta\varrho
\]
und
\[
\delta V=P\delta x+Q\delta y+R\delta z=\mu\delta\varrho.
\]
Man sieht also, wie das Zeichen von $\mu$ von der Zeichenänderung des Werthes von $V$ beim Durchgang von der untern auf die obere Seite abhängt.

\begin{center}9.\end{center}
\noindent\hspace*{1.2em}Man schneide die krumme Fläche mit einer Ebene in dem Punkte, auf den sich unsere Bezeichnungen beziehen; es entsteht so eine plane krumme Linie, von welcher $ds\mathord{\hbox{
\GaussFigure{o10-009}{\begin{tikzpicture}[x=.1pt,y=-.1pt,baseline=-7pt]
\path[use as bounding box] (0,0) rectangle (17,101);
\path[fill=black] (14,69) -- (12,69) -- (12,70) -- (9,72) -- (9,74) -- (3,80) -- (2,82) -- (2,85) -- (0,87) -- (0,88) -- (2,90) -- (2,96) -- (3,97) -- (3,99) -- (5,100) -- (11,100) -- (14,97) -- (14,88) -- (13,87) -- (13,84) -- (14,83) -- (14,78) -- (16,76) -- (16,75) -- (14,73) -- cycle (6,3) -- (5,4) -- (5,12) -- (6,14) -- (9,14) -- (14,9) -- (14,6) -- (11,3) -- cycle;
\end{tikzpicture}}
}}$ ein Element sei, in Beziehung auf welches wir die obigen Bezeichnungen beibehalten. Als obere Seite der Ebene betrachten wir die, auf welcher die Normale auf die krumme Fläche liegt; auf die Ebene errichten wir eine Normale, deren Richtung durch den Punkt $\mathfrak{L}$ der Hülfskugel bezeichnet werde. Beim Fortschreiten in der krummen Linie werden also $\lambda$ und $L$ ihre Stelle verändern, während $\mathfrak{L}$ constant bleibt und immer $\lambda L$ und $\lambda\mathfrak{L}=90^{0}$ sind; $\lambda$ beschreibt daher den grössten Kreis, dessen einer Pol $\mathfrak{L}$ ist. Das Element dieses grössten Kreises wird
\[
=\frac{ds}{r}
\]
sein, wenn $r$ den Krümmungshalbmesser der Curve bedeutet; und wird wiederum die Richtung eben dieses Elements auf der Hülfskugel mit $\lambda^{\prime}$ bezeichnet, so wird offenbar $\lambda^{\prime}$ in eben dem grössten Kreise liegen, und sowohl von $\lambda$ als von $\mathfrak{L}$ um $90^{0}$ abstehen. Setzt man nun noch
\[
\cos\lambda^{\prime}(1)=\xi^{\prime},\qquad\cos\lambda^{\prime}(2)=\eta^{\prime},\qquad\cos\lambda^{\prime}(3)=\zeta^{\prime},
\]
so wird
\[
d\xi=\xi^{\prime}\frac{ds}{r},\qquad d\eta=\eta^{\prime}\frac{ds}{r},\qquad d\zeta=\zeta^{\prime}\frac{ds}{r}
\]
sein, da in der That $\xi,\eta,\zeta$ nichts anderes sind, als die Coordinaten des Punktes $\lambda$ gegen den Mittelpunkt der Kugel.
%
\par\SourceLeaf{428}%
\noindent\hspace*{1.2em}Da durch Elimination aus der Gleichung $f(x,y,z)=0$ die eine Coordinate $z$ in der Form einer Function von $x$ und $y$ dargestellt werden kann, so wollen wir grösserer Einfachheit wegen annehmen, dass diess geschehen und
\[
z=F(x,y)
\]
gefunden sei; man kann dann gleich als Gleichung der Fläche
\[
z-F(x,y)=0
\]
setzen oder
\[
f(x,y,z)=z-F(x,y).
\]

Es wird sonach, wenn wir
\[
dF(x,y)=tdx+udy
\]
setzen,
\[
P=-t,\qquad Q=-u,\qquad R=1,
\]
wo $t,u$ bloss Functionen von $x$ und $y$ sind. Wir setzen noch ferner
\[
dt=Tdx+Udy,\qquad du=Udx+Vdy.
\]

Es ist demnach auf der ganzen Fläche
\[
dz=tdx+udy
\]
und also in der Curve
\[
\zeta=t\xi+u\eta.
\]
Die Differentiation gibt demnach durch Substitution obiger Werthe für $d\xi,d\eta,d\zeta$:
\[
\begin{aligned}
(\zeta^{\prime}-t\xi^{\prime}-u\eta^{\prime})\frac{ds}{r}&=\xi dt+\eta du\\
&=(\xi\xi T+2\xi\eta U+\eta\eta V)ds
\end{aligned}
\]
oder
\[
\begin{aligned}
\frac1r&=\frac{\xi\xi T+2\xi\eta U+\eta\eta V}{-\xi^{\prime}t-\eta^{\prime}u+\zeta^{\prime}}\\
&=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}}\\
&=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{\cos L\lambda^{\prime}}.
\end{aligned}
\]
%
\SourceLeaf{429}%
\begin{center}10.\end{center}
\noindent\hspace*{1.2em}Ehe wir den eben gefundenen Ausdruck weiter umformen, wollen wir über denselben einige Bemerkungen machen.

Eine Normale auf die Curve in ihrer Ebene entspricht zweien Richtungen auf der Kugelfläche, je nachdem man jene auf die eine oder auf die andere Seite der Curve zieht; die eine Richtung, nach welcher die Curve \textls[100]{concav} ist, wird durch $\lambda^{\prime}$ bezeichnet, die andere durch den gegenüberliegenden Punkt der Kugelfläche. Diese beiden Punkte, eben so wie $L$ und $\mathfrak{L}$, sind von $\lambda$ um $90^{0}$ entfernt und liegen also in einem grössten Kreise; und da auch $\mathfrak{L}$ von $\lambda$ um $90^{0}$ entfernt ist, so wird $\mathfrak{L}L=90^{0}-L\lambda^{\prime}$ oder $=L\lambda^{\prime}-90^{0}$ sein, und daher
\[
\cos L\lambda^{\prime}=\pm\sin\mathfrak{L}L,
\]
wo $\sin\mathfrak{L}L$ nothwendig positiv ist. Da in unserer Analyse $r$ als positiv betrachtet ist, so wird das Zeichen von $\cos L\lambda^{\prime}$ dem von
\[
Z(\xi\xi T+2\xi\eta U+\eta\eta V)
\]
gleich sein, und also ein positiver Werth von letzterer Grösse anzeigen, dass $L\lambda^{\prime}$ unter $90^{0}$ ist, oder dass die Curve nach der Seite concav ist, wo die Projection auf die Ebene der Normale auf die krumme Fläche liegt, ein negativer Werth hingegen, dass die Curve nach dieser Seite convex ist. Wir können daher auch allgemein
\[
\frac1r=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{\sin\mathfrak{L}L}
\]
setzen, wenn wir den Krümmungshalbmesser im ersten Fall als positiv, im andern als negativ betrachten wollen. $\mathfrak{L}L$ ist nunmehro der Winkel, welchen unsere schneidende Ebene mit der die krumme Fläche berührenden Ebene macht, und man sieht, dass in verschiedenen schneidenden Ebenen, die durch denselben Punkt und dieselbe Tangente gelegt sind, die Krümmungshalbmesser dem Sinus der Neigung proportional sind. Wegen dieser einfachen Beziehung wollen wir uns hinfort auf den Fall einschränken, wo dieser Winkel ein rechter ist und also die schneidende Ebene durch die Normale auf die krumme
%
\SourceLeaf{430}%
Fläche selbst gelegt wird. Für den Krümmungshalbmesser haben wir also die einfache Formel
\[
\frac1r=Z(\xi\xi T+2\xi\eta U+\eta\eta V).
\]

\begin{center}11.\end{center}
\noindent\hspace*{1.2em}Da sich durch diese Normale unendlich viele Ebenen legen lassen, so können hiernach unendlich viele verschiedene Werthe des Krümmungshalbmessers stattfinden. In dieser Beziehung sind $T,U,V,Z$ als constant, $\xi,\eta,\zeta$ als veränderlich zu betrachten. Um die letztern von Einer veränderlichen Grösse abhängig zu machen, nehme man in dem grössten Kreise, dessen Pol $L$ ist, zwei feste um $90^{0}$ von einander entfernte Punkte an, die $M,M^{\prime}$ heissen mögen. Es seien ihre Coordinaten gegen den Mittelpunkt der Kugel $\alpha,\beta,\gamma$; $\alpha^{\prime},\beta^{\prime},\gamma^{\prime}$. Man hat dann
\[
\cos\lambda(1)=\cos\lambda M.\cos M(1)+\cos\lambda M^{\prime}.\cos M^{\prime}(1)+\cos\lambda L.\cos L(1).
\]
Setzt man nun
\[
\lambda M=\varphi,
\]
so ist
\[
\cos\lambda M^{\prime}=\sin\varphi
\]
und die Formel wird
\[
\xi=\alpha\cos\varphi+\alpha^{\prime}\sin\varphi
\]
und eben so
\[
\begin{aligned}
\eta&=\beta\cos\varphi+\beta^{\prime}\sin\varphi\\
\zeta&=\gamma\cos\varphi+\gamma^{\prime}\sin\varphi.
\end{aligned}
\]

Also, wenn man
\[
\begin{aligned}
A&=(\alpha\alpha T+2\alpha\beta U+\beta\beta V)Z\\
B&=(\alpha\alpha^{\prime}T+(\alpha\beta^{\prime}+\alpha\beta^{\prime})U+\beta\beta^{\prime}V)Z\\
C&=(\alpha^{\prime}\alpha^{\prime}T+2\alpha^{\prime}\beta^{\prime}U+\beta^{\prime}\beta^{\prime}V)Z
\end{aligned}
\]
setzt:
%
\SourceLeaf{431}%
\[
\begin{aligned}
\frac1r&=A\cos\varphi^{2}+2B\cos\varphi\sin\varphi+C\sin\varphi^{2}\\
&=\frac{A+C}{2}+\frac{A-C}{2}\cos2\varphi+B\sin2\varphi.
\end{aligned}
\]
Macht man
\[
\begin{aligned}
\frac{A-C}{2}&=E\cos2\theta\\
B&=E\sin2\theta,
\end{aligned}
\]
wo man annehmen kann, dass $E$ dasselbe Zeichen wie $\frac{A-C}{2}$ hat, so wird
\[
\frac1r=\tfrac12(A+C)+E\cos2(\varphi-\theta).
\]
Offenbar bedeutet $\varphi$ den Winkel zwischen der schneidenden Ebene und einer andern durch die Normale und diejenige Tangente gehenden, der die Richtung $M$ entspricht. Offenbar hat also $\frac1r$ seinen grössten (absoluten) oder $r$ seinen kleinsten Werth, wenn $\varphi=\theta$, und $\frac1r$ den kleinsten, wenn $\varphi=\theta+90^{0}$ wird; die grösste und kleinste Krümmung finden also in zweien einander unter rechten Winkeln schneidenden Ebenen statt. Diese äussersten Werthe für $\frac1r$ sind folglich
\[
\tfrac12(A+C)\pm\BareRoot{\left\{\left(\frac{A-C}{2}\right)^{2}+BB\right\}},
\]
ihre Summe $=A+C$ und ihr Product $=AC-BB$ oder das Product der beiden äussersten Krümmungshalbmesser
\[
=\frac{1}{AC-BB}.
\]
Dieses Product, welches von grosser Wichtigkeit ist, verdient genauer entwickelt zu werden. Wir finden nemlich aus obigen Formeln
\[
AC-BB=(\alpha\beta^{\prime}-\beta\alpha^{\prime})^{2}(TV-UU)ZZ.
\]
Nach der dritten Formel in [Lehrsatz] $6$, Art. $7$, folgert man aber leicht, dass
\[
\alpha\beta^{\prime}-\beta\alpha^{\prime}=\pm Z,
\]
also
\[
AC-BB=Z^{4}(TV-UU).
\]
Übrigens ist nach Art. $8$
%
\SourceLeaf{432}%
\[
\begin{aligned}
Z&=\pm\frac{R}{\BareRoot{(PP+QQ+RR)}}\\
&=\pm\frac{1}{\BareRoot{(1+tt+uu)}},
\end{aligned}
\]
also
\[
AC-BB=\frac{TV-UU}{(1+tt+uu)^{2}}.
\]

So wie \textls[100]{jedem} Punkt der krummen Fläche vermöge der daselbst gezogenen Normale und des dieser parallelen Radius der Hülfskugel ein besonderer Punkt $L$ auf der Fläche der Hülfskugel correspondirt, so wird aus den, allen Punkten einer \textls[100]{Linie} auf der krummen Fläche auf der Oberfläche der Hülfskugel correspondirenden, Punkten eine Linie gebildet, die jener correspondirt, und eben so wird jeder begrenzten Figur auf der krummen Fläche eine begrenzte Figur auf der Hülfskugel entsprechen; die Area auf der letztern soll als das Mass der Amplitudo der erstern betrachtet werden: wir werden diese Area entweder als eine Zahl betrachten, wobei das Quadrat des Halbmessers der Hülfskugel als Einheit zum Grunde liegt, oder auch sie durch Grade u.\,s.\,w. ausdrücken, indem wir die Area der Halbkugel $=360^{0}$ setzen.

Die Vergleichung der Area auf der krummen Fläche mit der entsprechenden Amplitudo führt auf den Begriff von dem, was wir das Krümmungsmass der Fläche nennen. Ist jene dieser proportional, so soll die Krümmung gleichförmig heissen, und der Quotient, wenn man die Amplitudo mit der Fläche dividirt, soll das Krümmungsmass heissen: diess ist der Fall, wenn die krumme Fläche eine Kugel ist, und das Krümmungsmass ist dann ein Bruch, dessen Zähler $1$, der Nenner das Quadrat des Halbmessers ist.

Wir werden das Krümmungsmass als positiv betrachten, wenn die Grenzen um die Figuren auf der krummen Fläche und auf der Hülfskugel in einerlei Sinn laufen, negativ, wenn die Grenzen im entgegengesetzten Sinn die Figuren umgeben. Findet jene Proportionalität nicht statt, so ist die Fläche ungleichförmig gekrümmt, und an jeder Stelle findet ein besonderes Krümmungsmass statt, welches aus der Vergleichung unendlich kleiner auf der krummen Fläche und der Hülfskugel zusammengehörender Theile hervorgeht. Es sei $d\sigma$ ein Flächenelement auf jener, $d\Sigma$ das correspondirende auf der Hülfskugel, so wird
\[
\frac{d\Sigma}{d\sigma}
\]
das Krümmungsmass an dieser Stelle sein.
%
\par\SourceLeaf{433}%
\noindent\hspace*{1.2em}Um dessen Grenze zu bestimmen, projiciren wir zuerst beide auf die Ebene der $x,y$; die Grössen der Projectionen werden $Zd\sigma$, $Zd\Sigma$ sein: das Zeichen von $Z$ wird den gleichen oder entgegengesetzten Sinn, in welchem die Grenzen die Flächen und ihre Projectionen umgeben, ausdrücken. Man stelle sich die Figur als ein Dreieck vor, die Projection auf die Ebene der $x,y$ habe die Coordinaten
\[
x,y;\qquad x+dx,\ y+dy;\qquad x+\delta x,\ y+\delta y;
\]
und so wird sein doppelter Inhalt
\[
2Zd\sigma=dx.\delta y-dy.\delta x
\]
sein. Der Projection des correspondirenden Elements auf der Kugelfläche werden die Coordinaten entsprechen
\[
\begin{array}{cc}
X,&Y,\\[4pt]
X+\dfrac{\partial X}{\partial x}.dx+\dfrac{\partial X}{\partial y}.dy,&Y+\dfrac{\partial Y}{\partial x}.dx+\dfrac{\partial Y}{\partial y}.dy,\\[6pt]
X+\dfrac{\partial X}{\partial x}.\delta x+\dfrac{\partial X}{\partial y}.\delta y,&Y+\dfrac{\partial Y}{\partial x}.\delta x+\dfrac{\partial Y}{\partial y}.\delta y.
\end{array}
\]
Daraus findet sich die doppelte Area des Elements
\[
\begin{aligned}
2Zd\Sigma={}&\left(\frac{\partial X}{\partial x}.dx+\frac{\partial X}{\partial y}.dy\right)\left(\frac{\partial Y}{\partial x}.\delta x+\frac{\partial Y}{\partial y}.\delta y\right)\\
&-\left(\frac{\partial X}{\partial x}.\delta x+\frac{\partial X}{\partial y}.\delta y\right)\left(\frac{\partial Y}{\partial x}.dx+\frac{\partial Y}{\partial y}.dy\right)\\
={}&\left(\frac{\partial X}{\partial x}.\frac{\partial Y}{\partial y}-\frac{\partial X}{\partial y}.\frac{\partial Y}{\partial x}\right)(dx.\delta y-dy.\delta x).
\end{aligned}
\]
Das Krümmungsmass ist also
\[
=\frac{\partial X}{\partial x}\frac{\partial Y}{\partial y}-\frac{\partial X}{\partial y}\frac{\partial Y}{\partial x}=\omega.
\]
Nun hat man, da
\[
\begin{gathered}
X=-tZ,\qquad Y=-uZ,\\
(1+tt+uu)ZZ=1:
\end{gathered}
\]
\[
\begin{aligned}
dX&=-Z^{3}(1+uu)dt+Z^{3}tu.du\\
dY&=+Z^{3}tu.dt-Z^{3}(1+tt)du,
\end{aligned}
\]
%
\SourceLeaf{434}%
also
\[
\begin{aligned}
\frac{\partial X}{\partial x}&=Z^{3}\{-(1+uu)T+tuU\},&\quad\frac{\partial Y}{\partial x}&=Z^{3}\{tuT-(1+tt)U\},\\
\frac{\partial X}{\partial y}&=Z^{3}\{-(1+uu)U+tuV\},&\frac{\partial Y}{\partial y}&=Z^{3}\{tuU-(1+tt)V\}
\end{aligned}
\]
und
\[
\begin{aligned}
\omega&=Z^{6}(TV-UU)((1+tt)(1+uu)-ttuu)\\
&=Z^{6}(TV-UU)(1+tt+uu)\\
&=Z^{4}(TV-UU)\\
&=\frac{TV-UU}{(1+tt+uu)^{2}},
\end{aligned}
\]
ganz derselbe Ausdruck, den wir am Schluss des vorigen Artikels gefunden haben. Man sieht also, dass
\begin{quote}
»das Krümmungsmass allemal durch den Bruch ausgedrückt wird, dessen Zähler $=1$, der Nenner das Product des grössten und kleinsten Krümmungshalbmessers in den durch die Normale gehenden Ebenen«.
\end{quote}

\begin{center}12.\end{center}
\noindent\hspace*{1.2em}Wir wollen jetzt die Natur der kürzesten Linie auf der krummen Fläche untersuchen. Die Natur einer krummen Linie im Raume im allgemeinen wird dadurch bestimmt, dass die Coordinaten jedes Punkts $x,y,z$ als Functionen Einer veränderlichen Grösse, die wir $w$ nennen wollen, betrachtet werden; die Länge der Curve bis zu diesem Punkte, von einem beliebigen Anfangspunkte an gezählt, ist dann
\[
=\int\BareRoot{\left\{\left(\frac{dx}{dw}\right)^{2}+\left(\frac{dy}{dw}\right)^{2}+\left(\frac{dz}{dw}\right)^{2}\right\}}.dw.
\]
Lässt man die Curve ihre Lage um eine unendlich kleine Variation verändern, so wird die Variation der ganzen Länge
%
\SourceLeaf{435}%
\[
\begin{aligned}
={}&\int\frac{\dfrac{dx}{dw}.d\delta x+\dfrac{dy}{dw}.d\delta y+\dfrac{dz}{dw}.d\delta z}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
={}&\frac{\dfrac{dx}{dw}.\delta x+\dfrac{dy}{dw}.\delta y+\dfrac{dz}{dw}.\delta z}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&-\int\Biggl\{\delta x.d\frac{\dfrac{dx}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&\qquad+\delta y.d\frac{\dfrac{dy}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&\qquad+\delta z.d\frac{\dfrac{dz}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\Biggr\}.
\end{aligned}
\]

Was hier unter dem Integrationszeichen steht, muss bekanntlich für den Fall des Minimum verschwinden; in so fern nun die krumme Linie sich auf einer gegebenen krummen Fläche befinden soll, deren Gleichung
\[
Pdx+Qdy+Rdz=0
\]
ist, muss auch zwischen den Variationen $\delta x$, $\delta y$, $\delta z$ die Gleichung
\[
P\delta x+Q\delta y+R\delta z=0
\]
statthaben, woraus man nach bekannten Principien leicht schliesst, dass die Differentiale
\[
\begin{gathered}
d.\frac{\dfrac{dx}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}},\\[5pt]
d.\frac{\dfrac{dy}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}},\\[5pt]
d.\frac{\dfrac{dz}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}
\end{gathered}
\]
resp. den Grössen $P,Q,R$ proportional sein müssen. Ist $ds$ ein Element der Curve, $\lambda$ der Punkt auf der Hülfskugel, der die Richtung dieses Elements, $L$ der Punkt, der wie oben die Richtung der Normale ausdrückt, und sind $\xi,\eta,\zeta$; $X,Y,Z$ die Coordinaten der Punkte $\lambda,L$ in Beziehung auf den Mittelpunkt der Hülfskugel, dann hat man:
\[
\begin{gathered}
dx=\xi ds,\qquad dy=\eta ds,\qquad dz=\zeta ds,\\
\xi\xi+\eta\eta+\zeta\zeta=1;
\end{gathered}
\]
man sieht also, dass die obigen Differentiale $=d\xi$, $d\eta$, $d\zeta$ werden. Und da $P,Q,R$ den Grössen $X,Y,Z$ proportional sind, so ist der Character der kürzesten Linie der, dass
\[
\frac{d\xi}{X}=\frac{d\eta}{Y}=\frac{d\zeta}{Z}.
\]
%
\SourceLeaf{436}%
\Needspace{7\baselineskip}\begin{center}13.\end{center}
\noindent\hspace*{1.2em}Einem jeden Punkte einer krummen Linie auf der krummen Fläche entsprechen auf der Kugelfläche nach unserer Ansicht bereits zwei Punkte, nemlich der Punkt $\lambda$, der die Richtung des Linienelements und der Punkt $L$, der die Richtung der Normale auf die Fläche vorstellt. Beide sind offenbar $90^{0}$ von einander entfernt. Bei unserer frühern Untersuchung (Art. $9$), wo [wir] die krumme Linie in Einer Ebene liegend vorausgesetzt hatten, hatten wir noch \textls[100]{zwei} andere Punkte auf der Kugelfläche, nemlich $\mathfrak{L}$, der die Richtung der Normale auf die Ebene, und $\lambda^{\prime}$, der die Richtung der Normale auf das Element der Curve in der Ebene vorstellte; hierbei war also $\mathfrak{L}$ ein fester Punkt und $\lambda$, $\lambda^{\prime}$ immer in Einem grössten Kreise, dessen Pol $\mathfrak{L}$. Indem wir jetzt die Betrachtung generalisiren, wollen wir zwar die Bezeichnungen $\mathfrak{L}$, $\lambda^{\prime}$ beibehalten, müssen aber ihre Bedeutung aus einem allgemeinern Gesichtspunkt auffassen. Indem nemlich die Curve $s$ beschrieben wird, werden die Punkte $L,\lambda$ auf der Hülfskugelfläche auch krumme Linien beschreiben, die, allgemein zu reden, keine grössten Kreise mehr sind. Mit dem Element der zweiten Linie parallel ziehe man einen Radius der Hülfskugel zum Punkt $\lambda^{\prime}$, statt dessen wir aber den gegenüberliegenden Punkt wählen, wenn jener mehr als $90^{0}$ von $L$ entfernt ist; im ersten Fall betrachten wir das Element an $\lambda$ als positiv, im andern als negativ; endlich sei $\mathfrak{L}$ der Punkt der Hülfskugel, der von $\lambda$ und $\lambda^{\prime}$ zugleich $90^{0}$ entfernt ist und zwar so, dass $\lambda,\lambda^{\prime},\mathfrak{L}$ in derselben Ordnung liegen wie $(1),(2),(3)$.

Die Coordinaten der vier Punkte auf der Hülfskugel relativ gegen den Mittelpunkt sind für
\[
\begin{array}{cccc}
L&X&Y&Z\\
\lambda&\xi&\eta&\zeta\\
\lambda^{\prime}&\xi^{\prime}&\eta^{\prime}&\zeta^{\prime}\\
\mathfrak{L}&\alpha&\beta&\gamma.
\end{array}
\]
Jeder dieser $4$ Punkte beschreibt also auf der Hülfskugel selbst eine Linie, deren Elemente wir durch $dL,d\lambda,d\lambda^{\prime},d\mathfrak{L}$ ausdrücken wollen. Wir haben also
%
\SourceLeaf{437}%
\[
\begin{aligned}
d\xi&=\xi^{\prime}d\lambda\\
d\eta&=\eta^{\prime}d\lambda\\
d\zeta&=\zeta^{\prime}d\lambda.
\end{aligned}
\]
Der Analogie nach nennen wir nun
\[
\frac{d\lambda}{ds}
\]
das Krümmungsmass der krummen Linie auf der krummen Fläche, und dessen Reciprocum
\[
\frac{ds}{d\lambda}
\]
den Krümmungshalbmesser; bezeichnen wir letztern durch $\varrho$, so ist
\[
\begin{aligned}
\varrho d\xi&=\xi^{\prime}ds\\
\varrho d\eta&=\eta^{\prime}ds\\
\varrho d\zeta&=\zeta^{\prime}ds.
\end{aligned}
\]

Ist also unsere Linie eine kürzeste Linie, so werden $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$ den Grössen $X,Y,Z$ proportional sein müssen; allein, da zugleich
\[
\xi^{\prime}\xi^{\prime}+\eta^{\prime}\eta^{\prime}+\zeta^{\prime}\zeta^{\prime}=XX+YY+ZZ=1,
\]
so wird
\[
\xi^{\prime}=\pm X,\qquad\eta^{\prime}=\pm Y,\qquad\zeta^{\prime}=\pm Z,
\]
und da ferner
\[
\begin{aligned}
\xi^{\prime}X+\eta^{\prime}Y+\zeta^{\prime}Z&=\cos\lambda^{\prime}L\\
&=\pm(XX+YY+ZZ)\\
&=\pm1
\end{aligned}
\]
wird und wir den Punkt $\lambda^{\prime}$ immer so wählen, dass
\[
\lambda^{\prime}L<90^{0}
\]
ist, so wird für die kürzeste Linie
\[
\lambda^{\prime}L=0
\]
sein oder $\lambda^{\prime}$ mit $L$ zusammenfallen müssen. Es ist also
%
\SourceLeaf{438}%
\[
\begin{aligned}
\varrho d\xi&=Xds\\
\varrho d\eta&=Yds\\
\varrho d\zeta&=Zds
\end{aligned}
\]
und wir haben hier anstatt $4$ krummer Linien auf der Oberfläche der Hülfskugel nur $3$ zu betrachten. Jedes Element der zweiten Linie ist also als in dem grössten Kreise $L\lambda$ liegend anzusehen, und der positive oder negative Werth von $\varrho$ wird sich auf die Concavität oder Convexität der Curve nach der Richtung der Normale beziehen.

\begin{center}14.\end{center}
\noindent\hspace*{1.2em}Wir wollen nunmehro den sphärischen Winkel auf der Hülfskugel untersuchen, den der grösste Kreis von $L$ nach $\lambda$ mit demjenigen macht, der von $L$ nach einem der festen Punkte $(1),(2),(3)$, z.\,B. nach $(3)$, geht. Um hierin etwas bestimmtes zu haben, zählen wir von $L(3)$ nach $L\lambda$ in demjenigen Sinn herum, in welchem $(1),(2)$ und $(3)$ liegen. Nennen wir $\varphi$ diesen Winkel, so ist in Folge des Satzes Art. $7$
\[
\sin L(3).\sin L\lambda.\sin\varphi=Y\xi-X\eta
\]
oder, da $L\lambda=90^{0}$ und
\[
\sin L(3)=\BareRoot{(XX+YY)}=\BareRoot{(1-ZZ)}:
\]
\[
\sin\varphi=\frac{Y\xi-X\eta}{\BareRoot{(XX+YY)}}.
\]
Es ist ferner
\[
\sin L(3).\sin L\lambda.\cos\varphi=\zeta
\]
oder
\[
\cos\varphi=\frac{\zeta}{\BareRoot{(XX+YY)}}
\]
und
\[
\operatorname{tang}\varphi=\frac{Y\xi-X\eta}{\zeta}=\frac{\zeta^{\prime}}{\zeta}.
\]
Man hat also
\[
d\varphi=\frac{\zeta Yd\xi-\zeta Xd\eta-(Y\xi-X\eta)d\zeta+\xi\zeta dY-\eta\zeta dX}{(Y\xi-X\eta)^{2}+\zeta\zeta}.
\]
%
\SourceLeaf{439}%
Der Nenner dieses Ausdrucks ist
\[
\begin{aligned}
&=YY\xi\xi-2XY\xi\eta+XX\eta\eta+\zeta\zeta\\
&=-(X\xi+Y\eta)^{2}+(XX+YY)(\xi\xi+\eta\eta)+\zeta\zeta\\
&=-ZZ\zeta\zeta+(1-ZZ)(1-\zeta\zeta)+\zeta\zeta\\
&=1-ZZ
\end{aligned}
\]
oder
\[
d\varphi=\frac{\zeta Yd\xi-\zeta Xd\eta+(X\eta-Y\xi)d\zeta-\eta\zeta dX+\xi\zeta dY}{1-ZZ}.
\]

Man verificirt leicht durch Entwickelung die identische Gleichung
\[
\begin{aligned}
&\eta\zeta(XX+YY+ZZ)+YZ(\xi\xi+\eta\eta+\zeta\zeta)\\
&=(X\xi+Y\eta+Z\zeta)(Z\eta+Y\zeta)+(X\zeta-Z\xi)(X\eta-Y\xi)
\end{aligned}
\]
und eben so
\[
\begin{aligned}
&\xi\zeta(XX+YY+ZZ)+XZ(\xi\xi+\eta\eta+\zeta\zeta)\\
&=(X\xi+Y\eta+Z\zeta)(X\zeta+Z\xi)+(Y\xi-X\eta)(Y\zeta-Z\eta).
\end{aligned}
\]
Wir haben demnach
\[
\begin{aligned}
\eta\zeta&=-YZ+(X\zeta-Z\xi)(X\eta-Y\xi)\\
\xi\zeta&=-XZ+(Y\xi-X\eta)(Y\zeta-Z\eta).
\end{aligned}
\]

Diess substituirt, erhalten wir
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)+\frac{\zeta Yd\xi-\zeta Xd\eta}{1-ZZ}\\
&+\frac{X\eta-Y\xi}{1-ZZ}\{d\zeta-(X\zeta-Z\xi)dX-(Y\zeta-Z\eta)dY\}.
\end{aligned}
\]

Nun ist
\[
\begin{aligned}
XdX+YdY+ZdZ&=0\\
\xi dX+\eta dY+\zeta dZ&=-Xd\xi-Yd\eta-Zd\zeta.
\end{aligned}
\]

Diess substituirt, erhalten wir anstatt dessen, was in der Parenthese steht,
\[
d\zeta-Z(Xd\xi+Yd\eta+Zd\zeta).
\]
Hieraus wird
%
\SourceLeaf{440}%
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)\\
&+\frac{d\xi}{1-ZZ}\{\zeta Y-\eta XXZ+\xi XYZ\}\\
&-\frac{d\eta}{1-ZZ}\{\zeta X-\eta XYZ+\xi YYZ\}\\
&+d\zeta(\eta X-\xi Y).
\end{aligned}
\]
Da nun ferner
\[
\begin{aligned}
\eta XXZ-\xi XYZ&=\eta XXZ+\eta YYZ+\zeta ZYZ\\
&=\eta Z(1-ZZ)+\zeta YZZ\\
\eta XYZ-\xi YYZ&=-\xi XXZ-\zeta XZZ-\xi YYZ\\
&=-\xi Z(1-ZZ)-\zeta XZZ,
\end{aligned}
\]
so wird unser ganzer Ausdruck
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)\\
&+(\zeta Y-\eta Z)d\xi+(\xi Z-\zeta X)d\eta+(\eta X-\xi Y)d\zeta.
\end{aligned}
\]

\begin{center}15.\end{center}
\noindent\hspace*{1.2em}Die gefundene Formel ist allgemein richtig, wie auch die krumme Linie beschaffen sei: ist aber diese eine kürzeste Linie, so ist klar, dass sich die drei letzten Theile destruiren, und folglich wird
\[
d\varphi=-\frac{Z}{1-ZZ}(XdY-YdX).
\]
Man sieht aber leicht, dass
\[
\frac{Z}{1-ZZ}(XdY-YdX)
\]
nichts anderes ist, als die Area des Theils der Fläche der Hülfskugel, welcher zwischen dem Elemente der Linie $L$, den beiden durch seine Endpunkte und $(3)$ gezogenen grössten Kreisen und dem dadurch abgeschnittenen Element des grössten Kreises durch $(1)$ und $(2)$ gebildet wird, diese Fläche als positiv betrachtet, wenn $L$ mit $(3)$ auf derselben Seite von $(1)(2)$ liegt und die Richtung von $P$ nach $P^{\prime}$ der von $(2)$ nach $(1)$ gleich, negativ, wenn von einer dieser Bedingungen das Gegentheil, und wieder positiv, wenn von beiden das Gegentheil stattfindet oder mit andern Worten als positiv, wenn man den Um%
%
\SourceLeaf{441}%
fang der Figur $LL^{\prime}P^{\prime}P$ in demselben Sinn umgeht, wie $(1)(2)(3)$, negativ beim entgegengesetzten.
\begin{center}
\GaussFigure{o10-010}{
}

\end{center}
\noindent\hspace*{1.2em}Man denke sich nun ein endliches Stück der Linie von $L$ nach $L^{\prime}$ und nenne $\varphi$, $\varphi^{\prime}$ die an beiden Endpunkten geltenden Werthe des Winkels, so ist
\[
\varphi^{\prime}=\varphi+\operatorname{Area}LL^{\prime}P^{\prime}P,
\]
das Zeichen der Area eben so verstanden.

Man nehme nun ferner an, dass von dem Anfangspunkte auf der krummen Fläche unzählige andere kürzeste Linien auslaufen und nenne den Winkel, den indefinite das erste Element mit dem ersten Elemente der ersten Linie links herum macht, $A$; durch das zweite Ende dieser verschiedenen krummen Linien sei eine krumme Linie gezogen, von der wir vorerst unentschieden lassen, ob sie eine kürzeste Linie sei oder nicht. Setzen wir nun, dass indefinite für jede dieser Linien das, was für die erste $\varphi$, $\varphi^{\prime}$ war, durch $\psi$, $\psi^{\prime}$ bezeichnet wird, so ist $\psi^{\prime}-\psi$ auf ähnliche Weise auf der Hülfskugel durch den Raum $LL^{\prime}P^{\prime}P$ darzustellen, und da offenbar $\psi=\varphi-A$ wird, so ist der Raum
\[
\begin{aligned}
LL^{\prime}_1P^{\prime}_1P^{\prime}L^{\prime}L&=\psi^{\prime}-\psi-\varphi^{\prime}+\varphi\\
&=\psi^{\prime}-\varphi^{\prime}+A\\
&=LL^{\prime}_1L^{\prime}L+L^{\prime}L^{\prime}_1P^{\prime}_1P^{\prime}.
\end{aligned}
\]
\begin{center}
\GaussFigure{o10-013}{
}
\end{center}
\noindent\hspace*{1.2em}Ist nun die Grenzlinie auch eine kürzeste und macht sie fortschreitend genommen mit $LL^{\prime}$, $LL^{\prime}_1$ die Winkel $B$, $B_1$, wird ferner für sie in den Punkten $L^{\prime}$, $L^{\prime}_1$ durch $\chi$, $\chi_1$ dasselbe bezeichnet, was $\varphi$ für $L$ in der Linie $LL^{\prime}$
%
\SourceLeaf{442}%
war, so ist
\[
\begin{aligned}
\chi_1&=\chi+\operatorname{Area}L^{\prime}L^{\prime}_1P^{\prime}_1P^{\prime}\\
\psi^{\prime}-\varphi^{\prime}+A&=LL^{\prime}_1L^{\prime}L+\chi_1-\chi;
\end{aligned}
\]
allein
\[
\begin{aligned}
\varphi^{\prime}&=\chi+B\\
\psi^{\prime}&=\chi_1+B_1,
\end{aligned}
\]
also
\[
B_1-B+A=LL^{\prime}_1L^{\prime}L.
\]
Die Winkel des Dreiecks $LL^{\prime}L^{\prime}_1$ sind offenbar
\[
A,\qquad 180^{0}-B,\qquad B_1,
\]
also ihre Summe
\[
180^{0}+LL^{\prime}_1L^{\prime}L.
\]

Der Beweis wird in der Form einiger Modification und Erläuterung bedürfen, wenn der Punkt $(3)$ innerhalb des Dreiecks fällt. Allgemein aber schliessen wir:
\begin{quote}
»Die Summe der drei Winkel eines Dreiecks, welches auf einer beliebigen krummen Fläche durch kürzeste Linien gebildet wird, ist gleich der Summe von $180^{0}$ und dem Inhalt des Dreiecks auf der Hülfskugel, dessen Begrenzung durch die Punkte $L$ gebildet wird, welche den Punkten in der Begrenzung jenes Dreiecks entsprechen, und zwar so, dass der gedachte Inhalt des Dreiecks als positiv oder negativ anzusehen ist, je nachdem es von seiner Begrenzung in demselben Sinn umgeben wird wie die Figur oder im entgegengesetzten«.
\end{quote}
\noindent\hspace*{1.2em}Man schliesst hieraus ferner leicht, dass die Summe aller Winkel eines Polygons von $n$ Seiten, die auf der krummen Fläche kürzeste Linien sind, [gleich] der Summe von $(n-2)180^{0}+$ Inhalt des Polygons auf der Kugelfläche etc.

\begin{center}16.\end{center}
\noindent\hspace*{1.2em}Wenn eine krumme Fläche vollkommen auf die andere abgewickelt werden kann, so behalten dabei offenbar alle Linien auf der ersten Fläche bei der Übertragung auf einander ihre Grösse, eben so wie die Winkel, die durch das
%
\SourceLeaf{443}%
Zusammentreffen zweier Linien gebildet werden: offenbar bleiben daher auch solche Linien, die auf der einen Fläche kürzeste Linien waren, bei der Übertragung wieder kürzeste Linien. Hieraus folgt leicht, dass wenn einem beliebigen durch kürzeste Linien gebildeten Polygon, in so fern es auf der ersten Fläche ist, die Figur der Zenithe auf der Hülfskugel entspricht, deren Area $=A$ ist, demselben Polygon hingegen, in so fern es durch Abwickelung auf die zweite Fläche übertragen wird, eine Figur der Zenithe auf der Hülfskugel, deren Inhalt $=A^{\prime}$ wird, allemal
\[
A=A^{\prime}
\]
sein wird. Obgleich dieser Beweis ursprünglich die Begrenzung der Figuren durch kürzeste Linien voraussetzt, so sieht man doch leicht, dass er allgemein gültig ist, wie auch die Begrenzung sein möge: denn in der That, wenn das Theorem von der Anzahl der Seiten unabhängig ist, so hindert nichts, für jedes Polygon, dessen Seiten alle oder einige keine kürzeste Linien sind, ein anderes von unendlich vielen Seiten, die jede kürzeste Linien sind, zu denken.

Ferner ist klar, dass bei der Übertragung durch Abwickelung jede Figur auch ihre Area behält.

Es ist nun hier von $4$ Figuren die Rede:
\begin{enumerate}
\item[1)] eine beliebige Figur auf der ersten Fläche,
\item[2)] die Figur auf der Hülfskugel, die den Zenithen von jener entspricht,
\item[3)] die Figur auf der zweiten Fläche, welche Nro $1$ vermöge der Abwickelung bildet,
\item[4)] die Figur auf der Hülfskugel, die den Zenithen von Nro $3$ entspricht.
\end{enumerate}
\noindent\hspace*{1.2em}Nach dem, was wir bewiesen haben, haben also $2$ und $4$ gleichen Inhalt, eben so wie $1$ und $3$. In so fern nun diese Figuren unendlich klein angenommen werden, ist der Quotient, wenn man $2$ durch $1$ dividirt, das Krümmungsmass an der Stelle der ersten krummen Fläche, und eben so der Quotient $4$ durch $3$ bei der zweiten. Hieraus folgt also der wichtige Lehrsatz, dass
\begin{quote}
»bei der Übertragung der Flächen durch Abwickelung das Krümmungsmass an jeder Stelle unverändert bleibt«.
\end{quote}
\noindent Dasselbe gilt also von dem Product des grössten und kleinsten Krümmungshalbmessers.

Bei der Ebene ist offenbar das Krümmungsmass überall $=0$: hieraus
%
\SourceLeaf{444}%
folgt also der wichtige Lehrsatz, dass
\begin{quote}
»bei allen Flächen, die sich in eine Ebene abwickeln lassen, das Krümmungsmass überall verschwindet«
\end{quote}
\noindent oder dass
\[
\left(\frac{\partial\partial z}{\partial x.\partial y}\right)^{2}-\left(\frac{\partial\partial z}{\partial x^{2}}\right)\left(\frac{\partial\partial z}{\partial y^{2}}\right)=0
\]
wird, welches Criterium sonst aus andern Gründen abgeleitet wird, obwohl, wie uns scheint, nicht mit der zu wünschenden Evidenz. Es ist klar, dass bei allen solchen Flächen die Zenithe aller Punkte keinen Raum ausfüllen können, und daher alle in einer Linie liegen.

\begin{center}17.\end{center}
\noindent\hspace*{1.2em}Von einem gegebenen Punkte auf einer krummen Fläche wollen wir unzählige kürzeste Linien auf dieser Fläche ausgehen lassen, die von einander durch den Winkel unterschieden werden sollen, welchen ihr erstes Element mit dem ersten Element Einer \textls[100]{bestimmten} kürzesten Linie macht: dieser Winkel soll $\theta$ heissen. Es soll ferner $s$ die [von dem gegebenen Punkte aus gemessene] Länge eines Stücks von einer solchen kürzesten Linie sein und deren Endpunkte die Coordinaten $x,y,.z$ haben. Da $\theta$ und $s$ also einem ganz bestimmten Punkt der krummen Fläche angehören, so kann man $x,y,z$ wie Functionen von $\theta$ und $s$ betrachten. Die Richtung des Elements von $s$ entspreche auf der Kugelfläche dem Punkte $\lambda$, dessen Coordinaten $\xi,\eta,\zeta$ sind, so dass man
\[
\xi=\frac{\partial x}{\partial s},\qquad\eta=\frac{\partial y}{\partial s},\qquad\zeta=\frac{\partial z}{\partial s}
\]
haben wird.

Die Endpunkte aller kürzesten Linien von gleicher Länge $s$ entsprechen einer krummen Linie, deren Länge $t$ heissen mag. Man kann offenbar $t$ als eine Function von $s$ und $\theta$ betrachten, und wenn die Richtung des Elements von $t$ auf der Kugelfläche dem Punkte $\lambda^{\prime}$ entspricht, dessen Coordinaten $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$ sind, wird man
\[
\xi^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial x}{\partial\theta},\qquad\eta^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial y}{\partial\theta},\qquad\zeta^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial z}{\partial\theta}
\]
haben. Es ist folglich
%
\SourceLeaf{445}%
\[
(\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime})\frac{\partial t}{\partial\theta}=\frac{\partial x}{\partial s}.\frac{\partial x}{\partial\theta}+\frac{\partial y}{\partial s}.\frac{\partial y}{\partial\theta}+\frac{\partial z}{\partial s}.\frac{\partial z}{\partial\theta},
\]
welche Grösse wir mit $u$ bezeichnen wollen, und die also ihrerseits wieder Function von $\theta$ und $s$ sein wird.

Man findet dann, wenn man nach $s$ differentiirt:
\[
\begin{aligned}
\frac{\partial u}{\partial s}={}&\frac{\partial\partial x}{\partial s^{2}}.\frac{\partial x}{\partial\theta}+\frac{\partial\partial y}{\partial s^{2}}.\frac{\partial y}{\partial\theta}+\frac{\partial\partial z}{\partial s^{2}}.\frac{\partial z}{\partial\theta}\\
&+\tfrac12\frac{\partial\left\{\left(\frac{\partial x}{\partial s}\right)^{2}+\left(\frac{\partial y}{\partial s}\right)^{2}+\left(\frac{\partial z}{\partial s}\right)^{2}\right\}}{\partial\theta}\\
={}&\frac{\partial\partial x}{\partial s^{2}}.\frac{\partial x}{\partial\theta}+\frac{\partial\partial y}{\partial s^{2}}.\frac{\partial y}{\partial\theta}+\frac{\partial\partial z}{\partial s^{2}}.\frac{\partial z}{\partial\theta},
\end{aligned}
\]
weil
\[
\left(\frac{\partial x}{\partial s}\right)^{2}+\left(\frac{\partial y}{\partial s}\right)^{2}+\left(\frac{\partial z}{\partial s}\right)^{2}=1,
\]
also sein Differential $=0$.

Allein da alle zu constantem $\theta$ [gehörigen] Punkte in einer kürzesten Linie liegen, so ist, wenn $L$ das Zenith des Punktes, welchem $s,\theta$ entsprechen, bedeutet und die Coordinaten von $L$ durch $X,Y,Z$ bezeichnet werden:
\[
\frac{\partial\partial x}{\partial s^{2}}=\frac{X}{p},\qquad\frac{\partial\partial y}{\partial s^{2}}=\frac{Y}{p},\qquad\frac{\partial\partial z}{\partial s^{2}}=\frac{Z}{p},
\]
wenn $p$ den Krümmungshalbmesser bedeutet. Wir haben also
\[
p.\frac{\partial u}{\partial s}=X\frac{\partial x}{\partial\theta}+Y\frac{\partial y}{\partial\theta}+Z\frac{\partial z}{\partial\theta}=\frac{\partial t}{\partial\theta}(X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}).
\]
Allein
\[
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=\cos L\lambda^{\prime}=0,
\]
weil offenbar $\lambda^{\prime}$ in dem grössten Kreise liegt, dessen Pol $L$ ist. Wir haben daher
\[
\frac{\partial u}{\partial s}=0
\]
oder $u$ von $s$ unabhängig und daher bloss Function von $\theta$. Allein für $s=0$ ist offenbar $t=0$, $\frac{\partial t}{\partial\theta}=0$ und also $u=0$: wir schliessen daraus, dass allgemein $u=0$ sein wird oder
\[
\cos\lambda\lambda^{\prime}=0.
\]
Es folgt hieraus der schöne Lehrsatz:
%
\SourceLeaf{446}%
\begin{quote}
»Wenn von einem Punkte der krummen Fläche aus lauter kürzeste Linien von gleicher Länge gezogen sind, so machen diese mit der ihre Endpunkte verbindenden Linie überall rechte Winkel«.
\end{quote}
\noindent\hspace*{1.2em}Man kann auf ganz ähnliche Art beweisen, dass wenn auf der krummen Fläche irgend eine krumme Linie gegeben ist, und man von jedem Punkte derselben nach Einer Seite derselben und unter rechten Winkeln zu derselben lauter kürzeste Linien von gleicher Länge ausgehen lässt, deren Endpunkte durch eine Linie verbunden werden, diese von jenen überall unter rechten Winkeln geschnitten wird. Man braucht nur in der vorigen Entwickelung $\theta$ die Länge der gegebenen krummen Linie von einem beliebigen Punkte an bedeuten zu lassen, wo dann die vorigen Rechnungen ihre Gültigkeit behalten, nur dass die Richtigkeit des Werthes $u=0$ für $s=0$ jetzt schon in der Voraussetzung liegt.

\begin{center}18.\end{center}
\noindent\hspace*{1.2em}Die bei diesen Constructionen vorkommenden Grössenverhältnisse verdienen noch ausführlicher entwickelt zu werden. Wir haben also zuvörderst, wenn man Kürze halber $m$ für $\frac{\partial t}{\partial\theta}$ schreibt:
\begin{equation}
\frac{\partial x}{\partial s}=\xi,\qquad\frac{\partial y}{\partial s}=\eta,\qquad\frac{\partial z}{\partial s}=\zeta,\tag{1}
\end{equation}
\begin{equation}
\frac{\partial x}{\partial\theta}=m\xi^{\prime},\qquad\frac{\partial y}{\partial\theta}=m\eta^{\prime},\qquad\frac{\partial z}{\partial\theta}=m\zeta^{\prime},\tag{2}
\end{equation}
\begin{equation}\xi\xi+\eta\eta+\zeta\zeta=1\tag{3}\end{equation}
\begin{equation}\xi^{\prime}\xi^{\prime}+\eta^{\prime}\eta^{\prime}+\zeta^{\prime}\zeta^{\prime}=1\tag{4}\end{equation}
\begin{equation}\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime}=0.\tag{5}\end{equation}
Ferner
\begin{equation}XX+YY+ZZ=1\tag{6}\end{equation}
\begin{equation}X\xi+Y\eta+Z\zeta=0\tag{7}\end{equation}
\begin{equation}X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=0\tag{8}\end{equation}
und
\begin{equation}
\left\{\begin{aligned}X&=\zeta\eta^{\prime}-\eta\zeta^{\prime}\\Y&=\xi\zeta^{\prime}-\zeta\xi^{\prime}\\Z&=\eta\xi^{\prime}-\xi\eta^{\prime}\end{aligned}\right.\tag*{[9]}
\end{equation}
%
\SourceLeaf{447}%
\begin{equation}
\left\{\begin{aligned}\xi^{\prime}&=\eta Z-\zeta Y\\\eta^{\prime}&=\zeta X-\xi Z\\\zeta^{\prime}&=\xi Y-\eta X\end{aligned}\right.\tag*{[10]}
\end{equation}
\begin{equation}
\left\{\begin{aligned}\xi&=Y\zeta^{\prime}-Z\eta^{\prime}\\\eta&=Z\xi^{\prime}-X\zeta^{\prime}\\\zeta&=X\eta^{\prime}-Y\xi^{\prime}.\end{aligned}\right.\tag*{[11]}
\end{equation}
\indent Imgleichen sind $\frac{\partial\xi}{\partial s}$, $\frac{\partial\eta}{\partial s}$, $\frac{\partial\zeta}{\partial s}$ den $X,Y,Z$ proportional, und wenn wir
\[
\frac{\partial\xi}{\partial s}=pX,\qquad\frac{\partial\eta}{\partial s}=pY,\qquad\frac{\partial\zeta}{\partial s}=pZ
\]
setzen, wo $\frac1p$ den Krümmungshalbmesser der Linie $s$ bedeuten wird, so ist:
\[
p=X\frac{\partial\xi}{\partial s}+Y\frac{\partial\eta}{\partial s}+Z\frac{\partial\zeta}{\partial s}.
\]
Durch Differentiation von (7) nach $s$ erhält man daher
\[
-p=\xi\frac{\partial X}{\partial s}+\eta\frac{\partial Y}{\partial s}+\zeta\frac{\partial Z}{\partial s}.
\]

Man kann leicht zeigen, dass auch $\frac{\partial\xi^{\prime}}{\partial s}$, $\frac{\partial\eta^{\prime}}{\partial s}$, $\frac{\partial\zeta^{\prime}}{\partial s}$ den $X,Y,Z$ proportional sind; in der That sind die Werthe jener Grössen [nach 10] auch [gleich]
\[
\eta\frac{\partial Z}{\partial s}-\zeta\frac{\partial Y}{\partial s},\qquad\zeta\frac{\partial X}{\partial s}-\xi\frac{\partial Z}{\partial s},\qquad\xi\frac{\partial Y}{\partial s}-\eta\frac{\partial X}{\partial s},
\]
also
\[
\begin{aligned}
Y\frac{\partial\xi^{\prime}}{\partial s}-X\frac{\partial\eta^{\prime}}{\partial s}&=-\zeta\left(\frac{Y\partial Y}{\partial s}+\frac{X\partial X}{\partial s}\right)+\frac{\partial Z}{\partial s}(Y\eta+X\xi)\\
&=-\zeta\left(\frac{X\partial X+Y\partial Y+Z\partial Z}{\partial s}\right)+\frac{\partial Z}{\partial s}(X\xi+Y\eta+Z\zeta)\\
&=0,
\end{aligned}
\]
und eben so die andern. — Wir setzen demnach
\[
\frac{\partial\xi^{\prime}}{\partial s}=p^{\prime}X,\qquad\frac{\partial\eta^{\prime}}{\partial s}=p^{\prime}Y,\qquad\frac{\partial\zeta^{\prime}}{\partial s}=p^{\prime}Z,
\]
wodurch
\[
p^{\prime}=\pm\BareRoot{.\left\{\left(\frac{\partial\xi}{\partial s}\right)^{2}+\left(\frac{\partial\eta}{\partial s}\right)^{2}+\left(\frac{\partial\zeta}{\partial s}\right)^{2}\right\}}
\]
und auch
%
\SourceLeaf{448}%
\[
p^{\prime}=X\frac{\partial\xi^{\prime}}{\partial s}+Y\frac{\partial\eta^{\prime}}{\partial s}+Z\frac{\partial\zeta^{\prime}}{\partial s}.
\]

Ferner [erhalten wir] aus der Differentiation von (8):
\[
-p^{\prime}=\xi^{\prime}\frac{\partial X}{\partial s}+\eta^{\prime}\frac{\partial Y}{\partial s}+\zeta^{\prime}\frac{\partial Z}{\partial s}.
\]
Wir können aber dafür noch zwei andere Ausdrücke finden. Es ist nemlich
\[
\frac{\partial m\xi^{\prime}}{\partial s}=\frac{\partial\xi}{\partial\theta},
\]
also [wegen (8)]
\[
mp^{\prime}=X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta},
\]
[und daher nach (7)]
\[
-mp^{\prime}=\xi\frac{\partial X}{\partial\theta}+\eta\frac{\partial Y}{\partial\theta}+\zeta\frac{\partial Z}{\partial\theta}.
\]

Nach diesen Vorbereitungen wollen wir nun zuerst $m$ in die Form setzen
\[
m=\xi^{\prime}\frac{\partial x}{\partial\theta}+\eta^{\prime}\frac{\partial y}{\partial\theta}+\zeta^{\prime}\frac{\partial z}{\partial\theta}
\]
und nach $s$ differentiiren, woraus hervorgeht\HistoricalNote{*)}{*)}{Besser $mm$ zu differentiiren. [In der That ist
\[
mm=\left(\frac{\partial x}{\partial\theta}\right)^{2}+\left(\frac{\partial y}{\partial\theta}\right)^{2}+\left(\frac{\partial z}{\partial\theta}\right)^{2},
\]
also
\[
\begin{aligned}
m\frac{\partial m}{\partial s}&=\frac{\partial x}{\partial\theta}\frac{\partial\partial x}{\partial\theta\partial s}+\frac{\partial y}{\partial\theta}\frac{\partial\partial y}{\partial\theta\partial s}+\frac{\partial z}{\partial\theta}\frac{\partial\partial z}{\partial\theta\partial s}\\
&=m\xi^{\prime}\frac{\partial\xi}{\partial\theta}+m\eta^{\prime}\frac{\partial\eta}{\partial\theta}+m\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}.\biggr]
\end{aligned}
\]}
\[
\begin{aligned}
\frac{\partial m}{\partial s}={}&\frac{\partial x}{\partial\theta}.\frac{\partial\xi^{\prime}}{\partial s}+\frac{\partial y}{\partial\theta}.\frac{\partial\eta^{\prime}}{\partial s}+\frac{\partial z}{\partial\theta}.\frac{\partial\zeta^{\prime}}{\partial s}\\
&+\xi^{\prime}\frac{\partial\partial x}{\partial s.\partial\theta}+\eta^{\prime}\frac{\partial\partial y}{\partial s.\partial\theta}+\zeta^{\prime}\frac{\partial\partial z}{\partial s.\partial\theta}\\
={}&mp^{\prime}(\xi^{\prime}X+\eta^{\prime}Y+\zeta^{\prime}Z)\\
&+\xi^{\prime}\frac{\partial\xi}{\partial\theta}+\eta^{\prime}\frac{\partial\eta}{\partial\theta}+\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}\\
={}&\xi^{\prime}\frac{\partial\xi}{\partial\theta}+\eta^{\prime}\frac{\partial\eta}{\partial\theta}+\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}.
\end{aligned}
\]
%
\SourceLeaf{449}%
\par\indent Differentiirt man abermals nach $s$ und bemerkt, dass
\[
\frac{\partial\partial\xi}{\partial s\partial\theta}=\frac{\partial(pX)}{\partial\theta}\qquad\text{u. s. w.}
\]
und dass
\[
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=0,
\]
so wird
\[
\begin{aligned}
\frac{\partial\partial m}{\partial s^{2}}={}&p\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)+p^{\prime}\left(X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta}\right)\\
={}&p\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)+mp^{\prime}p^{\prime}\\
={}&-\left(\xi\frac{\partial X}{\partial s}+\eta\frac{\partial Y}{\partial s}+\zeta\frac{\partial Z}{\partial s}\right)\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)\\
&+\left(\xi^{\prime}\frac{\partial X}{\partial s}+\eta^{\prime}\frac{\partial Y}{\partial s}+\zeta^{\prime}\frac{\partial Z}{\partial s}\right)\left(\xi\frac{\partial X}{\partial\theta}+\eta\frac{\partial Y}{\partial\theta}+\zeta\frac{\partial Z}{\partial\theta}\right)\\
={}&\left(\frac{\partial Y}{\partial\theta}\frac{\partial Z}{\partial s}-\frac{\partial Y}{\partial s}\frac{\partial Z}{\partial\theta}\right)X+\left(\frac{\partial Z}{\partial\theta}\frac{\partial X}{\partial s}-\frac{\partial Z}{\partial s}\frac{\partial X}{\partial\theta}\right)Y\\
&+\left(\frac{\partial X}{\partial\theta}\frac{\partial Y}{\partial s}-\frac{\partial X}{\partial s}\frac{\partial Y}{\partial\theta}\right)Z.
\end{aligned}
\]

[Wird aber das zum Punkte $x,y,z$ gehörige Flächenelement
\[
mdsd\theta
\]
mittelst paralleler Normalen auf die Hülfskugel vom Radius $1$ abgebildet, so entspricht ihm daselbst ein Flächenraum von der Grösse
\[
\begin{aligned}
\Biggl\{&X\left(\frac{\partial Y}{\partial s}\frac{\partial Z}{\partial\theta}-\frac{\partial Y}{\partial\theta}\frac{\partial Z}{\partial s}\right)+Y\left(\frac{\partial Z}{\partial s}\frac{\partial X}{\partial\theta}-\frac{\partial Z}{\partial\theta}\frac{\partial X}{\partial s}\right)\\
&+Z\left(\frac{\partial X}{\partial s}\frac{\partial Y}{\partial\theta}-\frac{\partial X}{\partial\theta}\frac{\partial Y}{\partial s}\right)\Biggr\}dsd\theta;
\end{aligned}
\]
mithin ist das Krümmungsmass der Fläche in dem betrachteten Punkte gleich
\[
-\frac1m\frac{\partial\partial m}{\partial s^{2}}.\biggr]
\]
%
\SourceLeaf{450}%
\par\Needspace{9\baselineskip}\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{1.2em}Die S.\ 397 dieses Bandes wiedergegebenen Mittheilungen an \textsc{Olbers} vom 9.\ October 1825 zeigen, dass \textsc{Gauss} zu dieser Zeit begonnen hat, die Untersuchungen zu Papier zu bringen, die den Gegenstand seiner \textit{Disquisitiones generales circa superficies curvas} vom Jahre 1827 bilden. Das vorstehend abgedruckte Fragment: \textit{Neue allgemeine Untersuchungen über die krummen Flächen} unterscheidet sich von den \textit{Disquisitiones} nicht nur durch den geringeren Umfang des Stoffes, sondern auch durch die Art der Behandlung und die Anordnung der Sätze. Dort nimmt \textsc{Gauss} an, dass die rechtwinkligen Coordinaten $x,y,z$ eines Punktes der Fläche als Functionen von irgend zwei unabhängigen Veränderlichen $p$ und $q$ dargestellt seien, während er hier als neue Veränderliche die geodätischen Coordinaten $s$ und $\theta$ wählt. Hier beweist er zuerst den Satz, dass die Summe der drei Winkel eines Dreiecks, das auf einer beliebigen krummen Fläche durch kürzeste Linien gebildet wird, sich von $180^{0}$ um den Inhalt des Dreiecks unterscheidet, das ihm bei der Abbildung durch parallele Normalen auf der Hülfskugel vom Radius $1$ entspricht, und leitet daraus durch einfache geometrische Betrachtungen das fundamentale Theorem her, dass »bei der Übertragung der Flächen durch Abwickelung das Krümmungsmass an jeder Stelle unverändert bleibt«, während er dort zuerst in \S\ 12 zeigt, dass das Krümmungsmass sich allein durch die drei Grössen $E,F,G$ und deren Ableitungen nach $p$ und $q$ ausdrücken lässt, woraus der Satz über die Erhaltung des Krümmungsmasses als Corollar folgt, und erst viel später, in \S\ 20, ganz unabhängig davon den Satz über die Winkelsumme eines geodätischen Dreiecks beweist.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\SourceLeaf{451}
\begin{center}\large [ABWICKELUNGSFÄHIGE FLÄCHEN.]\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{1.2em}1825 Dec. 4.\quad Das Nachdenken über die Theorie der abwicklungsfähigen Flächen hat uns folgendes elegante analytische Theorem an die Hand gegeben.

Ist $z$ eine solche Function von $x,y$, dass
\[
\frac{\partial\partial z}{\partial x^2}.\frac{\partial\partial z}{\partial y^2}
=\left(\frac{\partial\partial z}{\partial x\partial y}\right)^2,
\]
\noindent so lassen sich statt $x,y$ zwei andere veränderliche Grössen $t,u$ einführen, so dass $x,y,z$ als Functionen von $t,u$ ausgedrückt, in Beziehung auf $u$ linearische Functionen sind. In der That kann man für $u$ jede beliebige linearische Function von $x,y,z$ wählen.

\Needspace{7\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, Juli 1828.\end{center}
\noindent\hspace*{1.2em}. . . . . Die Übersetzung des Artikels der Göttingischen Gelehrten Anzeigen über meine die krummen Flächen betreffende Abhandlung rührt, wie mir \textsc{Schumacher} sagte, von \textsc{Baily} her. Er sagte mir zugleich von dem Ausfall des p.\ \textsc{Fayolles} und wünschte etwas, was \textsc{Baily} zur Erwiederung brauchen könne,
%
\SourceLeaf{452}%
zu erhalten. Ich sagte ihm, dass es für einen \textls[140]{Geometer} bloss eines Winkes bedürfe, um die Unzulänglichkeit von \textsc{Monges} angeblichem Beweise einzusehen. In der That enthält offenbar der Begriff einer in eine Ebene abwicklungsfähigen Fläche \textls[140]{nichts} als dass jedes Element der einen Fläche auf das correspondirende Element der andern nach Grösse und Gestalt passt; darin aber findet sich \textls[140]{noch gar nichts} von dem Vorhandensein von \textls[140]{geraden Linien}, die ganz in der ersten Fläche liegen und nach denen sie nur gebrochen werden darf. Dieses Vorhandensein von solchen geraden Linien ist in allen mir bekannten angeblichen Beweisen, vor dem meinigen, bloss \mbox{erschlichen . . . . . . .}

%
\clearpage
\SourceLeaf{453}
\begin{center}\large [ZUR THEORIE DES KRÜMMUNGSMAASSES.]\end{center}
\noindent\hspace*{1.2em}Die Bedingungsgleichung, dass
\[
pdx^2+2qdxdy+rdy^2
\]
\noindent das reine Product aus zwei vollständigen Differentialen sei, ist folgende:
\[
\begin{aligned}
0={}&2(qq-pr)\left(\frac{\partial\partial p}{\partial y^2}
-2\frac{\partial\partial q}{\partial x\partial y}
+\frac{\partial\partial r}{\partial x^2}\right)\\
&+p\left(\frac{\partial p}{\partial y}.\frac{\partial r}{\partial y}
-2\frac{\partial q}{\partial x}.\frac{\partial r}{\partial y}
+\frac{\partial r}{\partial x}.\frac{\partial r}{\partial x}\right)\\
&+q\left(\frac{\partial p}{\partial x}.\frac{\partial r}{\partial y}
-\frac{\partial p}{\partial y}.\frac{\partial r}{\partial x}
+4\frac{\partial q}{\partial x}.\frac{\partial q}{\partial y}\right.\\
&\qquad\left.-2\frac{\partial q}{\partial x}.\frac{\partial r}{\partial x}
-2\frac{\partial p}{\partial y}.\frac{\partial q}{\partial y}\right)\\
&+r\left(\frac{\partial p}{\partial x}.\frac{\partial r}{\partial x}
-2\frac{\partial p}{\partial x}.\frac{\partial q}{\partial y}
+\frac{\partial p}{\partial y}.\frac{\partial p}{\partial y}\right).
\end{aligned}
\]

\Needspace{9\baselineskip}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{1.2em}Nachdem \textsc{Gauss} den Ausdruck für das Krümmungsmaass einer Fläche zuerst unter der Voraussetzung, dass das Quadrat des Linienelementes die Form
\[
dS^2=mm(dt^2+du^2)
\]
\noindent besitzt (S.\ 381 und 385 dieses Bandes) und darauf unter der Annahme geodätischer Coordinaten, für die
\[
dS^2=ds^2+mmd\theta^2
\]
\noindent wird (S.\ 407 und 442 dieses Bandes), hergeleitet hatte, ist er, wie die vorstehende Notiz zeigt, die sich in einem Handbuche findet, zu dem Zähler des Ausdruckes des Krümmungsmaasses bei \textls[140]{beliebigen} Coordinaten durch die Überlegung gelangt, dass das Krümmungsmass der auf die Ebene abwickelbaren Flächen verschwindet. Die vollständige Formel für das Krümmungsmass wird dann in demselben Handbuche auf dieselbe Art, wie in \S\ 11 der \textit{Disquisitiones generales circa superficies curvas} hergeleitet, sodass es nicht erforderlich schien, diese Rechnungen zu veröffentlichen. Unmittelbar darauf folgt mit derselben Schrift und Tinte die auf Seite 447 bis 448 abgedruckte Notiz: \textit{Allgemeinste Auflösung des Problems der Abwickelung der Flächen.}
\begin{flushright}\textsc{Stäckel}.\end{flushright}

%
\clearpage
\SourceLeaf{454}
\begin{center}\large [ALLGEMEINSTE AUFLÖSUNG\\DES PROBLEMS DER ABWICKELUNG DER FLÄCHEN.]\end{center}
\noindent\hspace*{1.2em}Die ganz allgemeine Auflösung des Problems der Abwickelung der Flächen ist folgende:

1) Die Natur einer krummen Fläche wird dadurch gegeben, dass $z$ als endliche Function von $x,y$ vorgestellt wird; die Differentiation gebe
\[
dz=pdx+qdy.
\]

2) Man setze
\[
t=\frac{1}{\BareRoot{(pp+qq+1)}}
\]
\noindent und nehme an, dass aus der Differentiation einer beliebigen Function von $t,T$ hervorgeht
\[
udt+UdT,
\]
\noindent wo $u,U$ gegebene Functionen von $t$ und $T$ sein werden.

Durch Elimination werden also $T,U$ Functionen von $t,u$ und wenn
\[
\operatorname{tang}u=\frac{q}{p}
\]
\noindent gesetzt wird, von $x$ und $y$.

3) Man setze nun
\[
\frac{Q}{P}=\operatorname{tang}U,\qquad
T\BareRoot{(1+PP+QQ)}=1,
\]
\noindent so werden $P,Q$ Functionen von $x$ und $y$.

%
\SourceLeaf{455}
\par
4) Man hat nun noch die Gleichung
\[
dZ=PdX+QdY
\]
\noindent zu integriren, wozu noch
\[
dZ^2+dX^2+dY^2=dz^2+dx^2+dy^2
\]
\noindent zu setzen ist.

\Needspace{9\baselineskip}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{1.2em}Wenn man die Coordinaten zweier correspondirender Punkte $P$ und $P^{\prime}$ der auf einander abwickelbaren Flächen $S$ und $S^{\prime}$ als Functionen zweier unabhängig veränderlicher Variabelen $p,q$ dargestellt denkt, so wird das Quadrat des Linienelements dieser Flächen durch den quadratischen Differentialausdruck
\[
dx^2+dy^2+dz^2=dx^{\prime2}+dy^{\prime2}+dz^{\prime2}=Edp^2+2Fdpdq+Gdq^2
\]
\noindent dargestellt. Betrachtet man gleichzeitig die zwei sphärischen Abbildungen dieser Flächen auf die Einheitskugel, bezeichnet durch $\xi,\eta,\zeta$ die Coordinaten des Bildes von $P$, durch $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$ die entsprechenden des Bildes von $P^{\prime}$, und bestimmt die Quadrate der Linienelemente dieser Abbildungen aus den Gleichungen:
\[
\begin{array}{ll}
\xi=\sqrt{1-\zeta^2}\cos u,&\eta=\sqrt{1-\zeta^2}\sin u,\\[4pt]
\xi^{\prime}=\sqrt{1-\zeta^{\prime2}}\cos u^{\prime},&\eta^{\prime}=\sqrt{1-\zeta^{\prime2}}\sin u^{\prime},
\end{array}
\]
\noindent so erhält man:
\[
\begin{aligned}
d\xi^2+d\eta^2+d\zeta^2&=\frac{d\zeta^2}{1-\zeta^2}+(1-\zeta^2)du^2\\[5pt]
d\xi^{\prime2}+d\eta^{\prime2}+d\zeta^{\prime2}&=\frac{d\zeta^{\prime2}}{1-\zeta^{\prime2}}+(1-\zeta^{\prime2})du^{\prime2}.
\end{aligned}
\]

\noindent Führt man die Grössen $\zeta,\zeta^{\prime}$ als diejenigen Variabeln ein, durch welche die Lage der Punkte $P$ und $P^{\prime}$ in $S$ und $S^{\prime}$ bestimmt werden, so folgen die drei nachstehenden Gleichungen:
\[
dx^2+dy^2+dz^2=dx^{\prime2}+dy^{\prime2}+dz^{\prime2}=Ed\zeta^2+2Fd\zeta d\zeta^{\prime}+Gd\zeta^{\prime2}
\]
\[
\begin{aligned}
d\xi^2+d\eta^2+d\zeta^2
&=\frac{d\zeta^2}{1-\zeta^2}+(1-\zeta^2)\left[\frac{\partial u}{\partial\zeta}d\zeta+\frac{\partial u}{\partial\zeta^{\prime}}d\zeta^{\prime}\right]^2\\
&=\mathfrak{E}d\zeta^2+2\mathfrak{F}d\zeta d\zeta^{\prime}+\mathfrak{G}d\zeta^{\prime2}
\end{aligned}
\]
\[
\begin{aligned}
d\xi^{\prime2}+d\eta^{\prime2}+d\zeta^{\prime2}
&=\frac{d\zeta^{\prime2}}{1-\zeta^{\prime2}}+(1-\zeta^{\prime2})\left[\frac{\partial u^{\prime}}{\partial\zeta}d\zeta+\frac{\partial u^{\prime}}{\partial\zeta^{\prime}}d\zeta^{\prime}\right]^2\\
&=\mathfrak{E}^{\prime}d\zeta^2+2\mathfrak{F}^{\prime}d\zeta d\zeta^{\prime}+\mathfrak{G}^{\prime}d\zeta^{\prime2}.
\end{aligned}
\]

\noindent Stellt $k$ den Werth des Krümmungsmasses im Punkte $P$ von $S$ oder im Punkte $P^{\prime}$ von $S^{\prime}$ dar, so gelten ferner die Beziehungen:
\[
\mathfrak{E}\mathfrak{G}-\mathfrak{F}^2=k^2(EG-F^2)=\mathfrak{E}^{\prime}\mathfrak{G}^{\prime}-\mathfrak{F}^{\prime2},
\]

%
\SourceLeaf{456}%
\noindent welche nach Benutzung der durch $\mathfrak{E},\mathfrak{F},\mathfrak{G}$ und $\mathfrak{E}^{\prime},\mathfrak{F}^{\prime},\mathfrak{G}^{\prime}$ bezeichneten Werthe die nachstehende Gleichung herbeiführen:
\[
\left(\frac{\partial u}{\partial\zeta^{\prime}}\right)^2=\left(\frac{\partial u^{\prime}}{\partial\zeta}\right)^2.
\]

\noindent Hiernach wird der lineare Differentialausdruck
\[
ud\zeta\pm u^{\prime}d\zeta^{\prime}=d\varphi
\]
\noindent das totale Differential einer Function $\varphi$ der Variabeln $\zeta,\zeta^{\prime}$ darstellen. Diese Eigenschaft kann jedoch für je zwei auf einander abwickelbare Flächen $S$ und $S^{\prime}$ nur bestehen, wenn das untere Vorzeichen angenommen wird, da bei entgegengesetzter Annahme im Falle des Zusammenfallens von $S$ mit $S^{\prime}$ das Product $2ud\zeta$ für jede Fläche ein Totaldifferential sein müsste, ein Umstand, der nur für developpable Flächen eintritt.

In der vorstehenden Gleichung ist der von \textsc{Gauss} in No.\ 2 gewählte Ausgangspunkt für die allgemeine Lösung des Problems der Deformation enthalten.

Diese Gleichung besteht für je zwei auf einander abwickelbare Flächen $S$ und $S^{\prime}$, aber \textls[140]{nicht nur} für solche.

In welcher Weise \textsc{Gauss} dieselbe für diese allgemeine Lösung zu verwerthen gedachte, lässt sich aus No.\ 4 der Bemerkung nicht ohne weiteres erkennen, und bedarf diese Frage noch weiter eingehender Untersuchungen in Betreff der Eigenschaften der im besondern Fall zu wählenden Function $\varphi$.
\begin{flushright}\textsc{Weingarten}.\end{flushright}

%
\clearpage
\SourceLeaf{457}
\begin{center}\large EINFACHSTE ABLEITUNG DES\\GRUND-LEHRSATZES\end{center}
\begin{center}BETREFFEND\end{center}
\begin{center}\large DIE KÜRZESTEN LINIEN AUF REVOLUTIONSFLÄCHEN.\end{center}
\begin{center}\begin{tabular}{lp{.73\linewidth}}
$P,P^{\prime}$ & zwei Punkte auf einer solchen Fläche\\
$r$ & Länge der kürzesten Linie zwischen $P$ und $P^{\prime}$\\
$A,A^{\prime}$ & Azimuthe derselben in $P$ und $P^{\prime}$,\\
& letztere von Ost nach West gezählt\\
$\varphi,\lambda;\ \varphi^{\prime},\lambda^{\prime}$ & Breite und Länge der Punkte $P,P^{\prime}$\\
$\rho,\rho^{\prime}$ & Halbmesser der Parallelkreise durch $P$ und $P^{\prime}$\\
$R,R^{\prime}$ & Krümmungshalbmesser der Meridiane in diesen Punkten.
\end{tabular}\end{center}
\noindent $r+dr,\ \varphi+d\varphi,\ \lambda+d\lambda,\ \varphi^{\prime}+d\varphi^{\prime},\ \lambda^{\prime}+d\lambda^{\prime}$ Werthe, in welche $r,\varphi,\lambda,\varphi^{\prime},\lambda^{\prime}$ übergehen, indem man anstatt $P,P^{\prime}$ zwei andere ihnen unendlich nahe Punkte substituirt.

Man hat dann
\[
dr=R\cos A.d\varphi-R^{\prime}\cos A^{\prime}.d\varphi^{\prime}-\rho\sin A.d\lambda+\rho^{\prime}\sin A^{\prime}.d\lambda^{\prime}.
\]
\noindent Offenbar wird aber $dr=0$, wenn
\[
d\varphi=0,\qquad d\varphi^{\prime}=0,\qquad d\lambda^{\prime}=d\lambda
\]
\noindent genommen wird. Also
\[
\rho\sin A=\rho^{\prime}\sin A^{\prime}.
\]
\begin{flushright}W. Z. B. W.\end{flushright}
\Needspace{7\baselineskip}
\begin{center}\textbf{BEMERKUNG.}\end{center}
\noindent\hspace*{1.2em}Die vorstehende Notiz, die sich in einem Handbuche befindet, stammt wahrscheinlich aus dem Anfange der vierziger Jahre.
\begin{flushright}\textsc{Stäckel}.\end{flushright}

%
\clearpage
\SourceLeaf{458}
\begin{center}Journal für die reine und angewandte Mathematik herausgegeben von \textsc{Crelle}.\\
Bd. 22. S. 96.\quad Berlin 1841.\end{center}
\begin{center}\textit{Elementare Ableitung eines zuerst von} \textsc{Legendre} \textit{aufgestellten Satzes der sphärischen Trigonometrie.}\end{center}
\noindent\hspace*{1.2em}Sphärische Dreiecke mit kleinen Seiten darf man wie ebene behandeln, wenn man die sphärischen Winkel jeden um den dritten Theil des ganzen sphärischen Excesses vermindert. Die Befugniss dazu lässt sich ganz elementarisch auf folgende Art nachweisen.

Bezeichnet man den ganzen sphärischen Excess eines sphärischen Dreiecks mit $3\omega$; die drei Seiten mit $a,b,c$ und die ihnen gegenüberstehenden sphärischen Winkel mit $A+\omega,B+\omega,C+\omega$; so erhalten ein Paar bekannte Formeln der sphärischen Trigonometrie folgende Gestalt:
\[
\begin{aligned}
\sin\tfrac12 a^2&=\frac{\sin\tfrac32\omega\sin(A-\tfrac12\omega)}{\sin(B+\omega)\sin(C+\omega)}\\[5pt]
\cos\tfrac12 a^2&=\frac{\sin(B-\tfrac12\omega)\sin(C-\tfrac12\omega)}{\sin(B+\omega)\sin(C+\omega)},
\end{aligned}
\]
\noindent aus deren Verbindung folgt
\[
\frac{\sin\tfrac12 a^6}{\cos\tfrac12 a^2}
=\frac{\sin\tfrac32\omega^3\sin(A-\tfrac12\omega)^3}
{\sin(B+\omega)^2\sin(B-\tfrac12\omega)\sin(C+\omega)^2\sin(C-\tfrac12\omega)}.
\]
\noindent Auf gleiche Weise wird
\[
\frac{\sin\tfrac12 b^6}{\cos\tfrac12 b^2}
=\frac{\sin\tfrac32\omega^3\sin(B-\tfrac12\omega)^3}
{\sin(A+\omega)^2\sin(A-\tfrac12\omega)\sin(C+\omega)^2\sin(C-\tfrac12\omega)}.
\]

%
\SourceLeaf{459}
\noindent Indem man diese beiden Gleichungen mit einander dividirt und dann die Quadratwurzel auszieht, ergiebt sich
\[
\frac{\sin\tfrac12 a^3}{\cos\tfrac12 a}.\frac{\cos\tfrac12 b}{\sin\tfrac12 b^3}
=\frac{\sin(A+\omega)\sin(A-\tfrac12\omega)^2}{\sin(B+\omega)\sin(B-\tfrac12\omega)^2}.
\]
\noindent Man kann diese Gleichung auch in die Form setzen
\[
\frac ab=\frac{\sin A}{\sin B}.\mkern6mu{}^3\mkern-4mu\BareRoot{D},
\]
\Needspace{10\baselineskip}
\noindent wo zur Abkürzung $D$ anstatt
\[
\begin{aligned}
&\frac{a^3\cos\tfrac12 a}{8\sin\tfrac12 a^3}.\frac{8\sin\tfrac12 b^3}{b^3\cos\tfrac12 b}\, .\\[5pt]
&\quad\frac{\sin(A+\omega)\sin(A-\tfrac12\omega)^2}{\sin A^3}.\frac{\sin B^3}{\sin(B+\omega)\sin(B-\tfrac12\omega)^2}
\end{aligned}
\]
\noindent geschrieben ist.

Diese Formel ist strenge richtig: man sieht aber sofort, dass wenn $a,b,c$ sehr klein sind, und als Grössen erster Ordnung betrachtet werden, jeder der vier Factoren, aus denen $D$ zusammengesetzt ist, von der Einheit nur um Grössen vierter Ordnung abweicht.

Nach allgemeinern Principien ist dieser Gegenstand abgehandelt und auf die Dreiecke ausgedehnt, die auf irgendwelchen krummen Flächen zwischen kürzesten Linien gebildet werden, in meinen \textit{Disquisitiones generales circa superficies curvas.}

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\providecommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\DittoPair}{,,}
\GaussNewcommand{\IndexHeading}[1]{\par\Needspace{6\baselineskip}\medskip\begin{center}\bfseries #1\end{center}}
\GaussNewcommand{\IndexSubheading}[1]{\par\Needspace{3\baselineskip}\noindent\textit{#1}\par\smallskip}
\def\IndexZero{0}\GaussNewcommand{\IndexLeft}[1]{\def\IndexValue{#1}\ifx\IndexValue\IndexZero\leftskip=0pt\else\setlength{\leftskip}{#1}\fi}
\GaussNewcommand{\IndexRow}[5]{\par\noindent\begin{minipage}{\linewidth}\raggedright\IndexLeft{#1}\hangindent=1em\noindent #2\nobreak\hspace{.4em}\hfill\mbox{#3\quad\makebox[2.5em][c]{#4}\makebox[2em][r]{#5}}\par\end{minipage}\par\smallskip}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Bemerkungen}{orig11-div-460-0}\hypertarget{orig11-div-460-0}{}\zlabel{orig11-div-460-0}\SourceLeaf{460}
\begin{center}\Large\bfseries BEMERKUNGEN ZUM ACHTEN BANDE.\end{center}

Der vorliegende achte Band von \textsc{Gauss}' Werken gibt Ergänzungen zu den drei ersten Bänden und zum vierten Bande mit Ausnahme des geodätischen Theils. Er enthält:

unter den Abtheilungen \textit{Arithmetik, Analysis} und \textit{Numerisches Rechnen} eine Reihe einzelner Notizen und Aufsätze, die sich nachträglich in \textsc{Gauss}' Nachlass vorgefunden haben,

aus der \textit{Wahrscheinlichkeitsrechnung} hauptsächlich eine Anzahl Belege über die Entdeckung der Methode der kleinsten Quadrate;

aus der \textit{Geometrie} Notizen und Briefe, die sich auf die Grundlagen der Geometrie, die Geometria situs, Lehrsätze und Aufgaben aus der elementaren Geometrie, die Verwendung complexer Grössen für die Geometrie und die Theorie der krummen Flächen beziehen.

Die Bearbeitung der Abtheilungen \textit{Arithmetik und Algebra} und \textit{Analysis und Functionentheorie} rührt von Herrn \textsc{Fricke} in Braunschweig, die der Abtheilungen \textit{Numerisches Rechnen} und \textit{Wahrscheinlichkeitsrechnung} von den Herren \textsc{Börsch} und \textsc{Krüger} in Potsdam und die der \textit{geometrischen} Abtheilungen von Herrn \textsc{Stäckel} in Kiel her; die Notiz \textit{Allgemeinste Auflösung des Problems der Abwickelung der Flächen} (Seite 447 bis 449) ist von Herrn \textsc{Weingarten} in Charlottenburg bearbeitet worden.

Die allgemeine Redaction wurde von Herrn \textsc{Brendel} in Göttingen besorgt.

\textsc{Schering}, welcher dem vierten Bande einen Ergänzungsband hinzuzufügen beabsichtigte, hat eine Reihe von Vorarbeiten hinterlassen, hauptsächlich Abschriften aus dem Nachlass und dem Briefwechsel, welche bei der Herausgabe benutzt werden konnten.\hfill\mbox{\textsc{F. Klein.}}

\clearpage\pdfbookmark[0]{Berichtigungen}{orig11-div-461-0}\hypertarget{orig11-div-461-0}{}\zlabel{orig11-div-461-0}\SourceLeaf{461}
\begin{center}\Large\bfseries BERICHTIGUNGEN UND ZUSÄTZE.\end{center}

\noindent Seite 20 in der Fussnote ist statt »Band 9« zu lesen: »Band X«.

\medskip
\noindent\begin{tabular}{@{}l@{\ }c@{\ }c@{\ }c@{\ }c@{\ }c@{\ }l@{\ }c@{\ }l@{}}
Seite 69&in&der&Ueberschrift&ist&vor&»12. December 1813«&einzufügen:&»Göttingen«.\\[.6em]
Seite 90&\DittoPair&\DittoPair&\DittoPair&\DittoPair&\DittoPair&»18. December 1811«&\DittoPair&»Göttingen«.
\end{tabular}

\begingroup\fontsize{10}{12}\selectfont
\clearpage\pdfbookmark[0]{Inhalt}{orig11-div-462-0}\hypertarget{orig11-div-462-0}{}\zlabel{orig11-div-462-0}\SourceLeaf{462}
\begin{center}\Large\textls[200]{INHALT.}\par\medskip\large GAUSS WERKE BAND VIII. NACHTRÄGE ZU BAND I—IV.\end{center}
\IndexHeading{ARITHMETIK UND ALGEBRA.}
\IndexSubheading{Nachlass.}
\IndexRow{0}{Zwei Notizen über die Auflösung der Congruenz $xx+yy+zz\equiv0\ (\mathrm{mod.}\,p)$}{.\,.\,.\,.\,.}{Seite}{3}
\IndexRow{0}{Notizen über cubische und biquadratische Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{5}
\IndexRow{0}{Zur Theorie der cubischen Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{15}
\IndexRow{0}{Fragmente zur Theorie der aus einer Cubikwurzel zu bildenden ganzen algebraischen Zahlen}{}{—}{21}
\IndexRow{0}{Beweis der Irrationalität der Tangenten rationaler Bögen in einer neuen Gestalt}{.\,.\,.\,.}{—}{27}
\IndexRow{0}{Notiz über Auflösung eines speciellen Systems linearer Gleichungen}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{30}
\IndexRow{0}{Mechanischer Satz über die Wurzeln einer ganzen Function $f(x)$ und ihrer Ableitung $f^{\prime}(x)$}{}{—}{32}
\IndexHeading{ANALYSIS UND FUNCTIONENTHEORIE.}
\IndexSubheading{Nachlass.}
\IndexRow{0}{De integratione formulae differentialis $(1+n\cos\varphi)^{\nu}d\varphi$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{35}
\IndexRow{0}{Beweis eines von \textsc{Euler} aufgestellten Satzes über exacte Differentialausdrücke}{.\,.\,.\,.\,.}{—}{65}
\IndexRow{0}{Vier Notizen über Inversion der Potenzreihen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{69}
\IndexRow{0}{Neuer Beweis des \textsc{Lagrange}schen Lehrsatzes}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\IndexRow{0}{\textsc{Lagranges} Lehrsatz, auf möglich lichtvollste Art abgeleitet}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{80}
\IndexRow{0}{Entwickelung von $\dfrac{1}{(h-\cos\varphi)^{\frac32}}$ in die Reihe $A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+\text{etc.}$}{.\,.\,.\,.}{—}{84}
\IndexRow{0}{Schönes Theorem der Wahrscheinlichkeitsrechnung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{88}
\IndexRow{0}{Über das Wesen und die Definition der Functionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{90}
\IndexRow{0}{Untersuchungen über die transcendenten Functionen, die aus dem Integral $\displaystyle\int\dfrac{dx}{\sqrt{1+x^3}}$ ihren Ursprung haben}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{93}
\IndexRow{0}{Inversion des elliptischen Integrals erster Gattung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{96}
\IndexRow{0}{Theorema elegantissimum [das arithmetisch-geometrische Mittel betreffend]}{.\,.\,.\,.\,.\,.}{—}{98}
\IndexRow{0}{Drei Fragmente über elliptische Modulfunctionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{99}
\IndexRow{0}{Weitere Fragmente über das Pentagramma mirificum}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{106}

\clearpage\SourceLeaf{463}
\IndexHeading{NUMERISCHES RECHNEN.}
\IndexSubheading{Anzeige.}
\IndexRow{0}{\textsc{Leonelli}, Logarithmische Supplemente}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{121}
\IndexSubheading{Nachlass.}
\IndexRow{0}{Vorschriften, um den Logarithmen des Sinus eines kleinen Bogens zu finden}{.\,.\,.\,.\,.}{—}{128}
\IndexRow{0}{Interpolation der Cotangenten und Cosecanten kleiner Bögen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\IndexRow{0}{Musterrechnung, um aus $A=p\cos P$, $B=p\sin P$ $p$ und $P$ zu finden}{.\,.\,.\,.\,.\,.\,.}{—}{130}
\IndexHeading{WAHRSCHEINLICHKEITSRECHNUNG.}
\IndexSubheading{Nachlass und Briefwechsel.}
\IndexRow{0}{Zwei Aufgaben aus der Wahrscheinlichkeitsrechnung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{133}
\IndexRow{0}{Zur Geschichte der Entdeckung der Methode der kleinsten Quadrate}{.\,.\,.\,.\,.\,.\,.\,.}{—}{136}
\IndexRow{0}{Kritische Bemerkungen zur Methode der kleinsten Quadrate}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{142}
\IndexRow{0}{Kleinere Beiträge zur Methode der kleinsten Quadrate}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{149}
\IndexRow{0}{Eine Ausgleichsformel für Mortalitätstafeln}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{155}
\IndexHeading{GRUNDLAGEN DER GEOMETRIE.}
\IndexSubheading{Anzeigen, Nachlass und Briefwechsel.}
\IndexRow{0}{Über die ersten Gründe der Geometrie\quad \textsc{Gauss} an \textsc{Bolyai} 1799 Dec. 16.}{.\,.\,.\,.\,.\,.}{—}{159}
\IndexRow{\widthof{Über die ersten Gründe der Geometrie\quad}}{\textsc{Gauss} an \textsc{Bolyai} 1804 Nov. 25.}{.\,.\,.\,.\,.\,.}{—}{160}
\IndexRow{0}{Einige Sätze die ersten Gründe der Geometrie betreffend (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{163}
\IndexRow{0}{Zur Theorie der Parallellinien.\quad \textsc{Gauss} an \textsc{Olbers} 1806 Juli 30.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{165}
\IndexRow{\widthof{Zur Theorie der Parallellinien.\quad}}{Aus \textsc{Schumachers} Tagebuch 1808 Nov.}{.\,.\,.\,.\,.\,.}{—}{165}
\IndexRow{\widthof{Zur Theorie der Parallellinien.\quad}}{Ideen (\textit{Nachlass} 1813)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{166}
\IndexRow{0}{\textsc{Legendres} Theorie der Parallelen:\quad \textsc{Gerling} an \textsc{Gauss} 1816 März 11.}{.\,.\,.\,.\,.\,.\,.}{—}{167}
\IndexRow{\widthof{\textsc{Legendres} Theorie der Parallelen:\quad}}{\textsc{Gauss} an \textsc{Gerling} 1816 April 11.}{.\,.\,.\,.\,.\,.\,.}{—}{168}
\IndexRow{0}{\textsc{Schwab}, Commentatio in primum elementorum Euclidis librum; \textsc{Metternich}, Vollständige Theorie der Parallellinien (\textit{Anzeige} 1816 April 20.)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{170}
\IndexRow{0}{Die transcendente Trigonometrie.\quad \textsc{Wachter} an \textsc{Gauss} 1816 Dec. 12.}{.\,.\,.\,.\,.\,.\,.\,.}{—}{175}
\IndexRow{\widthof{Die transcendente Trigonometrie.\quad}}{\textsc{Gauss} an \textsc{Olbers} 1817 April 28.}{.\,.\,.\,.\,.\,.\,.\,.}{—}{177}
\IndexRow{0}{Astralgeometrie:\quad \textsc{Gerling} an \textsc{Gauss} 1818 Juli 23.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{178}
\IndexRow{\widthof{Astralgeometrie:\quad}}{\textsc{Gauss} an \textsc{Gerling} 1818 Aug. 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{179}
\IndexRow{\widthof{Astralgeometrie:\quad}}{\textsc{Gerling} an \textsc{Gauss} 1819 Jan. 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{179}
\IndexRow{\widthof{Astralgeometrie:\quad}}{\textsc{Gauss} an \textsc{Gerling} 1819 März 16.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{181}
\IndexRow{0}{\textsc{Müller}, Theorie der Parallelen (\textit{Anzeige} 1822 Oct. 28.)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{183}
\IndexRow{0}{Zur Parallelentheorie:\quad \textsc{Gauss} an \textsc{Taurinus} 1824 Nov. 8.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{186}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Olbers} 1827 Mai 3.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{188}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Schumacher} 1827 Oct. 11.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{189}
\IndexRow{0}{Über die Winkel des Dreiecks (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{190}
\IndexRow{0}{Zur Theorie der geraden Linie und der Ebene (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{193}
\IndexRow{0}{Über die ersten Gründe der Geometrie:\quad \textsc{Gauss} an \textsc{Bessel} 1829 Jan. 27.}{.\,.\,.\,.\,.\,.}{—}{200}
\IndexRow{\widthof{Über die ersten Gründe der Geometrie:\quad}}{\textsc{Bessel} an \textsc{Gauss} 1829 Febr. 10.}{.\,.\,.\,.\,.\,.}{—}{201}
\IndexRow{\widthof{Über die ersten Gründe der Geometrie:\quad}}{\textsc{Gauss} an \textsc{Bessel} 1830 April 9.}{.\,.\,.\,.\,.\,.\,.}{—}{201}
\IndexRow{0}{Zur Theorie der Parallellinien (\textit{Nachlass} 1831)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{202}

\clearpage\SourceLeaf{464}
\IndexRow{0}{Zur Parallelentheorie:\quad \textsc{Schumacher} an \textsc{Gauss} 1831 Mai 3.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{210}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Schumacher} 1831 Mai 17.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{212}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Schumacher} an \textsc{Gauss} 1831 Mai 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{213}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Schumacher} an \textsc{Gauss} 1831 Juni 29.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{214}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Schumacher} 1831 Juli 12.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{215}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Schumacher} an \textsc{Gauss} 1831 Juli 19.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{218}
\IndexRow{0}{\textsc{Johann Bolyais} Appendix:\quad \textsc{Gauss} an \textsc{Gerling} 1832 Febr. 14.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{220}
\IndexRow{\widthof{\textsc{Johann Bolyais} Appendix:\quad}}{\textsc{Gauss} an \textsc{W. von Bolyai} 1832 März 6.}{.\,.\,.\,.\,.\,.\,.}{—}{220}
\IndexRow{0}{Zur Astralgeometrie (\textit{Nachlass} 1832)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{226}
\IndexRow{0}{\textsc{Lübsens} Parallelentheorie:\quad \textsc{Schumacher} an \textsc{Gauss} 1835 Dec. 31.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{230}
\IndexRow{\widthof{\textsc{Lübsens} Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Schumacher} 1836 Jan. 2.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{230}
\IndexRow{0}{Volumenbestimmungen in der Nichteuklidischen Geometrie (\textit{Brief} 1841 und \textit{Nachlass})}{.}{—}{232}
\IndexRow{0}{\textsc{Bolyai} und \textsc{Lobatschewsky} (\textit{Briefe} 1843—1846)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{234}
\IndexRow{0}{Congruenz und Symmetrie (\textit{Briefe} 1813 und 1844—1846)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{240}
\IndexRow{0}{Theorem aus der Sphärologie (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{250}
\IndexRow{0}{Die sphärische und die Nichteuklidische Geometrie (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{255}
\IndexRow{0}{Über die Summe der Aussenwinkel eines Polygons:\quad \textsc{Gauss} an \textsc{Gerling} 1846 Oct. 2.}{.\,.\,.}{—}{266}
\IndexRow{0}{Metaphysik der Geometrie (\textit{Aus} \textsc{Sartorius von Waltershausen}, \textit{Gauss zum Gedächtniss})}{}{—}{267}
\IndexHeading{GEOMETRIA SITUS.}
\IndexSubheading{Nachlass.}
\IndexRow{0}{Zur Geometria situs}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{271}
\IndexRow{0}{Zur Geometrie der Lage, für zwei Raumdimensionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{282}
\IndexHeading{AUFGABEN UND LEHRSÄTZE DER ELEMENTAREN GEOMETRIE ANGEHÖRIG.}
\IndexSubheading{Nachlass und Briefwechsel.}
\IndexRow{0}{Zur sphärischen Trigonometrie}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{289}
\IndexRow{0}{Geometrischer Ort der Spitze des sphärischen Dreiecks auf gegebener Basis mit gegebenem Inhalt}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{292}
\IndexRow{0}{Zu \textsc{Möbius}' barycentrischem Calcul}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{295}
\IndexHeading{VERWENDUNG COMPLEXER GRÖSSEN FÜR DIE GEOMETRIE.}
\IndexSubheading{Nachlass und Briefwechsel.}
\IndexRow{0}{Das Dreieck}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{303}
\IndexRow{0}{\textsc{Pothenots} Aufgabe und das Viereck}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{307}
\IndexRow{0}{Der Kreis}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{335}
\IndexRow{0}{Die Kegelschnitte}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{339}
\IndexRow{0}{Projection des Würfels}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{345}
\IndexRow{0}{Geometrische Seite der ternären Formen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{348}
\IndexRow{0}{Die Kugel}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{351}
\IndexRow{0}{Mutationen des Raumes}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{357}

\clearpage\SourceLeaf{465}
\IndexHeading{THEORIE DER KRUMMEN FLÄCHEN.}
\IndexSubheading{Nachlass und Briefwechsel.}
\IndexRow{0}{Praecepta generalissima pro inveniendis centris circuli osculantis ad quodvis curvae datae punctum datum}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{365}
\IndexRow{0}{Die Oberfläche des Ellipsoids}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{367}
\IndexRow{0}{Conforme Abbildung. Krümmungsmass}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{370}
\IndexRow{0}{Flächentreue Abbildung einer Ebene auf eine andere Ebene}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{373}
\IndexRow{0}{Stand meiner Untersuchung über die Umformung der Flächen 1822 Dec. 13.}{.\,.\,.\,.\,.}{—}{374}
\IndexRow{0}{Die Seitenkrümmung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{386}
\IndexRow{0}{Generalisirung des \textsc{Legendre}schen Theorems}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{397}
\IndexRow{0}{Zur Transformation der Flächen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{405}
\IndexRow{0}{Neue allgemeine Untersuchungen über die krummen Flächen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{408}
\IndexRow{0}{Abwickelungsfähige Flächen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{444}
\IndexRow{0}{Zur Theorie des Krümmungsmaasses}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{446}
\IndexRow{0}{Allgemeinste Auflösung des Problems der Abwickelung der Flächen}{.\,.\,.\,.\,.\,.\,.\,.}{—}{447}
\IndexRow{0}{Einfachste Ableitung des Grundlehrsatzes betreffend die kürzesten Linien auf Revolutionsflächen}{}{—}{450}
\IndexSubheading{Aufsatz.}
\IndexRow{0}{Elementare Ableitung eines zuerst von \textsc{Legendre} aufgestellten Satzes der sphärischen Trigonometrie}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{451}
\bigskip
\IndexRow{0}{\textit{Bemerkungen zum achten Bande}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{453}
\IndexRow{0}{\textit{Berichtigungen und Zusätze}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{454}
\bigskip\begin{center}\small Göttingen, Druck der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).\end{center}

\clearpage\endgroup
\SourceLeaf{466}%

\clearpage\pdfbookmark[0]{Verlagsanzeige}{orig11-div-467-0}\hypertarget{orig11-div-467-0}{}\zlabel{orig11-div-467-0}\SourceLeaf{467}
\begin{center}
{\Large\textls[140]{C. F. GAUSS WERKE}}\par\medskip
HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\par
ZU GÖTTINGEN.\par\medskip
IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG.
\end{center}

\IndexHeading{A. AUSGABE AUF DRUCKPAPIER.}
\noindent\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}l@{\quad}r@{\quad}p{.84\linewidth}@{}}
Band&I.&DISQUISITIONES ARITHMETICAE. Zweiter Abdruck. 1870. Preis Mk. 20.—.\\[.3em]
&II.&HÖHERE ARITHMETIK. Zweiter Abdruck. 1876. Preis Mk. 20.—.\\[.3em]
&&Nachträge zum ersten Abdruck des zweiten Bandes. 1876. Preis Mk. 2.—.\\[.3em]
&III.&ANALYSIS. Zweiter Abdruck. 1876. Preis Mk. 20.—.\\[.3em]
&IV.&WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE. Zweiter Abdruck. 1880. Preis Mk. 25.—.\\[.3em]
&V.&MATHEMATISCHE PHYSIK. Zweiter Abdruck. 1877. Preis Mk. 25.—.\\[.3em]
&VI.&ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE. 1874. Preis Mk. 3\SourceUncertain{8}{3}.—.\\[.3em]
&VIII.&ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE. (Nachträge zu Band I—IV.) 1900. Preis Mk. 24.—.
\end{tabular}\end{adjustbox}

\medskip\noindent Die Bände VII, IX, X nebst einem Generalregister befinden sich in Vorbereitung.

\IndexHeading{B. AUSGABE AUF SCHREIBPAPIER.}
\noindent Band I—VI (nur vollständig abzugeben). Preis Mk. 180.—.\par
\noindent Band VIII. Preis Mk. 30.—.

\bigskip
Berichte über den Stand der Herausgabe von \textsc{Gauss}' Werken werden, von 1898 beginnend, alljährlich in den Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mittheilungen) veröffentlicht.

\bigskip\begin{center}
{\large\textls[200]{GÖTTINGEN}}\par\medskip
GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-BUCHDRUCKEREI\par\medskip
W. FR. KAESTNER.
\end{center}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}\pagestyle{plain}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}%
  \ifcsname GaussBookmark#1\endcsname\csname GaussBookmark#1\endcsname\fi}
\GaussNewcommand{\HistoricalNote}[3]{#1\begingroup\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\expandafter\def\csname GaussBookmark2\endcsname{\pdfbookmark[0]{Historical titles and portrait}{work-2}}
\expandafter\def\csname GaussBookmark8\endcsname{\pdfbookmark[0]{Arithmetic and algebra}{work-8}}
\expandafter\def\csname GaussBookmark10\endcsname{\pdfbookmark[1]{Two notes on solving a congruence}{work-10}}
\expandafter\def\csname GaussBookmark12\endcsname{\pdfbookmark[1]{Notes on cubic and biquadratic residues}{work-12}}
\expandafter\def\csname GaussBookmark22\endcsname{\pdfbookmark[1]{On the theory of cubic residues}{work-22}}
\expandafter\def\csname GaussBookmark28\endcsname{\pdfbookmark[1]{Fragments on algebraic integers formed from a cube root}{work-28}}
\expandafter\def\csname GaussBookmark34\endcsname{\pdfbookmark[1]{Proof of the irrationality of the tangents of rational arcs}{work-34}}
\expandafter\def\csname GaussBookmark37\endcsname{\pdfbookmark[1]{Note on a particular system of linear equations}{work-37}}
\expandafter\def\csname GaussBookmark39\endcsname{\pdfbookmark[1]{Mechanical theorem on the roots of a polynomial}{work-39}}
\expandafter\def\csname GaussBookmark40\endcsname{\pdfbookmark[0]{Analysis and theory of functions}{work-40}}
\expandafter\def\csname GaussBookmark42\endcsname{\pdfbookmark[1]{On the integration of the differential formula}{work-42}}
\expandafter\def\csname GaussBookmark72\endcsname{\pdfbookmark[1]{Proof of a theorem of Euler on exact differential expressions}{work-72}}
\expandafter\def\csname GaussBookmark76\endcsname{\pdfbookmark[1]{Four notes on the inversion of power series}{work-76}}
\expandafter\def\csname GaussBookmark83\endcsname{\pdfbookmark[1]{A new proof of Lagrange’s theorem}{work-83}}
\expandafter\def\csname GaussBookmark87\endcsname{\pdfbookmark[1]{Lagrange’s theorem derived as clearly as possible}{work-87}}
\expandafter\def\csname GaussBookmark91\endcsname{\pdfbookmark[1]{Expansion in a cosine series}{work-91}}
\expandafter\def\csname GaussBookmark95\endcsname{\pdfbookmark[1]{A beautiful theorem in probability theory}{work-95}}
\expandafter\def\csname GaussBookmark97\endcsname{\pdfbookmark[1]{On the nature and definition of functions}{work-97}}
\expandafter\def\csname GaussBookmark100\endcsname{\pdfbookmark[1]{Investigations on transcendental functions arising from an integral}{work-100}}
\expandafter\def\csname GaussBookmark103\endcsname{\pdfbookmark[1]{Inversion of the elliptic integral of the first kind}{work-103}}
\expandafter\def\csname GaussBookmark105\endcsname{\pdfbookmark[1]{A most elegant theorem}{work-105}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Historical titles and portrait}{en01-div-2-0}\hypertarget{en01-div-2-0}{}\zlabel{en01-div-2-0}\SourceLeaf{2}
\thispagestyle{empty}
\begin{center}
\vspace*{1em}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{2em}
{\LARGE WORKS\par}
\vspace{2em}
{\large\textls[180]{EIGHTH VOLUME}\par}
\vspace{5em}
EDITED\par
\medskip
BY THE\par
\medskip
ROYAL SOCIETY OF SCIENCES\par
\medskip
AT\par
\medskip
\textls[180]{GÖTTINGEN}\par
\vfill
SOLD ON COMMISSION BY B. G. TEUBNER IN LEIPZIG\par
\medskip
1900.
\end{center}
\clearpage

\SourceLeaf{3}

\SourceLeaf{4}
\thispagestyle{empty}
\vspace*{12em}
\begin{center}
{\Large WORKS OF CARL FRIEDRICH GAUSS\par}
\vspace{2em}
\textls[120]{VOLUME VIII.}
\end{center}
\clearpage

\SourceLeaf{5}

\SourceLeaf{6}
\thispagestyle{empty}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{1em}
{\LARGE WORKS\par}
\vspace{1em}
{\large\textls[180]{EIGHTH VOLUME.}\par}
\medskip
\includegraphics[height=1.93231in]{en01_gauss_title_vignette_1870.jpg}\par
\medskip
EDITED\par
\smallskip
BY THE\par
\smallskip
ROYAL SOCIETY OF SCIENCES\par
\smallskip
AT\par
\smallskip
\textls[180]{GÖTTINGEN.}\par
\medskip
SOLD ON COMMISSION BY B. G. TEUBNER IN LEIPZIG.\par
\medskip
1900.
\end{center}
\clearpage

\SourceLeaf{7}

\begin{center}\large About this edition\end{center}
\noindent Carl Friedrich Gauss, \emph{Werke}, Volume VIII, Göttingen, 1900. [W8]
The Royal Society of Sciences at Göttingen issued the historical edition.
The historical editorial credits include Robert Fricke, Börsch, Krüger, Stäckel, Weingarten, Brendel, and F. Klein.

\noindent This reader contains the historical title matter and portrait and the complete
Arithmetic and Algebra division, with its notes and remarks. This reader includes all of Analysis, including the modular-function and Pentagramma mirificum fragments, and the complete Numerical Calculation and Probability Theory divisions. The complete Foundations of Geometry, Geometria Situs, and Elementary Geometry divisions include the posthumous papers, correspondence, notices, and signed remarks that belong to them. The reader also includes the complete divisions on complex quantities in geometry and the theory of curved surfaces, followed by the historical remarks, corrections, contents, and publisher’s notice. The signed remarks retain their historical authorship. The cropped right-hand portion of historical p. 95 follows the alternative photograph from Kyushu University. The relationship between the photographed copies remains undetermined. References to pages
in the text refer to the historical edition.

\noindent English translation and typesetting by OpenAI GPT-6.1 Sol (max).
Original-language transcription and editable mathematical drawings by OpenAI GPT-6 Astra (max).
The unsigned title vignette is from the \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{1870 second printing of \textit{Werke} I} [W1], digitized from the University of California Libraries copy. The same design appears on the \href{https://gdz.sub.uni-goettingen.de/id/PPN236010751}{1900 Göttingen title leaf} [W8]. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0} [PDM].
\clearpage

\pdfbookmark[0]{Arithmetic and algebra}{en01-div-8-0}\hypertarget{en01-div-8-0}{}\zlabel{en01-div-8-0}\SourceLeaf{8}
\thispagestyle{empty}
\vspace*{12em}
\begin{center}
{\Large ARITHMETIC AND ALGEBRA.\par}
\vspace{2em}
SUPPLEMENTS TO VOLUMES I--III.
\end{center}
\clearpage

\SourceLeaf{9}

\pdfbookmark[1]{Two notes on solving a congruence}{en01-div-10-0}\SourceLeaf{10}
\begin{center}
{\Large POSTHUMOUS PAPERS.\par}
\bigskip
[TWO NOTES ON SOLVING THE CONGRUENCE
\[
xx+yy+zz\equiv 0\quad(\mathrm{mod.}\ p).]
\]
\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{\parindent}Every representation of a number divisible by the prime number $p$ as a sum of four squares $=aa+bb+cc+dd$ corresponds to a solution of the congruence
\[
xx+yy+zz\equiv 0\quad(\mathrm{mod.}\ p).
\]
\noindent Altogether there are $pp$ such solutions. On removing the one solution $x\equiv0$, $y\equiv0$, $z\equiv0$, the remaining $pp-1$ fall into $p+1$ classes if one counts $x=\xi$, $y=\eta$, $z=\zeta$ and $x\equiv k\xi$, $y\equiv k\eta$, $z\equiv k\zeta$ as belonging to a single class.

For the following are proportional
\[
\begin{array}{c|c|c|c}
x & aa+bb & -ad-bc & bd-ac\\
y & ac+bd & ab-cd & aa+dd\\
z & ad-bc & aa+cc & -ab-cd
\end{array}
\]
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}All solutions of the congruence
\[
1+xx+yy\equiv0\quad(\mathrm{mod.}\ p)
\]
\noindent are sought.
\clearpage

\SourceLeaf{11}
They are also the solutions of the congruence
\[
1+(x+iy)^{p+1}\equiv0\quad\text{for}\quad p\equiv3\quad(\mathrm{mod.}\ 4).
\]
\par\indent From one value $x+iy$ one obtains them all by substituting for $u$ all values\\
$0,1,2,3,\, .\, .\, .,p-1$, using the formula\HistoricalNote{[*)]}{[*)}{The following formulas appear alongside this derivation in the manuscript:]
\[
1-xx\equiv yy,\qquad x=1-uy,\qquad 2u-uuy=y
\]
\[
\frac{1-uu}{1+uu}=x,\qquad\frac{2u}{1+uu}=y,
\]
\noindent [which explain the role of the additional factor $\dfrac{uu-1+2iu}{uu+1}$.]}
\[
(x+iy)\left(\frac{uu-1+2iu}{uu+1}\right)\quad\text{or}\quad\frac{(x+iy)(u+i)}{u-i}.
\]
\par\indent For $p\equiv1\ (\mathrm{mod.}\ 4)=aa+bb$, the formula $\dfrac{b}{a}.\dfrac{u+i}{u-i}$ contains all values of $x+iy$, where the only excluded values of $u$ are $\dfrac{a}{b}$ and $\dfrac{b}{a}$.

\clearpage\pdfbookmark[1]{Notes on cubic and biquadratic residues}{en01-div-12-0}\SourceLeaf{12}
\begin{center}\bfseries [NOTES ON CUBIC AND BIQUADRATIC RESIDUES.]\end{center}
\begin{center}[1.]\par\smallskip A most elegant observation made by induction.\end{center}
\noindent\hspace*{\parindent}2 is a cubic residue or nonresidue of the prime $p$ of the form $3n+1$, according as $p$ can be represented by the form
\[xx+27yy\qquad\text{or}\qquad4xx+2xy+7yy.\]
\par\noindent\hspace*{\parindent}3 is a residue or nonresidue, according as $p$ can be represented by
\[\begin{aligned} &xx+243yy\quad\text{or}\quad4xx+2xy+61yy\\
\text{or}\quad&7xx+6xy+36yy\quad\text{or}\quad9xx+6xy+28yy.\end{aligned}\]
\par\noindent\hspace*{\parindent}5 is a $\left.
\begin{array}{l}\text{Residue}\\\text{Nonresidue}\end{array}\right\}$ if $p$ is represented
\begingroup\small
\[\text{by }\left\{\begin{array}{l}(1,0,675),\ (25,0,27),\ (13,1,52),\ (4,1,169)\\
(7,2,97),\ (9,3,76),\ (19,3,36),\ (25,5,28),\ (25,10,31),\ (27,9,28).\end{array}\right.\]
\endgroup
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}A criterion for determining whether the number $m$ is a cubic residue of the prime $p$ of the form $3n+1$.

Let
\[4p=aa+27bb\]

\noindent\unskip\SourceLeaf{13}Then the following holds
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlll@{}}
& &$m\ R\ p$&$m\ N\ p$\\
1)&$m=2$, if&$b$ even&$b$ odd\\
2)&$m=3$&$b$ divis. by 3&\\
3)&\multicolumn{3}{l}{$m={}$ another prime, if $\dfrac{a+b\sqrt{-27}}{a-b\sqrt{-27}}$ a cubic residue of $m$}\\[5pt]
4)&\multicolumn{3}{l}{$m=6$, if either $2b$ or $a+b$ or $a-b$ divis. by 12}\\
5)&\multicolumn{3}{l}{$m=10$, if either $2b$ or $2a$ or $a\pm3b$ or $a\pm9b$ divis. by 20}\\
6)&$m=12$&\multicolumn{2}{l}{$2b,\qquad a+5b,\qquad a-5b$ by 12}\\
7)&$m=15$&\multicolumn{2}{l}{$b,\qquad 3a+5b,\qquad a\pm b,\qquad a\pm2b$ by 15}\\
8)&$m=20$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm b,\qquad a\pm7b$ by 20}\\
9)&$m=45$&\multicolumn{2}{l}{$b,\qquad3a+5b,\qquad a\pm4b,\qquad a\pm7b$ by 15}\\
10)&$m=14$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm5b,\qquad a\pm11b$ by 28}\\
11)&$m=28$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm3b,\qquad a\pm9b$ by 28.}
\end{tabular}\end{center}
\medskip
\par\noindent\hspace*{\parindent}A criterion by which one can determine whether the number $m$ is a biquadratic residue of the prime $p$ of the form $4n+1$.

Let
\[p=aa+4bb\]
\Needspace{17\baselineskip}
\noindent Then $m\ R\ p$ if
\begin{center}\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rlll@{}}
1)&$m=-1$ if&$b$ even&$\pm4$ if $b$ even\\
2)&$m=\pm2$ if&$b$ divis. by 4&$-4$ generally\\
3)&$m=+3$ if&$b$ or $a+3b$ by 6&\\
4)&$m=-3$ if&$b$ by 3&\\
5)&$m=+5$ if&$b$ by 5&\\
6)&$m=-5$ if&$b$ or $a+5b$ by 10&\\
7)&$m=+6$&\multicolumn{2}{l}{$b,\qquad2a+3b,\qquad a\pm b$ by 12}\\
8)&$m=-6$&\multicolumn{2}{l}{$b,\qquad2a+3b,\qquad a\pm5b$ by 12}\\
9)&$m=+7$&\multicolumn{2}{l}{$2a+7b,\qquad b,\qquad a\pm5b$ by 14}
\end{tabular}\end{center}

\SourceLeaf{14}
\begin{center}\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rll@{}}
10)&$m=-7$&$a,\qquad b$ by 7\\
11)&$m=+10$ if&$2a+5b,\qquad b,\qquad a\pm7b$ by 20\\
12)&$m=-10$&$2a+5b,\qquad b,\qquad a\pm3b$ by 20\\
13)&$m=+11$&$2a+11b,\qquad b,\qquad2a\pm3b,\qquad a\pm b$ by 22\\
14)&$m=-11$&$b,\qquad a\pm4b$ by 11.
\end{tabular}\end{center}
\begin{center}[3.]\par\smallskip Cubic residues.\end{center}
\noindent\hspace*{\parindent}$p$ a prime of the form $3m+1$
\[4p=aa+27bb,\]
\par\noindent\hspace*{\parindent}$q$ another prime of the form $3n\pm1$
\[(a+3b\sqrt{-3})^{\frac{q\mp1}{3}}\equiv A\pm B\sqrt{-3}.\]
\par\noindent\hspace*{\parindent}Now there are three cases
\[\begin{array}{rlll}
\text{I.}&B\equiv0\quad\;(\mathrm{mod.}\ q).&\text{Then }q^{\frac{p-1}{3}}\equiv1&\;(\mathrm{mod.}\ p).\\[5pt]
\text{II.}&B\equiv A\quad\;(\mathrm{mod.}\ q).&\text{Then }q^{\frac{p-1}{3}}\equiv-\tfrac12-\tfrac12\dfrac{a}{3b}&\;(\mathrm{mod.}\ p).\\[5pt]
\text{III.}&B\equiv-A\quad\;(\mathrm{mod.}\ q).&\text{Then }q^{\frac{p-1}{3}}\equiv-\tfrac12+\tfrac12\dfrac{a}{3b}&\;(\mathrm{mod.}\ p).
\end{array}\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}First example.\qquad $\begin{array}[t]{ll}p=13,&q=5\\a=5,&b=1\end{array}$
\[(5+3\sqrt{-3})^2=-2+30\sqrt{-3},\quad B\equiv0\ \mathrm{mod.}\ 5\ \text{thus Case I}\]
\[5^4=625\equiv1.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Second example.\qquad $\begin{array}[t]{ll}p=19,&q=5\\a=7,&b=1\end{array}$
\[(7+3\sqrt{-3})^2=22+42\sqrt{-3},\quad B\equiv-A\ \text{thus Case III}\]
\[5^6\equiv7\quad\mathrm{mod.}\ 19,\qquad42\equiv-3+7\quad\mathrm{mod.}\ 19.\]

\Needspace{9\baselineskip}
\noindent\SourceLeaf{15}\hspace*{\parindent}Third example.\qquad $\begin{array}[t]{ll}p=7,&q=5\\a=1,&b=1\end{array}$
\[(1+3\sqrt{-3})^2=-26+6\sqrt{-3},\quad B\equiv+A\quad\mathrm{mod.}\ 5\quad\text{Case II}\]
\[5^2\equiv4,\qquad24\equiv-3-1\quad\mathrm{mod.}\ 7.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Fourth example.\qquad $p=13,\qquad q=11$
\[(5+3\sqrt{-3})^4=-2696-120\sqrt{-3},\quad A\equiv-1,\quad B=120\equiv-1\]
\[11^4\equiv3,\qquad18+3\equiv-5\quad\mathrm{mod.}\ 13\quad\text{Case II.}\]
\begin{center}Biquadratic residues.\end{center}
\noindent\hspace*{\parindent}$p$ a prime of the form $4n+1$
\[p=aa+4bb,\]
\par\noindent\hspace*{\parindent}$q$ a prime of the form $4n\pm1$
\[(a+2b\sqrt{-1})^{\frac{q\mp1}{4}}=A\pm B\sqrt{-1}.\]
\par\noindent\hspace*{\parindent}Now there are four cases
\[\begin{array}{rll}
\text{I.}&B\equiv0\ (\mathrm{mod.}\ q),&(\pm q)^{\frac{p-1}{4}}\equiv1\ (\mathrm{mod.}\ p).\\[4pt]
\text{II.}&A\equiv0&(\pm q)^{\frac{p-1}{4}}\equiv-1.\\[4pt]
\text{III.}&A\equiv B&(\pm q)^{\frac{p-1}{4}}\equiv-\dfrac{a}{2b}.\\[8pt]
\text{IV.}&A\equiv-B&(\pm q)^{\frac{p-1}{4}}\equiv\dfrac{a}{2b}.
\end{array}\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}First example.\qquad $\begin{array}[t]{ll}p=13,&q=5\\a=3,&b=1\end{array}$
\[(3+2\sqrt{-1})^1=3+2\sqrt{-1},\quad A\equiv-B\quad\text{Case IV}\]
\[5^3\equiv8\equiv\dfrac{3}{2.b}.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Second example.\qquad $p=13,\qquad q=7$
\[(3+2\sqrt{-1})^2=5+12\sqrt{-1},\quad A\equiv-B\quad\text{Case IV}\]
\[(-7)^3\equiv8\equiv\dfrac{3}{2.b}.\]

\Needspace{9\baselineskip}
\noindent\SourceLeaf{16}\hspace*{\parindent}Third example.\qquad $p=13,\qquad q=11$
\[(3+2\sqrt{-1})^3=-9+46\sqrt{-1},\quad A\equiv-B\quad\text{Case IV}\]
\[(-11)^3\equiv8\equiv\dfrac{3}{2.b}.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Fourth example.\qquad $p=17,\qquad q=11$
\[(1+4\sqrt{-1})^3=-47-52\sqrt{-1},\quad-47=A,\quad+52=B\]
\[A\equiv B\quad\text{Case III}\]
\[(-11)^4\equiv4\equiv-\tfrac14.\]
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}Let $p$ be a prime, $n$ a prime $=3m+1$, $R$ a root of the equation $x^3-1=0$, $r$ a root of the equation $r^n-1=0$, and $g$ a primitive root mod. $n$.
\[r+Rr^g+R^2r^{g^2}+R^3r^{g^3}+\ldots+R^{n-2}r^{g^{n-2}}=P,\]
\[P^3=\tfrac12 n(M+N\sqrt{-27}),\]
\noindent where
\[M\equiv1\ (\mathrm{mod.}\ 3),\qquad0\equiv M+3N(g^m-g^{2m})\ (\mathrm{mod.}\ n)\]
\[3k=M+2\]
\[a=\tfrac19(n+1+M)\]
\[b-c=N.\]
\[P^{pp}\equiv r^{pp}+Rr^{ppg}+\ldots\equiv P(R^{\mathrm{ind.}\,p})\]
\begingroup\footnotesize
\[\begin{array}{r@{}l|c}
&1&0\\[3pt]
\{\tfrac12 n(M+N\sqrt{-27})\}^{\frac13(pp-1)}\equiv{}&-\tfrac12+\tfrac12\sqrt{-3}\ (\mathrm{mod.}\ p)&\mathrm{ind.}\ p\equiv1\ (\mathrm{mod.}\ 3)\\[3pt]
&-\tfrac12-\tfrac12\sqrt{-3}&2
\end{array}\]
\endgroup
\[4n=(M+N\sqrt{-27})(M-N\sqrt{-27})\]
\[\dfrac{M}{3N}\equiv g^{2m}-g^m,\qquad-1\equiv g^{2m}+g^m\]
\begingroup\footnotesize
\[\begin{array}{r@{}l|c}
&1&1\\[3pt]
\left\{\dfrac{M-N\sqrt{-27}}{M+N\sqrt{-27}}\right\}^{\frac13(pp-1)}\equiv{}&-\tfrac12+\tfrac12\sqrt{-3}\ (\mathrm{mod.}\ p)&p^{\frac13(n-1)}\equiv-\tfrac12-\tfrac12\dfrac{M}{3N}\ (\mathrm{mod.}\ n)\\[5pt]
&-\tfrac12-\tfrac12\sqrt{-3}&-\tfrac12+\tfrac12\dfrac{M}{3N}
\end{array}\]
\endgroup

\SourceLeaf{17}
\[P^4\equiv PR^{\mathrm{ind.}\,2}\]
\[\tfrac12 M+\tfrac32 N(R-R^2)=\tfrac12(M+3N)+3NR\]
\[\begin{array}{r@{}l|cc}
&1&\tfrac12(M+3N)\ \text{odd}&3N\ \text{even}\\[4pt]
2^{\frac13(n-1)}\equiv{}&-\tfrac12+\tfrac12\dfrac{M}{3N}\ (\mathrm{mod.}\ n)&\text{odd}&\text{odd}\\[5pt]
&-\tfrac12-\tfrac12\dfrac{M}{3N}&\text{even}&\text{odd.}
\end{array}\]
\begin{center}For the cubic residue 3.\end{center}
\[\begin{aligned}
p^3&=m(a-1)+\{m+(a-1)^2+bb+cc\}p\\
&\qquad+\{(a-1)b+bc+ac\}p^{\prime}\\
&\qquad+\{(a-1)c+ab+bc\}p^{\prime\prime}\\
&=A+Bp+Cp^{\prime}+Dp^{\prime\prime}.
\end{aligned}\]
\noindent Now
\[\begin{array}{rl}1)&aa+bb+cc=ab+ac+bc+a\\2)&a+b+c=m\\3)&3k-2=M\\4)&4a=kk+3NN\\5)&4n=(3k-2)^2+27NN\\6)&4m=3kk-4k+9NN.\end{array}\]
\noindent It follows that
\[\begin{aligned}A&\equiv0\quad\;(\mathrm{mod.}\ 3)\\ B&=\tfrac13(mm-a)-a+m+1\\ C&=\tfrac13(mm-a)-b\\D&=\tfrac13(mm-a)-c\end{aligned}\]
\[\begin{aligned}\tfrac43(mm-a)&\equiv-2k^3+kk-NN\quad\;(\mathrm{mod.}\ 3)\\
&\equiv kk+k-NN\quad\;(\mathrm{mod.}\ 3)\\
&\equiv4a-4m-NN\quad\;(\mathrm{mod.}\ 3).\end{aligned}\]

\noindent\unskip\SourceLeaf{18}Thus
\[\begin{aligned}B&\equiv-NN+1\equiv-(b-c)^2+1\\C&\equiv-NN+b-c\equiv-(b-c)^2+b-c\\D&\equiv-NN-(b-c)\equiv-(b-c)^2-(b-c)\end{aligned}\]
\[\begin{array}{rrrr}
b-c\equiv0&B\equiv1&C\equiv0&D\equiv0\\1&0&0&1\\2&0&1&0.
\end{array}\]
\par\noindent\hspace*{\parindent}Thus, if 3 is a residue modulo $n$, then $N$ is divisible by 3.
\Needspace{10\baselineskip}
\begingroup\small
\begin{center}REMARKS ON THE PRECEDING NOTES CONCERNING CUBIC AND BIQUADRATIC RESIDUES.\end{center}
\noindent\hspace*{\parindent}The note [1] was written by \textsc{Gauss} on the endpaper of the binding of his own copy of the Disquisitiones arithmeticae. The statements under [2] are found in a notebook headed »Uraniae sacrum«, and the two general theorems [3] follow two pages later in the same notebook. The derivations under [4] are taken from several loose slips of paper.

\textsc{Gauss} states at the beginning of his Commentatio prima on the theory of biquadratic residues that in 1805 he began to investigate the theory of cubic and biquadratic residues. In the notebook mentioned above, the derivations given here under [2] and [3] immediately follow notes dated 1804. The »Observatio venustissima« [1], which is less far-reaching than the »Criterien« [2] and [3], can hardly postdate them. We are therefore likely dealing here with \textsc{Gauss}'s earliest investigations and hence with the earliest records of the higher reciprocity laws altogether.

The criteria, like the Observatio, are presumably results of induction. Yet it is very remarkable that the factorization of the quadratic form $aa+27bb$ into its two complex factors, and thus of the number $p$ into its two complex prime divisors, already appears here in the criteria. This had already opened the way for \textsc{Gauss} later to put at least the biquadratic reciprocity law into its simplest form. Incidentally, in certain approaches to proving the general cubic reciprocity law (see the notes immediately following), which in any case date from before 1809, \textsc{Gauss} proceeded, at least at the outset, using rational numbers alone.

The statement made at the beginning of [2] under 3) can be deduced as a special case of the first general theorem under [3]. The latter directly yields the reciprocity law in its most general and simplest form if $p=3m+1$ and $q=3n-1$. For the cubic character of the prime divisor $\pi_1=\dfrac{a+3b\sqrt{-3}}{2}$ with respect to $q$ is given by
\[\left[\frac{\pi_1}{q}\right]\equiv(A-B\sqrt{-3})^{q-1}\quad\;(\mathrm{mod.}\ q)\]

\noindent\unskip\SourceLeaf{19}with the expression congruent to either 1, $\rho$, or $\rho^2$ modulo $q$, where $\rho$ denotes the root of unity
$\dfrac{-1+i\sqrt{3}}{2}$. Now, since in the domain of complex integers formed from $\rho$ the solutions
of the congruence $x^{q-1}\equiv 1\;(\mathrm{mod.}\ q)$ are the $(q-1)$ rational integer residues distinct from 0 modulo $q$,
the division into three cases made by \textsc{Gauss} by means of the congruences $B\equiv 0$, $B\equiv A$, $B\equiv -A\;(\mathrm{mod.}\ q)$ amounts to saying that the cubic character $\left[\dfrac{\pi_1}{q}\right]$ equals 1, $\rho$, or $\rho^2$, respectively. In the other case $q=3n+1$,
the simplest expression of the reciprocity law has yet to be reached here, because the factorization of
$q$ into its prime divisors has yet to be carried out. The connection between \textsc{Gauss}'s theorem and the reciprocity law is as follows.

If the factorizations of the rational primes $p, q$ into their primary prime factors are given by
\[ p=\pi_1.\pi_2,\qquad q=\varkappa_1.\varkappa_2,\qquad \pi_k^{\prime}=2\pi_k=a\pm 3b\sqrt{-3}, \]
then one must set
\[
\left.\begin{array}{l}
\left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho^{\varepsilon_1}\equiv {\pi_1^{\prime}}^{\frac{q-1}{3}}\equiv A+B\rho-B\rho^2 \\[2mm]
\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right]=\rho^{\varepsilon_2}\equiv {\pi_2^{\prime}}^{\frac{q-1}{3}}\equiv A-B\rho+B\rho^2
\end{array}\right\}(\mathrm{mod.}\ \varkappa_1).
\]

\noindent \textsc{Gauss}'s division into three cases then agrees with the following division
\[
\text{I.}\quad \varepsilon_1\equiv \varepsilon_2 (\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
\[
\text{II.}\quad \varepsilon_1\equiv \varepsilon_2+1\;(\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
\[
\text{III.}\quad \varepsilon_1\equiv \varepsilon_2-1\;(\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho^2\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
where in the last three equations $\pi_k$ can evidently also take the place of $\pi_k^{\prime}$. Indeed, if e.\,g.
case II holds, then adding and subtracting the above congruences with respect to the modulus $\varkappa_1$ gives
\[
2A\equiv \rho^{\varepsilon_2}(1+\rho)\equiv -\rho^{\varepsilon_2-1},\qquad 2B\equiv -\rho^{\varepsilon_2-1}\qquad\;(\mathrm{mod.}\ \varkappa_1),
\]
so that $(A-B)$ is divisible by $\varkappa_1$ and hence, being a rational number, also by $q$. Thus we do indeed have $B\equiv A\;(\mathrm{mod.}\ q)$. The reciprocity law now gives
\[
\left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\pi_1}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\varkappa_1}{\pi_1}\right],
\]
\[
\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\pi_2}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\varkappa_1}{\pi_2}\right],
\]
so that in case II we further obtain
\[
\left[\dfrac{\varkappa_1}{\pi_1}\right]=\rho\left[\dfrac{\varkappa_1}{\pi_2}\right]=\rho\left[\dfrac{\varkappa_2}{\pi_1}\right]^2,\qquad
\left[\dfrac{\varkappa_1}{\pi_1}\right].\left[\dfrac{\varkappa_2}{\pi_1}\right]=\left[\dfrac{q}{\pi_1}\right]=\rho,
\]
\[
\left[\dfrac{q}{\pi_1}\right]\equiv q^{\frac{p-1}{3}}\equiv -\tfrac12+\tfrac12\sqrt{-3}\equiv -\tfrac12-\tfrac12\dfrac{a}{3b}\qquad\;(\mathrm{mod.}\ \pi_1).
\]
But if the rational number satisfies $q^{\frac{p-1}{3}}+\tfrac12+\tfrac12\dfrac{a}{3b}\equiv 0 \mathrm{mod.}\ \pi_1$, then it is also divisible by $\pi_2$ and hence by $p$.
This gives the congruence stated under II by \textsc{Gauss} with respect to the modulus $p$.
Cases I and III are handled in the same way.

\SourceLeaf{20}

Reversing the preceding derivation shows that from \textsc{Gauss}'s statements, in the
case $q=3n+1$, one can first infer the proportion
\[
\left[\dfrac{\varkappa_1}{\pi_1}\right]:\left[\dfrac{\pi_1}{\varkappa_1}\right]=\left[\dfrac{\varkappa_1}{\pi_2}\right]:\left[\dfrac{\pi_2}{\varkappa_1}\right]
\]
Applying once more the law expressed in this proportion, one finds
\[
\dfrac{\left[\dfrac{\varkappa_1}{\pi_1}\right]}{\left[\dfrac{\pi_1}{\varkappa_1}\right]}=\dfrac{\left[\dfrac{\varkappa_2}{\pi_1}\right]}{\left[\dfrac{\pi_1}{\varkappa_2}\right]}=\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]^2}{\left[\dfrac{\pi_2}{\varkappa_1}\right]^2}
\quad\text{and hence}\quad
\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]}{\left[\dfrac{\pi_2}{\varkappa_1}\right]}=\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]^3}{\left[\dfrac{\pi_2}{\varkappa_1}\right]^2}.
\]
Since $\left[\dfrac{\varkappa_1}{\pi_2}\right]=\left[\dfrac{\pi_2}{\varkappa_1}\right]$ follows from this, the general reciprocity law in its simplest form is, for $q=3n+1$ as well, implicitly contained in \textsc{Gauss}'s statements.

The notes in which \textsc{Gauss} proved his cubic reciprocity theorems are collected under [4]. Since these notes come from several undated loose slips, the date of the proofs in question cannot be determined with certainty. It is
likely, however, that the derivations were carried out soon after he obtained the »Observatio« and the »Criterien«,
for their line of reasoning is very closely connected with the first statements under [2]
and, moreover, with Art. 358 of the Disquisitiones arithmeticae. On the other hand, \textsc{Gauss}, by his own
account\HistoricalNote{\textsuperscript{*)}}{*)}{See Art. 33 of the treatise »Summatio quarumdam serierum singularium«, presented to the Göttingen Society on 24 August 1808.}, was in any case in possession, before the middle of 1808, of the sixth proof of the quadratic
reciprocity law. That proof is the one most closely related to the proofs under consideration here.

\textsc{Gauss}'s proof of the cubic reciprocity law is based on cyclotomy. The
individual formulas under [4] can either be taken directly from Art. 358 of the Disquisitiones arithmeticae or at least be derived with very little effort from the developments given there.
The congruence
\[
P^{pp}\equiv r^{pp}+Rr^{ppg}+\ldots\equiv P(R^{\mathrm{ind.}\,p})
\]
is modulo $p$ and arises from the fact that all polynomial coefficients of the power $pp$ other than 1 are divisible by $p$. The distinction between the cases
\[
\left\{\dfrac{M-N\sqrt{-27}}{M+N\sqrt{-27}}\right\}^{\frac13(pp-1)}\equiv 1,\quad -\tfrac12+\tfrac12\sqrt{-3},\quad -\tfrac12-\tfrac12\sqrt{-3}\qquad\;(\mathrm{mod.}\ p)
\]
corresponds exactly, for both $p=3m-1$ and $p=3m+1$, to the distinction made above under I, II and III,
namely $B\equiv 0\;(\mathrm{mod.}\ q)$, etc. The correspondence between those three congruences and the following
\[
p^{\frac13(n-1)}\equiv 1,\quad -\tfrac12-\tfrac12\dfrac{M}{3N},\quad -\tfrac12+\tfrac12\dfrac{M}{3N}\qquad\;(\mathrm{mod.}\ n),
\]
as developed in [4], therefore already contains a complete proof of \textsc{Gauss}'s statements
and thus implicitly of the general cubic reciprocity law.

The further discussion under [4] concerns the criteria for 2 and 3 to be cubic residues.
As for 3 as a cubic residue, it suffices to note that (using the notation in [4])
$p^3\equiv p, p^{\prime}$ or $p^{\prime\prime}\;(\mathrm{mod.}\ 3)$ holds according to whether ind.\,$3\equiv 0, 1$ or $2\;(\mathrm{mod.}\ 3)$ holds. The condition
$N\equiv 0\;(\mathrm{mod.}\ 3)$ for 3 to be a cubic residue modulo $n$ then follows directly from the concluding statements of [4].

\SourceLeaf{21}

The Observatio can easily be derived from the Criterien. For\,example, for 3 to be a cubic residue,
the condition $N\equiv 0\;(\mathrm{mod.}\ 3)$ was just obtained and is likewise stated under [2]. If $M$ and $N$
are even, put
\[ M=2x,\qquad N=6y, \]
so that $4n=M^2+27N^2$ implies that $n$ is representable by the quadratic form of determinant $-243$
\[ n=x^2+243y^2 \]
with integers $x, y$. Conversely, the possibility of such a representation of $n$
implies the validity of the congruence $N\equiv 0\;(\mathrm{mod.}\ 3)$. If $M$ and $N$ are odd, choose the appropriate sign and put
\[ M\pm\dfrac{N}{3}=4x,\qquad \mp\dfrac{N}{3}=y, \]
which gives the representation
\[ n=4x^2+2xy+61y^2. \]
Conversely, this formula would imply $N\equiv 0\;(\mathrm{mod.}\ 3)$, so that 3 is a cubic residue
modulo $n$ if and only if $n$ is representable by one of the forms $(1,0,243)$, $(4,1,61)$.

Mr. R. \textsc{Dedekind}, to whom I owe several very helpful conversations on the subjects in question,
drew my attention to the fact that, in the case where
3 is a cubic nonresidue modulo $n$, \textsc{Gauss}'s statements are not quite complete. There are altogether nine classes of primitive forms of the first kind of determinant $D=-243$, whose reduced forms are the following
\[ (1,0,243),\quad (4,\pm1,61),\quad (13,\pm2,19),\quad (7,\pm3,36),\quad (9,\pm3,28). \]
In [1] the forms $(13,\pm2,19)$ are missing. The theorem must therefore state that 3 is a cubic
nonresidue modulo $n$ if and only if $n$ admits a representation in one of the forms
\[ n=13xx+4xy+19yy, \]
\[ n=7xx+6xy+36yy, \]
\[ n=9xx+6xy+28yy. \]
These representations can always be obtained by choosing the appropriate sign in the following transformations
\[ \text{I. If } M\equiv N\equiv 1\;(\mathrm{mod.}\ 2),\quad M\pm 7N\equiv 0\;(\mathrm{mod.}\ 12), \]
\[ M=5x+7y,\qquad \pm N=x-y. \]
\[ \text{II. If } M\equiv N\equiv 1\;(\mathrm{mod.}\ 2),\quad M\pm 7N\equiv 6\;(\mathrm{mod.}\ 12), \]
\[ M=x+6y,\qquad \mp N=x. \]
\[ \text{III. If } M\equiv N\equiv 0\;(\mathrm{mod.}\ 2),\quad M\pm N\equiv 0\;(\mathrm{mod.}\ 3), \]
\[ M=6x+2y,\qquad \mp N=2y. \]
\par\noindent\hspace*{\parindent}The statements about the number 5 given under 1 follow in a similar way from the residue criterion
$MN\equiv 0\;(\mathrm{mod.}\ 5)$.

It should also be noted that the original of note [1] contains a table extending to 223 of the primes $p=3n+1$ modulo which the numbers 2, 3, 5, 7 are cubic residues.

\hfill \textsc{Fricke.}

\endgroup

\clearpage\pdfbookmark[1]{On the theory of cubic residues}{en01-div-22-0}\SourceLeaf{22}
\begin{center}
\bfseries ON THE THEORY OF CUBIC RESIDUES.
\end{center}

\begin{center}
[1.]
\end{center}

\[ p=mm+3nn \text{ a prime number.} \]

\noindent\hspace*{\parindent}For any integer indivisible by $p$, denoted by $x$, let
\[
\left[\dfrac{2mx}{p}\right]=\alpha,\qquad \left[\dfrac{(3n-m)x}{p}\right]=\beta,\qquad \left[\dfrac{(-3n-m)x}{p}\right]=\gamma.
\]
\noindent As is readily seen, this makes
\[
\dfrac{2mx}{p}-\alpha+\dfrac{(3n-m)x}{p}-\beta+\dfrac{(-3n-m)x}{p}-\gamma
\]
the sum of three proper fractions, so it must lie strictly between the limits
0 and 3. Since this same sum is evidently $=-\alpha-\beta-\gamma$, and hence an integer,
its only possible values are $+1$ and $+2$.
Thus either
\[ \alpha+\beta+\gamma=-1\quad\text{or}\quad \alpha+\beta+\gamma=-2. \]

\noindent It follows further that the three quantities $\alpha, \beta, \gamma$ cannot all be congruent
to one another modulo 3. Among the differences $\alpha-\beta$, $\beta-\gamma$,
$\gamma-\alpha$ there will therefore be at least one (and for that very reason at least one more,

\SourceLeaf{23}
since the sum of them all is $=0$) that is not $\equiv 0$. Nor can the quantities
$\alpha, \beta, \gamma$ all be incongruent to one another, for then they would be congruent,
in some order, to the numbers $0, 1, 2$, so their sum would be divisible by
$3$. Among the differences $\alpha-\beta$,
$\beta-\gamma$, $\gamma-\alpha$ there is therefore exactly one that is
$\equiv 0$. Thus there are three mutually exclusive cases:

\[
\text{I.} \quad \text{If } \beta \equiv \gamma \quad(\mathrm{mod.}\ 3)
\]
\[
\text{II.} \quad \text{If } \gamma \equiv \alpha \quad(\mathrm{mod.}\ 3)
\]
\[
\text{III.} \quad \text{If } \alpha \equiv \beta \quad(\mathrm{mod.}\ 3).
\]

Which of these three cases occurs depends on $x$. Accordingly, we divide
all numbers indivisible by $p$ into three classes. We put the numbers for
which the first case occurs into the first class, those for which the second
occurs into the second, and those for which the third occurs into the third.

\textls[100]{First Theorem:} All numbers congruent modulo $p$ belong to
one and the same class.

\textls[100]{Second Theorem:} Numbers of equal magnitude and opposite signs
belong to the same class.

It is clear from this that one need only classify the numbers $1, 2, 3, \ldots,
\frac{1}{2}(p-1)$
to be able to classify all the others at once.

\textls[100]{Third Theorem:} The numbers $(3n-m)x$ and $2mx$ belong to two
consecutive classes.

\textls[100]{Fourth Theorem:} Thus if $\dfrac{2n-m}{3m} \equiv f$, so that

\[
1+f+ff \equiv 0 \quad(\mathrm{mod.}\ p), \qquad 1 \equiv f^3 \quad(\mathrm{mod.}\ p),
\]
\noindent then $x$ and the residues of $fx$ and $ffx$ belong to
three consecutive classes in reverse order.

\clearpage\SourceLeaf{24}
\begin{center}\textls[100]{Examples of the classification.}\end{center}

\begingroup\small
\[p = 7 = 4+3, \qquad 4,\quad 1,\quad -5\]
\begin{center}
}
\end{center}
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}1. Every polynomial is $\equiv \alpha+\beta x \quad(\mathrm{mod.}\ 1+x+xx)$.

2. Composite and prime polynomials modulo $(1+x+xx)$.

3. $P \equiv Q \quad(\mathrm{mod.}\ 1+x+xx,\ R)$,
if $P-Q$ can be decomposed into the sum of two multiples, one of $1+x+xx$ and one of $R$.

4. If $R \equiv R^{\prime} \quad(\mathrm{mod.}\ 1+x+xx)$, then all congruences modulo
$1+x+xx$, $R$ also hold modulo $1+x+xx$, $R^{\prime}$.

5. If then $R^{\prime} = \alpha+\beta x$, the least residue of
$(P-Q)(\alpha+\beta xx)$ mod. $(1+x+xx)$ must be divisible by
$(\alpha\alpha-\alpha\beta+\beta\beta)$.

6. Rule for prime and composite polynomials.

7. There are altogether $\alpha\alpha-\alpha\beta+\beta\beta$ incongruent
polynomials mod. $(1+x+xx,\ \alpha+\beta x)$, which are congruent to the numbers $1, 2, \ldots,
\alpha\alpha-\alpha\beta+\beta\beta$.

8. Common divisors mod. $(1+x+xx)$.

9. The number $\alpha\alpha-\alpha\beta+\beta\beta$ as determinant of the polynomials
that are $\equiv \alpha+\beta x$ (mod. $1+x+xx$).

\SourceLeaf{26}
10. If $\xi$ is a prime polynomial mod. $(1+x+xx)$ and its determinant is $=D$,
then in general

\[
\zeta^D \equiv \zeta \quad(\mathrm{mod.}\ 1+x+xx,\ \xi).
\]

11. Quadratic and cubic residues modulo $\ldots$

12. If $P$ is a cubic residue of $\xi$, then:

\[
P^{\frac{1}{3}(D-1)} \equiv 1 \quad(\mathrm{mod.}\ 1+x+xx,\ \xi).
\]

\Needspace{8\baselineskip}\begingroup\small
\begin{center}
\textbf{REMARKS ON THE DEVELOPMENTS »ON THE THEORY OF CUBIC} 
\textbf{RESIDUES«.}
\end{center}
\noindent\hspace*{\parindent}\textsc{Gauss} attempted here to extend his third proof of
the law of quadratic reciprocity to cubic residues. The first approach concerns
only the domain of rational integers and uses the following basic idea:

If the prime number satisfies $p \equiv 1 \quad(\mathrm{mod.}\ 3)$, then the congruence $x^3 \equiv 1
\quad(\mathrm{mod.}\ p)$
has three distinct roots. Let one that differs from $1$ be called $f$.
In the system of all $p-1$ integers incongruent modulo $p$ and relatively prime to
$p$, the three numbers $1, f, f^2$ form, under multiplication, a subgroup of index
$\dfrac{p-1}{3}$. For this subgroup we may choose, in any of the many possible ways, a system of
representatives $S$ consisting of the numbers $\alpha_1, \alpha_2,
\ldots, \alpha_{\frac{p-1}{3}}$. What characterizes these
numbers is that the congruence $\alpha_i \equiv f^{\pm1}\alpha_k
\quad(\mathrm{mod.}\ p)$ cannot hold for any two indices $i, k$.
Now define the systems $S^{\prime}$ and $S^{\prime\prime}$, each containing $\dfrac{p-1}{3}$ numbers
$\beta, \gamma$, by

\[
\beta_i \equiv f\alpha_i, \qquad \gamma_i \equiv f^2\alpha_i \quad(\mathrm{mod.}\ p),
\]
\noindent and the $(p-1)$ numbers $\alpha, \beta, \gamma$ exhaust precisely the complete
system of residues\hfill\\
$1, 2, \ldots, {p-1} \quad(\mathrm{mod.}\ p)$.

If $a$ is any number indivisible by $p$, then

\[
a^{\frac{p-1}{3}} \equiv f^{\lambda} \equiv \left[\frac{a}{p}\right] \quad(\mathrm{mod.}\ p)
\]
\noindent is the »cubic character« of $a$ with respect to $p$, where
$\lambda = 0, 1$ or $2$.

For a theorem on this cubic character, form the
$\dfrac{p-1}{3}$ products $a\alpha_1, a\alpha_2, \ldots
a\alpha_{\frac{p-1}{3}}$. These numbers evidently again form a system of
representatives, since the congruence $a\alpha_i \equiv
f^{\pm1}a\alpha_k$ would immediately imply $\alpha_i \equiv f^{\pm1}\alpha_k \quad(\mathrm{mod.}\ p)$.
If $\mu$ of the numbers $a\alpha_i$ belong to the system $S^{\prime}$ and $\nu$
to the system $S^{\prime\prime}$, their product mod. $p$ is evidently congruent to
$f^{\mu+2\nu}. \alpha_1\alpha_2\ldots\alpha_{\frac{p-1}{3}}$. This gives the result

\[
\left[\frac{a}{p}\right] \equiv a^{\frac{p-1}{3}} \equiv f^{\mu+2\nu} \quad(\mathrm{mod.}\ p),
\]
\noindent which is the exact analogue of the well-known lemma on which \textsc{Gauss}
based his third proof of the law of quadratic reciprocity.

\SourceLeaf{27}
\textsc{Gauss}'s own discussion concerns a particular division of the
$(p-1)$ residues mod.\ $p$ into three classes $S$, $S^{\prime}$, $S^{\prime\prime}$, using the
representation of $p$ in the form $(mm+3nn)$. The complications involved in
determining the number $f$ in this way presumably kept \textsc{Gauss} from pursuing
the path he had taken here. Indeed, the need to extend the number system to the complex
integers $(a+b\rho)$, where the root of unity that replaces $f$ is
$\rho = \frac{-1+i\sqrt{3}}{2}$ itself, becomes especially compelling at this point.

The investigations in question were certainly carried out before 1809 and
probably followed immediately upon the developments on quadratic residues
mentioned above, which were presented in January 1808 to the Göttingen Society
of Sciences. According to notes in a diary that \textsc{Gauss} kept on his investigations
for many years from the end of March 1796\HistoricalNote{\textsuperscript{*)}}{*)}{Further details about this highly valuable diary will be given in
Vol.\ 9 of the collected works.}, he began a more detailed study of the theory of cubic
and biquadratic residues in mid-February 1807. The replacement of $f$ by
$\rho$ probably followed immediately thereafter, as the original manuscript of the
notes given above shows. It may therefore be assumed that by about the time in
question (1808) \textsc{Gauss} had definitively taken the far-reaching step of
introducing the complex integers.

\textsc{Gauss} also set out, for the complex primes $2-\rho$ and $3-\rho$, the three classes
$S$, $S^{\prime}$, $S^{\prime\prime}$ reproduced above, and likewise did so for the prime divisor
$3-2\rho$ of 19. It is particularly interesting that \textsc{Gauss} gave these considerations
a geometrical form, as he also did for biquadratic residues. The complex integers
$a+b\rho$ give points in the plane that form a rhombic lattice. The lattice points
of any one system $S$ can be confined to a region that, in modern terms, can
be regarded as a domain of discontinuity of an infinite group of linear
substitutions. \textsc{Gauss} made drawings for several cases. The one for the
prime $6-\rho$ is given above. The group in question would be
\[
u^{\prime} = \rho^{\nu} u + (a+b\rho),
\]
where $u$ denotes a complex variable, $\nu = 1, 2, 3$ is to be set, and $a+b\rho$ is to
range over all complex integers satisfying the congruence
\[
a+b\rho \equiv 0 \quad(\mathrm{mod.}\ 6-\rho)
\]
The regions indicated in \textsc{Gauss}'s figure refer to the group enlarged by adding
the substitution $u^{\prime} = \pm u$. The arbitrary choice of the system of representatives
$S$ thus amounts to an arbitrary choice of the region boundaries.
Unfortunately, there is no indication of what \textsc{Gauss} intended by choosing
this particular shape for those boundaries.

The twelve propositions collected under [2] at the end of the notes above
follow directly upon the discussion of the numbers $a+b\rho$ in the original
manuscript. Here the system of all complex integers $a+b\rho$ is replaced
unambiguously by the system obtained by reduction mod.\ $(1+x+xx)$ of all
polynomials in $x$ with rational integer coefficients.
\par\nobreak\noindent\hfill\textsc{Fricke}.\par
\endgroup

\clearpage
\pdfbookmark[1]{Fragments on algebraic integers formed from a cube root}{en01-div-28-0}\SourceLeaf{28}
\begin{center}\large [FRAGMENTS ON THE THEORY OF ALGEBRAIC INTEGERS FORMED FROM A CUBE ROOT.]\end{center}

\begin{center}[1.]\end{center}\par\noindent\hspace*{\parindent}Let
\[
a+b\nu+c\nu\nu = t, \qquad \nu^3 = n,
\]
\noindent and set
\[
a^3+nb^3+nnc^3-3nabc = \varphi t,
\]
\[
(bb-ac)\nu\nu+(ncc-ab)\nu+(aa-nbc) = Ft.
\]
\noindent\textls{Theorem I.}
\[
tFt = \varphi t,
\]
\[
\left.\begin{aligned}
\varphi kt &= k^3 \varphi t \\
Fkt &= kk\,Ft
\end{aligned}\right\}\ \text{if } k \text{ is a number}
\]
\[
\varphi tu = \varphi t . \varphi u, \qquad Ftu = Ft . Fu,
\]
\[
\varphi(Ft) = (\varphi t)^2, \qquad F(Ft) = (\varphi t)\,t.
\]

If the coefficients in $t$ have no common divisor, while those in $Ft$ have a
common divisor $k$, and we set $Ft = kt^{\prime}$, then
\[
F(Ft) = kk\,Ft^{\prime} = t\varphi t
\]%

\SourceLeaf{29}\noindent so $\varphi t$ must be divisible by $kk$, and the coefficients in $Ft^{\prime}$ must be
divisible by $\dfrac{\varphi t}{kk}$.

Let $k$ be the greatest common divisor of the coefficients in $Ft$ and let $Ft = ku$. If
$l$ is the greatest common divisor of the coefficients in $Fu$, then
\[
Fu = lt, \qquad \varphi t = kkl, \qquad \varphi u = kll, \qquad tu = kl.
\]

Furthermore, the coefficients of $\nu\nu$ in $t$, $u$ are relatively prime to $k$, $l$, respectively.
Set $au \equiv v (\mathrm{mod.}\ l)$, where $a$ may be chosen so that the coefficient of $\nu\nu$
in $v$ is 1 and the numerical value satisfies $v < \tfrac{1}{2} l$. Then
\[
tv \equiv atu \equiv akl \equiv 0 (\mathrm{mod.}\ l);
\]
\noindent so we set
\[
\frac{tv}{l} = t^{\prime},
\]
\noindent which gives
\[
\varphi t^{\prime} = \frac{kk\,\varphi v}{ll}
\]
\noindent and for the numerical value we have $t^{\prime} < \tfrac{1}{2} t$.
\begingroup\small
\[
\begin{array}{llll}
t=1,& \varphi t = 1 & & \\
t^{\prime}=v,& \varphi t^{\prime} = A^{\prime}, & l^{\prime} = \frac{A^{\prime}}{(\mathrm{Div.}\,Ft^{\prime})^2}, &
v^{\prime} \equiv a^{\prime}\,\frac{Ft^{\prime}}{\mathrm{Div.}} (\mathrm{mod.}\ l^{\prime}), \\
t^{\prime\prime}=\frac{t^{\prime}v^{\prime}}{l^{\prime}}, & \varphi t^{\prime\prime} = A^{\prime\prime}, & l^{\prime} = \frac{A^{\prime\prime}}{(\mathrm{Div.}\,Ft^{\prime\prime})^2}, & \\
t^{\prime\prime\prime}=\frac{t^{\prime\prime}v^{\prime\prime}}{l^{\prime\prime}}, & \varphi t^{\prime\prime\prime} = A^{\prime\prime\prime}, & l^{\prime\prime\prime} = \frac{A^{\prime\prime\prime}}{(\mathrm{Div.}\,Ft^{\prime\prime\prime})^2}, &
\end{array}
\]
\endgroup
etc.

\Needspace{11\baselineskip}\begin{center}[2.]\end{center}
\[
\begin{gathered}
a^3+nb^3+nnc^3-3nabc = D, \\
n = \nu^3, \\
a+b\nu+c\nu\nu = \Delta,
\end{gathered}
\]
\[
\begin{array}{lll}
bb-ac = A, & C-\nu\nu A = (a-\nu b)\Delta, & CC-nAB = aD, \\
ncc-ab = B, & \nu A - B = (b-\nu c)\Delta, & nAA-BC = bD, \\
aa-nbc = C, & \nu B - C = (\nu\nu c - a)\Delta, & BB-AC = cD.
\end{array}
\]

\SourceLeaf{30}
\[
D = \Delta(\nu\nu A+\nu B+C) = aC+nbA+ncB,
\]
\[
aA+bB+cC = 0 = aB+ncA+bC.
\]
\[
nA^3-B^3 = (bA-cB)D = (b^3-nc^3)D,
\]
\[
nB^3-C^3 = (ncB-aC)D = (nnc^3-a^3)D,
\]
\[
C^3-nnA^3 = (aC-nbA)D = (a^3-nb^3)D.
\]
\[
\Delta^3-3a\Delta^2+3C\Delta-D = 0,
\]
\[
\Delta^3-3\nu b\Delta^2+3\nu\nu A\Delta-D = 0,
\]
\[
\Delta^3-3\nu\nu c\Delta^2+3\nu B\Delta-D = 0.
\]
\[
\begin{aligned}\frac{B}{A} + \frac{C}{B} + \frac{nA}{C} &= 3\nu\\ &\quad + \frac{\Delta\Delta}{ABC}
\Bigl\{a(aA-bB)+\nu b(bB-cC)+\nu\nu c(cC-aA)\Bigr\}.\end{aligned}
\]

\Needspace{8\baselineskip}\begin{center}[3.]\end{center}\par\noindent\hspace*{\parindent}If a number $A$ or a multiple of it is represented by the form
\[
x^3+ny^3+nnz^3-3nxyz
\]
\noindent then $n$ is a cubic residue modulo $A$, and the value is given by
\[
\sqrt[3]{n} (\mathrm{mod.}\ A) \equiv \frac{xx-nyz}{nzz-xy} \equiv \frac{nyy-nxz}{xx-nyz} \equiv
\frac{nzz-xy}{yy-xz}.
\]

\Needspace{18\baselineskip}\begin{center}[4.]\end{center}

\[n=2,\quad D=1\]

\[
\begin{array}{ccc|ccc}
a & b & c & A & B & C \\
-1 & 1 & 0 & 1 & 1 & 1 \\
1 & -2 & 1 & 3 & 4 & 5 \\
1 & 3 & -3 & 12 & 15 & 19 \\
-7 & -2 & 6 & 46 & 58 & 73 \\
19 & -5 & -8 & 177 & 223 & 281 \\
-35 & 24 & 3 & 681 & 858 & 1081 \\
41 & -59 & 21 & 2620 & 3301 & 4159 \\
1 & 100 & -80 & 10080 & 12700 & 16001 \\
-161 & -99 & 180 & 38781 & 48861 & 61561 \\
\end{array}
\]

\Needspace{22\baselineskip}\SourceLeaf{31}
\[
\begin{array}{r|rrr}
n & a & b & c \\
\hline
2 & -1 & 1 & 0 \\
3 & 2 & 0 & -1 \\
4 & 1 & 1 & -1 \\
5 & 1 & -4 & 2 \\
6 & 1 & -6 & 3 \\
7 & 1 & -1 & 0 \\
8 & -2 & 0 & 1 \\
9 & -2 & 0 & 1 \\
10 & 1 & 6 & -3 \\
11 & 1 & 4 & -2 \\
12 & -107 & 33 & 6 \\
13 & 4 & 3 & -2 \\
14 & 1 & 2 & -1 \\
15 & 1 & -30 & 12 \\
16 & 1 & 50 & -20 \\
17 & 18 & -7 & 0 \\
19 & -8 & 3 & 0 \\
37 & 10 & -3 & 0 \\
\end{array}
\]

\Needspace{12\baselineskip}
\begingroup\small

\begin{center}\textbf{REMARKS ON THE FRAGMENTS ON THE THEORY OF ALGEBRAIC INTEGERS
FORMED FROM A CUBE ROOT.}\end{center}\par\noindent\hspace*{\parindent}The developments reproduced here date from about the same time as
the preceding »Zur Theorie der cubischen Reste«. According to a
diary entry, \textsc{Gauss} began the particular investigation of solving the
equation $x^3+ny^3+nnz^3-3nxyz=1$ on 23 Dec. 1808. This provides
further evidence that algebraic integers appeared at such an early
date.

In the language of more recent number theory, the subject here is the integers
of the real cubic field defined by the pure equation $x^3=n$.
Here $t$ denotes an integer of this field, $\varphi t$ the
norm of $t$, and $Ft$ the product, also in the field, of the numbers conjugate to
$t$, which we may call $t_1$, $t_2$.

\[
\varphi t = t t_1 t_2, \qquad Ft = t_1 t_2.
\]

\SourceLeaf{32}\noindent\hspace*{\parindent}The formulas given under [1] as »Theorem I« can readily be seen from this.
It is very probable, though uncertain, that
\textsc{Gauss} used the complex factors $t_1$, $t_2$
to establish them.

What \textsc{Gauss} intended by forming the sequence of numbers $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$,
.\,.\,. is unspecified.

In the developments that follow, $t$, $\varphi t$,
$Ft$ are replaced by the notations $\Delta$, $D$, $\nu\nu A+\nu B+C$. The aim is
to pursue further the relationship between the two numbers $a+b\nu+c\nu\nu$ and
$\nu\nu A+\nu B+C$. According to handwritten notes by
\textsc{Schering}, these formulas can be read off directly from the equations of
»Theorem I«. For\,example, if in

\[
F(Ft) = (\varphi t)\,t
\]

\noindent we substitute the current meanings of $t$, $\varphi t$, and $Ft$, we obtain

\[
F(Ft) = (BB-AC)\nu\nu + (nAA-BC)\nu + (CC-nAB)
\]
\[
(\varphi t)\,t = D(c\nu\nu+b\nu+a),
\]

\noindent and from the identity of the two expressions we obtain

\[
CC-nAB = Da, \qquad nAA-BC = Db, \qquad BB-AC = Dc.
\]

In \textsc{Gauss}'s handwriting, Note [2] also gives the approximate correction

\begin{center}\textit{Correction von $\nu$ à peu près} $= -\dfrac{D^2}{9BCC},$\end{center}

\noindent and the unfinished statement on a ternary form under substitution

\begin{center}\textit{Forma ternaria per subst.}\end{center}
\[
\begin{aligned}
x &= ax^{\prime}+by^{\prime}+cz^{\prime}, \\
y &= ncx^{\prime}+ay^{\prime}+bz^{\prime}, \\
z &= nbx^{\prime}+ncy^{\prime}+az^{\prime},
\end{aligned}
\]

\Needspace{9\baselineskip}\noindent which is to be interpreted as saying that the ternary form

\[
nnx^3+ny^3+z^3-3nxyz
\]

\noindent is transformed by that substitution into

\[
D(nnx^{\prime3}+ny^{\prime3}+z^{\prime3}-3nx^{\prime}y^{\prime}z^{\prime}).
\]

The proposition [3] on cubic residues follows directly from the congruences
established by the preceding formulas.

\[
nA^3-B^3 \equiv 0, \qquad nB^3-C^3 \equiv 0, \qquad C^3-nnA^3 \equiv 0 (\mathrm{mod.}\ D).
\]

Finally, consider the two numerical tables at the end of the fragments. Apart from
the number for $n=8$, namely $-2+\sqrt[3]{64}$, and the two
entries for $n=7$ and $n=9$, which appear to be mere slips of the pen, they
give only numbers $a+b\nu+c\nu\nu$ of norm $\pm 1$,
that\,is, units. In the first table, the one for $n=2$,
$1+\sqrt[3]{2}+\sqrt[3]{4}$ is the fundamental unit of the field, whose first
nine powers are calculated along with their reciprocal units. A written
communication%

\SourceLeaf{33} from Mr \textsc{Mehmke} informed me that \textsc{Gauss}, in the
second table (apart from the three cases mentioned), also gave for the system
of units representable with integer $a$, $b$, $c$
in the form $a+b\nu+c\nu\nu$ the unit
reciprocal to the fundamental unit in each case. In most cases the unit in question is also the
fundamental unit of the field.
Exceptions to this rule occur at $n=16$, where the eighth power of the
fundamental unit is given, and at $n=10$ and $n=19$, for which the
reciprocal fundamental units are as follows.

\[
\frac{7+\sqrt[3]{10}-2\sqrt[3]{100}}{3}, \qquad
\frac{2+2\sqrt[3]{19}-\sqrt[3]{19^2}}{3}.
\]

\par\noindent\hfill\textsc{Fricke.}\par\endgroup

\clearpage
\pdfbookmark[1]{Proof of the irrationality of the tangents of rational arcs}{en01-div-34-0}\SourceLeaf{34}

\begin{center}\large A NEW FORM OF THE PROOF OF THE IRRATIONALITY OF THE TANGENTS OF RATIONAL ARCS.\end{center}

\noindent\hspace*{\parindent}The infinite series

\[
P = 1-\frac{1}{2} . \frac{mm}{nn}+\frac{1}{2.4} . \frac{1}{1.3} . \frac{m^4}{n^4}-\frac{1}{2.4.6} . \frac{1}{1.3.5} . \frac{m^6}{n^6}+\text{and\,so\,on}
\]
\[
\begin{aligned}
P_1 &= \frac{m}{n}-\frac{1}{2} . \frac{1}{1.3} . \frac{m^2}{n^3}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5} . \frac{m^5}{n^5}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7} . \frac{m^7}{n^7}+\text{and\,so\,on}
\end{aligned}
\]
\[
\begin{aligned}
P_2 &= \frac{1}{1.3} . \frac{m^3}{n.n}-\frac{1}{2} . \frac{1}{1.3.5} . \frac{m^5}{n^4}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5.7} . \frac{m^7}{n^6}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7.9} . \frac{m^9}{n^8}+\text{and\,so\,on}
\end{aligned}
\]
\[
\begin{aligned}
P_3 &= \frac{1}{1.3.5} . \frac{m^5}{n^3}-\frac{1}{2} . \frac{1}{1.3.5.7} . \frac{m^7}{n^5}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5.7.9} . \frac{m^9}{n^7}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7.9.11} . \frac{m^{11}}{n^9}+\text{and\,so\,on}
\end{aligned}
\]

\noindent and in general, starting from $\theta = 1$,

\[
\begin{aligned}
P_\theta = {}& \frac{1}{1.3.5\ldots(2\theta-1)} . \frac{m^{2\theta-1}}{n^\theta}
-\frac{1}{2} . \frac{1}{1.3.5\ldots(2\theta+1)} . \frac{m^{2\theta+1}}{n^{\theta+2}}
\\ &\,+\frac{1}{2.4} . \frac{1}{1.3.5\ldots(2\theta+3)} . \frac{m^{2\theta+3}}{n^{\theta+4}}
\\ &\,-\frac{1}{2.4.6} . \frac{1}{1.3.5\ldots(2\theta+5)} . \frac{m^{2\theta+5}}{n^{\theta+6}}+\text{and\,so\,on},
\end{aligned}
\]

\noindent where $m$, $n$ initially denote arbitrary given positive quantities,
all evidently converge, if only after being carried sufficiently far,
and converge faster than any decreasing geometric progression.
Each therefore has a definite finite numerical value.

If the second term of $P_\theta$ is already smaller than the first, or even
equal to it, the third is automatically smaller than the second, the
fourth smaller than the third, and\,so\,on. This case requires only
that $2\theta+1$ be at least $\dfrac{mm}{2nn}$. Then the
value of $P_\theta$ is certainly positive, smaller than the first term, and
greater than the sum of the first two.

\SourceLeaf{35}

The value found for the fraction $\dfrac{P_\theta}{P_{\theta+1}}$ is therefore too small
if we take the first two terms in the numerator and only the first in the
denominator. In other words, the true value of that fraction is greater than
$(2\theta+1) . \dfrac{n}{mm}\left\{1-\dfrac{1}{2(2\theta+1)}\dfrac{mm}{nn}\right\}$ or
$\dfrac{n}{mm}(2\theta+1)-\dfrac{1}{2n}$. 
It follows that $P_\theta, P_{\theta+1}, P_{\theta+2}$ and\,so\,on form a strictly
decreasing infinite sequence of quantities provided $2\theta+1$ is at least
$\dfrac{mm}{n}+\dfrac{mm}{2nn}$. Thus it is impossible for all the terms of the sequence
$P, P_1, P_2, P_3$ and\,so\,on to be proportional to integers. Yet this would
necessarily be the case if $m$ and $n$ were integers and
the first two terms of that sequence, $P, P_1$, stood in a rational
ratio to one another. Indeed, we have

\[
\begin{aligned}
P_2 &= nP_1 - mP\\
P_3 &= 3nP_2 - mmP_1\\
P_4 &= 5nP_3 - mmP_2\\
P_5 &= 7nP_4 - mmP_3\\
&\text{and\,so\,on,}
\end{aligned}
\]
\noindent and in general, from the second formula onward,

\[
P_{\theta+2} = (2\theta+1)nP_{\theta+1} - mmP_\theta.
\]

Clearly in these formulas the quantities $P, P_1, P_2$ and\,so\,on can be
replaced by proportional quantities. If the first two of these were integers,
all the subsequent ones would also be integers, which has just been shown to be impossible.

Therefore, when $m, n$ are integers, the value of the fraction
$\dfrac{P_1}{P}$, which is the tangent of the arc
$\dfrac{m}{n}$, cannot be rational.

\SourceLeaf{36}

\Needspace{8\baselineskip}
\begin{center}\small
REMARKS ON THE PAPER »BEWEIS DER IRRATIONALITÄT DER TANGENTEN
RATIONALER BÖGEN IN EINER NEUEN GESTALT«.
\end{center}
\par\noindent\hspace*{\parindent}The first sound proof that $\operatorname{tg}\dfrac{m}{n}$ is irrational for integers
$m, n$ was given by \textsc{Legendre} in the fourth note of his »Éléments
de géométrie« (1794). The essential ideas of \textsc{Gauss}'s argument agree with
those of \textsc{Legendre}'s proof. What is new is the way
\textsc{Gauss} proves directly from the power series for the $P_\theta$ that these
quantities continue to decrease as $\theta$ increases. On the investigations
by \textsc{Lambert} and \textsc{Legendre} at issue here, especially on the latter's
account in\,the\,cited work, \textsc{Gauss} wrote a critical
discussion, which is omitted here.

Another development, also omitted here, derives from the
recurrence formulas for the $P_\theta$ approximate representations of $\operatorname{tg} m$
as quotients of polynomial functions of $m$. \textsc{Gauss} uses these
representations to calculate approximations to $\tfrac{1}{2}\pi$.

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

\clearpage
\pdfbookmark[1]{Note on a particular system of linear equations}{en01-div-37-0}\SourceLeaf{37}

\begin{center}
\large [NOTE ON SOLVING A PARTICULAR SYSTEM
OF LINEAR EQUATIONS.]
\end{center}

\begin{center}
Problem.
\end{center}

\noindent\hspace*{\parindent}Use the five equations

\[
\begin{aligned}
aP + bQ + cR + dS + eT &= A,\\[3pt]
bP + cQ + dR + eS + aT &= B,\\[3pt]
cP + dQ + eR + aS + bT &= C,\\[3pt]
dP + eQ + aR + bS + cT &= D,\\[3pt]
eP + aQ + bR + cS + dT &= E,
\end{aligned}
\]

\noindent to find the unknowns $P, Q, R, S, T$ from the other quantities.

\Needspace{13\baselineskip}
\begin{center}
Solution.
\end{center}

\noindent\hspace*{\parindent}Determine $p, q, r, s, t$ so that the equations

\[
\begin{aligned}
ap + bq + cr + ds + et &= 1,\\[3pt]
bp + cq + dr + es + at &= 0,\\[3pt]
cp + dq + er + as + bt &= 0,\\[3pt]
dp + eq + ar + bs + ct &= 0,\\[3pt]
ep + aq + br + cs + dt &= 0,
\end{aligned}
\]

\SourceLeaf{38}

\noindent hold. Then

\[
\begin{aligned}
P &= Ap + Bq + Cr + Ds + Et,\\[3pt]
Q &= Aq + Br + Cs + Dt + Ep,\\[3pt]
R &= Ar + Bs + Ct + Dp + Eq,\\[3pt]
S &= As + Bt + Cp + Dq + Er,\\[3pt]
T &= At + Bp + Cq + Dr + Es.
\end{aligned}
\]

\Needspace{19\baselineskip}Proceed as follows. Let $\varepsilon$ be a root of the
equation $x^5=1$. Set

\[
\begin{aligned}
p+q+r+s+t &= \frac{1}{a+b+c+d+e},\\[3pt]
p+q\varepsilon+r\varepsilon\varepsilon+s\varepsilon^3+t\varepsilon^4
  &= \frac{1}{a+b\varepsilon^4+c\varepsilon^3+d\varepsilon\varepsilon+e\varepsilon},\\[3pt]
p+q\varepsilon\varepsilon+r\varepsilon^4+s\varepsilon+t\varepsilon^3
  &= \frac{1}{a+b\varepsilon^3+c\varepsilon+d\varepsilon^4+e\varepsilon\varepsilon},\\[3pt]
p+q\varepsilon^3+r\varepsilon+s\varepsilon^4+t\varepsilon\varepsilon
  &= \frac{1}{a+b\varepsilon\varepsilon+c\varepsilon^4+d\varepsilon+e\varepsilon^3},\\[3pt]
p+q\varepsilon^4+r\varepsilon^3+s\varepsilon\varepsilon+t\varepsilon
  &= \frac{1}{a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4},
\end{aligned}
\]

\noindent from which $p, q, r, s, t$ are easily derived.

\Needspace{16\baselineskip}Specifically, set

\[
\begin{aligned}
&(a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4)
(a+b\varepsilon\varepsilon+c\varepsilon^4+d\varepsilon+e\varepsilon^3)\\
&\quad(a+b\varepsilon^3+c\varepsilon+d\varepsilon^4+e\varepsilon\varepsilon)
\\
&= \mathfrak{A}+\mathfrak{B}\varepsilon+\mathfrak{C}\varepsilon\varepsilon
  +\mathfrak{D}\varepsilon^3+\mathfrak{E}\varepsilon^4,
\end{aligned}
\]
\[
\begin{aligned}
\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\mathfrak{D}+\mathfrak{E} &= \mathfrak{M},\\[3pt]
a+b+c+d+e &= m,\\[3pt]
\mathfrak{A}a+\mathfrak{B}b+\mathfrak{C}c+\mathfrak{D}d+\mathfrak{E}e &= M,\\[3pt]
\frac{M-m\mathfrak{M}}{m(5M-m\mathfrak{M})} &= n.
\end{aligned}
\]

\Needspace{14\baselineskip}Then

\[
\begin{aligned}
p &= \frac{4\mathfrak{A}}{5M-m\mathfrak{M}} + n,\\[3pt]
q &= \frac{4\mathfrak{B}}{5M-m\mathfrak{M}} + n,\\[3pt]
r &= \frac{4\mathfrak{C}}{5M-m\mathfrak{M}} + n,\\[3pt]
s &= \frac{4\mathfrak{D}}{5M-m\mathfrak{M}} + n,\\[3pt]
t &= \frac{4\mathfrak{E}}{5M-m\mathfrak{M}} + n.
\end{aligned}
\]

\clearpage
\pdfbookmark[1]{Mechanical theorem on the roots of a polynomial}{en01-div-39-0}\SourceLeaf{39}

\begin{center}
\textbf{[MECHANICAL THEOREM ON THE ROOTS OF A POLYNOMIAL
$f(x)$ AND ITS DERIVATIVE $f^{\prime}(x)$.]}
\end{center}

\noindent\hspace*{\parindent}If $\begin{array}{c}a,\,b,\,c,\,.\,.,\,m,\,n\\ a^{\prime},\,b^{\prime},\,c^{\prime},\,.\,.,\,m^{\prime}\end{array}$ are the
roots of the equation $\begin{array}{c}f\,x=0\\ f^{\prime}\,x=0,\end{array}$ where $f^{\prime}x=\dfrac{d\,f\,x}{d\,x}$,
and if the same letters denote the corresponding points in the plane, then, if
we imagine at $a,\,b,\,c,\,.\,.,\,m,\,n$ equal repelling or attracting masses whose forces vary inversely
with distance, there is equilibrium at $a^{\prime},\,b^{\prime},\,c^{\prime},\,.\,.,\,m^{\prime}$.

\Needspace{9\baselineskip}
\begin{center}
\textbf{REMARKS ON THE TWO PRECEDING ALGEBRAIC NOTES.}
\end{center}

\noindent\hspace*{\parindent}The first of the two notes given here probably dates from 1826--28. It uses the fifth roots of
unity to solve a system of five linear equations whose determinant has a particularly simple,
symmetric structure. In proving the resulting expressions
for the five quantities $p,\,q,\,r,\,s,\,t$, note
that the norm of the complex number $a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4$
can be expressed in the form $\frac{1}{4}(5M-m\mathfrak{M})$. 

\textsc{Gauss} probably wrote down the second note in 1846. For the proof,
position the plane so that one of the solutions of $f^{\prime}(x)=0$ lies at the origin.
Then

\[
\begin{aligned}
\frac{1}{a}+\frac{1}{b}+\frac{1}{c}+\cdots+\frac{1}{n}&=0,\\[3pt]
\frac{a_0}{a\,a_0}+\frac{b_0}{b\,b_0}+\frac{c_0}{c\,c_0}+\cdots+\frac{n_0}{n\,n_0}&=0,
\end{aligned}
\]

\noindent where $a_0$ is the complex conjugate of $a$, $b_0$ of $b$, and so on. The mechanical interpretation of the
last equation yields \textsc{Gauss}’s theorem.
\par\nobreak\hfill\textsc{Fricke.}\par

\clearpage
\pdfbookmark[0]{Analysis and theory of functions}{en01-div-40-0}\hypertarget{en01-div-40-0}{}\zlabel{en01-div-40-0}\SourceLeaf{40}

\vspace*{4cm}
\begin{center}
\textbf{\Large ANALYSIS AND THEORY OF FUNCTIONS.}

\vspace{1em}
\textbf{SUPPLEMENTS TO VOLUME III.}
\end{center}
\clearpage

\SourceLeaf{41}

\pdfbookmark[1]{On the integration of the differential formula}{en01-div-42-0}\SourceLeaf{42}

\begin{center}
\textbf{POSTHUMOUS PAPERS.}
\end{center}

\begin{center}
\textbf{ON THE INTEGRATION OF THE DIFFERENTIAL FORMULA}\\
$(1+n\cos\varphi)^{\nu}. d\varphi.$
\end{center}

\noindent\hspace*{\parindent}\textls{Preface.} The greater part of the calculus known as integral calculus is carried out by expanding and working with series. The only method you will find in it apart from trial and recalling known differentiations is to expand a given differential quantity into a series whose terms can each be integrated with ease. With a finite series one thereby arrives at an expression complete in every respect. An infinite series represents the sought relation between the unknowns less perfectly. Provided it proceeds in such a way as to permit approximation, which suitable treatment will achieve in most cases, it is rightly considered sufficient for ordinary purposes and equivalent to an equation, if indeed there is one between the given variables. Yet because the terms entering the series are usually lengthy and apparently irregular, it is certainly an arduous task to specify their law by a general expression and to establish that expression by a proof. Both are demanded by the imminent danger of error creeping into a calculation based on mere conjecture made to appear plausible, and by the dignity of science. The present short treatise will furnish an example of such an investigation. It deals with carrying out the integration of the formula $d\varphi(1+n\cos\varphi)^{\nu}$ by series, where $n$ and $\nu$ are specified numbers taken at will. This formula is of outstanding use in physical astronomy and seemed so important to the distinguished \textsc{Euler} that an entire chapter of his Institutionum Calculi Integralis\HistoricalNote{*)}{*)}{Ch. VI, Vol. I.} was unhesitatingly%

\SourceLeaf{43}devoted to it. The law there is expressed with less than full generality. I thought it worth specifying it in more concise notation and deriving it from its true source by a rigorous proof.

First I shall briefly set out some preliminary remarks on a new sign, very useful for expressing the general terms of series. In series, particularly the more complicated ones, it often happens that odd and even terms appear to follow different laws and are then commonly split into two separate series. Such a division cannot be made without lengthening the expression, and it destroys, so to speak, the unity of expression that alone makes an indefinite series tractable. Unless some remedy is provided, it will confine the use of series within narrow limits. The more general method I now propose seems to arise naturally from the method of incorporating into the general term itself the simplest possible difference between even and odd terms of a series, namely that one set is positive and the other negative. Let the general term of a series be $m^{\text{tus}} = Q$. If you want it to be positive when $m$ is even and negative when $m$ is odd, I write it with the factor $(-1)^m$ prefixed. If you prefer the signs to proceed in the opposite order, I prefix $(-1)^{m+1}$\HistoricalNote{*)}{*)}{The distinguished\ \textsc{Kaestner} was kind enough not to withhold his approval of this sign when I proposed it to him. Relying on his authority, I have already used it several times in analytical investigations.}. Likewise, let the general expression for term $m^{\text{ti}}$, when $m$ is even, be $= P$, and when it is odd, be $= Q$, so that $P$ follows a law quite different from that of $Q$. I say that term $m^{\text{tum}}$ will generally be $\frac{1-(-1)^m}{2}Q+\frac{1-(-1)^{m+1}}{2}P$. For in this expression, if $m$ is even, $(-1)^m=1$ gives $\frac{1-(-1)^m}{2}=0$, and $(-1)^{m+1}=-1$ gives $\frac{1-(-1)^{m+1}}{2}=1$, so the first part vanishes and the other becomes $=P$, as required. If $m$ is odd, then $(-1)^{m+1}=1$ and hence $\frac{1-(-1)^{m+1}}{2}=0$, while $(-1)^m=-1$ and therefore $\frac{1-(-1)^m}{2}=1$. The latter part vanishes and the former remains $=Q$, as assumed. To give just one example that makes the usefulness of the notation clear, I shall assume what will be shown below, that an arbitrary power of the cosine of a given angle, e.\,g.\ $\cos\varphi^n$, can always be expanded in a series of cosines of multiples of the same angle. The law is that, when $n$ is even, the series proceeds by even multiples, so that its term $r^{\text{tus}}$, with the coefficient omitted, is $\cos 2r\varphi$. When $n$ is odd, it proceeds by odd multiples and its term is then $r^{\text{tus}} = \cos(2r+1)\varphi$. The general expression can accordingly be given as follows. In the series into which $\cos\varphi^n$ is%

\SourceLeaf{44}expanded, the general term is $r^{\text{tum}} = \cos\left(2r+\frac{1-(-1)^n}{2}\right)\varphi$. For when $n$ is even this form clearly reduces to $\cos 2r\varphi$, and when it is odd it becomes $\cos(2r+1)\varphi$.

In the short treatise itself I used this general notation only in the final formula (\S\,11). It could be profitably applied already in the investigations leading to that formula. I thought I should refrain from using it there, since the additional remarks required on the transformations of such signs when they enter the calculations themselves would have led to undue length and taken me beyond the limits of the treatise. I thought it better to devote a separate investigation to the treatment of such signs when the terms they affect enter lengthy calculations, and to the devices needed to keep those calculations concise.

1. At first the integration of the proposed formula seems very easy to carry out. The given quantity $(1+n\cos\varphi)^\nu$ can, by the binomial theorem, be converted into a series proceeding by successive integral powers of $\cos\varphi$. Then its individual terms, multiplied by $d\varphi$ and integrated, will give the desired result. This is indeed correct, but proceeding in this way leads us to very complicated expressions. Each part of the integral sought will be represented by a rather lengthy series. It is therefore preferable to follow another method, based on the fact that, by the rules of analytical trigonometry, any power of $\cos\varphi$ with a positive integral exponent can be expanded into a very concise series whose terms contain only cosines of multiples of $\varphi$. The proposed task will therefore be carried out by first expressing $(1+n\cos\varphi)^\nu$ as a series proceeding by powers of $\cos\varphi$, then transforming each term of that series, according to the general law established beforehand, into a new series proceeding by cosines of multiples. Finally, from all these series we collect the terms containing the cosine of the same angle. The resulting new series, duly ordered and multiplied by $d\varphi$, can be integrated at once.

2. First, therefore, we must examine the law by which a power of a given cosine is expressed in cosines of multiples of the angle. This investigation is based on the elementary trigonometric formula\HistoricalNote{*)}{*)}{\textsc{Kaestner}, Astron. Abh., Erste Sammlung, I, 10.}, which states that

\SourceLeaf{45}
\[ \cos a \cos b = \tfrac12\cos(a-b)+\tfrac12\cos(a+b). \]

\par\noindent\hspace*{\parindent}Now take $\cos\varphi$, which, multiplied by $\cos\varphi$, gives $\cos\varphi . \cos\varphi$. This product is represented by $\cos\varphi^2$ if we actually multiply, or by $\tfrac12+\tfrac12\cos 2\varphi$ if we resolve it into a sum by the formula just stated. Therefore $\cos\varphi^2 = \tfrac12+\tfrac12\cos 2\varphi$. Proceeding in the same manner to higher powers, we gradually obtain the following formulas

\[ \cos\varphi^3 = \tfrac34\cos\varphi + \tfrac14\cos 3\varphi ; \]
\[ \cos\varphi^4 = \tfrac38 + \tfrac48\cos 2\varphi + \tfrac18\cos 4\varphi ; \]
\[ \cos\varphi^5 = \tfrac{10}{16}\cos\varphi + \tfrac{5}{16}\cos 3\varphi + \tfrac{1}{16}\cos 5\varphi ; \]
\[ \cos\varphi^6 = \tfrac{10}{32} + \tfrac{15}{32}\cos 2\varphi + \tfrac{6}{32}\cos 4\varphi + \tfrac{1}{32}\cos 6\varphi ; \]
\[ \cos\varphi^7 = \tfrac{35}{64}\cos\varphi + \tfrac{21}{64}\cos 3\varphi + \tfrac{7}{64}\cos 5\varphi + \tfrac{1}{64}\cos 7\varphi ; \]
\[ \cos\varphi^8 = \tfrac{35}{128} + \tfrac{56}{128}\cos 2\varphi + \tfrac{28}{128}\cos 4\varphi + \tfrac{8}{128}\cos 6\varphi + \tfrac{1}{128}\cos 8\varphi . \]

\par\noindent The general law is readily derived from these calculations. In even powers of $\cos\varphi$ only cosines of even multiples of $\varphi$ appear, the greatest multiple being determined by the given exponent. In odd powers, by the same rule, cosines of odd multiples appear. The even powers, however, do not follow exactly the same law as the odd powers.

$\alpha$. The initial term in the even powers, which is multiplied by $\cos 0\varphi = 1$, has a coefficient whose denominator, like that of all the others, is a power of 2 with exponent one less than the exponent of the proposed power. The numerator is in substance a binomial coefficient belonging to the proposed power, specifically half of the middle one when the coefficients are set out in order. The other terms have a multiple of $\varphi$ equal to twice the index of the term. In their coefficients they have the same denominator as the initial term, and for numerator a binomial coefficient of the same power, as many places after the one in the initial term as the index of the term indicates. This law can be expressed generally as follows. The series for $\cos\varphi^{2m}$ has the initial term\HistoricalNote{*)}{*)}{\textsc{Euler}'s expression of this law, which is not reduced to binomial coefficients, agrees in substance with the proposed expression but seems less concise.

I hardly need to mention that I always denote binomial coefficients in the manner of \textsc{Hindenburg}, and that, following the distinguished\ \textsc{Kaestner}, I always distinguish the initial term of a series from the subsequent terms.}

\[ \frac{1}{2^{2m-1}} . \frac{{}^{2m}\mathfrak{B}^{(m)}}{2}, \]

\par\noindent\SourceLeaf{46}%
and the general term $r^{\text{tus}}$

\[ = \frac{1}{2^{2m-1}}{}^{2m}\!\mathfrak{B}^{(m+r)}\! . \cos 2r\varphi. \]

$\beta$. Odd powers are found to follow the same law, except that
\noindent the numerator of the initial term contains the whole of the later of the middle binomial coefficients belonging to the given power (for with an odd exponent there are two middle coefficients, and they are equal). The general law of the series is therefore as follows. The series for $\cos\varphi^{2m-1}$ has the
\noindent initial term

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi, \]

\noindent and the general term $r^{\text{tus}}$

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi. \]

3. First let us assume that the proposed law holds for an arbitrary odd power, e.\,g.\ $(2m-1)^{\text{ta}}$, so that we have

\[
\begin{aligned}
\cos\varphi^{2m-1} & = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\cos 3\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+2)}\cos 5\varphi + \text{etc.},
\end{aligned}
\]

\noindent The even power one greater is obtained by multiplying both sides of the equation by $\cos\varphi$. Every term of the series formed in this way contains a product of two cosines, which can readily be resolved into the sum of two cosines by the known theorem. Thus we get

\[
\begin{aligned}
\cos\varphi^{2m} & = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi . \cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\cos 3\varphi . \cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+2)}\cos 5\varphi . \cos\varphi + .\,.\,.
\end{aligned}
\]

\noindent Now since

\[ \cos\varphi\cos\varphi = \tfrac12+\tfrac12\cos 2\varphi, \]

\noindent the initial term becomes

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)} . \tfrac12 +
\frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\frac{\cos 2\varphi}{2}, \]

\noindent and by the same law the first term becomes

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)} . \frac{\cos 2\varphi}{2} +
\frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\frac{\cos 4\varphi}{2}. \]

\par\noindent\SourceLeaf{47}%
\hspace*{\parindent}To begin with, it is clear that the term multiplied by $\cos 0\varphi = 1$, i.\,e. the initial term of the new series, will arise solely from resolving the initial term into a sum. Each of the remaining terms gives a sum whose two parts both contain the cosine of some even multiple of $\varphi$. Thus the initial term of the new series is
\[
\frac{1}{2^{2m-2}} . \frac{1}{2}\,{}^{2m-1}\mathfrak{B}^{(m)}
= \frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m)}.
\]

\par\noindent This binomial coefficient is the later of the middle coefficients of its power. Adding it to the other middle coefficient, to which it is equal, therefore produces the coefficient of the same index for the next higher power. Thus we have
\[
{}^{2m-1}\mathfrak{B}^{(m)} .  2 = {}^{2m}\mathfrak{B}^{(m)},
\]
and the expression may be written as follows. The initial term is
\[
= \frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}.
\]

\par\noindent To work out the general law for the remaining terms, take from\hfill\mbox{}\linebreak $\cos\varphi^{2m-1} . \cos\varphi$
the general term $r^{\text{tus}}$
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi . \cos\varphi.
\]
Since
\[
\cos(2r+1)\varphi . \cos\varphi = \tfrac{1}{2}\cos 2r\varphi + \tfrac{1}{2}\cos(2r+2)\varphi,
\]
this term is resolved into the parts
\[
\frac{1}{2^{2m-2}} . \frac{1}{2} . {}^{2m-1}\mathfrak{B}^{(m+r)}\cos 2r\varphi
+ \frac{1}{2^{2m-2}} . \frac{1}{2} . {}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+2)\varphi.
\]

It is apparent from this that the transformation produces two even multiples from each odd multiple, the next higher and the next lower than the given odd multiple. Thus only cosines of even multiples occur in the new series, and each acquires a coefficient formed from two adjacent coefficients of the assumed series. Indeed, from the transformation performed on term $r^{\text{to}}$ of
\[
\cos\varphi^{2m-1} . \cos\varphi
\]
it is clear that both its first part, already found above,
\[
\frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos 2r\varphi,
\]

\SourceLeaf{48}
and the latter part of the preceding term $(r-1)^{\text{ti}}$,
\[
= \frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m+r-1)}\cos 2r\varphi,
\]
are multiplied by $\cos 2r\varphi$. The other terms yield either lower or higher multiples. Adding these terms therefore gives, in the new series for $\cos\varphi^{2m}$, the general term $r^{\text{tus}}$. Since
\[
{}^{2m-1}\mathfrak{B}^{(m+r)} + {}^{2m-1}\mathfrak{B}^{(m+r-1)} = {}^{2m}\mathfrak{B}^{(m+r)},
\]
it takes the form
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \cos 2r\varphi.
\]

\par\noindent This expression agrees completely with the law assumed below for even powers. It follows that the law holds for an even power as soon as it has been proved for the next lower odd power.

4. Now let the series just derived for $\cos\varphi^{2m}$,
\[
\cos\varphi^{2m} = \frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\cos 2\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+2)}\cos 4\varphi + .\,.\,.
\]
\[
{} + \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi + .\,.\,.
\]
be multiplied by $\cos\varphi$. On one side this gives $\cos\varphi^{2m+1}$, and on the other, except in the initial term, a product of two cosines in each term, to be resolved into two parts as before. Thus the first term
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\cos 2\varphi\cos\varphi
\]
gives the parts
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\frac{1}{2}\cos\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\frac{1}{2}\cos 3\varphi.
\]

\par\noindent Its first part, added to the sole part supplied by the initial term,
\[
\frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}\cos\varphi,
\]
gives the initial term of the new series
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+1)}\cos\varphi.
\]

\par\noindent\SourceLeaf{49}%
\hspace*{\parindent}The general term $r^{\text{tus}}$
\[
= \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi\cos\varphi,
\]
\par\noindent when resolved into parts, gives
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \frac{1}{2}\cos(2r-1)\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \frac{1}{2}\cos(2r+1)\varphi.
\]

\par\noindent Here, therefore, only odd multiples occur, and each term of the given series generates two adjacent ones. If I want term $(r-1)^{\text{tum}}$ of the new series, which is evidently multiplied by $\cos(2r-1)\varphi$, I take the latter part from term $(r-1)^{\text{to}}$ of the expanded series,
\[
= \frac{1}{2^{2m}}\,{}^{2m}\mathfrak{B}^{(m+r-1)}\cos(2r-1)\varphi,
\]
and the former part from term $r^{\text{to}}$,
\[
\frac{1}{2^{2m}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos(2r-1)\varphi
\]
and by adding them obtain
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+r)}\cos(2r-1)\varphi.
\]

\par\noindent Thus for $\cos\varphi^{2m+1}$ the general term $(r-1)^{\text{tus}}$ takes the form proposed here. Or, if you prefer, by substituting for $r$ the value $r+1$, we obtain term
$r^{\text{tus}}$
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+1+r)}\cos(2r+1)\varphi.
\]

\par\noindent It is now apparent that this law, which gives for $\cos\varphi^{2m+1}$ the term $r^{\text{tum}}$, agrees with the law assumed for $\cos\varphi^{2m-1}$ with general term $r^{\text{to}}$,
\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi,
\]
in such a way that the former follows immediately when we replace $m$ with $m+1$ in the latter.

\par\noindent\hspace*{\parindent}It is therefore evident, now that the indefinite progression has been established by proof, that the law is general for both even and odd powers of $\cos\varphi$.

5. Although it does not belong to the proposed investigation, I may note here that the law expressing powers of cosines by multiples of the given angle at once yields a similar law for powers of sines, merely by observing that
$\cos(90^{0}-\varphi) = \sin\varphi$.

\par\noindent\SourceLeaf{50}%
\hspace*{\parindent}Since $\cos\varphi^{2m-1}$ is a series whose initial term is
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\cos\varphi
\]
substituting $90^{0}-\varphi$ for $\varphi$ gives, for $\sin\varphi^{2m-1}$, the initial term
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\sin\varphi
\]
and in general, by the same substitution, for $\sin\varphi^{2m-1}$ the term $r^{\text{tus}}$
\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)(90^{0}-\varphi).
\]
Now
\[
\begin{aligned}
\cos(2r+1)(90^{0}-\varphi) &= \cos\big((2r+1)90^{0} - (2r+1)\varphi\big)\\
&= \cos(2r+1)90^{0} . \cos(2r+1)\varphi\\&\quad + \sin(2r+1)90^{0} . \sin(2r+1)\varphi.
\end{aligned}
\]
and since
\[
\sin(2r+1)90^{0} = (-1)^r, \qquad \cos(2r+1)90^{0} = 0,
\]
this quantity becomes
\[
= (-1)^r\sin(2r+1)\varphi,
\]
and the general term of $\sin\varphi^{2m-1}$, namely $r^{\text{tus}}$, becomes
\[
= \frac{(-1)^r}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\sin(2r+1)\varphi.
\]

If, however, in the series expressing $\cos\varphi^{2m}$ you replace $\varphi$ with $90^{0}-\varphi$, the initial term is unaffected. The general term $r^{\text{tus}}$, which is
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi,
\]
is changed so that it contains
\[
\begin{aligned}
\cos 2r(90^{0}-\varphi) &= \cos(2r\,90^{0} - 2r\varphi)\\
&= \cos 2r\,90^{0} . \cos 2r\varphi + \sin 2r\,90^{0} . \sin 2r\varphi
\end{aligned}
\]
Now
\[
\sin 2r\,90^{0} = 0, \qquad \cos 2r\,90^{0} = (-1)^r,
\]
and so that expression changes into $(-1)^r\cos 2r\varphi$, and for $\sin\varphi^{2m}$ the term $r^{\text{tus}}$ becomes
\[
\frac{(-1)^r}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi.
\]

\par\noindent\SourceLeaf{51}%
\hspace*{\parindent}6. We can now proceed without delay to the proposed objective. Expand $(1+n\cos\varphi)^{\nu}$ by the binomial theorem into a series proceeding by powers of $\cos\varphi$, then resolve each term of this series into a new series proceeding by cosines of multiples of the given angle. Select from these series the terms multiplied by the cosine of the same angle and combine them into a single term. Once the law of the resulting terms is known, the whole task will be virtually complete. In the fundamental series

\[
\begin{aligned}
(1+n\cos\varphi)^{\nu} & = 1 + {}^{\nu}\mathfrak{B}^{(1} n\cos\varphi + {}^{\nu}\mathfrak{B}^{(2)} n^{2}\cos\varphi^{2} \\&\quad + {}^{\nu}\mathfrak{B}^{(3)} n^{3}\cos\varphi^{3} + .\,. + {}^{\nu}\mathfrak{B}^{(q)} n^{q}\cos\varphi^{q} + .\,.
\end{aligned}
\]

\noindent all the powers of $\cos\varphi$ occur in order, even and odd. When expanded, the even powers yield only cosines of even multiples and the odd powers only cosines of odd multiples. Thus we must turn to the latter if we are concerned with the cosine of an odd multiple, and to the former if we are concerned with the cosine of an even multiple.

A) The initial term of the series sought is obtained by taking, from all the proposed terms whose expansions begin with $\cos 0\varphi = 1$, their initial terms and combining them in their original order. Only even powers of $\cos\varphi$ yield such an initial term on expansion. Each contributes a part that belongs here. Thus part $h^{\text{ta}}$ comes from term $2h^{\text{to}}$ of the fundamental series, which is ${}^{\nu}\mathfrak{B}^{(2h)} n^{2h}\cos\varphi^{2h}$. Now for $\cos\varphi^{2h}$ the initial term, the only one that belongs here, is

\[
= \frac{1}{2^{2h-1}} \frac{{}^{2h}\mathfrak{B}^{(h)}}{2} = \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)};
\]

\noindent and so, on including the coefficient of $\cos\varphi^{2h}$, we obtain part $h^{\text{ta}}$ of the series multiplied by $\cos 0\varphi = 1$

\[
\frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h}.
\]

\noindent We have thus found the general term $h^{\text{tus}}$ of the series that constitutes the initial term of the series obtained by expanding $(1+n\cos\varphi)^{\nu}$ according to cosines of multiples of the angle. It is evident that its initial term is $=1$. If we put

\[
(1+n\cos\varphi)^{\nu} = A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.,
\]

\noindent then we have

\[
A = 1 + \frac{1}{2^{2}} {}^{2}\mathfrak{B}^{(1)}  .  {}^{\nu}\mathfrak{B}^{(2)} n^{2} + \frac{1}{2^{4}} {}^{4}\mathfrak{B}^{(2)}  .  {}^{\nu}\mathfrak{B}^{(4)} n^{4} + .\,.\,. + \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h} + .\,.\,.
\]

\noindent or

\[
A = 1 + \frac{1}{2^{2}}  .  \frac{2}{1} \frac{\nu.\nu-1}{1.2} n^{2} + \frac{1}{2^{4}}  .  \frac{4.3}{1.2}  .  \frac{\nu.\nu-1.\nu-2.\nu-3}{1.2.3.4} n^{4} + \text{etc.}
\]

\par\noindent\SourceLeaf{52}%
\hspace*{\parindent}B) Let us now find the general law for the coefficient that the cosine of an odd multiple, for example $\cos(2q-1)\varphi$, acquires. Among the terms of the series $(1+n\cos\varphi)^{\nu}$ arranged by powers of $\cos\varphi$, the first term containing $\cos\varphi^{2q-1}$, when expanded in cosines of multiples, contains the required multiple in its $(q-1)^{\text{to}}$ term. Indeed, by the law set out earlier in $(2,\beta)$, the expansion of $\cos\varphi^{2q-1}$ has as its $(q-1)^{\text{tus}}$ term

\[
= \frac{1}{2^{2q-2}} {}^{2q-1}\mathfrak{B}^{(2q-1)} \cos(2q-1)\varphi,
\]

\noindent or, since ${}^{2q-1}\mathfrak{B}^{(2q-1)} = 1$,

\[
\frac{1}{2^{2q-2}} \cos(2q-1)\varphi..
\]

\noindent In the fundamental series, however, the term containing $\cos\varphi^{2q-1}$ was multiplied by ${}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}$. With that factor included, we obtain the first part of the coefficient belonging to $\cos(2q-1)\varphi$, or the initial term of the series that gives that coefficient

\[
= \frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}.
\]

\noindent Now every odd power of $\cos\varphi$ whose exponent exceeds $2q-1$, if expressed in cosines of multiples, will give a term multiplied by $\cos(2q-1)$. The $h^{\text{tus}}$ of these comes from the $h^{\text{ta}}$ odd power after $\cos\varphi^{2q-1}$, whose exponent is therefore $2q+2h-1$. From the quantity

\[
{}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1} \cos\varphi^{2q+2h-1}
\]

\noindent expanded in cosines of multiples, we take the $(q-1)^{\text{tus}}$ term. It is as follows (since, by the known law, the expansion of $\cos\varphi^{2q+2h-1}$ has as its $(q-1)^{\text{tus}}$ term

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)} \cos(2q-1)) 
\]

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1} \cos(2q-1)\varphi.
\]

\noindent The coefficient of this quantity is therefore the $h^{\text{tus}}$ of those that $\cos(2q-1)\varphi$ acquires from successively expanding the terms of the fundamental series. Hence if, as we may, we take the sum of those parts as a single coefficient in forming the new series, the coefficient of $\cos(2q-1)\varphi$ will equal a series whose initial term is

\[
= \frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}
\]

\par\noindent\SourceLeaf{53}%
and whose general term $h^{\text{tus}}$ is

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1}.
\]

C) The law for the coefficient belonging to the cosine of an even multiple, for example $\cos 2q\varphi$, is found in the same way. For the cosine of such a multiple occurs only in even powers of $\cos\varphi$, starting with the one whose exponent is $2q$. The initial term of the series that expresses the coefficient of $\cos 2q\varphi$ will therefore be taken from the term of the fundamental series that contains $\cos\varphi^{2q}$, that is, from ${}^{\nu}\mathfrak{B}^{(2q)} n^{2q}\cos\varphi^{2q}$, and specifically from its $q^{\text{to}}$ term. Thus it becomes (since the expansion of $\cos\varphi^{2q}$ has as its $q^{\text{tus}}$ term

\[
= \frac{1}{2^{2q-1}} {}^{2q}\mathfrak{B}^{(2q)} \cos 2q\varphi = \frac{1}{2^{2q-1}} \cos 2q\varphi) \qquad = \frac{1}{2^{2q-1}} {}^{\nu}\mathfrak{B}^{(2q)} n^{2q}.
\]

\noindent In general, the $h^{\text{to}}$ even term of the fundamental series after this first one, and hence the quantity ${}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h} \cos\varphi^{2q+2h}$, gives the coefficient belonging to $\cos 2q\varphi$ its $h^{\text{ta}}$ part. Now when $\cos\varphi^{2q+2h}$ is expanded, its $q^{\text{tus}}$ term is

\[
= \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)} \cos 2q\varphi.
\]

\noindent Thus, for the coefficient belonging to $\cos 2q\varphi$, the $h^{\text{tus}}$ term after the first is

\[
= \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h}.
\]

D) The task we set ourselves is indeed complete. For we have duly exhibited the initial term (cf. A) of the series obtained by putting $(1+n\cos\varphi)^{\nu}$ into order after substituting a series of cosines of multiples for each power. We have also duly exhibited the initial and general terms of the appropriate coefficient for both kinds of terms that can occur in the series. One kind contains the cosine of an odd multiple, $\cos(2q-1)\varphi$ (cf. B), and the other the cosine of an even multiple, $\cos 2q\varphi$ (cf. C). But this description of the law we have found can be shortened by observing that exactly the same law holds for the coefficients of the cosines of even multiples as for those of odd multiples. This can be seen as follows. The initial term of the coefficient belonging to $\cos(2q-1)\varphi$ was

\[
\frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1},
\]

\noindent and its general term $h^{\text{tus}}$ was

\[
\frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1}.
\]

\par\noindent\SourceLeaf{54}%
Let $(2q-1) = r$ in this expression. With this substitution the coefficient of $\cos r\varphi$ (with $r$ odd) takes a form whose initial term is

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r},
\]

\noindent and whose $h^{\text{tus}}$ term is

\[
= \frac{1}{2^{r+2h-1}} {}^{r+2h}\mathfrak{B}^{(r+h)}  .  {}^{\nu}\mathfrak{B}^{(r+2h)} n^{r+2h}.
\]

\noindent Furthermore, the initial term of the coefficient belonging to $\cos 2q\varphi$ was

\[
\frac{1}{2^{2q-1}} {}^{\nu}\mathfrak{B}^{(2q)} n^{2q}, \qquad h^{\text{tus}} = \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h}.
\]

\noindent In the same way let $2q = r$. With this substitution we obtain an expression for the coefficient of $\cos r\varphi$ (with $r$ even) whose initial term is

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r},
\]

\noindent and whose general term $h^{\text{tus}}$ is

\[
= \frac{1}{2^{r+2h-1}} {}^{r+2h}\mathfrak{B}^{(r+h)}  .  {}^{\nu}\mathfrak{B}^{(r+2h)} n^{r+2h}.
\]

\noindent Whether we take $r$ even or odd, the expressions we obtain for the coefficient of $\cos r\varphi$ are identical. This shows that the law is the same for all terms of $(1+n\cos\varphi)^{\nu}$, and we shall state it more succinctly in the following formula.

\Needspace{5\baselineskip}
Our quantity $(1+n\cos\varphi)^{\nu}$ is therefore equal to the series

\[
A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.\,. + A^{(r)}\cos r\varphi + .\,.\,.
\]

\noindent with its coefficients given by the following law. The initial coefficient $A$ equals a series whose initial term is $=1$ and whose general term $h^{\text{tus}}$ is

\[
= \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h};
\]

\noindent The arbitrary $r^{\text{tus}}$ coefficient $A^{(r)}$ is given by a series whose initial term is

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r};
\]

\noindent and the coefficient of its $h^{\text{ti}}$ term is

\[
= \frac{1}{2^{r+2h-1}} {}^{\nu}\mathfrak{B}^{(r+2h)}  .  {}^{r+2h}\mathfrak{B}^{(r+h)} n^{r+2h}.
\]

\par\noindent\SourceLeaf{55}%
\hspace*{\parindent}Thus a very complicated law appears to admit a very short expression in terms of binomial coefficients.
For although some factors of one cancel against factors of the other when these coefficients are expanded into products, as they can be, the resulting expression is much longer than the earlier one. To verify this in practice, for the arbitrary $r^{\text{ti}}$ coefficient we give the general term $h^{\text{tus}}$ in the shortest form this method affords

\[
\frac{\nu.(\nu-1).\,.\,.(\nu-(r+2h-1))}{1.2^2.3^2.\,.\,. h^2} . \frac{1}{(h+1)(h+2).\,.\,.(h+r)}\frac{1}{2^{r+2h-1}}n^{r+2h}.
\]

\textls[120]{Note.}
Anyone wishing to deduce the general law from the series that \textsc{Euler}\HistoricalNote{*)}{*)}{\textsc{Euler}, loc. cit., Problem 36.} proposed for some of the initial coefficients will obtain a formula of this kind. The approach that the illustrious author indicates for investigating that law seems less direct and less easy for obtaining the series already set out. In another respect, however, it seems excellent and well worth considering.
The whole procedure consists in setting up for the quantity $(1+n\cos\varphi)^{\nu}$ the series

\[
A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.
\]

\noindent and then using differentiation to derive the recurrence scheme that governs the dependence of its coefficients on one another. Since it involves only three terms, it gives any coefficient from the two preceding it. Thus, provided that the first two are given in finite form, all the others can be expressed in finite form. Although this relationship among the coefficients can be derived from the series already found, it is more easily established by \textsc{Euler}'s method.

\Needspace{8\baselineskip}
7. Let it be, as before,

\[
(1+n\cos\varphi)^{\nu}=A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.+A^{(h)}\cos h\varphi+.\,.\,.
\]

\noindent Taking the differentials of the logarithms on both sides and cancelling $d\varphi$ gives

\[
\frac{\nu n\sin\varphi}{1+n\cos\varphi}=\frac{A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+3A^{(3)}\sin3\varphi+.\,.\,.+hA^{(h)}\sin h\varphi+.\,.\,.}{A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.+A^{(h)}\cos h\varphi+.\,.\,.}
\]

$\alpha$) Clearing the denominators by multiplication gives on one side

\[
\begin{aligned}
&\nu n\sin\varphi\bigl(A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.+A^{(h)}\cos h\varphi\\&\quad+A^{(h+1)}\cos(h+1)\varphi+A^{(h+2)}\cos(h+2)\varphi+.\,.\,.\,.\bigr).
\end{aligned}
\]

\par\noindent\SourceLeaf{56}%
This series, multiplied by the prefixed factor, can be resolved using the known formula

\[
\sin\varphi\cos\lambda\varphi=\frac{1}{2}\sin(\lambda+1)\varphi-\frac{1}{2}\sin(\lambda-1)\varphi,
\]

\noindent into terms arranged by the sines of multiples. In this way, every term except the initial and the first is split into two, one taking the multiple immediately below, the other the multiple immediately above, the one whose cosine the term being split contains. For example, the term

\[
\nu n . \sin\varphi\,A^{(2)}\cos2\varphi
\]

\noindent gives

\[
-\nu\frac{nA^{(2)}}{2}\sin\varphi+\nu\frac{nA^{(2)}}{2}\sin3\varphi;
\]

\noindent Of these, the first, when added to $\nu nA\sin\varphi$, which arises from the initial term, gives the initial term of the expanded series

\[
=\left(\nu nA-\nu\frac{nA^{(2)}}{2}\right)\sin\varphi.
\]

In general, suppose I seek the coefficient that $\sin(h+1)\varphi$ acquires in the expanded series. In the given series, the terms $\nu nA^{(h)}\sin\varphi\cos h\varphi$ (the first part of its expansion being

\[
+\nu\frac{nA^{(h)}}{2}\sin(h+1)\varphi)
\]

\noindent and $\nu n.A^{(h+2)}\sin\varphi\cos(h+2)\varphi$ (the latter part of its expansion being

\[
-\nu\frac{nA^{(h+2)}}{2}\sin(h+1)\varphi),
\]

\noindent are the only ones from which terms containing the required multiple of $\varphi$ can arise. Thus the complete coefficient of $\sin(h+1)\varphi$ in this series is

\[
=\nu\frac{n.A^{(h)}}{2}-\nu\frac{nA^{(h+2)}}{2}.
\]

\Needspace{8\baselineskip}
$\beta$) On the other side, however, we shall have

\[
(1+n\cos\varphi)\left(A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.+hA^{(h)}\sin h\varphi+.\,.\,.\,.\,.\right)
\]

\noindent and expanding this expression yields two series. One, namely

\[
A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.\,.+(h+1)A^{(h+1)}\sin(h+1)\varphi+.\,.\,.\,.
\]

\noindent follows at once.

\par\noindent\SourceLeaf{57}%
\hspace*{\parindent}The other, however,

\[
\begin{aligned}
&n\cos\varphi\bigl(A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.\\&\quad+hA^{(h)}\sin h\varphi+(h+1)A^{(h+1)}\sin(h+1)\varphi+.\,.\,.\bigr),
\end{aligned}
\]

\noindent contains in each of its terms a product of $\cos\varphi$ and the sine of some multiple of $\varphi$. To combine it with the first into a single sum, we must use the known formula

\[
\cos\varphi\sin\lambda\varphi=\frac{1}{2}\sin(\lambda+1)\varphi+\frac{1}{2}\sin(\lambda-1)\varphi,
\]

\noindent to transform it. Thus the term in it containing $\sin\varphi$ arises from

\[
n\cos\varphi.2A^{(2)}\sin2\varphi
\]

\noindent and becomes $n.A^{(2)}\sin\varphi$. If, more generally, you look for terms in it containing $\sin(h+1)\varphi$, you must take the term

\[
hA^{(h)}\sin h\varphi.n\cos\varphi
\]

\noindent (and the first part of its expansion,

\[
\frac{nhA^{(h)}}{2}\sin(h+1)\varphi)
\]

\noindent together with the term

\[
(h+2)A^{(h+2)}\sin(h+2)\varphi.n\cos\varphi
\]

\noindent (and the latter part of its expansion,

\[
\frac{n(h+2)A^{(h+2)}}{2}\sin(h+1)\varphi);
\]

\Needspace{5\baselineskip}
\noindent After doing this, the coefficient of $\sin(h+1)\varphi$ in the series sought becomes

\[
\frac{nhA^{(h)}}{2}+\frac{n(h+2)A^{(h+2)}}{2}.
\]

\Needspace{7\baselineskip}
$\gamma$) Now since the series on one side ($\alpha$) equals the series taken together on the other side ($\beta$), the corresponding coefficients, that is, those multiplying the sine of the same angle here, must be equal. Thus on one side the coefficient of $\sin\varphi$ is

\[
=\nu nA-\nu\frac{nA^{(2)}}{2}
\]

\noindent and on the other it is $A^{(1)}+nA^{(2)}$. Equating them gives

\[
\nu nA-\nu\frac{nA^{(2)}}{2}=A^{(1)}+nA^{(2)},\qquad\mbox{whence}\qquad A^{(2)}=\frac{2(\nu nA-A^{(1)})}{(\nu+2)n}.
\]

\SourceLeaf{58}
\noindent Here too the way to the general case is already open. If, as we may, we equate the expressions multiplying $\sin(h+1)\varphi$ on both sides, we obtain

\[
\frac{\nu nA^{(h)}}{2}-\frac{\nu nA^{(h+2)}}{2}=(h+1)A^{(h+1)}+\frac{nhA^{(h)}}{2}+\frac{n(h+2)A^{(h+2)}}{2}.
\]

\noindent Solving the equation gives

\[
A^{(h+2)}=\frac{n(\nu-h)A^{(h)}-2(h+1)A^{(h+1)}}{n(\nu+h+2)},
\]

\noindent This general formula contains the law for every coefficient in the series we have posited, with the exception of what would result for $h=0$, namely $A^{(2)}$, which has already been found by a separate investigation. It gives the coefficient from the preceding two by a simple calculation. For example,

\[
A^{(2)}=\frac{2(\nu nA-A^{(1)})}{n(\nu+2)};\qquad A^{(3)}=\frac{n(\nu-1)A^{(1)}-4A^{(2)}}{n(\nu+3)};
\]

\[
A^{(4)}=\frac{n(\nu-2)A^{(2)}-6A^{(3)}}{n(\nu+4)};\quad\mbox{etc.}
\]

$\delta$) However, when $\nu$ is a negative number, a denominator can vanish and leave a coefficient undefined. In that case we must return to the infinite series given earlier. We must do the same for the first two coefficients $A$ and $A^{(1)}$, which the recurrence scheme already assumes to be known. By a particular device, however, $A^{(1)}$ can be expressed in terms of $A$. For we had

\[
A=1+.\,.\,.\,.+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}n^{2h}+.\,.\,.,
\]

\[
A^{(1)}={}^{\nu}\mathfrak{B}^{(1)}n+.\,.\,.+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h+1)}.{}^{2h+1}\mathfrak{B}^{(h+1)}n^{2h+1}+.\,.\,..
\]

\noindent If we take $2nA+A^{(1)}$, the initial term of this series is

\[
=({}^{\nu}\mathfrak{B}^{(1)}+2)n=(\nu+2)n,
\]

\noindent and the general term $h^{\text{tus}}$ is

\[
2n . \frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}n^{2h}+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h+1)}.{}^{2h+1}\mathfrak{B}^{(h+1)}n^{2h+1},
\]

\noindent Since

\[
{}^{\nu}\mathfrak{B}^{(2h+1)}={}^{\nu}\mathfrak{B}^{(2h)} . \frac{\nu-2h}{2h+1}\qquad\mbox{and}\qquad {}^{2h+1}\mathfrak{B}^{(h+1)}={}^{2h}\mathfrak{B}^{(h)} . \frac{2h+1}{h+1},
\]

\noindent this term simplifies to

\[
\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}\left(2+\frac{\nu-2h}{2h+1} . \frac{2h+1}{h+1}\right)n^{2h+1}
\]

\par\noindent\SourceLeaf{59}%
or more briefly
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{\nu+2}{h+1}\,n^{2h+1}.
\]
Next, taking $n$ as variable, form $\int An\,\mathrm{d}n$, whose initial term is $=\frac{1}{2}nn$ and whose general term $h^{\text{tus}}$ is
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{1}{2h+2}\,n^{2h+2}.
\]
This new series, if multiplied by
\[
\frac{2(\nu+2)}{n}
\]
will give the initial term $=(\nu+2)n$ and the general term $h^{\text{tum}}$
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{\nu+2}{h+1}\,n^{2h+1}.
\]
Since the terms on both sides agree, we obtain
\[
2n .  A + A^{(1)} = \frac{2 . (\nu+2)}{n}\int An\,\mathrm{d}n,
\]
with the integral taken without an additive constant. It follows that
\[
A^{(1)} = \frac{2 . (\nu+2)}{n}\int An\,\mathrm{d}n - 2n .  A.
\]
\noindent\hspace*{\parindent}Thus this formula reduces $A^{(1)}$ to the already found $A$, and only the latter remains to be derived from the formation of the series itself, as was done before.

8. Having accomplished what could be hoped for in posing the problem in its most general form, we now turn to special cases, in which the general formulas can sometimes be simplified. An example is when $\nu$ is a positive integer. For then each of the series previously found for expressing the coefficients of $(1+n\cos\varphi)^{\nu}$ must terminate, since each contains, in its own order, the binomial coefficients belonging to the exponent $\nu$. Hence the expression for each coefficient becomes finite. Similarly, when $\nu$ is a negative integer, we can obtain finite expressions for the individual coefficients. Since the formula is chiefly used in this case, it is worth spending some time working it out. The procedure needed for this investigation is carried out in two parts. The first is to find finite expressions for the coefficients when $\nu=-1$. The second is to show how, given the coefficients of $(1+n\cos\varphi)^{\nu}$, those of the power one degree lower,

\SourceLeaf{60}
$(1+n\cos\varphi)^{\nu-1}$, can be derived. In this way we can pass from $(1+n\cos\varphi)^{-1}$ to higher negative powers, avoiding an infinite series for each coefficient.

$\alpha$) To investigate the law that holds when $\nu=-1$ for the initial coefficient $A$, let us take the general expression for its $h^{\text{ti}}$ term and set $\nu=-1$ in it. Since
\[
{}^{-1}\mathfrak{B}^{(2h)} = 1, \qquad \text{that term} \qquad = \frac{1}{2^{2h}}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h}.
\]
Now
\[
\frac{1}{2^{2h}}\,{}^{2h}\mathfrak{B}^{(h)} = \frac{1}{2^{2h}}\,\frac{2h.(2h-1).\,.\,.\,.(h+1)}{1.2.\,.\,.\,. h}
\]
\[
= \frac{1}{2^{2h}} . \frac{2h.(2h-1).\,.\,.\,. 1}{1.2.\,.\,.\,.\,. h} . \frac{1}{h.(h-1).\,.\,. 1}
\]
\[
= \frac{1}{2^{2h}}\,\frac{(2h-1)(2h-3).\,.\,.\,. 1}{1.2.\,.\,. h} . \frac{2h.(2h-2).\,.\,. 2}{h.(h-1).\,.\,.\,.\,. 1}
\]
\[
= \frac{1}{2^{h}} . \frac{(2h-1)(2h-3).\,.\,. 1}{1.2.\,.\,.\,. h},
\]
and through these transformations that $h^{\text{tus}}$ term becomes
\[
= \frac{1}{2^{h}}\,\frac{(2h-1).(2h-3).\,.\,. 1}{1.2.\,.\,.\,. h} .  n^{2h}.
\]
Since this expression is clearly what the series expansion of $(1-nn)^{-\frac{1}{2}}$ gives as its $h^{\text{tus}}$ term, it follows that $A$ itself, when $\nu=-1$, will be
\[
= (1-nn)^{-\frac{1}{2}}
\]
\par\noindent\hspace*{\parindent}$\beta$) The first coefficient after the initial one, $A^{(1)}$, is determined by the relation established earlier (7, $\delta$)
\[
A^{(1)} = \frac{2.(\nu+2)}{n}\int An\,\mathrm{d}n - 2n.A,
\]
which here, because $\nu=-1$, becomes
\[
A^{(1)} = \frac{2}{n}\int An\,\mathrm{d}n - 2nA = \frac{2}{n}\int(1-nn)^{-\frac{1}{2}}n\,\mathrm{d}n - 2n(1-nn)^{-\frac{1}{2}}.
\]
Carrying out the integration (in such a way that the integral vanishes with $n$) gives
\[
A^{(1)} = -\frac{2}{n}(1-nn)^{\frac{1}{2}} + \frac{2}{n} - 2n(1-nn)^{-\frac{1}{2}},
\]
or more briefly
\[
A^{(1)} = \frac{2}{n}\bigl(1-(1-nn)^{-\frac{1}{2}}\bigr).
\]

\SourceLeaf{61}
$\gamma$) Once these are known, finite expressions for the remaining coefficients are readily derived by the recurrence scheme found earlier. It was
\[
A^{(h+2)} = \frac{n(\nu-h)A^{(h)} - 2(h+1)A^{(h+1)}}{n(\nu+h+2)}
\]
and hence, in this case, because $\nu=-1$,
\[
A^{(h+2)} = \frac{-n(h+1)A^{(h)} - 2(h+1)A^{(h+1)}}{n(h+1)}
\]
or
\[
A^{(h+2)} = -\Bigl(A^{(h)} + \frac{2}{n}A^{(h+1)}\Bigr).
\]
If you carry out the calculations using this recurrence scheme, you will encounter a very simple law\HistoricalNote{*)}{*)}{The expression of this law in \textsc{Euler}, loc. cit., \S\,275 is incorrect, perhaps through an error by the typesetter.}, namely
\[
A^{(h)} = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h}.
\]
To establish it by proof, suppose it holds for the coefficients up through the $h^{\text{tum}}$. By the recurrence scheme we shall have
\[
\begin{aligned}
A^{(h+1)} & = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\\&\quad + (-1)^{h+1}\,\frac{2}{n}\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h}
\end{aligned}
\]
or, taking out the common factor,
\[
(-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\left\{1-\frac{2}{n}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)\right\}.
\]
The factor enclosed in braces is
\[
\begin{aligned}
&= \frac{nn-2+2\BareRoot{(1-nn)}}{nn}\\&= -\frac{(1-nn)-2\BareRoot{(1-nn)}+1}{nn}\\&= -\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{2},
\end{aligned}
\]
and, on including it, we obtain
\[
\begin{aligned}
A^{(h+1)} & = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\\&\quad .  -\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{2}\\&= (-1)^{h+1} . \frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h+1},
\end{aligned}
\]
from which the general validity of the law is evident.

\SourceLeaf{62}
The first part of the proposed task is complete, since the coefficients of $(1+n\cos\varphi)^{-1}$ have been expressed by a finite formula. The second part remains, namely to see how to pass from the given coefficients of any power to the desired coefficients of the next lower power.

$\delta$) This is most easily done by taking the expressions that give the initial coefficient and the general coefficient of the indefinite series for $(1+n\cos\varphi)^{\nu}$, replacing $\nu$ with $\nu-1$, and then deriving the relation between the resulting coefficients and the preceding ones.

I. By (6), the initial term of the series expansion of the initial coefficient $A$ was $1$, so it is unaffected by the substitution. The general term at index $h^{\text{tus}}$ was
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,n^{2h},
\]
which, upon substituting $\nu-1$ for $\nu$, becomes
\[
\frac{1}{2^{2h}}\,{}^{\nu-1}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,n^{2h}.
\]
Clearly, then, the latter is obtained from the former by multiplying it by
\[
\frac{\nu-2h}{\nu} = 1-\frac{2h}{\nu}
\]
Thus, since multiplying the general term of $A$ at index $h^{\text{tum}}$ by $\frac{2h}{\nu}$ is equivalent to differentiating it with respect to $n$, dividing by $\nu\,\mathrm{d}n$ and multiplying by $n$, we have, if we call $B$ the initial term of $(1+n\cos\varphi)^{\nu-1}$, the general result
\[
B = A - \frac{n\,{}^{*}\!\mathrm{d}A}{\nu\,\mathrm{d}n}.
\]
\par\noindent\hspace*{\parindent}II. For $(1+n\cos\varphi)^{\nu}$, the initial term of the indeterminate coefficient $A^{(r)}$ was
\[
\frac{1}{2^{r-1}}\,{}^{\nu}\mathfrak{B}^{(r)}\,n^{r},
\]
If we call $B^{(r)}$ the coefficient belonging to $(1+n\cos\varphi)^{\nu-1}$, obtained from the preceding coefficient by substituting $\nu-1$ for $\nu$, its initial term is therefore
\[
\frac{1}{2^{r-1}}\,{}^{\nu-1}\mathfrak{B}^{(r)}\,n^{r}.
\]
Since this term is obtained by multiplying the preceding one by $\frac{\nu-r}{\nu}$ or, equivalently,

\SourceLeaf{63}
by $\left(1-\dfrac{r}{\nu}\right)$, and since multiplication by $\dfrac{r}{\nu}$ can be carried out by
differentiating the preceding term with respect to $n$, multiplying it again by $n$ and dividing by $\nu\,\mathrm{d}n$,
we obtain the following relation for the initial term of $B^{(r)}$
\[
= A^{(r)}\text{ term. init.} - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}\text{ term. init.}}{\nu\,\mathrm{d}n}.
\]
Exactly the same relation holds for the general terms. For the coefficient
$A^{(r)}$, the term at index $h^{\mathrm{tus}}$ is
\[
= \frac{1}{2^{r+2h-1}}\,{}^{r+2h}\mathfrak{B}^{(r+h)} . {}^{\nu}\mathfrak{B}^{(r+2h)}\,n^{r+2h}.
\]
Thus, on changing $\nu$ to $\nu-1$, the term of $B^{(r)}$ at index $h^{\mathrm{tus}}$ becomes
\[
= \frac{1}{2^{r+2h-1}}\,{}^{r+2h}\mathfrak{B}^{(r+h)} . {}^{\nu-1}\mathfrak{B}^{(r+2h)}\,n^{r+2h},
\]
which follows directly from the preceding expression by introducing just the factor
\[
\frac{\nu-(r+2h)}{\nu} = 1 - \frac{r+2h}{\nu}
\]
into it. Now, multiplying the term of
$A^{(r)}$ at index $h^{\mathrm{tum}}$ by $\dfrac{r+2h}{\nu}$ is equivalent to differentiating it with respect to
$n$, dividing by $\nu\,\mathrm{d}n$ and multiplying again by $n$. We therefore have
\[
B^{(r)}\text{ term. }h = A^{(r)}\text{ term. }h - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}\text{ term. }h}{\nu\,\mathrm{d}n},
\]
and since this relation holds for every term without exception, it gives the equation
\[
B^{(r)} = A^{(r)} - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}}{\nu\,\mathrm{d}n}.
\]
\par\noindent\hspace*{\parindent}$\varepsilon$) By this recurrence, $(1+n\cos\varphi)^{\nu-1}$ is thus reduced to $(1+n\cos\varphi)^{\nu}$
in such a way that the coefficients of the former can be derived very easily by differentiation
from the coefficients that occur in the latter expression. Since the coefficients of $(1+n\cos\varphi)^{-1}$
are available in finite form, we can proceed step by step to negative exponents of greater magnitude
and thus express negative integral powers in general by finite coefficients.

The infinite series found earlier for these coefficients are nevertheless useful.
They apply whenever $\nu$ is a fraction. In that case, in \textsc{Euler}'s judgment, which carries great
weight in these investigations, there is no prospect of obtaining finite formulas

\SourceLeaf{64}
at all. It is then necessary for $n$ to be a proper fraction. Otherwise
all the series diverge and are of no use.

9. Up to this point we have confined ourselves to deriving the series for $(1+n\cos\varphi)^{\nu}$ and have left the integration of
the proposed expression $\mathrm{d}\varphi\,(1+n\cos\varphi)^{\nu}$ aside. Once the series itself is known, the integration
presents no difficulty. For if
\[
(1+n\cos\varphi)^{\nu} = A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.\,. + A^{(r)}\cos r\varphi + .\,.\,.\,.
\]
then
\[
\int \mathrm{d}\varphi\,(1+n\cos\varphi)^{\nu} = A\varphi + A^{(1)}\sin\varphi + \tfrac{1}{2}A^{(2)}\sin 2\varphi + .\,.\,. + \frac{1}{r}A^{(r)}\sin r\varphi + .\,.\,.\,.,
\]
The coefficients of this series are known from the foregoing.

10. At the end of Chapter VI, \textsc{Euler} added the integration of the expression
\[
\mathrm{d}\varphi\,\log(1+n\cos\varphi),
\]
As with the preceding expression, he carries out the integration by first using a special device to expand $\log(1+n\cos\varphi)$ in a series
of cosines of multiple angles. In fact,
this series is already contained as a special case in the one we found for $(1+n\cos\varphi)^{\nu}$.
For this purpose we need the familiar proposition that
\[
\log(1+x) = \frac{(1+x)^{0}-1}{0},
\]
and accordingly
\[
\log(1+n\cos\varphi) = \frac{(1+n\cos\varphi)^{0}-1}{0}.
\]
\par\noindent\hspace*{\parindent}In the general expression for $(1+n\cos\varphi)^{\nu}$, therefore, subtract unity from the initial coefficient.
Then put $\nu=0$ in it and in all the others, and divide each by $0$ itself.

$\alpha$) For $A$, the initial coefficient of the series for $(1+n\cos\varphi)^{\nu}$,
once its initial term ($=1$) has been removed, the general term at index $h^{\mathrm{tus}}$ is
\[
= \frac{1}{2^{2h}} . {}^{2h}\mathfrak{B}^{(h)} . {}^{\nu}\mathfrak{B}^{(2h)}\,n^{2h}.
\]
If we put $\nu=0$ in it, it becomes
\[
\frac{1}{2^{2h}} . \frac{0.(-1).(-2).\,.(-2h+1)}{1.2.\,.\,.\,. 2h} . {}^{2h}\mathfrak{B}^{(h)}\,n^{2h},
\]

\par\noindent\SourceLeaf{65}%
and on dividing this by $0$, there remains
\[
\frac{1}{2^{2h}}(-1)^{2h-1}\frac{1.2.\,.\,.\,.(2h-1)}{1.2.\,.\,.\,. 2h}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h} = (-1)^{2h-1}\frac{1}{2^{2h}} . \frac{1}{2h}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h}
\]
\[
= \frac{1}{2^{2h}}(-1)^{2h-1} . \frac{(2h-1)(2h-2).\,.\,.(h+1)}{1.2.\,.\,. h}\,n^{2h}
\]
\[
= \frac{1}{2^{h}}(-1)^{2h-1}\frac{1.3.5.\,.\,.(2h-1)}{1.2.3.\,.\,.\,. h.}\,\frac{n^{2h}}{2h}
\]
or, since $(-1)^{2h-1}$ is negative whatever the value of $h$,
\[
= -\frac{1}{2^{h}}\frac{1.3.5.\,.\,.(2h-1)}{1.2.3.\,.\,. h}\,\frac{n^{2h}}{2h}.
\]
Differentiating this expression with respect to $n$ and dropping $\mathrm{d}n$ gives
\[
-\frac{1}{2^{h}}\frac{1.3.5.\,.(2h-1)}{1.2.3.\,.\,. h}\,n^{2h-1},
\]
which is evidently the term of the quantity
\[
\frac{-(1-nn)^{-\frac{1}{2}}}{n}
\]
at index $h^{\mathrm{tus}}$. Thus, since the initial term
$\dfrac{-1}{n}$ of that series is absent here, that series equals our formula once this term is removed. Hence, if the
initial coefficient of $\log(1+n\cos\varphi)$ is written $=C$, we obtain
\[
\frac{n\,{}^{*}\!\mathrm{d}C}{\mathrm{d}n} = -(1-nn)^{-\frac{1}{2}}+1.
\]
Writing the equation as
\[
{}^{n}\mathrm{d}C = \frac{\mathrm{d}n}{n}\bigl(1-(1-nn)^{-\frac{1}{2}}\bigr),
\]
and integrating gives
\[
C = \log n - \log\frac{1-(1-nn)^{\frac{1}{2}}}{n} + \mathrm{const};
\]
Since the result must vanish when $n=0$, the constant is $=\log\tfrac{1}{2}$. Thus
\[
C = \log\left(\frac{nn}{(1-\sqrt{1-nn})2}\right),
\]
or, if preferred,
\[
C = -\log\left(\frac{2(1-\sqrt{1-nn})}{nn}\right).
\]

\SourceLeaf{66}
$\beta$) The coefficient following the initial one, which we may call $C^{(1)}$, can be found from the recurrence
given earlier. We have
\[
C^{(1)} .  n = -2\int nn\,\mathrm{d}C + nn,
\]
Substitution and evaluation give
\[
C^{(1)}n = 2\bigl(1-(1-nn)^{\frac{1}{2}}\bigr),
\]
and thus
\[
C^{(1)} = 2\,\frac{1-\BareRoot{(1-nn)}}{n}.
\]
\par\noindent\hspace*{\parindent}$\gamma$) The remaining coefficients can be expressed by a single general formula using the recurrence already
established. It may be stated as follows. If we expand $\log(1+n\cos\varphi)$ in a series and denote the indexed
coefficient by $h^{\mathrm{tus}} = C^{(h)}$, this coefficient is
\[
= (-1)^{h+1}\,\frac{2}{h}\left(\frac{1-\sqrt{1-nn}}{n}\right)^{h}.
\]
\par\noindent\hspace*{\parindent}Assume the rule holds for the first $h$ coefficients. Then the general recurrence, with $\nu=0$, gives (7, $\gamma$)
\[
C^{(h+1)} = \frac{-n(h-1)C^{(h-1)}-2h.\,C^{(h)}}{n(h+1)}, 
\]
Substituting the appropriate values gives
\[
C^{(h+1)} = -\frac{\begin{gathered}n.(h-1)(-1)^{h}\dfrac{2}{h-1}\left(\dfrac{1-\sqrt{1-nn}}{n}\right)^{h-1}\\{}+2h(-1)^{h+1}\dfrac{2}{h}\left(\dfrac{1-\BareRoot{1-nn}}{n}\right)^{h}\end{gathered}}{n.(h+1)},
\]
or, on taking out the common factor,
\[
C^{(h+1)} = -\frac{(-1)^{h}2\left(\dfrac{1-\sqrt{1-nn}}{n}\right)^{h-1}}{n(h+1)}\left(n-\frac{2(1-\sqrt{1-nn})}{n}\right).
\]
The factor in brackets is
\[
= \frac{nn-2+2\sqrt{1-nn}}{n} = -\frac{(1-\BareRoot{(1-nn)})^{2}}{n}.
\]
Carrying out the multiplication by this factor therefore gives
\[
C^{(h+1)} = (-1)^{h+2}\,\frac{2}{h+1}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h+1},
\]
which establishes the general validity of the rule.

\SourceLeaf{67}
$\delta$) Thus, if we put

\[
\left(\frac{1-\BareRoot{(1-nn)}}{n}\right) = a,
\]

\[
\begin{aligned}
\log(1+n\cos\varphi) & = -\log\frac{2a}{n} + \frac{2}{1}a\cos\varphi - \frac{2}{2}a^2\cos2\varphi +\\
&{} + \frac{2}{3}a^3\cos3\varphi + .\,.\,.\,. + (-1)^{h+1}\frac{2}{h}a^h\cos h\varphi + .\,.\,.\,.
\end{aligned}
\]

\textls[140]{Note.} This formula is of great use for obtaining the logarithms of the
trigonometric functions.

For if $n=1$, then $a=1$, and we obtain

\[
\log(1+\cos\varphi) = -\log 2 + \frac{2}{1}\cos\varphi - \frac{2}{2}\cos2\varphi + \frac{2}{3}\cos3\varphi - \frac{2}{4}\cos4\varphi + .\,.\,.,
\]

\noindent This series, since $1+\cos\varphi = 2\cos\frac{1}{2}\varphi^2$,
also gives

\[
\log\cos\tfrac{1}{2}\varphi = -\log 2 + \cos\varphi - \tfrac{1}{2}\cos2\varphi + \tfrac{1}{3}\cos3\varphi - \tfrac{1}{4}\cos4\varphi + .\,.\,.
\]

\noindent and hence, substituting $2\varphi$ for $\varphi$,

\[
\log\cos\varphi = -\log 2 + \cos2\varphi - \tfrac{1}{2}\cos4\varphi + \tfrac{1}{3}\cos6\varphi - \tfrac{1}{4}\cos8\varphi + .\,.\,.\,.
\]

\noindent Similarly, if $n=-1$, so that $a=-1$, we obtain

\[
\log(1-\cos\varphi) = -\log 2 - \frac{2}{1}\cos\varphi - \frac{2}{2}\cos2\varphi - \frac{2}{3}\cos3\varphi - \frac{2}{4}\cos4\varphi - .\,.\,.\,.
\]

\noindent and hence, since $1-\cos\varphi = 2\sin\tfrac{1}{2}\varphi^2$,

\[
\log\sin\tfrac{1}{2}\varphi = -\log 2 - \cos\varphi - \tfrac{1}{2}\cos2\varphi - \tfrac{1}{3}\cos3\varphi - \tfrac{1}{4}\cos4\varphi - .\,.\,.\,.
\]

\noindent or, as before, substituting $2\varphi$ for $\varphi$,

\[
\log\sin\varphi = -\log 2 - \cos2\varphi - \tfrac{1}{2}\cos4\varphi - \tfrac{1}{3}\cos6\varphi - \tfrac{1}{4}\cos8\varphi - .\,.\,.\,.
\]

\noindent It follows from these results, since $\log\operatorname{tang}\varphi = \log\sin\varphi - \log\cos\varphi$, that

\[
\log\operatorname{tang}\varphi = -2\left(\cos2\varphi + \tfrac{1}{3}\cos6\varphi + \tfrac{1}{5}\cos10\varphi + \tfrac{1}{7}\cos14\varphi + .\,.\,.\right)
\]

\noindent and the logarithms of the other trigonometric functions can be obtained from the same source, although the series
converge slowly.

$\varepsilon$) Since

\[
\log(1+n\cos\varphi) = -\log\frac{2a}{n} + \frac{2}{1}a\cos\varphi - \frac{2}{2}a^2\cos2\varphi + \frac{2}{3}a^3\cos3\varphi - .\,.\,.\,.\,.,
\]

\noindent integration of the expression $\log(1+n\cos\varphi).\,d\varphi$ is immediate and gives

\[
\int d\varphi\,\log(1+n\cos\varphi) = -\left(\log\frac{2a}{n}\right)\varphi + \frac{2}{1}a\sin\varphi - \frac{2}{4}a^2\sin2\varphi + \frac{2}{9}a^3\sin3\varphi - .\,.\,. 
\]

\SourceLeaf{68}
The proposed task is thus complete, insofar as it could be carried out by means of series.

The distinguished \textsc{Kl\"ugel} presented a related investigation (on the potential function

\[
(1-2x\cos\varphi+xx)^{-m}
\]

\noindent in Commentat. Societatis huius Tom. XII). The form he considered
differs from the one examined in this short treatise under \textsc{Euler}'s guidance,
though it would be easy to deduce either from the other. Lest I seem to have
merely repeated work already done, let me say that I undertook the whole investigation
to show by an example that treating infinite series through their general terms poses no difficulty
and often leads to general laws more easily than special devices do.
In the main part of this short treatise I therefore used a different method
from the one followed by the distinguished \textsc{Euler} and \textsc{Kl\"ugel}. In the other parts I tried to reduce everything to general expressions
and to give proofs wherever possible.

\textls[140]{Corollary.}

11. It is well known that higher analysis presents series, finite or infinite, whose terms
at first sight appear to follow different laws. This is especially true of series in
which the terms with even indices are formed differently from those with odd indices.
A separate law is then usually given for each kind. Besides their prolixity, such
definitions contain something contrary to the nature and power of analysis. Its excellence
consists precisely in encompassing under a single general expression even very different
values of one quantity, when these occur, and showing how to derive them all from that expression.
Thus, when several values of a single quantity furnish a solution to a geometric problem,
they are all contained in the equation by which we express the relation of the given quantities
to the unknown. Something similar can be demanded of expressions that give the
general terms of series. If the even and
odd terms differ, the formula for the general term, to be complete, must therefore
give one set of values when the term's unspecified index is even and another when it is
odd. I have already explained in the introduction to this short treatise how this can
be accomplished. Indeed, $(-1)^m$ with $m$ even is $=+1$ and with it odd is $=-1$. Thus

\SourceLeaf{69}
\[
\begin{array}{rcccccc}
\dfrac{1-(-1)^m}{2}&\text{when }m&\text{is even}&=0,&\text{when}&\text{odd}&=1\\[5pt]
\dfrac{1-(-1)^{m+1}}{2}&\text{—}&\text{—}&=1,&\text{—}&\text{—}&=0
\end{array}
\]

\noindent and thus the desired result can always be attained by adjoining such a factor.

The short treatise itself provides a clear example in which this kind of notation
could have been applied. If a power of a given cosine is to be expressed in
terms of cosines of multiples of the angle, it is well known that the series
follows one rule for even powers and another for odd powers. Let us see how
this difference can be brought under a single general formula.

The rule for even powers, e.\,g. $\cos\varphi^{2m}$, as demonstrated above, is such that the
initial term of the series, which proceeds by cosines of even multiples,
is

\[
\frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2};
\]

\noindent and the general term $h^{\text{tus}}$ is

\[
= \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+h)}\cos2h\varphi.
\]

The rule for odd powers, whose terms involve only odd multiples, is such that
the initial term of the series for $\cos\varphi^{2m-1}$ is

\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\cos\varphi,
\]

\noindent and the general term $h^{\text{tus}}$ is

\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+h)}\cos(2h+1)\varphi.
\]

In accordance with these expressions, the initial term of the series for
$\cos\varphi^r$ (where $r$ may be either an even or an odd number) will be

\[
\left(1-\frac{1-(-1)^{r+1}}{4}\right)\frac{1}{2^{r-1}} . {}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)}\cos\frac{1-(-1^r}{2}\varphi.
\]

\noindent For if $r=2m$, we obtain

\[
\frac{1}{2^{r-1}} = \frac{1}{2^{2m-1}},
\]

\noindent and, for the binomial coefficient index and the corresponding term, we have

\[
\tfrac{1}{2}r+\frac{1-(-1)^r}{4} = m,\qquad {}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)}\cos\frac{1-(-1)^r}{2}\varphi = {}^{2m}\mathfrak{B}^{(m)},
\]

\noindent as before.

\SourceLeaf{70}
Let $r=2m-1$. We obtain

\[
\frac{1}{2^{r-1}} = \frac{1}{2^{2m-2}},
\]

\noindent and, because

\[
\frac{1-(-1)^r}{4} = \frac{1-(-1)^{2m-1}}{4} = +\frac{1}{2},
\]

\[
{}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)} = {}^{2m-1}\mathfrak{B}^{\left(\frac{1}{2}(2m-1)+\frac{1}{2}\right)} = {}^{2m-1}\mathfrak{B}^{(m)},
\]

\noindent and finally

\[
\cos\frac{1-(-1)^r}{2}\varphi = \cos\frac{1-(-1)^{2m-1}}{2}\varphi = \cos\varphi.
\]

Finally, when $r$ is odd, the prefactor is $=1$, and when it is even,
it is $=1-\tfrac{2}{4}=\tfrac{1}{2}$, as it should be.

Similarly, I say that for $\cos\varphi^r$ the arbitrary term $h^{\text{tum}}$ will be

\[
= \frac{1}{2^{r-1}}\,{}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}+h\right)}\cos\left(2h+\frac{1-(-1)^r}{2}\right)\varphi.
\]

For when $r$ is even, $=2m$, since

\[
\frac{1-(-1)^r}{2} = 0,
\]

\noindent the expression becomes

\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+h)}\cos2h\varphi;
\]

\noindent and when it is odd, $=2m-1$, since we then have

\[
\frac{1-(-1)^{2m-1}}{2} = 1,
\]

\noindent the same expression becomes

\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+h)}\cos(2h+1)\varphi,
\]

\noindent as required.

To avoid cumbrous writing, the simple quantity

\[
\frac{1-(-1)^r}{2}
\]

\noindent could be denoted by a single symbol, e.\,g. $=a$, as is customary in analysis.
The expression would then reduce to

\SourceLeaf{71}
\[
\cos\varphi^r=(1+a)\frac{1}{2^r}.{}^{r}\mathfrak{B}^{(\frac12(r+a))}\cos a\varphi+.\,.\,.+\frac{1}{2^{r-1}}\mathfrak{B}^{(\frac12(r+a)+h)}\cos(2h+a)\varphi+.\,.\,.,
\]

\noindent and in this way two series that at first sight appeared utterly different can be included in a single, quite simple expression.

\Needspace{10\baselineskip}\par\smallskip\hrulefill\smallskip\par

\begin{center}\textbf{REMARKS.}\end{center}

The manuscript of this “Dissertatiuncula” was found in 1893 by Professor \textsc{Wilhelm Meyer} (Göttingen) in the records of the Royal Society of Sciences in Göttingen. E. \textsc{Schering} published it with a series of explanatory remarks in the “Göttinger Nachrichten” for 1893, no.\,15. The original manuscript gives neither the author's name nor the place or date of composition. Comparison of other manuscripts by \textsc{Gauss} with the present manuscript, however, removed any doubt that might otherwise have remained about \textsc{Gauss}'s authorship.

As for the subject matter, \textsc{Gauss} probably studied the works of \textsc{Lagrange} and \textsc{Euler} as early as the time when he attended the Collegium Carolinum in Braunschweig (1792 to 1795). His papers contain various excerpts from works by \textsc{Lagrange} and \textsc{Euler}, probably dating from that time. Among them are, in particular, excerpts from \textsc{Euler}'s Institutiones calculi integralis, part I, chapter 6, on which the Dissertatiuncula directly builds.

Although the contents likewise leave no doubt about \textsc{Gauss}'s authorship, the near-total dependence of the entire development on \textsc{Euler} can be reconciled with this only by supposing that the investigation in question originated either at the very beginning of \textsc{Gauss}'s studies in Göttingen (autumn 1795 to 1798) or even before that period. For \textsc{Euler} solves the problem of expanding $(1+n\cos\varphi)^\nu$ into the series

\[
A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + A^{(3)}\cos 3\varphi + .\,.\,.
\]

\noindent by giving only $A$ and $A^{(1)}$ directly and referring for the subsequent coefficients to a recurrence formula obtained by a natural device. Dispensing with this device, \textsc{Gauss} obtains the higher coefficients as well, namely $A^{(2)}$,\,.\,. by direct consideration, but otherwise reproduces all of \textsc{Euler}'s initial formulations and subsequent developments.

The citations to \textsc{Kästner} suggest that the final composition of the Dissertatiuncula dates from the beginning of the period of study in Göttingen. The paper cited near the end of no.\,10, by \textsc{Klügel}, belongs to the mathematical Commentationes of the Göttingen Society for 1793 and 94. The Commentationes were indeed published as a collected volume only in 1796, but \textsc{Gauss} probably had access to the individual papers earlier.

The absence of any reference to this paper in the scientific diary, which begins at the end of March 1796, would likewise support dating the Dissertatiuncula to the beginning of 1796 at the latest.

\Needspace{10\baselineskip}
One specific remark is still called for concerning the expansion in no.\,8, $\gamma$. The allegation of an error on \textsc{Euler}'s part is unfounded. \textsc{Gauss} himself made a slip in calculating the equations for $A^{(h)}$, $A^{(h+1)}$ by overlooking the factor $\frac{2}{\BareRoot{(1-nn)}}$ on the right-hand side. In the edition he prepared, \textsc{Schering} added this factor and thereby restored agreement with \textsc{Euler}. The present printing likewise gives the corrected formulas.\hfill\textsc{Fricke}.

\par\smallskip\hrulefill\smallskip\par

\pdfbookmark[1]{Proof of a theorem of Euler on exact differential expressions}{en01-div-72-0}\SourceLeaf{72}
\Needspace{14\baselineskip}\begin{center}\textbf{[PROOF OF A THEOREM STATED BY EULER ON EXACT DIFFERENTIAL EXPRESSIONS.]}\end{center}

\noindent\hspace*{\parindent}If $dW = Vdx$, with $W$ denoting a function of $x, y, p, q, r, s,$ then

\[
\begin{aligned}V ={}&\left(\frac{\partial W}{\partial x}\right) + p\left(\frac{\partial W}{\partial y}\right) + q\left(\frac{\partial W}{\partial p}\right) \\ &{}+ r\left(\frac{\partial W}{\partial q}\right) + s\left(\frac{\partial W}{\partial r}\right) + t\left(\frac{\partial W}{\partial s}\right).
\end{aligned}
\]

\par\noindent Hence

\[
N = \left(\frac{\partial V}{\partial y}\right) = \frac{d\left(\frac{\partial W}{\partial y}\right)}{dx},
\]
\[
P = \left(\frac{\partial V}{\partial p}\right) = \left(\frac{\partial W}{\partial y}\right) + \frac{d\left(\frac{\partial W}{\partial p}\right)}{dx},
\]
\[
Q = \left(\frac{\partial V}{\partial q}\right) = \left(\frac{\partial W}{\partial p}\right) + \frac{d\left(\frac{\partial W}{\partial q}\right)}{dx},
\]
\[
R = \left(\frac{\partial V}{\partial r}\right) = \left(\frac{\partial W}{\partial q}\right) + \frac{d\left(\frac{\partial W}{\partial r}\right)}{dx},
\]
\[
S = \left(\frac{\partial V}{\partial s}\right) = \left(\frac{\partial W}{\partial r}\right) + \frac{d\left(\frac{\partial W}{\partial s}\right)}{dx},
\]
\[
T = \left(\frac{\partial V}{\partial t}\right) = \left(\frac{\partial W}{\partial s}\right).
\]

\SourceLeaf{73}
It follows directly that

\[
S - \frac{dT}{dx} = \left(\frac{\partial W}{\partial r}\right),
\]
\[
R - \frac{dS}{dx} + \frac{d^2T}{dx^2} = \left(\frac{\partial W}{\partial q}\right),
\]
\[
Q - \frac{dR}{dx} + \frac{d^2S}{dx^2} - \frac{d^3T}{dx^3} = \left(\frac{\partial W}{\partial p}\right),
\]
\[
P - \frac{dQ}{dx} + \frac{d^2R}{dx^2} - \frac{d^3S}{dx^3} + \frac{d^4T}{dx^4} = \left(\frac{\partial W}{\partial y}\right),
\]
\[
N - \frac{dP}{dx} + \frac{d^2Q}{dx^2} - \text{etc.} = 0.
\]

The converse theorem can easily be proved from the same principles.

\noindent (Sept.\ 1800.)

\par\smallskip\hrulefill\smallskip\par

\Needspace{10\baselineskip}\noindent\hspace*{\parindent}The theorem states that the condition

\[
\left[N - \frac{dP}{dx} + \frac{d^2Q}{dx^2} - \frac{d^3R}{dx^3} + .\,.\,. = 0\right]
\]

\noindent holds when $Vdx$ is an exact differential. I gave the proof in my copy of \textsc{Euler}’s integral calculus [Volume III, page 518]. The proof of the [converse] theorem rests on the following points.

Since the expression $N - \frac{dP}{dx} + \frac{ddQ}{dx^2} - \text{etc.}$ is derived in a definite way from the nature of the function $V$, we denote it by $fV$, and similarly denote $P - \frac{dQ}{dx} + \frac{ddR}{dx^2} - \text{etc.}$ by $f^{\prime}V$, and so on.

Set $\int f^{\prime}V  .  dy = W^{0}$ by integrating with only $y$ treated as variable, and set the exact differential $dW^{0} = V^{0}dx$. Then\HistoricalNote{*)}{*)}{Both conclusions are connected with the proof at the cited place in \textsc{Euler}’s integral calculus. With $W^{0}$ in place of $W$, it gives $f^{\prime}V^{0} = \dfrac{\partial W^{0}}{\partial y}$, hence $= f^{\prime}V$, and $fV^{0} = 0$, hence $= fV$.}

\[
\left.\begin{array}{l}
f^{\prime}V^{0} = f^{\prime}V \\
fV^{0} = fV
\end{array}\right\}
\text{ and hence }
\begin{array}{l}
f^{\prime}(V - V^{0}) = 0, \\
f(V - V^{0}) = 0.
\end{array}
\]

\noindent Now since

\[
\frac{\partial(V - V^{0})}{\partial y} = f(V - V^{0}) + \frac{df^{\prime}(V - V^{0})}{dx}
\]

\noindent [holds,. we also have $\dfrac{\partial(V - V^{0})}{\partial y} = 0$] and $V - V^{0}$ contains no $y$.

\SourceLeaf{74}
\Needspace{8\baselineskip}
Next set

\[
\int f^{\prime\prime}(V - V^{0})\,dp = W^{\prime},
\]

\noindent integrating with only $p$ treated as variable (that is, with $x, q, r$, etc. held constant), and set

\[
dW^{\prime} = V^{\prime}dx.
\]

\noindent Then, since $W^{\prime}$ contains no $y$,

\[
fV^{\prime} = 0, \qquad f^{\prime}V^{\prime} = 0, \qquad f^{\prime\prime}V^{\prime} = f^{\prime\prime}(V - V^{0}),
\]

\noindent and hence also

\[
{}^{\prime}f(V - V^{0} - V^{\prime}) = 0, \qquad f^{\prime}(V - V^{0} - V^{\prime}) = 0, \qquad f^{\prime\prime}(V - V^{0} - V^{\prime}) = 0,
\]

\noindent and $V - V^{0} - V^{\prime}$ will contain neither $y$ nor $p$.

\Needspace{8\baselineskip}
Next set

\[
\int f^{\prime\prime\prime}(V - V^{0} - V^{\prime})\,dq = W^{\prime\prime} \qquad \text{and} \qquad dW^{\prime\prime} = V^{\prime\prime}dx,
\]

\noindent then likewise

\[
\begin{aligned}f(V - V^{0} - V^{\prime} - V^{\prime\prime}) &={} f^{\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime})\\ &={} f^{\prime\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime})\\ &={} f^{\prime\prime\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime}) = 0,\end{aligned}
\]

\noindent and $V - V^{0} - V^{\prime} - V^{\prime\prime}$ contains none of $y$, $p$, or $q$, and contains only $x, r, s$, etc.

Likewise,

\[
V - V^{0} - V^{\prime} - V^{\prime\prime} - V^{\prime\prime\prime} \text{ contains only } x, s, t,
\]
\[
V - V^{0} - V^{\prime} - V^{\prime\prime} - V^{\prime\prime\prime} - V^{\mathrm{IV}} \text{ contains only } x, t,
\]
\[
V - V^{0} - V^{\prime} - .\,.\,. - V^{\mathrm{V}} \text{ contains only } x.
\]

\noindent Now let

\[
\int (V - V^{0} - V^{\prime} - .\,.\,. - V^{\mathrm{V}})\,dx = \Omega,
\]

\noindent then

\[
\int V dx = \Omega + W^{0} + W^{\prime} + W^{\prime\prime} + .\,. + W^{\mathrm{V}},
\]

\noindent which was to be proved.

\SourceLeaf{75}
\Needspace{10\baselineskip}\begin{center}
\textbf{REMARKS ON THE TWO PRECEDING FRAGMENTS ON A THEOREM OF EULER.}
\end{center}

\noindent\hspace*{\parindent}\textsc{Gauss} treats this theorem of \textsc{Euler}: “The function
$V(x, y, p, q, r, s, .\,.\,.)$ of $x, y, p=\dfrac{dy}{dx}$, $q=\dfrac{dp}{dx}$, $r=\dfrac{dq}{dx}$, $s=\dfrac{dr}{dx}$, $.\,.\,.$
has the necessary and sufficient condition
\[
N-\dfrac{dP}{dx}+\dfrac{d^2Q}{dx^2}-\dfrac{d^3R}{dx^3}+\dfrac{d^4S}{dx^4}-.\,.\,.=0
\]
for yielding an exact differential $Vdx$, where $N, P, Q, R, S, .\,.\,.$ denote the partial derivatives
\[
\begin{aligned}N=\dfrac{\partial V}{\partial y},\quad P=\dfrac{\partial V}{\partial p},\quad Q=\dfrac{\partial V}{\partial q},\\ R=\dfrac{\partial V}{\partial r},\quad S=\dfrac{\partial V}{\partial s},\ .\,.\,.
\end{aligned}
\]
of $V$.” \textsc{Euler} stated this theorem and its converse in the third part of his
‘Institutiones calculi integralis’, in \S\,92 of the appendix on the calculus of variations, and proved
them from the preceding developments of the calculus of variations.
\textsc{Gauss} recorded his direct proof of the theorem, reproduced above, at the relevant place
in his personal copy of \textsc{Euler}’s Institutiones calculi integralis. \textsc{Gauss} wrote
the proof of the converse developed in the second fragment in his copy of
\textsc{Klügel}’s Lexicon, Vol.\,I.

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

\clearpage
\pdfbookmark[1]{Four notes on the inversion of power series}{en01-div-76-0}\SourceLeaf{76}
\Needspace{10\baselineskip}\begin{center}
\textbf{[FOUR NOTES ON THE INVERSION OF POWER SERIES.]}
\end{center}

\Needspace{10\baselineskip}\begin{center}
\textsc{Gauss} to \textsc{Olbers}, 12.\ December 1813.
\end{center}

\noindent\hspace*{\parindent}.\,.\,.\,.\,.\,.\ Today I made a neat little discovery that I would like
to share with you. It is a special, very short proof of the series inversion formula. One can, of course,
derive it very easily as a particular case of \textsc{Lagrange}'s general inversion formula,
but it is pleasant to be able to derive it independently
in a few strokes of the pen.

\noindent\hspace*{\parindent}I set
\[
\begin{array}{l}
x+\alpha xx+\beta x^3+\gamma x^4+\text{etc.}=X,\\[4pt]
y+\alpha yy+\beta y^3+\gamma y^4+\text{etc.}=Y,\\[4pt]
\log\Bigl(1-\dfrac{x}{y}\Bigr)-\log\Bigl(1-\dfrac{X}{Y}\Bigr)=\Omega,\\[4pt]
Y^{-n}=y^{-n}\bigl(1+(n,1)y+(n,2)yy+(n,3)y^3+\text{etc.}\bigr).
\end{array}
\]

\noindent First, we have:
\[
\begin{array}{l}
\Omega=\dfrac{X}{Y}+\dfrac{X^2}{2Y^2}+\dfrac{X^3}{3Y^3}+\text{etc.}\\[6pt]
\hphantom{\Omega=}-\dfrac{x}{y}-\dfrac{x^2}{2y^2}-\dfrac{x^3}{3y^3}-\text{etc.}\\[6pt]
=\dfrac{X}{y}+(1,1)X+(1,2)Xy+.\,.\,.\,.\\[6pt]
\hphantom{=}+\dfrac{X^2}{2yy}+(2,1)\dfrac{X^2}{2y}+(2,2)\dfrac{X^2}{2}+(2,3)\dfrac{X^2y}{2}+.\,.\,.\,.\\[6pt]
\hphantom{=}+\dfrac{X^3}{3y^3}+(3,1)\dfrac{X^3}{3yy}+(3,2)\dfrac{X^3}{3y}+(3,3)\dfrac{X^3}{3}+(3,4)\dfrac{X^3y}{3}+.\,.\,.\,.\\[6pt]
.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[6pt]
.\,.\,.\,.\,.-\dfrac{x^3}{3y^3}-\dfrac{xx}{2yy}-\dfrac{x}{y}.
\end{array}
\]

\SourceLeaf{77}
\noindent\hspace*{\parindent}Second, we also have:
\[
\begin{aligned}\Omega &=-\log\Bigl(\dfrac{Y-X}{y-x} . \dfrac{y}{Y}\Bigr)\\ &=-\log\left\{\dfrac{1+\alpha(y+x)+\beta(yy+yx+xx)+\text{etc.}}{1+\alpha y+\beta yy+\gamma y^3+\text{etc.}}\right\}
\end{aligned}
\]
\[
=-\log\left\{1+\dfrac{\alpha x+\beta(yx+xx)+\gamma(yyx+yxx+x^3)+\text{etc.}}{1+\alpha y+\beta yy+\gamma y^3+\text{etc.}}\right\}.
\]

\noindent\hspace*{\parindent}This second expression shows that $\Omega$ contains no powers of $y$ with
negative exponents. Hence
\[
\dfrac{X}{y}+(2,1)\dfrac{X^2}{2y}+(3,2)\dfrac{X^3}{3y}+\text{etc.}-\dfrac{x}{y}
\]
\noindent must be identically $=0$, or
\[
x=X+\tfrac{1}{2}(2,1)X^2+\tfrac{1}{3}(3,2)X^3+\text{etc.},
\]
\noindent which is the reversion formula.

In the same way we obtain the coefficients of the series that express $x^2$, $x^3$ etc., or any positive integer
power of $x$ in terms of $X$, and with a few simple devices one can extend this to fractional
exponents. For negative exponents, some additional, slightly more intricate considerations would
\mbox{be needed. .\,.\,.\,.\,.\,.\,.}

\Needspace{10\baselineskip}\begin{center}
\textbf{REVERSION OF SERIES.}
\end{center}

\[
x-a^{\prime}xx-a^{\prime\prime}x^3-a^{\prime\prime\prime}x^4-a^{\mathrm{IV}}x^5-.\,.\,.\,.=y
\]
\[
\begin{aligned}x^m={}&\sum a^{\prime\lambda^{\prime}}a^{\prime\prime\lambda^{\prime\prime}}a^{\prime\prime\prime\lambda^{\prime\prime\prime}}.\,.\,. y^{m+\nu}\,\\
&\dfrac{m(\mu+\nu+m-1)(\mu+\nu+m-2)(\mu+\nu+m-3).\,.\,.(\nu+m+1)}
{1.2.3.\,.\,.\lambda^{\prime}.1.2.3.\,.\,.\lambda^{\prime\prime}.1.2.3.\,.\,.\lambda^{\prime\prime\prime}\,\text{etc.}}\,,
\end{aligned}
\]

\noindent where
\[
\begin{array}{l}
\mu=\lambda^{\prime}+\lambda^{\prime\prime}+\lambda^{\prime\prime\prime}+\text{etc.}\\[4pt]
\nu=\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}+\text{etc.}
\end{array}
\]

\noindent and $\lambda^{\prime}$, $\lambda^{\prime\prime}$, $\lambda^{\prime\prime\prime}$ etc. take all possible combinations of values
that are neither fractional nor negative.

\SourceLeaf{78}
\Needspace{10\baselineskip}\begin{center}
\textbf{THE INVERSION OF SERIES.}
\end{center}

\noindent\hspace*{\parindent}Let
\[
\begin{array}{l}
x+axx+bx^3+cx^4+\text{etc.}=y,\\[4pt]
u+axuu+bxxu^3+cx^3u^4+\text{etc.}=z,\\[4pt]
-\log\Bigl(1-\dfrac{xz}{y}\Bigr)=\Omega,\\[4pt]
\dfrac{1}{y}=\dfrac{1}{x}\bigl(1+(1,1)x+(1,2)xx+(1,3)x^3+\text{etc.}\bigr),\\[4pt]
\dfrac{1}{yy}=\dfrac{1}{xx}\bigl(1+(2,1)x+(2,2)xx+(2,3)x^3+\text{etc.}\bigr),\\[4pt]
\dfrac{1}{y^3}=\dfrac{1}{x^3}\bigl(1+(3,1)x+(3,2)xx+(3,3)x^3+\text{etc.}\bigr),\\[4pt]
\text{and\,so\,on,\ \ or more generally}\\[4pt]
y^{-m}=x^{-m}\bigl(1+(m,1)x+(m,2)xx+(m,3)x^3+\text{etc.}\bigr).
\end{array}
\]

\noindent This gives
\[
\begin{array}{l}
\Omega=z+(1,1)xz+(1,2)xxz+(1,3)x^3z+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{2}zz+\tfrac{1}{2}(2,1)xzz+\tfrac{1}{2}(2,2)xxzz+\tfrac{1}{2}(2,3)x^3zz+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{3}z^3+\tfrac{1}{3}(3,1)xz^3+\tfrac{1}{3}(3,2)xxz^3+\tfrac{1}{3}(3,3)x^3z^3+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{4}z^4+\tfrac{1}{4}(4,1)xz^4+\tfrac{1}{4}(4,2)xxz^4+\tfrac{1}{4}(4,3)x^3z^4+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\text{etc.}
\end{array}
\]

Suppose that substituting the value of $z$ into this expression gives
\[
\begin{array}{l}
\Omega=u+[1,1]xu+[1,2]xxu+[1,3]x^3u+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{2}uu+[2,1]xuu+[2,2]xxuu+[2,3]x^3uu+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{3}u^3+[3,1]xu^3+[3,2]xxu^3+[3,3]x^3u^3+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{4}u^4+[4,1]xu^4+[4,2]xxu^4+[4,3]x^3u^4+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\text{etc.,}
\end{array}
\]
\noindent then we have
\[
\begin{aligned}\text{I.}\quad &u+[2,1]xuu+[3,2]xxu^3+[4,3]x^3u^4+\text{etc.}=\\ &z+\tfrac{1}{2}(2,1)xzz+\tfrac{1}{3}(3,2)xxz^3+\tfrac{1}{4}(4,3)x^3z^4+\text{etc.,}
\end{aligned}
\]

\SourceLeaf{79}
\[
\begin{aligned}
\text{II.}\quad & \tfrac12 uu+[3,1]xu^3+[4,2]xxu^4+[5,3]x^3u^5+\text{etc.} = \\
& \tfrac12 zz+\tfrac13(3,1)xz^3+\tfrac14(4,2)xxz^4+\tfrac15(5,3)x^3z^5+\text{etc.,}\\[6pt]
\text{III.}\quad & \tfrac13 u^3+[4,1]xu^4+[5,2]xxu^5+[6,3]x^3u^6+\text{etc.} = \\
& \tfrac13 z^3+\tfrac14(4,1)xz^4+\tfrac15(5,2)xxz^5+\tfrac16(6,3)x^3z^6+\text{etc.,}\\[6pt]
\text{IV.}\quad & \tfrac14 u^4+[5,1]xu^5+[6,2]xxu^6+[7,3]x^3u^7+\text{etc.} = \\
& \tfrac14 z^4+\tfrac15(5,1)xz^5+\tfrac16(6,2)xxz^6+\tfrac17(7,3)x^3z^7+\text{etc.,}
\end{aligned}
\]

\noindent and\,so\,on.

But we also have

\[
\begin{aligned}\Omega ={}& -\log(1-u)\\ &-\log\left(1+\frac{\begin{gathered}axu+bx^2(u+uu)+cx^3(u+uu+u^3)\\ {}+dx^4(u+uu+u^3+u^4)+.\,.\,.\,.\end{gathered}}{1+ax+bxx+cx^3+dx^4+\text{etc.}}\right).
\end{aligned}
\]

The first part gives

\[
u+\tfrac12 uu+\tfrac13 u^3+\tfrac14 u^4+\text{etc.,}
\]

\noindent the other gives only terms that contain both $u$ and $x$ as factors, with the exponent of $x$ equal to or greater than that of $u$. It follows that:

\[
\begin{aligned}
& [2,1]=0,\\
& [3,1]=0,\quad [3,2]=0,\\
& [4,1]=0,\quad [4,2]=0,\quad [4,3]=0
\end{aligned}
\]

\noindent and\,so\,on.

Thus all terms after the first vanish on the left-hand sides of equations I, II, III, IV etc. Multiplying these equations by $x$, $2xx$, $3x^3$, $4x^4$ and\,so\,on, respectively, and then setting $u=1$, we obtain

\[\text{I.}\quad x = y + \tfrac12(2,1)yy+\tfrac13(3,2)y^3+\tfrac14(4,3)y^4+\text{etc.,}\]

\[\text{II.}\quad xx = yy+\tfrac23(3,1)y^3+\tfrac24(4,2)y^4+\tfrac25(5,3)y^5+\text{etc.,}\]

\[\text{III.}\quad x^3 = y^3+\tfrac34(4,1)y^4+\tfrac35(5,2)y^5+\tfrac36(6,3)y^6+\text{etc.,}\]

\[\text{IV.}\quad x^4 = y^4+\tfrac45(5,1)y^5+\tfrac46(6,2)y^6+\tfrac47(7,3)y^7+\text{etc.}\]

\noindent and\,so\,on, or more generally

\[
\begin{aligned}x^m ={}&y^m + \frac{m}{m+1}(m+1,1)y^{m+1}+\frac{m}{m+2}(m+2,2)y^{m+2}\\ &{}+\frac{m}{m+3}(m+3,3)y^{m+3}+\text{etc.}
\end{aligned}
\]

\SourceLeaf{80}
\noindent or

\[
\frac{x^m\,\text{Coeff.}\,y^n}{m} = \frac{y^{-n}\,\text{Coeff.}\,x^{-m}}{n}.
\]

1820 Jun. 22.

\Needspace{10\baselineskip}\begin{center}
GENERAL INVERSION OF SERIES.
\end{center}

\noindent\hspace*{\parindent}Let the given equation be

\[
p^m = q^n+aq^{n+\nu}+bq^{n+2\nu}+cq^{n+3\nu}+\text{etc.} = Q.
\]

\noindent The aim is to express $q^\theta$ as a function of $p$.

Solution: Set

\[
q^\nu = x,\qquad (1+ax+bxx+cx^3+\text{etc.})^{-\frac{\nu}{n}} = fx,\qquad p^{\frac{\nu m}{n}} = u,
\]

\noindent then the given equation becomes $x = u\,.\,fx$, and the quantity sought is

\[
q^\theta = x^{\frac{\theta}{\nu}} = u^{\frac{\theta}{\nu}}fx^{\frac{\theta}{\nu}}.
\]

First set

\[
x = t+u\,.\,fx,
\]

\Needspace{7\baselineskip}
\noindent then by \textsc{Lagrange}'s theorem we have

\[
\begin{aligned}fx^\lambda ={}& ft^\lambda + \frac{\lambda u}{\lambda+1}\frac{dft^{\lambda+1}}{dt} \\ &{}+ \frac{\lambda uu}{(\lambda+2)\,1.2}\frac{d^2ft^{\lambda+2}}{dt^2} \\ &{}+ \frac{\lambda u^3}{(\lambda+3)\,1.2.3}\frac{d^3ft^{\lambda+3}}{dt^3}+.\,.\,.,
\end{aligned}
\]

\noindent which, since we are to set $t=0$ after differentiation, can also be written as follows:

\[
\begin{aligned}fx^\lambda ={}& [ft^\lambda]_{\text{Coeff}\,t^{0}}\\ &{}+ \frac{\lambda u}{\lambda+1}[ft^{\lambda+1}]_{\text{Coeff}\,t}\\ &{}+ \frac{\lambda uu}{\lambda+2}[ft^{\lambda+2}]_{\text{Coeff}\,tt}+\text{etc.}
\end{aligned}
\]

Here any other letter may be used in place of $t$, for\,example $q^\nu$. Hence, since $fq^\nu = \left(\dfrac{Q}{q^n}\right)^{-\frac{\nu}{n}} = q^\nu Q^{-\frac{\nu}{n}}$,

\[
\begin{aligned}fx^\lambda ={}& \left[q^{\nu\lambda}Q^{-\frac{\lambda\nu}{n}}\right]_{\text{Coeff}\,q^{0}}\\ &{}+ \frac{\lambda u}{\lambda+1}\left[q^{\nu(\lambda+1)}Q^{-\frac{(\lambda+1)\nu}{n}}\right]_{\text{Coeff}\,q^\nu}\\ &{}+ \frac{\lambda uu}{\lambda+2}\left[q^{\nu(\lambda+2)}Q^{-\frac{(\lambda+2)\nu}{n}}\right]_{\text{Coeff}\,q^{2\nu}}+\text{etc.}
\end{aligned}
\]

\SourceLeaf{81}
\noindent or equivalently

\[
\begin{aligned}fx^\lambda ={}& \left[Q^{-\frac{\lambda\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}\\ &{}+ \frac{\lambda u}{\lambda+1}\left[Q^{-\frac{(\lambda+1)\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}\\ &{}+ \frac{\lambda uu}{\lambda+2}\left[Q^{-\frac{(\lambda+2)\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}+.\,.\,.\,..
\end{aligned}
\]

\noindent Hence, setting $\lambda = \dfrac{\theta}{\nu}$, we obtain

\[
\begin{aligned}q^\theta ={}& u^{\frac{\theta}{\nu}}\left[Q^{-\frac{\theta}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+\nu} .  u^{\frac{\theta+\nu}{\nu}}\left[Q^{-\frac{\theta+\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+2\nu} .  u^{\frac{\theta+2\nu}{\nu}}\left[Q^{-\frac{\theta+2\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}+.\,.\,.\,.
\end{aligned}
\]

\Needspace{7\baselineskip}
\noindent or

\[
\begin{aligned}q^\theta ={}& p^{\frac{\theta m}{n}}\left[Q^{-\frac{\theta}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+\nu} .  p^{\frac{(\theta+\nu)m}{n}}\left[Q^{-\frac{\theta+\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+2\nu} .  p^{\frac{(\theta+2\nu)m}{n}}\left[Q^{-\frac{\theta+2\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}+.\,.\,.\,..
\end{aligned}
\]

\Needspace{7\baselineskip}Thus if we set $q^\theta = P$, we have

\[
[P]_{\text{Coeff}\,p^\mu} = \frac{\theta m}{\mu n}\left[Q^{-\frac{\mu}{m}}\right]_{\text{Coeff}\,q^{-\theta}}.
\]

\noindent This result may also be expressed as follows: $\dfrac{dP}{dp}$ is the term in the expansion of

\[
\frac{m\theta\left(\dfrac{p^m}{Q}\right)^{\frac{\theta}{n}}q^\theta}{np\left(1-\left(\dfrac{p^m}{Q}\right)^{\frac{\nu}{n}}\right)}
\]

\noindent in powers of $q$, namely the term that contains no $q$.

The general problem would then be as follows. The relation between $p$ and $q$ is given by the equation

\[
P = Q,
\]

\noindent where $P$ is a function of $p$ and $Q$ is a function of $q$ of the form

\[
q^n+aq^{n+\nu}+bq^{n+2\nu}+cq^{n+3\nu}+\text{etc.}
\]

\noindent The aim is to express $fq$ as a function of $p$.

\SourceLeaf{82}
\noindent\hspace*{\parindent}Let $\mathfrak{P}$ denote the required function. We then have:

\[
\begin{aligned}\left(\frac{d\mathfrak{P}}{dP}\right) ={}& \text{constant part, or the part free of } q \text{, in }\\ &\frac{q\,.\,f^{\prime}q\,.\,f\dfrac{P^{\frac1n}}{Q}}{nP\left(1-\left(\dfrac{P}{Q}\right)^{\frac{\nu}{n}}\right)}.
\end{aligned}
\]

\Needspace{28\baselineskip}\begin{center}
REMARKS ON THE NOTES ON SERIES INVERSION.
\end{center}

\noindent\hspace*{\parindent}The first note is taken from a letter to \textsc{Olbers} dated 12.\,Dec. 1813. The expansion coefficient denoted there by the symbol $(n,\nu)$ is given explicitly by the multinomial theorem in the form

\[
(n,\nu) = \sum_\lambda \frac{(n+\mu-1)(n+\mu-2).\,.\,.(n+1)n}{\lambda^{\prime}!\,\lambda^{\prime\prime}!\,\lambda^{\prime\prime\prime}!\,.\,.\,.\,.}\, a^{\prime\lambda^{\prime}}a^{\prime\prime\lambda^{\prime\prime}}a^{\prime\prime\prime\lambda^{\prime\prime\prime}}.\,.\,.,
\]

\noindent when $a^{\prime}=-\alpha$, $a^{\prime\prime}=-\beta$, $a^{\prime\prime\prime}=-\gamma$, .\,.\,. are substituted. The sum extends over all sets of nonnegative integers $\lambda^{\prime}$, $\lambda^{\prime\prime}$, .\,.\,., satisfying the equation $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}+.\,.\,.=\nu$, and $\mu=\lambda^{\prime}+\lambda^{\prime\prime}+\lambda^{\prime\prime\prime}+.\,.\,.$.

The second note, which \textsc{Gauss} wrote in his copy of »\textsc{Hobert} und \textsc{Ideler}, trigonometrische Tafeln« (first page of the cover), gives explicitly the generalization indicated at the end of the first note. The inversion formula in question can easily be verified by means of the expression for $(n,\nu)$ just derived.

In the third note, which is on a separate slip and bears the date 1820 Jun.\,22, the generalization of the first note to arbitrary powers of $x$ is again developed explicitly by a slightly modified method. The inference from the two representations of $\Omega$ to equations I, II, .\,.\,. rests on a consideration of homogeneity.

The fourth derivation probably dates from 1816 and is found in a handbook. Here the symbol $[Fx]_{\text{Coeff.}\,x^n}$ means the coefficient of $x^n$ in the expansion of $F(x)$ in powers of $x$. \hfill\textsc{Fricke.}

\clearpage
\pdfbookmark[1]{A new proof of Lagrange’s theorem}{en01-div-83-0}\SourceLeaf{83}
\Needspace{10\baselineskip}\begin{center}
\textbf{NEW PROOF OF LAGRANGE'S THEOREM.}
\end{center}

\noindent\hspace*{\parindent}The important theorem of Mr. \textsc{de la Grange}, according to which every function of
$x$ is represented by a series in powers of $u$ when $x=t+uX$,
was already proved ingeniously by its discoverer\HistoricalNote{*)}{*)}{Hist.\ de l'Ac.\ de Berlin T.\ XXIV, Année 1768 (Berlin 1770), p.\ 275. The entire paper can be found in translation in the third volume with which Mr.\ \textsc{Michelsen} supplemented \textsc{Euler}'s Analysis des Unendlichen. Recently Mr.\ D.\ \textsc{Murhard} also sought to make this proof better known by providing a concise extract in a program of his own.}.
This proof assumes the following form for $X$.
\begin{center}
$\displaystyle ax^2+bx^3+cx^4+.\,.\,.\,.$\HistoricalNote{**)}{**)}{The same applies to the inversion formula that Mr.\ \textsc{Eschenbach} discovered independently and Mr.\ M.\ \textsc{Rothe} proved, and which can easily be connected with \textsc{Lagrange}'s theorem.}
\end{center}
\noindent The proof is also rather lengthy. For these reasons, several geometers have sought
to derive the theorem solely from the nature of functions\HistoricalNote{***)}{***)}{\textsc{Lexell}, Comm.\ nov.\ Petr., T.\ XVI (1772), p.\ 230.\par
\textsc{Condorcet}, Miscell.\ Taurin., T.\ V (1770--73), Classe Math.\ p.\ 7.\par
\textsc{Cousin}, Astronomie physique, p.\ 15 (Paris 1787).\par
\textsc{Pfaff}, Archiv der r.\ u.\ a.\ M., 1.\ Band (1795), S.\ 81.}.
Of all these attempts, however, only the proof by Prof.\ \textsc{Pfaff} is completely
rigorous. The others are essentially mere induction. I hope some readers will
be pleased to find another equally rigorous proof here, which has nothing in
common with the proof by Prof.\ \textsc{Pfaff}. The main idea is essentially
the same as in \textsc{Cousin}'s proof, but the execution seems to me new and
simple. A variety of methods always serves to shed more light on a truth, and
the present theorem seems so far to be less well known among us than it deserves.

\Needspace{35\baselineskip}\SourceLeaf{84}

\begin{center}
I.
\end{center}

\noindent\hspace*{\parindent}Since for $u = 0$ we have $x = t$, \textsc{Taylor}'s theorem gives

\[
\varphi x = \varphi t + u \frac{d\varphi x}{du} + \frac{uu}{1.2}\frac{d^2\varphi x}{du^2}
+ \frac{u^3}{1.2.3}\frac{d^3\varphi x}{du^3} + \text{etc.},
\]

\Needspace{23\baselineskip}\noindent where the values of the quantities $\dfrac{d\varphi x}{du}$, $\dfrac{d^2\varphi x}{du^2}$, etc.\ are to be taken at
$u = 0$. In general, however,

\[
\frac{d\varphi x}{du} = X\frac{d\varphi x}{dt},
\]

\[
\frac{d^2\varphi x}{du^2} = \frac{dX^2 \frac{d\varphi x}{dt}}{dt},
\]

\[
\frac{d^3\varphi x}{du^3} = \frac{d^2X^3 \frac{d\varphi x}{dt}}{dt^2},
\]

\[
\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot,
\]

\noindent as I shall prove in a moment. It is also easy to see that for $u = 0$, i.\,e.\
$x = t$, the following expressions change as indicated,

\[
X\frac{d\varphi x}{dt},\quad \frac{dX^2 \frac{d\varphi x}{dt}}{dt},\quad
\text{etc.\ into}\quad X\frac{d\varphi x}{dx},\quad \frac{dX^2 \frac{d\varphi x}{dx}}{dx},\quad \text{etc.}
\]

\noindent with $x = t$ then to be substituted in the resulting expressions. This gives

\[
\varphi x = \varphi t + uX\frac{d\varphi x}{dx} + \frac{uu}{1.2}\frac{dX^2 \frac{d\varphi x}{dx}}{dx}
+ \frac{u^3}{1.2.3}\frac{d^2X^3 \frac{d\varphi x}{dx}}{dx^2} + \cdot\,\cdot\,\cdot,
\]

\noindent where $x = t$ is to be substituted, and this is Mr. \textsc{de la Grange}'s formula.

\medskip

\Needspace{10\baselineskip}\begin{center}
II.
\end{center}

\noindent\hspace*{\parindent}I prove the transformations used here as follows:

\noindent\hspace*{\parindent}I differentiate the given equation $x = t + uX$ with respect to $t$ and to $u$,
which gives

\[
\frac{dx}{dt} = 1 + u\frac{dX}{dt} = 1 + u\frac{dX}{dx}\frac{dx}{dt},
\]

\[
\frac{dx}{du} = X + u\frac{dX}{du} = X + u\frac{dX}{dx}\frac{dx}{du}.
\]

\Needspace{7\baselineskip}\SourceLeaf{85}

\noindent
Eliminating $\dfrac{dX}{dx}$ from these gives

\[
\frac{dx}{du} = X\frac{dx}{dt}.
\]

\noindent
Now since

\[
\frac{d\varphi x}{dt} = \frac{d\varphi x}{dx}\frac{dx}{dt} \qquad \text{and} \qquad
\frac{d\varphi x}{du} = \frac{d\varphi x}{dx}\frac{dx}{du},
\]

\noindent
we have:

\begin{equation}\tag{1}
\frac{d\varphi x}{du} = X\frac{d\varphi x}{dt},
\end{equation}

\noindent
and consequently, if we replace $\varphi x$ by $X$ (which is permissible),

\begin{equation}\tag{2}
\frac{dX}{du} = X\frac{dX}{dt},
\end{equation}

\Needspace{12\baselineskip}\noindent
Differentiating (1) again with respect to $t$ and $u$ gives

\begin{equation}\tag{3}
\frac{d^2\varphi x}{dt\,du}=\frac{dX}{dt}\frac{d\varphi x}{dt}+X\frac{d^2\varphi x}{dt^2},
\end{equation}
\[
\frac{d^2\varphi x}{du^2}=\frac{dX}{du}\frac{d\varphi x}{dt}+X\frac{d^2\varphi x}{dt\,du},
\]

\noindent
Substituting the values found for $\dfrac{d^2\varphi x}{dt\,du}$ and $\dfrac{dX}{du}$
gives

\[
\frac{d^2\varphi x}{du^2} = 2X\frac{dX}{dt}\frac{d\varphi x}{dt} + X^2\frac{d^2\varphi x}{dt^2}
\]

\noindent
or

\begin{equation}\tag{4}
\frac{d^2\varphi x}{du^2} = \frac{dX^2 \frac{d\varphi x}{dt}}{dt}.
\end{equation}

\noindent
Differentiating this equation in turn with respect to $u$ gives

\[
\frac{d^3\varphi x}{du^3} = \frac{d^2X^2 \frac{d\varphi x}{dt}}{dt\,du}.
\]

\noindent\hspace*{\parindent}Since, as is well known, it makes no difference whether one differentiates $X^2\dfrac{d\varphi x}{dt}$ first with respect to
$t$ and then with respect to $u$, or in the reverse order, and

\[
\frac{dX^2 \frac{d\varphi x}{dt}}{du}\mathord{\cdot} = 2X\frac{dX}{du}\frac{d\varphi x}{dt} + X^2\frac{d^2\varphi x}{dt\,du}
\]

\noindent
or, on substituting the values of $\dfrac{dX}{du}$, $\dfrac{d^2\varphi x}{dt\,du}$ from
(2) and (3),

\Needspace{6\baselineskip}\SourceLeaf{86}

\[
= X^3\frac{d^2\varphi x}{dt\,du} + 3X^2\frac{dX}{dt}\frac{d\varphi x}{dt}
= \frac{dX^3 \frac{d\varphi x}{dt}}{dt},
\]

\noindent
it follows that

\begin{equation}\tag{5}
\frac{d^3\varphi x}{du^3} = \frac{d^2X^3 \frac{d\varphi x}{dt}}{dt^2}.
\end{equation}

\noindent\hspace*{\parindent}One likewise finds

\[
\frac{d^4\varphi x}{du^4} = \frac{d^3X^4 \frac{d\varphi x}{dt}}{dt^3} \quad \text{u.\,s.\,f.}
\]

\Needspace{9\baselineskip}\noindent\hspace*{\parindent}\textls{In general, however}, differentiating $X^n\dfrac{d\varphi x}{dt}$ with respect to $u$ and applying
substitutions (3) and (4) gives

\begin{equation}\tag{6}
\frac{dX^n \frac{d\varphi x}{dt}}{du} = \frac{dX^{n+1} \frac{d\varphi x}{dt}}{dt}.
\end{equation}

\noindent
If, then, the law holds through term $n^{\text{te}}$, or

\[
\frac{d^n\varphi x}{du^n} = \frac{d^{n-1}X^n \frac{d\varphi x}{dt}}{dt^{n-1}},
\]

\noindent
then differentiating with respect to $u$ gives

\[
\frac{d^{n+1}\varphi x}{du^{n+1}} = \frac{d\,d^{n-1}X^n\frac{d\varphi x}{dt}}{du . dt^{n-1}}
= \frac{d^{n-1}dX^n\frac{d\varphi x}{dt}}{dt^{n-1}du},
\]

\noindent
[thus], by (6),

\begin{equation}\tag{7}
\frac{d^{n+1}\varphi x}{du^{n+1}} = \frac{d^nX^{n+1} \frac{d\varphi x}{dt}}{dt^n},
\end{equation}

\noindent
i.\,e.\ [the rule holds] for the next term as well.

\noindent\hspace*{\parindent}Thus equations (1), (4), (5) give the transformations above for the first three
terms, and (6) establishes their validity for all the following terms.

\medskip

\Needspace{10\baselineskip}\begin{center}
\textbf{REMARK ON THE PAPER »NEW PROOF OF LAGRANGE'S THEOREM«.}
\end{center}

\noindent\hspace*{\parindent}According to an entry in the diary mentioned on p. 20, \textsc{Gauss} found a
proof of \textsc{Lagrange}'s theorem on 27 December 1796. The paper printed above is
written on a single slip of paper without a date, but there can be no doubt that this is
the derivation \textsc{Gauss} found at the end of 1796. Publication at the time was
prevented only by various chance circumstances
(cf.\ \textsc{Sartorius von Waltershausen}, Gauss zum Gedächtniss, p. 22).

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

\clearpage
\pdfbookmark[1]{Lagrange’s theorem derived as clearly as possible}{en01-div-87-0}\SourceLeaf{87}%

\begin{center}
\large LAGRANGE'S THEOREM,\\ DERIVED IN THE CLEAREST POSSIBLE WAY.
\end{center}

\Needspace{8\baselineskip}
\begin{center}\textls[90]{I. Special case.}\end{center}

\noindent Basic equation: \quad $x = t + u x^{\lambda},$

\noindent To be found: \quad $x^n = t^n + T_1 u + T_2 uu + T_3 u^3 + \text{u.\,s.\,w.}$

\noindent Here $T_1$, $T_2$, $T_3$, and so on are functions of $t$ that may be taken to become $\Theta_1$, $\Theta_2$, $\Theta_3$, and so on if, wherever $n$ occurs in them, one writes $n+\lambda$ in its place. Thus it is evident that:

\[ x^{n+\lambda} = t^{n+\lambda} + \Theta_1 u + \Theta_2 uu + \Theta_3 u^3 + \text{u.\,s.\,w.} \]

In general, for any function $Fx$ of $x$,

\[ \frac{dFx}{du} = x^{\lambda} \mathord{.} \frac{dFx}{dt}, \]

\noindent hence

\[ \frac{dx^n}{du} = \frac{x^{\lambda} dx^n}{dt} = \frac{n}{n+\lambda} \frac{dx^{n+\lambda}}{dt} \]

\noindent and consequently:

\[\begin{aligned}
T_1 + 2 T_2 u + 3 T_3 uu + \text{u.\,s.\,w.}
&= \frac{n}{n+\lambda}\Bigl\{(n+\lambda)t^{n+\lambda-1}+\frac{d\Theta_1}{dt}u\\
&\quad+\frac{d\Theta_2}{dt}uu+\frac{d\Theta_3}{dt}u^3+\text{u.\,s.\,w.}\Bigr\}.
\end{aligned}\]

\noindent Thus $T_1 = n t^{n+\lambda-1}$, and from this, if one writes $n+\lambda$ in place of $n$,

\[ \Theta_1 = (n+\lambda)\, t^{n+2\lambda-1}; \]

\SourceLeaf{88}%

\noindent then

\[ T_2 = \frac{1}{2}\mathord{.}\frac{n}{n+\lambda}\frac{d\Theta_1}{dt} = \frac{n(n+2\lambda-1)}{2}\, t^{n+2\lambda-2} \]

\noindent and from this in a similar way

\[ \Theta_2 = \frac{(n+\lambda)(n+3\lambda-1)}{2}\, t^{n+3\lambda-2}, \]
\[ T_3 = \frac{1}{3}\frac{n}{n+\lambda}\frac{d\Theta_2}{dt} = \frac{n(n+3\lambda-1)(n+3\lambda-2)}{2.3}\, t^{n+3\lambda-3}, \]
\[ \Theta_3 = \frac{(n+\lambda)(n+4\lambda-1)(n+4\lambda-2)}{2.3}\, t^{n+4\lambda-3}, \]
\[ T_4 = \frac{1}{4}\frac{n}{n+\lambda}\frac{d\Theta_3}{dt} = \frac{n(n+4\lambda-1)(n+4\lambda-2)(n+4\lambda-3)}{2.3.4}\, t^{n+4\lambda-4}, \]

\noindent where the law of progression is clear.

\Needspace{8\baselineskip}
\begin{center}\textls[90]{II. General case.}\end{center}

\noindent Basic equation: \quad $x = t + u\,\psi x,$

\noindent To be found: \quad $fx = ft + T_1 u + T_2 uu + T_3 u^3 + \text{u.\,s.\,w.};$

\noindent $\psi x$ and $fx$ are given functions of $x$, whereas $T_1$, $T_2$, $T_3$ and so on are functions of $t$ still to be determined. Their determination will depend on the nature of the functions $\psi x, fx$. The derivative $\dfrac{dfx}{dx}$ is to be denoted by $Fx$.

Now let $\varphi x$ be another function of $x$ and $\Phi x = \dfrac{d\varphi x}{dx}$ its derivative. Thus one can also write:

\[ \varphi x = \varphi t + \Theta_1 u + \Theta_2 uu + \Theta_3 u^3 + \text{u.\,s.\,w.}, \]

\noindent where $\Theta_1, \Theta_2, \Theta_3$ and so on will likewise be functions of $t$, depending on the nature of the functions $\psi, \varphi$ just as $T_1, T_2, T_3$ and so on depend on $\psi, f$. If it turns out that in the latter dependence the function $f$ itself does not occur, but only $F$, then, since $\psi$ plays the same role in both, $T_1, T_2, T_3$ and so on will become $\Theta_1, \Theta_2, \Theta_3$ and so on if, in the expression for the former function, wherever $Ft$ occurs, one replaces it by $\Phi t$.

\SourceLeaf{89}%

If we now suppose that the functions $fx$ and $\varphi x$ are related in such a way that

\[ \Phi x = \psi x \mathord{.} Fx \]

\noindent or, equivalently, that

\[ \varphi x = \int \psi x \mathord{.} \frac{dfx}{dx}\,dx, \]

\noindent and consider that

\[ \frac{dfx}{du} = \psi x\,\frac{dfx}{dt}, \]

\noindent then

\[ \frac{dfx}{du} = \frac{d\varphi x}{dt}. \]

\noindent Hence [it follows], since

\[ \frac{d\varphi t}{dt} = \Phi t = \psi t \mathord{.} Ft, \]

\[\begin{aligned}
T_1 + 2 T_2 u + 3 T_3 uu + \text{u.\,s.\,w.}
&= \psi t\mathord{.}Ft+\frac{d\Theta_1}{dt}u\\
&\quad+\frac{d\Theta_2}{dt}uu+\frac{d\Theta_3}{dt}u^3+\text{u.\,s.\,w.}
\end{aligned}\]

\Needspace{4\baselineskip}
\noindent We therefore have first of all

\[ T_1 = \psi t \mathord{.} Ft. \]

\noindent Thus, by the preceding remark, $T_1$ must become $\Theta_1$ if in the expression for the former function one replaces $Ft$ by $\Phi t$, i.\,e. $\psi t \mathord{.} Ft$. This gives

\[ \Theta_1 = (\psi t)^2 \mathord{.} Ft. \]

\noindent From this we further obtain

\[ T_2 = \frac{1}{2}\,\frac{d(\psi t)^2 Ft}{dt}, \]

\noindent and then, again by the preceding remark,

\[ \Theta_2 = \frac{1}{2}\,\frac{d(\psi t)^3 Ft}{dt}. \]

\noindent Then

\[ T_3 = \frac{1}{2.3}\,\frac{dd(\psi t)^3 Ft}{dt^2}, \]
\[ \Theta_3 = \frac{1}{2.3}\,\frac{dd(\psi t)^4 Ft}{dt^2}, \]
\[ T_4 = \frac{1}{2.3.4}\,\frac{d^3(\psi t)^4 Ft}{dt^3}, \]

\begin{center}and so on.\end{center}

\SourceLeaf{90}%

Our final result is therefore

\[\begin{aligned}
fx={}&ft+\psi t\mathord{.}\frac{dft}{dt}\mathord{.}u
+\frac{1}{2}\frac{d(\psi t)^2\mathord{.}\frac{dft}{dt}}{dt}\mathord{.}uu\\
&+\frac{1}{2.3}\frac{dd(\psi t)^3\mathord{.}\frac{dft}{dt}}{dt^2}\mathord{.}u^3
+\frac{1}{2.3.4}\frac{d^3(\psi t)^4\frac{dft}{dt}}{dt^3}u^4+\text{u.\,s.\,w.},
\end{aligned}\]

\noindent which is \textsc{Lagrange}'s theorem in its full generality.

1847 May 13.

\clearpage
\pdfbookmark[1]{Expansion in a cosine series}{en01-div-91-0}\SourceLeaf{91}%

\begin{center}
\large EXPANSION OF $\dfrac{1}{(h-\cos\varphi)^{\frac{3}{2}}}$ INTO THE SERIES
\end{center}

\[
A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+2A^{(3)}\cos3\varphi+\text{etc.}
\]

We set

\[
h=\tfrac{1}{2}\Bigl(t+\frac{1}{t}\Bigr)\quad\text{or}\quad t=h-\BareRoot{(hh-1)},
\]

\[
a=\frac{(1-tt)^2}{(2t)^{\frac{5}{2}}}=\frac{b}{\BareRoot{(1-tt)}},\qquad
b=\Bigl(\frac{1-tt}{2t}\Bigr)^{\frac{3}{2}},\qquad
c=\tfrac{1}{4}t,
\]

\[
a^{\prime}=\tfrac{1}{2}(a+b),\qquad b^{\prime}=\sqrt{ab},\qquad c^{\prime}=\Bigl(\frac{ac}{a^{\prime}}\Bigr)^{2},
\]

\[
a^{\prime\prime}=\tfrac{1}{2}(a^{\prime}+b^{\prime}),\qquad b^{\prime\prime}=\sqrt{a^{\prime}b^{\prime}},\qquad c^{\prime\prime}=\Bigl(\frac{a^{\prime}c^{\prime}}{a^{\prime\prime}}\Bigr)^{2},
\]

\[
a^{\prime\prime\prime}=\tfrac{1}{2}(a^{\prime\prime}+b^{\prime\prime}),\qquad b^{\prime\prime\prime}=\sqrt{a^{\prime\prime}b^{\prime\prime}},\qquad c^{\prime\prime\prime}=\Bigl(\frac{a^{\prime\prime}c^{\prime\prime}}{a^{\prime\prime\prime}}\Bigr)^{2}\quad\text{etc.}
\]

Next set

\[
u=2c\Bigl(1+2c^{\prime}\Bigl(1+2c^{\prime\prime}\Bigl(1+2c^{\prime\prime\prime}(1+\cdots\Bigr\},
\]

\noindent and let $a^{(\infty)}$ be the common limit of $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc.\ and
$b,b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ etc. Then

\[
A^{(0)}=\frac{h-u}{a^{(\infty)}},\qquad A^{(1)}=\frac{1-hu}{a^{(\infty)}}.
\]

We further set

\[
\frac{A^{(1)}}{A^{(0)}}=B^{(0)},\qquad
\frac{A^{(2)}}{A^{(1)}}=B^{(1)},\qquad
\frac{A^{(3)}}{A^{(2)}}=B^{(2)}\quad\text{etc.;}
\]

\Needspace{10\baselineskip}
\SourceLeaf{92}%
\noindent which gives the following equations
\[
\begin{aligned}
B^{(0)}&=\frac{\frac{3}{2}}{2h-\frac{1}{2}B^{(1)}},\qquad
B^{(1)}=\frac{\frac{5}{4}}{2h-\frac{3}{4}B^{(2)}},\\[6pt]
B^{(2)}&=\frac{\frac{7}{6}}{2h-\frac{5}{6}B^{(3)}},\qquad
B^{(3)}=\frac{\frac{9}{8}}{2h-\frac{7}{8}B^{(4)}}\quad\text{and\,so\,on}
\end{aligned}
\]

\Needspace{27\baselineskip}
These formulas are used to obtain the quantities $B^{(0)}$, $B^{(1)}$,
$B^{(2)}$, $B^{(3)}$ and\,so\,on\ in reverse order from one farther from the
start, say the last one required. To find that one, we use
the formula

\[
B^{(k)}=\frac{2k+3}{2k+2}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{3}{(2k+2)(2k+4)}\,tt}{1-\cfrac{\dfrac{(2k+1)(2k+5)}{(2k+4)(2k+6)}\,tt}{1-\cfrac{\dfrac{1.5}{(2k+6)(2k+8)}\,tt}{1-\cfrac{\dfrac{(2k+3)(2k+7)}{(2k+8)(2k+10)}\,tt}{1-\cfrac{\dfrac{3.7}{(2k+10)(2k+12)}\,tt}{1-\text{etc.}}}}}}},
\]

\Needspace{27\baselineskip}
\noindent hence, for\,example,
\[
B^{(9)}=\tfrac{21}{20}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{3}{440}\,tt}{1-\cfrac{\dfrac{437}{528}\,tt}{1-\cfrac{\dfrac{5}{624}\,tt}{1-\cfrac{\dfrac{75}{104}\,tt}{1-\cfrac{\dfrac{1}{40}\,tt}{1-\cfrac{\dfrac{207}{320}\,tt}{1-\cfrac{\dfrac{45}{1088}\,tt}{1-\text{etc.}}}}}}}}}
\]
\[
B^{(11)}=\tfrac{25}{24}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{1}{208}\,tt}{1-\cfrac{\dfrac{621}{728}\,tt}{1-\cfrac{\dfrac{1}{168}\,tt}{1-\cfrac{\dfrac{145}{192}\,tt}{1-\cfrac{\dfrac{21}{1088}\,tt}{1-\cfrac{\dfrac{93}{136}\,tt}{1-\cfrac{\dfrac{5}{152}\,tt}{1-\text{etc.}}}}}}}}}.
\]

\Needspace{12\baselineskip}
\SourceLeaf{93}%

\begin{center}
REMARKS ON THE »EXPANSION OF $(h-\cos\varphi)^{-\frac{3}{2}}$
INTO THE SERIES $A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+\cdots$«.
\end{center}

This expansion of $(h-\cos\varphi)^{-\frac{3}{2}}$ probably dates from around
1813. Its particular interest lies in its several connections with other
investigations by \textsc{Gauss}.

For the first two coefficients $A^{(0)}$, $A^{(1)}$ we begin with
the following integral representations.

\[
A^{(0)}=\int_{0}^{2\pi}\frac{d\varphi}{2\pi(h-\cos\varphi)^{\frac{3}{2}}},\qquad
A^{(1)}=\int_{0}^{2\pi}\frac{\cos\varphi\,d\varphi}{2\pi(h-\cos\varphi)^{\frac{3}{2}}}.
\]

\noindent Substituting $\varphi=2T$ and setting $h-1=m^{2}$, $h+1=n^{2}$ gives

\[
A^{(0)}=\int_{0}^{2\pi}\frac{dT}{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}},
\]

\[
A^{(1)}=\int_{0}^{2\pi}\frac{(\cos^{2}T-\sin^{2}T)\,dT}{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}.
\]

\noindent The calculation of $A^{(0)}$ and $A^{(1)}$ from $m$ and $n$ by the
arithmetic–geometric mean algorithm was carried out by \textsc{Gauss} in Articles 16 ff.\
of his paper »Determinatio attractionis etc.« (Collected Works III p.\,331 ff.).
The integrals denoted there in Art.\,19 by $P$ and $Q$ give

\[
A^{(0)}=P+Q,\qquad A^{(1)}=P-Q.
\]

\Needspace{10\baselineskip}
\noindent To bring the notation used there into agreement with that used here in calculating the
arithmetic–geometric mean, we start
from $m^{2}=h-1$, $n^{2}=h+1$ and find in terms of $t$

\[
m=\frac{1-t}{\sqrt{2t}},\qquad n=\frac{1+t}{\sqrt{2t}}.
\]

\noindent The numbers $a$, $b$ from which the mean $a^{(\infty)}$ is formed here are
therefore

\[
a=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}m^{\prime},\qquad b=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}n^{\prime},
\]

\noindent and we have

\[
a^{(\infty)}=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}\mu,
\]

\noindent where $\mu$, as in\,the\,cited work, is the arithmetic–geometric mean of $m$ and $n$.
At the end of Art.\,17 of that paper is the equation for $\nu$,
which can be written as follows using the relations immediately preceding it there.

\[
\nu=2\frac{\lambda^{\prime}}{m^{\prime}}\Bigl(1+2\frac{\lambda^{\prime\prime}}{m^{\prime\prime}}\Bigl(1+2\frac{\lambda^{\prime\prime\prime}}{m^{\prime\prime\prime}}(1+\cdots\Bigr\}.
\]

\Needspace{8\baselineskip}
\SourceLeaf{94}%
\noindent A short rearrangement of the defining equation for $\lambda^{\prime}$\hfill\\
first gives \mbox{$\bigl(\frac{\lambda^{\prime}}{m^{\prime}}\bigr)^{2}=c^{2}$}. Here we must set

\[
\frac{\lambda^{\prime}}{m^{\prime}}=-c,\quad\text{but then}\quad
\frac{\lambda^{\prime\prime}}{m^{\prime\prime}}=c^{\prime},\qquad \frac{\lambda^{\prime\prime\prime}}{m^{\prime\prime\prime}}=c^{\prime\prime},\ \ldots
\]

\noindent to obtain the formulas of the present note. Consequently, we have the
equations.

\[
\nu=-u,\qquad P=\frac{(1+t)^{2}}{4t}\,\frac{1-u}{a^{(\infty)}},\qquad
Q=\frac{(1-t)^{2}}{4t}\,\frac{1+u}{a^{(\infty)}},
\]

\noindent as follows from the final formulas in Art.\,19 in\,the\,cited work.\ By adding and
subtracting the last two formulas, we find

\[
A^{(0)}=\frac{h-u}{a^{(\infty)}},\qquad A^{(1)}=\frac{1-hu}{a^{(\infty)}}.
\]

Second, the problem solved here of expanding
$(h-\cos\varphi)^{-\frac{3}{2}}$ falls under the general problem treated in the Dissertatiuncula (p.\,35 ff.).
No.\,7 there gives \textsc{Euler}'s three-term
relations, by which one can calculate from the first two coefficients
$A^{(0)}$, $A^{(1)}$ all the following coefficients in succession, $A^{(2)}$,
$A^{(3)}$, $\ldots$.\ For the quotients $B^{(k)}$ of the
$A$'s, \textsc{Euler}'s recurrence formulas yield the formulas established here by \textsc{Gauss}
relating $B^{(k)}$ and $B^{(k+1)}$.

\Needspace{20\baselineskip}
Finally, it is worth noting that the continued fraction given for $B^{(k)}$
is a direct case of the general formula [25] in Art.\,12 of the »Disquisitiones
generales circa seriem infinitam etc.« (Collected Works III p.\,134), in which
the quotient of two hypergeometric functions is expanded into a continued fraction.
In the notation explained there, the formula for $B^{(k)}$
would read as follows.

\[
B^{(k)}=\frac{k+\frac{3}{2}}{k+1}\,t\mathord{.} G\bigl(-\tfrac{1}{2},k-\tfrac{1}{2},k+1;t^{2}\bigr)
\]

\noindent or equivalently

\[
B^{(k)}=\frac{k+\frac{3}{2}}{k+1}\,t\mathord{.}
\frac{F\bigl(-\tfrac{1}{2},k+\tfrac{1}{2},k+2;t^{2}\bigr)}{F\bigl(-\tfrac{1}{2},k-\tfrac{1}{2},k+1;t^{2}\bigr)}.
\]

\begin{flushright}
\textsc{Fricke.}
\end{flushright}

\clearpage
\pdfbookmark[1]{A beautiful theorem in probability theory}{en01-div-95-0}\SourceLeaf{95}%

\begin{center}
\large A BEAUTIFUL THEOREM OF PROBABILITY THEORY.
\end{center}

\noindent\hspace*{\parindent}If [we set]
\[
\int e^{itu}\varphi t\,dt = \psi u \mathord{.} \sqrt{2\pi},
\]
\noindent with the integral taken from $t=-\infty$ to $t=+\infty$, then
\[
\int e^{-itu}\psi u\,du = \varphi t \mathord{.} \sqrt{2\pi},
\]
\noindent with the integral taken in the same way.

The justification of this theorem is contained in the formula
\[
\Sigma\,\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \frac{\omega}{2\pi}\Sigma\, e^{-ikt\omega}\int \varphi\theta\mathord{.} d\theta\mathord{.} e^{ik\theta\omega},
\]
\noindent where the integral sign presupposes integration from $\theta=-\infty$ to $\theta=+\infty$ and the $\Sigma$ sign extends over all positive and negative integer values of $k$. One need only let $\omega$ decrease indefinitely in this formula.

\Needspace{14\baselineskip}
\begin{center}
REMARKS ON THE THEOREM OF PROBABILITY THEORY.
\end{center}

\noindent\hspace*{\parindent}\textsc{Gauss} entered this theorem on the cover of a book entitled »Opuscula mathematica, 1799---1813«. There is no exact record of when the theorem was found.

A simple rearrangement gives the following entirely equivalent form of the theorem.
\[
2\pi\varphi(t) = \int^{+\infty}_{-\infty}\!\left(du\int^{+\infty}_{-\infty}\!\cos u(t-x)\mathord{.}\varphi(x)\,dx\right).
\]

\SourceLeaf{96}%

\noindent This is one of the series of theorems that \textsc{Fourier} discovered from 1807 onward and published in detail in 1822 in the »Théorie analytique de la chaleur«. The summation formula given by \textsc{Gauss} to prove the theorem yields, for $\operatorname{lim.}\,\omega=0$, \textsc{Fourier}'s integral formula directly. Observe that the equation $\mathop{\mathrm{lim.}}\limits_{x=\pm\infty}\varphi(x)=0$ must hold here. The function that \textsc{Gauss} uses in probability theory, $\varphi(x)$, does satisfy this condition (cf. »Theoria combinationis observationum etc.« Art. 4, Collected Works IV p. 5).

\Needspace{17\baselineskip}
As for \textsc{Gauss}'s summation formula itself, splitting the integral on the right first puts it in the form
\[
\sum^{+\infty}_{k=-\infty}\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \frac{\omega}{2\pi}\sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\sum^{+\infty}_{k=-\infty}\int^{\frac{2(k+1)\pi}{\omega}}_{\frac{2k\pi}{\omega}}\varphi(\theta)\mathord{.} e^{il\theta\omega}\,d\theta\right).
\]
\Needspace{15\baselineskip}
\noindent Introducing a new variable of integration $x$ by $\theta\omega = x+2k\pi$ and reversing the order of the sums on the right gives the following new form of the summation formula.
\[
\sum^{\infty}_{k=-\infty}\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \sum^{+\infty}_{k=-\infty}\sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\frac{1}{2\pi}\int^{2\pi}_{0}\varphi\!\left(\frac{x+2k\pi}{\omega}\right)e^{ilx}\,dx\right).
\]
\Needspace{12\baselineskip}
\noindent The validity of this formula follows directly from the \textsc{Fourier} series.
\[
\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\frac{1}{2\pi}\int^{2\pi}_{0}\varphi\!\left(\frac{x+2k\pi}{\omega}\right)e^{ilx}\,dx\right).
\]

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

\clearpage
\pdfbookmark[1]{On the nature and definition of functions}{en01-div-97-0}\SourceLeaf{97}%

\begin{center}
\large [ON THE NATURE AND DEFINITION OF FUNCTIONS.]
\end{center}

\begin{center}
\textsc{Gauss} to \textsc{Bessel}, 18 December 1811.
\end{center}

\noindent\hspace*{\parindent}$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ First of all, I would ask anyone who wishes to introduce a new function into analysis to explain whether he intends it to be applied strictly to real quantities (real values of the function's argument), regarding the imaginary values of the argument as a mere excrescence --- or whether he agrees with my principle that in the realm of quantities the imaginary quantities $a+b\sqrt{-1}=a+bi$ must be regarded as having the same rights as the real ones. Practical utility is beside the point here. I regard analysis as an independent science that would lose an extraordinary amount of beauty and completeness by relegating those fictitious quantities, and would be obliged at every turn to impose extremely troublesome restrictions on truths that otherwise hold generally. $\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ What, then, should one understand by $\int \varphi x\mathord{.} dx$ for $x=a+bi$? Clearly, if one wishes to start from clear concepts, one must suppose that $x$ passes by infinitesimal increments (each of the form $a+\beta i$) from the value at which the integral is to be 0 to $x=a+bi$, and then all the $\varphi x\mathord{.} dx$ are \textls{summed}. This fixes the meaning completely. But the passage can be made in infinitely many ways. Just as one can picture the \textls{entire realm of all real quantities} by an infinite straight line, so one can picture the \textls{entire realm of all} quantities, real and

\SourceLeaf{98}%
imaginary, by an infinite plane, in which each point, determined by abscissa $=a$ and ordinate $=b$, represents, as it were, the quantity $a+bi$. The continuous passage from one value of $x$ to another, $a+bi$, thus takes place along a line and is therefore possible in infinitely many ways. I now assert that the integral $\int \varphi x\mathord{.} dx$ always takes the same value along two different paths if nowhere in the region enclosed by the lines representing the two paths does one have $\varphi x = \infty$. This is a very beautiful theorem\HistoricalNote{\textsuperscript{*})}{*)}{More precisely, it is further assumed here that $\varphi x$ is itself a single-valued function of $x$, or at least that only one system of its values is taken throughout that entire region without any break in continuity.}, whose proof is not particularly difficult and which I shall give on a suitable occasion. It is connected with other beautiful truths concerning expansions in series. The passage to any point can always be made without touching any such place where $\varphi x=\infty$. I therefore require that one avoid such points, where the original conception of $\int \varphi x\mathord{.} dx$ plainly loses its clarity and easily leads to contradictions. This also makes clear how a function generated by $\int \varphi x\mathord{.} dx$ can have several values for the same value of $x$. In passing to that value one can go around a point where $\varphi x=\infty$ either not at all, once, or several times. If, for\,example, one defines $\log x$ by $\int \frac{1}{x}\,dx$, starting from $x=1$, one obtains $\log x$ either without enclosing the point $x=0$ or by going around it once or several times. Each time the constant $+2\pi i$ or $-2\pi i$ is added. This makes the multiple logarithms of every number quite clear. If $\varphi x$ can never become infinite for any finite value of $x$, the integral is always a single-valued function. This is the case, for\,example, for $\varphi x = \dfrac{e^x-1}{x}$, so that $\int \dfrac{e^x-1}{x}\,dx$ is certainly a single-valued function of $x$. Its value is represented by the \textls{always} convergent series, which thus always has one and only \textls{one} meaning,
\[
x+\tfrac{1}{4}xx+\tfrac{1}{18}x^3+\tfrac{1}{96}x^4+\text{etc.}
\]
\noindent I wish that, since Mr \textsc{Soldner} meant to%

\SourceLeaf{99}%
introduce a new function, he had chosen the one above in preference to his li~$x = \int \frac{dx}{\log x}$. A
single-valued function is invariably to be regarded as incomparably more classical and simpler than
a multivalued one, especially since $\log x$ is itself already a multivalued function. $\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$

$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ Furthermore, I believe that extending the investigations to imaginary
arguments will lead to highly interesting results. For the reasons given above, however, I would
prefer to choose the function $\int \frac{e^x-1}{x}\,dx$ over
$\int \frac{dx}{\log x}$, because I suspect the former will yield more elegant results.
For example, I would very much like to know whether that function or, equivalently,
the series

\[
x + \tfrac14 xx + \tfrac{1}{18}x^3 + \text{etc.}
\]

\noindent can, for certain finite values of $x$ of the form $a+bi$, become $0$. I
cannot yet assert this with certainty, although it seems very probable to me. If there are
such values (and then there are certainly infinitely many), they will be very remarkable quantities,
and the entire series will factor into infinitely many factors of the form $(1+2ax+\beta xx)$.
---

$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$

\Needspace{14\baselineskip}
\begin{center}
REMARK.
\end{center}

\noindent\hspace*{\parindent}This discussion of the foundations of the theory of functions of a complex variable
is taken, as the text shows, from a letter to \textsc{Bessel} of 18\ December 1811
that has already been published in the »Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}«
(Leipzig, 1880). It is probable, moreover, that the view
developed here by \textsc{Gauss} had been familiar to him long before he wrote the
letter in question. \textsc{Gauss} presumably pursued, for\,example,\ the investigations in the
second half of
Art.\ 12 of the »Arithmetisch-geometrischen Mittel« (Collected\ Works III p.\ 378) on the basis of these very views.
Those investigations probably belong to a much earlier period. \hfill \textsc{Fricke}.

\clearpage
\pdfbookmark[1]{Investigations on transcendental functions arising from an integral}{en01-div-100-0}\SourceLeaf{100}%

\begin{center}
\large INVESTIGATIONS\\
INTO THE TRANSCENDENTAL FUNCTIONS\\
THAT ORIGINATE IN THE INTEGRAL $\displaystyle\int \frac{dx}{\BareRoot{(1+x^3)}}$.
\end{center}

\noindent\hspace*{\parindent}Denote the value of the integral $\int \frac{dx}{\BareRoot{(1+x^3)}}$ from $x=-1$ to
$x=z$ by $\Pi z$ in general. Conversely, if $\Pi z=y$, set $z=\boldsymbol{P}y$.
Then $\boldsymbol{P}$ is a single-valued and, indeed, periodic function of $y$, which
can be visualized by the following diagram.

\begin{center}
\GaussFigure{e01-002}{
}
\end{center}

\noindent $y$ gives the abscissas and $\boldsymbol{P}y$ the ordinates.

We denote the value of $\Pi z$ at $z=0$ by $\psi$ (approximately
$=1{,}402186$). Then $6\psi$ is the length of the period in general, i.\,e.
$\boldsymbol{P}\varphi=\boldsymbol{P}(\varphi+6k\psi)$, where $k$ denotes any
integer.

\clearpage
\SourceLeaf{101}%

\[
\boldsymbol{P}(0)=-1,\qquad \boldsymbol{P}\varphi=\boldsymbol{P}(-\varphi),\qquad
\boldsymbol{P}\psi=0,\qquad \boldsymbol{P}(2\varphi)=2,\qquad \boldsymbol{P}(3\psi)=\infty,
\]
\[
\boldsymbol{P}(\varphi+3\psi)=\frac{2-\boldsymbol{P}(\varphi)}{1+\boldsymbol{P}(\varphi)},
\qquad \boldsymbol{P}(1\tfrac12\psi)=\sqrt{3}-1.
\]

\noindent If
\[
\boldsymbol{P}\varphi=s,\qquad \boldsymbol{P}(\varphi+2\psi)=c,
\]
\noindent then
\[
s\,s\,c\,c=4s+4c,\qquad c=\frac{2(1+\sqrt{1+s^3})}{s\,s},
\]
\[
\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})=
\frac{2+s s^{\prime}(s+s^{\prime})-\tfrac12(c s s-2)(c^{\prime} s^{\prime} s^{\prime}-2)}{(s-s^{\prime})^2},
\]
\[
\boldsymbol{P}(3\psi+\varphi-\varphi^{\prime})=
\frac{2+s s^{\prime}(s+s^{\prime})+\tfrac12(c s s-2)(c^{\prime} s^{\prime} s^{\prime}-2)}{(s-s^{\prime})^2}.
\]

\Needspace{10\baselineskip}
The preceding statements hold for the indicated meaning of our terms. If, however, we let
$\Pi z$ denote the value of the integral $\int \frac{dx}{\BareRoot{(1+x^3)}}$ from $x=-1$ to $x=z-1$
(which may be illustrated by shifting the axis of abscissas down by 1),
we obtain

\[
\boldsymbol{P}(0)=0,\quad \boldsymbol{P}\psi=1,\quad \boldsymbol{P}(2\psi)=3,\quad
\boldsymbol{P}(3\psi)=\infty,\quad \boldsymbol{P}(3\psi-\varphi)=\frac{3}{\boldsymbol{P}(\psi)},
\]
\[
\boldsymbol{P}(2\varphi)=
\frac{12\boldsymbol{P}\varphi\left(\boldsymbol{P}(\varphi)^2-3\boldsymbol{P}\varphi+3\right)}
{\left(\boldsymbol{P}(\varphi)^2-3\right)^2},
\]
\[
\boldsymbol{P}(\varphi+\varphi^{\prime})=
\frac{\begin{gathered}3(s+s^{\prime})s s^{\prime}-18 s s^{\prime}+9(s+s^{\prime})\\{}+6\sqrt{(s^3-3ss+3s)(s^{\prime3}-3s^{\prime}s^{\prime}+3s^{\prime})}\end{gathered}}{(ss^{\prime}-3)^2}.
\]

\Needspace{5\baselineskip}
\[
\Pi(1+z)=\psi+z-\frac14\cdot\frac12 z^4+\frac17\cdot\frac{1.3}{2.4}z^7
-\frac{1}{10}\cdot\frac{1.3.5}{2.4.6}z^{10}+\cdots,
\]
\[
\Pi(1+z)=3\psi-2\sqrt{z}\left(\frac1z-\frac17\cdot\frac12\frac{1}{z^4}
+\frac{1}{13}\cdot\frac{1.3}{2.4}\cdot\frac{1}{z^7}-\cdots\right),
\]
\[
\psi=1{,}4021822
\]
\[
\log\psi=0{,}1468045
\]
\[
\log\mathrm{hyp}\,\psi=0{,}3380399.
\]

\Needspace{14\baselineskip}
\SourceLeaf{102}%
\begin{center}
REMARKS ON THE INVESTIGATIONS INTO THE FUNCTIONS ARISING FROM THE INTEGRAL
$\displaystyle\int\frac{dx}{\BareRoot{(1+x^3)}}$.
\end{center}

\noindent\hspace*{\parindent}According to a diary entry, \textsc{Gauss} inverted the integral considered here
into the concluding power series as early as 9\ September 1796.

The approach developed here bears a relation to \textsc{Weierstrass}’s theory corresponding to
that of the investigation of the lemniscatic integral to \textsc{Jacobi}’s theory.
The latter integral gives the so-called »harmonic« case of the elliptic
structure, while the case here is the »equianharmonic« one.

All of \textsc{Gauss}’s statements follow readily from the addition theorem
for $\boldsymbol{P}(\varphi)$, i.\,e. from the formula given above for
$\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})$, which, written somewhat differently, takes the form
\[
\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})=
\frac{\begin{gathered}\boldsymbol{P}(\varphi)\boldsymbol{P}(\varphi^{\prime})
(\boldsymbol{P}(\varphi)+\boldsymbol{P}(\varphi^{\prime}))\\{}
+2-2\sqrt{1+\boldsymbol{P}(\varphi)^3}\sqrt{1+\boldsymbol{P}(\varphi^{\prime})^3}\end{gathered}}
{(\boldsymbol{P}(\varphi)-\boldsymbol{P}(\varphi^{\prime}))^2},
\]
\noindent and which \textsc{Gauss} undoubtedly obtained by the method he also followed for the
lemniscatic integral, i.\,e. through \textsc{Euler}’s original line of reasoning.
Incidentally, this formula reduces directly to the addition theorem for
\textsc{Weierstrass}’s function $\wp(u)$ with $g_2=0$, $g_3=-4$.

\Needspace{12\baselineskip}
The addition theorem readily gives the following formulas.
\[
\boldsymbol{P}(2\varphi+3\psi)=\frac{\boldsymbol{P}(\varphi)(\boldsymbol{P}(\varphi)^3-8)}
{4(\boldsymbol{P}(\varphi)^3+1)},
\]
\[
\boldsymbol{P}(3\varphi)=\frac{\boldsymbol{P}(\varphi)^9-96\boldsymbol{P}(\varphi)^6+48\boldsymbol{P}(\varphi)^3+64}
{9\boldsymbol{P}(\varphi)^2(\boldsymbol{P}(\varphi)^3+4)^2}.
\]
\noindent Using these equations and starting from $\boldsymbol{P}(0)=-1$,
$\boldsymbol{P}(\psi)=0$, one readily derives the remaining statements of \textsc{Gauss}.\hfill\textsc{Fricke.}

\clearpage
\pdfbookmark[1]{Inversion of the elliptic integral of the first kind}{en01-div-103-0}\SourceLeaf{103}%

\begin{center}
\large [INVERSION OF THE ELLIPTIC INTEGRAL OF THE FIRST KIND.]
\end{center}

\bigskip

\noindent\hspace*{\parindent}On the transcendental function $\displaystyle\int\frac{dx}{\BareRoot{(1-xx)(1-\mu xx)}}=\varphi$, where we put \mbox{$x=f\varphi$}.

Putting $\log x = y$, we have

\[ \frac{x\,dy}{d\varphi} = \BareRoot{(1-xx)(1-\mu xx)}, \]

\[ \frac{ddy}{d\varphi^2} = -\frac{dx}{x\,d\varphi}\cdot\frac{dy}{d\varphi} - \frac{x\,dx}{(1-xx)\,d\varphi}\cdot\frac{dy}{d\varphi} - \frac{\mu x\,dx}{(1-\mu xx)\,d\varphi}\cdot\frac{dy}{d\varphi}, \]

\[ \frac{ddy}{d\varphi^2} = -\frac{(1-xx)(1-\mu xx)}{xx} - (1-\mu xx) - \mu(1-xx), \]

\[ \frac{ddy}{d\varphi^2} = -\frac{1}{xx} + \mu xx. \]

\noindent Let

\[ \int\frac{d\varphi}{xx} = t, \qquad \int \mu xx\,d\varphi = u, \]

\noindent then we shall have

\[ \frac{dy}{d\varphi} = u - t. \]

\noindent Further, let

\[ \int u\,d\varphi = v, \qquad \int t\,d\varphi = w, \]

\noindent then we shall have

\[ y = v - w. \]

\noindent We shall put

\[ e^{-w} = P\varphi, \qquad e^{-v} = Q\varphi, \]

\[ PP^{\prime\prime} = P^{\prime}P^{\prime} - QQ, \qquad QQ^{\prime\prime} = Q^{\prime}Q^{\prime} - \mu PP. \]

\[ P = \varphi - \tfrac{1}{6}(1+\mu)\varphi^3 + \tfrac{1}{120}(1+4\mu+\mu\mu)\varphi^5 - \cdots, \]

\[\begin{aligned} Q &= 1+\ast-\tfrac{1}{12}\mu\varphi^4+\tfrac{1}{90}(\mu+\mu\mu)\varphi^6\\&\quad-\tfrac{1}{10080}(8\mu+17\mu\mu+8\mu^3)\varphi^8-\cdots.\end{aligned}\]

\bigskip

\Needspace{16\baselineskip}
\SourceLeaf{104}%

\begin{center}
REMARKS ON THE INVERSION OF THE ELLIPTIC INTEGRAL OF THE FIRST KIND.
\end{center}

\noindent\hspace*{\parindent}This note, probably datable from the diary entry of 6\ May 1800, »Theoriam quantitatum transcendentium $\int\frac{dx}{\BareRoot{(1-a xx)(1-\beta xx)}}$ ad summam universalitatem perduximus«, is among the most interesting derivations that \textsc{Gauss} carried out in the field of elliptic functions. In its formulation of the problem and its notation, it follows the investigations »Elegantiores integralis $\int\frac{dx}{\BareRoot{(1-x^4)}}$ proprietates« (ges. Werke III p.\,404 ff.), which belong to the earliest period of his work on lemniscatic functions. On the other hand, in 1799 \textsc{Gauss} studied the inversion of the general integral of the first kind $\int\frac{du}{\BareRoot{(1+\mu\mu\sin u^2)}}$.

The letter from \textsc{Gauss} to \textsc{Bessel} printed above sheds particularly interesting light on the mathematics developed here. In it \textsc{Gauss} repeatedly emphasizes the importance of entire transcendental functions. In an elegant derivation, the function $f\varphi$, which \textsc{Jacobi} later denoted by $\sin\mathrm{am}\,\varphi$, is here represented as the quotient of two functions $P\varphi$ and $Q\varphi$, which \textsc{Gauss} unquestionably knew to be \textls{entire} transcendental functions.

It may also be noted that the functions $P, Q$ that \textsc{Gauss} introduces here are precisely those to which \textsc{Weierstrass}, building on the work of \textsc{Abel}, later gave the designations $\mathrm{Al}(\varphi)_1$ and $\mathrm{Al}(\varphi)_0$.

\hfill \textsc{Fricke}.

\bigskip

\clearpage
\pdfbookmark[1]{A most elegant theorem}{en01-div-105-0}\SourceLeaf{105}%

\begin{center}
\large A MOST ELEGANT THEOREM.
\end{center}

\bigskip

\noindent\hspace*{\parindent}Let

\[ 1+\tfrac{1}{2}\cdot\tfrac{1}{2}xx+\tfrac{1}{2}\cdot\tfrac{1}{2}\cdot\tfrac{3}{4}\cdot\tfrac{3}{4}x^4+\tfrac{1}{2}\cdot\tfrac{1}{2}\cdot\tfrac{3}{4}\cdot\tfrac{3}{4}\cdot\tfrac{5}{6}\cdot\tfrac{5}{6}x^6+\text{etc.} = fx, \]

\[ \tfrac{1}{2}x+\tfrac{1}{2}\cdot\tfrac{3}{2}\cdot\tfrac{3}{4}x^3+\tfrac{1}{2}\cdot\tfrac{3}{2}\cdot\tfrac{3}{4}\cdot\tfrac{5}{4}\cdot\tfrac{5}{6}x^5+\text{etc.} = f^{\prime}x, \]

\noindent then we shall have

\[ \sin\varphi\, f\sin\varphi\, f^{\prime}\cos\varphi + \cos\varphi\, f\cos\varphi\, f^{\prime}\sin\varphi = \frac{2}{\pi\sin\varphi\cos\varphi}. \]

\bigskip

\bigskip

\begin{center}
REMARKS ON »THEOREMA ELEGANTISSIMUM«.
\end{center}

\noindent\hspace*{\parindent}\textsc{Gauss} wrote this theorem on the last page of his own copy of »\textsc{Euler}, Methodus inveniendi curvas Maximi Minimive proprietate gaudentes«. The theorem was included here because of the elegant form of the concluding formula, which evidently struck \textsc{Gauss} himself. In substance, this is one of the simplest differential relations in the theory of the arithmetic-geometric mean, as can be shown with the aid of a few formulas from Art.\,13 and 14 of »Arithmetisch-geometrischen Mittels« (cf. ges. Werke III p.\,379 ff.). For $fx$ proves to be the \textsc{Gauss}ian series $F(\tfrac{1}{2},\tfrac{1}{2},1;x^2)$, so that, using the last two formulas on p.\,381 l.\,c., we may put:

\[ x=\sin\varphi=\frac{b}{a}, \qquad \sqrt{1-x^2}=\cos\varphi=\frac{c}{a}, \]

\[ f\sin\varphi=\frac{a}{M( a,c)}, \qquad f\cos\varphi=\frac{a}{M( a,b)}. \]

\noindent After a simple intermediate calculation, the theorem stated here then takes the form:

\[ \frac{b^2\mathord{.} d\log\dfrac{a}{M( a,b)}}{d\log\dfrac{c}{a}} - \frac{c^2\mathord{.} d\log\dfrac{a}{M( a,c)}}{d\log\dfrac{a}{b}} = \frac{2}{\pi}\,M( a,b)\,M( a,c), \]

\noindent a formula that is a simple consequence of the first equations on p.\,380 l.\,c.

\hfill \textsc{Fricke}.

\bigskip

\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_english_02}
\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\GaussNewcommand{\thefootnote}{*)}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\StepDown}[2]{\raisebox{-#1em}{$\displaystyle #2$}}
\GaussNewcommand{\TriLetter}[1]{\tikz[baseline=-.55ex,x=1ex,y=1ex,line width=.35pt]{\draw (0,0)--(2.1,2.1)--(4.2,0)--cycle;\node[inner sep=0pt] at (2.1,.65) {$\scriptstyle #1$};}}
\GaussNewcommand{\Arc}[1]{\overset{\frown}{#1}}
\GaussNewcommand{\HistAngle}{\mathord{\tikz[baseline=-.3ex,x=1ex,y=1ex,line width=.35pt]{\draw (1.35,1.0)--(0,.5)--(1.35,0);\draw (.18,1.18) .. controls (.85,.95) and (.85,.05) .. (.18,-.18);}}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[1]{Further fragments on the Pentagramma mirificum}{en03-div-113-0}\SourceLeaf{113}

\begin{center}\textbf{[FURTHER FRAGMENTS ON THE PENTAGRAMMA MIRIFICUM.]}\end{center}

\begin{center}\rule{1.5cm}{.4pt}\end{center}

\begin{center}[9.]\end{center}

The contraction exponents of the principal axes of the central projection ellipse are

\[
\sqrt{\dfrac{G^{\prime}-1}{G^{\prime}}} = \dfrac{2G^{\prime}-1}{\sqrt{\alpha\beta\gamma\delta\varepsilon}} \quad \text{for the first axis } \dfrac{1}{\sqrt{G^{\prime}}},
\]
\[
\sqrt{\dfrac{G^{\prime\prime}-1}{G^{\prime\prime}}} = \dfrac{2G^{\prime\prime}-1}{\sqrt{\alpha\beta\gamma\delta\varepsilon}} \quad \text{for the second axis } \dfrac{1}{\sqrt{G^{\prime\prime}}},
\]
or, since

\[
GG^{\prime}G^{\prime\prime} = -\tfrac14 \alpha\beta\gamma\delta\varepsilon,
\]
\[
(G-1)(G^{\prime}-1)(G^{\prime\prime}-1) = -\tfrac14,
\]
\[
(2G-1)(2G^{\prime}-1)(2G^{\prime\prime}-1) = -\alpha\beta\gamma\delta\varepsilon
\]
[hold], the contraction of the projected axes $= \dfrac{1}{1-2G}$.

It is advantageous to introduce, alongside the preceding quantities $G$, $G^{\prime}$, $G^{\prime\prime}$, the roots of the following equation.

\[
\frac{u^3+u}{uu-1} = \sqrt{\alpha\beta\gamma\delta\varepsilon}
\]
If these are $\xi$, $\eta$, $\zeta$, then

\[
\xi+\eta+\zeta = -\xi\eta\zeta = \sqrt{\alpha\beta\gamma\delta\varepsilon},
\]
\[
\xi\eta+\eta\zeta+\zeta\xi = 1,
\]

\SourceLeaf{114}
\[
G = \frac{\zeta\zeta}{\zeta\zeta-1} \quad \text{or} \quad \zeta = \sqrt{\frac{G}{G-1}},
\]
\[
G^{\prime} = \frac{\xi\xi}{\xi\xi-1} \quad \text{or} \quad \xi = \sqrt{\frac{G^{\prime}}{G^{\prime}-1}},
\]
\[
G^{\prime\prime} = \frac{\eta\eta}{\eta\eta-1} \quad \text{or} \quad \eta = \sqrt{\frac{G^{\prime\prime}}{G^{\prime\prime}-1}}.
\]

\Needspace{8\baselineskip}The coordinates of the inner pentagon (the spherical one) are

\[
\frac{\dfrac{x}{\xi}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}}, \quad
\frac{\dfrac{y}{\eta}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}}, \quad
\frac{\dfrac{z}{\zeta}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}};
\]
those of the next inner pentagon would be

\[
\frac{\dfrac{x}{\xi\xi}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}, \quad
\frac{\dfrac{y}{\eta\eta}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}, \quad
\frac{\dfrac{z}{\zeta\zeta}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}
\]
and so on. The coordinates of the outer pentagon, by contrast, are

\[
\frac{\xi x}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}}, \quad
\frac{\eta y}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}}, \quad
\frac{\zeta z}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}},
\]
and so on.

In our example, where $\alpha\beta\gamma\delta\varepsilon = 20$, the numerical values are

\[
\xi = 3{,}9276268 \qquad \eta = 1{,}3735071 \qquad \zeta = -0{,}8289980.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\Needspace{12\baselineskip}\begin{center}[10.]\end{center}

$\lambda$, $\mu$ are contraction coefficients (negative fractions).

\[
\begin{aligned}
a,\; a\lambda,\; a\lambda\lambda,\; a\lambda^3,\; \ldots \\
b,\; b\mu,\; b\mu\mu,\; b\mu^3,\; \ldots
\end{aligned}
\Bigg\} \begin{gathered}\text{successive principal axes}\\\text{of the projection ellipses.}\end{gathered}
\]

$a\xi+b\eta i$, $a\xi^{\prime}+b\eta^{\prime} i$, etc., are the five points of the polygon (in star form).

$\lambda$, $\mu$, $\nu$ are roots of the equation

\[
\frac{\lambda\lambda+1}{\lambda^3-\lambda} = \frac{\mu\mu+1}{\mu^3-\mu} = \frac{\nu\nu+1}{\nu^3-\nu} = \sqrt{\alpha\beta\gamma\delta\varepsilon} = \frac{1}{\omega}.
\]

\SourceLeaf{115}

\[
\lambda+\mu+\nu=\lambda\mu\nu=\omega,
\]
\[
\lambda\mu+\mu\nu+\nu\lambda+1=0,
\]
\[
\lambda\lambda+\mu\mu+\nu\nu=\omega\omega+2.
\]
\[
\lambda=\operatorname{tang}\boldsymbol{L}, \qquad \mu=\operatorname{tang}\boldsymbol{M}, \qquad \nu=\operatorname{tang}\boldsymbol{N},
\]
\[
\boldsymbol{L}+\boldsymbol{M}+\boldsymbol{N}=0.
\]

In our example we have
\[
\boldsymbol{L}=-14^{0}17^{\prime}4^{\prime\prime}, \qquad \boldsymbol{M}=-36^{0}3^{\prime}26^{\prime\prime}, \qquad \boldsymbol{N}=50^{0}20^{\prime}30^{\prime\prime}.
\]
\[
G^{\prime}=\frac{1}{1-\lambda\lambda}=\frac{\cos \boldsymbol{L}^{2}}{\cos 2\boldsymbol{L}},
\]
\[
G^{\prime\prime}=\frac{1}{1-\mu\mu}=\frac{\cos \boldsymbol{M}^{2}}{\cos 2\boldsymbol{M}},
\]
\[
G\phantom{^{\prime}}=\frac{1}{1-\nu\nu}=\frac{\cos \boldsymbol{N}^{2}}{\cos 2\boldsymbol{N}},
\]
\[
(1-\lambda\lambda)\xi\xi^{\prime}+(1-\mu\mu)\eta\eta^{\prime}+(1-\nu\nu)=0,
\]
\[
\left(\lambda+\frac{1}{\lambda}\right)\xi\xi^{\prime}+\left(\mu+\frac{1}{\mu}\right)\eta\eta^{\prime}+\left(\nu+\frac{1}{\nu}\right)=0,
\]
\[
\left(\lambda-\frac{1}{\lambda}\right)\xi\xi^{\prime\prime}+\left(\mu-\frac{1}{\mu}\right)\eta\eta^{\prime\prime}+\left(\nu-\frac{1}{\nu}\right)=0,
\]
\[
\frac{\lambda\lambda+1}{\lambda\lambda}\,\xi\xi^{\prime\prime}+\frac{\mu\mu+1}{\mu\mu}\,\eta\eta^{\prime\prime}+\frac{\nu\nu+1}{\nu\nu}=0,
\]
\[
\frac{\xi\xi^{\prime}}{\sin 2\boldsymbol{L}}+\frac{\eta\eta^{\prime}}{\sin 2\boldsymbol{M}}+\frac{1}{\sin 2\boldsymbol{N}}=0,
\]
\[
\frac{\xi\xi^{\prime\prime}}{\operatorname{tang} 2\boldsymbol{L}}+\frac{\eta\eta^{\prime\prime}}{\operatorname{tang} 2\boldsymbol{M}}+\frac{1}{\operatorname{tang} 2\boldsymbol{N}}=0.
\]

The four points $\lambda\xi+\mu\eta i$, $\xi^{\prime}+\eta^{\prime}i$, $\xi^{\prime\prime}+\eta^{\prime\prime}i$, $\lambda\xi^{\prime\prime\prime}+\mu\eta^{\prime\prime\prime}i$ lie on a straight line, and the same
holds for four other combinations of four other points each.

\[
\frac{\lambda\lambda+1}{\lambda}(\xi^{\prime\prime\prime}-\xi)\xi^{\prime\prime\prime\prime}=\frac{\mu\mu+1}{\mu}(\eta-\eta^{\prime\prime\prime})\eta^{\prime\prime\prime\prime},
\]
\[
\frac{\lambda\lambda+1}{\lambda\lambda}(\xi^{\prime}-\xi^{\prime\prime})\xi^{\prime\prime\prime\prime}=\frac{\mu\mu+1}{\mu\mu}(\eta^{\prime\prime}-\eta^{\prime})\eta^{\prime\prime\prime\prime}.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\SourceLeaf{116}

\clearpage\begin{center}[11.]\end{center}

\noindent\begin{minipage}[t]{.46\textwidth}
\vspace{0pt}
\[
\begin{gathered}
\beta+\varepsilon+\lambda=\boldsymbol{A}, \\
\gamma+\alpha+\lambda=\boldsymbol{B}, \\
\delta+\beta+\lambda=\boldsymbol{C}, \\
\varepsilon+\gamma+\lambda=\boldsymbol{D}, \\
\alpha+\delta+\lambda=\boldsymbol{E},
\end{gathered}
\]

\[
\begin{gathered}
\gamma+\delta+\lambda=\boldsymbol{A}^{\prime}, \\
\delta+\varepsilon+\lambda=\boldsymbol{B}^{\prime}, \\
\varepsilon+\alpha+\lambda=\boldsymbol{C}^{\prime}, \\
\alpha+\beta+\lambda=\boldsymbol{D}^{\prime}, \\
\beta+\gamma+\lambda=\boldsymbol{E}^{\prime},
\end{gathered}
\]

\end{minipage}\hfill\begin{minipage}[t]{.50\textwidth}
\vspace{0pt}
\begin{center}\resizebox{5.1cm}{!}{
\GaussFigure{e03-001}{\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\coordinate (A) at (177,347);
\coordinate (B) at (522,101);
\coordinate (C) at (894,390);
\coordinate (D) at (739,738);
\coordinate (E) at (232,706);
\draw (A) -- (B);
\draw (B) -- (C);
\draw (C) -- (D);
\draw (D) -- (E);
\draw (E) -- (A);
\draw (A) -- (C);
\draw (A) -- (D);
\draw (B) -- (E);
\draw (B) -- (D);
\draw (C) -- (E);
\node at (135,347) {$A$};
\node at (517,70) {$B$};
\node at (922,385) {$C$};
\node at (760,756) {$D$};
\node at (195,738) {$E$};
\node at (360,272) {$d$};
\node at (510,280) {$\beta$};
\node at (666,286) {$e$};
\node at (302,384) {$\alpha$};
\node at (706,424) {$\gamma$};
\node at (508,456) {$\lambda$};
\node at (248,493) {$c$};
\node at (356,566) {$\varepsilon$};
\node at (756,533) {$a$};
\node at (626,588) {$\delta$};
\node at (480,655) {$b$};
\end{tikzpicture}}
}\end{center}

\[
\begin{gathered}
c+d+\alpha=\mathfrak{A}, \\
d+e+\beta=\mathfrak{B}, \\
e+a+\gamma=\mathfrak{C}, \\
a+b+\delta=\mathfrak{D}, \\
b+c+\varepsilon=\mathfrak{E},
\end{gathered}
\]
\end{minipage}

\[
a+b+c+d+e=s,
\]
\[
\alpha+\beta+\gamma+\delta+\varepsilon=\sigma,
\]
\[
\boldsymbol{A}+\boldsymbol{B}+\boldsymbol{C}+\boldsymbol{D}+\boldsymbol{E}=\boldsymbol{S}=\boldsymbol{A}^{\prime}+\boldsymbol{B}^{\prime}+\boldsymbol{C}^{\prime}+\boldsymbol{D}^{\prime}+\boldsymbol{E}^{\prime},
\]
\[
\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\mathfrak{D}+\mathfrak{E}=\mathfrak{S},
\]
\[
\boldsymbol{S}=2\sigma+5\lambda=\boldsymbol{S}^{\prime},
\]
\[
\mathfrak{S}=\sigma+2s, \qquad \omega=s+\sigma+\lambda.
\]

Proportionalities:
\[
a\boldsymbol{A}=(e+\gamma)(b+\delta),
\]
\[
b\boldsymbol{B}=(a+\delta)(c+\varepsilon),
\]
\[
c\boldsymbol{C}=(b+\varepsilon)(d+\alpha),
\]
\[
d\boldsymbol{D}=(c+\alpha)(e+\beta),
\]
\[
e\boldsymbol{E}=(d+\beta)(a+\gamma),
\]

\SourceLeaf{117}
all from the principle that the products of the opposite triangles (those
having only a common vertex or, more concisely, having no common side) into
which the diagonals divide a quadrilateral are equal.

The general barycentric equation among four points, e.\,g. $(A)$, $(B)$, $(C)$,
$(D)$, is
\[
\TriLetter{A}\,(A)+\TriLetter{B}\,(B)+\TriLetter{C}\,(C)+\TriLetter{D}\,(D)=0,
\]
where $\TriLetter{A}$ denotes the triangle $BCD$, $\TriLetter{B}$ the triangle $CDA$,
and so on (with due regard to [the] sign). In our case, if we add to the
preceding notation
\[
\boldsymbol{A}^{*}=\alpha+\gamma+\delta+a+\lambda, \quad \text{etc.}
\]
\[
\boldsymbol{A}^{*}=\omega-\mathfrak{B}-\mathfrak{E}, \quad \text{etc.},
\]
the equation among four points takes the form
\[
\mathfrak{C}(A)+\boldsymbol{D}^{*}(C)=\boldsymbol{A}^{*}(B)+\mathfrak{B}(D),
\]
where $(A)$ denotes the corresponding vertex of the outer pentagon. Equivalently, we have
\[
\begin{gathered}\mathfrak{C}(A)+(\omega-\mathfrak{E}-\mathfrak{C})(C)\\=(\omega-\mathfrak{B}-\mathfrak{E})(B)+\mathfrak{B}(D)\\=(\omega-\mathfrak{E})(e),\end{gathered}
\]
where $(e)$ denotes the corresponding point of the inner pentagon.

\begin{center}\rule{3cm}{.4pt}\end{center}

\begin{center}\resizebox{7cm}{!}{
\GaussFigure{e03-002}{\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\small}]
\coordinate (A) at (158,408);
\coordinate (B) at (673,96);
\coordinate (C) at (1039,413);
\coordinate (D) at (784,885);
\coordinate (E) at (258,787);
\draw (A) -- (B);
\draw (B) -- (C);
\draw (C) -- (D);
\draw (D) -- (E);
\draw (E) -- (A);
\draw (A) -- (C);
\draw (A) -- (D);
\draw (B) -- (E);
\draw (B) -- (D);
\draw (C) -- (E);
\node at (118,400) {$A$};
\node at (662,65) {$B$};
\node at (1071,403) {$C$};
\node at (803,916) {$D$};
\node at (213,814) {$E$};
\node at (415,330) {$\delta$};
\node at (604,339) {$\scriptstyle b-\delta-\varepsilon$};
\node at (797,337) {$\varepsilon$};
\node at (332,443) {$\scriptstyle a-\gamma-\delta$};
\node at (819,445) {$\scriptstyle c-\varepsilon-\alpha$};
\node at (565,522) {$\lambda$};
\node at (267,596) {$\gamma$};
\node at (414,666) {\scalebox{.86}[1]{$\scriptstyle e-\beta-\gamma$}};
\node at (491,747) {$\beta$};
\node at (636,681) {$\scriptstyle d-\alpha-\beta$};
\node at (834,612) {$\alpha$};
\end{tikzpicture}}
}\end{center}

\[
\boldsymbol{A}c\varepsilon+\boldsymbol{C}c(b-\varepsilon)=\boldsymbol{B}b(c-\varepsilon)+\boldsymbol{D}b\varepsilon,
\]
\[
\boldsymbol{B}d\alpha+\boldsymbol{D}d(c-\alpha)=\boldsymbol{C}c(d-\alpha)+\boldsymbol{E}c\alpha,
\]
\[
\boldsymbol{C}e\beta+\boldsymbol{E}e(d-\beta)=\boldsymbol{D}d(e-\beta)+\boldsymbol{A}d\beta,
\]
\[
\boldsymbol{D}a\gamma+\boldsymbol{A}a(e-\gamma)=\boldsymbol{E}e(a-\gamma)+\boldsymbol{B}e\gamma,
\]
\[
\boldsymbol{E}b\delta+\boldsymbol{B}b(a-\delta)=\boldsymbol{A}a(b-\delta)+\boldsymbol{C}a\delta,
\]

\SourceLeaf{118}

\[
\lambda\alpha=(c-\alpha)(d-\alpha)-(e+b-\beta-\gamma-\delta-\varepsilon)\alpha,
\]
\[
\lambda \beta=(d-\beta)(e-\beta)-(a+c-\gamma-\delta-\varepsilon-\alpha)\beta,
\]
\[
\lambda \gamma=(e-\gamma)(a-\gamma)-(b+d-\delta-\varepsilon-\alpha-\beta)\gamma,
\]
\[
\lambda \delta=(a-\delta)(b-\delta)-(c+e-\varepsilon-\alpha-\beta-\gamma)\delta,
\]
\[
\lambda \varepsilon=(b-\varepsilon)(c-\varepsilon)-(d+a-\alpha-\beta-\gamma-\delta)\varepsilon,
\]
or in the following notation
\[
\lambda(0)=(8+9)(1+2)-0(3+7)
\]
or, if we set
\[
\alpha+\beta+\gamma+\delta+\varepsilon=\sigma, \qquad a+b+c+d+e=s
\]
then
\[
cd=(s+\lambda-\sigma-a)\alpha,
\]
\[
de=(s+\lambda-\sigma-b)\beta,
\]
\[
ea=(s+\lambda-\sigma-c)\gamma,
\]
\[
ab=(s+\lambda-\sigma-d)\delta,
\]
\[
bc=(s+\lambda-\sigma-e)\varepsilon.
\]

Thus [we obtain]
\[
\lambda=\omega-s+\frac{cd}{\omega-a}+\frac{de}{\omega-b}+\frac{ea}{\omega-c}+\frac{ab}{\omega-d}+\frac{bc}{\omega-e},
\]
\[
=\frac{acd}{\omega\omega-\omega a}+\frac{bde}{\omega\omega-\omega b}+\frac{cea}{\omega\omega-\omega c}+\frac{dab}{\omega\omega-\omega d}+\frac{ebc}{\omega\omega-\omega e}.
\]

Consequently, if we set $ab+bc+cd+de+ea=\boldsymbol{S}$ and $a\alpha+b\beta+c\gamma+d\delta+e\varepsilon=\Sigma$, then
\[
\boldsymbol{S}=\sigma(s+\lambda-\sigma)-\Sigma.
\]

The area of the outer polygon is $=s+\lambda-\sigma=\omega$. Hence
\[
\boldsymbol{S}=\sigma\omega-\Sigma.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage\SourceLeaf{119}
\begin{center}\bfseries REMARKS ON THE ELEVEN\\PENTAGRAM FRAGMENTS.\end{center}

The numerous developments and notes on the »Pentagramma mirificum« found among
\textsc{Gauss}'s papers date from widely separated periods and vary considerably in their
notation. This variety corresponds to the many different points of view from which
\textsc{Gauss} considered the pentagram. In addition to the eight fragments published in
vol. III of the collected works, p. 481 ff., two further approaches are relevant here.
They form the basis of the three fragments printed above. Some further unpublished
developments contain in part
repetitions and in part detailed numerical calculations for the example that \textsc{Gauss}
repeatedly used, with $\alpha\beta\gamma\delta\varepsilon = 20$.

To explain the mathematical content of fragments [9] through [11], we need to go back
to fragments [1] through [8].

By »Pentagramma mirificum« \textsc{Gauss} means a spherical pentagon already used by \textsc{Neper}\footnote{Since
\textsc{Neper}'s investigations in question are relatively little known, we may be permitted
to say a few words about them here. They are found in Liber II,
Caput IV
of \textsc{Neper}'s »Mirifici Logarithmorum canonis descriptio« (Lugduni 1619) and
culminate in the theorem now known as »\textsc{Neper}'s rule«. If $h$ is the hypotenuse,
$a, b$ the legs of a right spherical triangle, and $\alpha, \beta$ the angles opposite
$a$ and $b$ respectively, then whenever $a, b, h, \alpha, \beta$ are such elements, the following
\[
a^{\prime} = \frac{\pi}{2}-h, \qquad b^{\prime} = \frac{\pi}{2}-\beta, \qquad h^{\prime} = \frac{\pi}{2}-b, \qquad
\alpha^{\prime} = \frac{\pi}{2}-a, \qquad \beta^{\prime} = \alpha
\]
are also five elements of a right spherical triangle. The passage
from the first triangle to the second is an operation that closes on itself after five repetitions,
since we then return to the original elements
$a, b, h, \alpha, \beta$. \textsc{Neper} himself says that this rule follows plainly
from the figure of a pentagon of the very kind that \textsc{Gauss} studies in the fragments
under discussion. In fact, in the figure that will be described in more detail below, if we assign
to the triangle $P_1P_2Q_4$, taken on the sphere, the elements
$\Arc{P_1Q_4}=a$, $\Arc{P_2Q_4}=b$, $\Arc{P_1P_2}=h$, etc., then it is precisely the
adjacent right triangle $P_2P_3Q_5$ that acquires the elements just denoted by $a^{\prime}, b^{\prime}, h^{\prime}, \alpha^{\prime},
\beta^{\prime}$. We can thus take a single
right spherical triangle as our starting point and obtain from it, by
extending two sides by their complements and so on, the remaining four triangles of the
figure and hence the pentagram. ---} in his investigations of the right spherical triangle.
The pentagon has no reentrant angles. Each vertex is the pole of the opposite side,
and hence the five diagonals are quadrants of the sphere. All these
evidently self-polar pentagons form a doubly infinite continuum. The
accompanying figure shows, in stereographic projection, a pentagram
$P_1P_2P_3P_4P_5$.

\begin{center}
\GaussFigure{e03-003}{
}
\end{center}

It is accompanied by two further pentagons, winding twice and three times respectively,
$Q_1Q_3Q_5Q_2Q_4$ and $R_1R_4R_2R_5R_3$. By the fundamental property of the pentagram, the
angles of these two penta\SourceLeaf{120}gons are all right. If $s_k$ are the side lengths of the pentagram $P_1\ldots P_5$ (with
the radius of the sphere set equal to 1), the sides of the further pentagons are given by

\[
\Arc{P_kQ_{k+2}} = \frac{\pi}{2} - s_{k-2}, \qquad \Arc{P_kQ_{k-2}} = \frac{\pi}{2} - s_{k+2},
\]
\[
\Arc{Q_kR_{k+2}} = s_{k+1}, \qquad \Arc{Q_kR_{k-2}} = s_{k-1}.
\]

Among the pentagrams there is in particular a regular one. It has side length
$s = \operatorname{arc\,sin}\sqrt{\dfrac{-1+\sqrt{5}}{2}}$ and can be generated from the spherical triangle with
angles $\dfrac{2\pi}{5}, \dfrac{\pi}{2}, \dfrac{\pi}{4}$ by replication around the vertex of the
first angle.

The geometric relations just exhibited for the general pentagram can be written as a series of
equations by means of the fundamental formulas of the right spherical triangle.
This is done in fragments [1] and [3]. ---

If the pentagram is projected from the center of the sphere onto a tangent plane whose point of
tangency $O$ lies in the pentagram, the result is a plane pentagon in which the five
lines $\overline{OP_k}$ give the altitudes. The plane pentagon therefore has two properties,
which also determine it.

1) The five altitudes all pass through the same point $O$.

2) Each altitude is divided by $O$ into two segments whose product is the same for all altitudes,
namely the square of the radius of the sphere.

\textsc{Gauss} now takes the projection plane to represent the complex numbers (cf. fragment [2])
and chooses $O$ in particular as the origin. The subsequent developments in fragment [2]
have the following meaning. On five rays issuing from $O$, five
points $p, p^{\prime}, \ldots, p^{\prime\prime\prime\prime}$ are chosen arbitrarily. The displacement described by \textsc{Gauss}
moves these points along their respective rays to the positions $q, q^{\prime}, \ldots, q^{\prime\prime\prime\prime}$,
which are then the vertices of a pentagram of our kind. ---

If $M$ is the center of the sphere, the five rays to the vertices $P_k$ of the pentagram,
namely $\overline{MP_k}$, lie on a uniquely determined quadratic cone.
This cone, and especially its trans\SourceLeaf{121}formation to principal axes, play a fundamental role in \textsc{Gauss}'s subsequent
developments. The cubic equation for this principal-axis transformation, which
depends only on the product of the tangents of the pentagram's five sides, is also treated
numerically in [5]. To prove the numerous relations in
fragments [5] and [6], it is best to start from the familiar modern
fundamental formulas for the principal-axis transformation of a cone. In the coordinate system
originally chosen by \textsc{Gauss}, $x, y, z$, the equations of these fragments can be derived from those formulas
with almost no calculation. ---

The developments in [7] and [8], dated 1843 April 20, establish the
relation of the pentagram to the division of elliptic functions into fifths.
There can be no doubt that \textsc{Gauss} recognized this relation under the stimulus of \textsc{Jacobi}'s paper »Über die
Anwendung der elliptischen Transcendenten auf ein bekanntes Problem der
Elementargeometrie«\footnote{\textsc{Crelle}'s Journal, vol. 3 (1828).} \textsc{Jacobi} there studies
pentagons each inscribed in one circle and at the same time circumscribed about a second
circle, and shows their relation to elliptic functions.

To pass from the pentagram to \textsc{Jacobi}'s pentagon, project the
former from the center of the sphere onto the tangent plane to the sphere whose
point of tangency is the intersection of the sphere with the axis of the cone. The cone
meets this projection plane in an ellipse, in which the projected pentagram
is inscribed. The affine transformation shown in the accompanying figure gives,
in $P_1^{\prime}P_2^{\prime}\,..\,P_5^{\prime}$, a \textsc{Jacobi} pentagon.

\begin{center}
\GaussFigure{e03-004}{\begin{tikzpicture}[x=.009cm,y=-.009cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\draw (41,480) .. controls (41,232) and (246,31) .. (499,31) .. controls (748,31) and (949,232) .. (949,480) .. controls (949,729) and (748,931) .. (499,931) .. controls (246,931) and (41,729) .. cycle;
\draw (41,480) .. controls (41,428.851) and (85.182,379.65) .. (130,355) .. controls (241.436,293.71) and (371.821,258) .. (499,258) .. controls (583.138,258) and (668.88,273.752) .. (747,305) .. controls (829.716,338.086) and (949,390.913) .. (949,480) .. controls (949,524.365) and (919.197,570.822) .. (882,595) .. controls (769.994,667.804) and (632.589,713) .. (499,713) .. controls (462.875,713) and (426.725,709.359) .. (391,704) .. controls (282.267,687.69) and (164.746,653.746) .. (87,576) .. controls (61.909,550.909) and (41,515.484) .. (41,480);
\draw (41,481)--(949,481);
\draw (498,481)--(746,108);
\draw (746,108)--(746,481);
\draw (498,481)--(130,218);
\draw (130,218)--(130,481);
\draw (498,481)--(87,674);
\draw (87,674)--(87,481);
\draw (498,481)--(391,919);
\draw (391,919)--(391,481);
\draw (498,481)--(882,714);
\draw (882,714)--(882,481);
\draw[line width=1.6pt] (747,305)--(130,355)--(87,576)--(391,704)--(882,595)--cycle;
\node at (772,78) {$P_1^{\prime}$};
\node at (175,213) {$P_2^{\prime}$};
\node at (133,691) {$P_3^{\prime}$};
\node at (389,956) {$P_4^{\prime}$};
\node at (911,727) {$P_5^{\prime}$};
\node at (787,284) {$P_1$};
\node at (156,386) {$P_2$};
\node at (123,551) {$P_3$};
\node at (418,665) {$P_4$};
\node at (827,581) {$P_5$};
\node at (544,457) {$O$};
\end{tikzpicture}}
\end{center}

These statements are confirmed by the agreement of \textsc{Gauss}'s formulas in [7]
and [8] with the equations derived by \textsc{Jacobi} in the cited work. To prove
\textsc{Gauss}'s relations, we can proceed as follows.

Use the principal axes of the ellipse as axes $x, y$ in the projection plane and set the
radius of the sphere equal to 1. The center of the sphere then lies directly below $O$ at a distance of
1 measured perpendicular to the plane. The fundamental property of the pentagram, namely
that $\HistAngle P_{k-1}MP_{k+1} = \dfrac{\pi}{2}$, gives the five equations

\[
x_{k-1}x_{k+1} + y_{k-1}y_{k+1} + 1 = 0,\tag{1}
\]
\SourceLeaf{122}where $x_k, y_k$ are the coordinates of $P_k$. Each pair $x_k, y_k$ appears in two
equations, which can be solved to give

\[
x_k = \dfrac{y_{k+2}-y_{k-2}}{x_{k+2}y_{k-2}-x_{k-2}y_{k+2}}, \qquad
y_k = \dfrac{x_{k-2}-x_{k+2}}{x_{k+2}y_{k-2}-x_{k-2}y_{k+2}}.\tag{2}
\]

If, as in \textsc{Gauss}, $\varphi_k$ is the eccentric anomaly of $P_k$, then the
coordinates of $P_k^{\prime}$ are evidently $\cos\varphi_k, \sin\varphi_k$, and the
coordinates of $P_k$ are

\[
x_k = \sqrt{\dfrac{-G}{G^{\prime}}}\cos\varphi_k, \qquad y_k = \sqrt{\dfrac{-G}{G^{\prime\prime}}}\sin\varphi_k,
\]

with $G, G^{\prime}$ and $G^{\prime\prime}$ used in \textsc{Gauss}'s sense. Substituting these values into
equations (2) gives the initial equations of \textsc{Gauss} in [7].

\[
\dfrac{\cos\frac{1}{2}(\varphi_{k+2}+\varphi_{k-2})}{\cos\frac{1}{2}(\varphi_{k+2}-\varphi_{k-2})}
= \dfrac{G}{G^{\prime}}\cos\varphi_k, \qquad
\dfrac{\sin\frac{1}{2}(\varphi_{k+2}+\varphi_{k-2})}{\cos\frac{1}{2}(\varphi_{k+2}-\varphi_{k-2})}
= \dfrac{G}{G^{\prime\prime}}\sin\varphi_k.
\]

If we eliminate $\varphi_k$ here and then write $k$ in place of $k+2$, we obtain

\[
G^{\prime2}\cos^2\tfrac{1}{2}(\varphi_k+\varphi_{k+1}) + G^{\prime\prime2}\sin^2\tfrac{1}{2}(\varphi_k+\varphi_{k+1})
= G^2\cos^2\tfrac{1}{2}(\varphi_k-\varphi_{k+1}),
\]
\[
G^2\cos(\varphi_{k+1}-\varphi_k) + (G^{\prime\prime2}-G^{\prime2})\cos\varphi_{k+1}+\varphi_k) = G^{\prime2}+G^{\prime\prime2}-G^2.
\]

Expanding the cosines and introducing the coordinates of the points $P_k$ gives further

\[
(G^2-G^{\prime2}+G^{\prime\prime2})G^{\prime}x_kx_{k+1} + (G^2+G^{\prime2}-G^{\prime\prime2})G^{\prime\prime}y_ky_{k+1} +
(-G^2+G^{\prime2}+G^{\prime\prime2})G = 0.\tag{3}
\]

Now $G, G^{\prime}, G^{\prime\prime}$ are roots of the equation

\[
G(2G-1)^2 = \alpha\beta\gamma\delta\varepsilon(G-1).
\]

It follows that the constant term in the last equation is

\[
(G^2+G^{\prime2}+G^{\prime\prime2}-2G^2)G = \left(\dfrac{1+\alpha\beta\gamma\delta\varepsilon}{2} - 2G^2\right)G
= \dfrac{\alpha\beta\gamma\delta\varepsilon}{2}\cdot\dfrac{1}{2G-1},
\]

and analogous expressions are found for the coefficients of the first two terms of
equation (3), so that it becomes

\[
\dfrac{x_kx_{k+1}}{2G^{\prime}-1} + \dfrac{y_ky_{k+1}}{2G^{\prime\prime}-1} + \dfrac{1}{2G-1} = 0.\tag{4}
\]

Treating this equation in the same way as (1) yields the further relations collected in
fragment [7].

The relation between \textsc{Gauss} and \textsc{Jacobi} described above is seen in a new
light when we note that any ordinary pentagon without
reentrant angles can be transformed by a collineation into a \textsc{Jacobi} pentagon and hence into a \textsc{Gauss}
pentagram. A definite ellipse can be inscribed in the given pentagon and
an equally definite conic circumscribed about it. All that is required
is to map this pair of conics to a pair of circles by a collineation, which presents no
difficulty by methods well known today.

This observation is also important for the developments in fragments [9] through [11].
\textsc{Gauss} first constructs, by repeatedly drawing diagonals or extending sides,
a chain of pentagons infinite in both
\SourceLeaf{123}directions and recognizes that this network of nested pentagons

\begin{center}
\GaussFigure{e03-005}{\begin{tikzpicture}[x=.01cm,y=-.01cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\coordinate (Q5) at (392,534);
\coordinate (Q4) at (863,403);
\coordinate (Q3) at (1219,767);
\coordinate (Q2) at (859,1194);
\coordinate (Q1) at (413,887);
\coordinate (P2) at (668.717,611.962);
\coordinate (P1) at (861.668,666.325);
\coordinate (P5) at (860.89,820.317);
\coordinate (P4) at (619.971,856.186);
\coordinate (P3) at (542.909,747.276);
\draw (Q5)--(Q4);
\draw (Q4)--(Q3);
\draw (Q3)--(Q2);
\draw (Q2)--(Q1);
\draw (Q1)--(Q5);
\draw (Q5)--(Q3);
\draw (Q3)--(Q1);
\draw (Q1)--(Q4);
\draw (Q4)--(Q2);
\draw (Q2)--(Q5);
\draw (P2)--(P5);
\draw (P5)--(P3);
\draw (P3)--(P1);
\draw (P1)--(P4);
\draw (P4)--(P2);
\draw[line width=1.6pt] (P2)--(P1)--(P5)--(P4)--(P3)--cycle;
\draw[line width=1.6pt] (646.984,720.845)--(745.96,695.71)--(778.856,731.376)--(709.811,785.614)--(637.377,768.975)--cycle;
\node at (480,534) {$Q_5$};
\node at (895,490) {$Q_4$};
\node at (1155,800) {$Q_3$};
\node at (890,1110) {$Q_2$};
\node at (500,905) {$Q_1$};
\node at (700,602) {$P_2$};
\node at (900,650) {$P_1$};
\node at (902,844) {$P_5$};
\node at (672,880) {$P_4$};
\node at (538,783) {$P_3$};
\end{tikzpicture}}
\end{center}

under the collineation

\[
x^{\prime} = \dfrac{2\,G-1}{2\,G^{\prime}-1}\,x, \qquad y^{\prime} = \dfrac{2\,G-1}{2\,G^{\prime\prime}-1}\,y\tag{5}
\]

maps to itself. See the accompanying figure for illustration. \textsc{Gauss} himself made drawings of this kind in which the pentagonal networks extend much farther. The coefficients on the right of (5) are the »contraction exponents« or »contraction coefficients« occurring in [9] and [10]. It is natural to view the situation in terms of the modern theory of discontinuous substitution groups. The origin $O$ then appears as the inner limit point of the pentagram network and is one of the three limit points of the cyclic collineation group arising from (5).

By the preceding observation, the same situation occurs for every pentagon with reentrant angles. These relations are well known in the more recent literature.

\textsc{Gauss}'s statements can be confirmed as follows. The outer pentagon immediately adjoining $P_1P_2\,..\,P_5$, namely $Q_1Q_2\,..\,Q_5$, is the same as the one obtained by projecting the spherical pentagon with that name. If $Q_k$ has coordinates $x^{\prime}_k$, $y^{\prime}_k$, then, since $\HistAngle\,Q_kMP_{k+1} = \dfrac{\pi}{2}$, the five equations hold

\[
x^{\prime}_k x_{k+1} + y^{\prime}_k y_{k+1} + 1 = 0.
\]

Comparison with the five equations (4) indicates that formulas (5) are correct for all indices $k$.

\SourceLeaf{124}
Fragment [11] in particular suggests that \textsc{Gauss} recognized the projective character of the developments last discussed. Here \textsc{Gauss} applies the principles of \textsc{Moebius}'s barycentric calculus to the figure of the rectilinear pentagram. \textsc{Gauss}'s formulas are readily understood in terms of this calculus. In keeping with the projective character of the calculus, the starting point is an arbitrary pentagon. According to a letter to \textsc{Schumacher} dated 15 May 1843, \textsc{Gauss} became acquainted only on 14 May of that year with \textsc{Moebius}'s work on barycentric calculus (published in 1827), presumably in connection with the problem of constructing the center of a conic given by five points. For the special pentagon networks to which the formulas in fragments [5] through [10] refer, this task would be identical with the problem of constructing the inner limit point of the individual network. The developments in fragments [7] and [8] date from April 1843, and the development in fragment [11] follows 14 May 1843, probably immediately. We may therefore assume that the investigations recorded in [9] and [10] were carried out in the weeks between the two dates.

\hfill\textsc{Fricke}.

\noindent\hrulefill\par

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Numerical calculation}{en04-div-126-0}\hypertarget{en04-div-126-0}{}\zlabel{en04-div-126-0}\SourceLeaf{126}
\thispagestyle{empty}
\vspace*{.22\textheight}
\begin{center}
{\Large NUMERICAL CALCULATION.}\par\bigskip
{\large SUPPLEMENTS TO VOLUME III.}
\end{center}
\clearpage
%
\pdfbookmark[1]{Notice of Leonelli’s logarithmic supplement}{en04-div-128-0}\SourceLeaf{128}
\begin{center}
\textbf{REVIEW.}
\end{center}

\medskip
\noindent\rule{\linewidth}{.3pt}

\noindent Allgemeine Literatur-Zeitung for 1808. Halle-Leipzig 1808. No.\,45. February 12. pp.\,353--358.

\noindent\rule{\linewidth}{.3pt}
\medskip

Dresden, at Walther's Court Bookshop: \textsc{Leonelli}'s \emph{logarithmische Supplemente, als ein Beitrag, Mängel der gewöhnlichen Logarithmentafeln zu ersetzen. Translated from the French with some additions by} \textsc{Gottfried Wilhelm Leonhardi}, \emph{second lieutenant in the Electoral Saxon Field Artillery Corps.} 1806. 88 pp. in octavo.

This little book contains two independent papers with a common purpose. Both are intended to accomplish something that ordinary logarithmic tables, without further aids, cannot achieve as accurately or as conveniently. The first is meant to use some readily adaptable auxiliary tables supplied here to calculate the logarithm of any given number without too much effort, to more decimal places than ordinary tables permit. The second develops the idea of a special table for finding, in a single operation, the logarithms of sums or differences of two quantities given only by their logarithms. It is meant to make the calculation more convenient than other procedures and, according to the author's plan, likewise to give an unusually large number of decimal places (14). The book includes only a sample of this table so far. Since numerical work with logarithms and anything that facilitates it are of great importance to anyone who does much numerical calculation, it should be worth giving these investigations more than a
%
\SourceLeaf{129}%
superficial examination, particularly to assess the practical value of the advantages we may expect from them.

The author had submitted his work to the French National Institute for assessment. The report that \textsc{Delambre} made on it and that the Institute approved is appended to the work itself. \textsc{Leonelli} was not entirely satisfied with it, and in his counterremarks, also appended, he sometimes expresses his resentment quite vigorously. We must also touch on \textsc{Delambre}'s report and \textsc{Leonelli}'s reply, as both now form part of the book itself.

The method set out in the \emph{first} part for calculating the logarithm of any given quantity $A$ rests on the idea of expressing that quantity as a product of the form
\[
10^{\mu} a \left(1+\frac{1}{10} b\right)\left(1+\frac{1}{100} c\right)\left(1+\frac{1}{1000} d\right)\ldots
\]
where $a$, $b$, $c$, $d\ldots$ denote simple integers. First, the logarithms of the individual factors will form a decreasing sequence. One can be content with a greater or smaller number of them according as the logarithm of the product is wanted to more or fewer decimal places. Second, all those individual logarithms can be kept ready in a table calculated once and for all. \textsc{Leonelli} first supplies such a table here for Briggsian logarithms to 20 decimal places. It contains first the logarithms of the integers from 2 to 9, then the logarithms for all $1+\frac{1}{10} b$, i.\,e. for 1,1; 1,2; 1,3 up to 1,9, then for all $1+\frac{1}{100} c$ and so on. Thus, besides the 8 integers, there are 9 logarithms for each order of the fractional quantities. The table need extend only to order 11$^{\mathrm{ten}}$, since the logarithms of the twelfth have the same significant digits as those of the eleventh, and so on for the succeeding orders. In this way the table includes only 107 logarithms, which suffice to calculate the logarithm of any product of the above form to 18 or 19 digits by addition alone. Digit 20$^{\mathrm{ste}}$ clearly always remains uncertain. \textsc{Leonelli} has appended a similar table of the same extent for the hyperbolic logarithms.

%
\SourceLeaf{130}
It is easy to see how any number $A$ can be brought into the above form. The values of $\mu$ and $a$ are immediately apparent. If one then sets $A = 10^{\mu} a B$, $b$ is the digit in the first decimal place of $B$. If one further sets $B = \left(1+\frac{1}{10} b\right) C$, $c$ is the digit in the second decimal place of $C$, and so on. A closer look shows that it is still more convenient to bring $\frac{1}{A}$ into the above form without actually calculating this quotient, by setting successively $10^{\mu} a A = B$, $\left(1+\frac{1}{10} b\right) B = C$, and so on. Thus one obtains $B$ from $A$, $C$ from $B$, and so on, by multiplication, whereas the first method requires division. \textsc{Leonelli} has, however, further shortened the calculation in both methods by reducing it to a fixed procedure. Anyone expecting to use these tables frequently would do well to become familiar with it. After some practice, one will surely soon come to exercise the requisite attention automatically. We therefore agree with \textsc{Leonelli} that \textsc{Delambre}'s objection is hasty when he says that wearisome attention is necessary unless one writes down all those superfluous zeros every time.

It is easy to see that one can similarly bring $A$ or $\frac{1}{A}$ into the form
\[
10^{\mu} a \left(1+\frac{1}{100} b\right)\left(1+\frac{1}{10000} c\right)\ldots
\]
so that $a$, $b$, $c\ldots$ all denote integers below 100. In each individual case one will then need only half as many terms. The auxiliary table likewise needs only half as many orders, but 99 logarithms in each, and must therefore be almost five times as extensive. \textsc{Leonelli} has appended such an auxiliary table too, though only for Briggsian logarithms and only to 15 decimal places. It contains 485 logarithms. It is a pity that this table too has not been calculated to 20 decimal places.

\textsc{Leonelli}'s tables are no less applicable to the inverse problem of finding the number for a given logarithm. Breaking the given logarithm down into its constituents found in the tables gives the sequence of factors of the number. Multiplying them, for which a convenient algorithm is easily found, gives the number itself.

%
\SourceLeaf{131}
Where seven or ten decimal places suffice, the ordinary tables or \textsc{Vlacq}'s, also published by \textsc{Vega}, are admittedly far more convenient than \textsc{Leonelli}'s. Indeed, without exception, the former tables are more accurate than necessary even in the most exacting astronomical calculations or other calculations relating to the physical world. In analytical calculations, however, or in the initial construction of tables, greater accuracy is often wanted. Then, provided one does not require more than 13 or 18 digits, \textsc{Leonelli}'s tables are unquestionably the most useful and convenient available for this purpose.

According to \textsc{Delambre}'s report, \textsc{Brigg} had in fact presented exactly the same method in his \emph{arithmetica logarithmica} and calculated a similar auxiliary table to 14 decimal places. Yet the French geometers themselves could find only one copy of this rare work, and that very part was missing from it. \textsc{Leonelli} thus retains the full credit for his independent invention and calculation, and it is only fair that we give him due thanks especially for the latter.

We have already stated the purpose of the second paper. We will now see how \textsc{Leonelli} proposes to achieve it. He proposes a table consisting of three columns. For brevity, instead of using \textsc{Leonelli}'s cumbersome and unnecessary terminology, we will denote corresponding entries in these three columns by $P$, $Q$, $R$. These quantities are to be related as follows. Let the number whose logarithm is $P$ be denoted by $x$. Then
\[
Q = \log\left(1+\frac{1}{x}\right), \qquad R = \log(1+x)
\]
Hence $R = P+Q$ always holds. The table is to be ordered using $x$ only through its logarithm $P$, so $P$ is to increase uniformly from zero to infinity, or rather until $Q$ may be regarded as vanishing. The use of such a table is easy to see. To determine from $\log a$ and $\log b$ the logarithm of $a+b$, assuming that $a$ is greater than $b$, enter the first column with $\log a - \log b$, or set this difference $= P$. Then clearly
\[
\log(a+b) = Q + \log a = R + \log b.
\]

%
\SourceLeaf{132}
To determine the logarithm of the difference, one will find $\log a - \log b$ in the second or third column according as this difference is smaller or larger than $\log 2$. In the first case, when one sets $\log a - \log b = Q$, the result will be $\log(a-b) = \log b - P = \log a - R$. In the second, when one sets $\log a - \log b = \log R$, the required logarithm will be
\[
= \log b + P = \log a - Q.
\]

It is curious that \textsc{Leonelli} did not at once notice this way of determining the logarithm of the difference when the difference of the logarithms is smaller than $\log 2$. In the book itself he gives a different, more complicated procedure for this case. Only when \textsc{Delambre}'s report pointed out the deficiency was he led to this readily apparent way of using the table. He explains the procedure at great length in his remarks on the report.

Although we cannot withhold our general approval of \textsc{Leonelli}'s idea of simplifying logarithmic calculations by such a table, and indeed consider it desirable that such a table should actually be produced, we can attach little value to the rest of what \textsc{Leonelli} says on the subject. His explanation of how to use the table is unnecessarily long for so elementary a matter. We find no investigation that goes even a little deeper into the law governing the progression of the tables and of the differences, though such an investigation would be essential to deciding how far the tables should extend. There are, however, a few offhand remarks, some expressed rather confusedly, which suggest that \textsc{Leonelli} either made no such investigation or did so quite incorrectly. This includes, e.\,g., the thoroughly false claim that, when $P$ increases by a fixed increment of 0,0005 and approaches the value 6, the first differences of $Q$ will have only one or two significant digits left if $Q$ is expressed to 14 decimal places. A simple calculation shows that these differences retain at least five significant digits up to that point. Still less do they vanish when $P$ exceeds 6. Only at $P = 10,7$ will they have decrea\SourceLeaf{133}%
%
sed to one unit in the fourteenth decimal place. By then, however, the table would have more than 21000 entries. More importantly, one must by no means regard the third differences as vanishing everywhere, as \textsc{Leonelli} imagines, considering it sufficient to take account only of the second differences. He seems to have been led into this error by the sample he calculated for the beginning of the table, where the third differences do indeed vanish. A simple calculation shows, however, that these third differences \emph{increase} farther on and can become appreciable if one wants to give 14 decimal places and use no increments in $P$ smaller than 0,0005. For $x = 2+\BareRoot{3}$, or for $P = 0,5719$, where the third differences reach their maximum, we find under the above assumptions that their value is $= 6377$ units in the fourteenth decimal place. Thus \textsc{Leonelli} is far from being able to make do with fewer than 5000 entries. If the second differences are to suffice everywhere, the table would have to be so extensive that calculating it would not repay the effort. But why use fourteen decimal places at all? Calculations that need such precision are exceedingly rare. There is little point in securing a fairly small saving of work for so rare a case. For everyday calculations, on the other hand, where seven decimal places are quite enough, even a modest saving of work would be valuable if it recurred often. To offer the necessary convenience, however, the table would then have to be arranged so that the second differences also vanish everywhere. This could readily be achieved with a little more than 15000 entries, which would make only a modest little volume. This is not the place to go into further detail.

A further example of how superficially \textsc{Leonelli} treated his subject is the formula given on p.\,60. For a given value of $R$ falling between two tabulated values, it is meant to find the corresponding value of $Q$ with allowance for the second differences. The formula, whose derivation cost the translator so much fruitless effort by his own admission, is quite wrong. In place of
\[
2\delta(r^{\prime}n - n) \quad \text{should stand} \quad \frac{(D+d)\delta rn}{d}.
\]
%
\Needspace{17\baselineskip}
\SourceLeaf{134}
\noindent We further note that if the numbers in the first column are regarded as twice the logarithms of tangents, the numbers in the second and third columns will be twice the complements of the logarithms of the corresponding sines and cosines. Ordinary trigonometric tables can therefore serve the intended purpose in exactly the same way as those proposed by \textsc{Leonelli}. The latter do save division and multiplication by 2, which anyone with moderate practice in calculation can easily do mentally, and yield twice the accuracy when calculated to the same number of decimal places. It is curious that \textsc{Delambre} does not mention the method of using trigonometric tables for the same purpose based on this observation, since he describes another, far less convenient one. \textsc{Leonelli} is quite right to complain that anyone should propose putting such a procedure on a par with his own.\par\medskip\begin{center}\rule{.24\linewidth}{.3pt}\end{center}

%

\clearpage\pdfbookmark[1]{Posthumous notes}{en04-div-135-0}\SourceLeaf{135}

\begin{center}
\textbf{POSTHUMOUS PAPERS.}
\end{center}

\begin{center}
[I.]
\end{center}

\begin{center}
\textbf{INSTRUCTIONS FOR FINDING THE LOGARITHM OF THE SINE OF A
SMALL ARC.}
\end{center}

\[
\log\mathrm{hyp}\sin\varphi = \log\varphi - \tfrac{1}{6}\varphi\varphi - \tfrac{1}{180}\varphi^4 - \tfrac{1}{2835}\varphi^6 - \tfrac{1}{37800}\varphi^8 - \ldots
\]
\[
\log\mathrm{brigg}\sin n^{\prime\prime} = 4{,}6855748.668 + \log n^{\prime\prime} - An^{\prime\prime}n^{\prime\prime};
\]
\[
\log A\ \mathrm{proxime} = -\left\{\!
\!\right\}{,}7692172 + \tfrac{1}{5}n^{\prime\prime}n^{\prime\prime}\left\{A+\tfrac{17}{42}(A-A^{\prime})\right\}.
\]

This gives the logarithm up to and beyond $30^{0}$, accurate to the last digit [7th decimal place].

\[
\log\mathrm{hyp}\cos\varphi = -\tfrac{1}{2}\varphi\varphi - \tfrac{1}{12}\varphi^4 - \tfrac{1}{45}\varphi^6 - \ldots
\]
\[
\log\mathrm{brigg}\cos n^{\prime\prime} = -Bn^{\prime\prime}n^{\prime\prime};
\]
\[
\log B\ \mathrm{proxime}\ = -\left\{\!%
\!\right\}{,}4681872 + \tfrac{7}{10}n^{\prime\prime}n^{\prime\prime}\left\{C-\tfrac{599}{2058}(C-C^{\prime})\right\}. 
\]
%
\clearpage\SourceLeaf{136}
\begin{center}
[II.]

\medskip
\textbf{[INTERPOLATION OF THE COTANGENTS AND COSECANTS OF SMALL ARCS.]}
\end{center}

The following formulas are the most useful for interpolating the cotangents
and cosecants of small arcs:

If the values correspond as follows
\begin{center}
\begin{tabular}{cc}
arcs & cotangents (or cosecants) \\
$a$ & $\theta$ \\
$x$ & $y$ \\
$a^{\prime}$ & $\theta^{\prime}$, \\
\end{tabular}
\end{center}
then
\[
\begin{aligned}
\mathrm{I.}\quad x &= a+\frac{(\theta-y)a(a^{\prime}-a)}{(\theta-y)a+(y-\theta^{\prime})a^{\prime}}
=a+\frac{(\theta-y)(a^{\prime}-a)}{\theta-\theta^{\prime}+\dfrac{a^{\prime}-a}{a}(y-\theta^{\prime})}\\[5pt]
&=a^{\prime}-\frac{(y-\theta^{\prime})a^{\prime}(a^{\prime}-a)}{(\theta-y)a+(y-\theta^{\prime})a^{\prime}}
=a^{\prime}-\frac{(y-\theta^{\prime})(a^{\prime}-a)}{\theta-\theta^{\prime}+\dfrac{a^{\prime}-a}{a^{\prime}}(y-\theta)}.
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad y&=\frac{a^{\prime}\theta^{\prime}-a\theta}{a^{\prime}-a}+\frac{(\theta-\theta^{\prime})aa^{\prime}}{(a^{\prime}-a)x}
=\theta-\frac{(\theta-\theta^{\prime})(x-a)a^{\prime}}{(a^{\prime}-a)x}\\[5pt]
&=\theta^{\prime}+\frac{(\theta-\theta^{\prime})(a^{\prime}-x)a}{(a^{\prime}-a)x}\,.
\end{aligned}
\]

Example for II.\quad We seek $\mathrm{cotg}\,0{,}060335$.
\begin{center}\small
\begin{tabular}{r@{\;}r@{\quad}l@{\;}l}
$\theta=$ & $10{,}5259499$ &&\\
$\theta^{\prime}=$ & $10{,}5084181$ &&\\\cline{2-2}
$\theta-\theta^{\prime}=$ & $175318$ & $\log\; .\ .\ .\ .\ .\ .\ .$ & $8{,}2438265-10$\\
$x-a=$ & $0{,}000035$ & $\log\; .\ .\ .\ .\ .\ .\ .$ & $5{,}5440680-10$\\
\multicolumn{2}{r}{$[a^{\prime}=0{,}0604]$} & $\log\; .\ .\ .\ .\ .\ .\ .$ & $8{,}7810369-10$\\
&& $\mathrm{Compl.}\;\log x(a^{\prime}-a)\; .\ .$ & $5{,}2194307$\\\cline{3-4}
\multicolumn{4}{r}{$0{,}00614274\; .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\;7{,}7883621-10$}\\
&$10{,}5259499$&&\\\cline{2-2}
&$10{,}5198072$&&
\end{tabular}
\end{center}
%
\clearpage\SourceLeaf{137}
\begin{center}
[III.]

\medskip
\textbf{WORKED CALCULATION. GIVEN $A=p\cos P$, $B=p\sin P$,\\
FIND $p$ AND $P$.}
\end{center}

\begin{center}\small
\begin{tabular}{l@{\;}l@{\qquad\hspace{.8em}}l}
$B\; .\ .\ .\ .\ .\ .$ & $9{,}56905\;69225\,n$ &\\
$A\; .\ .\ .\ .\ .\ .$ & $0{,}28523\;04177\,n$ &\\\cmidrule(r{1.4em}){1-2}
$\mathrm{tg}\,P\; .\ .\ .\ .\ .$ & $9{,}28382\;65048$ & $P=190^{0}\,52^{\prime}\,52^{\prime\prime}{,}913567$\\
$\mathrm{tg}\,P^*\; .\ .\ .\ .$ & $9{,}28379\;34121$ & $P^*=190\;52\;50$\\\cmidrule(r{1.4em}){1-2}
$\cos P^*\; .\ .\ .$ & $9{,}99212\;15841\,n$ &\\
& $-11792$ & $5{,}5197322\; .\ .\ .\ .\ .\;3\;30927$\\
$\cos P\; .\ .\ .\ .$ & $9{,}99212\;04049\,n$ & $\underline{9{,}9842419}\; .\ .\ .\ .\;\cos P\cos P^*$\\\cmidrule(r{1.4em}){1-2}
$p\; .\ .\ .\ .\ .\ .\ .$ & $0{,}29311\;00128$ & $5{,}5039741$
\end{tabular}
\end{center}

\begin{center}\small
\GaussNewcommand{\arraystretch}{1.35}
\begin{tabular}{r@{\;}l@{\;}l}
\multirow{2}{*}{$11792\Bigg\{$}&$9{,}2838100\; .\ .\ .\ .\;\BareRoot{(\mathrm{tg}\,P\mathrm{tg}\,P^*)}$&\\
&$\overline{4{,}7877841}$&\multirow{2}{*}{$\Bigg\}\;2^{\prime\prime}{,}913567.$}\\
$\left[-\log\frac{\mathrm{Mod.}}{206264{,}8}\right]=\mathrm{Const.}\; .\ .\ .$&$-4{,}3233592$&
\end{tabular}
\end{center}

\medskip
\begin{center}\textbf{REMARKS.}\end{center}

That the review on pp. 121--127 was written by \textsc{Gauss} is clear from a
letter from \textsc{Gauss} to \textsc{Olbers} dated 3 December 1808. The letter reads:

\begin{quotation}\itshape
„I should very much like, for example, a table of the kind proposed by \textup{\textsc{Leonelli}}
(my review: Hallische L.Z. 1808 of 12 Feb.) to be made. I once began one myself
to just 5 decimal places. In calculations that require very many logarithms of
sums or differences (as, for example, in my method for calculating perturbations),
such a table would considerably ease the work«.
\end{quotation}

Note [I.] is taken from a handbook. [II.] and [III.] are on sheets attached to the
books in the \textsc{Gauss} library by \textsc{Hobert} and \textsc{Ideler},
Trigonometrische Tafeln, and \textsc{Vega}, Thesaurus Logarithmorum.
\hfill \textsc{Börsch, Krüger}.

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\HistoricalNote}[3]{\begingroup\GaussNewcommand{\thefootnote}{#1}\footnotemark\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\providecommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Probability theory}{en05-div-138-0}\hypertarget{en05-div-138-0}{}\zlabel{en05-div-138-0}\SourceLeaf{138}
\thispagestyle{empty}
\vspace*{.27\textheight}
\begin{center}
{\Large THEORY OF PROBABILITY.}\par\bigskip
SUPPLEMENTS TO VOLUME IV.
\end{center}
\clearpage
%
\pdfbookmark[1]{Posthumous papers and correspondence I}{en05-div-140-0}\SourceLeaf{140}
\begin{center}
POSTHUMOUS PAPERS AND CORRESPONDENCE.
\end{center}

\begin{center}
[I.]
\end{center}

\begin{center}
[A PROBLEM IN THE THEORY OF PROBABILITY.]
\end{center}

\bigskip
\hrule
\bigskip

Let $\mu$ be the probability of a particular outcome $E$ in a
single trial. Then $1-\mu$ is the probability that this
outcome fails to occur.

The probability that, among $n$ independent trials, $k$
produce the outcome $E$ is

\[
\frac{n(n-1)(n-2)....(n-k+1)}{1.2.3....k}(1-\mu)^{n-k}\mu^k = \varphi k.
\]

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lllllcl}
The & mean & value & of & $k$ & is & $n\mu$, \\
» & » & » & » & $k(k-1)$ & » & $n(n-1)\mu\mu$, \\
» & » & » & » & $k(k-1)(k-2)$ & » & $n(n-1)(n-2)\mu^3$, \\
\multicolumn{7}{c}{and\,so\,on}\\
» & » & » & » & $(k-n\mu)^2$ & » & $n\mu(1-\mu)$. \\
\end{tabular}
\end{center}

\bigskip
\hrule
%
\clearpage
\pdfbookmark[1]{II. Problem}{en05-div-141-0}\SourceLeaf{141}
\begin{center}
[II.]
\end{center}

\begin{center}
PROBLEM.
\end{center}

\bigskip
\hrule
\bigskip

There are $p$ positions among which $m$ objects are distributed
entirely at random. For each object, each position is assumed to have
the same probability.

We denote the probability that the number of positions thus occupied is $= m-n$
by $(m,n)$ and set $\dfrac{1}{p}=x$.

Then we have

\[
\begin{array}{l}
(2,0) = 1-x \\
(2,1) = x \\
(3,0) = (1-x)(1-2x) \\
(3,1) = 3x(1-x) \\
(3,2) = xx \\
(4,0) = (1-x)(1-2x)(1-3x) \\
(4,1) = 6x(1-x)(1-2x) \\
(4,2) = 7xx(1-x) \\
(4,3) = x^3 \\
(5,0) = (1-x)(1-2x)(1-3x)(1-4x) \\
(5,1) = 10x(1-x)(1-2x)(1-3x) \\
(5,2) = 25xx(1-x)(1-2x) \\
(5,3) = 15x^3(1-x) \\
(5,4) = x^4.
\end{array}
\]
\begin{center}
Coefficients for the following values\\
of $m$:

\smallskip
\begin{tabular}{c||c|c|c|c|c}
$n$ & 5 & 6 & 7 & 8 & 9 \\ \hline\hline
0 & 1 & 1 & 1 & 1 & 1 \\ \hline
1 & 10 & 15 & 21 & 28 & 36 \\ \hline
2 & 25 & 65 & 140 & 266 & 462 \\ \hline
3 & 15 & 90 & 350 & 1050 & 2646 \\ \hline
4 & 1 & 31 & 301 & 1701 & 6951 \\ \hline
5 & & 1 & 63 & 966 & 7770 \\ \hline
6 & & & 1 & 127 & 3025 \\ \hline
7 & & & & 1 & 255 \\ \hline
8 & & & & & 1 \\
\end{tabular}

\end{center}
%
\clearpage
\SourceLeaf{142}
The mean value of $n$ [for $m=5$ and $6$] is

\[
(5,1)+2(5,2)+3(5,3)+4(5,4)
\]
\[
= 10x-10xx+5x^3-x^4,
\]
\[
(6,1)+2(6,2)+3(6,3)+4(6,4)+5(6,5)
\]
\[
= 15x-20xx+15x^3-6x^4+x^5
\]

and in general

\[
(m,1)+2(m,2)+3(m,3)+\cdots = \frac{(1-x)^m-(1-mx)}{x}.
\]

Denote the numerical coefficients as follows. For example, for $(8,5)$ use
$C^{8.5}$. Then, for\,example, $3C^{8.5}+C^{8.6}=C^{9.6}$,
[and in general

\[
(m-n)C^{m.n}+C^{m.n+1}=C^{m+1.n+1}.
\]

Further,] in general

\[
(m-n)x(m,n)+(1-(m-n-1)x)(m,n+1)=(m+1,n+1).
\]

It follows readily, on setting

\[
(m,1)+2(m,2)+3(m,3)+4(m,4)+\cdots = S_m
\]

and recalling that

\[
(m,0)+(m,1)+(m,2)+(m,3)+\cdots = 1
\]

that

\[
S_{m+1} = (1-x)S_m+mx,
\]

and from this we obtain the value given above

\[
\frac{(1-x)^m-(1-mx)}{x}.
\]

\bigskip
\hrule
%
\clearpage
\pdfbookmark[1]{III. On the discovery of the method of least squares}{en05-div-143-0}\SourceLeaf{143}
\begin{center}
[III.]

{[ON THE HISTORY OF THE DISCOVERY OF THE METHOD OF\\
LEAST SQUARES.]}
\end{center}

\begin{center}
Allgemeine Geographische Ephemeriden. Edited by F.\ \textsc{von Zach}.\\
Fourth volume. 4th issue. October 1799. P.\,378. Weimar, 1799.
\end{center}

Allow me to report a misprint noticed in the July issue\ of the A.\,G.\,E. On p.\,xxxv of the introduction, in the value given for the arc between the Panthéon and Évaux, for 76545,74 read 76145,74. The sum is correct, and the error can lie only in this particular segment\HistoricalNote{*)}{*)}{The misprint is correctly identified, and can also be seen from the accompanying decimal degree $2^{\SourceUncertain{0}{\circ,o}}\!,66868$. v.\,Z.}. I discovered this error by applying my method, of which I have given you a sample\HistoricalNote{**)}{**)}{More on this another time. v.\,Z.}, to determine the ellipse from these four measured segments alone, and found a flattening of $\frac{1}{150}$. After correcting that error, I found $\frac{1}{187}$, and the entire quadrant to be 2565006 modules (that is, disregarding the degree in Peru). The difference between $\frac{1}{150}$ and $\frac{1}{187}$ is not particularly significant in this case, since the endpoints are too close together.

\bigskip
\noindent Braunschweig, 24 Aug.\ 1799. \hfill C.\,F.\,\textsc{Gauss}.

%
\clearpage
\SourceLeaf{144}
\begin{center}
Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde. Edited by F.\ \textsc{von Zach}.\\
First volume. P.\,193. Gotha, 1800.
\end{center}

\begin{center}
\textls{Corrections to Volume IV of the Allg.\ Geogr.\ Ephemer.}
\end{center}

\begin{center}
. . . . . . . . . .
\end{center}

Ibid. p.\,378 no.\,3 line 9, for a flattening of $\frac{1}{150}$ read a flattening of $\frac{1}{50}$. In line 12, for the words »\emph{The difference between $\frac{1}{150}$ and $\frac{1}{187}$ is not particularly significant in this case}« one may substitute the following for greater clarity »\emph{The difference between $\frac{1}{150}$, [which flattening] the French arc measurers (A.\,G.\,E. vol.\,IV.\ p.\,XXXVII of the introduction and p.\,42) and $\frac{1}{187}$, which I found, is not particularly significant in this case}«.

\bigskip
\begin{center}
[\textsc{Schumacher} \emph{to} \textsc{Gauss}. \emph{Altona, 30 November 1831.}]
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

\{I believe I have already told you that \textsc{Zach} had a letter of yours printed in the Geographische Ephemeriden (1799, October.\ p.\,378) in which you plainly mention the method of least squares, which you had therefore already communicated to \textsc{Zach} at that time. You refer to the French meridian-arc measurement:

\begin{quote}
»I discovered this error by applying my method, of which I \textls{have given you a sample}« and\,so\,on.
\end{quote}

\textsc{Zach} remarks there »More on this another time«, but that other occasion never came. Since you give the results of your calculation, it seems to me easy to show that they were obtained by the method of least squares. Moreover, \textsc{Zach} is still alive and has surely kept your letter. Would you not find it worth the trouble to settle the matter once and for all beyond dispute, even in the face of the Frenchmen's \textls{polite} doubts, which I find more repugnant than any other?\}

\begin{center}
. . . . . . . . . . . . .
\end{center}
%
\clearpage
\SourceLeaf{145}
\begin{center}
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 3 December 1831.
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

The passage you mention in \textsc{Zach}'s A.\,G.\,E. is well known to me. The application of the method of least squares mentioned there concerns an excerpt printed earlier in the same journal from \textsc{Ulugh Beigh}'s table of the equation of time, which had led to some quite curious results. I had communicated these results to \textsc{Zach}, remarking that in doing so I had used a method of my own, which I had employed for years, to combine quantities affected by accidental errors in a consistent manner free of arbitrariness, without, however, telling him the nature of the method itself. I believe I have already written to you that under no circumstances shall I call attention to this passage, in which the method was first publicly hinted at, nor do I wish any of my friends to do so with my consent. That would be \textls{tantamount to admitting that} my statement (Theoria Motus Corporum Coelestium) that I had often used this method since 1794 stood in need of justification, and I will never consent to that. When \textsc{Olbers} attested\HistoricalNote{[*)]}{[*)}{In his paper Über den veränderlichen Stern im Halse des Schwans; v.\,\textsc{Lindenau} and \textsc{Bohnenberger}, Zeitschrift für Astronomie. Volume II. Page 192. September-October 1816.]} that I had communicated the entire method to him in 1802\HistoricalNote{[**)]}{[**)}{Should read »1803«.]}, he meant well, but had he asked me beforehand, I would have strongly disapproved.

\begin{center}
. . . . . . . . . . . . . . .
\end{center}

\begin{center}
\textsc{Gauss} to \textsc{Olbers}. Braunschweig, 30 July 1806.
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

Mr.\ \textsc{von Zach} also writes to me that you had offered to review \textsc{Legendre}'s work on cometary orbits. I shall therefore gladly send to you in Bremen the copy that Mr.\ \textsc{von Zach} sent me,
%
\SourceLeaf{146}
though I hope you will allow me to keep it a few weeks longer. From a preliminary glance it seems to me to contain much that is admirable. I find in this book, too, much of what was distinctive in my method, especially in its earliest form. It seems to be my fate to compete with \textsc{Legendre} in almost all my theoretical work. So it was in higher arithmetic, in the investigations of transcendental functions connected with the rectification of the ellipse, in the first principles of geometry, and now once again here. Thus, e.\,g.\ the principle I have used since 1794, that to represent as well as possible several quantities that cannot all be represented exactly one must make the sum of the squares a minimum, is likewise adopted and put into practice quite ably in \textsc{Legendre}'s work.

\begin{center}
. . . . . . . . . . . . .
\end{center}

\begin{center}
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 4 October 1809.
\end{center}

. . . . . . . . . Do you still remember, my dearest friend, that during my first visit to Bremen in 1803 I spoke to you about the principle I used to represent observations as accurately as possible, namely that where the observations are of equal weight the sum of the squares of the differences must be a minimum? I still remember every circumstance of our discussion of it in 1804 in Rehburg. It matters to me to know this. I shall tell you the reason for the question another time.

\begin{center}
. . . . . . . . . . . . . . .
\end{center}
%
\clearpage
\SourceLeaf{147}
\begin{center}
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 24 January 1812.
\end{center}

\noindent . . . . . . . . . . . I hear that Mr.\ \textsc{Delambre} has written a very long-winded rhetorical exercise, in his own fashion, on the moindres carrés in the French\ Moniteur. I do not read the Moniteur, which in any case reaches us only in annual installments. Perhaps you will have an opportunity sometime to attest \textls{publicly} that I explained its main points to you as early as our first meeting in person in 1803. Among my papers I find that in June 1798, when I had \textls{long} been using that method, I first saw \textsc{Laplace}'s method and noted its incompatibility with the principles of the calculus of probabilities in a brief journal\HistoricalNote{[*)]}{[*)}{In the diary of \textsc{Gauss} already mentioned on page 20, the following entry appears for 1798: »\emph{Calculus probabilitatis contra La Place defensus. Gott. Jun. 17}«.]} of my mathematical pursuits. In the autumn of 1802 I entered the \textsc{viii}\textsuperscript{th} set of elements of Ceres in my astronomical draft notebook, having obtained them by the method of least squares. The papers in which I applied that method in earlier years, e.\,g.\ in the spring of 1799, to \textsc{Ulugh Beigh}'s table of the equation of time have been lost. The only wonder is that this principle, which suggests itself so readily that one can set no special value on the idea alone, was not applied 50 or 100 years earlier by others, e.\,g.\ by \textsc{Euler}, \textsc{Lambert}, \textsc{Halley}, or \textsc{Tobias Mayer}, though it could very well be that, e.\,g.\ the last of these applied something of the kind without proclaiming it, just as every reckoner necessarily devises for himself many shortcuts and methods that he passes on only occasionally by word of mouth.

\noindent . . . . . . . . . . . . .

%
\clearpage
\SourceLeaf{148}
\begin{center}
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 6 July 1840.
\end{center}

\noindent . . . . . . . . . . .

You know that I myself never set much store by the procedure I have used since 1794, which was later given the name Méthode des moindres quarrés. Understand me rightly. I am not speaking of the great service it renders, which is clear enough, but that is not how I appraise things. The reason, or the sense in which I attached little value to it, is that from the very beginning the idea struck me as so natural, so very obvious, that I never doubted in the least that many people who had had to deal with numerical calculation must have hit upon such a device on their own and used it, without thinking it worth their while to make much ado about so natural a thing. Above all it was \textsc{Tobias Mayer} who occurred to me, and I remember very distinctly that \textls{often}, when I spoke to others about my method (as I did, e.\,g.\ on many occasions during my student years, 1795--1798), I said that I would make the largest wager imaginable that \textsc{Tobias Mayer} had already used the same method in his calculations. I now know from those papers that I would have \textls{lost} the wager. They do indeed contain eliminations, e.\,g.\ of 3 unknown quantities from 4 or 5 equations, but carried out as the most commonplace reckoner would do them, without any trace of a subtler art.

\noindent . . . . . . . . . . . .

%
\clearpage
\pdfbookmark[1]{IV. Critical remarks on the method of least squares}{en05-div-149-0}\SourceLeaf{149}
\begin{center}
[IV.]

{\large [CRITICAL REMARKS ON THE METHOD OF LEAST SQUARES.]}
\end{center}

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 22 February 1819.
\end{center}

\noindent . . . . . . . . . . . I am also now working on a new justification of the so-called method of least squares. My first justification assumes that the probability of the observational error $x$ is represented by $e^{-hhxx}$. The method then gives the most probable results with full rigor and in every case. If the law of errors is unknown, it is \textls{impossible} to specify the most probable results from observations \textls{already made}. \textsc{Laplace} approached the matter from a different side and chose a principle that also leads to the\,method\,of\,least\ squares\HistoricalNote{*)}{*)}{Independently of the law of errors, in fact.} when the number of observations is infinitely large. With a moderate number of observations, however, one remains entirely in the dark if the law of errors is unknown. Even \textsc{Laplace} has nothing better to say in this case than that one should apply the method\ of least\ squares here too, because it makes for convenient calculation. I have now found that if one chooses a principle somewhat different from \textsc{Laplace}'s (one that \textls{no one} can deny we have at least as much right to adopt as the one chosen by \textsc{Laplace}, and that, in my opinion, \textls{anyone without a preconceived view} must declare more natural than \textsc{Laplace}'s), one enjoys all those\space%
%
\SourceLeaf{150}advantages together. The\,method\,of\,least\ squares is absolutely the most advantageous in every case and for every law of errors. The comparison of the precision of the results with that of the observations, which in my Theoria I based on the law of errors $e^{-hhxx}$, remains generally valid. One also has the advantage that everything is proved and worked out through very clear and simple analytical developments. This hardly seems to be the case with \textsc{Laplace}'s principle and treatment. In particular, the extension of his conclusion from 2 unknown quantities to any number does not yet seem sufficiently evident.

\noindent . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 2 February 1825.
\end{center}

\noindent . . . . . . . . . . I would in fact like to dispense altogether with the so-called probable errors, since they depend on a hypothesis. One may nevertheless calculate them by multiplying the mean errors by 0,6744897.

\noindent . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 15 March 1827.
\end{center}

\noindent I am much obliged to you, my dearest friend, for kindly sending the three issues of the Philosophical Magazine. I have looked through \textsc{Ivory}'s articles, and I would have to say that I was quite taken aback by them had I not already been prepared by the paper in the Philosophical Transactions (1824), which I mentioned in my last letter. I had long esteemed Mr I.\ as an acute mathematician with great skill in calculation. I still stand by \textls{this} judgment. On the main point of the paper in question, however, I find the logical\space%
%
\SourceLeaf{151}coherence lacking, and I see in it nothing more than a bare Petitio principii. You will not misunderstand me. I attach little importance to a strictly logical presentation, which in writings for men and experts would often be mere pedantry. A strict logical connection must, however, be demonstrable throughout whenever it is called for. That is an indispensable condition of a good exposition. If I think very highly of a mathematician and find something missing in this respect, I always think first that it is \textls{merely} in the presentation, and I am reluctant to assume that the idea itself is empty. In the case of Mr \textsc{Ivory}'s three articles I am unfortunately forced to do so.

The paper on least squares is indeed beneath all criticism. What confusion, obscurity, and complete lack of logical cogency! One could still overlook this if there were a genuine idea behind it. That is altogether lacking. How can the prattle on pp. 163 and 164 be passed off to us as a \textls{proof} that this principle leads \textls{necessarily} to the method of the least squares!

Far from showing the \textls{necessity} of the method of least squares, this whole argument\HistoricalNote{*)}{*)}{Except, of course, for the consequence that $\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\cdots$ becomes a minimum. But this is precisely what is to be proved and must not be an \textls{axiom}.} can in fact be applied to \textls{any} other treatment of the given equations. For example, instead of multiplying them by $a$, $a^{\prime}$, $a^{\prime\prime}$, one could multiply them by any power of these coefficients or even divide by them. The paper really seems to have been written half asleep. You will surely spare me pointing out several more individual passages, which you will notice at once yourself if you do not start from the preconceived opinion that there is anything in it.

The other paper on pendulum lengths seems to me little better. Its objections to applying the method of least squares show only that its spirit is entirely foreign to Mr I. I find that Mr \textsc{Sabine} applied this method quite correctly in essentials (— the form of the application is admittedly not the most expedient, and between ourselves I actually had \textsc{Sabine}, \textsc{Paucker}, and \textsc{Muncke} in the new edition of \textsc{Gehler} in mind in my
%
\SourceLeaf{152}
note in A. N. No. 110, p. 230\HistoricalNote{[*)]}{[*)}{See Vol. VI, p. 457.]}, as well —). His mistake was to leave out the mean error to be expected in the results. Moreover, by combining the different results from different combinations, in which his observations near the equator must always retain a predominant influence, he creates the appearance of a much greater precision in the final results than they actually have. This is a point Mr \textsc{Ivory} rightly criticizes. The case indeed resembles, though to a much smaller degree, the way the late \textsc{Ende} would sometimes determine polar altitudes by \textsc{Douwes}'s method. He would always combine \textls{the same} altitude near noon with \textls{different} altitudes far removed from noon and then obtain results agreeing within $0^{\prime\prime},01$.

It is equally difficult to refute this paper by \textsc{Ivory} point by point, for it has just as little logical order. I find in it not the slightest argument against the suitability of the method of least squares. But what is one to say of the procedure that \textsc{Ivory} would substitute for it, combining the shortest pendulum length with many at high latitudes? This is quite unworthy of a sensible mathematician and is really \textsc{Ende}'s procedure\HistoricalNote{[**)]}{[**)}{The foregoing criticism refers to the following works by J. \textsc{Ivory}:
\par\hangindent1.5em 1. On the method of least squares. Phil. Mag. (Tilloch), \textsc{lxviii}, 1826, pp. 161—165.
\par\hangindent1.5em 2. On the Ellipticity of the Earth, as deduced from Experiments made with the Pendulum. Phil. Mag. (Tilloch), \textsc{lxviii}, 1826, pp. 3—10, 92—101, 241—245, 246—251, 321—326, 350—353.]}. . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} to \textsc{Encke}. Göttingen, 23 August 1831.\end{center}

. . . . . . . . . . . . . .

I was interested to learn from your letter about the course you took to justify taking the arithmetic mean. I find this course highly commendable insofar as the aim is to give an answer to the question of what to do entirely independent of any considerations of\space%
%
\SourceLeaf{153}probability theory. I can hardly agree, though, to call what one obtains in this way the \textls{most probable} value. In fact, finding the most probable value is a mathematically quite definite problem, but by its nature it presupposes knowledge of the law of errors. It leads to arithmetic means \textls{only} in the single case in which that law is expressed in the form $e^{-kkxx}$. Generally speaking, the probability of the most probable value is itself only infinitely small. If $a$ is the most probable value in a \textls{continuous} set, this really means only that

\Needspace{7\baselineskip}
\begin{quote}
the probability that the true value lies between $a-\omega$ and $a+\omega$ is greater than the probability that it lies between any other pair of limits just as far apart, provided that $\omega$ is infinitely small.
\end{quote}

On closer inspection, however, precisely for this reason such a most probable value has little practical interest, much less than the value for which the error to be feared is least harmful on average. This is why, apart from other reasons that are of course just as important or much more so, I have preferred the second principle, which must not be confused with the first.

. . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} to \textsc{Bessel}. Göttingen, 28 February 1839.\end{center}

. . . . . . . . . . . . . . . .

I read with great interest your paper in the Astronomische Nachrichten on how the law governing the probability of observational errors arising from combined sources approaches the formula $e^{-\frac{xx}{hh}}$. To speak frankly, my interest was less in the matter itself than in your presentation. I have been familiar with the matter for many years, though I myself never got around to working out the development in full.

%
\SourceLeaf{154}
One of the principal reasons I later set aside the metaphysics used in the Theoria Motus Corporum Coelestium for the method of least squares is one I have not mentioned publicly. I must in every respect consider it less important to determine the value of an unknown quantity whose probability is greatest, since that probability is always only infinitely small, than to determine the value which, if one adheres to it, makes for the least disadvantageous gamble. Or, if $fa$ denotes the probability of the value $a$ for the unknown $x$, it matters less that $fa$ attain a maximum than that $\int fx \cdot F(x-a)\,dx$, extended over all possible values of $x$, attain a minimum. Here one chooses for $F$ a function that is always positive and in a suitable way always grows larger for larger arguments. The choice of the square is purely arbitrary, and this arbitrariness lies in the nature of the matter. Were it not for the well-known, extraordinarily great advantages of choosing the square, one could choose any other function meeting those conditions, as one does in quite exceptional cases. I do not know, however, whether I have expressed myself clearly enough about what I really mean by this distinction. If not, I ask you kindly to excuse me.

. . . . . . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 25 November 1844.\end{center}

. . . . . . . . . . . .

In teaching the method of least squares orally, I usually take exactly the reverse course from the sensible one in a printed paper. I teach \textls{first} how to apply it, mixing in more or fewer of the finer devices as circumstances warrant. Only then, as far as time permits, do I take up the different justifications,
%
\SourceLeaf{155}
whose study can be of keen interest only to someone who
already knows how to use the methods. I usually present three
justifications.

\begin{enumerate}
\item[1)] one based solely on principles of expediency, which can easily be given in a very
convincing way,
\item[2)] the way taught in the Th. M. C. C. of connecting the method
with probability theory,
\item[3)] the \textls{entirely different} way, presented in the Theoria Combinationis
Observationum, of connecting the method with probability theory. I am convinced
that it is the sole
admissible one.
\end{enumerate}

For anyone still entirely unfamiliar with this subject, I consider this
order the most expedient. I know of no expositions by others, however,
that I could recommend. As for No. 1), Mr
\textsc{Warensdorf} can learn it from countless books (as far as the A. B. C. of the matter
is concerned), and it makes little difference which he chooses, provided he later
takes the opportunity to improve for himself what almost all of them do poorly.
For example, these books do not place sufficient emphasis on the fact
that even when the observed quantities are already linear
functions of the unknown elements (as with the pendulum length
$x+y\sin\varphi^2$), one should still avoid treating those elements as the unknown
quantities of the problem. The unknowns should be the corrections to previously known values,
\textls{approximated as closely as possible}, and so on.

. . . . . . . . . . . .
%
\clearpage
\pdfbookmark[1]{V. Shorter contributions to the method of least squares}{en05-div-156-0}\SourceLeaf{156}
\begin{center}
[V.]

{\large [MINOR CONTRIBUTIONS\\
TO THE METHOD OF LEAST SQUARES.]}
\end{center}

Let $A,\ B,\ B^{\prime},\ \ldots\ B^{(n-1)}$ be linear functions of $x$ and other unknown quantities.
\[
\begin{array}{rl}
A&=\alpha x+\cdots\\
B&=\beta x+\cdots\\
B^{\prime}&=\beta^{\prime} x+\cdots\\
.&\hphantom{=} .\\[-.6em]
.&\hphantom{=} .\\
B^{(n-1)}&=\beta^{(n-1)}x+\cdots.
\end{array}
\]
The quantity
\[
\Omega = (\lambda A)^2+(\mu B)^2+(\mu^{\prime} B^{\prime})^2+(\mu^{\prime\prime} B^{\prime\prime})^2+\cdots
\]
is to be made a minimum.

Set
\[
\frac{\alpha}{\beta}=l,\qquad \frac{\mu}{\lambda l}=\mathrm{tang}\,\varphi,\qquad
\frac{\mu\,\mathrm{tang}\,\varphi}{\lambda}=k,
\]
\[
A+kB=A^{\prime},\qquad A-lB=C,
\]
\[
\lambda\cos\varphi=\lambda^{\prime},\qquad \lambda\sin\varphi=\nu,
\]
Then
\[
(\lambda^{\prime} A^{\prime})^2+(\nu C)^2=(\lambda A)^2+(\mu B)^2,
\]
and $C$ is independent of $x$.

The coefficient of $x$ in $A^{\prime}$ becomes $=\dfrac{\alpha}{\cos\varphi^2}$.

%
\SourceLeaf{157}
Continuing in the same way, $\Omega$ takes the form
\[
\Omega = (\nu C)^2+(\nu^{\prime} C^{\prime})^2+(\nu^{\prime\prime} C^{\prime\prime})^2+\cdots+(\nu^{(n-1)} C^{(n-1)})^2+(\beta^{(n)} B^{(n)})^2,
\]
where all the $C$ are independent of $x$.

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 14 April 1819.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . .
\end{center}

Likewise, I do not quite understand your objection to the correct formula for the weight of the result of combining 2 determinations with weights $p$, $q$, namely $\dfrac{pq}{p+q}$, unless you did not compare my letter with the passage in \textsc{Littrow}. I do indeed assume that the partial results are \textls{independent} of one another. But the issue is \emph{what kind of} combination is meant. In the \emph{present case}, the fact that $\dfrac{pq}{p+q}$ is always $<p$ and $<q$ is quite reasonable. The opposite would be absurd. Take another very similar case. \textsc{Schumacher} intends to measure an arc of longitude. Let the endpoints be $A$ and $C$. He cannot compare them, that is, his rockets, directly, and needs an intermediate point $B$. If he first compares $A$ with $B$ 100 times, and then $C$ with $B$ also 100 times, the partial differences in longitude $B-A$, $C-B$ have a high and equal reliability, whose weight is given by $100=p$, $100=q$. But the difference between the locations $C$, $A$ derived by combining the two will clearly be less reliable than if it had been derived from 100 direct comparisons. Only probability theory can tell how much lower the weight of the result of this combination is. It shows that this \textls{inferred} result is only as accurate as the mean of 50 direct comparisons. Only if $q=\infty$, and hence $C-B$ is absolutely exact, will the \textls{inferred} result for $C-A$ be as accurate as the $B-A$ used, as indeed follows from the nature of the case. \textsc{Littrow}'s incorrect formula would give for $q=\infty$ the absurd result $4p$. --- I suppose that \textsc{Littrow} was led astray by the fact that the
%
\SourceLeaf{158}determination of the altitude of the pole from $p$ lower and $q$ upper culminations is assigned the weight $\dfrac{4pq}{p+q}$, which is quite correct. But the altitude of the pole is not the sum, only \textls{half} the sum of the zenith distances at upper and lower culmination. The case is therefore quite different. It can be shown in general, \textls{without much effort} from the principles of my Theoria and \textls{with the greatest ease} using my new formulation of its foundations, that, --- if a quantity $w$ arises from a combination of the quantities $x,y,z$ etc., so that $w=\alpha x+\beta y+\gamma z+\text{etc.}$, and if the values of $x,y,z$ etc. are further determined independently of one another so that the respective weights $p,q,r$ etc. are assigned to those determinations, --- the resulting value of $w$ has a reliability whose weight is expressed by $\frac{1}{\dfrac{\alpha\alpha}{p}+\dfrac{\beta\beta}{q}+\dfrac{\gamma\gamma}{r}+\text{etc.}} $.

(Weight, incidentally, is always directly proportional to the square of the accuracy, or inversely proportional to the square of the so-called probable error. This is no theorem. It is simply the \textls{definition} of the word weight.)

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 25 February 1825.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

P. S. Dividing the errors into groups to find the sum of the squares \textls{always} has the effect of making the sum too small, so that the accuracy appears greater than it is.

Let the errors be
\[
\begin{array}{lll}
a,\ a^{\prime},\ a^{\prime\prime}\ .\ .\ .\ .\ ., & \text{Number}=\alpha, & \text{Mean}=A, \\
b,\ b^{\prime},\ b^{\prime\prime}\ .\ .\ .\ .\ ., & \text{»}\ \ \beta, & \text{»}\ \ B, \\
c,\ c^{\prime},\ c^{\prime\prime}\ .\ .\ .\ .\ ., & \text{»}\ \ \gamma, & \text{»}\ \ C, \\
& \text{etc.,} &
\end{array}
\]
Then we have exactly
\[
aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}\ldots=\alpha A^2+(a-A)^2+(a^{\prime}-A)^2+(a^{\prime\prime}-A)^2+\text{etc.}
\]
\[
bb+b^{\prime}b^{\prime}+b^{\prime\prime}b^{\prime\prime}\ldots=\beta B^2+(b-B)^2+(b^{\prime}-B)^2+(b^{\prime\prime}-B)^2+\text{etc.}
\]
\[
cc+c^{\prime}c^{\prime}+c^{\prime\prime}c^{\prime\prime}\ldots=\gamma C^2+(c-C)^2+(c^{\prime}-C)^2+(c^{\prime\prime}-C)^2+\text{etc.}
\]
\[
\text{etc.}
\]

%
\SourceLeaf{159}
Thus, in taking $\alpha A^2+\beta B^2+\gamma C^2+\cdots$ as the sum, one neglects all of $(a-A)^2+(a^{\prime}-A)^2+\cdots$, $(b-B)^2+(b^{\prime}-B)^2+\cdots$, $\cdots$, which are all positive.

The proof is easy. We have
\[
\begin{aligned}
aa &= [A+(a-A)]^2 = AA+2A(a-A)+(a-A)^2\\
a^{\prime}a^{\prime} &= [A+(a^{\prime}-A)]^2 = AA+2A(a^{\prime}-A)+(a^{\prime}-A)^2\\
a^{\prime\prime}a^{\prime\prime} &= [A+(a^{\prime\prime}-A)]^2 = AA+2A(a^{\prime\prime}-A)+(a^{\prime\prime}-A)^2
\end{aligned}
\]
\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}
\[
\Sigma aa = \alpha AA+2A\Sigma(a-A)+\Sigma(a-A)^2
\]
or, since $\Sigma(a-A)=\Sigma a-\alpha A=0,$
\[
\Sigma aa = \alpha AA+\Sigma(a-A)^2.
\]
\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 3 May 1827.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

For a successful application of probability theory to observations, a thorough knowledge of the \textls{subject} is always of the highest importance. Where it is lacking, exclusion on account of a larger discrepancy is always problematic unless the number of observations available is very large. All the individual components of observational error that we cannot avoid surely have limits, even if we cannot specify them precisely. In very many cases we can say with certainty that a large error that has occurred lies outside the limits of possibility of such errors, and that an extraordinary mistake must have been made. Such cases must of course be excluded. But as long as it is conceivable that the error arose from an unfortunate combination of the components, it should not be excluded. There may occasionally be cases in which one doubts whether to count them in the first or second class. One may then proceed as one wishes,
%
\SourceLeaf{160}but one should make it a rule to conceal nothing, so that others can calculate differently if they wish. The numerical values of the results will be equally serviceable however one proceeds. But one risks overstating their reliability if one is too quick to exclude observations. Decisions of this kind seem to me more akin to \textls{acting in everyday life}, where mathematical rigour and certainty are seldom or never available and one must be content to proceed according to one's best considered judgement.

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 2 April 1840.
\end{center}

. . . . . . . . . . As to the scientific content of your letter, I shall merely say a few words in reply to the difficulty you raise, unnecessarily, on account of the heterogeneity of angular and linear measurements.

Suppose $q, q^{\prime}, q^{\prime\prime}, q^{\prime\prime\prime}$ etc. are quantities found by observation (whether homogeneous or heterogeneous makes no difference) and that $dq, dq^{\prime}, dq^{\prime\prime}\ldots$ denote the differences between observation and calculation according to some system of elements. The principle of the method of least squares \textls{by no means} requires that
\[
dq^2+dq^{\prime2}+dq^{\prime\prime2}+\text{etc.}
\]
be a minimum. It requires that
$\left(\dfrac{dq}{m}\right)^2+\left(\dfrac{dq^{\prime}}{m^{\prime}}\right)^2+\left(\dfrac{dq^{\prime\prime}}{m^{\prime\prime}}\right)^2+$etc.
be a minimum, where $m, m^{\prime}, m^{\prime\prime}\ldots$ denote the respective mean errors to be expected in the individual data. Cases in which $m=m^{\prime}=m^{\prime\prime}=m^{\prime\prime\prime}$ etc. can or must be assumed occur so overwhelmingly often in practice that one is led to accept the first statement and to forget that only the second is generally valid.

To make use of this principle one must have at least an approximate knowledge, where exact knowledge is unavailable, if not of the quantities
%
\SourceLeaf{161}$m, m^{\prime}, m^{\prime\prime}, m^{\prime\prime\prime}$ etc. themselves, then of their ratio (i. e. the ratio of the numbers by which they are expressed, with arbitrary units chosen for each in the heterogeneous case). With ordinary ingenuity one can almost always find at least some means of estimation. Where all knowledge is entirely lacking, it is surely no fault of the method itself that it cannot be of service. One can never dispense with \textls{knowledge of the subject} when applying the method of least squares. It will therefore always depend on \textls{knowledge of the subject} to what extent, in \textls{linear measurements}, the mean error to be expected is to be taken as equal or unequal for shorter and longer distances, and, in the latter case, how it is to be taken to depend on the magnitude. Consider, for example, short distances. If, say, they are measured with a measuring rod 3 metres long, then for a distance of \textls{very few} metres the error will depend entirely or almost entirely on the graduations. But if the rod must be turned end for end many hundreds of times, a quite different source of error comes into play.

\begin{center}
. . . . . . . . . . . .
\end{center}
%
\clearpage
\pdfbookmark[1]{VI. A formula for fitting mortality tables}{en05-div-162-0}\SourceLeaf{162}
\begin{center}
[VI.]

{\large [A FITTING FORMULA FOR\\ MORTALITY TABLES.]}
\end{center}

The direct result of the observations on tontines is as follows.

$a$ is the number alive at the beginning of year $3^{\text{ten}}$, and $\dfrac{a}{x}$ the number alive at the beginning of year $n^{\text{ten}}$.

\begin{center}
\begin{tabular}{cc|cc}
$n$ & $\log x$ & $n$ & $\log x$ \\
3 & 0 & 52 & 0,24220 \\
7 & 0,03547 & 57 & 0,28735 \\
12 & 0,06075 & 62 & 0,34577 \\
17 & 0,07687 & 67 & 0,42323 \\
22 & 0,09718 & 72 & 0,54021 \\
27 & 0,11871 & 77 & 0,72623 \\
32 & 0,14038 & 82 & 1,02073 \\
37 & 0,16404 & 87 & 1,43402 \\
42 & 0,18579 & 92 & 2,09812 \\
47 & 0,21004 & 97 & 3,17730 \\
\end{tabular}
\end{center}

A satisfactory representation of $\log x$ is given by the formula
\[
\log x = A+Bb^n-Cc^n,
\]
%
\SourceLeaf{163}where
\[
\begin{array}{rl}
A &= 0{,}48213\\
\log B &= 6{,}66231 - 10\\
\log C &= 9{,}67925 - 10\\
\log b &= 0{,}03909.7 \\
\log c &= -0{,}00422.25
\end{array}
\]

The value of $A$ follows from
\[
\begin{array}{r@{\quad}l|r@{\quad}l}
n=3 & 0{,}46347 & n=52 & 0{,}48081\\
7 & 0{,}48097 & 57 & 0{,}48409\\
12 & 0{,}48459 & 62 & 0{,}48527\\
17 & 0{,}47976 & 67 & 0{,}48097\\
22 & 0{,}47966 & 72 & 0{,}47736\\
27 & 0{,}48097 & 77 & 0{,}48150\\
32 & 0{,}48224 & 82 & 0{,}49766\\
37 & 0{,}48463 & 87 & 0{,}48097\\
42 & 0{,}48325 & 92 & 0{,}47698\\
47 & 0{,}48097 & 97 & 0{,}51417
\end{array}
\]

\Needspace{7\baselineskip}
\begin{center}
REMARKS.
\end{center}

Problems [I.] and [II.] and the first note under [V.], pp.\,149/150, are taken from one and the same handbook. Item [VI.] is on a leaf at the end of a book in \textsc{Gauss}'s library, Essai sur les probabilités de la durée de la vie humaine. Par M. \textsc{Deparcieux}. Paris, 1746.

\hfill \textsc{Börsch}, \textsc{Krüger}.

\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_english_06}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_english_07}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_english_08}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_english_09}
\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\HistoricalNote}[3]{\begingroup\GaussNewcommand{\thefootnote}{#1}\footnotemark\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\GaussNewcommand{\EqualsOverGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\kern1pt\hbox{$>$}}}}
\providecommand{\CyrillicFont}{\fontencoding{OT2}\fontfamily{wncyr}\selectfont}
\GaussNewcommand{\gausscyr}[1]{{\CyrillicFont #1}}
\GaussNewcommand{\TripleParallel}{\mathrel{\rotatebox{-12}{$\vert$}\mkern-2mu\rotatebox{-12}{$\vert$}\mkern-2mu\rotatebox{-12}{$\vert$}}}
\GaussNewcommand{\FourRingCross}{\mathord{\tikz[baseline=-.12em,x=1em,y=1em,line width=.035em]{\draw (-.30,0)--(.30,0) (0,-.30)--(0,.30);\draw (-.40,0) circle (.10);\draw (.40,0) circle (.10);\draw (0,-.40) circle (.10);\draw (0,.40) circle (.10);}}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Theory of curved surfaces}{en10-div-370-0}\hypertarget{en10-div-370-0}{}\zlabel{en10-div-370-0}\SourceLeaf{370}%
\begin{center}
\vspace*{2in}
{\Large THEORY OF CURVED SURFACES.\par}
\vspace{1cm}
SUPPLEMENTS TO VOLUME IV.
\end{center}
\clearpage
%
\pdfbookmark[1]{Rules for finding centers of osculating circles}{en10-div-372-0}\SourceLeaf{372}%
\begin{center}
{\large POSTHUMOUS PAPERS AND CORRESPONDENCE.\par}
\bigskip
MOST GENERAL RULES FOR FINDING\\
CENTERS OF OSCULATING CIRCLES\\
AT ANY GIVEN POINT OF A GIVEN CURVE.
\end{center}

Let the position of any point in a given plane be determined by two variables $x,y$ (whether distances from given points or lines, or angles, etc.). Let
\[
P=0,\qquad P^{\prime}=0
\]
be the equations of two curves, with $P,P^{\prime}$ denoting arbitrary functions of $x,y$. Further, let
\[
\begin{aligned}
dP&=p\,dx+q\,dy,&dP^{\prime}&=p^{\prime}\,dx+q^{\prime}\,dy,\\
d^2P&=r\,dx^2+2s\,dx\,dy+t\,dy^2,&d^2P^{\prime}&=r^{\prime}\,dx^2+2s^{\prime}\,dx\,dy+t^{\prime}\,dy^2.
\end{aligned}
\]
Then the curves have the point determined by
\[
x=\xi,\qquad y=\eta
\]
in common if, for these values,
\[
P=P^{\prime};
\]
and at that point they have the same tangent if, in addition,
\[
pq^{\prime}=p^{\prime}q;
\]
%
\SourceLeaf{373}%
and finally they also have the same osculating circle if, in addition,
\[
\frac{rqq-2spq+tpp}{r^{\prime}q^{\prime}q^{\prime}-2s^{\prime}p^{\prime}q^{\prime}+t^{\prime}p^{\prime}p^{\prime}}=\frac{p^3}{p^{\prime3}}=\frac{q^3}{q^{\prime3}}.
\]
This makes it easy to determine the osculating circle if one of the curves is assumed to be a circle.

Thus if $x,y$ are orthogonal coordinates, the center of the osculating circle is determined by the equations
\[
\begin{aligned}
x&=\xi+\frac{p(pp+qq)}{rqq-2spq+tpp}\\[5pt]
y&=\eta-\frac{q(pp+qq)}{rqq-2spq+tpp}.
\end{aligned}
\]
\needspace{7\baselineskip}
\begin{center}REMARK.\end{center}

The foregoing note is on the cover of \textit{Elementorum analyseos infinitorum Joanni Andreae Segneri Pars I.} Halle 1761 and most probably dates from the end of the eighteenth century.\par\nobreak\hfill\textsc{Stäckel.}\par
%
\clearpage
\pdfbookmark[1]{The surface of the ellipsoid}{en10-div-374-0}\SourceLeaf{374}%
\begin{center}{\large [THE SURFACE OF THE ELLIPSOID.]\par}\end{center}
\begin{center}[1.]\end{center}

If each point of a surface is represented by the point on a sphere of radius 1 whose radius vector is parallel to the normal at the first point, and if an element $d\sigma$ of the sphere’s surface corresponds to an element $ds$ of the surface, then
\[
\frac{d\sigma}{ds}=\frac{\dfrac{ddz}{dx^2}\dfrac{ddz}{dy^2}-\left(\dfrac{ddz}{dx\,dy}\right)^2}{\left(1+\left(\dfrac{dz}{dx}\right)^2+\left(\dfrac{dz}{dy}\right)^2\right)^2}=\frac1{rr^{\prime}},
\]
where $r$ and $r^{\prime}$ are the two extreme radii of curvature.
\begin{center}[2.]\end{center}

If $d\sigma$ denotes the region on the celestial sphere that corresponds to the element $ds$ of the surface of the ellipsoid
\[
\left[\frac{xx}{aa}+\frac{yy}{bb}+\frac{zz}{cc}=1\right]
\]
then
\[
ds=aabbcc\left(\frac{xx}{a^4}+\frac{yy}{b^4}+\frac{zz}{c^4}\right)^2d\sigma.
\]
If $\xi,\eta,\zeta$ are the coordinates of the point on the celestial sphere, then
%
\SourceLeaf{375}%
\[
\begin{gathered}
\xi=\frac{rx}{aa},\qquad\eta=\frac{ry}{bb},\qquad\zeta=\frac{rz}{cc},\\[4pt]
rr=aa\xi\xi+bb\eta\eta+cc\zeta\zeta,
\end{gathered}
\]
hence
\[
ds=\frac{aabbcc\,d\sigma}{{(aa\xi\xi+bb\eta\eta+cc\zeta\zeta}^{2}}.
\]
\needspace{14\baselineskip}

To determine the entire surface area of the spheroid, one must set
\[
d\sigma=\cos\varphi\,.\,d\varphi\,.\,d\lambda
\]
and carry out the double integration from $\lambda=0$ to $\lambda=360^{0}$ and from $\varphi=-90^{0}$ to $\varphi=+90^{0}$. The first integration is straightforward, and on setting $\sin\varphi=x$ one obtains the entire surface area
\[
=\int\frac{\pi aabbcc\,.(aa+bb-(aa+bb-2cc)xx)\,dx}{(aa-(aa-cc)xx)^{\frac32}\,.(bb-(bb-cc)xx)^{\frac32}}
\]
with the integral taken from $x=-1$ to $x=+1$.

This integral is readily transformed into the following expression (in general)
\[
\begin{aligned}
&\pi aabbcc\,\frac{\left(\dfrac1{aa}+\dfrac1{bb}-\dfrac1{cc}\right)x+\left(\dfrac{(aa-cc)(bb-cc)}{aabbcc}\right)x^3}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\\[7pt]
&\quad+\pi aabbcc\int\frac{\dfrac1{cc}-\dfrac{(aa-cc)(bb-cc)}{aabbcc}xx}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\,dx,
\end{aligned}
\]
giving the following value from $x=-1$ to $x=+1$
\[
2\pi cc+2\pi\int\frac{aabb-(aa-cc)(bb-cc)xx}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\,dx,
\]
with the integral taken from $x=0$ to $x=1$.
%
\SourceLeaf{376}%
\needspace{10\baselineskip}
\begin{center}REMARKS.\end{center}

\textsc{Gauss} wrote the preceding note on the inserted leaf of a bound collection containing some of his papers from the years 1799 to 1813.

The integration with respect to $\lambda$ is based on the familiar formula
\[
\int_0^\pi\frac{d\psi}{(u+v\cos\psi)^2}=\frac{\pi u}{(u+v)^{\frac32}(u-v)^{\frac32}};
\]
where one is to set
\[
\begin{aligned}
\psi&=2\lambda\\
u&=\tfrac12(a^2+b^2)\cos\varphi^2+c^2\sin\varphi^2\\
v&=\tfrac12(a^2+b^2)\cos\varphi^2
\end{aligned}
\]
in accordance with the substitution
\[
\xi=\cos\varphi\cos\lambda,\qquad\eta=\cos\varphi\sin\lambda,\qquad\zeta=\sin\varphi
\]
for the coordinates.\par\nobreak\hfill\textsc{Stäckel.}\par
%
\clearpage
\pdfbookmark[1]{Conformal mapping. Measure of curvature}{en10-div-377-0}\SourceLeaf{377}%
\begin{center}\large [CONFORMAL MAPPING. MEASURE OF CURVATURE.]\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 5 July 1816.\end{center}

\mbox{. . . . . . .} I have not yet seen the announcement of your society’s prize question. I also discussed with \textsc{Lindenau} a prize question that is to be set in the new journal with a prize of 100 ducats. An interesting problem had occurred to me, namely
\begin{quote}
\noindent “\textbf{in general}, to project (map) a given surface onto another\\
“(given) surface so that the image is similar to the original\\
“in its smallest parts.”
\end{quote}

A special case occurs when the first surface is a sphere and the second is a plane. Here the stereographic and Mercator projections are particular solutions. What is wanted, however, is the \textls[120]{general} solution that includes all the particular ones, for every kind of surface.

\textsc{Monge} and \textsc{Ponsot} are said to have already worked on this in the Journal philomathique (as \textsc{Burckhardt} wrote to \textsc{Lindenau}). Since I do not know exactly where, I have not yet been able to look it up and therefore do not know whether those gentlemen’s solutions fully agree with my idea and exhaust the subject. If they do not, this would seem to me a suitable prize question for a society on some occasion. At the society here, my turn to set a question comes only once every 12 years. \mbox{. . . . . . .}
%
\SourceLeaf{378}%
\needspace{8\baselineskip}
\begin{center}[2.]\end{center}

The general solution to the problem of mapping a curved surface onto a plane with similarity in the smallest parts appears to be as follows.

Let $V=0$ be the equation of the curved surface and let
\[
dV=p\,dx+q\,dy+r\,dz.
\]
Integrate the equation
\[
q\,dx-p\,dy+\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0,
\]
by combining it with $V=0$. Let the integral be
\[
W=\mathrm{Const.}
\]
\Needspace{9\baselineskip}
Similarly, take the integral of
\[
q\,dx-p\,dy-\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0:
\]
to be
\[
W^{\prime}=\mathrm{Const.}
\]
The complete solution is then
\[
\begin{aligned}
\xi+\BareRoot{-1}\,.\,\eta&=f(W)\\
\xi-\BareRoot{-1}\,.\,\eta&=f^{\prime}(W),
\end{aligned}
\]
where $f,f^{\prime}$ denote arbitrary functions. Or rather, let the integration of
\[
q\,dx-p\,dy+\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0
\]
give
\[
T+U\BareRoot{-1}=\mathrm{Const.},
\]
Then
\[
\xi\pm\BareRoot{-1}\,.\,\eta=\mathrm{funct.}\,(T\pm U\BareRoot{-1}).
\]

If the integral of
\[
dx^2+dy^2+dz^2=0
\]
in combination with $V=0$ is
\[
T+U\BareRoot{-1}=\mathrm{Const.},
\]
then the result above holds.
%
\SourceLeaf{379}%
\needspace{12\baselineskip}
\begin{center}[3.]\end{center}

The most general solution to the problem of determining all the shapes that a given curved surface can assume rests on the following. Let $P$ be the point on the celestial sphere corresponding to the normal to the surface of the superficies in one shape, and $Q$ the point corresponding to the same point of the surface in another shape. Likewise, the points $P^{\prime},P^{\prime\prime},P^{\prime\prime\prime}$ etc. for one shape correspond to the points $Q^{\prime},Q^{\prime\prime},Q^{\prime\prime\prime}$ [etc.] for the other. The solution then consists in requiring that every closed figure $PP^{\prime}P^{\prime\prime}P^{\prime\prime\prime}\, .\, .\, .$ on the sphere have the same area as the corresponding figure $QQ^{\prime}Q^{\prime\prime}Q^{\prime\prime\prime}\, .\, .\, .$.

\textls[120]{Later note.} This beautiful theorem is entirely correct, but it is insufficient for the solution.

\needspace{8\baselineskip}
\begin{center}REMARKS.\end{center}

Notes [2] and [3] are found in the notebook “Den astronomischen Wissenschaften gewidmet,” which \textsc{Gauss} began in November 1801. They presumably date from about the same time as the letter from \textsc{Gauss} to \textsc{Schumacher} printed under [1].
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\pdfbookmark[1]{Area-preserving mapping of a plane onto another plane}{en10-div-380-0}\SourceLeaf{380}%
\begin{center}\large\bfseries [AREA-PRESERVING MAP FROM ONE PLANE\\ TO ANOTHER.]\end{center}

Problem. Map the points in a plane to a second plane so that each infinitesimal figure in the first plane corresponds to one of equal area in the other.

Let the coordinates in one plane be $x$ and $y$,\\
\hspace*{1.6em}and the corresponding coordinates in the other be $\xi$ and $\eta$.

\noindent Then the \textls[120]{general} solution is as follows.

Let $u$ be an arbitrary function of $x$ and $\xi$. Set
\[
y=\frac{\partial u}{\partial x},\qquad \eta=-\frac{\partial u}{\partial\xi}.
\]

\indent This solution is entirely correct and general and can easily be visualized geometrically.

$u$ in fact denotes the area shown here:
\begin{center}
\resizebox{7.2cm}{!}{%
\GaussFigure{e10-001}{
}%
}
\end{center}

For a spherical surface, one need only use polar coordinates $(\theta,r)$ and substitute $\theta,\ \cos r$ for $x,y$. This makes it easy to map one spherical surface onto another or onto the plane, etc.

\needspace{6\baselineskip}
\begin{center}REMARK.\end{center}

The foregoing note appears in a notebook and may be dated to the period from 1820 to 1822.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\pdfbookmark[1]{State of my investigation on the transformation of surfaces}{en10-div-381-0}\SourceLeaf{381}%
\begin{center}\large\bfseries STATE OF MY INVESTIGATION\\ INTO THE TRANSFORMATION OF SURFACES.\end{center}
\begin{center}Dec. 13. 1822.\end{center}
\begin{center}[1.]\end{center}

[Let
\begin{description}
\item[$x,y,z$] be the rectangular coordinates of a point on the surface,
\item[$A,B,C$] be the cosines of the angles that the normal to the surface at this point makes with the coordinate axes. Then we have:]
\end{description}
\begin{equation}\tag*{[1]} A\,dx+B\,dy+C\,dz=0\end{equation}
\begin{equation}\tag*{[2]} AA+BB+CC=1.\end{equation}

[Let the coordinates $x,y,z$ be expressed in terms of two independent variables $t,u$. Set:]
\begin{equation}\tag*{[3]}
\left\{\begin{array}{lll}
A^{\prime}=\dfrac{\partial A}{\partial t},&B^{\prime}=\dfrac{\partial B}{\partial t},&C^{\prime}=\dfrac{\partial C}{\partial t},\\[6pt]
A^{\prime\prime}=\dfrac{\partial A}{\partial u},&B^{\prime\prime}=\dfrac{\partial B}{\partial u},&C^{\prime\prime}=\dfrac{\partial C}{\partial u};
\end{array}\right.
\end{equation}
\begin{equation}\tag*{[4]}
\left\{\begin{array}{lll}
a=\dfrac{\partial x}{\partial t},&b=\dfrac{\partial y}{\partial t},&c=\dfrac{\partial z}{\partial t},\\[6pt]
\alpha=\dfrac{\partial x}{\partial u},&\beta=\dfrac{\partial y}{\partial u},&\gamma=\dfrac{\partial z}{\partial u};
\end{array}\right.
\end{equation}
%
\SourceLeaf{382}%
\begin{equation}\tag*{[5]}
\left\{\begin{array}{lll}
a^{\prime}=\dfrac{\partial\partial x}{\partial t^2},&b^{\prime}=\dfrac{\partial\partial y}{\partial t^2},&c^{\prime}=\dfrac{\partial\partial z}{\partial t^2},\\[6pt]
a^{\prime\prime}=\dfrac{\partial\partial x}{\partial t\partial u},&b^{\prime\prime}=\dfrac{\partial\partial y}{\partial t\partial u},&c^{\prime\prime}=\dfrac{\partial\partial z}{\partial t\partial u};\\[6pt]
[\alpha^{\prime}=\dfrac{\partial\partial x}{\partial u\partial t},&\beta^{\prime}=\dfrac{\partial\partial y}{\partial u\partial t},&\gamma^{\prime}=\dfrac{\partial\partial z}{\partial u\partial t},\\[6pt]
\alpha^{\prime\prime}=\dfrac{\partial\partial x}{\partial u^2},&\beta^{\prime\prime}=\dfrac{\partial\partial y}{\partial u^2},&\gamma^{\prime\prime}=\dfrac{\partial\partial z}{\partial u^2}.
\end{array}\right.
\end{equation}
\indent Then it follows from the relations:]
\begin{equation}\tag*{[6]}
\left\{\begin{aligned}aA+bB+cC&=0\\ \alpha A+\beta B+\gamma C&=0,\end{aligned}\right.
\end{equation}
[that]
\begin{equation}\tag*{[7]}
\left\{\begin{array}{ll}
\alpha=cB-bC&[a=\beta C-\gamma B]\\
\beta=aC-cA&[b=\gamma A-\alpha C]\\
\gamma=bA-aB&[c=\alpha B-\beta B]
\end{array}\right.
\end{equation}
[holds, provided one chooses the variables $t$ and $u$ so that]
\begin{equation}\tag*{[8]}aa+bb+cc=\alpha\alpha+\beta\beta+\gamma\gamma=mm\end{equation}
\begin{equation}\tag*{[9]}[a\alpha+b\beta+c\gamma=0\end{equation}
result.

By equations 7 we obtain:]
\begin{equation}\tag*{[10]}
\left\{\begin{aligned}
a^{\prime\prime}&=cB^{\prime}-bC^{\prime}+Bc^{\prime}-Cb^{\prime}\\
b^{\prime\prime}&=aC^{\prime}-cA^{\prime}+Ca^{\prime}-Ac^{\prime}\\
c^{\prime\prime}&=bA^{\prime}-aB^{\prime}+Ab^{\prime}-Ba^{\prime}
\end{aligned}\right.
\end{equation}
[and conversely, by equations 2 and 6, we have:]
\begin{equation}\tag*{[11]}
\left\{\begin{aligned}
a^{\prime}&=A(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Bc^{\prime\prime}+Cb^{\prime\prime}\\
b^{\prime}&=B(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Ca^{\prime\prime}+Ac^{\prime\prime}\\
c^{\prime}&=C(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Ab^{\prime\prime}+Ba^{\prime\prime}.
\end{aligned}\right.
\end{equation}
\indent Moreover, we obtain from this
\[
Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime}=-\alpha A^{\prime}-\beta B^{\prime}-\gamma C^{\prime},
\]
%
\SourceLeaf{383}%
\noindent and differentiation of
\[
aA+bB+cC=0
\]
gives
\[
Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime}=-aA^{\prime\prime}-bB^{\prime\prime}-cC^{\prime\prime},
\]
hence
\[
aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime}=\alpha A^{\prime}+\beta B^{\prime}+\gamma C^{\prime}
\]
or
\[
0=a(A^{\prime\prime}+BC^{\prime}-CB^{\prime})+b(B^{\prime\prime}+CA^{\prime}-AC^{\prime})+c(C^{\prime\prime}+AB^{\prime}-BA^{\prime}),
\]
which, combined with
\[
0=aA+bB+cC
\]
readily gives the following:
\begin{equation}\tag*{[12]}
\left\{\begin{aligned}
na&=A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime}\\
nb&=B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime}\\
nc&=C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime},
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[13]}
\left\{\begin{aligned}
n\alpha&=A^{\prime\prime}+BC^{\prime}-CB^{\prime}\\
n\beta&=B^{\prime\prime}+CA^{\prime}-AC^{\prime}\\
n\gamma&=C^{\prime\prime}+AB^{\prime}-BA^{\prime},
\end{aligned}\right.
\end{equation}
where
{\small
\begin{equation}\tag*{[14]}
\begin{aligned}
mmnn={}&A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}\\
&+2A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+2B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+2C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime}).
\end{aligned}
\end{equation}
}
\indent Moreover, differentiating $a\alpha+b\beta+c\gamma=0$ gives:
\[
a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0
\]
or
\[
aa^{\prime\prime}+bb^{\prime\prime}+cc^{\prime\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0
\]
or
\[
mm^{\prime\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0.
\]
This, combined with
\[
\begin{aligned}
aa^{\prime}+bb^{\prime}+cc^{\prime}&=mm^{\prime}\\
Aa^{\prime}+Bb^{\prime}+Cc^{\prime}&=-aA^{\prime}-bB^{\prime}-cC^{\prime}
\end{aligned}
\]
%
\SourceLeaf{384}%
\noindent gives, on multiplying respectively by
\[
\alpha,\qquad a,\qquad mmA
\]
and adding:
\begin{equation}\tag*{[15]}
\left\{\begin{aligned}
a^{\prime}&=\frac{am^{\prime}-\alpha m^{\prime\prime}}{m}-A(aA^{\prime}+bB^{\prime}+cC^{\prime})\\
b^{\prime}&=\frac{bm^{\prime}-\beta m^{\prime\prime}}{m}-B(aA^{\prime}+bB^{\prime}+cC^{\prime})\\
c^{\prime}&=\frac{cm^{\prime}-\gamma m^{\prime\prime}}{m}-C(aA^{\prime}+bB^{\prime}+cC^{\prime}).
\end{aligned}\right.
\end{equation}
[Indeed, from 6 and 8 we obtain:
\[
\begin{aligned}
mmA&=b\gamma-c\beta\\
mmB&=c\alpha-a\gamma\\
mmC&=a\beta-b\alpha,
\end{aligned}
\]
and we also have the identities:
\[
\begin{aligned}
m^4&=(b\gamma-c\beta)^2+mm(\alpha\alpha+aa)\\
0&=(b\gamma-c\beta)(c\alpha-a\gamma)+mm(\alpha\beta+ab)\\
0&=(b\gamma-c\beta)(a\beta-b\alpha)+mm(\alpha\gamma+ac).
\end{aligned}
\]
\indent By using equations 15, we further obtain from equations 10:]
\begin{equation}\tag*{[16]}
\left\{\begin{aligned}
a^{\prime\prime}&=\frac{\alpha m^{\prime}+am^{\prime\prime}}{m}+cB^{\prime}-bC^{\prime}\\
b^{\prime\prime}&=\frac{\beta m^{\prime}+bm^{\prime\prime}}{m}+aC^{\prime}-cA^{\prime}\\
c^{\prime\prime}&=\frac{\gamma m^{\prime}+cm^{\prime\prime}}{m}+bA^{\prime}-aB^{\prime},
\end{aligned}\right.
\end{equation}
[and from these equations it follows:]
\begin{equation}\tag*{[17]}
a^{\prime\prime}A^{\prime}+b^{\prime\prime}B^{\prime}+c^{\prime\prime}C^{\prime}=-\frac{\theta m^{\prime}}{m}+\frac{m^{\prime\prime}}{m}(aA^{\prime}+bB^{\prime}+cC^{\prime}),
\end{equation}
[where $\theta$ has
\[
-(\alpha A^{\prime}+\beta B^{\prime}+\gamma C^{\prime})=-(aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime})
\]
as its value. In the same way, equations 15 give:]
\begin{equation}\tag*{[18]}
a^{\prime}A^{\prime\prime}+b^{\prime}B^{\prime\prime}+c^{\prime}C^{\prime\prime}=-\frac{\theta m^{\prime}}{m}-\frac{m^{\prime\prime}}{m}(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime}).
\end{equation}
%
\SourceLeaf{385}%
[Further, equations 16 give:]
\begin{equation}\tag*{[19]}
\left\{\begin{aligned}
Bc^{\prime\prime}-Cb^{\prime\prime}&=\frac{-am^{\prime}+\alpha m^{\prime\prime}}{m}\\
Ca^{\prime\prime}-Ac^{\prime\prime}&=\frac{-bm^{\prime}+\beta m^{\prime\prime}}{m}\\
Ab^{\prime\prime}-Ba^{\prime\prime}&=\frac{-cm^{\prime}+\gamma m^{\prime\prime}}{m}.
\end{aligned}\right.
\end{equation}
[Interchanging $t$ and $u$ in 15 gives:
\[
\left\{\begin{aligned}
\alpha^{\prime\prime}&=\frac{\alpha m^{\prime\prime}-am^{\prime}}{m}-A(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
\beta^{\prime\prime}&=\frac{\beta m^{\prime\prime}-bm^{\prime}}{m}-B(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
\gamma^{\prime\prime}&=\frac{\gamma m^{\prime\prime}-cm^{\prime}}{m}-C(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})
\end{aligned}\right.
\]
from which we readily derive the relations:]
\begin{equation}\tag*{[20]}
\left\{\begin{aligned}
a^{\prime}+\alpha^{\prime\prime}&=-Ammn\\
b^{\prime}+\beta^{\prime\prime}&=-Bmmn\\
c^{\prime}+\gamma^{\prime\prime}&=-Cmmn.
\end{aligned}\right.
\end{equation}
[If we now substitute, in equations 15 and 16, the values for $a,b,c$; $\alpha,\beta,\gamma$ from equations 12 and 13, we find:]
\begin{equation}\tag*{[21]}
\left\{\begin{aligned}
na^{\prime}&=\left(\frac{m^{\prime}}m-AA^{\prime}\right)(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})-AB^{\prime}(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})\\
&\quad-AC^{\prime}(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})-\frac{m^{\prime\prime}}m(A^{\prime\prime}+BC^{\prime}-CB^{\prime}),\\[4pt]
nb^{\prime}&=\left(\frac{m^{\prime}}m-BB^{\prime}\right)(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})-BC^{\prime}(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})\\
&\quad-BA^{\prime}(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})-\frac{m^{\prime\prime}}m(B^{\prime\prime}+CA^{\prime}-AC^{\prime}),\\[4pt]
nc^{\prime}&=\left(\frac{m^{\prime}}m-CC^{\prime}\right)(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})-CA^{\prime}(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})\\
&\quad-CB^{\prime}(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})-\frac{m^{\prime\prime}}m(C^{\prime\prime}+AB^{\prime}-BA^{\prime})
\end{aligned}\right.
\end{equation}
[and]
\begin{equation}\tag*{[22]}
\left\{\begin{aligned}
na^{\prime\prime}&=\frac{m^{\prime}}m(A^{\prime\prime}+BC^{\prime}-CB^{\prime})+\frac{m^{\prime\prime}}m(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})\\
&\quad-A(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})\\[4pt]
nb^{\prime\prime}&=\frac{m^{\prime}}m(B^{\prime\prime}+CA^{\prime}-AC^{\prime})+\frac{m^{\prime\prime}}m(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})\\
&\quad-B(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})\\[4pt]
nc^{\prime\prime}&=\frac{m^{\prime}}m(C^{\prime\prime}+AB^{\prime}-BA^{\prime})+\frac{m^{\prime\prime}}m(C^{\prime}+BA^{\prime\prime}-AC^{\prime\prime})\\
&\quad-C(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime}),
\end{aligned}\right.
\end{equation}
%
\SourceLeaf{386}%
\noindent [so that the second derivatives of the coordinates $x,y,z$ with respect to $t$ and $u$ are now expressed solely in terms of $m,A,B,C$ and their derivatives with respect to $t$ and $u$.]
\Needspace{16\baselineskip}\begin{center}[2.]\end{center}
\noindent\hspace*{1.2em} The formula
\[
\frac{\partial a^{\prime}}{\partial u}=\frac{\partial a^{\prime\prime}}{\partial t}
\]
gives us the following equation:
\[
\begin{aligned}
&a\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)+\frac{m^{\prime\prime}}m\left(a^{\prime}+\frac{\partial\partial x}{\partial u^2}\right)\\
&\quad+A^{\prime\prime}(aA^{\prime}+bB^{\prime}+cC^{\prime})+A(a^{\prime\prime}A^{\prime}+b^{\prime\prime}B^{\prime}+c^{\prime\prime}C^{\prime})+c^{\prime}B^{\prime}-b^{\prime}C^{\prime}\\
&\quad+A\left(a\frac{\partial\partial A}{\partial t\partial u}+b\frac{\partial\partial B}{\partial t\partial u}+c\frac{\partial\partial C}{\partial t\partial u}\right)\\
&\quad+c\frac{\partial\partial B}{\partial t^2}-b\frac{\partial\partial C}{\partial t^2}=0.
\end{aligned}
\]
And likewise [we obtain from the formulas
\[
\begin{aligned}
\frac{\partial b^{\prime}}{\partial u}&=\frac{\partial b^{\prime\prime}}{\partial t}\\
\frac{\partial c^{\prime}}{\partial u}&=\frac{\partial c^{\prime\prime}}{\partial t}]
\end{aligned}
\]
two other quite similar [equations]. Multiplying them respectively by $\alpha,\beta,\gamma$ and adding, we obtain
\[
\begin{aligned}
&mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)\\
&\quad+(aA^{\prime}+bB^{\prime}+cC^{\prime})(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})+\Sigma\alpha(c^{\prime}B^{\prime}-b^{\prime}C^{\prime})\\
&\quad+\Sigma\alpha\left(c\frac{\partial\partial B}{\partial t^2}-b\frac{\partial\partial C}{\partial t^2}\right)=0.
\end{aligned}
\]
\par\indent The last two terms are
\[
=\frac{\partial\Sigma\alpha(cB^{\prime}-bC^{\prime})}{\partial t}-\Sigma a^{\prime\prime}(cB^{\prime}-bC^{\prime}).
\]
But now we have [by 12]:
\begin{equation}\tag*{[23]}
\left\{\begin{aligned}
cB^{\prime}-bC^{\prime}&=A\theta\\
aC^{\prime}-cA^{\prime}&=B\theta\\
bA^{\prime}-aB^{\prime}&=C\theta,
\end{aligned}\right.
\end{equation}
[and here, again by 12, we may set:]
%
\SourceLeaf{387}%
\[
\theta=-\frac{A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime}}{n},
\]
hence [we have]
\[
\Sigma\alpha(cB^{\prime}-bC^{\prime})=0,
\]
and consequently its differential is also $=0$. Furthermore,
\[
\begin{aligned}
\Sigma a^{\prime\prime}(cB^{\prime}-bC^{\prime})&=\theta(Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime})\\
&=-\theta(aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime})\\
&=+\theta\theta.
\end{aligned}
\]
\par\indent We therefore have
\[
\begin{aligned}
mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)
&=-(aA^{\prime}+bB^{\prime}+cC^{\prime})(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
&\quad+\frac{(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})^2}{nn}.
\end{aligned}
\]
\par\indent If we now put
\[
A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})=\Delta,
\]
then
\[
\begin{aligned}
&mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)\\
&\quad=-\frac{\begin{gathered}(A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+\Delta)(A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}+\Delta)\\[-2pt]{}-(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})^2\end{gathered}}{nn},
\end{aligned}
\]
[or]
\begin{equation}\tag*{[24]}
\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}=-\Delta.
\end{equation}
We note also that
\begin{equation}\tag*{$(\FourRingCross)$}
\left\{\begin{aligned}
B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime}&=A\Delta\\
C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime}&=B\Delta\\
A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime}&=C\Delta.
\end{aligned}\right.
\end{equation}
\par\indent We have also found that the equations expressing the conditions
\[
\frac{\partial a^{\prime}}{\partial u}=\frac{\partial\alpha^{\prime}}{\partial t},\quad\text{etc.}
\]
contain nothing beyond this result [namely equation 24].

[Equation 24 has the following geometrical meaning. If the surface element
\[
mm\,dt\,du
\]
%
\SourceLeaf{388}%
\noindent is mapped by parallel normals onto the sphere of radius 1 and a surface element of magnitude
\[
A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})\,dt\,du=\Delta\,dt\,du,
\]
corresponds to it there, then the measure of curvature of the surface at the point $t,u$ is
\[
K=\frac{\Delta}{mm}.
\]
Equation 24 then gives
\begin{equation}\tag*{[25]}
K=-\frac1{mm}\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right),
\end{equation}
$K$ can therefore be expressed solely in terms of $m$ and its derivatives, or \textls[120]{the measure of curvature has the same value under every transformation of the surface that leaves its line element}
\[
\BareRoot{\{mm(dt^2+du^2)\}}
\]
\textls[120]{unchanged.}]
\Needspace{10\baselineskip}\begin{center}[3.]\end{center}
\noindent\hspace*{1.2em} Differentiating $na$ and $n\alpha$ gives
\[
\begin{aligned}
na^{\prime\prime}+an^{\prime\prime}&=\frac{\partial\partial A}{\partial t\partial u}+C\frac{\partial\partial B}{\partial u^2}-B\frac{\partial\partial C}{\partial u^2}=A^{(3)}+CB^{(4)}-BC^{(4)}\\
na^{\prime\prime}+\alpha n^{\prime}&=\frac{\partial\partial A}{\partial t\partial u}+B\frac{\partial\partial C}{\partial t^2}-C\frac{\partial\partial B}{\partial t^2}=A^{(3)}+BC^{(2)}-CB^{(2)}.
\end{aligned}
\]
[Hence we have]
\[
an^{\prime\prime}-\alpha n^{\prime}=C(B^{(2)}+B^{(4)})-B(C^{(2)}+C^{(4)}),
\]
[and likewise:
\[
\begin{aligned}
bn^{\prime\prime}-\beta n^{\prime}&=A(C^{(2)}+C^{(4)})-C(A^{(2)}+A^{(4)})\\
cn^{\prime\prime}-\gamma n^{\prime}&=B(A^{(2)}+A^{(4)})-A(B^{(2)}+B^{(4)}).]
\end{aligned}
\]
From this [by 7, 8 and 9 we obtain]
\[
\begin{aligned}
mmn^{\prime\prime}&=\alpha(A^{(2)}+A^{(4)})+\beta(B^{(2)}+B^{(4)})+\gamma(C^{(2)}+C^{(4)})\\
mmn^{\prime}&=a(A^{(2)}+A^{(4)})+b(B^{(2)}+B^{(4)})+c(C^{(2)}+C^{(4)}).
\end{aligned}
\]
Furthermore, we have
\[
mmn^{\prime}+mnm^{\prime}=aA^{(2)}+bB^{(2)}+cC^{(2)}+\alpha A^{(3)}+\beta B^{(3)}+\gamma C^{(3)}.
\]
%
\SourceLeaf{389}%
[For if we differentiate both sides of the identity
\[
\begin{aligned}
mmnn&=A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}\\
&\quad+2A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+2B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+2C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})
\end{aligned}
\]
with respect to $t$ and collect terms on the right according to $A^{(2)},B^{(2)},C^{(2)}$ and $A^{(3)},B^{(3)},C^{(3)}$, then by equations 12 and 13 the coefficients are respectively $2na,2nb,2nc$ and $2n\alpha,2n\beta,2n\gamma$. Correspondingly, differentiating with respect to $u$ gives:]
\[
mmn^{\prime\prime}+mnm^{\prime\prime}=aA^{(3)}+bB^{(3)}+cC^{(3)}+\alpha A^{(4)}+\beta B^{(4)}+\gamma C^{(4)},
\]
hence [we have]
\begin{equation}\tag*{$(\odot)$}
\left\{\begin{aligned}
mnm^{\prime}&=\alpha A^{(3)}+\beta B^{(3)}+\gamma C^{(3)}-aA^{(4)}-bB^{(4)}-cC^{(4)}\\
mnm^{\prime\prime}&=-\alpha A^{(2)}-\beta B^{(2)}-\gamma C^{(2)}+aA^{(3)}+bB^{(3)}+cC^{(3)}.
\end{aligned}\right.
\end{equation}
\par\indent It is also worth noting [that differentiating 12 and 13 and using equations $\FourRingCross$ gives:]
\[
\begin{aligned}
na^{\prime}+an^{\prime}&=A^{(2)}-A\Delta+CB^{(3)}-BC^{(3)}\\
n\alpha^{\prime\prime}+\alpha n^{\prime\prime}&=A^{(4)}-A\Delta+BC^{(3)}-CB^{(3)},
\end{aligned}
\]
hence
\[
n^{\prime}a+n^{\prime\prime}\alpha+n(\alpha^{\prime\prime}+a^{\prime})=A^{(2)}+A^{(4)}-2A\Delta,
\]
or
\[
\begin{aligned}
A^{(2)}+A^{(4)}&=n^{\prime}a+n^{\prime\prime}\alpha+(2\Delta-mmnn)A\\
B^{(2)}+B^{(4)}&=n^{\prime}b+n^{\prime\prime}\beta+(2\Delta-mmnn)B\\
C^{(2)}+C^{(4)}&=n^{\prime}c+n^{\prime\prime}\gamma+(2\Delta-mmnn)C.
\end{aligned}
\]
\Needspace{10\baselineskip}\begin{center}[4.]\end{center}
\noindent\hspace*{1.2em} For the surface developable [onto the plane], other considerations show that if $Q,Q^{\prime}$ denote arbitrary functions of $q$ and solving [the] equation
\[
qt+Qu=1
\]
%
\SourceLeaf{390}%
\noindent gives
\[
Q^{\prime}=F(t,u)=P,
\]
then $A,B$ and $C$ must be functions of $P$.

[From the equation $qt+Qu=1$, differentiation with respect to $t$ and $u$ gives
\[
\begin{aligned}
q+\left(t+\frac{dQ}{dq}u\right)q^{\prime}&=0\\
Q+\left(t+\frac{dQ}{dq}u\right)q^{\prime\prime}&=0\\
\left(2+\frac{ddQ}{dq^2}q^{\prime}u\right)q^{\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(2)}&=0\\
\frac{dQ}{dq}q^{\prime}+q^{\prime\prime}+\frac{ddQ}{dq^2}u q^{\prime}q^{\prime\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(3)}&=0\\
\left(2\frac{dQ}{dq}+\frac{ddQ}{dq^2}q^{\prime\prime}u\right)q^{\prime\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(4)}&=0
\end{aligned}
\]
from which the identities follow
\[
q^{\prime\prime}q^{\prime\prime}q^{(2)}-2q^{\prime\prime}q^{\prime}q^{(3)}+q^{\prime}q^{\prime}q^{(4)}=0
\]
and
\[
P^{\prime\prime}P^{\prime\prime}P^{(2)}-2P^{\prime\prime}P^{\prime}P^{(3)}+P^{\prime}P^{\prime}P^{(4)}=0.]
\]
\par\indent This gives
\[
A^{\prime\prime}A^{\prime\prime}A^{(2)}-2A^{\prime}A^{\prime\prime}A^{(3)}+A^{\prime}A^{\prime}A^{(4)}=0;
\]
but we do not yet see how this equation could be derived from $m=1$ using only the preceding results.
\Needspace{10\baselineskip}\begin{center}[5.]\end{center}
\noindent\hspace*{1.2em} 15 Dec. This is now settled, although nothing is gained thereby for the case in which $m$ is nonconstant.

For [when $m=1$],
\[
\BareRoot{\{(A^{\prime}dt+A^{\prime\prime}du)^2+(B^{\prime}dt+B^{\prime\prime}du)^2+(C^{\prime}dt+C^{\prime\prime}du)^2\}}
\]
becomes a binomial of the form $p^{\prime}dt+p^{\prime\prime}du$ and an exact differential, which we set $=dq$. This seems to follow most simply from $\Delta=0$ and $\FourRingCross$.
%
\par\SourceLeaf{391}%
Let the second derivatives of $q$ be $p^{(2)},p^{(3)},p^{(4)}$. On this assumption, $A,B,C$ are functions of $q$, so we put
\[
\frac{dA}{dq}=\mathfrak{A}^{\prime},\qquad\frac{d\mathfrak{A}^{\prime}}{dq}=\mathfrak{A}^{\prime\prime},\qquad\frac{dB}{dq}=\mathfrak{B}^{\prime},\quad\text{etc.}
\]
and have
\[
\begin{gathered}
A^{\prime}=p^{\prime}\mathfrak{A}^{\prime},\qquad A^{\prime\prime}=p^{\prime\prime}\mathfrak{A}^{\prime},\qquad B^{\prime}=p^{\prime}\mathfrak{B}^{\prime},\quad\text{etc.}\\
\begin{aligned}
A^{(2)}&=p^{\prime}p^{\prime}\mathfrak{A}^{\prime\prime}+p^{(2)}\mathfrak{A}^{\prime}\\
A^{(3)}&=p^{\prime}p^{\prime\prime}\mathfrak{A}^{\prime\prime}+p^{(3)}\mathfrak{A}^{\prime}\\
A^{(4)}&=p^{\prime\prime}p^{\prime\prime}\mathfrak{A}^{\prime\prime}+p^{(4)}\mathfrak{A}^{\prime}.
\end{aligned}
\end{gathered}
\]
[Equations 12 and 13 thus become the following]
\[
\begin{aligned}
na&=p^{\prime}\mathfrak{A}^{\prime}+p^{\prime\prime}(C\mathfrak{B}^{\prime}-B\mathfrak{C}^{\prime})\\
nb&=p^{\prime}\mathfrak{B}^{\prime}+p^{\prime\prime}(A\mathfrak{C}^{\prime}-C\mathfrak{A}^{\prime})\\
nc&=p^{\prime}\mathfrak{C}^{\prime}+p^{\prime\prime}(B\mathfrak{A}^{\prime}-A\mathfrak{B}^{\prime})\\[4pt]
n\alpha&=p^{\prime\prime}\mathfrak{A}^{\prime}-p^{\prime}(C\mathfrak{B}^{\prime}-B\mathfrak{C}^{\prime})\\
n\beta&=p^{\prime\prime}\mathfrak{B}^{\prime}-p^{\prime}(A\mathfrak{C}^{\prime}-C\mathfrak{A}^{\prime})\\
n\gamma&=p^{\prime\prime}\mathfrak{C}^{\prime}-p^{\prime}(B\mathfrak{A}^{\prime}-A\mathfrak{B}^{\prime}).
\end{aligned}
\]
[These relations also give, since $m=1$:]
\[
nn=p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime}.
\]
\par\indent The two formulas $\odot$ above now give [since $m^{\prime}=m^{\prime\prime}=0$]:
\[
\begin{aligned}
0&=p^{\prime\prime}p^{(3)}-p^{\prime}p^{(4)}+p^{\prime\prime}(p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime})\Sigma A(\mathfrak{B}^{\prime}\mathfrak{C}^{\prime\prime}-\mathfrak{C}^{\prime}\mathfrak{B}^{\prime\prime})\\
0&=p^{\prime\prime}p^{(2)}-p^{\prime}p^{(3)}+p^{\prime}(p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime})\Sigma A(\mathfrak{B}^{\prime}\mathfrak{C}^{\prime\prime}-\mathfrak{C}^{\prime}\mathfrak{B}^{\prime\prime})
\end{aligned}
\]
and from this
\[
p^{\prime\prime}p^{\prime\prime}p^{(2)}-2p^{\prime\prime}p^{\prime}p^{(3)}+p^{\prime}p^{\prime}p^{(4)}=0
\]
and from this also
\[
A^{\prime\prime}A^{\prime\prime}A^{(2)}-2A^{\prime\prime}A^{\prime}A^{(3)}+A^{\prime}A^{\prime}A^{(4)}=0
\]
etc.
%
\SourceLeaf{392}%
\Needspace{9\baselineskip}
\begin{center}\bfseries Remarks.\end{center}
\noindent\hspace*{1.2em} On 11 December 1822, in answer to a prize question posed by the Royal Society of Sciences in Copenhagen, \textsc{Gauss} had sent his paper \textit{Allgemeine Auflösung der Aufgabe: die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird} (vol. IV, pp. 189 to 216) to \textsc{Schumacher}. The preceding notes from 13 to 15 December 1822, written on a single leaf, show that he had quite deliberately sent it out with \textsc{Newton}'s proud motto »Ab his via sternitur ad maiora«. For the representation of the square of the line element of an arbitrary surface in the form
\[
mm(dt^2+du^2)
\]
had opened the way to solving the problem of expressing the measure of curvature, whose invariance under bending he had already recognized early on (cf. p. 372), in terms of the coefficients of the line element, here $mm$, and their derivatives. The foundation for the \textit{Disquisitiones generales circa superficies curvas} was thereby laid.

A note in a notebook concerns the same subject and presumably dates from about the same time as the entry already printed on p. 373.

{\itshape »The following very elegant general theorem probably holds:

If $n=e^\nu$, then
\[
\begin{aligned}
\frac{\partial\partial\nu}{\partial x^2}+\frac{\partial\partial\nu}{\partial y^2}
&=\frac{n\left(\frac{\partial\partial n}{\partial x^2}+\frac{\partial\partial n}{\partial y^2}\right)-\left\{\left(\frac{\partial n}{\partial x}\right)^2+\left(\frac{\partial n}{\partial y}\right)^2\right\}}{nn}\\
&=\frac1{rr^{\prime}nn}=\frac{d\Sigma}{dS.nn}=\frac{d\Sigma}{ds},
\end{aligned}
\]
if the two extreme radii of curvature, perpendicular to one another, are what $r$ and $r^{\prime}$

\noindent [denote and] if
\begin{center}
\begin{tabular}{ccccc}
$d\Sigma$&area&on&the&celestial sphere\\
$dS$&,,&,,&,,&curved surface\\
$ds$&,,&\multicolumn{3}{l}{in the plane}
\end{tabular}
\end{center}
[and $ds=nn\,dS$ holds.]«\par}
\begin{flushright}\textsc{Stäckel.}\end{flushright}
%
\clearpage
\pdfbookmark[1]{Lateral curvature}{en10-div-393-0}\SourceLeaf{393}%
\begin{center}\bfseries [LATERAL CURVATURE.]\end{center}
\begin{center}\bfseries [1.]\end{center}
\noindent\hspace*{1.2em}The parameters [of a point $x,y,z$] on the surface [are] $t,\theta$ [and the differentials of the coordinates $x,y,z$]:
\begin{equation}\tag*{[1]}
\left\{\begin{aligned}
dx&=a\,dt+\alpha\,d\theta\\
dy&=b\,dt+\beta\,d\theta\\
dz&=c\,dt+\gamma\,d\theta
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[2]}
dx^2+dy^2+dz^2=P\,dt^2+2Q\,dt\,d\theta+R\,d\theta^2.
\end{equation}
[If, further, we denote by] $X,Y,Z$ [the] direction cosines of the normal, then]
\begin{equation}\tag*{[3]}
\left\{\begin{aligned}
\sigma X&=b\gamma-c\beta\\
\sigma Y&=c\alpha-a\gamma\\
\sigma Z&=a\beta-b\alpha.
\end{aligned}\right.
\end{equation}

[Now consider a curve on the surface.] Let [then] $t$ and $\theta$ be functions of $u$. [The direction cosines
\[
\begin{array}{cl}
\xi,\ \eta,\ \zeta&\text{of the tangent}\\
\xi^{\prime},\ \eta^{\prime},\ \zeta^{\prime}&\text{of the principal normal}\\
\xi^{\prime\prime},\ \eta^{\prime\prime},\ \zeta^{\prime\prime}&\text{of the binormal}
\end{array}
\]
then satisfy the following equations. First, we have:]
%
\SourceLeaf{394}%
\begin{equation}\tag*{[4]}
\left\{\begin{aligned}
\frac{dx}{du}&=s\xi\\
\frac{dy}{du}&=s\eta\\
\frac{dz}{du}&=s\zeta;
\end{aligned}\right.
\end{equation}
[here $s$ is determined by the formula:
\begin{equation}\tag*{[5]}
ss=P\left(\frac{dt}{du}\right)^2+2Q\frac{dt}{du}\frac{d\theta}{du}+R\left(\frac{d\theta}{du}\right)^2.
\end{equation}
Second, we have:]
\begin{equation}\tag*{[6]}
\left\{\begin{aligned}
\frac{d\xi}{du}&=\tau\xi^{\prime}\\
\frac{d\eta}{du}&=\tau\eta^{\prime}\\
\frac{d\zeta}{du}&=\tau\zeta^{\prime};
\end{aligned}\right.
\end{equation}
[here $\tau$ is determined by the formula:
\begin{equation}\tag*{[7]}
\tau\tau=\left(\frac{d\xi}{du}\right)^2+\left(\frac{d\eta}{du}\right)^2+\left(\frac{d\zeta}{du}\right)^2.
\end{equation}
Third, we have:]
\begin{equation}\tag*{[8]}
\left\{\begin{aligned}
\eta\zeta^{\prime}-\zeta\eta^{\prime}&=\xi^{\prime\prime}\\
\zeta\xi^{\prime}-\xi\zeta^{\prime}&=\eta^{\prime\prime}\\
\xi\eta^{\prime}-\eta\xi^{\prime}&=\zeta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
\par Then:
\begin{equation}\tag*{[9]}
\left\{\begin{aligned}
X\xi+Y\eta+Z\zeta&=0\\
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}&=-\cos\psi\\
X\xi^{\prime\prime}+Y\eta^{\prime\prime}+Z\zeta^{\prime\prime}&=+\sin\psi.
\end{aligned}\right.
\end{equation}

[With this notation we have]
\begin{center}
}

\end{center}
%
\Needspace{10\baselineskip}
\SourceLeaf{395}%

\begin{center}\bfseries [2.]\end{center}
\noindent\hspace*{1.2em}[If we set
\begin{equation}\tag*{[10]}
\left\{\begin{aligned}
\frac{dt}{du}&=t^{\prime},&\frac{d\theta}{du}&=\theta^{\prime},\\
\frac{ddt}{du^2}&=t^{\prime\prime},&\frac{dd\theta}{du^2}&=\theta^{\prime\prime},
\end{aligned}\right.\qquad \frac{ds}{du}=s^{\prime},
\end{equation}
\begin{equation}\tag*{[11]}
\left\{\begin{aligned}
da&=x^{(2)}dt+x^{(3)}d\theta,&d\alpha&=x^{(3)}dt+x^{(4)}d\theta,\\
db&=y^{(2)}dt+y^{(3)}d\theta,&d\beta&=y^{(3)}dt+y^{(4)}d\theta,\\
dc&=z^{(2)}dt+z^{(3)}d\theta,&d\gamma&=z^{(3)}dt+z^{(4)}d\theta,
\end{aligned}\right.
\end{equation}
we obtain:]
\[
\begin{aligned}
s\xi&=at^{\prime}+\alpha\theta^{\prime}\\
s\eta&=bt^{\prime}+\beta\theta^{\prime}\\
s\zeta&=ct^{\prime}+\gamma\theta^{\prime},
\end{aligned}
\]
[and from this, by differentiation with respect to $u$, we obtain:]
\begin{equation}\tag*{[12]}
\left\{\begin{aligned}
s^{\prime}\xi+\xi^{\prime}s\tau&=a^{\prime}t^{\prime}+\alpha^{\prime}\theta^{\prime}+at^{\prime\prime}+\alpha\theta^{\prime\prime}\\
s^{\prime}\eta+\eta^{\prime}s\tau&=b^{\prime}t^{\prime}+\beta^{\prime}\theta^{\prime}+bt^{\prime\prime}+\beta\theta^{\prime\prime}\\
s^{\prime}\zeta+\zeta^{\prime}s\tau&=c^{\prime}t^{\prime}+\gamma^{\prime}\theta^{\prime}+ct^{\prime\prime}+\gamma\theta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
[If these equations are multiplied in order by $X,Y,Z$ and added, the identities
\[
\begin{aligned}
aX+bY+cZ&=0\\
\alpha X+\beta Y+\gamma Z&=0,
\end{aligned}
\]
which follow from equation 3, give:]
\begin{equation}\tag*{[13]}
\left\{\begin{aligned}
-\tau s\cos\psi&=t^{\prime}t^{\prime}(Xx^{(2)}+Yy^{(2)}+Zz^{(2)})\\
&\quad+2t^{\prime}\theta^{\prime}(Xx^{(3)}+Yy^{(3)}+Zz^{(3)})\\
&\quad+\theta^{\prime}\theta^{\prime}(Xx^{(4)}+Yy^{(4)}+Zz^{(4)}),
\end{aligned}\right.
\end{equation}
[and this equation determines the normal curvature.]
%
\Needspace{8\baselineskip}
\SourceLeaf{396}%

\begin{center}\bfseries [3.]\end{center}
\noindent\hspace*{1.2em}For the measure of the lateral curvature of the line on which $\theta$ is constant, [we reason as follows.

In this case let $t=u$, so that
\[
t^{\prime}=1,\qquad \theta^{\prime}=0.
\]
We then obtain in succession:]
\begin{equation}\tag*{[$5^{\prime}$]}
aa+bb+cc=ss,\qquad ss^{\prime}=aa^{\prime}+bb^{\prime}+cc^{\prime}
\end{equation}
\begin{equation}\tag*{[$4^{\prime}$]}
\left\{\begin{aligned}s\xi&=a\\s\eta&=b\\s\zeta&=c\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[$12^{\prime}$]}
\left\{\begin{aligned}
\tau s\xi^{\prime}+\xi s^{\prime}&=a^{\prime}\\
\tau s\eta^{\prime}+\eta s^{\prime}&=b^{\prime}\\
\tau s\zeta^{\prime}+\zeta s^{\prime}&=c^{\prime}
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[$8^{\prime}$]}
\left\{\begin{aligned}
\eta c^{\prime}-\zeta b^{\prime}&=\tau s\xi^{\prime\prime}\\
\zeta a^{\prime}-\xi c^{\prime}&=\tau s\eta^{\prime\prime}\\
\xi b^{\prime}-\eta a^{\prime}&=\tau s\zeta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
[If the last three equations are multiplied in order by $\sigma sX,\ \sigma sY,\ \sigma sZ$ and added, we obtain by 9:
\[
\begin{aligned}
\sigma\tau ss\sin\psi=\sigma s\{&a^{\prime}(Y\zeta-Z\eta)+b^{\prime}(Z\xi-X\zeta)\\
&+c^{\prime}(X\eta-Y\xi)\}.
\end{aligned}
\]
But we have:
\[
\sigma s(Y\zeta-Z\eta)=(c\alpha-a\gamma)c-(a\beta-b\alpha)b,
\]
hence]
\[
\sigma s(Y\zeta-Z\eta)=(aa+bb+cc)\alpha-a(a\alpha+b\beta+c\gamma)
\]
[or
\[
=P\alpha-Qa.
\]
It follows that:]
\[
\sigma s^3.\frac{\tau}{s}\sin\psi=P(\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime})-Q(aa^{\prime}+bb^{\prime}+cc^{\prime}).
\]
%
\SourceLeaf{397}%
\noindent [Previously we set:]
\[
\begin{aligned}
aa+bb+cc&=P\\
a\alpha+b\beta+c\gamma&=Q\\
\alpha\alpha+\beta\beta+\gamma\gamma&=R,
\end{aligned}
\]
[hence:]
\[
\frac{\partial Q}{\partial t}=a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma+\tfrac12\frac{\partial P}{\partial\theta}.
\]

[If we now set once and for all
\[
\begin{aligned}
\frac{\partial P}{\partial t}&=P^{\prime},&\frac{\partial P}{\partial\theta}&=P^{\prime\prime},\\
\frac{\partial Q}{\partial t}&=Q^{\prime},&\frac{\partial Q}{\partial\theta}&=Q^{\prime\prime},\\
\frac{\partial R}{\partial t}&=R^{\prime},&\frac{\partial R}{\partial\theta}&=R^{\prime\prime},
\end{aligned}
\]
we obtain:
\[
\sigma s^3.\frac{\tau}{s}\sin\psi=P(Q^{\prime}-\tfrac12P^{\prime\prime})-\tfrac12QP^{\prime}.
\]
Now
\[
\frac{\tau}{s}\sin\psi.s\,du=\tau\sin\psi\,du
\]
is the differential of the lateral curvature, so it follows that]
\[
(P(Q^{\prime}-\tfrac12P^{\prime\prime})-\tfrac12QP^{\prime})dt
\]
equals $\sigma ss$ times the differential of the lateral curvature[. But we had]
\[
\begin{aligned}
\sigma\sigma&=PR-QQ\\
ss&=P;
\end{aligned}
\]
[so that we finally obtain the formula:]
\begin{equation}\tag*{[14]}
\text{Diff. of lat. curv.}=\frac{(PQ^{\prime}-\tfrac12PP^{\prime\prime}-\tfrac12QP^{\prime})dt}{\BareRoot{(PR-QQ)}.P}.
\end{equation}
\Needspace{7\baselineskip}
\begin{center}\bfseries [4.]\end{center}
\noindent\hspace*{1.2em}In general, [the] differential of the lateral curvature is
\[
\begin{aligned}
df&=\tau\,du.\sin\psi\\
&=\tau\,du\{\xi^{\prime}(Y\zeta-Z\eta)+\eta^{\prime}(Z\xi-X\zeta)+\zeta^{\prime}(X\eta-Y\xi)\},
\end{aligned}
\]
%
\SourceLeaf{398}%
\noindent [hence, by 12:]
\[
\begin{aligned}
s\frac{df}{du}={}&t^{\prime}\{a^{\prime}(Y\zeta-Z\eta)+b^{\prime}(Z\xi-X\zeta)+c^{\prime}(X\eta-Y\xi)\}\\
&+\theta^{\prime}\{\alpha^{\prime}(Y\zeta-Z\eta)+\beta^{\prime}(Z\xi-X\zeta)+\gamma^{\prime}(X\eta-Y\xi)\}\\
&+t^{\prime\prime}\{a(Y\zeta-Z\eta)+b(Z\xi-X\zeta)+c(X\eta-Y\xi)\}\\
&+\theta^{\prime\prime}\{\alpha(Y\eta-Z\eta)+\beta(Z\xi-X\zeta)+\gamma(X\eta-Y\xi)\}.
\end{aligned}
\]
[If we set]
\[
\frac{\partial\partial x}{\partial t^2}=a^{(2)},\quad
\frac{\partial\partial x}{\partial t\,\partial\theta}=a^{(3)},\quad
\left[\frac{\partial\partial x}{\partial\theta^2}=a^{(4)},\right]
\]
[then]
\[
\begin{aligned}
a^{\prime}&=a^{(2)}t^{\prime}+a^{(3)}\theta^{\prime}\\
\alpha^{\prime}&=a^{(3)}t^{\prime}+a^{(4)}\theta^{\prime}\\
&\text{etc.}
\end{aligned}
\]
[and by the identity $\frac{\partial a}{\partial\theta}=\frac{\partial\alpha}{\partial t}$:]
\begin{equation}\tag*{[15]}
\left\{\begin{aligned}
aa^{\prime}&=\tfrac12\frac{\partial(aa)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(aa)}{\partial\theta}.\theta^{\prime}\\
a\alpha^{\prime}&=\tfrac12\frac{\partial(aa)}{\partial\theta}.t^{\prime}+\frac{\partial(a\alpha)}{\partial\theta}.\theta^{\prime}-\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.\theta^{\prime}\\
\alpha a^{\prime}&=-\tfrac12\frac{\partial(aa)}{\partial\theta}.t^{\prime}+\frac{\partial(a\alpha)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.\theta^{\prime}\\
\alpha\alpha^{\prime}&=\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(\alpha\alpha)}{\partial\theta}.\theta^{\prime}.
\end{aligned}\right.
\end{equation}
[Further, we had]
\[
\begin{aligned}s\xi&=at^{\prime}+\alpha\theta^{\prime}\\s\eta&=bt^{\prime}+\beta\theta^{\prime}\\s\zeta&=ct^{\prime}+\gamma\theta^{\prime}\end{aligned}
\]
[and]
\[
\begin{aligned}
\sigma X&=b\gamma-c\beta\\
\sigma Y&=c\alpha-a\gamma\\
\sigma Z&=a\beta-b\alpha.
\end{aligned}
\]
[Hence:]
\[
\begin{aligned}
s\sigma(Y\zeta-Z\eta)&=t^{\prime}(\alpha P-aQ)+\theta^{\prime}(\alpha Q-aR)\\
s\sigma(Z\xi-X\zeta)&=t^{\prime}(\beta P-bQ)+\theta^{\prime}(\beta Q-bR)\\
s\sigma(X\eta-Y\xi)&=t^{\prime}(\gamma P-cQ)+\theta^{\prime}(\gamma Q-cR)
\end{aligned}
\]
%
\SourceLeaf{399}%
\noindent [or, equivalently,
\[
\begin{aligned}
s\sigma(Y\zeta-Z\eta)&=\alpha(t^{\prime}P+\theta^{\prime}Q)-a(t^{\prime}Q+\theta^{\prime}R)\\
s\sigma(Z\xi-X\zeta)&=\beta(t^{\prime}P+\theta^{\prime}Q)-b(t^{\prime}Q+\theta^{\prime}R)\\
s\sigma(X\eta-Y\xi)&=\gamma(t^{\prime}P+\theta^{\prime}Q)-c(t^{\prime}Q+\theta^{\prime}R).
\end{aligned}
\]
Substituting these values of $Y\zeta-Z\eta,\ Z\xi-X\zeta,\ X\eta-Y\xi$ in the expression for $s\frac{df}{du}$, we obtain using 15:]
\[
\begin{aligned}
ss\sigma\frac{df}{du}={}&-(t^{\prime\prime}\theta^{\prime}-\theta^{\prime\prime}t^{\prime})(PR-QQ)\\
&+(Pt^{\prime}+Q\theta^{\prime})\{(-\tfrac12P^{\prime\prime}t^{\prime}+Q^{\prime}t^{\prime}+\tfrac12R^{\prime}\theta^{\prime})t^{\prime}\\
&\hspace{5em}+(\tfrac12R^{\prime}t^{\prime}+\tfrac12R^{\prime\prime}\theta^{\prime})\theta^{\prime}\}\\
&-(Qt^{\prime}+R\theta^{\prime})\{(\tfrac12P^{\prime}t^{\prime}+\tfrac12P^{\prime\prime}\theta^{\prime})t^{\prime}\\
&\hspace{5em}+(\tfrac12P^{\prime\prime}t^{\prime}+Q^{\prime\prime}\theta^{\prime}-\tfrac12R^{\prime}\theta^{\prime})\theta^{\prime}\}.
\end{aligned}
\]
[Thus we finally obtain the equation for $\frac{df}{du}$]
\begin{equation}\tag*{[16]}
\left\{\begin{aligned}
&(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.\frac{df}{du}\\
&\quad=(t^{\prime}\theta^{\prime\prime}-\theta^{\prime}t^{\prime\prime})(PR-QQ)\\
&\qquad+\tfrac12(Pt^{\prime}+Q\theta^{\prime})(-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime})\\
&\qquad-\tfrac12(Qt^{\prime}+R\theta^{\prime})(P^{\prime}t^{\prime}t^{\prime}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}),
\end{aligned}\right.
\end{equation}
[which contains, apart from $t^{\prime}=\frac{dt}{du}$, $t^{\prime\prime}=\frac{ddt}{du^2}$, $\theta^{\prime}=\frac{d\theta}{du}$, $\theta^{\prime\prime}=\frac{dd\theta}{du^2}$, only the coefficients $P,Q,R$ of $ss$ and their first derivatives with respect to $t$ and $\theta$.]
\Needspace{9\baselineskip}
\begin{center}\bfseries [5.]\end{center}
\noindent\hspace*{1.2em}To simplify the expression $\left[\text{for }\frac{df}{du}\right]$, introduce [the angle $\chi$ that the tangent to the curve makes with the tangent to the line $\theta=\text{const.}$ at the point of the surface under consideration. Then:]
\begin{equation}\tag*{[17]}
\left\{\begin{aligned}
\operatorname{tang}\chi&=\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{Pt^{\prime}+Q\theta^{\prime}}\\
\cos\chi&=\frac{Pt^{\prime}+Q\theta^{\prime}}{\BareRoot{P}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}\\
\sin\chi&=\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{\BareRoot{P}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}.
\end{aligned}\right.
\end{equation}
[Furthermore, let $\omega$ be the angle between the lines $t=\text{const.}$ and $\theta=\text{const.}$,
%
\SourceLeaf{400}%
\noindent so that]
\begin{equation}\tag*{[18]}
\left\{\begin{aligned}
Q&=\BareRoot{PR}.\cos\omega\\
\BareRoot{(PR-QQ)}&=\BareRoot{PR}.\sin\omega\\
\operatorname{tg}\omega.d\omega&=\tfrac12\frac{dP}{P}-\frac{dQ}{Q}+\tfrac12\frac{dR}{R},
\end{aligned}\right.
\end{equation}
[and if we set]
\[
h=\BareRoot{(PR-QQ)}
\]
[then:]
\begin{equation}\tag*{[$18^{\prime}$]}
2d\omega.h=Q\left(\frac{dP}{P}-2\frac{dQ}{Q}+\frac{dR}{R}\right).
\end{equation}
[Finally, since the angle between the tangent to the curve and the line $t=\text{const.}$ is $\omega-\chi$, we have:]
\begin{equation}\tag*{[19]}
\left\{\begin{aligned}
\sin(\omega-\chi)&=\frac{t^{\prime}\BareRoot{(PR-QQ)}}{\BareRoot{R}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}\\
\cos(\omega-\chi)&=\frac{Qt^{\prime}+R\theta^{\prime}}{\BareRoot{R}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}.
\end{aligned}\right.
\end{equation}
[From the equation
\[
\frac{\sin\chi}{\sin(\omega-\chi)}=\frac{\theta^{\prime}}{t^{\prime}}.\frac{\BareRoot{R}}{\BareRoot{P}}
\]
we obtain by logarithmic differentiation with respect to $u$:]
\[
\begin{aligned}
\frac{\theta^{\prime\prime}}{\theta^{\prime}}-\frac{t^{\prime\prime}}{t^{\prime}}={}&\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&-\cot(\omega-\chi)\left(\frac{d\omega}{du}-\frac{d\chi}{du}\right)+\cot\chi.\frac{d\chi}{du}
\end{aligned}
\]
[or]
\begin{equation}\tag*{[20]}
\begin{aligned}
\frac{\theta^{\prime\prime}}{\theta^{\prime}}-\frac{t^{\prime\prime}}{t^{\prime}}={}&\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&-\cot(\omega-\chi).\frac{d\omega}{du}+\frac{ss}{t^{\prime}\theta^{\prime}\BareRoot{(PR-QQ)}}.\frac{d\chi}{du}.
\end{aligned}
\end{equation}
[We now obtain with the help of 17, 19 and 20]
\[
\begin{aligned}
hss\frac{df}{du}={}&\tfrac12hht^{\prime}\theta^{\prime}\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)+hss\frac{d\chi}{du}\\
&+\tfrac12\cot\chi.\theta^{\prime}h\{-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime}\}\\
&-\tfrac12\cot(\omega-\chi).t^{\prime}h\{2\theta^{\prime}\frac{d\omega}{du}h+P^{\prime}t^{\prime}t^{\prime}\\
&\hspace{8em}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}\};
\end{aligned}
\]
[hence:
\begin{equation}\tag*{[21]}
\left\{\begin{aligned}
\frac{df}{du}={}&\frac{d\chi}{du}+\tfrac12\frac{ht^{\prime}\theta^{\prime}}{ss}\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&+\tfrac12\cot\chi.\frac{\theta^{\prime}}{ss}\{-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime}\}\\
&-\tfrac12\cot(\omega-\chi).\frac{t^{\prime}}{ss}\{2\theta^{\prime}\frac{d\omega}{du}h+P^{\prime}t^{\prime}t^{\prime}\\
&\hspace{8em}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}\}.]
\end{aligned}\right.
\end{equation}
%
\SourceLeaf{401}%
\Needspace{10\baselineskip}
\begin{center}\bfseries [6.]\end{center}
\noindent\hspace*{1.2em}If $df$ is the differential of lateral curvature corresponding to the differential $du$, then in the notation of the derivation we have:
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.df\\
&\quad=2(PR-QQ)(t^{\prime}d\theta^{\prime}-\theta^{\prime}dt^{\prime})\\
&\qquad+t^{\prime3}(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})du\\
&\qquad+t^{\prime}t^{\prime}\theta^{\prime}(-RP^{\prime}+2QQ^{\prime}+2PR^{\prime}-3QP^{\prime\prime})du\\
&\qquad+t^{\prime}\theta^{\prime}\theta^{\prime}(3QR^{\prime}-2RP^{\prime\prime}-2QQ^{\prime\prime}+PR^{\prime\prime})du\\
&\qquad+\theta^{\prime3}(RR^{\prime}-2RQ^{\prime\prime}+QR^{\prime\prime})du.
\end{aligned}
\]
If we consider only the first term on the right-hand side of the equation, the integral is
\[
f=\operatorname{Arc\,tang}\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{Pt^{\prime}+Q\theta^{\prime}}+\text{const.}=\chi+\text{const.}
\]
From the full differentiation of $\chi$, however, we obtain (since
\[
2\BareRoot{b}(cc+aab).d\chi=2bc.da+ac.db-2ab.dc,
\]
\[
\operatorname{tang}\chi=\frac{a\BareRoot{b}}{c}\quad\text{being set,)}
\]
[the equation:
\[
\begin{aligned}
&2P(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}d\chi\\
&=2(PR-QQ)(Pt^{\prime}+Q\theta^{\prime})d\theta^{\prime}+\theta^{\prime}(Pt^{\prime}+Q\theta^{\prime})d(PR-QQ)\\
&\quad-2\theta^{\prime}(PR-QQ)d(Pt^{\prime}+Q\theta^{\prime})
\end{aligned}
\]
or]
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}d\chi\\
&\quad=2(PR-QQ)(t^{\prime}d\theta^{\prime}-\theta^{\prime}dt^{\prime})\\
&\qquad+((2QQ-PR)t^{\prime}\theta^{\prime}+QR\theta^{\prime}\theta^{\prime}).\frac{dP}{P}\\
&\qquad-2(Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime}).dQ\\
&\qquad+(Pt^{\prime}\theta^{\prime}+Q\theta^{\prime}\theta^{\prime}).dR.
\end{aligned}
\]
%
\SourceLeaf{402}%
\noindent Substituting this, we obtain
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.(df-d\chi)\\
&\quad=t^{\prime3}(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})du\\
&\qquad+t^{\prime}t^{\prime}\theta^{\prime}(PR^{\prime}-3QP^{\prime\prime}-\frac{2QQ}{P}P^{\prime}+4QQ^{\prime})du\\
&\qquad+t^{\prime}\theta^{\prime}\theta^{\prime}(2QR^{\prime}-\frac{2QQ}{P}P^{\prime\prime}-\frac{RQ}{P}P^{\prime}+2RQ^{\prime}-RP^{\prime\prime})du\\
&\qquad+\theta^{\prime3}\left(RR^{\prime}-\frac{QR}{P}P^{\prime\prime}\right)du.
\end{aligned}
\]
[But the right-hand side is identically]
\[
\begin{aligned}
=(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\{&\left(-\frac QP P^{\prime}+2Q^{\prime}-P^{\prime\prime}\right)t^{\prime}du\\
&+\left(R^{\prime}-\frac QP P^{\prime\prime}\right)\theta^{\prime}du\}.
\end{aligned}
\]

We therefore have:
\begin{equation}\tag*{[22]}
\begin{aligned}
&2P\BareRoot{(PR-QQ)}(df-d\chi)\\
&\quad=\{(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})t^{\prime}+(PR^{\prime}-QP^{\prime\prime})\theta^{\prime}\}du\\
&\quad=-QdP+(2PQ^{\prime}t^{\prime}+PR^{\prime}\theta^{\prime})du-PP^{\prime\prime}t^{\prime}du,
\end{aligned}
\end{equation}
[for which we can also write:]
\begin{equation}\tag*{[23]}
\begin{aligned}
&2\BareRoot{(PR-QQ)}(df-d\chi)\\
&\quad=\frac{-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime}}{P}dt-\frac{-RR^{\prime}+2RQ^{\prime\prime}-QR^{\prime\prime}}{R}d\theta\\
&\qquad-Q\left(\frac{P^{\prime\prime}}{P}-2\frac{Q^{\prime}}{Q}+\frac{R^{\prime\prime}}{R}\right)d\theta.
\end{aligned}
\end{equation}
\Needspace{8\baselineskip}
\begin{center}\bfseries Remarks.\end{center}
\noindent\hspace*{1.2em}In \S\ 13 of the \textit{Disquisitiones generales circa superficies curvas}, \textsc{Gauss} holds out the prospect of publishing further investigations on the »absolute« properties of curved surfaces, which, like the measure of curvature and geodesic lines, are invariant under bending of the surfaces. The preceding note is to be understood as preparatory work for this. It most likely dates to the period between 1822 and 1825. It is written on separate slips of paper, evidently in great haste. This probably explains why \textsc{Gauss} sometimes calls the »quantities determining the surface« $t,u$ and sometimes $t,\theta$, whereas $t,\theta$ has been used consistently here. It probably also explains why he later uses the letters $\sigma$ and $\psi$, which occur in equations 3 and 9, for the quantities denoted here by $\tau$ (equation 6) and $\chi$ (equation 17). There are also
%
\SourceLeaf{403}%
numerous slips elsewhere that had to be corrected. In particular, formula 20 lacks the first term $\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)$. Perhaps this is because, as a crossed-out passage shows, \textsc{Gauss} originally chose the variables $t,\theta$ in such a way that
\[
\begin{aligned}
P&=aa+bb+cc=1\\
R&=\alpha\alpha+\beta\beta+\gamma\gamma=1
\end{aligned}
\]
holds, so that the lines $t=\text{const.}$ and $\theta=\text{const.}$ become geodesic lines. In this case equation 21 takes the simple form:
\[
\frac{df}{du}=\frac{d\chi}{du}+\frac{\theta^{\prime}t^{\prime}}{ss}\left\{\cot\chi.Q^{\prime}t^{\prime}-\cot(\omega-\chi)\left(\frac{d\omega}{du}h+Q^{\prime\prime}\theta^{\prime}\right)\right\}.
\]
\begin{flushright}\textsc{Stäckel.}\end{flushright}
%
\clearpage
\pdfbookmark[1]{Generalization of Legendre’s theorem}{en10-div-404-0}\SourceLeaf{404}
\begin{center}\large [GENERALIZATION OF LEGENDRE'S THEOREM.]\end{center}
\begin{center}[I.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 9 October 1825.\end{center}
\indent\mbox{. . . . . . . . . .} In recent days I have begun, with an eye to my future work on Higher Geodesy, to put a (very) small part of the material on curved surfaces into some order in my mind. Yet I am becoming convinced that, given the distinctive character of my whole treatment, I have to \textls{start very far back} for the sake of coherence. I must even set out beforehand my view of the radii of curvature of \textls{plane} curves. This has made me wonder whether it would be wiser first to work out separately a part of this theory that is purely geometrical (in analytical form) and presents new and familiar material together in a new form, perhaps to detach it from the work and include it in our Commentationen as one or two papers. For now, however, I can leave the form of publication open and continue putting it on paper. \mbox{. . .}
%
\par\Needspace{7\baselineskip}\SourceLeaf{405}
\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 30 October 1825.\end{center}
\indent\mbox{. . . . . . . . . .} I must have expressed myself unclearly in my letter about my reservations concerning the arrangement of my projected work on Higher Geodesy. The question troubling me is not whether to include my view of the radii of curvature. It is whether to include the very general investigations that keep growing in my hands, into curved surfaces, the figures formed on them, the nature of shortest and non-shortest lines, and a host of other subjects I cannot list here because their concepts are not yet current and do not even have names --- whether to include all of this, especially since every day I find more subjects to which I must go back. To my knowledge they have not previously been considered from the standpoint needed to connect the whole. One of them (a minor example) was even the theory of radii of curvature in Plano.

I might also have mentioned the theory of the area of figures in general, which I likewise have considered for 30 years and more from a standpoint I had until now thought new. I was partly mistaken about that. Only recently did I become acquainted with a paper by \textsc{Meister} (a very ingenious mind, in my opinion) in the first volume of Novi Commentarii Gotting., where the subject is considered in almost the same way and is developed very beautifully.

Yet this excellent paper is almost entirely unknown to mathematicians. It would not be enough for me to refer to it, since it gives only the first basic concepts. In the analytical treatment of geometrical relations, one has long understood lines of positive and negative value quite well and recognized that a certain sense (sens, direction) is always taken as the basis, explicitly or implicitly. The lines are regarded as increasing in that direction, etc. Yet when surface areas (areas) are expressed by formulas, a %
%
\SourceLeaf{406}%
negative value must naturally have a distinct meaning of its own, and the concept of area must therefore be defined so that this is clear. But one must then go a step further and consider figures whose boundaries intersect themselves once or several times, for example
\begin{center}
\GaussFigure{e10-003}{
}
\quad etc.
\end{center}
\noindent This gives a standpoint from which, for example, the area
\begin{center}\begin{tabular}{ll}
of 1: either &$a-b$ or $b-a$\\
of 2: &$a+2b$\\
of 3: &$a-d$ or $d-a$
\end{tabular}\end{center}
\noindent is as above, etc.

All this gives a fully consistent theory that is indispensable in a general treatment of such subjects. It can also be applied to curved surfaces, though it still requires several modifications or further specifications when the curved surface is closed. You see that even this chapter alone covers a great deal. Yet this and much else must be included in order, for example, to give a satisfactory account of the \textls{broadest generalization} of \textsc{Legendre}'s method (for calculating spherical triangles), in which the sides are taken proportional to the sines of the angles reduced by $\frac13$ of the spherical excess. I have this generalization, and it is needed as part of Higher Geodesy.

Although the mathematical side of a work usually interests me most, I cannot deny that, if I am to take pleasure in so extensive a work, I must in the end see an orderly whole emerge, free from an excessively patchwork appearance. This is the reason for my reservation, which probably cannot be judged thoroughly
%
\SourceLeaf{407}%
until I have gathered all the materials for these subjects. That will take time, partly because there are so many topics and partly because the difficulties keep multiplying and new ones keep appearing. My thinking on the matter will now again be interrupted by some lecturing.
\par\Needspace{8\baselineskip}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 21 November 1825.\end{center}
\indent\mbox{. . . . . . .} For some time I have been working again on part of the general investigations of curved surfaces that are to form the basis of my projected work on Higher Geodesy. It is as rich a subject as it is difficult, and at present it keeps me from getting to any other work. Unfortunately I find that I shall have to go \textls{very far back}, since even the familiar material must be developed in a different form adapted to the new investigations. One must follow the tree down to every one of its root fibres, and some of this costs me weeks of strenuous thought. Much of it even belongs to the Geometria situs, a field still almost untouched. My constant desire to bring my work to such completion, ut nihil amplius desiderari possit, naturally makes it extraordinarily difficult for me, as does the need often to break away from it for unrelated matters. When my head is full of it, you can scarcely imagine how taxing it sometimes is for me in the morning, after a sleepless night, which I unfortunately often have now, to turn with a fresh mind to what I have to present to my students, and afterward immediately to return with renewed energy to my meditations. From time to time, however, I am rewarded by a happy new discovery. For example, I have now brought to an exceedingly elegant form my generalization of \textsc{Legendre}'s theorem, according to which on the sphere the sides are proxime proportional to the sines of the angles
%
\SourceLeaf{408}%
reduced by $\frac13$ of the spherical excess. The generalization applies to curved surfaces of \textls{every} kind (where the distribution must be \textls{unequal}). I have possessed it in substance for many years, but had not yet developed it far enough to communicate it to others. \mbox{. . . . . . .}
\par\Needspace{15\baselineskip}
\begin{center}[II.]\end{center}
\begin{center}[1.]\end{center}
\begin{center}SIMPLEST PROOF OF LEGENDRE'S THEOREM CONCERNING SPHERICAL TRIANGLES.\end{center}
\begin{center}\begin{tabular}{ll}
$3\omega$ & Spherical excess\\
$A+\omega,B+\omega,C+\omega$ & Angles\\
$a,b,c$ & Sides\\
\multicolumn{2}{c}{$A+B+C=180^{0}.$}
\end{tabular}\end{center}
\noindent\hspace*{1.2em}Then one has exactly
\[
\begin{aligned}
\sin\tfrac12 a^2&=\frac{\sin\tfrac32\omega.\sin(A-\tfrac12\omega)}{\sin(B+\omega).\sin(C+\omega)}\\
\cos\tfrac12 a^2&=\frac{\sin(B-\tfrac12\omega).\sin(C-\tfrac12\omega)}{\sin(B+\omega).\sin(C+\omega)}
\end{aligned}
\]
\[
\frac{\sin\frac12 a^6}{\cos\frac12 a^2}=\frac{\sin\frac32\omega^3.\sin(A+\omega)^2.\sin(A-\frac12\omega)^4}{\begin{gathered}\sin(A+\omega)^2.\sin(A-\frac12\omega).\sin(B+\omega)^2\\.\sin(B-\frac12\omega).\sin(C+\omega)^2.\sin(C-\frac12\omega)\end{gathered}}
\]
\[
\frac{\sin\frac12 a^3}{\cos\frac12 a}.\frac{\cos\frac12 b}{\sin\frac12 b^3}=\frac{\sin(A+\omega).\sin(A-\frac12\omega)^2}{\sin(B+\omega).\sin(B-\frac12\omega)^2}
\]
\[
\begin{aligned}
\frac ab=\frac{\sin A}{\sin B}\mkern6mu{}^3\mkern-4mu\BareRoot{\Biggl(}&\frac{a^3\cos\frac12 a}{8\sin\frac12 a^3}.\frac{8\sin\frac12 b^3}{b^3\cos\frac12 b}\\
&.\frac{\sin(A+\omega).\sin(A-\frac12\omega)^2}{\sin A^3}.\frac{\sin B^3}{\sin(B+\omega).\sin(B-\frac12\omega)^2}\Biggr)
\end{aligned}
\]
\noindent or
\[
\log\frac{a\sin B}{b\sin A}=\frac{b^4-a^4}{180}+.\, .\, .+\frac{\omega\omega}{4}\left(\frac{1}{\sin B^2}-\frac{1}{\sin A^2}\right).
\]
\noindent The following also hold with sufficient accuracy
%
\SourceLeaf{409}%
\[
aa=\frac{4\sin\frac32\omega.\sin A^2}{\sin(A+\frac12\omega).\sin(B+\frac12\omega).\sin(C+\frac12\omega)}
\]
\[
\log\frac{a\sin B}{b\sin A}=\frac{(bb-aa)(4aa+4bb-5cc)}{720}
\]
\[
\begin{aligned}
\log\frac{3\omega}{\frac12 ab\sin C}&=\tfrac12\omega\{\operatorname{cotg}A+\operatorname{cotg}B+\operatorname{cotg}C\}\\
&=\tfrac12\omega\frac{1+\cos A\cos B\cos C}{\sin A\sin B\sin C}.
\end{aligned}
\]
\par\Needspace{9\baselineskip}\begin{center}[2.]\end{center}
\noindent\hspace*{1.2em}The general investigation of triangles on curved surfaces has given us the following important result.

Let $\BareRoot{\frac1\alpha}$, $\BareRoot{\frac1\beta}$, $\BareRoot{\frac1\gamma}$ be the radii of the spheres having the same curvature as the curved surface at the points $A,B,C$, respectively. Then
\[
\begin{aligned}
\log\frac{b\sin C}{c\sin B}&=\tfrac1{24}(bb-cc)\alpha+\tfrac1{48}(-aa+3bb-3cc)\beta\\
&\quad+\tfrac1{48}(aa+3bb-3cc)\gamma\\
A+B+C&=180^{0}+\tfrac16(\alpha+\beta+\gamma)bc\sin A,
\end{aligned}
\]
\noindent and if we put
\[
\begin{aligned}
dA&=\frac{bc\sin A}{24}(2\alpha+\beta+\gamma)\\
dB&=\frac{bc\sin A}{24}(\alpha+2\beta+\gamma)\\
dC&=\frac{bc\sin A}{24}(\alpha+\beta+2\gamma)
\end{aligned}
\]
\noindent then
\[
\frac{\sin(A-dA)}a=\frac{\sin(B-dB)}b=\frac{\sin(C-dC)}c.
\]
\indent It is unnecessary to note that here $A,B,C$ denote the angles of the spheroidal triangle itself.

In this way, for example, we find the following angular corrections in our largest triangle, between Hohe\-hagen---Brocken---Inselsberg
\begin{center}\begin{tabular}{lrr}
Inselsberg & $-4\overset{\prime\prime}{,}95247$ & $4\overset{\prime\prime}{,}95119$\\
Hohehagen & $-4{,}95264$ & $4{,}95102$\\
Brocken & $-4{,}95273$ & $4{,}95093$\\
Sum & $-14{,}85784$ & $14{,}85314.$
\end{tabular}\end{center}
%
\par\SourceLeaf{410}\Needspace{10\baselineskip}\begin{center}[3.]\end{center}
\noindent\hspace*{1.2em}The main steps in the proof of the preceding theorems are as follows.

Let $r$ be the length of a shortest line starting from the point $A$ on the curved surface, $\theta$ the angle it makes with a similar fixed line, $\BareRoot{\frac1f}$ the radius of the sphere with the same curvature as the curved surface at the endpoint of $r$, and $\rho d\theta$ the line element between two points corresponding to $r,\theta$ and $r,\theta+d\theta$. Thus both $f$ and $\rho$ are functions of $r$ and $\theta$, and one has
\[
\frac{\partial\partial\rho}{\partial r^2}=-f\rho.
\]
\indent Let $dt$ be an element of a second shortest line and $\zeta$ its angle with the corresponding $r$. Then
\[
dr=dt.\cos\zeta,\quad\rho d\theta=dt.\sin\zeta,\quad d\zeta=-\frac{\partial\rho}{\partial r}.d\theta.
\]
\noindent If we set
\[
f=F+F^{\prime}r+F^{\prime\prime}rr+.\, .\, .,
\]
\noindent then
\[
\begin{aligned}
\rho={}&r+*-\tfrac16Fr^3-\tfrac1{12}F^{\prime}r^4-(\tfrac1{20}F^{\prime\prime}-\tfrac1{120}FF)r^5\\
&-(\tfrac1{30}F^{\prime\prime\prime}-\tfrac1{120}FF^{\prime})r^6+.\, .\, .\\
\rho={}&r+*-\tfrac1{12}(F+f)r^3+*+(\tfrac1{30}F^{\prime\prime}+\tfrac1{120}FF)r^5\\
&+(\tfrac1{20}F^{\prime\prime\prime}+\tfrac1{120}FF^{\prime})r^6+.\, .\, .
\end{aligned}
\]
\[
\begin{aligned}
d\log\sin\zeta&=-\frac{\partial\rho}{\partial r}\frac1\rho dr\\
&=-\frac{dr}r+rdr\Bigl\{\tfrac13F+\tfrac14F^{\prime}r+(\tfrac15F^{\prime\prime}+\tfrac1{45}FF)rr\\
&\qquad+(\tfrac16F^{\prime\prime\prime}+\tfrac1{36}FF^{\prime})r^3+.\, .\, .\Bigr\},
\end{aligned}
\]
\[
\begin{aligned}
d\log(r\sin\zeta)={}&\tfrac1{12}(F+3f)rdr-(\tfrac1{20}F^{\prime\prime}-\tfrac1{45}FF)r^3dr\\
&-(\tfrac1{12}F^{\prime\prime\prime}-\tfrac1{36}FF^{\prime})r^4dr+.\, .\, .
\end{aligned}
\]
\indent We now have [in the geodesic triangle $ABC$] for $\theta=0$
\[
\zeta=180^{0}-B,\quad r=c,\quad f=\beta,\quad F=\alpha,\quad t=0
\]
\noindent [and for] $\theta=A$
\[
\zeta=C,\quad r=b,\quad f=\gamma,\quad t=a.
\]
\begin{center}
\GaussFigure{e10-006}{
}
\end{center}
\noindent\hspace*{1.2em}[Furthermore, one has] in general
%
\SourceLeaf{411}%
\[
rr=cc+tt-2tc\cos B,\quad[rdr=(t-c\cos B)dt]
\]
\noindent [and]
\[
f=\beta+\frac{t(\gamma-\beta)}a;
\]
\noindent [hence integration of the formula for $d\log(r\sin\zeta)$ with respect to $t$ from $0$ to $a$ gives:]
\[
\begin{aligned}
\log\frac{b\sin C}{c\sin B}&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac14(\gamma-\beta)\int\frac{tt-tc\cos B}a\,dt\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac1{24}(\gamma-\beta)(2aa-3ac\cos B)\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac1{48}(\gamma-\beta)(aa+3bb-3cc)\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac1{48}\beta(-aa+3bb-3cc)\\
&\quad+\tfrac1{48}\gamma(aa+3bb-3cc).
\end{aligned}
\]
\begin{flushright}Q. E. D.\end{flushright}
\par\Needspace{9\baselineskip}\begin{center}\textbf{Remarks.}\end{center}
\noindent\hspace*{1.2em}Note [II] occurs in a notebook shortly before an entry printed on p. 444 and dated 1825. Dec. 4. We may therefore suppose that \textsc{Gauss} wrote it down while composing the letters printed under [I], addressed to \textsc{Olbers} and \textsc{Schumacher}. The contents of the first section of note [II] were published by \textsc{Gauss} in 1841 in \textsc{Crelle}'s journal. For completeness, this short paper, which was omitted from Volume IV of the Works, is also printed on pp. 451 to 452 of this volume.

In the \textit{Disquisitiones generales circa superficies curvas} § 28, the angular corrections on p. 402 are given as follows.
\begin{center}\begin{tabular}{lr}
Inselsberg & $4\overset{\prime\prime}{,}95131$\\
Hohehagen & $4{,}95113$\\
Brocken & $4{,}95104$\\
Sum & $14{,}85348$
\end{tabular}\end{center}
\noindent\hspace*{1.2em}The figure on p. 403 was added to the text.
\begin{flushright}Stäckel.\end{flushright}
%
\clearpage
\pdfbookmark[1]{On the transformation of surfaces}{en10-div-412-0}\SourceLeaf{412}
\begin{center}\large ON THE TRANSFORMATION OF SURFACES.\end{center}
\noindent\hspace*{1.2em}The points of a surface given in itself, whose shape remains undetermined, are specified by $r$ and $\theta$. Here $r$ is the distance from a given point, measured along a shortest line, and $\theta$ is the angle that this shortest line makes with another fixed [shortest line] also passing through that point. Then every line for which $\theta$ is constant is cut at a right angle by every other line for which $r$ is constant. If an element of the latter line is put $=md\theta$, then $m$ depends only on the nature of the surface, independently of its shape, and is therefore a given function of $r$ and $\theta$.

Once a definite shape is assigned to the surface, the following holds for a line on which $\theta$ is constant.

Let $x,y,z$ be undetermined coordinates of a point on that line, and further let
\[
\begin{array}{lll}
\displaystyle\frac{\partial x}{\partial r}=\xi,&\displaystyle\frac{\partial y}{\partial r}=\eta,&\displaystyle\frac{\partial z}{\partial r}=\zeta,\\[6pt]
\displaystyle\frac{\partial\xi}{\partial r}=pX,&\displaystyle\frac{\partial\eta}{\partial r}=pY,&\displaystyle\frac{\partial\zeta}{\partial r}=pZ,
\end{array}
\]
\noindent where
\[
p=\BareRoot{\left(\frac{\partial\xi^2}{\partial r^2}+\frac{\partial\eta^2}{\partial r^2}+\frac{\partial\zeta^2}{\partial r^2}\right)},
\]
\noindent so that $\dfrac1p$ is the radius of curvature and
\[
XX+YY+ZZ=1.
\]
%
\SourceLeaf{413}%
\noindent Then $X,Y,Z$ give the direction of the normal to the surface, and further
\begin{equation}\tag{1}
\begin{aligned}
\frac{\partial x}{\partial\theta}&=m(\eta Z-\zeta Y),&\frac{\partial y}{\partial\theta}&=m(\zeta X-\xi Z),\\
\frac{\partial z}{\partial\theta}&=m(\xi Y-\eta X).
\end{aligned}
\end{equation}
\indent This shows that once a definite position in space is assigned to a single line of constant $\theta$, the entire surface acquires a definite position.

Differentiation of (1) gives:
\begin{equation}\tag{2}
\left\{\begin{aligned}
\frac{\partial\xi}{\partial\theta}&=\frac{\partial m}{\partial r}(\eta Z-\zeta Y)+m\left(\eta\frac{\partial Z}{\partial r}-\zeta\frac{\partial Y}{\partial r}\right)\\
\frac{\partial\eta}{\partial\theta}&=\frac{\partial m}{\partial r}(\zeta X-\xi Z)+m\left(\zeta\frac{\partial X}{\partial r}-\xi\frac{\partial Z}{\partial r}\right)\\
\frac{\partial\zeta}{\partial\theta}&=\frac{\partial m}{\partial r}(\xi Y-\eta X)+m\left(\xi\frac{\partial Y}{\partial r}-\eta\frac{\partial X}{\partial r}\right)\\
\xi.\frac{\partial m}{\partial r}&=\frac{Y\partial\zeta-Z\partial\eta}{\partial\theta}\\
\eta.\frac{\partial m}{\partial r}&=\frac{Z\partial\xi-X\partial\zeta}{\partial\theta}\\
\zeta.\frac{\partial m}{\partial r}&=\frac{X\partial\eta-Y\partial\xi}{\partial\theta}\\
\frac{\partial m}{\partial r}&=\BareRoot{\Biggl\{}\frac{\partial\xi^2+\partial\eta^2+\partial\zeta^2}{\partial\theta^2}\\
&\quad-\left(X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta}\right)^2\Biggr\}.
\end{aligned}\right.
\end{equation}
\indent Differentiating again and putting $\dfrac{\partial X}{\partial r}=X^{\prime}$, $\dfrac{\partial X^{\prime}}{\partial r}=X^{\prime\prime}$, etc., we obtain:
\begin{equation}\tag{3}
\left\{\begin{aligned}
X.\frac{\partial p}{\partial\theta}+p.\frac{\partial X}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\eta Z-\zeta Y)\\
&\quad+2\frac{\partial m}{\partial r}(\eta Z^{\prime}-\zeta Y^{\prime})\\
&\quad+m(\eta Z^{\prime\prime}-\zeta Y^{\prime\prime})+mp(YZ^{\prime}-ZY^{\prime})\\
Y.\frac{\partial p}{\partial\theta}+p.\frac{\partial Y}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\zeta X-\xi Z)\\
&\quad+2\frac{\partial m}{\partial r}(\zeta X^{\prime}-\xi Z^{\prime})\\
&\quad+m(\zeta X^{\prime\prime}-\xi Z^{\prime\prime})+mp(ZX^{\prime}-XZ^{\prime})\\
Z.\frac{\partial p}{\partial\theta}+p.\frac{\partial Z}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\xi Y-\eta X)\\
&\quad+2\frac{\partial m}{\partial r}(\xi Y^{\prime}-\eta X^{\prime})\\
&\quad+m(\xi Y^{\prime\prime}-\eta X^{\prime\prime})+mp(XY^{\prime}-YX^{\prime}).
\end{aligned}\right.
\end{equation}
\indent Hence:
\[
\begin{aligned}
\xi.\frac{\partial X}{\partial\theta}+\eta.\frac{\partial Y}{\partial\theta}+\zeta.\frac{\partial Z}{\partial\theta}
&=m(\xi YZ^{\prime}+\eta ZX^{\prime}+\zeta XY^{\prime}\\
&\quad-\xi ZY^{\prime}-\eta XZ^{\prime}-\zeta YX^{\prime})
\end{aligned}
\]
\noindent [or, since]
\[
\eta Z^{\prime}-\zeta Y^{\prime}=qX,\quad\zeta X^{\prime}-\xi Z^{\prime}=qY,\quad\xi Y^{\prime}-\eta X^{\prime}=qZ
\]
%
\SourceLeaf{414}%
\noindent [we have:]
\begin{equation}\tag{4}
\xi.\frac{\partial X}{\partial\theta}+\eta.\frac{\partial Y}{\partial\theta}+\zeta.\frac{\partial Z}{\partial\theta}=-mq
\end{equation}
\noindent [and]
\begin{equation}\tag{5}
\begin{aligned}
(YZ^{\prime}-ZY^{\prime})\frac{\partial X}{\partial\theta}+(ZX^{\prime}-XZ^{\prime})\frac{\partial Y}{\partial\theta}&\\
+(XY^{\prime}-YX^{\prime})\frac{\partial Z}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}.
\end{aligned}
\end{equation}
\indent The meaning of equation (4) can be illustrated as follows. The quantities $dr$ and $md\theta$ are two mutually perpendicular line elements on the surface. On the celestial sphere, $Q,Q^{\prime},Q^{\prime\prime}$ represent the normals at $P,P^{\prime},P^{\prime\prime}$, respectively. $QR^{\prime}$ represents the vertical plane through $PP^{\prime}$, and $QR^{\prime\prime}$ the vertical plane through $PP^{\prime\prime}$. Then:
\begin{center}
\GaussFigure{e10-007}{
}
\end{center}
\noindent\hspace*{1.2em}Equation (5) means that the area is given by
\[
2QQ^{\prime}Q^{\prime\prime}=\frac{\partial\partial m}{m\partial r^2}PP^{\prime}.PP^{\prime\prime}.
\]
\par\Needspace{9\baselineskip}\begin{center}\textbf{REMARK.}\end{center}
\noindent\hspace*{1.2em}The foregoing note is found in a notebook. It probably dates from 1825 and contains results of the investigations that \textsc{Gauss} began to present in detail in the \textit{New General Investigations on Curved Surfaces} printed below.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\pdfbookmark[1]{New General Investigations on Curved Surfaces [1825]}{en10-div-415-0}\SourceLeaf{415}%
\begin{center}\large NEW GENERAL INVESTIGATIONS\\[4pt] ON\\[4pt] CURVED SURFACES.\\[7pt] [1825.]\end{center}
\noindent\hspace*{1.2em}Although the purpose of this work properly consists in developing new propositions concerning its subject, we shall at first also develop what is already known, partly for continuity and completeness and partly because our manner of treating it differs from that used hitherto. For the same reasons, we shall even begin with a few matters concerning curves in the plane.

\Needspace{5\baselineskip}
\begin{center}1.\end{center}
\noindent\hspace*{1.2em}To compare conveniently the different directions of straight lines in one plane, imagine a circle of radius $1$ drawn in that plane about an arbitrary centre. The position of the radius of this circle drawn parallel to a given line then represents the position of that line, and the inclination of two straight lines to one another is measured by the angle of the two representative radii or by the arc between their endpoints. It goes without saying that where precise determination is necessary, for every\space%
%
\SourceLeaf{416}%
straight line one must also specify the sense in which it is considered to be traced. Without such a distinction the direction of a straight line would always correspond to two opposite radii.

\Needspace{5\baselineskip}
\begin{center}2.\end{center}
\noindent\hspace*{1.2em}In the auxiliary circle one takes any radius as the first, or its endpoint on the circumference as the initial point, and decides in which sense arcs from it are to be counted positively (whether from left to right or the reverse). In the opposite sense the arcs are therefore regarded as negative. Thus every direction of a straight line is expressed in degrees etc. or by a number giving them in parts of the radius.

Such indications differing by $360^{0}$ or a multiple of it in fact refer to the same directions and may generally be regarded as interchangeable. In cases, however, where the manner in which a varying inclination arises is also taken into account, it may be necessary to distinguish such indications carefully.

If, for example, one has decided to count the arcs from left to right, and two straight lines $l,l^{\prime}$ have corresponding directions $L,L^{\prime}$, then $L^{\prime}-L$ is the inclination of those straight lines. It is easy to see that insofar as $L^{\prime}-L$ falls between $-180^{0}$ and $+180^{0}$, the positive or negative value also shows whether, as seen from the point of intersection, $l^{\prime}$ lies to the right or left of $l$. In general this is decided by the sign of $\sin(L^{\prime}-L)$.

Let $aa^{\prime}$ be a portion of a curved line, and let the tangents at $a,a^{\prime}$ correspond respectively to the directions $\alpha,\alpha^{\prime}$. These letters are to denote the corresponding points of the auxiliary circle, and their distances along the arc from the initial point are to be denoted by $A,A^{\prime}$. The magnitude of the circular arc $\alpha\alpha^{\prime}$, or $A^{\prime}-A$, is called the \textls[100]{Amplitudo} of $aa^{\prime}$.

Comparing the Amplitudo of the arc $aa^{\prime}$ with its length will give us the concept of curvature. Let $l$ be a variable point of the\space%
%
\SourceLeaf{417}%
arc $aa^{\prime}$ and let $\lambda,\Lambda$ denote in relation to that point what $\alpha,A$ and $\alpha^{\prime},A^{\prime}$ denote in relation to $a$ and $a^{\prime}$. If now $\alpha\lambda$ or $\Lambda-A$ is proportional to the part of the arc $al$, we shall say that $aa^{\prime}$ is uniformly curved along its entire length, and call
\[
\frac{\Lambda-A}{al}
\]
the measure of curvature or simply the curvature. It is easy to see that this occurs only when $aa^{\prime}$ really is a circular arc and that by our definition its curvature then comes out $=\pm\dfrac1r$ if $r$ denotes the radius. Insofar as $r$ is always taken as positive, the upper or lower sign applies according as the centre lies to the right or left of the arc $aa^{\prime}$ ($a$ being taken as the initial point, $a^{\prime}$ as the endpoint, and the directions in the auxiliary circle being counted from left to right). Changing one of these conditions changes the sign, and changing two restores it.

If, however, $\Lambda-A$ is not proportional to $al$, we call the arc nonuniformly curved, and the quotient
\[
\frac{\Lambda-A}{al}
\]
may then be called its mean curvature. Curvature without qualification, however, always presupposes specifying the location and is defined by the mean curvature of an element there. It is therefore
\[
=\frac{d\Lambda}{dal}.
\]
We thus see that arc, Amplitudo and curvature stand in the same relation to one another as time, motion and velocity, or volume, mass and density. The reciprocal of the curvature, namely
\[
\frac{dal}{d\Lambda}
\]
is called the radius of curvature at $l$. Under the assumptions above the curve at this point is called concave towards the right and convex towards the left if the value of its curvature or radius of curvature is positive. If it is negative, the reverse holds.
%
\par\Needspace{5\baselineskip}
\begin{center}\SourceLeaf{418}3.\end{center}
\noindent\hspace*{1.2em}Suppose we refer the position of points in the plane to two perpendicular coordinate axes to which the directions $0$ and $90^{0}$ correspond, so that the first coordinate represents the distance from the second axis measured in the direction of the first, while the second coordinate represents the distance from the first axis measured in the direction of the second. If further $x,y$ denote the coordinates of an arbitrary point on the curved line, $s$ its length counted from an arbitrary initial point up to that point, $\varphi$ the direction of the tangent there, and $r$ the radius of curvature, then
\[
\begin{aligned}
dx&=\cos\varphi.ds\\
dy&=\sin\varphi.ds\\
r&=\frac{ds}{d\varphi}.
\end{aligned}
\]

If the form of the curved line is represented by the equation $V=0$, where $V$ is a function of $x$ and $y$, and we put
\[
dV=pdx+qdy,
\]
then along the curved line we have
\[
pdx+qdy=0
\]
and hence
\[
p\cos\varphi+q\sin\varphi=0,
\]
from which
\[
\operatorname{tang}\varphi=-\frac pq.
\]
Further,
\[
\cos\varphi.dp+\sin\varphi.dq-(p\sin\varphi-q\cos\varphi)d\varphi=0.
\]
If, then, by a well-known theorem, we put
\[
\begin{aligned}
dp&=Pdx+Qdy\\
dq&=Qdx+Rdy,
\end{aligned}
\]
%
\SourceLeaf{419}%
\noindent then
\[
(P\cos\varphi^2+2Q\cos\varphi\sin\varphi+R\sin\varphi^2)ds=(p\sin\varphi-q\cos\varphi)d\varphi,
\]
hence
\[
\frac1r=\frac{P\cos\varphi^2+2Q\cos\varphi\sin\varphi+R\sin\varphi^2}{p\sin\varphi-q\cos\varphi}
\]
or, since
\[
\cos\varphi=\frac{\mp q}{\BareRoot{(pp+qq)}},\qquad\sin\varphi=\frac{\pm p}{\BareRoot{(pp+qq)}}:
\]
\[
\pm\frac1r=\frac{Pqq-2Qpq+Rpp}{(pp+qq)^{\frac32}}.
\]

\Needspace{5\baselineskip}
\begin{center}4.\end{center}
\noindent\hspace*{1.2em}The ambiguous sign in the last formula may seem surprising at first, but on closer consideration it is entirely in order. For this expression depends only on the partial differentials of $V$, and the function $V$ in itself represents only the form of the curved line, without specifying the sense in which it is considered to be traced. It must therefore remain undecided whether the curve is convex towards the right or the left until this sense is determined from elsewhere. The same applies to determining $\varphi$ from its tangent, which by itself leaves an ambiguity of $180^{0}$. The sense in which the curve is traced can be specified in various ways.

I. By the sign of the change in $x$. If $x$ increases, $\cos\varphi$ must be positive. The upper signs therefore apply when $q$ has a negative value, and the lower when $q$ has a positive value. The reverse holds when $x$ decreases.

II. By the sign of the change in $y$. If $y$ increases, a positive value of $p$ requires the upper signs and a negative one the lower. The reverse holds when $y$ decreases.

III. By the sign of the value the function $V$ takes on when one leaves the curve. Let the variations of $x,y$ when one leaves the curve perpendicular to the tangent towards the right, hence in the direction $\varphi+90^{0}$, be $\delta x,\delta y$, with magnitude of the normal $=\delta\varrho$. We then\space%
%
\SourceLeaf{420}%
evidently have
\[
\begin{aligned}
\delta x&=\delta\varrho.\cos(\varphi+90^{0})\\
\delta y&=\delta\varrho.\sin(\varphi+90^{0})
\end{aligned}
\]
or
\[
\begin{aligned}
\delta x&=-\delta\varrho.\sin\varphi\\
\delta y&=+\delta\varrho.\cos\varphi.
\end{aligned}
\]
Now, when $\delta\varrho$ is infinitesimal, we have
\[
\begin{aligned}
\delta V&=p\delta x+q\delta y\\
&=(-p\sin\varphi+q\cos\varphi)\delta\varrho\\
&=\mp\delta\varrho\BareRoot{(pp+qq)}
\end{aligned}
\]
while on the curve itself $V$ $=0$. Thus the upper signs apply if $V$ passes from positive to negative when crossing the curve from left to right, and conversely. Combining this with what was said at the end of Article 2, it follows that the curve is always convex towards the side on which $V$ takes on the sign that
\[
Pqq-2Qpq+Rpp
\]
has.

If, for example, the curve is a circle and we put
\[
V=xx+yy-aa,
\]
then
\[
\begin{gathered}
p=2x,\qquad q=2y,\\
P=2,\qquad Q=0,\qquad R=2,\\
Pqq-2Qpq+Rpp=8yy+8xx=8aa,\\
(pp+qq)^{\frac32}=8a^3,\\
r=\pm a
\end{gathered}
\]
and the curve is convex towards the side on which
\[
xx+yy>aa,
\]
as required.
%
\par\SourceLeaf{421}%
\noindent\hspace*{1.2em}Thus, as one proceeds along the curve, the side toward which it is convex, or the signs in the formulas above, will remain unchanged as long as
\[
\frac{\delta V}{\delta\varrho}
\]
does not change sign. Insofar as $V$ is a continuous function, such a change of sign can occur only after passing through the value $0$. This necessarily requires that we have $p$ and $q=0$ simultaneously. At such a point the radius of curvature becomes infinitely large, or the curvature vanishes. Since, generally speaking,
\[
-p\sin\varphi+q\cos\varphi
\]
will change sign here, there is a point of inflection.

\Needspace{5\baselineskip}
\begin{center}5.\end{center}
\noindent\hspace*{1.2em}The case in which the nature of the curve is expressed by setting $y$ equal to a given function of $x$, namely $y=X$, is included in the preceding case if we set
\[
V=X-y
\]
If we put
\[
dX=X^{\prime}dx,\qquad dX^{\prime}=X^{\prime\prime}dx,
\]
we obtain
\[
\begin{gathered}
p=X^{\prime},\qquad q=-1,\\
P=X^{\prime\prime},\qquad Q=0,\qquad R=0,
\end{gathered}
\]
hence
\[
\pm\frac1r=\frac{X^{\prime\prime}}{(1+X^{\prime}X^{\prime})^{\frac32}}.
\]
Since $q$ is negative here, the upper sign applies as $x$ increases. We can therefore put it briefly as follows. With a positive $X^{\prime\prime}$ the curve is concave toward the same side as that on which the $y$-axis lies relative to the $x$-axis. With a negative $X^{\prime\prime}$ the curve is convex toward that side.
%
\Needspace{5\baselineskip}
\SourceLeaf{422}%
\begin{center}6.\end{center}
\noindent\hspace*{1.2em}If we regard $x$ and $y$ as functions of $s$, the formulas take an even more elegant form. Set
\[
\begin{aligned}
\frac{dx}{ds}&=x^{\prime},&\qquad \frac{dx^{\prime}}{ds}&=x^{\prime\prime},\\
\frac{dy}{ds}&=y^{\prime},&\frac{dy^{\prime}}{ds}&=y^{\prime\prime}.
\end{aligned}
\]
Then
\[
\begin{aligned}
x^{\prime}&=\cos\varphi,&\qquad y^{\prime}&=\sin\varphi,\\
x^{\prime\prime}&=-\frac{\sin\varphi}{r},&y^{\prime\prime}&=\frac{\cos\varphi}{r},
\end{aligned}
\]
or
\[
y^{\prime}=-rx^{\prime\prime},\qquad x^{\prime}=ry^{\prime\prime}
\]
or equivalently
\[
1=r(x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}),
\]
so that
\[
x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}
\]
represents the curvature and
\[
\frac{1}{x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}}
\]
the radius of curvature.

\Needspace{5\baselineskip}
\begin{center}7.\end{center}
\noindent\hspace*{1.2em}We now proceed to consider curved surfaces. To visualize the directions of straight lines in three-dimensional space, we imagine a sphere of radius $1$ drawn about an arbitrary center. A point on the sphere then represents the direction of all straight lines parallel to the radius at whose endpoint the point lies. Just as the positions of all points in space are determined by their perpendicular distances $x,y,z$ from three mutually perpendicular planes, so the directions of the three principal axes perpendicular to those principal planes are to be marked on the surface of the auxiliary sphere\space%
%
\SourceLeaf{423}%
by the $3$ points $(1),(2),(3)$, which are therefore pairwise $90^{0}$ apart and are also to indicate the sense in which the coordinates are regarded as increasing. We collect here some familiar propositions that will be used throughout.

1) The angle between two intersecting straight lines is measured by the arc [of the great circle] between the points on the sphere that represent their directions.

2) The position of any plane can be represented on the sphere by the great circle in which the sphere is cut by a plane drawn through its center parallel to the original plane.

3) The angle between two planes is equal to the angle between the great circles that represent their positions and is therefore also measured by the angle between the poles of the great circles.

4) If $x,y,z$ and $x^{\prime},y^{\prime},z^{\prime}$ are the coordinates of two points, $r$ their distance apart, and $L$ the point on the sphere that represents the direction of the straight line from the first point to the second, then
\[
\begin{aligned}
x^{\prime}&=x+r\cos(1)L\\
y^{\prime}&=y+r\cos(2)L\\
z^{\prime}&=z+r\cos(3)L.
\end{aligned}
\]
\par\noindent\hspace*{1.2em}5) It follows readily that we always have
\[
\cos(1)L^{2}+\cos(2)L^{2}+\cos(3)L^{2}=1
\]
[and] also, if $L^{\prime}$ is any other point on the sphere,
\[
\cos(1)L.\cos(1)L^{\prime}+\cos(2)L.\cos(2)L^{\prime}+\cos(3)L.\cos(3)L^{\prime}=\cos LL^{\prime}.
\]

We add another theorem that, to our knowledge, occurs nowhere else and can often be used to advantage.

Let $L,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ be four points on the sphere and $A$ the angle formed by $LL^{\prime\prime\prime}$ and $L^{\prime}L^{\prime\prime}$ at their point of intersection. [Then we have]
\[
\cos LL^{\prime}.\cos L^{\prime\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime}.\cos L^{\prime}L^{\prime\prime\prime}=\sin LL^{\prime\prime\prime}.\sin L^{\prime}L^{\prime\prime}.\cos A.
\]
%
\par\SourceLeaf{424}%
\noindent\hspace*{1.2em}The proof is easily given as follows. Let
\[
AL=t,\quad AL^{\prime}=t^{\prime},\quad AL^{\prime\prime}=t^{\prime\prime},\quad AL^{\prime\prime\prime}=t^{\prime\prime\prime};
\]
Then
\[
\begin{aligned}
\cos LL^{\prime}&=\cos t\cos t^{\prime}+\sin t\sin t^{\prime}\cos A\\
\cos L^{\prime\prime}L^{\prime\prime\prime}&=\cos t^{\prime\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime\prime}\sin t^{\prime\prime\prime}\cos A\\
\cos LL^{\prime\prime}&=\cos t\cos t^{\prime\prime}+\sin t\sin t^{\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime\prime}\cos A.
\end{aligned}
\]
Hence
\[
\begin{aligned}
&\cos LL^{\prime}\cos L^{\prime\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime}\cos L^{\prime}L^{\prime\prime\prime}\\
&=\cos A\{\cos t\cos t^{\prime}\sin t^{\prime\prime}\sin t^{\prime\prime\prime}+\cos t^{\prime\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime}\\
&\qquad\qquad-\cos t\cos t^{\prime\prime}\sin t^{\prime}\sin t^{\prime\prime\prime}-\cos t^{\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime\prime}\}\\
&=\cos A(\cos t\sin t^{\prime\prime\prime}-\cos t^{\prime\prime\prime}\sin t)(\cos t^{\prime}\sin t^{\prime\prime}-\cos t^{\prime\prime}\sin t^{\prime})\\
&=\cos A\sin(t^{\prime\prime\prime}-t)\sin(t^{\prime\prime}-t^{\prime})\\
&=\cos A\sin LL^{\prime\prime\prime}.\sin L^{\prime}L^{\prime\prime}.
\end{aligned}
\]

Since each of the two great circles extends from $A$ in two opposite directions, two angles that add up to $180^{0}$ are formed there. Our analysis shows, however, that one must choose the rays that run in the sense from $L$ to $L^{\prime\prime\prime}$ and from $L^{\prime}$ to $L^{\prime\prime}$.

In place of the angle $A$ we may also take the distance from the pole of the great circle $LL^{\prime\prime\prime}$ to the pole of the great circle $L^{\prime}L^{\prime\prime}$. Since each great circle has two poles, we see that we must join the poles about which the respective great circles run from $L$ to $L^{\prime\prime\prime}$ and from $L^{\prime}$ to $L^{\prime\prime}$ in the same sense.

We leave to the reader the treatment of the special case in which one or both of the arcs $LL^{\prime\prime\prime}$ and $L^{\prime}L^{\prime\prime}$ measure $90^{0}$.

6) Another useful proposition follows from the following analysis. Let $L,L^{\prime},L^{\prime\prime}$ be three points on the sphere and let
\[
\begin{aligned}
\cos L(1)&=x,&\quad\cos L(2)&=y,&\quad\cos L(3)&=z,\\
\cos L^{\prime}(1)&=x^{\prime},&\cos L^{\prime}(2)&=y^{\prime},&\cos L^{\prime}(3)&=z^{\prime},\\
\cos L^{\prime\prime}(1)&=x^{\prime\prime},&\cos L^{\prime\prime}(2)&=y^{\prime\prime},&\cos L^{\prime\prime}(3)&=z^{\prime\prime}.
\end{aligned}
\]
%
\par\SourceLeaf{425}%
\noindent\hspace*{1.2em}We suppose the points are ordered so that they run around the triangle they enclose in the same sense as the points $(1),(2),(3)$. Let $\lambda$ further be the pole of the great circle $L^{\prime}L^{\prime\prime}$ that lies on the same side as $L$. From our preceding lemma we then have
\[
\begin{aligned}
y^{\prime}z^{\prime\prime}-z^{\prime}y^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(1)\\
z^{\prime}x^{\prime\prime}-x^{\prime}z^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(2)\\
x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(3).
\end{aligned}
\]
Multiplying these equations by $x,y,z$ and adding the products gives
\[
xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z=\sin L^{\prime}L^{\prime\prime}.\cos\lambda L,
\]
for which, by the familiar rules of spherical trigonometry, we can also write
\[
\begin{aligned}
&\sin L^{\prime}L^{\prime\prime}.\sin LL^{\prime\prime}.\sin L^{\prime}\\
&=\sin L^{\prime}L^{\prime\prime}.\sin LL^{\prime}.\sin L^{\prime\prime}\\
&=\sin L^{\prime}L^{\prime\prime}.\sin L^{\prime}L^{\prime\prime}.\sin L
\end{aligned}
\]
if $L,L^{\prime},L^{\prime\prime}$ denote the three angles of the spherical triangle $LL^{\prime}L^{\prime\prime}$. One can also easily see that this quantity is one sixth of the pyramid formed between the center of the sphere and the points $L,L^{\prime},L^{\prime\prime}$ (and is \textls[100]{positive}, if etc.).

\Needspace{5\baselineskip}
\begin{center}8.\end{center}
\noindent\hspace*{1.2em}The nature of a curved surface is expressed by an equation between the coordinates of its points, which we write as
\[
f(x,y,z)=0
\]
Let the total differential of $f(x,y,z)$ be
\[
=Pdx+Qdy+Rdz,
\]
where $P,Q,R$ will be functions of $x,y,z$. We will always distinguish two sides of the surface, which we will call the upper and the lower side. Generally speaking, as one passes through\space%
%
\SourceLeaf{426}%
the surface, the value of $V$ will change sign, so that as long as continuity is maintained there are positive values on one side and negative [values] on the other.

Let the point $L$ on the auxiliary sphere denote the direction of the normal to the surface toward the side we regard as upper, and let
\[
\cos L(1)=X,\qquad\cos L(2)=Y,\qquad\cos L(3)=Z.
\]
Further, let $ds$ be an infinitesimal line on the surface and, with its direction represented by the point $\lambda$ on the auxiliary sphere, let
\[
\cos\lambda(1)=\xi,\qquad\cos\lambda(2)=\eta,\qquad\cos\lambda(3)=\zeta.
\]
We then have
\[
dx=\xi ds,\qquad dy=\eta ds,\qquad dz=\zeta ds,
\]
hence
\[
P\xi+Q\eta+R\zeta=0
\]
and since $\lambda L=90^{0}$ must hold, also
\[
X\xi+Y\eta+Z\zeta=0.
\]
Since $P,Q,R,X,Y,Z$ depend only on the point of the surface from which the element is taken, and these equations hold for every direction of the element in the surface, it is easy to see that $P,Q,R$ must be proportional to $X,Y,Z$, hence
\[
P=X\mu,\qquad Q=Y\mu,\qquad R=Z\mu,
\]
Thus, since
\[
XX+YY+ZZ=1
\]
we obtain
\[
\mu=PX+QY+RZ
\]
and
\[
\mu\mu=PP+QQ+RR
\]
or
\[
\mu=\pm\BareRoot{(PP+QQ+RR)}.
\]

If we move away from the surface along the normal by\space%
%
\SourceLeaf{427}%
the element $\delta\varrho$, then
\[
\delta x=X\delta\varrho,\qquad\delta y=Y\delta\varrho,\qquad\delta z=Z\delta\varrho
\]
and
\[
\delta V=P\delta x+Q\delta y+R\delta z=\mu\delta\varrho.
\]
We thus see how the sign of $\mu$ depends on the change in sign of the value of $V$ when passing from the lower to the upper side.

\Needspace{5\baselineskip}
\begin{center}9.\end{center}
\noindent\hspace*{1.2em}Cut the curved surface by a plane at the point to which our notation refers. This produces a plane curve, of which $ds\mathord{\hbox{
\GaussFigure{e10-009}{\begin{tikzpicture}[x=.1pt,y=-.1pt,baseline=-7pt]
\path[use as bounding box] (0,0) rectangle (17,101);
\path[fill=black] (14,69) -- (12,69) -- (12,70) -- (9,72) -- (9,74) -- (3,80) -- (2,82) -- (2,85) -- (0,87) -- (0,88) -- (2,90) -- (2,96) -- (3,97) -- (3,99) -- (5,100) -- (11,100) -- (14,97) -- (14,88) -- (13,87) -- (13,84) -- (14,83) -- (14,78) -- (16,76) -- (16,75) -- (14,73) -- cycle (6,3) -- (5,4) -- (5,12) -- (6,14) -- (9,14) -- (14,9) -- (14,6) -- (11,3) -- cycle;
\end{tikzpicture}}
}}$ is to be an element for which we retain the notation above. We take the side on which the normal to the curved surface lies as the upper side of the plane. We erect a normal to the plane, whose direction is to be denoted by the point $\mathfrak{L}$ on the auxiliary sphere. As we proceed along the curve, $\lambda$ and $L$ therefore change position, while $\mathfrak{L}$ remains constant, with $\lambda L$ and $\lambda\mathfrak{L}=90^{0}$ throughout. Hence $\lambda$ describes the great circle of which $\mathfrak{L}$ is one pole. The element of this great circle will be
\[
=\frac{ds}{r}
\]
if $r$ denotes the radius of curvature of the curve. If the direction of this element is in turn denoted by $\lambda^{\prime}$ on the auxiliary sphere, then $\lambda^{\prime}$ clearly lies on the same great circle and is separated from both $\lambda$ and $\mathfrak{L}$ by $90^{0}$. If we now further set
\[
\cos\lambda^{\prime}(1)=\xi^{\prime},\qquad\cos\lambda^{\prime}(2)=\eta^{\prime},\qquad\cos\lambda^{\prime}(3)=\zeta^{\prime},
\]
then
\[
d\xi=\xi^{\prime}\frac{ds}{r},\qquad d\eta=\eta^{\prime}\frac{ds}{r},\qquad d\zeta=\zeta^{\prime}\frac{ds}{r}
\]
since $\xi,\eta,\zeta$ are in fact the coordinates of the point $\lambda$ relative to the center of the sphere.
%
\par\SourceLeaf{428}%
\noindent\hspace*{1.2em}Elimination from the equation $f(x,y,z)=0$ allows the coordinate $z$ to be expressed as a function of $x$ and $y$. For simplicity, let us suppose this has been done and that we have found
\[
z=F(x,y)
\]
Then we can use
\[
z-F(x,y)=0
\]
as the equation of the surface, or set
\[
f(x,y,z)=z-F(x,y).
\]

Thus, if we set
\[
dF(x,y)=tdx+udy
\]
we obtain
\[
P=-t,\qquad Q=-u,\qquad R=1,
\]
where $t,u$ are functions only of $x$ and $y$. We further set
\[
dt=Tdx+Udy,\qquad du=Udx+Vdy.
\]

On the entire surface we therefore have
\[
dz=tdx+udy
\]
and hence on the curve
\[
\zeta=t\xi+u\eta.
\]
Differentiating and substituting the above values for $d\xi,d\eta,d\zeta$ gives
\[
\begin{aligned}
(\zeta^{\prime}-t\xi^{\prime}-u\eta^{\prime})\frac{ds}{r}&=\xi dt+\eta du\\
&=(\xi\xi T+2\xi\eta U+\eta\eta V)ds
\end{aligned}
\]
or
\[
\begin{aligned}
\frac1r&=\frac{\xi\xi T+2\xi\eta U+\eta\eta V}{-\xi^{\prime}t-\eta^{\prime}u+\zeta^{\prime}}\\
&=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}}\\
&=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{\cos L\lambda^{\prime}}.
\end{aligned}
\]
%
\Needspace{5\baselineskip}
\SourceLeaf{429}%
\begin{center}10.\end{center}
\noindent\hspace*{1.2em}Before further transforming the expression just found, we shall make a few remarks about it.

A normal to the curve in its plane corresponds to two directions on the sphere, depending on which side of the curve it is drawn. The direction towards which the curve is \textls[100]{concave} is denoted by $\lambda^{\prime}$, and the other by the opposite point on the sphere. These two points, like $L$ and $\mathfrak{L}$, are separated from $\lambda$ by $90^{0}$ and thus lie on a great circle. Since $\mathfrak{L}$ is also separated from $\lambda$ by $90^{0}$, we have $\mathfrak{L}L=90^{0}-L\lambda^{\prime}$ or $=L\lambda^{\prime}-90^{0}$, and therefore
\[
\cos L\lambda^{\prime}=\pm\sin\mathfrak{L}L,
\]
where $\sin\mathfrak{L}L$ is necessarily positive. Since in our analysis $r$ is taken to be positive, the sign of $\cos L\lambda^{\prime}$ will be the same as that of
\[
Z(\xi\xi T+2\xi\eta U+\eta\eta V)
\]
and a positive value of the latter quantity therefore indicates that $L\lambda^{\prime}$ is less than $90^{0}$, or that the curve is concave on the side on which the projection of the normal to the curved surface onto the plane lies. A negative value indicates that the curve is convex on that side. We may therefore also set, in general,
\[
\frac1r=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{\sin\mathfrak{L}L}
\]
if we take the radius of curvature to be positive in the first case and negative in the other. $\mathfrak{L}L$ is now the angle that our cutting plane makes with the plane tangent to the curved surface. We see that in different cutting planes through the same point and the same tangent, the radii of curvature are proportional to the sine of the inclination. Because of this simple relation, we shall henceforth restrict ourselves to the case in which this angle is a right angle and the cutting plane therefore passes through the normal to the curved\space%
%
\SourceLeaf{430}%
surface itself. For the radius of curvature we therefore have the simple formula
\[
\frac1r=Z(\xi\xi T+2\xi\eta U+\eta\eta V).
\]

\Needspace{5\baselineskip}
\begin{center}11.\end{center}
\noindent\hspace*{1.2em}Since infinitely many planes can be drawn through this normal, the radius of curvature may take infinitely many different values. In this connection $T,U,V,Z$ are to be regarded as constant and $\xi,\eta,\zeta$ as variable. To make the latter depend on a single variable, take two fixed points on the great circle whose pole is $L$, at a distance of $90^{0}$ from one another. Let them be called $M,M^{\prime}$. Let their coordinates relative to the centre of the sphere be $\alpha,\beta,\gamma$; $\alpha^{\prime},\beta^{\prime},\gamma^{\prime}$. We then have
\[
\cos\lambda(1)=\cos\lambda M.\cos M(1)+\cos\lambda M^{\prime}.\cos M^{\prime}(1)+\cos\lambda L.\cos L(1).
\]
Now if we set
\[
\lambda M=\varphi,
\]
then
\[
\cos\lambda M^{\prime}=\sin\varphi
\]
and the formula becomes
\[
\xi=\alpha\cos\varphi+\alpha^{\prime}\sin\varphi
\]
and likewise
\[
\begin{aligned}
\eta&=\beta\cos\varphi+\beta^{\prime}\sin\varphi\\
\zeta&=\gamma\cos\varphi+\gamma^{\prime}\sin\varphi.
\end{aligned}
\]

Thus if we set
\[
\begin{aligned}
A&=(\alpha\alpha T+2\alpha\beta U+\beta\beta V)Z\\
B&=(\alpha\alpha^{\prime}T+(\alpha\beta^{\prime}+\alpha\beta^{\prime})U+\beta\beta^{\prime}V)Z\\
C&=(\alpha^{\prime}\alpha^{\prime}T+2\alpha^{\prime}\beta^{\prime}U+\beta^{\prime}\beta^{\prime}V)Z
\end{aligned}
\]
we have:
%
\SourceLeaf{431}%
\[
\begin{aligned}
\frac1r&=A\cos\varphi^{2}+2B\cos\varphi\sin\varphi+C\sin\varphi^{2}\\
&=\frac{A+C}{2}+\frac{A-C}{2}\cos2\varphi+B\sin2\varphi.
\end{aligned}
\]
If we set
\[
\begin{aligned}
\frac{A-C}{2}&=E\cos2\theta\\
B&=E\sin2\theta,
\end{aligned}
\]
where we may take $E$ to have the same sign as $\frac{A-C}{2}$, then
\[
\frac1r=\tfrac12(A+C)+E\cos2(\varphi-\theta).
\]
Clearly $\varphi$ denotes the angle between the cutting plane and another plane passing through the normal and the tangent to which the direction $M$ corresponds. Thus $\frac1r$ plainly has its greatest (absolute) value, or $r$ its least value, when $\varphi=\theta$, and $\frac1r$ has its least value when $\varphi=\theta+90^{0}$. The greatest and least curvatures therefore occur in two planes that intersect at right angles. The extreme values of $\frac1r$ are consequently
\[
\tfrac12(A+C)\pm\BareRoot{\left\{\left(\frac{A-C}{2}\right)^{2}+BB\right\}},
\]
their sum is $=A+C$ and their product $=AC-BB$, or the product of the two extreme radii of curvature is
\[
=\frac{1}{AC-BB}.
\]
This product is of great importance and deserves to be worked out in greater detail. From the formulas above we find
\[
AC-BB=(\alpha\beta^{\prime}-\beta\alpha^{\prime})^{2}(TV-UU)ZZ.
\]
From the third formula in [theorem] $6$, Art. $7$, however, one readily infers that
\[
\alpha\beta^{\prime}-\beta\alpha^{\prime}=\pm Z,
\]
hence
\[
AC-BB=Z^{4}(TV-UU).
\]
Furthermore, by Art. $8$ we have
%
\SourceLeaf{432}%
\[
\begin{aligned}
Z&=\pm\frac{R}{\BareRoot{(PP+QQ+RR)}}\\
&=\pm\frac{1}{\BareRoot{(1+tt+uu)}},
\end{aligned}
\]
hence
\[
AC-BB=\frac{TV-UU}{(1+tt+uu)^{2}}.
\]

To \textls[100]{every} point of the curved surface there corresponds a particular point $L$ on the auxiliary sphere, by means of the normal drawn there and the radius of the auxiliary sphere parallel to it. Likewise, the points on the auxiliary sphere corresponding to all points of a \textls[100]{line} on the curved surface form a line corresponding to it, and a bounded figure on the curved surface will similarly correspond to a bounded figure on the auxiliary sphere. We shall take the area of the latter as the measure of the amplitude of the former. We shall either regard this area as a number, taking the square of the radius of the auxiliary sphere as the unit, or express it in degrees and so on, setting the area of a hemisphere $=360^{0}$.

Comparing the area on the curved surface with the corresponding amplitude leads to the concept that we call the measure of curvature of the surface. If the former is proportional to the latter, the curvature is called uniform, and the quotient obtained by dividing the amplitude by the area is called the measure of curvature. This is the case when the curved surface is a sphere. The measure of curvature is then a fraction whose numerator is $1$ and whose denominator is the square of the radius.

We shall take the measure of curvature to be positive if the boundaries run around the figures on the curved surface and on the auxiliary sphere in the same sense, and negative if they surround the figures in opposite senses. If that proportionality does not hold, the surface has nonuniform curvature. At each point there is a particular measure of curvature, obtained by comparing corresponding infinitesimal parts of the curved surface and the auxiliary sphere. Let $d\sigma$ be a surface element on the former and $d\Sigma$ the corresponding element on the auxiliary sphere. Then
\[
\frac{d\Sigma}{d\sigma}
\]
is the measure of curvature at that point.
%
\par\SourceLeaf{433}%
\noindent\hspace*{1.2em}To determine its limit, we first project both elements onto the plane of $x,y$. The areas of the projections will be $Zd\sigma$, $Zd\Sigma$. The sign of $Z$ indicates whether the boundaries run around the surfaces and their projections in the same or in opposite senses. Let the figure be a triangle whose projection onto the plane of $x,y$ has coordinates
\[
x,y;\qquad x+dx,\ y+dy;\qquad x+\delta x,\ y+\delta y;
\]
Then twice its area is
\[
2Zd\sigma=dx.\delta y-dy.\delta x
\]
The projection of the corresponding element on the sphere has coordinates
\[
\begin{array}{cc}
X,&Y,\\[4pt]
X+\dfrac{\partial X}{\partial x}.dx+\dfrac{\partial X}{\partial y}.dy,&Y+\dfrac{\partial Y}{\partial x}.dx+\dfrac{\partial Y}{\partial y}.dy,\\[6pt]
X+\dfrac{\partial X}{\partial x}.\delta x+\dfrac{\partial X}{\partial y}.\delta y,&Y+\dfrac{\partial Y}{\partial x}.\delta x+\dfrac{\partial Y}{\partial y}.\delta y.
\end{array}
\]
From this we find twice the area of the element,
\[
\begin{aligned}
2Zd\Sigma={}&\left(\frac{\partial X}{\partial x}.dx+\frac{\partial X}{\partial y}.dy\right)\left(\frac{\partial Y}{\partial x}.\delta x+\frac{\partial Y}{\partial y}.\delta y\right)\\
&-\left(\frac{\partial X}{\partial x}.\delta x+\frac{\partial X}{\partial y}.\delta y\right)\left(\frac{\partial Y}{\partial x}.dx+\frac{\partial Y}{\partial y}.dy\right)\\
={}&\left(\frac{\partial X}{\partial x}.\frac{\partial Y}{\partial y}-\frac{\partial X}{\partial y}.\frac{\partial Y}{\partial x}\right)(dx.\delta y-dy.\delta x).
\end{aligned}
\]
The measure of curvature is therefore
\[
=\frac{\partial X}{\partial x}\frac{\partial Y}{\partial y}-\frac{\partial X}{\partial y}\frac{\partial Y}{\partial x}=\omega.
\]
Now we have, since
\[
\begin{gathered}
X=-tZ,\qquad Y=-uZ,\\
(1+tt+uu)ZZ=1:
\end{gathered}
\]
\[
\begin{aligned}
dX&=-Z^{3}(1+uu)dt+Z^{3}tu.du\\
dY&=+Z^{3}tu.dt-Z^{3}(1+tt)du,
\end{aligned}
\]
%
\SourceLeaf{434}%
hence
\[
\begin{aligned}
\frac{\partial X}{\partial x}&=Z^{3}\{-(1+uu)T+tuU\},&\quad\frac{\partial Y}{\partial x}&=Z^{3}\{tuT-(1+tt)U\},\\
\frac{\partial X}{\partial y}&=Z^{3}\{-(1+uu)U+tuV\},&\frac{\partial Y}{\partial y}&=Z^{3}\{tuU-(1+tt)V\}
\end{aligned}
\]
and
\[
\begin{aligned}
\omega&=Z^{6}(TV-UU)((1+tt)(1+uu)-ttuu)\\
&=Z^{6}(TV-UU)(1+tt+uu)\\
&=Z^{4}(TV-UU)\\
&=\frac{TV-UU}{(1+tt+uu)^{2}},
\end{aligned}
\]
exactly the same expression that we found at the end of the preceding article. We see, therefore, that
\begin{quote}
»the measure of curvature is always expressed by the fraction whose numerator is $=1$ and whose denominator is the product of the greatest and least radii of curvature in the planes passing through the normal«.
\end{quote}

\Needspace{5\baselineskip}
\begin{center}12.\end{center}
\noindent\hspace*{1.2em}We shall now investigate the nature of the shortest line on the curved surface. The nature of a curved line in space is determined in general by regarding the coordinates $x,y,z$ of each point as functions of a single variable, which we shall call $w$. The length of the curve up to this point, measured from an arbitrary starting point, is then
\[
=\int\BareRoot{\left\{\left(\frac{dx}{dw}\right)^{2}+\left(\frac{dy}{dw}\right)^{2}+\left(\frac{dz}{dw}\right)^{2}\right\}}.dw.
\]
If the position of the curve is changed by an infinitesimal variation, the variation of its total length is
%
\SourceLeaf{435}%
\[
\begin{aligned}
={}&\int\frac{\dfrac{dx}{dw}.d\delta x+\dfrac{dy}{dw}.d\delta y+\dfrac{dz}{dw}.d\delta z}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
={}&\frac{\dfrac{dx}{dw}.\delta x+\dfrac{dy}{dw}.\delta y+\dfrac{dz}{dw}.\delta z}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&-\int\Biggl\{\delta x.d\frac{\dfrac{dx}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&\qquad+\delta y.d\frac{\dfrac{dy}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&\qquad+\delta z.d\frac{\dfrac{dz}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\Biggr\}.
\end{aligned}
\]

As is well known, the expression under the integral sign must vanish in the case of a minimum. Now if the curved line is to lie on a given curved surface with equation
\[
Pdx+Qdy+Rdz=0
\]
then the equation between the variations $\delta x$, $\delta y$, $\delta z$
\[
P\delta x+Q\delta y+R\delta z=0
\]
must also hold. From this we readily conclude, by familiar principles, that the differentials
\[
\begin{gathered}
d.\frac{\dfrac{dx}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}},\\[5pt]
d.\frac{\dfrac{dy}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}},\\[5pt]
d.\frac{\dfrac{dz}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}
\end{gathered}
\]
must be proportional to the quantities $P,Q,R$, respectively. Let $ds$ be an element of the curve, $\lambda$ the point on the auxiliary sphere representing the direction of this element, and $L$ the point representing the direction of the normal, as above. If $\xi,\eta,\zeta$; $X,Y,Z$ are the coordinates of $\lambda,L$ relative to the centre of the auxiliary sphere, then we have:
\[
\begin{gathered}
dx=\xi ds,\qquad dy=\eta ds,\qquad dz=\zeta ds,\\
\xi\xi+\eta\eta+\zeta\zeta=1;
\end{gathered}
\]
We see, therefore, that the differentials above become $=d\xi$, $d\eta$, $d\zeta$. And since $P,Q,R$ are proportional to $X,Y,Z$, the shortest line is characterized by
\[
\frac{d\xi}{X}=\frac{d\eta}{Y}=\frac{d\zeta}{Z}.
\]
%
\SourceLeaf{436}%
\Needspace{7\baselineskip}\begin{center}13.\end{center}
\noindent\hspace*{1.2em}In our representation, every point of a curved line on the curved surface already has two corresponding points on the sphere. The point $\lambda$ represents the direction of the line element, and the point $L$ represents the direction of the normal to the surface. They are evidently $90^{0}$ apart. In our earlier investigation (Art. $9$), where [we] assumed the curved line to lie in a single plane, we had \textls[100]{two} further points on the sphere: $\mathfrak{L}$, representing the direction of the normal to the plane, and $\lambda^{\prime}$, representing the direction of the normal to the curve element in the plane. In that case $\mathfrak{L}$ was fixed and $\lambda$, $\lambda^{\prime}$ always lay on a single great circle whose pole was $\mathfrak{L}$. In generalizing the investigation, we shall retain the notations $\mathfrak{L}$, $\lambda^{\prime}$, but must understand their meaning from a more general point of view. As the curve $s$ is traced, the points $L,\lambda$ on the auxiliary sphere also trace curves that, generally speaking, are no longer great circles. Draw a radius of the auxiliary sphere parallel to the element of the second curve, ending at the point $\lambda^{\prime}$. We choose the opposite point instead if that point is more than $90^{0}$ from $L$. In the first case we take the element at $\lambda$ to be positive, and in the other case negative. Finally, let $\mathfrak{L}$ be the point on the auxiliary sphere separated from both $\lambda$ and $\lambda^{\prime}$ by $90^{0}$, with $\lambda,\lambda^{\prime},\mathfrak{L}$ in the same order as $(1),(2),(3)$.

The coordinates of the four points on the auxiliary sphere relative to its centre are
\[
\begin{array}{cccc}
L&X&Y&Z\\
\lambda&\xi&\eta&\zeta\\
\lambda^{\prime}&\xi^{\prime}&\eta^{\prime}&\zeta^{\prime}\\
\mathfrak{L}&\alpha&\beta&\gamma.
\end{array}
\]
Each of these $4$ points therefore traces a line on the auxiliary sphere itself. We shall denote their elements by $dL,d\lambda,d\lambda^{\prime},d\mathfrak{L}$. We thus have
%
\SourceLeaf{437}%
\[
\begin{aligned}
d\xi&=\xi^{\prime}d\lambda\\
d\eta&=\eta^{\prime}d\lambda\\
d\zeta&=\zeta^{\prime}d\lambda.
\end{aligned}
\]
By analogy we now call
\[
\frac{d\lambda}{ds}
\]
the measure of curvature of the curved line on the curved surface, and its reciprocal
\[
\frac{ds}{d\lambda}
\]
the radius of curvature. If we denote the latter by $\varrho$, we have
\[
\begin{aligned}
\varrho d\xi&=\xi^{\prime}ds\\
\varrho d\eta&=\eta^{\prime}ds\\
\varrho d\zeta&=\zeta^{\prime}ds.
\end{aligned}
\]

If our line is a shortest line, then $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$ must be proportional to the quantities $X,Y,Z$. But since at the same time
\[
\xi^{\prime}\xi^{\prime}+\eta^{\prime}\eta^{\prime}+\zeta^{\prime}\zeta^{\prime}=XX+YY+ZZ=1,
\]
it follows that
\[
\xi^{\prime}=\pm X,\qquad\eta^{\prime}=\pm Y,\qquad\zeta^{\prime}=\pm Z,
\]
and since furthermore
\[
\begin{aligned}
\xi^{\prime}X+\eta^{\prime}Y+\zeta^{\prime}Z&=\cos\lambda^{\prime}L\\
&=\pm(XX+YY+ZZ)\\
&=\pm1
\end{aligned}
\]
holds and we always choose the point $\lambda^{\prime}$ so that
\[
\lambda^{\prime}L<90^{0}
\]
it follows that for the shortest line
\[
\lambda^{\prime}L=0
\]
must hold, or $\lambda^{\prime}$ must coincide with $L$. Thus
%
\SourceLeaf{438}%
\[
\begin{aligned}
\varrho d\xi&=Xds\\
\varrho d\eta&=Yds\\
\varrho d\zeta&=Zds
\end{aligned}
\]
and in place of $4$ curved lines on the surface of the auxiliary sphere, we have only $3$ to consider. Each element of the second line is thus to be regarded as lying in the great circle $L\lambda$, and the positive or negative value of $\varrho$ refers to the concavity or convexity of the curve in the direction of the normal.

\Needspace{5\baselineskip}
\begin{center}14.\end{center}
\noindent\hspace*{1.2em}We shall now investigate the spherical angle on the auxiliary sphere that the great circle from $L$ to $\lambda$ makes with the one from $L$ to one of the fixed points $(1),(2),(3)$, e.\,g. to $(3)$. To make this precise, we measure around from $L(3)$ to $L\lambda$ in the sense in which $(1),(2)$ and $(3)$ lie. If we call this angle $\varphi$, it follows by the proposition in Art. $7$ that
\[
\sin L(3).\sin L\lambda.\sin\varphi=Y\xi-X\eta
\]
or, since $L\lambda=90^{0}$ and
\[
\sin L(3)=\BareRoot{(XX+YY)}=\BareRoot{(1-ZZ)}:
\]
\[
\sin\varphi=\frac{Y\xi-X\eta}{\BareRoot{(XX+YY)}}.
\]
Furthermore,
\[
\sin L(3).\sin L\lambda.\cos\varphi=\zeta
\]
or
\[
\cos\varphi=\frac{\zeta}{\BareRoot{(XX+YY)}}
\]
and
\[
\operatorname{tang}\varphi=\frac{Y\xi-X\eta}{\zeta}=\frac{\zeta^{\prime}}{\zeta}.
\]
Thus we have
\[
d\varphi=\frac{\zeta Yd\xi-\zeta Xd\eta-(Y\xi-X\eta)d\zeta+\xi\zeta dY-\eta\zeta dX}{(Y\xi-X\eta)^{2}+\zeta\zeta}.
\]
%
\SourceLeaf{439}%
The denominator of this expression is
\[
\begin{aligned}
&=YY\xi\xi-2XY\xi\eta+XX\eta\eta+\zeta\zeta\\
&=-(X\xi+Y\eta)^{2}+(XX+YY)(\xi\xi+\eta\eta)+\zeta\zeta\\
&=-ZZ\zeta\zeta+(1-ZZ)(1-\zeta\zeta)+\zeta\zeta\\
&=1-ZZ
\end{aligned}
\]
or
\[
d\varphi=\frac{\zeta Yd\xi-\zeta Xd\eta+(X\eta-Y\xi)d\zeta-\eta\zeta dX+\xi\zeta dY}{1-ZZ}.
\]

It is easy to verify the identity by expanding:
\[
\begin{aligned}
&\eta\zeta(XX+YY+ZZ)+YZ(\xi\xi+\eta\eta+\zeta\zeta)\\
&=(X\xi+Y\eta+Z\zeta)(Z\eta+Y\zeta)+(X\zeta-Z\xi)(X\eta-Y\xi)
\end{aligned}
\]
and likewise
\[
\begin{aligned}
&\xi\zeta(XX+YY+ZZ)+XZ(\xi\xi+\eta\eta+\zeta\zeta)\\
&=(X\xi+Y\eta+Z\zeta)(X\zeta+Z\xi)+(Y\xi-X\eta)(Y\zeta-Z\eta).
\end{aligned}
\]
We therefore have
\[
\begin{aligned}
\eta\zeta&=-YZ+(X\zeta-Z\xi)(X\eta-Y\xi)\\
\xi\zeta&=-XZ+(Y\xi-X\eta)(Y\zeta-Z\eta).
\end{aligned}
\]

Substituting these, we obtain
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)+\frac{\zeta Yd\xi-\zeta Xd\eta}{1-ZZ}\\
&+\frac{X\eta-Y\xi}{1-ZZ}\{d\zeta-(X\zeta-Z\xi)dX-(Y\zeta-Z\eta)dY\}.
\end{aligned}
\]

Now
\[
\begin{aligned}
XdX+YdY+ZdZ&=0\\
\xi dX+\eta dY+\zeta dZ&=-Xd\xi-Yd\eta-Zd\zeta.
\end{aligned}
\]

Substituting these, we obtain in place of what stands in the parenthesis
\[
d\zeta-Z(Xd\xi+Yd\eta+Zd\zeta).
\]
This gives
%
\SourceLeaf{440}%
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)\\
&+\frac{d\xi}{1-ZZ}\{\zeta Y-\eta XXZ+\xi XYZ\}\\
&-\frac{d\eta}{1-ZZ}\{\zeta X-\eta XYZ+\xi YYZ\}\\
&+d\zeta(\eta X-\xi Y).
\end{aligned}
\]
Since furthermore
\[
\begin{aligned}
\eta XXZ-\xi XYZ&=\eta XXZ+\eta YYZ+\zeta ZYZ\\
&=\eta Z(1-ZZ)+\zeta YZZ\\
\eta XYZ-\xi YYZ&=-\xi XXZ-\zeta XZZ-\xi YYZ\\
&=-\xi Z(1-ZZ)-\zeta XZZ,
\end{aligned}
\]
our entire expression becomes
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)\\
&+(\zeta Y-\eta Z)d\xi+(\xi Z-\zeta X)d\eta+(\eta X-\xi Y)d\zeta.
\end{aligned}
\]

\Needspace{5\baselineskip}
\begin{center}15.\end{center}
\noindent\hspace*{1.2em}The formula obtained is valid in general, whatever the curved line may be. If it is a shortest line, however, the last three terms clearly cancel, and consequently
\[
d\varphi=-\frac{Z}{1-ZZ}(XdY-YdX).
\]
It is easy to see, however, that
\[
\frac{Z}{1-ZZ}(XdY-YdX)
\]
is simply the area of the part of the surface of the auxiliary sphere bounded by the element of the line $L$, the two great circles drawn through its endpoints and $(3)$, and the element thereby cut off from the great circle through $(1)$ and $(2)$. This area is taken as positive when $L$ lies on the same side as $(3)$ with respect to $(1)(2)$ and the direction from $P$ to $P^{\prime}$ is the same as that from $(2)$ to $(1)$, negative when exactly one of these conditions is reversed, and positive again when both are reversed. In other words, it is positive when one traverses the
%
\SourceLeaf{441}%
boundary of the figure $LL^{\prime}P^{\prime}P$ in the same sense as $(1)(2)(3)$, and negative in the opposite sense.
\begin{center}
\GaussFigure{e10-010}{
}

\end{center}
\noindent\hspace*{1.2em}Now consider a finite portion of the line from $L$ to $L^{\prime}$ and call $\varphi$, $\varphi^{\prime}$ the values of the angle at the two endpoints. Then
\[
\varphi^{\prime}=\varphi+\operatorname{Area}LL^{\prime}P^{\prime}P,
\]
where the sign of the area is understood in the same way.

Assume further that countless other shortest lines issue from the starting point on the curved surface. Call $A$ the angle that the first element of an arbitrary one of these lines makes with the first element of the original line, measured leftward. Draw a curved line through the second endpoints of these various curved lines, leaving it undecided for now whether it is a shortest line or not. Suppose now that, for an arbitrary one of these lines, what was $\varphi$, $\varphi^{\prime}$ for the first line is denoted by $\psi$, $\psi^{\prime}$. Then $\psi^{\prime}-\psi$ is similarly represented on the auxiliary sphere by the region $LL^{\prime}P^{\prime}P$, and since evidently $\psi=\varphi-A$, the region is
\[
\begin{aligned}
LL^{\prime}_1P^{\prime}_1P^{\prime}L^{\prime}L&=\psi^{\prime}-\psi-\varphi^{\prime}+\varphi\\
&=\psi^{\prime}-\varphi^{\prime}+A\\
&=LL^{\prime}_1L^{\prime}L+L^{\prime}L^{\prime}_1P^{\prime}_1P^{\prime}.
\end{aligned}
\]
\begin{center}
\GaussFigure{e10-013}{
}
\end{center}
\noindent\hspace*{1.2em}Now if the boundary line is also a shortest line and, taken in its forward direction, makes with $LL^{\prime}$, $LL^{\prime}_1$ the angles $B$, $B_1$, and if for the boundary line at the points $L^{\prime}$, $L^{\prime}_1$ the symbols $\chi$, $\chi_1$ denote what $\varphi$ denoted for $L$ on the line $LL^{\prime}$,
%
\SourceLeaf{442}%
then we have
\[
\begin{aligned}
\chi_1&=\chi+\operatorname{Area}L^{\prime}L^{\prime}_1P^{\prime}_1P^{\prime}\\
\psi^{\prime}-\varphi^{\prime}+A&=LL^{\prime}_1L^{\prime}L+\chi_1-\chi;
\end{aligned}
\]
but
\[
\begin{aligned}
\varphi^{\prime}&=\chi+B\\
\psi^{\prime}&=\chi_1+B_1,
\end{aligned}
\]
hence
\[
B_1-B+A=LL^{\prime}_1L^{\prime}L.
\]
The angles of the triangle $LL^{\prime}L^{\prime}_1$ are evidently
\[
A,\qquad 180^{0}-B,\qquad B_1,
\]
so their sum is
\[
180^{0}+LL^{\prime}_1L^{\prime}L.
\]

The form of the proof will require some modification and explanation if the point $(3)$ lies inside the triangle. In general, however, we conclude:
\begin{quote}
»The sum of the three angles of a triangle formed by shortest lines on any curved surface is equal to the sum of $180^{0}$ and the area of the triangle on the auxiliary sphere. The boundary of the latter triangle is formed by the points $L$ corresponding to the points on the boundary of the first triangle. The area in question is to be regarded as positive or negative according as its boundary is traversed in the same sense as the figure or in the opposite sense«.
\end{quote}
\noindent\hspace*{1.2em}It also follows readily from this that the sum of all the angles of a polygon of $n$ sides that are shortest lines on the curved surface [equals] the sum of $(n-2)180^{0}+$ the area of the polygon on the sphere, etc.

\Needspace{5\baselineskip}
\begin{center}16.\end{center}
\noindent\hspace*{1.2em}If one curved surface can be developed completely onto another, then clearly all lines on the first surface preserve their lengths when transferred to the other, as do the angles formed by the
%
\SourceLeaf{443}%
meeting of two lines. It is therefore clear that lines that were shortest lines on one surface remain shortest lines after transfer. It follows readily that if any polygon formed by shortest lines corresponds, as situated on the first surface, to a figure of zeniths on the auxiliary sphere whose area is $=A$, while the same polygon, as transferred by development onto the second surface, corresponds to a figure of zeniths on the auxiliary sphere whose area becomes $=A^{\prime}$, the equation
\[
A=A^{\prime}
\]
will always hold. Although this proof originally assumes that the figures are bounded by shortest lines, it is readily seen to hold in general, whatever the boundary may be. Indeed, if the theorem is independent of the number of sides, then for any polygon some or all of whose sides are not shortest lines, nothing prevents us from conceiving of another polygon with infinitely many sides, each of which is a shortest line.

It is also clear that every figure retains its area when transferred by development.

\Needspace{6\baselineskip}
We are now concerned with $4$ figures:
\begin{enumerate}
\item[1)] any figure on the first surface,
\item[2)] the figure on the auxiliary sphere corresponding to the zeniths of the first figure,
\item[3)] the figure on the second surface formed by No. $1$ under development,
\item[4)] the figure on the auxiliary sphere corresponding to the zeniths of No. $3$.
\end{enumerate}
\noindent\hspace*{1.2em}From what we have proved, $2$ and $4$ therefore have equal area, as do $1$ and $3$. If these figures are now taken to be infinitesimal, the quotient obtained by dividing $2$ by $1$ is the measure of curvature at the location on the first curved surface, and likewise the quotient of $4$ by $3$ at the location on the second. Hence the important theorem that
\begin{quote}
»in the transfer of surfaces by development, the measure of curvature at each point remains unchanged«.
\end{quote}
\noindent The same therefore holds for the product of the greatest and least radii of curvature.

For the plane, the measure of curvature is evidently everywhere $=0$. From this
%
\SourceLeaf{444}%
we obtain the important theorem that
\begin{quote}
»the measure of curvature vanishes everywhere on any surface that can be developed onto a plane«
\end{quote}
\noindent or that
\[
\left(\frac{\partial\partial z}{\partial x.\partial y}\right)^{2}-\left(\frac{\partial\partial z}{\partial x^{2}}\right)\left(\frac{\partial\partial z}{\partial y^{2}}\right)=0
\]
holds. This criterion is usually derived on other grounds, though, it seems to us, with less clarity than one would wish. It is clear that on any such surface the zeniths of all points cannot fill a region and therefore all lie on a line.

\Needspace{5\baselineskip}
\begin{center}17.\end{center}
\noindent\hspace*{1.2em}From a given point on a curved surface, let countless shortest lines go out on that surface. They are to be distinguished by the angle their first element makes with the first element of one \textls[100]{specified} shortest line. This angle is to be called $\theta$. Further, let $s$ be the length [measured from the given point] of a portion of such a shortest line, and let the endpoints have coordinates $x,y,.z$. Since $\theta$ and $s$ thus belong to a definite point on the curved surface, one may regard $x,y,z$ as functions of $\theta$ and $s$. Let the direction of the element of $s$ correspond on the sphere to the point $\lambda$, whose coordinates are $\xi,\eta,\zeta$, so that the following equations hold
\[
\xi=\frac{\partial x}{\partial s},\qquad\eta=\frac{\partial y}{\partial s},\qquad\zeta=\frac{\partial z}{\partial s}
\]

The endpoints of all shortest lines of the same length $s$ correspond to a curved line whose length may be called $t$. One can evidently regard $t$ as a function of $s$ and $\theta$, and if the direction of the element of $t$ corresponds on the sphere to the point $\lambda^{\prime}$, whose coordinates are $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$, the equations
\[
\xi^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial x}{\partial\theta},\qquad\eta^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial y}{\partial\theta},\qquad\zeta^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial z}{\partial\theta}
\]
hold. It follows that
%
\SourceLeaf{445}%
\[
(\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime})\frac{\partial t}{\partial\theta}=\frac{\partial x}{\partial s}.\frac{\partial x}{\partial\theta}+\frac{\partial y}{\partial s}.\frac{\partial y}{\partial\theta}+\frac{\partial z}{\partial s}.\frac{\partial z}{\partial\theta},
\]
a quantity we shall denote by $u$, which is therefore itself a function of $\theta$ and $s$.

Differentiating with respect to $s$, we find
\[
\begin{aligned}
\frac{\partial u}{\partial s}={}&\frac{\partial\partial x}{\partial s^{2}}.\frac{\partial x}{\partial\theta}+\frac{\partial\partial y}{\partial s^{2}}.\frac{\partial y}{\partial\theta}+\frac{\partial\partial z}{\partial s^{2}}.\frac{\partial z}{\partial\theta}\\
&+\tfrac12\frac{\partial\left\{\left(\frac{\partial x}{\partial s}\right)^{2}+\left(\frac{\partial y}{\partial s}\right)^{2}+\left(\frac{\partial z}{\partial s}\right)^{2}\right\}}{\partial\theta}\\
={}&\frac{\partial\partial x}{\partial s^{2}}.\frac{\partial x}{\partial\theta}+\frac{\partial\partial y}{\partial s^{2}}.\frac{\partial y}{\partial\theta}+\frac{\partial\partial z}{\partial s^{2}}.\frac{\partial z}{\partial\theta},
\end{aligned}
\]
because
\[
\left(\frac{\partial x}{\partial s}\right)^{2}+\left(\frac{\partial y}{\partial s}\right)^{2}+\left(\frac{\partial z}{\partial s}\right)^{2}=1,
\]
and its differential is therefore $=0$.

But since all points [corresponding] to a constant $\theta$ lie on a shortest line, if $L$ denotes the zenith of the point to which $s,\theta$ correspond and the coordinates of $L$ are denoted by $X,Y,Z$, we have
\[
\frac{\partial\partial x}{\partial s^{2}}=\frac{X}{p},\qquad\frac{\partial\partial y}{\partial s^{2}}=\frac{Y}{p},\qquad\frac{\partial\partial z}{\partial s^{2}}=\frac{Z}{p},
\]
where $p$ denotes the radius of curvature. We therefore have
\[
p.\frac{\partial u}{\partial s}=X\frac{\partial x}{\partial\theta}+Y\frac{\partial y}{\partial\theta}+Z\frac{\partial z}{\partial\theta}=\frac{\partial t}{\partial\theta}(X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}).
\]
But
\[
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=\cos L\lambda^{\prime}=0,
\]
because $\lambda^{\prime}$ evidently lies on the great circle whose pole is $L$. We therefore have
\[
\frac{\partial u}{\partial s}=0
\]
or $u$ is independent of $s$ and hence is a function of $\theta$ alone. But for $s=0$ we evidently have $t=0$, $\frac{\partial t}{\partial\theta}=0$, and hence $u=0$. We conclude that in general $u=0$, or
\[
\cos\lambda\lambda^{\prime}=0.
\]
From this follows the beautiful theorem:
%
\SourceLeaf{446}%
\begin{quote}
»If shortest lines of equal length are drawn from a point on the curved surface, they meet the line joining their endpoints everywhere at right angles«.
\end{quote}
\noindent\hspace*{1.2em}One can prove in much the same way that if any curved line is given on the curved surface and shortest lines of equal length are drawn from each of its points on the same side of the given curve and perpendicular to it, the line joining their endpoints is cut by the shortest lines everywhere at right angles. One need only let $\theta$ in the previous derivation denote the length along the given curved line from an arbitrary point. The previous calculations then remain valid, except that the value $u=0$ for $s=0$ now follows from the hypothesis itself.

\Needspace{5\baselineskip}
\begin{center}18.\end{center}
\noindent\hspace*{1.2em}The relations between the quantities in these constructions deserve to be worked out in more detail. First, writing $m$ for $\frac{\partial t}{\partial\theta}$ for brevity, we have
\begin{equation}
\frac{\partial x}{\partial s}=\xi,\qquad\frac{\partial y}{\partial s}=\eta,\qquad\frac{\partial z}{\partial s}=\zeta,\tag{1}
\end{equation}
\begin{equation}
\frac{\partial x}{\partial\theta}=m\xi^{\prime},\qquad\frac{\partial y}{\partial\theta}=m\eta^{\prime},\qquad\frac{\partial z}{\partial\theta}=m\zeta^{\prime},\tag{2}
\end{equation}
\begin{equation}\xi\xi+\eta\eta+\zeta\zeta=1\tag{3}\end{equation}
\begin{equation}\xi^{\prime}\xi^{\prime}+\eta^{\prime}\eta^{\prime}+\zeta^{\prime}\zeta^{\prime}=1\tag{4}\end{equation}
\begin{equation}\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime}=0.\tag{5}\end{equation}
Furthermore,
\begin{equation}XX+YY+ZZ=1\tag{6}\end{equation}
\begin{equation}X\xi+Y\eta+Z\zeta=0\tag{7}\end{equation}
\begin{equation}X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=0\tag{8}\end{equation}
and
\begin{equation}
\left\{\begin{aligned}X&=\zeta\eta^{\prime}-\eta\zeta^{\prime}\\Y&=\xi\zeta^{\prime}-\zeta\xi^{\prime}\\Z&=\eta\xi^{\prime}-\xi\eta^{\prime}\end{aligned}\right.\tag*{[9]}
\end{equation}
%
\SourceLeaf{447}%
\begin{equation}
\left\{\begin{aligned}\xi^{\prime}&=\eta Z-\zeta Y\\\eta^{\prime}&=\zeta X-\xi Z\\\zeta^{\prime}&=\xi Y-\eta X\end{aligned}\right.\tag*{[10]}
\end{equation}
\begin{equation}
\left\{\begin{aligned}\xi&=Y\zeta^{\prime}-Z\eta^{\prime}\\\eta&=Z\xi^{\prime}-X\zeta^{\prime}\\\zeta&=X\eta^{\prime}-Y\xi^{\prime}.\end{aligned}\right.\tag*{[11]}
\end{equation}
\indent Likewise, $\frac{\partial\xi}{\partial s}$, $\frac{\partial\eta}{\partial s}$, $\frac{\partial\zeta}{\partial s}$ are proportional to $X,Y,Z$, and if we set
\[
\frac{\partial\xi}{\partial s}=pX,\qquad\frac{\partial\eta}{\partial s}=pY,\qquad\frac{\partial\zeta}{\partial s}=pZ
\]
where $\frac1p$ will denote the radius of curvature of the line $s$, then
\[
p=X\frac{\partial\xi}{\partial s}+Y\frac{\partial\eta}{\partial s}+Z\frac{\partial\zeta}{\partial s}.
\]
Differentiating (7) with respect to $s$ therefore gives
\[
-p=\xi\frac{\partial X}{\partial s}+\eta\frac{\partial Y}{\partial s}+\zeta\frac{\partial Z}{\partial s}.
\]

It is easy to show that $\frac{\partial\xi^{\prime}}{\partial s}$, $\frac{\partial\eta^{\prime}}{\partial s}$, $\frac{\partial\zeta^{\prime}}{\partial s}$ are also proportional to $X,Y,Z$. Indeed, the values of these quantities are [by 10] also [equal to]
\[
\eta\frac{\partial Z}{\partial s}-\zeta\frac{\partial Y}{\partial s},\qquad\zeta\frac{\partial X}{\partial s}-\xi\frac{\partial Z}{\partial s},\qquad\xi\frac{\partial Y}{\partial s}-\eta\frac{\partial X}{\partial s},
\]
hence
\[
\begin{aligned}
Y\frac{\partial\xi^{\prime}}{\partial s}-X\frac{\partial\eta^{\prime}}{\partial s}&=-\zeta\left(\frac{Y\partial Y}{\partial s}+\frac{X\partial X}{\partial s}\right)+\frac{\partial Z}{\partial s}(Y\eta+X\xi)\\
&=-\zeta\left(\frac{X\partial X+Y\partial Y+Z\partial Z}{\partial s}\right)+\frac{\partial Z}{\partial s}(X\xi+Y\eta+Z\zeta)\\
&=0,
\end{aligned}
\]
and similarly for the others. — We accordingly set
\[
\frac{\partial\xi^{\prime}}{\partial s}=p^{\prime}X,\qquad\frac{\partial\eta^{\prime}}{\partial s}=p^{\prime}Y,\qquad\frac{\partial\zeta^{\prime}}{\partial s}=p^{\prime}Z,
\]
from which we obtain
\[
p^{\prime}=\pm\BareRoot{.\left\{\left(\frac{\partial\xi}{\partial s}\right)^{2}+\left(\frac{\partial\eta}{\partial s}\right)^{2}+\left(\frac{\partial\zeta}{\partial s}\right)^{2}\right\}}
\]
and also
%
\SourceLeaf{448}%
\[
p^{\prime}=X\frac{\partial\xi^{\prime}}{\partial s}+Y\frac{\partial\eta^{\prime}}{\partial s}+Z\frac{\partial\zeta^{\prime}}{\partial s}.
\]

Further [we obtain] by differentiating (8)
\[
-p^{\prime}=\xi^{\prime}\frac{\partial X}{\partial s}+\eta^{\prime}\frac{\partial Y}{\partial s}+\zeta^{\prime}\frac{\partial Z}{\partial s}.
\]
We can, however, find two other expressions for it. For we have
\[
\frac{\partial m\xi^{\prime}}{\partial s}=\frac{\partial\xi}{\partial\theta},
\]
hence [by (8)]
\[
mp^{\prime}=X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta},
\]
[and hence by (7)]
\[
-mp^{\prime}=\xi\frac{\partial X}{\partial\theta}+\eta\frac{\partial Y}{\partial\theta}+\zeta\frac{\partial Z}{\partial\theta}.
\]

After these preparations, we first put $m$ into the form
\[
m=\xi^{\prime}\frac{\partial x}{\partial\theta}+\eta^{\prime}\frac{\partial y}{\partial\theta}+\zeta^{\prime}\frac{\partial z}{\partial\theta}
\]
and differentiate with respect to $s$, which gives\HistoricalNote{*)}{*)}{It is better to differentiate $mm$. [Indeed, we have
\[
mm=\left(\frac{\partial x}{\partial\theta}\right)^{2}+\left(\frac{\partial y}{\partial\theta}\right)^{2}+\left(\frac{\partial z}{\partial\theta}\right)^{2},
\]
hence
\[
\begin{aligned}
m\frac{\partial m}{\partial s}&=\frac{\partial x}{\partial\theta}\frac{\partial\partial x}{\partial\theta\partial s}+\frac{\partial y}{\partial\theta}\frac{\partial\partial y}{\partial\theta\partial s}+\frac{\partial z}{\partial\theta}\frac{\partial\partial z}{\partial\theta\partial s}\\
&=m\xi^{\prime}\frac{\partial\xi}{\partial\theta}+m\eta^{\prime}\frac{\partial\eta}{\partial\theta}+m\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}.\biggr]
\end{aligned}
\]}
\[
\begin{aligned}
\frac{\partial m}{\partial s}={}&\frac{\partial x}{\partial\theta}.\frac{\partial\xi^{\prime}}{\partial s}+\frac{\partial y}{\partial\theta}.\frac{\partial\eta^{\prime}}{\partial s}+\frac{\partial z}{\partial\theta}.\frac{\partial\zeta^{\prime}}{\partial s}\\
&+\xi^{\prime}\frac{\partial\partial x}{\partial s.\partial\theta}+\eta^{\prime}\frac{\partial\partial y}{\partial s.\partial\theta}+\zeta^{\prime}\frac{\partial\partial z}{\partial s.\partial\theta}\\
={}&mp^{\prime}(\xi^{\prime}X+\eta^{\prime}Y+\zeta^{\prime}Z)\\
&+\xi^{\prime}\frac{\partial\xi}{\partial\theta}+\eta^{\prime}\frac{\partial\eta}{\partial\theta}+\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}\\
={}&\xi^{\prime}\frac{\partial\xi}{\partial\theta}+\eta^{\prime}\frac{\partial\eta}{\partial\theta}+\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}.
\end{aligned}
\]
%
\SourceLeaf{449}%
\par\indent Differentiating once more with respect to $s$ and noting that
\[
\frac{\partial\partial\xi}{\partial s\partial\theta}=\frac{\partial(pX)}{\partial\theta}\qquad\text{etc.}
\]
and that
\[
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=0,
\]
we obtain
\[
\begin{aligned}
\frac{\partial\partial m}{\partial s^{2}}={}&p\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)+p^{\prime}\left(X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta}\right)\\
={}&p\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)+mp^{\prime}p^{\prime}\\
={}&-\left(\xi\frac{\partial X}{\partial s}+\eta\frac{\partial Y}{\partial s}+\zeta\frac{\partial Z}{\partial s}\right)\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)\\
&+\left(\xi^{\prime}\frac{\partial X}{\partial s}+\eta^{\prime}\frac{\partial Y}{\partial s}+\zeta^{\prime}\frac{\partial Z}{\partial s}\right)\left(\xi\frac{\partial X}{\partial\theta}+\eta\frac{\partial Y}{\partial\theta}+\zeta\frac{\partial Z}{\partial\theta}\right)\\
={}&\left(\frac{\partial Y}{\partial\theta}\frac{\partial Z}{\partial s}-\frac{\partial Y}{\partial s}\frac{\partial Z}{\partial\theta}\right)X+\left(\frac{\partial Z}{\partial\theta}\frac{\partial X}{\partial s}-\frac{\partial Z}{\partial s}\frac{\partial X}{\partial\theta}\right)Y\\
&+\left(\frac{\partial X}{\partial\theta}\frac{\partial Y}{\partial s}-\frac{\partial X}{\partial s}\frac{\partial Y}{\partial\theta}\right)Z.
\end{aligned}
\]

[If, however, the surface element at the point $x,y,z$
\[
mdsd\theta
\]
is mapped by parallel normals onto the auxiliary sphere of radius $1$, its corresponding region there has area
\[
\begin{aligned}
\Biggl\{&X\left(\frac{\partial Y}{\partial s}\frac{\partial Z}{\partial\theta}-\frac{\partial Y}{\partial\theta}\frac{\partial Z}{\partial s}\right)+Y\left(\frac{\partial Z}{\partial s}\frac{\partial X}{\partial\theta}-\frac{\partial Z}{\partial\theta}\frac{\partial X}{\partial s}\right)\\
&+Z\left(\frac{\partial X}{\partial s}\frac{\partial Y}{\partial\theta}-\frac{\partial X}{\partial\theta}\frac{\partial Y}{\partial s}\right)\Biggr\}dsd\theta;
\end{aligned}
\]
hence the measure of curvature of the surface at the point under consideration is
\[
-\frac1m\frac{\partial\partial m}{\partial s^{2}}.\biggr]
\]
%
\SourceLeaf{450}%
\par\Needspace{9\baselineskip}\begin{center}\textbf{REMARKS.}\end{center}
\noindent\hspace*{1.2em}The communications reproduced on p.\ 397 of this volume, addressed to \textsc{Olbers} and dated 9\ October 1825, show that \textsc{Gauss} began at that time to commit to paper the investigations that form the subject of his \textit{Disquisitiones generales circa superficies curvas} of 1827. The fragment printed above, \textit{Neue allgemeine Untersuchungen über die krummen Flächen}, differs from the \textit{Disquisitiones} in its narrower scope as well as in its method of treatment and the arrangement of the propositions. There \textsc{Gauss} assumes that the rectangular coordinates $x,y,z$ of a point on the surface are represented as functions of any two independent variables $p$ and $q$, whereas here he chooses the geodesic coordinates $s$ and $\theta$ as new variables. Here he first proves that the sum of the three angles of a triangle formed by shortest lines on an arbitrary curved surface differs from $180^{0}$ by the area of the triangle corresponding to it under mapping by parallel normals onto the auxiliary sphere of radius $1$. From this he derives by simple geometric considerations the fundamental theorem that »in the transfer of surfaces by development, the measure of curvature at each point remains unchanged«. In the other work he first shows in \S\ 12 that the measure of curvature can be expressed solely in terms of the three quantities $E,F,G$ and their derivatives with respect to $p$ and $q$, from which the theorem on the preservation of the measure of curvature follows as a corollary. Only much later, in \S\ 20, does he prove the theorem on the angle sum of a geodesic triangle, quite independently of that result.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\pdfbookmark[1]{Developable surfaces}{en10-div-451-0}\SourceLeaf{451}
\begin{center}\large [DEVELOPABLE SURFACES.]\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{1.2em}1825 Dec. 4.\quad Reflection on the theory of developable surfaces has furnished us with the following elegant analytical theorem.

If $z$ is such a function of $x,y$ that
\[
\frac{\partial\partial z}{\partial x^2}.\frac{\partial\partial z}{\partial y^2}
=\left(\frac{\partial\partial z}{\partial x\partial y}\right)^2,
\]
\noindent then in place of $x,y$ two other variable quantities $t,u$ can be introduced, so that $x,y,z$, expressed as functions of $t,u$, are linear functions with respect to $u$. Indeed, for $u$ any linear function of $x,y,z$ may be chosen.

\Needspace{7\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, July 1828.\end{center}
\noindent\hspace*{1.2em}. . . . . The translation of the article in the Göttingischen Gelehrten Anzeigen about my treatise on curved surfaces is, as \textsc{Schumacher} told me, by \textsc{Baily}. He also told me of the attack by p.\ \textsc{Fayolles} and wished to receive something that \textsc{Baily} could use
%
\SourceLeaf{452}%
in reply. I told him that a \textls[140]{geometer} needed only a hint to see the inadequacy of \textsc{Monge}'s purported proof. Indeed, the concept of a surface developable onto a plane evidently contains \textls[140]{nothing} beyond the fact that each element of one surface fits the corresponding element of the other in size and shape. Yet there is \textls[140]{nothing whatsoever} in it about the existence of \textls[140]{straight lines} that lie wholly in the former surface and along which alone it may be folded. In all the purported proofs known to me before mine, the existence of such straight lines was simply \mbox{smuggled in . . . . . . .}

%
\clearpage
\pdfbookmark[1]{On the theory of the measure of curvature}{en10-div-453-0}\SourceLeaf{453}
\begin{center}\large [ON THE THEORY OF THE MEASURE OF CURVATURE.]\end{center}
\noindent\hspace*{1.2em}The equation expressing the condition for
\[
pdx^2+2qdxdy+rdy^2
\]
\noindent to be the pure product of two exact differentials is as follows:
\[
\begin{aligned}
0={}&2(qq-pr)\left(\frac{\partial\partial p}{\partial y^2}
-2\frac{\partial\partial q}{\partial x\partial y}
+\frac{\partial\partial r}{\partial x^2}\right)\\
&+p\left(\frac{\partial p}{\partial y}.\frac{\partial r}{\partial y}
-2\frac{\partial q}{\partial x}.\frac{\partial r}{\partial y}
+\frac{\partial r}{\partial x}.\frac{\partial r}{\partial x}\right)\\
&+q\left(\frac{\partial p}{\partial x}.\frac{\partial r}{\partial y}
-\frac{\partial p}{\partial y}.\frac{\partial r}{\partial x}
+4\frac{\partial q}{\partial x}.\frac{\partial q}{\partial y}\right.\\
&\qquad\left.-2\frac{\partial q}{\partial x}.\frac{\partial r}{\partial x}
-2\frac{\partial p}{\partial y}.\frac{\partial q}{\partial y}\right)\\
&+r\left(\frac{\partial p}{\partial x}.\frac{\partial r}{\partial x}
-2\frac{\partial p}{\partial x}.\frac{\partial q}{\partial y}
+\frac{\partial p}{\partial y}.\frac{\partial p}{\partial y}\right).
\end{aligned}
\]

\Needspace{9\baselineskip}
\begin{center}\textbf{REMARKS.}\end{center}
\noindent\hspace*{1.2em}After \textsc{Gauss} had derived the expression for the measure of curvature of a surface, first on the assumption that the square of the line element has the form
\[
dS^2=mm(dt^2+du^2)
\]
\noindent (pp.\ 381 and 385 of this volume), and then on the assumption of geodesic coordinates for which it becomes
\[
dS^2=ds^2+mmd\theta^2
\]
\noindent (pp.\ 407 and 442 of this volume), he arrived, as the preceding note from a handbook shows, at the numerator of the expression for the measure of curvature in \textls[140]{arbitrary} coordinates by reasoning that the measure of curvature vanishes for surfaces developable onto the plane. The complete formula for the measure of curvature is then derived in the same handbook in the same way as in \S\ 11 of the \textit{Disquisitiones generales circa superficies curvas}, so it seemed unnecessary to publish these calculations. Immediately afterwards, in the same handwriting and ink, follows the note printed on pages 447 to 448, \textit{Most general solution of the problem of developing surfaces.}
\begin{flushright}\textsc{Stäckel}.\end{flushright}

%
\clearpage
\pdfbookmark[1]{Most general solution of the problem of developing surfaces}{en10-div-454-0}\SourceLeaf{454}
\begin{center}\large [MOST GENERAL SOLUTION\\OF THE PROBLEM OF DEVELOPING SURFACES.]\end{center}
\noindent\hspace*{1.2em}The fully general solution of the problem of developing surfaces is as follows:

1) The nature of a curved surface is specified by representing $z$ as a finite function of $x,y$. Let differentiation give
\[
dz=pdx+qdy.
\]

2) Set
\[
t=\frac{1}{\BareRoot{(pp+qq+1)}}
\]
\noindent and assume that differentiation of an arbitrary function of $t,T$ gives
\[
udt+UdT,
\]
\noindent where $u,U$ will be given functions of $t$ and $T$.

Thus by elimination $T,U$ become functions of $t,u$ and, if
\[
\operatorname{tang}u=\frac{q}{p}
\]
\noindent is set, functions of $x$ and $y$.

3) Now set
\[
\frac{Q}{P}=\operatorname{tang}U,\qquad
T\BareRoot{(1+PP+QQ)}=1,
\]
\noindent and $P,Q$ will become functions of $x$ and $y$.

%
\SourceLeaf{455}
\par
4) We still have the equation
\[
dZ=PdX+QdY
\]
\noindent to integrate, for which
\[
dZ^2+dX^2+dY^2=dz^2+dx^2+dy^2
\]
\noindent must also be set.

\Needspace{9\baselineskip}
\begin{center}\textbf{REMARKS.}\end{center}
\noindent\hspace*{1.2em}If we regard the coordinates of two corresponding points $P$ and $P^{\prime}$ on surfaces $S$ and $S^{\prime}$ that can be developed onto one another as functions of two independently varying variables $p,q$, then the quadratic differential expression
\[
dx^2+dy^2+dz^2=dx^{\prime2}+dy^{\prime2}+dz^{\prime2}=Edp^2+2Fdpdq+Gdq^2
\]
\noindent represents the square of the line element of these surfaces. If we consider at the same time the two spherical images of these surfaces on the unit sphere, denote by $\xi,\eta,\zeta$ the coordinates of the image of $P$ and by $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$ the corresponding coordinates of the image of $P^{\prime}$, and determine the squares of the line elements of these images from the equations
\[
\begin{array}{ll}
\xi=\sqrt{1-\zeta^2}\cos u,&\eta=\sqrt{1-\zeta^2}\sin u,\\[4pt]
\xi^{\prime}=\sqrt{1-\zeta^{\prime2}}\cos u^{\prime},&\eta^{\prime}=\sqrt{1-\zeta^{\prime2}}\sin u^{\prime},
\end{array}
\]
\noindent then we obtain:
\[
\begin{aligned}
d\xi^2+d\eta^2+d\zeta^2&=\frac{d\zeta^2}{1-\zeta^2}+(1-\zeta^2)du^2\\[5pt]
d\xi^{\prime2}+d\eta^{\prime2}+d\zeta^{\prime2}&=\frac{d\zeta^{\prime2}}{1-\zeta^{\prime2}}+(1-\zeta^{\prime2})du^{\prime2}.
\end{aligned}
\]

\noindent If we introduce the quantities $\zeta,\zeta^{\prime}$ as the variables that determine the position of $P$ and $P^{\prime}$ on $S$ and $S^{\prime}$, the following three equations result:
\[
dx^2+dy^2+dz^2=dx^{\prime2}+dy^{\prime2}+dz^{\prime2}=Ed\zeta^2+2Fd\zeta d\zeta^{\prime}+Gd\zeta^{\prime2}
\]
\[
\begin{aligned}
d\xi^2+d\eta^2+d\zeta^2
&=\frac{d\zeta^2}{1-\zeta^2}+(1-\zeta^2)\left[\frac{\partial u}{\partial\zeta}d\zeta+\frac{\partial u}{\partial\zeta^{\prime}}d\zeta^{\prime}\right]^2\\
&=\mathfrak{E}d\zeta^2+2\mathfrak{F}d\zeta d\zeta^{\prime}+\mathfrak{G}d\zeta^{\prime2}
\end{aligned}
\]
\[
\begin{aligned}
d\xi^{\prime2}+d\eta^{\prime2}+d\zeta^{\prime2}
&=\frac{d\zeta^{\prime2}}{1-\zeta^{\prime2}}+(1-\zeta^{\prime2})\left[\frac{\partial u^{\prime}}{\partial\zeta}d\zeta+\frac{\partial u^{\prime}}{\partial\zeta^{\prime}}d\zeta^{\prime}\right]^2\\
&=\mathfrak{E}^{\prime}d\zeta^2+2\mathfrak{F}^{\prime}d\zeta d\zeta^{\prime}+\mathfrak{G}^{\prime}d\zeta^{\prime2}.
\end{aligned}
\]

\noindent If $k$ denotes the value of the measure of curvature at the point $P$ on $S$ or at the point $P^{\prime}$ on $S^{\prime}$, the following relations also hold:
\[
\mathfrak{E}\mathfrak{G}-\mathfrak{F}^2=k^2(EG-F^2)=\mathfrak{E}^{\prime}\mathfrak{G}^{\prime}-\mathfrak{F}^{\prime2},
\]

%
\SourceLeaf{456}%
\noindent which, after using the values denoted by $\mathfrak{E},\mathfrak{F},\mathfrak{G}$ and $\mathfrak{E}^{\prime},\mathfrak{F}^{\prime},\mathfrak{G}^{\prime}$, lead to the following equation:
\[
\left(\frac{\partial u}{\partial\zeta^{\prime}}\right)^2=\left(\frac{\partial u^{\prime}}{\partial\zeta}\right)^2.
\]

\noindent Accordingly, the linear differential expression
\[
ud\zeta\pm u^{\prime}d\zeta^{\prime}=d\varphi
\]
\noindent represents the total differential of a function $\varphi$ of the variables $\zeta,\zeta^{\prime}$. This property can, however, hold for any two surfaces $S$ and $S^{\prime}$ that can be developed onto one another only if the lower sign is taken. With the opposite assumption, when $S$ coincides with $S^{\prime}$, the product $2ud\zeta$ would have to be a total differential for every surface, a circumstance that occurs only for developable surfaces.

The foregoing equation contains the starting point chosen by \textsc{Gauss} in No.\ 2 for the general solution of the problem of deformation.

This equation holds for any two surfaces $S$ and $S^{\prime}$ that can be developed onto one another, but \textls[140]{not only} for such surfaces.

How \textsc{Gauss} intended to use it for this general solution is not immediately clear from No.\ 4 of the note. This question calls for further detailed investigation of the properties of the function $\varphi$ to be chosen in the particular case.
\begin{flushright}\textsc{Weingarten}.\end{flushright}

%
\clearpage
\pdfbookmark[1]{Simplest derivation of the fundamental theorem concerning shortest lines on surfaces of revolution}{en10-div-457-0}\SourceLeaf{457}
\begin{center}\large SIMPLEST DERIVATION OF THE\\FUNDAMENTAL THEOREM\end{center}
\begin{center}CONCERNING\end{center}
\begin{center}\large THE SHORTEST LINES ON SURFACES OF REVOLUTION.\end{center}
\begin{center}\begin{tabular}{lp{.73\linewidth}}
$P,P^{\prime}$ & two points on such a surface\\
$r$ & length of the shortest line between $P$ and $P^{\prime}$\\
$A,A^{\prime}$ & its azimuths at $P$ and $P^{\prime}$,\\
& the latter reckoned from east to west\\
$\varphi,\lambda;\ \varphi^{\prime},\lambda^{\prime}$ & latitude and longitude of the points $P,P^{\prime}$\\
$\rho,\rho^{\prime}$ & radii of the parallels through $P$ and $P^{\prime}$\\
$R,R^{\prime}$ & radii of curvature of the meridians at these points.
\end{tabular}\end{center}
\noindent $r+dr,\ \varphi+d\varphi,\ \lambda+d\lambda,\ \varphi^{\prime}+d\varphi^{\prime},\ \lambda^{\prime}+d\lambda^{\prime}$ are the values taken by $r,\varphi,\lambda,\varphi^{\prime},\lambda^{\prime}$ when two other points infinitely close to them are substituted for $P,P^{\prime}$.

We then have
\[
dr=R\cos A.d\varphi-R^{\prime}\cos A^{\prime}.d\varphi^{\prime}-\rho\sin A.d\lambda+\rho^{\prime}\sin A^{\prime}.d\lambda^{\prime}.
\]
\noindent But evidently $dr=0$ when the conditions
\[
d\varphi=0,\qquad d\varphi^{\prime}=0,\qquad d\lambda^{\prime}=d\lambda
\]
\noindent are imposed. Thus
\[
\rho\sin A=\rho^{\prime}\sin A^{\prime}.
\]
\begin{flushright}Q. E. D.\end{flushright}
\Needspace{7\baselineskip}
\begin{center}\textbf{REMARK.}\end{center}
\noindent\hspace*{1.2em}The preceding note, which is found in a handbook, probably dates from the early forties.
\begin{flushright}\textsc{Stäckel}.\end{flushright}

%
\clearpage
\pdfbookmark[1]{Elementary derivation of a theorem of spherical trigonometry first stated by Legendre}{en10-div-458-0}\SourceLeaf{458}
\begin{center}Journal für die reine und angewandte Mathematik edited by \textsc{Crelle}.\\
Vol. 22. p. 96.\quad Berlin 1841.\end{center}
\begin{center}\textit{Elementary derivation of a theorem of spherical trigonometry that} \textsc{Legendre} \textit{first stated.}\end{center}
\noindent\hspace*{1.2em}Spherical triangles with small sides may be treated as plane triangles if each spherical angle is diminished by one third of the total spherical excess. The validity of this procedure can be demonstrated in an entirely elementary way as follows.

If we denote the total spherical excess of a spherical triangle by $3\omega$, its three sides by $a,b,c$ and the opposite spherical angles by $A+\omega,B+\omega,C+\omega$, two familiar formulas of spherical trigonometry take the following form:
\[
\begin{aligned}
\sin\tfrac12 a^2&=\frac{\sin\tfrac32\omega\sin(A-\tfrac12\omega)}{\sin(B+\omega)\sin(C+\omega)}\\[5pt]
\cos\tfrac12 a^2&=\frac{\sin(B-\tfrac12\omega)\sin(C-\tfrac12\omega)}{\sin(B+\omega)\sin(C+\omega)},
\end{aligned}
\]
\noindent Combining them gives
\[
\frac{\sin\tfrac12 a^6}{\cos\tfrac12 a^2}
=\frac{\sin\tfrac32\omega^3\sin(A-\tfrac12\omega)^3}
{\sin(B+\omega)^2\sin(B-\tfrac12\omega)\sin(C+\omega)^2\sin(C-\tfrac12\omega)}.
\]
\noindent In the same way we obtain
\[
\frac{\sin\tfrac12 b^6}{\cos\tfrac12 b^2}
=\frac{\sin\tfrac32\omega^3\sin(B-\tfrac12\omega)^3}
{\sin(A+\omega)^2\sin(A-\tfrac12\omega)\sin(C+\omega)^2\sin(C-\tfrac12\omega)}.
\]

%
\SourceLeaf{459}
\noindent Dividing these two equations by one another and then taking the square root gives
\[
\frac{\sin\tfrac12 a^3}{\cos\tfrac12 a}.\frac{\cos\tfrac12 b}{\sin\tfrac12 b^3}
=\frac{\sin(A+\omega)\sin(A-\tfrac12\omega)^2}{\sin(B+\omega)\sin(B-\tfrac12\omega)^2}.
\]
\noindent This equation can also be put in the form
\[
\frac ab=\frac{\sin A}{\sin B}.\mkern6mu{}^3\mkern-4mu\BareRoot{D},
\]
\Needspace{10\baselineskip}
\noindent where $D$ is written in place of
\[
\begin{aligned}
&\frac{a^3\cos\tfrac12 a}{8\sin\tfrac12 a^3}.\frac{8\sin\tfrac12 b^3}{b^3\cos\tfrac12 b}\, .\\[5pt]
&\quad\frac{\sin(A+\omega)\sin(A-\tfrac12\omega)^2}{\sin A^3}.\frac{\sin B^3}{\sin(B+\omega)\sin(B-\tfrac12\omega)^2}
\end{aligned}
\]
\noindent for brevity.

This formula is rigorously exact. But it is immediately apparent that if $a,b,c$ are very small and are regarded as quantities of the first order, each of the four factors of which $D$ is composed differs from unity only by quantities of the fourth order.

This subject is treated according to more general principles and extended to triangles formed by shortest lines on arbitrary curved surfaces in my \textit{Disquisitiones generales circa superficies curvas.}

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\providecommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\DittoPair}{,,}
\GaussNewcommand{\IndexHeading}[1]{\par\Needspace{6\baselineskip}\medskip\begin{center}\bfseries #1\end{center}}
\GaussNewcommand{\IndexSubheading}[1]{\par\Needspace{3\baselineskip}\noindent\textit{#1}\par\smallskip}
\def\IndexZero{0}\GaussNewcommand{\IndexLeft}[1]{\def\IndexValue{#1}\ifx\IndexValue\IndexZero\leftskip=0pt\else\setlength{\leftskip}{#1}\fi}
\GaussNewcommand{\IndexRow}[5]{\par\noindent\begin{minipage}{\linewidth}\raggedright\IndexLeft{#1}\hangindent=1em\noindent #2\nobreak\hspace{.4em}\hfill\mbox{#3\quad\makebox[2.5em][c]{#4}\makebox[2em][r]{#5}}\par\end{minipage}\par\smallskip}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Remarks on Volume VIII}{en11-div-460-0}\hypertarget{en11-div-460-0}{}\zlabel{en11-div-460-0}\SourceLeaf{460}
\begin{center}\Large\bfseries REMARKS ON THE EIGHTH VOLUME.\end{center}

This eighth volume of \textsc{Gauss}'s Works supplements the first three volumes and the fourth volume, with the exception of its geodetic part. Its contents are as follows.

The divisions \textit{Arithmetic, Analysis} and \textit{Numerical Calculation} contain a series of individual notes and papers subsequently found among \textsc{Gauss}'s papers.

The \textit{Theory of Probability} division chiefly contains a number of documents on the discovery of the method of least squares.

The \textit{Geometry} divisions contain notes and letters on the foundations of geometry, Geometria situs, theorems and problems of elementary geometry, the application of complex quantities to geometry, and the theory of curved surfaces.

The divisions \textit{Arithmetic and Algebra} and \textit{Analysis and Theory of Functions} were edited by Mr. \textsc{Fricke} in Braunschweig, the divisions \textit{Numerical Calculation} and \textit{Theory of Probability} by Messrs. \textsc{Börsch} and \textsc{Krüger} in Potsdam, and the \textit{geometrical} divisions by Mr. \textsc{Stäckel} in Kiel. The note \textit{Allgemeinste Auflösung des Problems der Abwickelung der Flächen} (pages 447 to 449) was edited by Mr. \textsc{Weingarten} in Charlottenburg.

Mr. \textsc{Brendel} in Göttingen was responsible for the general editorship.

\textsc{Schering}, who had intended to add a supplementary volume to the fourth volume, left a number of preparatory materials, chiefly copies from the papers and correspondence, which could be used in preparing this edition.\hfill\mbox{\textsc{F. Klein.}}

\clearpage\pdfbookmark[0]{Corrections and additions}{en11-div-461-0}\hypertarget{en11-div-461-0}{}\zlabel{en11-div-461-0}\SourceLeaf{461}
\begin{center}\Large\bfseries CORRECTIONS AND ADDITIONS.\end{center}

\noindent In the footnote on page 20, replace »Band 9« with »Band X«.

\medskip
\noindent\begin{tabular}{@{}l@{\ }c@{\ }c@{\ }c@{\ }c@{\ }c@{\ }l@{\ }c@{\ }l@{}}
Page 69&in&the&heading&insert&before&»12. December 1813«&the word&»Göttingen«.\\[.6em]
Page 90&\DittoPair&\DittoPair&\DittoPair&\DittoPair&\DittoPair&»18. December 1811«&\DittoPair&»Göttingen«.
\end{tabular}

\begingroup\fontsize{10}{12}\selectfont
\clearpage\pdfbookmark[0]{Contents}{en11-div-462-0}\hypertarget{en11-div-462-0}{}\zlabel{en11-div-462-0}\SourceLeaf{462}
\begin{center}\Large\textls[200]{CONTENTS.}\par\medskip\large GAUSS'S WORKS VOLUME VIII. SUPPLEMENTS TO VOLUMES I—IV.\end{center}
\IndexHeading{ARITHMETIC AND ALGEBRA.}
\IndexSubheading{Posthumous Papers.}
\IndexRow{0}{Two Notes on Solving the Congruence $xx+yy+zz\equiv0\ (\mathrm{mod.}\,p)$}{.\,.\,.\,.\,.}{Page}{3}
\IndexRow{0}{Notes on Cubic and Biquadratic Residues}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{5}
\IndexRow{0}{On the Theory of Cubic Residues}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{15}
\IndexRow{0}{Fragments on the Theory of Algebraic Integers That Can Be Formed from a Cube Root}{}{—}{21}
\IndexRow{0}{A New Form of the Proof of the Irrationality of the Tangents of Rational Arcs}{.\,.\,.\,.}{—}{27}
\IndexRow{0}{Note on Solving a Special System of Linear Equations}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{30}
\IndexRow{0}{Mechanical Theorem on the Roots of a Polynomial $f(x)$ and of Its Derivative $f^{\prime}(x)$}{}{—}{32}
\IndexHeading{ANALYSIS AND THEORY OF FUNCTIONS.}
\IndexSubheading{Posthumous Papers.}
\IndexRow{0}{De integratione formulae differentialis $(1+n\cos\varphi)^{\nu}d\varphi$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{35}
\IndexRow{0}{Proof of a Theorem Stated by \textsc{Euler} on Exact Differential Expressions}{.\,.\,.\,.\,.}{—}{65}
\IndexRow{0}{Four Notes on the Inversion of Power Series}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{69}
\IndexRow{0}{New Proof of \textsc{Lagrange}'s Theorem}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\IndexRow{0}{\textsc{Lagrange}'s Theorem, Derived in the Clearest Possible Way}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{80}
\IndexRow{0}{Expansion of $\dfrac{1}{(h-\cos\varphi)^{\frac32}}$ in the Series $A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+\text{etc.}$}{.\,.\,.\,.}{—}{84}
\IndexRow{0}{A Beautiful Theorem in the Theory of Probability}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{88}
\IndexRow{0}{On the Nature and Definition of Functions}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{90}
\IndexRow{0}{Investigations on the Transcendental Functions Arising from the Integral $\displaystyle\int\dfrac{dx}{\sqrt{1+x^3}}$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{93}
\IndexRow{0}{Inversion of the Elliptic Integral of the First Kind}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{96}
\IndexRow{0}{Theorema elegantissimum [concerning the arithmetic-geometric mean]}{.\,.\,.\,.\,.\,.}{—}{98}
\IndexRow{0}{Three Fragments on Elliptic Modular Functions}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{99}
\IndexRow{0}{Further Fragments on the Pentagramma mirificum}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{106}

\clearpage\SourceLeaf{463}
\IndexHeading{NUMERICAL CALCULATION.}
\IndexSubheading{Review.}
\IndexRow{0}{\textsc{Leonelli}, Logarithmische Supplemente}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{121}
\IndexSubheading{Posthumous Papers.}
\IndexRow{0}{Instructions for Finding the Logarithm of the Sine of a Small Arc}{.\,.\,.\,.\,.}{—}{128}
\IndexRow{0}{Interpolation of the Cotangents and Cosecants of Small Arcs}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\IndexRow{0}{Worked Calculation. Given $A=p\cos P$, $B=p\sin P$, Find $p$ and $P$}{.\,.\,.\,.\,.\,.\,.}{—}{130}
\IndexHeading{THEORY OF PROBABILITY.}
\IndexSubheading{Posthumous Papers and Correspondence.}
\IndexRow{0}{Two Problems in the Theory of Probability}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{133}
\IndexRow{0}{On the History of the Discovery of the Method of Least Squares}{.\,.\,.\,.\,.\,.\,.\,.}{—}{136}
\IndexRow{0}{Critical Remarks on the Method of Least Squares}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{142}
\IndexRow{0}{Minor Contributions to the Method of Least Squares}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{149}
\IndexRow{0}{A Fitting Formula for Mortality Tables}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{155}
\IndexHeading{FOUNDATIONS OF GEOMETRY.}
\IndexSubheading{Reviews, Posthumous Papers and Correspondence.}
\IndexRow{0}{On the First Principles of Geometry\quad \textsc{Gauss} to \textsc{Bolyai} 1799 Dec. 16.}{.\,.\,.\,.\,.\,.}{—}{159}
\IndexRow{\widthof{On the First Principles of Geometry\quad}}{\textsc{Gauss} to \textsc{Bolyai} 1804 Nov. 25.}{.\,.\,.\,.\,.\,.}{—}{160}
\IndexRow{0}{Some Propositions Concerning the First Principles of Geometry (\textit{Posthumous Papers})}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{163}
\IndexRow{0}{On the Theory of Parallel Lines.\quad \textsc{Gauss} to \textsc{Olbers} 1806 July 30.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{165}
\IndexRow{\widthof{On the Theory of Parallel Lines.\quad}}{From \textsc{Schumacher}'s Diary 1808 Nov.}{.\,.\,.\,.\,.\,.}{—}{165}
\IndexRow{\widthof{On the Theory of Parallel Lines.\quad}}{Ideas (\textit{Posthumous Papers} 1813)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{166}
\IndexRow{0}{\textsc{Legendre}'s Theory of Parallels:\quad \textsc{Gerling} to \textsc{Gauss} 1816 March 11.}{.\,.\,.\,.\,.\,.\,.}{—}{167}
\IndexRow{\widthof{\textsc{Legendre}'s Theory of Parallels:\quad}}{\textsc{Gauss} to \textsc{Gerling} 1816 April 11.}{.\,.\,.\,.\,.\,.\,.}{—}{168}
\IndexRow{0}{\textsc{Schwab}, Commentatio in primum elementorum Euclidis librum; \textsc{Metternich}, Vollständige Theorie der Parallellinien (\textit{Review} 1816 April 20.)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{170}
\IndexRow{0}{Transcendental Trigonometry.\quad \textsc{Wachter} to \textsc{Gauss} 1816 Dec. 12.}{.\,.\,.\,.\,.\,.\,.\,.}{—}{175}
\IndexRow{\widthof{Transcendental Trigonometry.\quad}}{\textsc{Gauss} to \textsc{Olbers} 1817 April 28.}{.\,.\,.\,.\,.\,.\,.\,.}{—}{177}
\IndexRow{0}{Astral Geometry:\quad \textsc{Gerling} to \textsc{Gauss} 1818 July 23.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{178}
\IndexRow{\widthof{Astral Geometry:\quad}}{\textsc{Gauss} to \textsc{Gerling} 1818 Aug. 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{179}
\IndexRow{\widthof{Astral Geometry:\quad}}{\textsc{Gerling} to \textsc{Gauss} 1819 Jan. 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{179}
\IndexRow{\widthof{Astral Geometry:\quad}}{\textsc{Gauss} to \textsc{Gerling} 1819 March 16.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{181}
\IndexRow{0}{\textsc{Müller}, Theorie der Parallelen (\textit{Review} 1822 Oct. 28.)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{183}
\IndexRow{0}{On the Theory of Parallels:\quad \textsc{Gauss} to \textsc{Taurinus} 1824 Nov. 8.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{186}
\IndexRow{\widthof{On the Theory of Parallels:\quad}}{\textsc{Gauss} to \textsc{Olbers} 1827 May 3.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{188}
\IndexRow{\widthof{On the Theory of Parallels:\quad}}{\textsc{Gauss} to \textsc{Schumacher} 1827 Oct. 11.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{189}
\IndexRow{0}{On the Angles of the Triangle (\textit{Posthumous Papers})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{190}
\IndexRow{0}{On the Theory of the Straight Line and the Plane (\textit{Posthumous Papers})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{193}
\IndexRow{0}{On the First Principles of Geometry:\quad \textsc{Gauss} to \textsc{Bessel} 1829 Jan. 27.}{.\,.\,.\,.\,.\,.}{—}{200}
\IndexRow{\widthof{On the First Principles of Geometry:\quad}}{\textsc{Bessel} to \textsc{Gauss} 1829 Feb. 10.}{.\,.\,.\,.\,.\,.}{—}{201}
\IndexRow{\widthof{On the First Principles of Geometry:\quad}}{\textsc{Gauss} to \textsc{Bessel} 1830 April 9.}{.\,.\,.\,.\,.\,.\,.}{—}{201}
\IndexRow{0}{On the Theory of Parallel Lines (\textit{Posthumous Papers} 1831)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{202}

\clearpage\SourceLeaf{464}
\IndexRow{0}{On the Theory of Parallels:\quad \textsc{Schumacher} to \textsc{Gauss} 1831 May 3.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{210}
\IndexRow{\widthof{On the Theory of Parallels:\quad}}{\textsc{Gauss} to \textsc{Schumacher} 1831 May 17.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{212}
\IndexRow{\widthof{On the Theory of Parallels:\quad}}{\textsc{Schumacher} to \textsc{Gauss} 1831 May 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{213}
\IndexRow{\widthof{On the Theory of Parallels:\quad}}{\textsc{Schumacher} to \textsc{Gauss} 1831 June 29.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{214}
\IndexRow{\widthof{On the Theory of Parallels:\quad}}{\textsc{Gauss} to \textsc{Schumacher} 1831 July 12.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{215}
\IndexRow{\widthof{On the Theory of Parallels:\quad}}{\textsc{Schumacher} to \textsc{Gauss} 1831 July 19.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{218}
\IndexRow{0}{\textsc{Johann Bolyai}'s Appendix:\quad \textsc{Gauss} to \textsc{Gerling} 1832 Feb. 14.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{220}
\IndexRow{\widthof{\textsc{Johann Bolyai}'s Appendix:\quad}}{\textsc{Gauss} to \textsc{W. von Bolyai} 1832 March 6.}{.\,.\,.\,.\,.\,.\,.}{—}{220}
\IndexRow{0}{On Astral Geometry (\textit{Posthumous Papers} 1832)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{226}
\IndexRow{0}{\textsc{Lübsen}'s Theory of Parallels:\quad \textsc{Schumacher} to \textsc{Gauss} 1835 Dec. 31.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{230}
\IndexRow{\widthof{\textsc{Lübsen}'s Theory of Parallels:\quad}}{\textsc{Gauss} to \textsc{Schumacher} 1836 Jan. 2.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{230}
\IndexRow{0}{Volume Determinations in Non-Euclidean Geometry (\textit{Letter} 1841 and \textit{Posthumous Papers})}{.}{—}{232}
\IndexRow{0}{\textsc{Bolyai} and \textsc{Lobatschewsky} (\textit{Letters} 1843—1846)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{234}
\IndexRow{0}{Congruence and Symmetry (\textit{Letters} 1813 and 1844—1846)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{240}
\IndexRow{0}{Theorem from Spherology (\textit{Posthumous Papers})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{250}
\IndexRow{0}{Spherical and Non-Euclidean Geometry (\textit{Posthumous Papers})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{255}
\IndexRow{0}{On the Sum of the Exterior Angles of a Polygon:\quad \textsc{Gauss} to \textsc{Gerling} 1846 Oct. 2.}{.\,.\,.}{—}{266}
\IndexRow{0}{Metaphysics of Geometry (\textit{From} \textsc{Sartorius von Waltershausen}, \textit{Gauss zum Gedächtniss})}{}{—}{267}
\IndexHeading{GEOMETRIA SITUS.}
\IndexSubheading{Posthumous Papers.}
\IndexRow{0}{On Geometria Situs}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{271}
\IndexRow{0}{On the Geometry of Position, for Two Spatial Dimensions}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{282}
\IndexHeading{PROBLEMS AND THEOREMS BELONGING TO ELEMENTARY GEOMETRY.}
\IndexSubheading{Posthumous Papers and Correspondence.}
\IndexRow{0}{On Spherical Trigonometry}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{289}
\IndexRow{0}{Locus of the Apex of a Spherical Triangle on a Given Base with a Given Area}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{292}
\IndexRow{0}{On \textsc{Möbius}'s Barycentric Calculus}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{295}
\IndexHeading{USE OF COMPLEX QUANTITIES IN GEOMETRY.}
\IndexSubheading{Posthumous Papers and Correspondence.}
\IndexRow{0}{The Triangle}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{303}
\IndexRow{0}{\textsc{Pothenot}'s Problem and the Quadrilateral}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{307}
\IndexRow{0}{The Circle}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{335}
\IndexRow{0}{The Conic Sections}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{339}
\IndexRow{0}{Projection of the Cube}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{345}
\IndexRow{0}{Geometric Aspect of Ternary Forms}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{348}
\IndexRow{0}{The Sphere}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{351}
\IndexRow{0}{Mutations of Space}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{357}

\clearpage\SourceLeaf{465}
\IndexHeading{THEORY OF CURVED SURFACES.}
\IndexSubheading{Posthumous Papers and Correspondence.}
\IndexRow{0}{Praecepta generalissima pro inveniendis centris circuli osculantis ad quodvis curvae datae punctum datum}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{365}
\IndexRow{0}{The Surface of the Ellipsoid}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{367}
\IndexRow{0}{Conformal Mapping. Measure of Curvature}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{370}
\IndexRow{0}{Area-Preserving Map from One Plane to Another}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{373}
\IndexRow{0}{State of My Investigation into the Transformation of Surfaces 1822 Dec. 13.}{.\,.\,.\,.\,.}{—}{374}
\IndexRow{0}{Lateral Curvature}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{386}
\IndexRow{0}{Generalization of \textsc{Legendre}'s Theorem}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{397}
\IndexRow{0}{On the Transformation of Surfaces}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{405}
\IndexRow{0}{New General Investigations of Curved Surfaces}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{408}
\IndexRow{0}{Developable Surfaces}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{444}
\IndexRow{0}{On the Theory of the Measure of Curvature}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{446}
\IndexRow{0}{Most General Solution to the Problem of Developing Surfaces}{.\,.\,.\,.\,.\,.\,.\,.}{—}{447}
\IndexRow{0}{Simplest Derivation of the Fundamental Theorem Concerning Shortest Lines on Surfaces of Revolution}{}{—}{450}
\IndexSubheading{Paper.}
\IndexRow{0}{Elementary Derivation of a Theorem of Spherical Trigonometry First Stated by \textsc{Legendre}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{451}
\bigskip
\IndexRow{0}{\textit{Remarks on the Eighth Volume}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{453}
\IndexRow{0}{\textit{Corrections and Additions}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{454}
\bigskip\begin{center}\small Göttingen. Printed by the Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).\end{center}

\clearpage\endgroup
\SourceLeaf{466}%

\clearpage\pdfbookmark[0]{Publisher’s notice}{en11-div-467-0}\hypertarget{en11-div-467-0}{}\zlabel{en11-div-467-0}\SourceLeaf{467}
\begin{center}
{\Large\textls[140]{WORKS OF C. F. GAUSS}}\par\medskip
PUBLISHED BY THE ROYAL SOCIETY OF SCIENCES\par
AT GÖTTINGEN.\par\medskip
SOLD ON COMMISSION BY B. G. TEUBNER IN LEIPZIG.
\end{center}

\IndexHeading{A. EDITION ON PRINTING PAPER.}
\noindent\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}l@{\quad}r@{\quad}p{.835\linewidth}@{}}
Volume&I.&DISQUISITIONES ARITHMETICAE. Second printing. 1870. Price Mk. 20.—.\\[.3em]
&II.&HIGHER ARITHMETIC. Second printing. 1876. Price Mk. 20.—.\\[.3em]
&&Supplements to the first printing of the second volume. 1876. Price Mk. 2.—.\\[.3em]
&III.&ANALYSIS. Second printing. 1876. Price Mk. 20.—.\\[.3em]
&IV.&THEORY OF PROBABILITY AND GEOMETRY. Second printing. 1880. Price Mk. 25.—.\\[.3em]
&V.&MATHEMATICAL PHYSICS. Second printing. 1877. Price Mk. 25.—.\\[.3em]
&VI.&ASTRONOMICAL TREATISES AND PAPERS. 1874. Price Mk. 3\SourceUncertain{8}{3}.—.\\[.3em]
&VIII.&ARITHMETIC, ANALYSIS, THEORY OF PROBABILITY, GEOMETRY. (Supplements to Volumes I—IV.) 1900. Price Mk. 24.—.
\end{tabular}\end{adjustbox}

\medskip\noindent Volumes VII, IX, X, together with a general index, are in preparation.

\IndexHeading{B. EDITION ON WRITING PAPER.}
\noindent Volumes I—VI (sold only as a complete set). Price Mk. 180.—.\par
\noindent Volume VIII. Price Mk. 30.—.

\bigskip
Reports on the progress of the publication of \textsc{Gauss}'s Works are published every year, beginning in 1898, in the Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mittheilungen).

\bigskip\begin{center}
{\large\textls[200]{GÖTTINGEN}}\par\medskip
PRINTED AT THE DIETERICHSCHEN UNIVERSITÄTS-BUCHDRUCKEREI\par\medskip
W. FR. KAESTNER.
\end{center}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}\pagestyle{plain}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}%
  \ifcsname GaussBookmark#1\endcsname\csname GaussBookmark#1\endcsname\fi}
\GaussNewcommand{\HistoricalNote}[3]{#1\begingroup\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\expandafter\def\csname GaussBookmark2\endcsname{\pdfbookmark[0]{Historische Titelblätter und Porträt}{work-2}}
\expandafter\def\csname GaussBookmark8\endcsname{\pdfbookmark[0]{Arithmetik und Algebra}{work-8}}
\expandafter\def\csname GaussBookmark10\endcsname{\pdfbookmark[1]{Zwei Notizen über die Lösung einer Kongruenz}{work-10}}
\expandafter\def\csname GaussBookmark12\endcsname{\pdfbookmark[1]{Notizen über kubische und biquadratische Reste}{work-12}}
\expandafter\def\csname GaussBookmark22\endcsname{\pdfbookmark[1]{Zur Theorie der kubischen Reste}{work-22}}
\expandafter\def\csname GaussBookmark28\endcsname{\pdfbookmark[1]{Fragmente über die aus einer Kubikwurzel gebildeten ganzen algebraischen Zahlen}{work-28}}
\expandafter\def\csname GaussBookmark34\endcsname{\pdfbookmark[1]{Beweis der Irrationalität der Tangenten rationaler Bögen}{work-34}}
\expandafter\def\csname GaussBookmark37\endcsname{\pdfbookmark[1]{Notiz über ein spezielles System linearer Gleichungen}{work-37}}
\expandafter\def\csname GaussBookmark39\endcsname{\pdfbookmark[1]{Mechanischer Satz über die Wurzeln einer ganzen Funktion}{work-39}}
\expandafter\def\csname GaussBookmark40\endcsname{\pdfbookmark[0]{Analysis und Funktionentheorie}{work-40}}
\expandafter\def\csname GaussBookmark42\endcsname{\pdfbookmark[1]{Über die Integration der Differentialformel}{work-42}}
\expandafter\def\csname GaussBookmark72\endcsname{\pdfbookmark[1]{Beweis eines Satzes von Euler über exakte Differentialausdrücke}{work-72}}
\expandafter\def\csname GaussBookmark76\endcsname{\pdfbookmark[1]{Vier Notizen über die Umkehrung von Potenzreihen}{work-76}}
\expandafter\def\csname GaussBookmark83\endcsname{\pdfbookmark[1]{Neuer Beweis des Satzes von Lagrange}{work-83}}
\expandafter\def\csname GaussBookmark87\endcsname{\pdfbookmark[1]{Herleitung von Lagranges Satz}{work-87}}
\expandafter\def\csname GaussBookmark91\endcsname{\pdfbookmark[1]{Entwicklung in eine Kosinusreihe}{work-91}}
\expandafter\def\csname GaussBookmark95\endcsname{\pdfbookmark[1]{Ein schönes Theorem der Wahrscheinlichkeitsrechnung}{work-95}}
\expandafter\def\csname GaussBookmark97\endcsname{\pdfbookmark[1]{Über das Wesen und die Definition der Funktionen}{work-97}}
\expandafter\def\csname GaussBookmark100\endcsname{\pdfbookmark[1]{Untersuchungen über die aus einem Integral entstehenden transzendenten Funktionen}{work-100}}
\expandafter\def\csname GaussBookmark103\endcsname{\pdfbookmark[1]{Umkehrung des elliptischen Integrals erster Gattung}{work-103}}
\expandafter\def\csname GaussBookmark105\endcsname{\pdfbookmark[1]{Ein höchst eleganter Satz}{work-105}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Historische Titelblätter und Porträt}{de01-div-2-0}\hypertarget{de01-div-2-0}{}\zlabel{de01-div-2-0}\SourceLeaf{2}
\thispagestyle{empty}
\begin{center}
\vspace*{1em}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{2em}
{\LARGE WERKE\par}
\vspace{2em}
{\large\textls[180]{ACHTER BAND}\par}
\vspace{5em}
HERAUSGEGEBEN\par
\medskip
VON DER\par
\medskip
KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par
\medskip
ZU\par
\medskip
\textls[180]{GÖTTINGEN}\par
\vfill
IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG\par
\medskip
1900.
\end{center}
\clearpage

\SourceLeaf{3}

\SourceLeaf{4}
\thispagestyle{empty}
\vspace*{12em}
\begin{center}
{\Large CARL FRIEDRICH GAUSS WERKE\par}
\vspace{2em}
\textls[120]{BAND VIII.}
\end{center}
\clearpage

\SourceLeaf{5}

\SourceLeaf{6}
\thispagestyle{empty}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{1em}
{\LARGE WERKE\par}
\vspace{1em}
{\large\textls[180]{ACHTER BAND.}\par}
\medskip
\includegraphics[height=1.93231in]{de01_gauss_title_vignette_1870.jpg}\par
\medskip
HERAUSGEGEBEN\par
\smallskip
VON DER\par
\smallskip
KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par
\smallskip
ZU\par
\smallskip
\textls[180]{GÖTTINGEN.}\par
\medskip
IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG.\par
\medskip
1900.
\end{center}
\clearpage

\SourceLeaf{7}

\begin{center}\large Zu dieser Ausgabe\end{center}
\noindent Carl Friedrich Gauss, \emph{Werke}, Band VIII, Göttingen 1900. [W8]
Die Königliche Gesellschaft der Wissenschaften zu Göttingen gab die historische Ausgabe heraus.
Zu den historischen Herausgebern und Bearbeitern gehören Robert Fricke, Börsch, Krüger, Stäckel, Weingarten, Brendel und F. Klein.

\noindent Dieser Lesetext enthält die historischen Titelblätter und das Porträt
sowie die vollständige Abteilung Arithmetik und Algebra mit ihren Notizen und
Bemerkungen. Der Lesetext umfasst die gesamte Abteilung Analysis einschließlich der Fragmente über Modulfunktionen und das Pentagramma mirificum sowie die vollständigen Abteilungen Numerisches Rechnen und Wahrscheinlichkeitsrechnung. Die vollständigen Abteilungen Grundlagen der Geometrie, Geometria Situs und Elementare Geometrie umfassen den jeweiligen Nachlass, Briefwechsel, die Anzeigen und die gezeichneten Bemerkungen. Der Lesetext enthält auch die vollständigen Abteilungen über komplexe Größen in der Geometrie und zur Theorie der krummen Flächen sowie die historischen Bemerkungen, Berichtigungen, das Inhaltsverzeichnis und die Verlagsanzeige. Die gezeichneten Bemerkungen behalten ihre historischen Zuschreibungen. Der abgeschnittene rechte Teil der historischen Seite 95 folgt der alternativen Fotografie der Universität Kyūshū. Das Verhältnis der fotografierten Exemplare bleibt ungeklärt. Seitenverweise im Text beziehen sich auf die historische Ausgabe.

\noindent Übertragung ins heutige Deutsch und Satz durch OpenAI GPT-6.1 Sol (max).
Transkription in den Originalsprachen und bearbeitbare mathematische Zeichnungen durch OpenAI GPT-6 Astra (max).
Die unsignierte Titelvignette stammt aus dem \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{zweiten Abdruck der \textit{Werke} I von 1870} [W1], digitalisiert nach dem Exemplar der University of California Libraries. Dasselbe Motiv steht auf dem \href{https://gdz.sub.uni-goettingen.de/id/PPN236010751}{Göttinger Titelblatt von 1900} [W8]. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0} [PDM].
\clearpage

\pdfbookmark[0]{Arithmetik und Algebra}{de01-div-8-0}\hypertarget{de01-div-8-0}{}\zlabel{de01-div-8-0}\SourceLeaf{8}
\thispagestyle{empty}
\vspace*{12em}
\begin{center}
{\Large ARITHMETIK UND ALGEBRA.\par}
\vspace{2em}
NACHTRÄGE ZU BAND I--III.
\end{center}
\clearpage

\SourceLeaf{9}

\pdfbookmark[1]{Zwei Notizen über die Lösung einer Kongruenz}{de01-div-10-0}\SourceLeaf{10}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
[ZWEI NOTIZEN ÜBER DIE LÖSUNG DER KONGRUENZ
\[
xx+yy+zz\equiv 0\quad(\mathrm{mod.}\ p).]
\]
\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{\parindent}Jede Zerlegung einer durch die Primzahl $p$ teilbaren Zahl in vier Quadrate $=aa+bb+cc+dd$ entspricht einer Lösung der Kongruenz
\[
xx+yy+zz\equiv 0\quad(\mathrm{mod.}\ p).
\]
\noindent Zusammen gibt es $pp$ solcher Lösungen. Nimmt man die eine Lösung $x\equiv0$, $y\equiv0$, $z\equiv0$ davon weg, zerfallen die übrigen $pp-1$ in $p+1$ Klassen, wenn man $x=\xi$, $y=\eta$, $z=\zeta$ mit $x\equiv k\xi$, $y\equiv k\eta$, $z\equiv k\zeta$ zu einer Klasse zählt.

Es sind nämlich proportional
\[
\begin{array}{c|c|c|c}
x & aa+bb & -ad-bc & bd-ac\\
y & ac+bd & ab-cd & aa+dd\\
z & ad-bc & aa+cc & -ab-cd
\end{array}
\]
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}Alle Lösungen der Kongruenz
\[
1+xx+yy\equiv0\quad(\mathrm{mod.}\ p)
\]
\noindent zu finden.
\clearpage

\SourceLeaf{11}
Es sind zugleich die Lösungen der Kongruenz
\[
1+(x+iy)^{p+1}\equiv0\quad\text{für}\quad p\equiv3\quad(\mathrm{mod.}\ 4).
\]
\par\indent Aus einem Wert $x+iy$ erhält man alle, indem man für $u$ alle Werte\\
$0,1,2,3,\, .\, .\, .,p-1$ einsetzt, und zwar mithilfe der Formel\HistoricalNote{[*)]}{[*)}{Neben dieser Herleitung stehen im Manuskript die Formeln:]
\[
1-xx\equiv yy,\qquad x=1-uy,\qquad 2u-uuy=y
\]
\[
\frac{1-uu}{1+uu}=x,\qquad\frac{2u}{1+uu}=y,
\]
\noindent [welche die Rolle des Zusatzfaktors $\dfrac{uu-1+2iu}{uu+1}$ erläutern.]}
\[
(x+iy)\left(\frac{uu-1+2iu}{uu+1}\right)\quad\text{oder}\quad\frac{(x+iy)(u+i)}{u-i}.
\]
\par\indent Für $p\equiv1\ (\mathrm{mod.}\ 4)=aa+bb$ enthält die Formel $\dfrac{b}{a}.\dfrac{u+i}{u-i}$ alle Werte von $x+iy$, wobei für $u$ nur die Werte $\dfrac{a}{b}$ und $\dfrac{b}{a}$ auszuschließen sind.

\clearpage\pdfbookmark[1]{Notizen über kubische und biquadratische Reste}{de01-div-12-0}\SourceLeaf{12}
\begin{center}\bfseries [NOTIZEN ÜBER KUBISCHE UND BIQUADRATISCHE RESTE.]\end{center}
\begin{center}[1.]\par\smallskip Eine höchst elegante, durch Induktion gewonnene Beobachtung.\end{center}
\noindent\hspace*{\parindent}2 ist ein kubischer Rest oder Nichtrest der Primzahl $p$ von der Form $3n+1$, je nachdem, ob $p$ darstellbar ist durch die Form
\[xx+27yy\qquad\text{oder}\qquad4xx+2xy+7yy.\]
\par\noindent\hspace*{\parindent}3 ist ein Rest oder Nichtrest, je nachdem, ob $p$ darstellbar ist durch
\[\begin{aligned} &xx+243yy\quad\text{oder}\quad4xx+2xy+61yy\\
\text{oder}\quad&7xx+6xy+36yy\quad\text{oder}\quad9xx+6xy+28yy.\end{aligned}\]
\par\noindent\hspace*{\parindent}5 ist ein $\left.
\begin{array}{l}\text{Rest}\\\text{Nichtrest}\end{array}\right\}$, wenn $p$ dargestellt wird
\begingroup\small
\[\text{durch }\left\{\begin{array}{l}(1,0,675),\ (25,0,27),\ (13,1,52),\ (4,1,169)\\
(7,2,97),\ (9,3,76),\ (19,3,36),\ (25,5,28),\ (25,10,31),\ (27,9,28).\end{array}\right.\]
\endgroup
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}Ein Kriterium, mit dem man entscheidet, ob die Zahl $m$ ein kubischer Rest der Primzahl $p$ von der Form $3n+1$ ist.

Es sei
\[4p=aa+27bb\]

\noindent\unskip\SourceLeaf{13}Dann gilt
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlll@{}}
& &$m\ R\ p$&$m\ N\ p$\\
1)&$m=2$, wenn&$b$ gerade&$b$ ungerade\\
2)&$m=3$&$b$ teilb. durch 3&\\
3)&\multicolumn{3}{l}{$m={}$ eine andere Primzahl, wenn $\dfrac{a+b\sqrt{-27}}{a-b\sqrt{-27}}$ kubischer Rest von $m$}\\[5pt]
4)&\multicolumn{3}{l}{$m=6$, wenn entweder $2b$ oder $a+b$ oder $a-b$ durch 12 teilb.}\\
5)&\multicolumn{3}{l}{$m=10$, wenn entweder $2b$ oder $2a$ oder $a\pm3b$ oder $a\pm9b$ durch 20 teilb.}\\
6)&$m=12$&\multicolumn{2}{l}{$2b,\qquad a+5b,\qquad a-5b$ durch 12}\\
7)&$m=15$&\multicolumn{2}{l}{$b,\qquad 3a+5b,\qquad a\pm b,\qquad a\pm2b$ durch 15}\\
8)&$m=20$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm b,\qquad a\pm7b$ durch 20}\\
9)&$m=45$&\multicolumn{2}{l}{$b,\qquad3a+5b,\qquad a\pm4b,\qquad a\pm7b$ durch 15}\\
10)&$m=14$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm5b,\qquad a\pm11b$ durch 28}\\
11)&$m=28$&\multicolumn{2}{l}{$2b,\qquad2a,\qquad a\pm3b,\qquad a\pm9b$ durch 28.}
\end{tabular}\end{center}
\medskip
\par\noindent\hspace*{\parindent}Ein Kriterium, mit dem man entscheiden kann, ob die Zahl $m$ ein biquadratischer Rest der Primzahl $p$ von der Form $4n+1$ ist.

Es sei
\[p=aa+4bb\]
\Needspace{17\baselineskip}
\noindent Dann gilt $m\ R\ p$, wenn
\begin{center}\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rlll@{}}
1)&$m=-1$ wenn&$b$ gerade&$\pm4$ wenn $b$ gerade\\
2)&$m=\pm2$ wenn&$b$ durch 4 teilb.&$-4$ allgemein\\
3)&$m=+3$ wenn&$b$ oder $a+3b$ durch 6&\\
4)&$m=-3$ wenn&$b$ durch 3&\\
5)&$m=+5$ wenn&$b$ durch 5&\\
6)&$m=-5$ wenn&$b$ oder $a+5b$ durch 10&\\
7)&$m=+6$&\multicolumn{2}{l}{$b,\qquad2a+3b,\qquad a\pm b$ durch 12}\\
8)&$m=-6$&\multicolumn{2}{l}{$b,\qquad2a+3b,\qquad a\pm5b$ durch 12}\\
9)&$m=+7$&\multicolumn{2}{l}{$2a+7b,\qquad b,\qquad a\pm5b$ durch 14}
\end{tabular}\end{center}

\SourceLeaf{14}
\begin{center}\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rll@{}}
10)&$m=-7$&$a,\qquad b$ durch 7\\
11)&$m=+10$ wenn&$2a+5b,\qquad b,\qquad a\pm7b$ durch 20\\
12)&$m=-10$&$2a+5b,\qquad b,\qquad a\pm3b$ durch 20\\
13)&$m=+11$&$2a+11b,\qquad b,\qquad2a\pm3b,\qquad a\pm b$ durch 22\\
14)&$m=-11$&$b,\qquad a\pm4b$ durch 11.
\end{tabular}\end{center}
\begin{center}[3.]\par\smallskip Die kubischen Reste.\end{center}
\noindent\hspace*{\parindent}$p$ eine Primzahl der Form $3m+1$
\[4p=aa+27bb,\]
\par\noindent\hspace*{\parindent}$q$ eine andere Primzahl der Form $3n\pm1$
\[(a+3b\sqrt{-3})^{\frac{q\mp1}{3}}\equiv A\pm B\sqrt{-3}.\]
\par\noindent\hspace*{\parindent}Nun gibt es drei Fälle
\[\begin{array}{rlll}
\text{I.}&B\equiv0\quad\;(\mathrm{mod.}\ q).&\text{Dann ist }q^{\frac{p-1}{3}}\equiv1&\;(\mathrm{mod.}\ p).\\[5pt]
\text{II.}&B\equiv A\quad\;(\mathrm{mod.}\ q).&\text{Dann ist }q^{\frac{p-1}{3}}\equiv-\tfrac12-\tfrac12\dfrac{a}{3b}&\;(\mathrm{mod.}\ p).\\[5pt]
\text{III.}&B\equiv-A\quad\;(\mathrm{mod.}\ q).&\text{Dann ist }q^{\frac{p-1}{3}}\equiv-\tfrac12+\tfrac12\dfrac{a}{3b}&\;(\mathrm{mod.}\ p).
\end{array}\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Erstes Beispiel.\qquad $\begin{array}[t]{ll}p=13,&q=5\\a=5,&b=1\end{array}$
\[(5+3\sqrt{-3})^2=-2+30\sqrt{-3},\quad B\equiv0\ \mathrm{mod.}\ 5\ \text{also Fall I}\]
\[5^4=625\equiv1.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Zweites Beispiel.\qquad $\begin{array}[t]{ll}p=19,&q=5\\a=7,&b=1\end{array}$
\[(7+3\sqrt{-3})^2=22+42\sqrt{-3},\quad B\equiv-A\ \text{also Fall III}\]
\[5^6\equiv7\quad\mathrm{mod.}\ 19,\qquad42\equiv-3+7\quad\mathrm{mod.}\ 19.\]

\Needspace{9\baselineskip}
\noindent\SourceLeaf{15}\hspace*{\parindent}Drittes Beispiel.\qquad $\begin{array}[t]{ll}p=7,&q=5\\a=1,&b=1\end{array}$
\[(1+3\sqrt{-3})^2=-26+6\sqrt{-3},\quad B\equiv+A\quad\mathrm{mod.}\ 5\quad\text{Fall II}\]
\[5^2\equiv4,\qquad24\equiv-3-1\quad\mathrm{mod.}\ 7.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Viertes Beispiel.\qquad $p=13,\qquad q=11$
\[(5+3\sqrt{-3})^4=-2696-120\sqrt{-3},\quad A\equiv-1,\quad B=120\equiv-1\]
\[11^4\equiv3,\qquad18+3\equiv-5\quad\mathrm{mod.}\ 13\quad\text{Fall II.}\]
\begin{center}Die biquadratischen Reste.\end{center}
\noindent\hspace*{\parindent}$p$ eine Primzahl von der Form $4n+1$
\[p=aa+4bb,\]
\par\noindent\hspace*{\parindent}$q$ eine Primzahl der Form $4n\pm1$
\[(a+2b\sqrt{-1})^{\frac{q\mp1}{4}}=A\pm B\sqrt{-1}.\]
\par\noindent\hspace*{\parindent}Nun gibt es vier Fälle
\[\begin{array}{rll}
\text{I.}&B\equiv0\ (\mathrm{mod.}\ q),&(\pm q)^{\frac{p-1}{4}}\equiv1\ (\mathrm{mod.}\ p).\\[4pt]
\text{II.}&A\equiv0&(\pm q)^{\frac{p-1}{4}}\equiv-1.\\[4pt]
\text{III.}&A\equiv B&(\pm q)^{\frac{p-1}{4}}\equiv-\dfrac{a}{2b}.\\[8pt]
\text{IV.}&A\equiv-B&(\pm q)^{\frac{p-1}{4}}\equiv\dfrac{a}{2b}.
\end{array}\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Erstes Beispiel.\qquad $\begin{array}[t]{ll}p=13,&q=5\\a=3,&b=1\end{array}$
\[(3+2\sqrt{-1})^1=3+2\sqrt{-1},\quad A\equiv-B\quad\text{Fall IV}\]
\[5^3\equiv8\equiv\dfrac{3}{2.b}.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Zweites Beispiel.\qquad $p=13,\qquad q=7$
\[(3+2\sqrt{-1})^2=5+12\sqrt{-1},\quad A\equiv-B\quad\text{Fall IV}\]
\[(-7)^3\equiv8\equiv\dfrac{3}{2.b}.\]

\Needspace{9\baselineskip}
\noindent\SourceLeaf{16}\hspace*{\parindent}Drittes Beispiel.\qquad $p=13,\qquad q=11$
\[(3+2\sqrt{-1})^3=-9+46\sqrt{-1},\quad A\equiv-B\quad\text{Fall IV}\]
\[(-11)^3\equiv8\equiv\dfrac{3}{2.b}.\]
\Needspace{9\baselineskip}
\noindent\hspace*{\parindent}Viertes Beispiel.\qquad $p=17,\qquad q=11$
\[(1+4\sqrt{-1})^3=-47-52\sqrt{-1},\quad-47=A,\quad+52=B\]
\[A\equiv B\quad\text{Fall III}\]
\[(-11)^4\equiv4\equiv-\tfrac14.\]
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}Es sei $p$ eine Primzahl, $n$ eine Primzahl $=3m+1$, $R$ Wurzel der Gleichung $x^3-1=0$, $r$ Wurzel der Gleichung $r^n-1=0$, $g$ Primitivwurzel modulo $n$.
\[r+Rr^g+R^2r^{g^2}+R^3r^{g^3}+\ldots+R^{n-2}r^{g^{n-2}}=P,\]
\[P^3=\tfrac12 n(M+N\sqrt{-27}),\]
\noindent wo
\[M\equiv1\ (\mathrm{mod.}\ 3),\qquad0\equiv M+3N(g^m-g^{2m})\ (\mathrm{mod.}\ n)\]
\[3k=M+2\]
\[a=\tfrac19(n+1+M)\]
\[b-c=N.\]
\[P^{pp}\equiv r^{pp}+Rr^{ppg}+\ldots\equiv P(R^{\mathrm{ind.}\,p})\]
\begingroup\footnotesize
\[\begin{array}{r@{}l|c}
&1&0\\[3pt]
\{\tfrac12 n(M+N\sqrt{-27})\}^{\frac13(pp-1)}\equiv{}&-\tfrac12+\tfrac12\sqrt{-3}\ (\mathrm{mod.}\ p)&\mathrm{ind.}\ p\equiv1\ (\mathrm{mod.}\ 3)\\[3pt]
&-\tfrac12-\tfrac12\sqrt{-3}&2
\end{array}\]
\endgroup
\[4n=(M+N\sqrt{-27})(M-N\sqrt{-27})\]
\[\dfrac{M}{3N}\equiv g^{2m}-g^m,\qquad-1\equiv g^{2m}+g^m\]
\begingroup\footnotesize
\[\begin{array}{r@{}l|c}
&1&1\\[3pt]
\left\{\dfrac{M-N\sqrt{-27}}{M+N\sqrt{-27}}\right\}^{\frac13(pp-1)}\equiv{}&-\tfrac12+\tfrac12\sqrt{-3}\ (\mathrm{mod.}\ p)&p^{\frac13(n-1)}\equiv-\tfrac12-\tfrac12\dfrac{M}{3N}\ (\mathrm{mod.}\ n)\\[5pt]
&-\tfrac12-\tfrac12\sqrt{-3}&-\tfrac12+\tfrac12\dfrac{M}{3N}
\end{array}\]
\endgroup

\SourceLeaf{17}
\[P^4\equiv PR^{\mathrm{ind.}\,2}\]
\[\tfrac12 M+\tfrac32 N(R-R^2)=\tfrac12(M+3N)+3NR\]
\[\begin{array}{r@{}l|cc}
&1&\tfrac12(M+3N)\ \text{ungerade}&3N\ \text{gerade}\\[4pt]
2^{\frac13(n-1)}\equiv{}&-\tfrac12+\tfrac12\dfrac{M}{3N}\ (\mathrm{mod.}\ n)&\text{ungerade}&\text{ungerade}\\[5pt]
&-\tfrac12-\tfrac12\dfrac{M}{3N}&\text{gerade}&\text{ungerade.}
\end{array}\]
\begin{center}Für den kubischen Rest 3.\end{center}
\[\begin{aligned}
p^3&=m(a-1)+\{m+(a-1)^2+bb+cc\}p\\
&\qquad+\{(a-1)b+bc+ac\}p^{\prime}\\
&\qquad+\{(a-1)c+ab+bc\}p^{\prime\prime}\\
&=A+Bp+Cp^{\prime}+Dp^{\prime\prime}.
\end{aligned}\]
\noindent Nun ist
\[\begin{array}{rl}1)&aa+bb+cc=ab+ac+bc+a\\2)&a+b+c=m\\3)&3k-2=M\\4)&4a=kk+3NN\\5)&4n=(3k-2)^2+27NN\\6)&4m=3kk-4k+9NN.\end{array}\]
\noindent Hieraus folgt
\[\begin{aligned}A&\equiv0\quad\;(\mathrm{mod.}\ 3)\\ B&=\tfrac13(mm-a)-a+m+1\\ C&=\tfrac13(mm-a)-b\\D&=\tfrac13(mm-a)-c\end{aligned}\]
\[\begin{aligned}\tfrac43(mm-a)&\equiv-2k^3+kk-NN\quad\;(\mathrm{mod.}\ 3)\\
&\equiv kk+k-NN\quad\;(\mathrm{mod.}\ 3)\\
&\equiv4a-4m-NN\quad\;(\mathrm{mod.}\ 3).\end{aligned}\]

\noindent\unskip\SourceLeaf{18}Also
\[\begin{aligned}B&\equiv-NN+1\equiv-(b-c)^2+1\\C&\equiv-NN+b-c\equiv-(b-c)^2+b-c\\D&\equiv-NN-(b-c)\equiv-(b-c)^2-(b-c)\end{aligned}\]
\[\begin{array}{rrrr}
b-c\equiv0&B\equiv1&C\equiv0&D\equiv0\\1&0&0&1\\2&0&1&0.
\end{array}\]
\par\noindent\hspace*{\parindent}Ist also 3 ein Rest modulo $n$, so ist $N$ durch 3 teilbar.
\Needspace{10\baselineskip}
\begingroup\small
\begin{center}BEMERKUNGEN ZU DEN VORSTEHENDEN NOTIZEN ÜBER KUBISCHE UND BIQUADRATISCHE RESTE.\end{center}
\noindent\hspace*{\parindent}Die Notiz [1] ist von \textsc{Gauss} auf das Vorsatzblatt des Einbandes seines Handexemplars der Disquisitiones arithmeticae geschrieben. Die Angaben unter [2] finden sich in einem mit der Überschrift »Uraniae sacrum« versehenen Hefte, und ebenda folgen zwei Seiten später die beiden allgemeinen Sätze [3]. Die Entwicklungen unter [4] sind einigen losen Zetteln entnommen.

\textsc{Gauss} gibt zu Beginn seiner Commentatio prima über die Theorie der biquadratischen Reste an, dass er mit dem Jahre 1805 begonnen habe, die Theorie der kubischen und biquadratischen Reste zu durchforschen. Die hier unter [2] und [3] gegebenen Entwicklungen folgen in dem genannten Hefte unmittelbar auf Notizen, welche das Datum 1804 tragen. Die »Observatio venustissima« [1], welche weniger weitreichend ist als die »Criterien« [2] und [3], kann zeitlich nicht wohl später liegen als Letztere. Man wird es demnach hier mit den ältesten \textsc{Gauss}'schen Untersuchungen und damit überhaupt mit den ältesten Urkunden über die höheren Reziprozitätsgesetze zu tun haben.

Wie die Observatio, so sind vermutlich auch die Kriterien Induktionsresultate. Es ist aber sehr bemerkenswert, dass schon hier bei den Kriterien die Zerlegung der quadratischen Form $aa+27bb$ in ihre beiden komplexen Faktoren und damit der Zahl $p$ in ihre beiden komplexen Primteiler auftritt. Es war bereits hiermit die Bahn gewonnen, auf welcher \textsc{Gauss} späterhin wenigstens das biquadratische Reziprozitätsgesetz in seine einfachste Gestalt kleidete. Bei gewissen Beweisansätzen des allgemeinen kubischen Reziprozitätsgesetzes (siehe die gleich folgenden Notizen), welche jedenfalls vor 1809 liegen, ist übrigens \textsc{Gauss} wenigstens am Beginn allein vom Gebrauch rationaler Zahlen ausgegangen.

Die zu Anfang von [2] unter 3) gemachte Angabe lässt sich als Spezialfall aus dem ersten allgemeinen Satze unter [3] entnehmen. Letzterer liefert direkt das Reziprozitätsgesetz in der allgemeinsten und einfachsten Gestalt, falls $p=3m+1$ und $q=3n-1$ ist. Der kubische Charakter des Primteiler $\pi_1=\dfrac{a+3b\sqrt{-3}}{2}$ in Bezug auf $q$ ist nämlich durch
\[\left[\frac{\pi_1}{q}\right]\equiv(A-B\sqrt{-3})^{q-1}\quad\;(\mathrm{mod.}\ q)\]

\noindent\unskip\SourceLeaf{19}angegeben, ein Ausdruck, der entweder mit 1, $\rho$ oder $\rho^2$ modulo $q$ kongruent ist, unter $\rho$ die Einheitswurzel
$\dfrac{-1+i\sqrt{3}}{2}$ verstanden. Da nun im Gebiete der aus $\rho$ zu bildenden ganzen komplexen Zahlen die Lösungen
der Kongruenz $x^{q-1}\equiv 1\;(\mathrm{mod.}\ q)$ die $(q-1)$ von 0 verschiedenen rationalen ganzen Reste modulo $q$ sind,
so kommt die von \textsc{Gauss} vermöge der Kongruenzen $B\equiv 0$, $B\equiv A$, $B\equiv -A\;(\mathrm{mod.}\ q)$ vollzogene Dreiteilung darauf hinaus, dass der kubische Charakter $\left[\dfrac{\pi_1}{q}\right]$ gleich 1 bzw. $\rho$, $\rho^2$ ist. Im anderen Falle $q=3n+1$
ist hier der einfachste Ausdruck des Reziprozitätsgesetzes deshalb noch nicht erreicht, weil die Zerlegung von
$q$ in seine Primteiler noch nicht vollzogen ist. Die Beziehung des \textsc{Gauss}'schen Theorems zum Reziprozitätsgesetz ist die folgende.

Sind die Zerlegungen der rationalen Primzahlen $p, q$ in ihre primären Primfaktoren gegeben durch
\[ p=\pi_1.\pi_2,\qquad q=\varkappa_1.\varkappa_2,\qquad \pi_k^{\prime}=2\pi_k=a\pm 3b\sqrt{-3}, \]
so hat man zu setzen
\[
\left.\begin{array}{l}
\left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho^{\varepsilon_1}\equiv {\pi_1^{\prime}}^{\frac{q-1}{3}}\equiv A+B\rho-B\rho^2 \\[2mm]
\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right]=\rho^{\varepsilon_2}\equiv {\pi_2^{\prime}}^{\frac{q-1}{3}}\equiv A-B\rho+B\rho^2
\end{array}\right\}(\mathrm{mod.}\ \varkappa_1).
\]

\noindent Die \textsc{Gauss}'sche Dreiteilung kommt dann mit der folgenden überein
\[
\text{I.}\quad \varepsilon_1\equiv \varepsilon_2 (\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
\[
\text{II.}\quad \varepsilon_1\equiv \varepsilon_2+1\;(\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
\[
\text{III.}\quad \varepsilon_1\equiv \varepsilon_2-1\;(\mathrm{mod.}\ 3),\qquad \left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\rho^2\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right],
\]
wobei in den drei letzten Gleichungen offenbar auch $\pi_k$ an Stelle von $\pi_k^{\prime}$ treten kann. Liegt nämlich z.\,B.
der Fall II vor, so folgt durch Addition und Subtraktion obiger Kongruenzen in Bezug auf den Modul $\varkappa_1$
\[
2A\equiv \rho^{\varepsilon_2}(1+\rho)\equiv -\rho^{\varepsilon_2-1},\qquad 2B\equiv -\rho^{\varepsilon_2-1}\qquad\;(\mathrm{mod.}\ \varkappa_1),
\]
so dass $(A-B)$ durch $\varkappa_1$ und als rationale Zahl demnach auch durch $q$ teilbar ist. Man hat also wirklich $B\equiv A\;(\mathrm{mod.}\ q)$. Das Reziprozitätsgesetz liefert nun
\[
\left[\dfrac{\pi_1^{\prime}}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\pi_1}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\varkappa_1}{\pi_1}\right],
\]
\[
\left[\dfrac{\pi_2^{\prime}}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\pi_2}{\varkappa_1}\right]=\left[\dfrac{2}{\varkappa_1}\right].\left[\dfrac{\varkappa_1}{\pi_2}\right],
\]
so dass man für den Fall II weiter gewinnt
\[
\left[\dfrac{\varkappa_1}{\pi_1}\right]=\rho\left[\dfrac{\varkappa_1}{\pi_2}\right]=\rho\left[\dfrac{\varkappa_2}{\pi_1}\right]^2,\qquad
\left[\dfrac{\varkappa_1}{\pi_1}\right].\left[\dfrac{\varkappa_2}{\pi_1}\right]=\left[\dfrac{q}{\pi_1}\right]=\rho,
\]
\[
\left[\dfrac{q}{\pi_1}\right]\equiv q^{\frac{p-1}{3}}\equiv -\tfrac12+\tfrac12\sqrt{-3}\equiv -\tfrac12-\tfrac12\dfrac{a}{3b}\qquad\;(\mathrm{mod.}\ \pi_1).
\]
Soll aber die rationale Zahl $q^{\frac{p-1}{3}}+\tfrac12+\tfrac12\dfrac{a}{3b}\equiv 0 \mathrm{mod.}\ \pi_1$ sein, so ist sie auch durch $\pi_2$ und also durch $p$
teilbar. Hiermit ist die unter II von \textsc{Gauss} angegebene Kongruenz in Bezug auf den Modul $p$ gewonnen.
Ebenso erledigen sich die Fälle I und III.

\SourceLeaf{20}

Die Umkehrung der vorstehenden Entwicklung lehrt, dass man aus den Angaben von \textsc{Gauss} im
Fall $q=3n+1$ zunächst auf die Proportion
\[
\left[\dfrac{\varkappa_1}{\pi_1}\right]:\left[\dfrac{\pi_1}{\varkappa_1}\right]=\left[\dfrac{\varkappa_1}{\pi_2}\right]:\left[\dfrac{\pi_2}{\varkappa_1}\right]
\]
schließen kann. Unter nochmaliger Benutzung des in dieser Proportion ausgesprochenen Gesetzes findet man
\[
\dfrac{\left[\dfrac{\varkappa_1}{\pi_1}\right]}{\left[\dfrac{\pi_1}{\varkappa_1}\right]}=\dfrac{\left[\dfrac{\varkappa_2}{\pi_1}\right]}{\left[\dfrac{\pi_1}{\varkappa_2}\right]}=\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]^2}{\left[\dfrac{\pi_2}{\varkappa_1}\right]^2}
\quad\text{und also}\quad
\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]}{\left[\dfrac{\pi_2}{\varkappa_1}\right]}=\dfrac{\left[\dfrac{\varkappa_1}{\pi_2}\right]^3}{\left[\dfrac{\pi_2}{\varkappa_1}\right]^2}.
\]
Da hieraus $\left[\dfrac{\varkappa_1}{\pi_2}\right]=\left[\dfrac{\pi_2}{\varkappa_1}\right]$ hervorgeht, ist auch für $q=3n+1$ in den Angaben von \textsc{Gauss} das allgemeine Reziprozitätsgesetz in seiner einfachsten Form implizit enthalten.

Unter [4] sind diejenigen Aufzeichnungen gesammelt, durch die \textsc{Gauss} seine kubischen Reziprozitätstheoreme bewiesen hat. Da diese Aufzeichnungen mehreren losen Zetteln ohne Datumsangabe entnommen sind, lässt sich die Entstehungszeit der fraglichen Beweise nicht mit Sicherheit angeben. Es ist
aber wahrscheinlich, dass die Entwicklungen bald nach Gewinnung der »Observatio« und der »Criterien«
durchgeführt wurden. Sie schließen sich nämlich im Gedankengang sehr eng an die ersten Angaben unter [2]
und im Übrigen an Art. 358 der Disquisitiones arithmeticae an. Andererseits war \textsc{Gauss} zufolge seiner
eigenen Aussage\HistoricalNote{\textsuperscript{*)}}{*)}{Siehe Art. 33 der am 24. August 1808 der Göttinger Societät vorgelegten Abhandlung »Summatio quarumdam serierum singularium«.} jedenfalls vor Mitte des Jahres 1808 im Besitz des sechsten Beweises des quadratischen
Reziprozitätsgesetzes, der mit den hier gemeinten Beweisen am nächsten verwandt ist.

Dem Beweis von \textsc{Gauss} für das kubische Reziprozitätsgesetz liegt die Kreisteilung zugrunde. Die
einzelnen Formeln unter [4] können entweder unmittelbar aus Art. 358 der Disquisitiones arithmeticae entnommen werden oder lassen sich zumindest mit sehr geringer Mühe aus den dortigen Entwicklungen ableiten.
Die Kongruenz
\[
P^{pp}\equiv r^{pp}+Rr^{ppg}+\ldots\equiv P(R^{\mathrm{ind.}\,p})
\]
bezieht sich auf den Modul $p$ und ergibt sich daraus, dass alle von 1 verschiedenen Polynomkoeffizienten der Potenz $pp$ durch $p$ teilbar sind. Die Fallunterscheidung
\[
\left\{\dfrac{M-N\sqrt{-27}}{M+N\sqrt{-27}}\right\}^{\frac13(pp-1)}\equiv 1,\quad -\tfrac12+\tfrac12\sqrt{-3},\quad -\tfrac12-\tfrac12\sqrt{-3}\qquad\;(\mathrm{mod.}\ p)
\]
entspricht sowohl für $p=3m-1$ als auch für $p=3m+1$ genau der oben unter I, II und III getroffenen
Unterscheidung $B\equiv 0\;(\mathrm{mod.}\ q)$ usw. Die Zuordnung jener drei Kongruenzen zu den folgenden
\[
p^{\frac13(n-1)}\equiv 1,\quad -\tfrac12-\tfrac12\dfrac{M}{3N},\quad -\tfrac12+\tfrac12\dfrac{M}{3N}\qquad\;(\mathrm{mod.}\ n),
\]
wie sie in [4] entwickelt wird, enthält demnach bereits einen vollständigen Beweis der Angaben von \textsc{Gauss}
und damit implizit des allgemeinen kubischen Reziprozitätsgesetzes.

Die weiteren Ausführungen unter [4] betreffen die Kriterien dafür, dass 2 und 3 kubische Reste sind.
Zum kubischen Rest 3 bemerke man nur, dass (unter Verwendung der in [4] gebrauchten Bezeichnung)
$p^3\equiv p, p^{\prime}$ oder $p^{\prime\prime}\;(\mathrm{mod.}\ 3)$ zutrifft, je nachdem, ob ind.\,$3\equiv 0, 1$ oder $2\;(\mathrm{mod.}\ 3)$ gilt. Die Bedingung
$N\equiv 0\;(\mathrm{mod.}\ 3)$ dafür, dass 3 kubischer Rest modulo $n$ ist, ergibt sich daraufhin unmittelbar aus den Schlussangaben von [4].

\SourceLeaf{21}

Die Observatio kann aus den Criterien leicht abgeleitet werden. Z.\,B. wurde für den kubischen Rest 3
soeben die Bedingung $N\equiv 0\;(\mathrm{mod.}\ 3)$ gewonnen und unter [2] ebenso angegeben. Sind nun $M$ und $N$
gerade, so setze man
\[ M=2x,\qquad N=6y, \]
sodass aus $4n=M^2+27N^2$ die Darstellbarkeit von $n$ durch die quadratische Form mit der Determinante $-243$
\[ n=x^2+243y^2 \]
mit ganzzahligen $x, y$ folgt. Umgekehrt folgt aus der Möglichkeit einer solchen Darstellung von $n$
die Gültigkeit der Kongruenz $N\equiv 0\;(\mathrm{mod.}\ 3)$. Sind $M$ und $N$ ungerade, so wähle man das Vorzeichen richtig und setze
\[ M\pm\dfrac{N}{3}=4x,\qquad \mp\dfrac{N}{3}=y, \]
woraus man die Darstellung
\[ n=4x^2+2xy+61y^2. \]
gewinnt. Aus dieser Formel würde umgekehrt $N\equiv 0\;(\mathrm{mod.}\ 3)$ folgen, sodass 3 genau dann kubischer Rest
modulo $n$ ist, wenn $n$ durch eine der Formen $(1,0,243)$, $(4,1,61)$ darstellbar ist.

Herr R. \textsc{Dedekind}, dem ich mehrere für mich sehr förderliche Unterhaltungen über die in
Rede stehenden Gegenstände verdanke, hat mich darauf aufmerksam gemacht, dass für den Fall des kubischen
Nichtrests 3 modulo $n$ die Angaben von \textsc{Gauss} nicht ganz vollständig sind. Es gibt insgesamt neun Klassen ursprünglicher Formen erster Art mit der Determinante $D=-243$, deren reduzierte Formen die folgenden sind
\[ (1,0,243),\quad (4,\pm1,61),\quad (13,\pm2,19),\quad (7,\pm3,36),\quad (9,\pm3,28). \]
In [1] fehlen die Formen $(13,\pm2,19)$. Das Theorem muss demnach so lauten, dass 3 genau
dann kubischer Nichtrest modulo $n$ ist, wenn $n$ eine Darstellung in einer der folgenden Formen gestattet
\[ n=13xx+4xy+19yy, \]
\[ n=7xx+6xy+36yy, \]
\[ n=9xx+6xy+28yy. \]
Diese Darstellungen erhält man stets, indem man bei den folgenden Transformationen das Vorzeichen richtig wählt
\[ \text{I. Wenn } M\equiv N\equiv 1\;(\mathrm{mod.}\ 2),\quad M\pm 7N\equiv 0\;(\mathrm{mod.}\ 12), \]
\[ M=5x+7y,\qquad \pm N=x-y. \]
\[ \text{II. Wenn } M\equiv N\equiv 1\;(\mathrm{mod.}\ 2),\quad M\pm 7N\equiv 6\;(\mathrm{mod.}\ 12), \]
\[ M=x+6y,\qquad \mp N=x. \]
\[ \text{III. Wenn } M\equiv N\equiv 0\;(\mathrm{mod.}\ 2),\quad M\pm N\equiv 0\;(\mathrm{mod.}\ 3), \]
\[ M=6x+2y,\qquad \mp N=2y. \]
\par\noindent\hspace*{\parindent}Die Angaben zur Zahl 5 unter 1 folgen in ähnlicher Weise aus dem Restkriterium
$MN\equiv 0\;(\mathrm{mod.}\ 5)$.

Im Übrigen sei noch bemerkt, dass sich im Original der Notiz [1] eine bis 223 fortgesetzte Tabelle derjenigen Primzahlen $p=3n+1$ findet, für die die Zahlen 2, 3, 5, 7 kubische Reste sind.

\hfill \textsc{Fricke.}

\endgroup

\clearpage\pdfbookmark[1]{Zur Theorie der kubischen Reste}{de01-div-22-0}\SourceLeaf{22}
\begin{center}
\bfseries ZUR THEORIE DER KUBISCHEN RESTE.
\end{center}

\begin{center}
[1.]
\end{center}

\[ p=mm+3nn \text{ eine Primzahl.} \]

\noindent\hspace*{\parindent}Für eine beliebige, durch $p$ nicht teilbare ganze Zahl $x$ setze man
\[
\left[\dfrac{2mx}{p}\right]=\alpha,\qquad \left[\dfrac{(3n-m)x}{p}\right]=\beta,\qquad \left[\dfrac{(-3n-m)x}{p}\right]=\gamma.
\]
\noindent Hieraus ergibt sich, wie man leicht sieht,
\[
\dfrac{2mx}{p}-\alpha+\dfrac{(3n-m)x}{p}-\beta+\dfrac{(-3n-m)x}{p}-\gamma
\]
als Summe dreier echter Brüche. Sie muss daher strikt zwischen den
Grenzen 0 und 3 liegen. Da diese Summe aber offenbar $=-\alpha-\beta-\gamma$, also
eine ganze Zahl ist, kann sie nur die Werte $+1$ und $+2$ annehmen.
Es gilt also entweder
\[ \alpha+\beta+\gamma=-1\quad\text{oder}\quad \alpha+\beta+\gamma=-2. \]

\noindent Hieraus folgt ferner, dass die Größen $\alpha, \beta, \gamma$ nicht alle drei zueinander
modulo 3 kongruent sein können. Unter den Differenzen $\alpha-\beta$, $\beta-\gamma$,
$\gamma-\alpha$ wird also mindestens eine (und eben deshalb mindestens noch eine,

\SourceLeaf{23}
weil ihre Summe $=0$ ist) sein, die nicht $\equiv 0$ ist. Ebenso wenig
können aber die Größen $\alpha, \beta, \gamma$ alle zueinander inkongruent sein.
Sonst müssten sie, gleichgültig in welcher Reihenfolge, zu den Zahlen
$0, 1, 2$ kongruent und ihre Summe daher durch $3$ teilbar sein. Folglich
ist unter den Differenzen $\alpha-\beta$,
$\beta-\gamma$, $\gamma-\alpha$ genau eine, die
$\equiv 0$ ist. Es gibt somit drei Fälle, die sich gegenseitig ausschließen:

\[
\text{I.} \quad \text{Wenn } \beta \equiv \gamma \quad(\mathrm{mod.}\ 3)
\]
\[
\text{II.} \quad \text{Wenn } \gamma \equiv \alpha \quad(\mathrm{mod.}\ 3)
\]
\[
\text{III.} \quad \text{Wenn } \alpha \equiv \beta \quad(\mathrm{mod.}\ 3).
\]

Welcher dieser drei Fälle eintritt, hängt von $x$ ab. Wir teilen daher
alle durch $p$ nicht teilbaren Zahlen nach diesen drei Fällen in drei
Klassen ein. In die erste kommen diejenigen, bei denen der erste Fall eintritt,
in die zweite diejenigen, bei denen der zweite eintritt, und in die dritte
diejenigen, bei denen der dritte eintritt.

\textls[100]{Erster Satz:} Alle modulo $p$ kongruenten Zahlen gehören
derselben Klasse an.

\textls[100]{Zweiter Satz:} Zahlen mit gleichem Betrag und entgegengesetzten
Vorzeichen gehören derselben Klasse an.

Daraus ist klar, dass man nur die Zahlen $1, 2, 3, \ldots,
\frac{1}{2}(p-1)$
klassifizieren muss, um sofort alle übrigen klassifizieren zu können.

\textls[100]{Dritter Satz:} Die Zahlen $(3n-m)x$ und $2mx$ gehören zwei
aufeinanderfolgenden Klassen an.

\textls[100]{Vierter Satz:} Gilt also $\dfrac{2n-m}{3m} \equiv f$ und damit

\[
1+f+ff \equiv 0 \quad(\mathrm{mod.}\ p), \qquad 1 \equiv f^3 \quad(\mathrm{mod.}\ p),
\]
\noindent so gehören $x$ und die Reste von $fx$ und $ffx$
drei in umgekehrter Reihenfolge aufeinanderfolgenden Klassen an.

\clearpage\SourceLeaf{24}
\begin{center}\textls[100]{Beispiele zur Einteilung.}\end{center}

\begingroup\small
\[p = 7 = 4+3, \qquad 4,\quad 1,\quad -5\]
\begin{center}
}
\end{center}
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}1. Jedes Polynom ist $\equiv \alpha+\beta x \quad(\mathrm{mod.}\ 1+x+xx)$.

2. Zusammengesetzte und prime Polynome modulo $(1+x+xx)$.

3. $P \equiv Q \quad(\mathrm{mod.}\ 1+x+xx,\ R)$,
wenn sich $P-Q$ als Summe zweier Vielfacher, eines von $1+x+xx$ und eines von $R$, darstellen lässt.

4. Gilt $R \equiv R^{\prime} \quad(\mathrm{mod.}\ 1+x+xx)$, so gelten alle Kongruenzen modulo
$1+x+xx$, $R$ auch modulo $1+x+xx$, $R^{\prime}$.

5. Ist dann $R^{\prime} = \alpha+\beta x$, so muss der kleinste Rest von
$(P-Q)(\alpha+\beta xx)$ mod. $(1+x+xx)$ durch
$(\alpha\alpha-\alpha\beta+\beta\beta)$ teilbar sein.

6. Regel für prime und zusammengesetzte Polynome.

7. Es gibt insgesamt $\alpha\alpha-\alpha\beta+\beta\beta$ inkongruente
Polynome mod. $(1+x+xx,\ \alpha+\beta x)$, die zu den Zahlen $1, 2, \ldots,
\alpha\alpha-\alpha\beta+\beta\beta$ kongruent sind.

8. Gemeinsame Teiler mod. $(1+x+xx)$.

9. Die Zahl $\alpha\alpha-\alpha\beta+\beta\beta$ als Determinante der Polynome,
die $\equiv \alpha+\beta x$ sind (mod. $1+x+xx$).

\SourceLeaf{26}
10. Ist $\xi$ ein primes Polynom mod. $(1+x+xx)$ und seine Determinante $=D$,
so gilt allgemein

\[
\zeta^D \equiv \zeta \quad(\mathrm{mod.}\ 1+x+xx,\ \xi).
\]

11. Quadratische, kubische Reste modulo $\ldots$

12. Ist $P$ ein kubischer Rest von $\xi$, so gilt:

\[
P^{\frac{1}{3}(D-1)} \equiv 1 \quad(\mathrm{mod.}\ 1+x+xx,\ \xi).
\]

\Needspace{8\baselineskip}\begingroup\small
\begin{center}
\textbf{BEMERKUNGEN ÜBER DIE ENTWICKLUNGEN »ZUR THEORIE DER KUBISCHEN} 
\textbf{RESTE«.}
\end{center}
\noindent\hspace*{\parindent}\textsc{Gauss} hat hier versucht, seinen dritten Beweis des
quadratischen Reziprozitätsgesetzes auf die kubischen Reste zu übertragen.
Der erste Ansatz bezieht sich allein auf den Bereich der rationalen ganzen
Zahlen und verwendet folgenden Grundgedanken:

Erfüllt die Primzahl die Bedingung $p \equiv 1 \quad(\mathrm{mod.}\ 3)$, so hat die Kongruenz $x^3 \equiv 1
\quad(\mathrm{mod.}\ p)$
drei verschiedene Wurzeln, von denen eine von $1$ verschiedene $f$ heiße.
Im System aller $p-1$ modulo $p$ inkongruenten und zu
$p$ teilerfremden ganzen Zahlen bilden dann die drei Zahlen $1, f, f^2$
bei Multiplikation eine Untergruppe vom Index $\dfrac{p-1}{3}$. Für diese denke man
sich auf eine der vielen möglichen Arten ein Repräsentantensystem $S$
gewählt, das aus den Zahlen $\alpha_1, \alpha_2,
\ldots, \alpha_{\frac{p-1}{3}}$ besteht. Kennzeichnend für diese Zahlen
ist, dass die Kongruenz $\alpha_i \equiv f^{\pm1}\alpha_k
\quad(\mathrm{mod.}\ p)$ für keine zwei Indizes $i, k$ bestehen kann.
Definiert man nun die Systeme $S^{\prime}$ und $S^{\prime\prime}$ mit je $\dfrac{p-1}{3}$ Zahlen
$\beta, \gamma$ durch

\[
\beta_i \equiv f\alpha_i, \qquad \gamma_i \equiv f^2\alpha_i \quad(\mathrm{mod.}\ p),
\]
\noindent so bilden die $(p-1)$ Zahlen $\alpha, \beta, \gamma$ genau das vollständige
Restsystem\hfill\\
$1, 2, \ldots, {p-1} \quad(\mathrm{mod.}\ p)$.

Ist $a$ eine beliebige durch $p$ nicht teilbare Zahl, so ist

\[
a^{\frac{p-1}{3}} \equiv f^{\lambda} \equiv \left[\frac{a}{p}\right] \quad(\mathrm{mod.}\ p)
\]
\noindent der »kubische Charakter« von $a$ in Bezug auf $p$, und dabei gilt
$\lambda = 0, 1$ oder $2$.

Um einen Satz über diesen kubischen Charakter zu erhalten, bilde man die
$\dfrac{p-1}{3}$ Produkte $a\alpha_1, a\alpha_2, \ldots
a\alpha_{\frac{p-1}{3}}$. Diese Zahlen bilden offenbar wieder ein
Repräsentantensystem, da aus der Kongruenz $a\alpha_i \equiv
f^{\pm1}a\alpha_k$ sofort $\alpha_i \equiv f^{\pm1}\alpha_k \quad(\mathrm{mod.}\ p)$ folgen würde.
Gehören nun $\mu$ der Zahlen $a\alpha_i$ zum System $S^{\prime}$ und $\nu$
zum System $S^{\prime\prime}$, so ist ihr Produkt mod. $p$ offenbar zu
$f^{\mu+2\nu}. \alpha_1\alpha_2\ldots\alpha_{\frac{p-1}{3}}$ kongruent. Man erhält also:

\[
\left[\frac{a}{p}\right] \equiv a^{\frac{p-1}{3}} \equiv f^{\mu+2\nu} \quad(\mathrm{mod.}\ p),
\]
\noindent Das ist das genaue Analogon zu dem bekannten Lemma, das \textsc{Gauss}
seinem dritten Beweis des quadratischen Reziprozitätsgesetzes zugrunde legte.

\SourceLeaf{27}
\textsc{Gauss}' eigene Ausführungen beziehen sich auf eine spezielle Einteilung der
$(p-1)$ Reste mod.\ $p$ in drei Klassen $S$, $S^{\prime}$, $S^{\prime\prime}$, wobei die
Darstellung von $p$ in der Form $(mm+3nn)$ verwendet wird. Vermutlich haben
aber die Schwierigkeiten, die mit dieser Bestimmung der Zahl $f$ verbunden
sind, \textsc{Gauss} davon abgehalten, den hier eingeschlagenen Weg weiterzuverfolgen.
Gerade an dieser Stelle wird die Notwendigkeit besonders deutlich, den
Zahlbereich auf die komplexen ganzen Zahlen $(a+b\rho)$ zu erweitern, wobei an
die Stelle von $f$ die Einheitswurzel
$\rho = \frac{-1+i\sqrt{3}}{2}$ selbst tritt.

Die fraglichen Untersuchungen wurden jedenfalls vor 1809 durchgeführt und
schlossen wahrscheinlich unmittelbar an die genannten Entwicklungen über
quadratische Reste an, die im Januar 1808 der Gött. Gesellsch. d. Wiss. vorgelegt
wurden. Nach Notizen in einem Tagebuch, das \textsc{Gauss} seit Ende März 1796
über viele Jahre hinweg über seine Untersuchungen führte\HistoricalNote{\textsuperscript{*)}}{*)}{Über dieses höchst wertvolle Tagebuch sollen in
Bd.\ 9 der ges. Werke nähere Angaben gemacht werden.}, hat er sich Mitte Februar
1807 eingehender mit der Theorie der kubischen und biquadratischen Reste befasst.
Wahrscheinlich schloss sich daran auch unmittelbar der Ersatz von $f$ durch
$\rho$ an, wie aus der Urschrift der oben mitgeteilten Notizen hervorgeht. Man
darf demnach annehmen, dass \textsc{Gauss} bereits um die angegebene Zeit (1808) den
so folgenreichen Schritt der Einführung der komplexen ganzen Zahlen endgültig
vollzogen hat.

\textsc{Gauss} hat auch für die komplexen Primzahlen $2-\rho$ und $3-\rho$ die drei
oben wiedergegebenen Klassen $S$, $S^{\prime}$, $S^{\prime\prime}$ aufgestellt, ebenso für den
Primteiler $3-2\rho$ von 19. Besonders interessant ist, dass \textsc{Gauss} diese Überlegungen,
wie entsprechend auch bei den biquadratischen Resten, in geometrische Form
brachte. Die komplexen ganzen Zahlen $a+b\rho$ liefern Punkte der Ebene, die ein
rhombisches Punktgitter bilden. Die Gitterpunkte eines einzelnen Systems
$S$ lassen sich dabei auf einen Bereich beschränken, der im neueren Sinne
als Diskontinuitätsbereich einer unendlichen Gruppe linearer Substitutionen
aufgefasst werden kann. \textsc{Gauss} hat für verschiedene Fälle Zeichnungen
angefertigt. Die für die Primzahl $6-\rho$ ist oben wiedergegeben. Es würde sich
hier um die Gruppe
\[
u^{\prime} = \rho^{\nu} u + (a+b\rho),
\]
handeln, wobei $u$ eine komplexe Variable bezeichnet, $\nu = 1, 2, 3$ zu setzen ist
und $a+b\rho$ alle komplexen ganzen Zahlen durchläuft, die der Kongruenz
\[
a+b\rho \equiv 0 \quad(\mathrm{mod.}\ 6-\rho)
\]
genügen. Die in der \textsc{Gauss}'schen Figur angegebenen Bereiche beziehen sich
auf die Gruppe, die durch Hinzunahme der Substitution $u^{\prime} = \pm u$ erweitert wird.
Die freie Wahl des Repräsentantensystems $S$ entspricht nun der freien Wahl
der Bereichsgrenzen. Welche Absicht \textsc{Gauss} mit der von ihm gewählten Gestalt
dieser Grenzen verfolgte, ist leider nicht angegeben.

Die zwölf Thesen, die am Schluss der obigen Notizen unter [2] zusammengestellt
sind, folgen in der Urschrift direkt auf die Betrachtungen der Zahlen $a+b\rho$.
Das System aller komplexen ganzen Zahlen $a+b\rho$ erscheint hier eindeutig ersetzt
durch das mod.\ $(1+x+xx)$ reduzierte System aller Polynome in $x$ mit rationalen ganzen Zahlen
als Koeffizienten.
\par\nobreak\noindent\hfill\textsc{Fricke}.\par
\endgroup

\clearpage
\pdfbookmark[1]{Fragmente über die aus einer Kubikwurzel gebildeten ganzen algebraischen Zahlen}{de01-div-28-0}\SourceLeaf{28}
\begin{center}\large [FRAGMENTE ZUR THEORIE DER AUS EINER KUBIKWURZEL ZU BILDENDEN GANZEN ALGEBRAISCHEN ZAHLEN.]\end{center}

\begin{center}[1.]\end{center}\par\noindent\hspace*{\parindent}Es sei
\[
a+b\nu+c\nu\nu = t, \qquad \nu^3 = n,
\]
\noindent so setzen wir
\[
a^3+nb^3+nnc^3-3nabc = \varphi t,
\]
\[
(bb-ac)\nu\nu+(ncc-ab)\nu+(aa-nbc) = Ft.
\]
\noindent\textls{Theorem I.}
\[
tFt = \varphi t,
\]
\[
\left.\begin{aligned}
\varphi kt &= k^3 \varphi t \\
Fkt &= kk\,Ft
\end{aligned}\right\}\ \text{wenn } k \text{ eine Zahl}
\]
\[
\varphi tu = \varphi t . \varphi u, \qquad Ftu = Ft . Fu,
\]
\[
\varphi(Ft) = (\varphi t)^2, \qquad F(Ft) = (\varphi t)\,t.
\]

Wenn die Koeffizienten in $t$ keinen gemeinsamen Teiler haben, diejenigen in $Ft$ jedoch den
gemeinsamen Teiler $k$, und wenn man $Ft = kt^{\prime}$ setzt, so ist
\[
F(Ft) = kk\,Ft^{\prime} = t\varphi t
\]%

\SourceLeaf{29}\noindent also ist $\varphi t$ notwendig durch $kk$ teilbar, und die Koeffizienten in $Ft^{\prime}$ sind durch
$\dfrac{\varphi t}{kk}$ teilbar.

Sei $k$ der größte gemeinsame Teiler der Koeffizienten in $Ft$ und sei $Ft = ku$. Ist
$l$ der größte gemeinsame Teiler der Koeffizienten in $Fu$, so gilt
\[
Fu = lt, \qquad \varphi t = kkl, \qquad \varphi u = kll, \qquad tu = kl.
\]

Ferner sind die Koeffizienten von $\nu\nu$ in $t$, $u$ jeweils teilerfremd zu $k$, $l$.
Man setze $au \equiv v (\mathrm{mod.}\ l)$, wobei $a$ so gewählt werden kann, dass der Koeffizient von $\nu\nu$
in $v$ gleich 1 ist und für den Zahlenwert $v < \tfrac{1}{2} l$ gilt. Dann ist
\[
tv \equiv atu \equiv akl \equiv 0 (\mathrm{mod.}\ l);
\]
\noindent also setzt man
\[
\frac{tv}{l} = t^{\prime},
\]
\noindent daraus folgt
\[
\varphi t^{\prime} = \frac{kk\,\varphi v}{ll}
\]
\noindent und für den Zahlenwert gilt $t^{\prime} < \tfrac{1}{2} t$.
\begingroup\small
\[
\begin{array}{llll}
t=1,& \varphi t = 1 & & \\
t^{\prime}=v,& \varphi t^{\prime} = A^{\prime}, & l^{\prime} = \frac{A^{\prime}}{(\mathrm{Div.}\,Ft^{\prime})^2}, &
v^{\prime} \equiv a^{\prime}\,\frac{Ft^{\prime}}{\mathrm{Div.}} (\mathrm{mod.}\ l^{\prime}), \\
t^{\prime\prime}=\frac{t^{\prime}v^{\prime}}{l^{\prime}}, & \varphi t^{\prime\prime} = A^{\prime\prime}, & l^{\prime} = \frac{A^{\prime\prime}}{(\mathrm{Div.}\,Ft^{\prime\prime})^2}, & \\
t^{\prime\prime\prime}=\frac{t^{\prime\prime}v^{\prime\prime}}{l^{\prime\prime}}, & \varphi t^{\prime\prime\prime} = A^{\prime\prime\prime}, & l^{\prime\prime\prime} = \frac{A^{\prime\prime\prime}}{(\mathrm{Div.}\,Ft^{\prime\prime\prime})^2}, &
\end{array}
\]
\endgroup
usw.

\Needspace{11\baselineskip}\begin{center}[2.]\end{center}
\[
\begin{gathered}
a^3+nb^3+nnc^3-3nabc = D, \\
n = \nu^3, \\
a+b\nu+c\nu\nu = \Delta,
\end{gathered}
\]
\[
\begin{array}{lll}
bb-ac = A, & C-\nu\nu A = (a-\nu b)\Delta, & CC-nAB = aD, \\
ncc-ab = B, & \nu A - B = (b-\nu c)\Delta, & nAA-BC = bD, \\
aa-nbc = C, & \nu B - C = (\nu\nu c - a)\Delta, & BB-AC = cD.
\end{array}
\]

\SourceLeaf{30}
\[
D = \Delta(\nu\nu A+\nu B+C) = aC+nbA+ncB,
\]
\[
aA+bB+cC = 0 = aB+ncA+bC.
\]
\[
nA^3-B^3 = (bA-cB)D = (b^3-nc^3)D,
\]
\[
nB^3-C^3 = (ncB-aC)D = (nnc^3-a^3)D,
\]
\[
C^3-nnA^3 = (aC-nbA)D = (a^3-nb^3)D.
\]
\[
\Delta^3-3a\Delta^2+3C\Delta-D = 0,
\]
\[
\Delta^3-3\nu b\Delta^2+3\nu\nu A\Delta-D = 0,
\]
\[
\Delta^3-3\nu\nu c\Delta^2+3\nu B\Delta-D = 0.
\]
\[
\begin{aligned}\frac{B}{A} + \frac{C}{B} + \frac{nA}{C} &= 3\nu\\ &\quad + \frac{\Delta\Delta}{ABC}
\Bigl\{a(aA-bB)+\nu b(bB-cC)+\nu\nu c(cC-aA)\Bigr\}.\end{aligned}
\]

\Needspace{8\baselineskip}\begin{center}[3.]\end{center}\par\noindent\hspace*{\parindent}Ist eine Zahl $A$ oder ein Vielfaches davon durch die Form
\[
x^3+ny^3+nnz^3-3nxyz
\]
\noindent darstellbar, so ist $n$ ein kubischer Rest modulo $A$, und für den Ausdruck gilt
\[
\sqrt[3]{n} (\mathrm{mod.}\ A) \equiv \frac{xx-nyz}{nzz-xy} \equiv \frac{nyy-nxz}{xx-nyz} \equiv
\frac{nzz-xy}{yy-xz}.
\]

\Needspace{18\baselineskip}\begin{center}[4.]\end{center}

\[n=2,\quad D=1\]

\[
\begin{array}{ccc|ccc}
a & b & c & A & B & C \\
-1 & 1 & 0 & 1 & 1 & 1 \\
1 & -2 & 1 & 3 & 4 & 5 \\
1 & 3 & -3 & 12 & 15 & 19 \\
-7 & -2 & 6 & 46 & 58 & 73 \\
19 & -5 & -8 & 177 & 223 & 281 \\
-35 & 24 & 3 & 681 & 858 & 1081 \\
41 & -59 & 21 & 2620 & 3301 & 4159 \\
1 & 100 & -80 & 10080 & 12700 & 16001 \\
-161 & -99 & 180 & 38781 & 48861 & 61561 \\
\end{array}
\]

\Needspace{22\baselineskip}\SourceLeaf{31}
\[
\begin{array}{r|rrr}
n & a & b & c \\
\hline
2 & -1 & 1 & 0 \\
3 & 2 & 0 & -1 \\
4 & 1 & 1 & -1 \\
5 & 1 & -4 & 2 \\
6 & 1 & -6 & 3 \\
7 & 1 & -1 & 0 \\
8 & -2 & 0 & 1 \\
9 & -2 & 0 & 1 \\
10 & 1 & 6 & -3 \\
11 & 1 & 4 & -2 \\
12 & -107 & 33 & 6 \\
13 & 4 & 3 & -2 \\
14 & 1 & 2 & -1 \\
15 & 1 & -30 & 12 \\
16 & 1 & 50 & -20 \\
17 & 18 & -7 & 0 \\
19 & -8 & 3 & 0 \\
37 & 10 & -3 & 0 \\
\end{array}
\]

\Needspace{12\baselineskip}
\begingroup\small

\begin{center}\textbf{BEMERKUNGEN ÜBER DIE FRAGMENTE ZUR THEORIE DER AUS EINER KUBIKWURZEL
ZU BILDENDEN GANZEN ALGEBRAISCHEN ZAHLEN.}\end{center}\par\noindent\hspace*{\parindent}Die hier wiedergegebenen Entwicklungen stammen ungefähr aus derselben Zeit wie
der vorangehende Text »Zur Theorie der cubischen Reste«. Einer
Tagebuchnotiz zufolge begann \textsc{Gauss} insbesondere die Untersuchung zur Lösung der
Gleichung $x^3+ny^3+nnz^3-3nxyz=1$ am 23. Dez. 1808. Damit liegt
ein weiteres Zeugnis für das so frühe Auftreten ganzer algebraischer
Zahlen vor.

Im Sinne der neueren Zahlentheorie handelt es sich hier um ganze Zahlen
des reellen kubischen Körpers, der durch die reine Gleichung $x^3=n$
definiert ist. Dabei bezeichnet $t$ eine ganze Zahl dieses Körpers, $\varphi t$ die
Norm von $t$ und $Ft$ das ebenfalls im Körper enthaltene Produkt der zu
$t$ konjugierten Zahlen, die wir etwa $t_1$, $t_2$ nennen können.

\[
\varphi t = t t_1 t_2, \qquad Ft = t_1 t_2.
\]

\SourceLeaf{32}\noindent\hspace*{\parindent}Die unter [1] als »Theorem I« angegebenen Formeln ergeben sich daraus unmittelbar.
Es ist zwar ungewiss, aber sehr wahrscheinlich, dass
\textsc{Gauss} sie mithilfe der komplexen Faktoren $t_1$, $t_2$
aufgestellt hat.

Was \textsc{Gauss} mit der Bildung der Zahlenfolge $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$,
.\,.\,. bezweckte, ist nicht angegeben.

In den folgenden Entwicklungen sind an die Stelle von $t$, $\varphi t$,
$Ft$ die Bezeichnungen $\Delta$, $D$, $\nu\nu A+\nu B+C$ getreten. Es handelt
sich darum, den Zusammenhang zwischen den beiden Zahlen $a+b\nu+c\nu\nu$ und
$\nu\nu A+\nu B+C$ weiter zu verfolgen. Nach handschriftlichen Aufzeichnungen
\textsc{Scherings} kann man diese Formeln unmittelbar aus den Gleichungen des
»Theorems I« ablesen. Setzt man z.\,B. in

\[
F(Ft) = (\varphi t)\,t
\]

\noindent die jetzige Bedeutung von $t$, $\varphi t$ und $Ft$ ein, so ergibt sich

\[
F(Ft) = (BB-AC)\nu\nu + (nAA-BC)\nu + (CC-nAB)
\]
\[
(\varphi t)\,t = D(c\nu\nu+b\nu+a),
\]

\noindent und aus der Identität beider Ausdrücke folgt

\[
CC-nAB = Da, \qquad nAA-BC = Db, \qquad BB-AC = Dc.
\]

In \textsc{Gauss}' Handschrift findet sich bei Notiz [2] noch die Angabe zur angenäherten Korrektur

\begin{center}\textit{Correction von $\nu$ à peu près} $= -\dfrac{D^2}{9BCC},$\end{center}

\noindent sowie der unvollendete Satz zur Substitution in der ternären Form

\begin{center}\textit{Forma ternaria per subst.}\end{center}
\[
\begin{aligned}
x &= ax^{\prime}+by^{\prime}+cz^{\prime}, \\
y &= ncx^{\prime}+ay^{\prime}+bz^{\prime}, \\
z &= nbx^{\prime}+ncy^{\prime}+az^{\prime},
\end{aligned}
\]

\Needspace{9\baselineskip}\noindent der so zu deuten ist, dass die ternäre Form

\[
nnx^3+ny^3+z^3-3nxyz
\]

\noindent durch jene Substitution übergeht in

\[
D(nnx^{\prime3}+ny^{\prime3}+z^{\prime3}-3nx^{\prime}y^{\prime}z^{\prime}).
\]

Der Satz [3] über kubische Reste folgt direkt aus den durch die
vorangehenden Formeln begründeten Kongruenzen.

\[
nA^3-B^3 \equiv 0, \qquad nB^3-C^3 \equiv 0, \qquad C^3-nnA^3 \equiv 0 (\mathrm{mod.}\ D).
\]

Schließlich liefern die beiden numerischen Tabellen am Ende der Fragmente,
abgesehen von der für $n=8$ angegebenen Zahl $-2+\sqrt[3]{64}$ und den beiden
für $n=7$ und $n=9$ gemachten Angaben, bei denen allerdings nur Schreibfehler
vorzuliegen scheinen, lauter Zahlen $a+b\nu+c\nu\nu$ von der Norm $\pm 1$,
d.\,h. lauter Einheiten. In der ersten Tabelle, derjenigen für $n=2$, ist
$1+\sqrt[3]{2}+\sqrt[3]{4}$ die Fundamentaleinheit des Körpers, deren erste
neun Potenzen samt ihren reziproken Einheiten berechnet werden. Einer
brieflichen%

\SourceLeaf{33} Mitteilung von Herrn \textsc{Mehmke} verdanke ich die Kenntnis, dass \textsc{Gauss} auch in der
zweiten Tabelle (abgesehen von den drei genannten Fällen) für das System
derjenigen Einheiten, die sich mithilfe ganzzahliger $a$, $b$, $c$ in der
Gestalt $a+b\nu+c\nu\nu$ darstellen lassen, jedes Mal die zur
Fundamentaleinheit reziproke Einheit angegeben hat. In der Mehrzahl der
Fälle handelt es sich auch um die Fundamentaleinheit des Körpers.
Ausnahmen von dieser Regel liegen vor bei $n=16$, wo die achte Potenz der
Fundamentaleinheit angegeben ist, und bei $n=10$ und $n=19$, wo die
reziproken Fundamentaleinheiten die folgenden sind.

\[
\frac{7+\sqrt[3]{10}-2\sqrt[3]{100}}{3}, \qquad
\frac{2+2\sqrt[3]{19}-\sqrt[3]{19^2}}{3}.
\]

\par\noindent\hfill\textsc{Fricke.}\par\endgroup

\clearpage
\pdfbookmark[1]{Beweis der Irrationalität der Tangenten rationaler Bögen}{de01-div-34-0}\SourceLeaf{34}

\begin{center}\large BEWEIS DER IRRATIONALITÄT DER TANGENTEN RATIONALER BÖGEN IN EINER NEUEN GESTALT.\end{center}

\noindent\hspace*{\parindent}Die unendlichen Reihen

\[
P = 1-\frac{1}{2} . \frac{mm}{nn}+\frac{1}{2.4} . \frac{1}{1.3} . \frac{m^4}{n^4}-\frac{1}{2.4.6} . \frac{1}{1.3.5} . \frac{m^6}{n^6}+\text{und\,so\,weiter}
\]
\[
\begin{aligned}
P_1 &= \frac{m}{n}-\frac{1}{2} . \frac{1}{1.3} . \frac{m^2}{n^3}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5} . \frac{m^5}{n^5}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7} . \frac{m^7}{n^7}+\text{und\,so\,weiter}
\end{aligned}
\]
\[
\begin{aligned}
P_2 &= \frac{1}{1.3} . \frac{m^3}{n.n}-\frac{1}{2} . \frac{1}{1.3.5} . \frac{m^5}{n^4}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5.7} . \frac{m^7}{n^6}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7.9} . \frac{m^9}{n^8}+\text{und\,so\,weiter}
\end{aligned}
\]
\[
\begin{aligned}
P_3 &= \frac{1}{1.3.5} . \frac{m^5}{n^3}-\frac{1}{2} . \frac{1}{1.3.5.7} . \frac{m^7}{n^5}\\ &\quad+\frac{1}{2.4} . \frac{1}{1.3.5.7.9} . \frac{m^9}{n^7}-\frac{1}{2.4.6} . \frac{1}{1.3.5.7.9.11} . \frac{m^{11}}{n^9}+\text{und\,so\,weiter}
\end{aligned}
\]

\noindent und allgemein, von $\theta = 1$ an,

\[
\begin{aligned}
P_\theta = {}& \frac{1}{1.3.5\ldots(2\theta-1)} . \frac{m^{2\theta-1}}{n^\theta}
-\frac{1}{2} . \frac{1}{1.3.5\ldots(2\theta+1)} . \frac{m^{2\theta+1}}{n^{\theta+2}}
\\ &\,+\frac{1}{2.4} . \frac{1}{1.3.5\ldots(2\theta+3)} . \frac{m^{2\theta+3}}{n^{\theta+4}}
\\ &\,-\frac{1}{2.4.6} . \frac{1}{1.3.5\ldots(2\theta+5)} . \frac{m^{2\theta+5}}{n^{\theta+6}}+\text{und\,so\,weiter},
\end{aligned}
\]

\noindent wobei $m$, $n$ zunächst beliebige gegebene positive Größen bedeuten,
sind offenbar alle spätestens nach hinreichend weiter Fortsetzung
konvergent, und zwar schneller als jede fallende geometrische Folge.
Jede hat daher einen bestimmten endlichen Zahlenwert.

Ist bereits das zweite Glied von $P_\theta$ kleiner als das erste oder
gleich diesem, so ist das dritte von selbst kleiner als das zweite, das
vierte kleiner als das dritte und\,so\,weiter. Hierfür genügt es,
dass $2\theta+1$ mindestens $\dfrac{mm}{2nn}$ ist. Der
Wert von $P_\theta$ ist dann jedenfalls positiv, kleiner als das erste Glied und
größer als die Summe der beiden ersten Glieder.

\SourceLeaf{35}

Der Wert des Bruchs $\dfrac{P_\theta}{P_{\theta+1}}$ fällt folglich zu klein aus,
wenn man im Zähler die ersten beiden Glieder und im Nenner nur das erste
berücksichtigt. Mit anderen Worten, der wahre Wert dieses Bruchs ist größer als
$(2\theta+1) . \dfrac{n}{mm}\left\{1-\dfrac{1}{2(2\theta+1)}\dfrac{mm}{nn}\right\}$ oder
$\dfrac{n}{mm}(2\theta+1)-\dfrac{1}{2n}$. 
Hieraus folgt, dass $P_\theta, P_{\theta+1}, P_{\theta+2}$ und\,so\,weiter eine stets
abnehmende unendliche Folge von Größen bilden, sofern $2\theta+1$ mindestens
$\dfrac{mm}{n}+\dfrac{mm}{2nn}$ ist. Es ist also unmöglich, dass sämtliche Glieder der Folge
$P, P_1, P_2, P_3$ und\,so\,weiter zu ganzen Zahlen proportional sind. Dies wäre jedoch
notwendig der Fall, wenn $m$ und $n$ ganze Zahlen sind und
die ersten beiden Glieder dieser Folge $P, P_1$ in einem rationalen
Verhältnis zueinander stehen. Es gilt nämlich

\[
\begin{aligned}
P_2 &= nP_1 - mP\\
P_3 &= 3nP_2 - mmP_1\\
P_4 &= 5nP_3 - mmP_2\\
P_5 &= 7nP_4 - mmP_3\\
&\text{und\,so\,weiter,}
\end{aligned}
\]
\noindent allgemein, von der zweiten Formel an,

\[
P_{\theta+2} = (2\theta+1)nP_{\theta+1} - mmP_\theta.
\]

In diesen Formeln kann man die Größen $P, P_1, P_2$ und\,so\,weiter offenbar durch
zu ihnen proportionale Größen ersetzen. Wären aber die ersten beiden davon ganze Zahlen,
so wären auch alle folgenden ganze Zahlen, was, wie eben gezeigt, unmöglich ist.

Sind also $m, n$ ganze Zahlen, so kann der Wert des Bruchs
$\dfrac{P_1}{P}$, also die Tangente des Bogens
$\dfrac{m}{n}$, nicht rational sein.

\SourceLeaf{36}

\Needspace{8\baselineskip}
\begin{center}\small
BEMERKUNGEN ZU DEM AUFSATZE »BEWEIS DER IRRATIONALITÄT DER TANGENTEN
RATIONALER BÖGEN IN EINER NEUEN GESTALT«.
\end{center}
\par\noindent\hspace*{\parindent}Der erste einwandfreie Beweis, dass $\operatorname{tg}\dfrac{m}{n}$ für ganze Zahlen
$m, n$ irrational ist, wurde von \textsc{Legendre} in der vierten Anmerkung seiner »Éléments
de géométrie« (1794) entwickelt. Die Ausführungen von \textsc{Gauss} stimmen in den
Grundgedanken mit dem Beweis von \textsc{Legendre} überein. Neu ist die Art, wie
\textsc{Gauss} direkt aus den Potenzreihen der $P_\theta$ die unbegrenzte Abnahme dieser
Größen bei wachsendem $\theta$ nachweist. Über die hier einschlägigen
Untersuchungen \textsc{Lamberts} und \textsc{Legendres}, insbesondere über die vom
Letzteren an\,der\,zitierten Stelle vorgelegte Darstellung hat \textsc{Gauss} eine kritische
Besprechung aufgezeichnet, die hier jedoch nicht abgedruckt ist.

Eine andere Entwicklung, welche gleichfalls nicht abgedruckt ist, leitet aus den
Rekursionsformeln der $P_\theta$ angenäherte Darstellungen von $\operatorname{tg} m$
durch Quotienten ganzer rationaler Funktionen von $m$ ab. \textsc{Gauss} verwendet diese
Darstellungen zur Berechnung von Näherungswerten für $\tfrac{1}{2}\pi$.

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

\clearpage
\pdfbookmark[1]{Notiz über ein spezielles System linearer Gleichungen}{de01-div-37-0}\SourceLeaf{37}

\begin{center}
\large [NOTIZ ZUR LÖSUNG EINES SPEZIELLEN SYSTEMS
LINEARER GLEICHUNGEN.]
\end{center}

\begin{center}
Aufgabe.
\end{center}

\noindent\hspace*{\parindent}Mithilfe der fünf Gleichungen

\[
\begin{aligned}
aP + bQ + cR + dS + eT &= A,\\[3pt]
bP + cQ + dR + eS + aT &= B,\\[3pt]
cP + dQ + eR + aS + bT &= C,\\[3pt]
dP + eQ + aR + bS + cT &= D,\\[3pt]
eP + aQ + bR + cS + dT &= E,
\end{aligned}
\]

\noindent sind die Unbekannten $P, Q, R, S, T$ aus den übrigen Größen zu bestimmen.

\Needspace{13\baselineskip}
\begin{center}
Lösung.
\end{center}

\noindent\hspace*{\parindent}Man bestimme $p, q, r, s, t$ so, dass

\[
\begin{aligned}
ap + bq + cr + ds + et &= 1,\\[3pt]
bp + cq + dr + es + at &= 0,\\[3pt]
cp + dq + er + as + bt &= 0,\\[3pt]
dp + eq + ar + bs + ct &= 0,\\[3pt]
ep + aq + br + cs + dt &= 0,
\end{aligned}
\]

\SourceLeaf{38}

\noindent gilt. Dann ist

\[
\begin{aligned}
P &= Ap + Bq + Cr + Ds + Et,\\[3pt]
Q &= Aq + Br + Cs + Dt + Ep,\\[3pt]
R &= Ar + Bs + Ct + Dp + Eq,\\[3pt]
S &= As + Bt + Cp + Dq + Er,\\[3pt]
T &= At + Bp + Cq + Dr + Es.
\end{aligned}
\]

\Needspace{19\baselineskip}Man geht wie folgt vor. Es sei $\varepsilon$ eine Wurzel der
Gleichung $x^5=1$. Man setze

\[
\begin{aligned}
p+q+r+s+t &= \frac{1}{a+b+c+d+e},\\[3pt]
p+q\varepsilon+r\varepsilon\varepsilon+s\varepsilon^3+t\varepsilon^4
  &= \frac{1}{a+b\varepsilon^4+c\varepsilon^3+d\varepsilon\varepsilon+e\varepsilon},\\[3pt]
p+q\varepsilon\varepsilon+r\varepsilon^4+s\varepsilon+t\varepsilon^3
  &= \frac{1}{a+b\varepsilon^3+c\varepsilon+d\varepsilon^4+e\varepsilon\varepsilon},\\[3pt]
p+q\varepsilon^3+r\varepsilon+s\varepsilon^4+t\varepsilon\varepsilon
  &= \frac{1}{a+b\varepsilon\varepsilon+c\varepsilon^4+d\varepsilon+e\varepsilon^3},\\[3pt]
p+q\varepsilon^4+r\varepsilon^3+s\varepsilon\varepsilon+t\varepsilon
  &= \frac{1}{a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4},
\end{aligned}
\]

\noindent woraus sich $p, q, r, s, t$ leicht ableiten lassen.

\Needspace{16\baselineskip}Man setze nämlich

\[
\begin{aligned}
&(a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4)
(a+b\varepsilon\varepsilon+c\varepsilon^4+d\varepsilon+e\varepsilon^3)\\
&\quad(a+b\varepsilon^3+c\varepsilon+d\varepsilon^4+e\varepsilon\varepsilon)
\\
&= \mathfrak{A}+\mathfrak{B}\varepsilon+\mathfrak{C}\varepsilon\varepsilon
  +\mathfrak{D}\varepsilon^3+\mathfrak{E}\varepsilon^4,
\end{aligned}
\]
\[
\begin{aligned}
\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\mathfrak{D}+\mathfrak{E} &= \mathfrak{M},\\[3pt]
a+b+c+d+e &= m,\\[3pt]
\mathfrak{A}a+\mathfrak{B}b+\mathfrak{C}c+\mathfrak{D}d+\mathfrak{E}e &= M,\\[3pt]
\frac{M-m\mathfrak{M}}{m(5M-m\mathfrak{M})} &= n.
\end{aligned}
\]

\Needspace{14\baselineskip}Dann ist

\[
\begin{aligned}
p &= \frac{4\mathfrak{A}}{5M-m\mathfrak{M}} + n,\\[3pt]
q &= \frac{4\mathfrak{B}}{5M-m\mathfrak{M}} + n,\\[3pt]
r &= \frac{4\mathfrak{C}}{5M-m\mathfrak{M}} + n,\\[3pt]
s &= \frac{4\mathfrak{D}}{5M-m\mathfrak{M}} + n,\\[3pt]
t &= \frac{4\mathfrak{E}}{5M-m\mathfrak{M}} + n.
\end{aligned}
\]

\clearpage
\pdfbookmark[1]{Mechanischer Satz über die Wurzeln einer ganzen Funktion}{de01-div-39-0}\SourceLeaf{39}

\begin{center}
\textbf{[MECHANISCHER SATZ ÜBER DIE WURZELN EINER GANZEN
FUNKTION $f(x)$ UND IHRER ABLEITUNG $f^{\prime}(x)$.]}
\end{center}

\noindent\hspace*{\parindent}Sind $\begin{array}{c}a,\,b,\,c,\,.\,.,\,m,\,n\\ a^{\prime},\,b^{\prime},\,c^{\prime},\,.\,.,\,m^{\prime}\end{array}$ die
Wurzeln der Gleichung $\begin{array}{c}f\,x=0\\ f^{\prime}\,x=0,\end{array}$ wobei $f^{\prime}x=\dfrac{d\,f\,x}{d\,x}$,
und bezeichnen dieselben Buchstaben die entsprechenden Punkte in der Ebene, so herrscht, wenn
man sich in $a,\,b,\,c,\,.\,.,\,m,\,n$ gleiche abstoßende oder anziehende Massen denkt, die umgekehrt proportional
zur Entfernung wirken, in $a^{\prime},\,b^{\prime},\,c^{\prime},\,.\,.,\,m^{\prime}$ Gleichgewicht.

\Needspace{9\baselineskip}
\begin{center}
\textbf{BEMERKUNGEN ZU DEN BEIDEN VORSTEHENDEN ALGEBRAISCHEN NOTIZEN.}
\end{center}

\noindent\hspace*{\parindent}Die erste der beiden hier mitgeteilten Notizen stammt wahrscheinlich aus den Jahren 1826--28. Sie
dient dazu, ein System von fünf linearen Gleichungen mit einer besonders einfachen, symmetrisch
aufgebauten Determinante mithilfe der fünften Einheitswurzeln zu lösen. Beim Beweis der
sich ergebenden Darstellungen für die fünf Größen $p,\,q,\,r,\,s,\,t$ beachte man,
dass die Norm der komplexen Zahl $a+b\varepsilon+c\varepsilon\varepsilon+d\varepsilon^3+e\varepsilon^4$
sich in der Form $\frac{1}{4}(5M-m\mathfrak{M})$ darstellen lässt. 

Die zweite Notiz hat \textsc{Gauss} wahrscheinlich im Jahr 1846 aufgezeichnet. Zum Beweis
richte man die Ebene so aus, dass eine der Lösungen von $f^{\prime}(x)=0$ im Ursprung liegt.
Dann gilt:

\[
\begin{aligned}
\frac{1}{a}+\frac{1}{b}+\frac{1}{c}+\cdots+\frac{1}{n}&=0,\\[3pt]
\frac{a_0}{a\,a_0}+\frac{b_0}{b\,b_0}+\frac{c_0}{c\,c_0}+\cdots+\frac{n_0}{n\,n_0}&=0,
\end{aligned}
\]

\noindent wobei $a_0$ zu $a$, $b_0$ zu $b$ usw. komplex konjugiert sein sollen. Die mechanische Deutung der
letzten Gleichung liefert den Satz von \textsc{Gauss}.
\par\nobreak\hfill\textsc{Fricke.}\par

\clearpage
\pdfbookmark[0]{Analysis und Funktionentheorie}{de01-div-40-0}\hypertarget{de01-div-40-0}{}\zlabel{de01-div-40-0}\SourceLeaf{40}

\vspace*{4cm}
\begin{center}
\textbf{\Large ANALYSIS UND FUNKTIONENTHEORIE.}

\vspace{1em}
\textbf{NACHTRÄGE ZU BAND III.}
\end{center}
\clearpage

\SourceLeaf{41}

\pdfbookmark[1]{Über die Integration der Differentialformel}{de01-div-42-0}\SourceLeaf{42}

\begin{center}
\textbf{NACHLASS.}
\end{center}

\begin{center}
\textbf{ÜBER DIE INTEGRATION DER DIFFERENTIALFORMEL}\\
$(1+n\cos\varphi)^{\nu}. d\varphi.$
\end{center}

\noindent\hspace*{\parindent}\textls{Vorrede.} Der größte Teil der sogenannten Integralrechnung wird durch Entwicklung und Behandlung von Reihen bewältigt. Das einzige Verfahren, das man darin neben dem Probieren und dem Rückgriff auf bekannte Differentiationen findet, besteht darin, eine gegebene Differentialgröße in eine Reihe zu entwickeln, deren einzelne Glieder sich jeweils leicht integrieren lassen. Bei einer endlichen Reihe gelangt man so zu einem in jeder Hinsicht vollständigen Ausdruck. Eine unendliche Reihe stellt den gesuchten Zusammenhang der Unbekannten weniger vollkommen dar. Wenn sie jedoch so fortschreitet, dass eine Annäherung möglich ist, was sich in den meisten Fällen durch geeignete Behandlung erreichen lässt, genügt sie mit Recht für gewöhnliche Zwecke und gilt als gleichwertig mit einer Gleichung, sofern es zwischen den gegebenen Veränderlichen tatsächlich eine solche gibt. Wegen der meist umständlichen und scheinbar unregelmäßigen Glieder der Reihe ist es freilich eine schwierige Aufgabe, ihr Gesetz durch einen allgemeinen Ausdruck zu bestimmen und diesen Ausdruck durch einen Beweis zu sichern. Beides fordern die drohende Gefahr eines Fehlers, der sich in eine aus bloßer, plausibel gemachter Vermutung hervorgegangene Rechnung einschleichen kann, und die Würde der Wissenschaft. Die vorliegende kleine Abhandlung soll ein Beispiel einer solchen Untersuchung geben. Sie befasst sich mit der Integration der Formel $d\varphi(1+n\cos\varphi)^{\nu}$ durch Reihen, wobei $n$ und $\nu$ nach Belieben gewählte bestimmte Zahlen sind. Diese Formel ist von hervorragendem Nutzen in der physikalischen Astronomie und erschien dem berühmten \textsc{Euler} so wichtig, dass er ihr ohne Zögern ein ganzes Kapitel seiner Institutionum Calculi Integralis\HistoricalNote{*)}{*)}{Kap. VI, Bd. I.}%

\SourceLeaf{43}widmete. Das dort nicht in voller Allgemeinheit ausgedrückte Gesetz in übersichtlicherer Schreibweise zu bestimmen und mit strengem Beweis aus seiner eigentlichen Quelle herzuleiten, schien mir der Mühe wert.

Zunächst will ich kurz einige Vorbemerkungen zu einem neuen Zeichen machen, das bei der Darstellung allgemeiner Reihenglieder sehr nützlich ist. Bei Reihen, besonders bei den komplizierteren, geschieht es oft, dass die ungeraden Glieder einem anderen Gesetz zu folgen scheinen als die geraden, und dass die Reihe dann gewöhnlich in zwei voneinander getrennte Reihen zerlegt wird. Da dies mit einer Verlängerung des Ausdrucks verbunden ist und sozusagen die Einheitlichkeit des Ausdrucks aufhebt, durch die allein sich eine unbestimmte Reihe behandeln lässt, würde es die Verwendung von Reihen in enge Grenzen einschließen, wenn man nicht auf irgendeine Weise Abhilfe schüfe. Das allgemeinere Verfahren, das ich nun vorschlagen möchte, scheint sich von selbst aus dem Verfahren zu ergeben, mit dem der einfachste mögliche Unterschied zwischen den geraden und ungeraden Gliedern einer Reihe, nämlich dass die einen positiv und die anderen negativ sind, in das allgemeine Glied selbst aufgenommen wird. Das allgemeine Glied einer Reihe sei $m^{\text{tus}} = Q$. Soll es für gerades $m$ positiv und für ungerades $m$ negativ sein, so stelle ich ihm den Faktor $(-1)^m$ voran. Sollen die Vorzeichen in umgekehrter Ordnung aufeinanderfolgen, so stelle ich $(-1)^{m+1}$ voran\HistoricalNote{*)}{*)}{Der berühmte\ \textsc{Kaestner} war so freundlich, diesem Zeichen seine Zustimmung nicht zu versagen, als ich es ihm vorschlug. Auf seine Autorität gestützt, habe ich es bereits mehrfach in analytischen Untersuchungen verwendet.}. Ebenso sei der allgemeine Ausdruck für das Glied $m^{\text{ti}}$ bei geradem $m$ $= P$ und bei ungeradem $= Q$, sodass $P$ einem ganz anderen Gesetz folgt als $Q$. Ich behaupte, dass das Glied $m^{\text{tum}}$ allgemein $\frac{1-(-1)^m}{2}Q+\frac{1-(-1)^{m+1}}{2}P$ ist. Denn ist $m$ gerade, so ergibt $(-1)^m=1$ den Wert $\frac{1-(-1)^m}{2}=0$ und $(-1)^{m+1}=-1$ den Wert $\frac{1-(-1)^{m+1}}{2}=1$. Dadurch fällt der erste Teil weg und der andere wird wie verlangt $=P$. Ist dagegen $m$ ungerade, so gilt $(-1)^{m+1}=1$ und daher $\frac{1-(-1)^{m+1}}{2}=0$, zugleich $(-1)^m=-1$ und daraus $\frac{1-(-1)^m}{2}=1$. Der zweite Teil verschwindet und der erste bleibt wie vorausgesetzt $=Q$. Um nur ein Beispiel anzuführen, das den Nutzen der Schreibweise deutlich macht, nehme ich an, was unten bewiesen wird, dass sich eine beliebige Potenz des Kosinus eines gegebenen Winkels, z.\,B.\ $\cos\varphi^n$, stets in eine Reihe nach Kosinus von Vielfachen desselben Winkels entwickeln lässt. Dabei gilt das Gesetz, dass die Reihe bei geradem $n$ nach geraden Vielfachen fortschreitet und ihr Glied $r^{\text{tus}}$ unter Weglassung des Koeffizienten $\cos 2r\varphi$ ist. Bei ungeradem $n$ schreitet sie dagegen nach ungeraden Vielfachen fort und ihr Glied lautet dann $r^{\text{tus}} = \cos(2r+1)\varphi$. Der allgemeine Ausdruck lässt sich daher wie folgt angeben. In der Reihe, in die $\cos\varphi^n$%

\SourceLeaf{44}entwickelt wird, lautet das allgemeine Glied $r^{\text{tum}} = \cos\left(2r+\frac{1-(-1)^n}{2}\right)\varphi$. Denn bei geradem $n$ vereinfacht sich diese Form offenbar zu $\cos 2r\varphi$, bei ungeradem geht sie in $\cos(2r+1)\varphi$ über.

In der kleinen Abhandlung selbst habe ich diese allgemeine Schreibweise nur in der abschließenden Formel (\S\,11) angewandt. Sie könnte zwar schon in den Untersuchungen, die zu dieser Formel führen, mit Nutzen angewandt werden. Ich hielt es jedoch für geboten, dort darauf zu verzichten, weil die nötigen Zusätze über die Umformung solcher Zeichen bei ihrem Eintritt in die Rechnungen selbst die Darstellung übermäßig verlängert und mich über die Grenzen der Abhandlung hinausgeführt hätten. Es schien mir zweckmäßiger, die Behandlung solcher Zeichen, wenn die von ihnen betroffenen Glieder in längere Rechnungen eingehen, und die für deren übersichtliche Durchführung erforderlichen Verfahren in einer eigenen Untersuchung zusammenzufassen.

1. Die Integration der vorgeschlagenen Formel scheint zunächst sehr leicht durchführbar. Denn die gegebene Größe $(1+n\cos\varphi)^\nu$ lässt sich nach dem binomischen Lehrsatz in eine Reihe nach aufeinanderfolgenden ganzzahligen Potenzen von $\cos\varphi$ umwandeln. Multipliziert man ihre einzelnen Glieder mit $d\varphi$ und integriert sie, so erhält man das Gesuchte. Das ist zwar richtig, doch führt dieser Weg zu sehr komplizierten Ausdrücken. Jeder Teil des gesuchten Integrals wird nämlich durch eine recht lange Reihe dargestellt. Daher empfiehlt sich ein anderes Verfahren. Es beruht darauf, dass sich nach den Regeln der analytischen Trigonometrie jede Potenz von $\cos\varphi$ mit positivem ganzzahligen Exponenten in eine sehr übersichtliche Reihe entwickeln lässt, deren Glieder nur die Kosinus von Vielfachen von $\varphi$ enthalten. Die gestellte Aufgabe wird also so gelöst, dass zuerst $(1+n\cos\varphi)^\nu$ durch eine Reihe nach Potenzen von $\cos\varphi$ dargestellt wird. Dann wird nach dem zuvor festgestellten allgemeinen Gesetz jedes ihrer Glieder in eine neue Reihe nach Kosinus von Vielfachen verwandelt. Schließlich fasst man aus allen diesen Reihen die Glieder zusammen, die den Kosinus desselben Winkels enthalten. Die daraus hervorgehende neue und gehörig geordnete Reihe lässt sich nach Multiplikation mit $d\varphi$ sofort integrieren.

2. Zuerst ist also das Gesetz zu untersuchen, nach dem eine Potenz eines gegebenen Kosinus durch die Kosinus von Vielfachen des Winkels dargestellt wird. Dieser Untersuchung liegt die elementare trigonometrische Formel\HistoricalNote{*)}{*)}{\textsc{Kaestner}, Astron. Abh., Erste Sammlung, I, 10.} zugrunde, nach der gilt

\SourceLeaf{45}
\[ \cos a \cos b = \tfrac12\cos(a-b)+\tfrac12\cos(a+b). \]

\par\noindent\hspace*{\parindent}Man nehme nun $\cos\varphi$. Mit $\cos\varphi$ multipliziert ergibt dies $\cos\varphi . \cos\varphi$. Führt man die Multiplikation aus, so wird dieses Produkt durch $\cos\varphi^2$ dargestellt. Löst man es dagegen nach der eben angegebenen Formel in eine Summe auf, so wird es durch $\tfrac12+\tfrac12\cos 2\varphi$ dargestellt. Es ist also $\cos\varphi^2 = \tfrac12+\tfrac12\cos 2\varphi$. Geht man auf dieselbe Weise zu höheren Potenzen über, so erhält man nach und nach die folgenden Formeln

\[ \cos\varphi^3 = \tfrac34\cos\varphi + \tfrac14\cos 3\varphi ; \]
\[ \cos\varphi^4 = \tfrac38 + \tfrac48\cos 2\varphi + \tfrac18\cos 4\varphi ; \]
\[ \cos\varphi^5 = \tfrac{10}{16}\cos\varphi + \tfrac{5}{16}\cos 3\varphi + \tfrac{1}{16}\cos 5\varphi ; \]
\[ \cos\varphi^6 = \tfrac{10}{32} + \tfrac{15}{32}\cos 2\varphi + \tfrac{6}{32}\cos 4\varphi + \tfrac{1}{32}\cos 6\varphi ; \]
\[ \cos\varphi^7 = \tfrac{35}{64}\cos\varphi + \tfrac{21}{64}\cos 3\varphi + \tfrac{7}{64}\cos 5\varphi + \tfrac{1}{64}\cos 7\varphi ; \]
\[ \cos\varphi^8 = \tfrac{35}{128} + \tfrac{56}{128}\cos 2\varphi + \tfrac{28}{128}\cos 4\varphi + \tfrac{8}{128}\cos 6\varphi + \tfrac{1}{128}\cos 8\varphi . \]

\par\noindent Aus diesen Rechnungen lässt sich das allgemeine Gesetz leicht ableiten. Bei geraden Potenzen von $\cos\varphi$ treten nur Kosinus gerader Vielfacher von $\varphi$ auf, deren größtes durch den gegebenen Exponenten bestimmt ist. Bei ungeraden Potenzen treten nach derselben Regel Kosinus ungerader Vielfacher auf. Die geraden Potenzen folgen jedoch nicht ganz demselben Gesetz wie die ungeraden.

$\alpha$. Das mit $\cos 0\varphi = 1$ multiplizierte Anfangsglied bei den geraden Potenzen hat einen Koeffizienten, dessen Nenner wie bei allen übrigen Gliedern eine Potenz von 2 ist, deren Exponent um eins kleiner ist als der Exponent der vorgegebenen Potenz. Der Zähler ist im Wesentlichen ein zur gegebenen Potenz gehöriger Binomialkoeffizient, und zwar die Hälfte des mittleren, wenn man diese Koeffizienten der Reihe nach entwickelt. Die übrigen Glieder enthalten ein Vielfaches von $\varphi$, das dem Doppelten des Index des Gliedes entspricht. In ihrem Koeffizienten steht derselbe Nenner wie im Anfangsglied. Als Zähler steht darin ein Binomialkoeffizient derselben Potenz, der um so viele Stellen auf den des Anfangsgliedes folgt, wie der Index des Gliedes angibt. Dieses Gesetz lässt sich allgemein so angeben. Die Reihe für $\cos\varphi^{2m}$ hat das Anfangsglied\HistoricalNote{*)}{*)}{\textsc{Euler}s Ausdruck für dieses Gesetz, der nicht auf Binomialkoeffizienten zurückgeführt ist, stimmt der Sache nach mit dem vorgeschlagenen überein, scheint aber weniger übersichtlich.

Ich brauche kaum zu erwähnen, dass ich Binomialkoeffizienten stets nach der Schreibweise \textsc{Hindenburg}s bezeichne und, dem berühmten\ \textsc{Kaestner} folgend, bei Reihen stets das Anfangsglied von den folgenden Gliedern unterscheide.}

\[ \frac{1}{2^{2m-1}} . \frac{{}^{2m}\mathfrak{B}^{(m)}}{2}, \]

\par\noindent\SourceLeaf{46}%
und das allgemeine Glied $r^{\text{tus}}$

\[ = \frac{1}{2^{2m-1}}{}^{2m}\!\mathfrak{B}^{(m+r)}\! . \cos 2r\varphi. \]

$\beta$. Die ungeraden Potenzen folgen, wie sich zeigt, demselben Gesetz, außer dass
\noindent der Zähler des Anfangsgliedes den ganzen späteren der mittleren Binomialkoeffizienten der gegebenen Potenz enthält (bei ungeradem Exponenten treten nämlich zwei mittlere und einander gleiche Koeffizienten auf). Das allgemeine Gesetz der Reihe lautet also wie folgt. Die Reihe für $\cos\varphi^{2m-1}$ hat das
\noindent Anfangsglied

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi, \]

\noindent und das allgemeine Glied $r^{\text{tus}}$

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi. \]

3. Nehmen wir nun zunächst an, dass das vorgeschlagene Gesetz für eine beliebige ungerade Potenz gilt, z.\,B.\ für die Potenz $(2m-1)^{\text{ta}}$, und dass somit gilt

\[
\begin{aligned}
\cos\varphi^{2m-1} & = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\cos 3\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+2)}\cos 5\varphi + \text{etc.},
\end{aligned}
\]

\noindent Die um eins höhere gerade Potenz erhält man, indem man beide Seiten der Gleichung mit $\cos\varphi$ multipliziert. Jedes auf diese Weise gebildete Glied der Reihe enthält ein Produkt aus zwei Kosinus, das sich nach dem bekannten Satz leicht in die Summe zweier Kosinus auflösen lässt. So ergibt sich

\[
\begin{aligned}
\cos\varphi^{2m} & = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\cos\varphi . \cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\cos 3\varphi . \cos\varphi +\\
&{} \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+2)}\cos 5\varphi . \cos\varphi + .\,.\,.
\end{aligned}
\]

\noindent Da nun

\[ \cos\varphi\cos\varphi = \tfrac12+\tfrac12\cos 2\varphi, \]

\noindent wird das Anfangsglied zu

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)} . \tfrac12 +
\frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m)}\frac{\cos 2\varphi}{2}, \]

\noindent und nach demselben Gesetz wird das erste Glied zu

\[ = \frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)} . \frac{\cos 2\varphi}{2} +
\frac{1}{2^{2m-2}}{}^{2m-1}\!\mathfrak{B}^{(m+1)}\frac{\cos 4\varphi}{2}. \]

\par\noindent\SourceLeaf{47}%
\hspace*{\parindent}Zunächst ist klar, dass das mit $\cos 0\varphi = 1$ multiplizierte Glied, d.\,h. das Anfangsglied der neuen Reihe, allein aus der Auflösung des Anfangsgliedes in eine Summe hervorgeht. Bei den übrigen Gliedern enthalten beide Teile der jeweils entstehenden Summe den Kosinus eines geraden Vielfachen von $\varphi$. Das Anfangsglied der neuen Reihe ist also
\[
\frac{1}{2^{2m-2}} . \frac{1}{2}\,{}^{2m-1}\mathfrak{B}^{(m)}
= \frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m)}.
\]

\par\noindent Dieser Binomialkoeffizient ist der spätere der mittleren Koeffizienten seiner Potenz. Addiert man zu ihm den anderen mittleren Koeffizienten, dem er gleich ist, so erhält man den Koeffizienten mit demselben Index für die nächsthöhere Potenz. Es gilt daher
\[
{}^{2m-1}\mathfrak{B}^{(m)} .  2 = {}^{2m}\mathfrak{B}^{(m)},
\]
und der Ausdruck lässt sich so darstellen. Das Anfangsglied ist
\[
= \frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}.
\]

\par\noindent Zur Bestimmung des allgemeinen Gesetzes für die übrigen Glieder nehme man aus\hfill\mbox{}\linebreak $\cos\varphi^{2m-1} . \cos\varphi$
das allgemeine Glied $r^{\text{tus}}$
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi . \cos\varphi.
\]
Da
\[
\cos(2r+1)\varphi . \cos\varphi = \tfrac{1}{2}\cos 2r\varphi + \tfrac{1}{2}\cos(2r+2)\varphi,
\]
lässt sich dieses Glied in die folgenden Teile auflösen
\[
\frac{1}{2^{2m-2}} . \frac{1}{2} . {}^{2m-1}\mathfrak{B}^{(m+r)}\cos 2r\varphi
+ \frac{1}{2^{2m-2}} . \frac{1}{2} . {}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+2)\varphi.
\]

Daraus ersieht man, dass bei dieser Umformung aus jedem ungeraden Vielfachen zwei gerade hervorgehen, das nächsthöhere und das nächstniedrigere. So treten in der neuen Reihe nur Kosinus gerader Vielfacher auf. Jeder erhält einen Koeffizienten, der sich aus zwei benachbarten Koeffizienten der angenommenen Reihe zusammensetzt. Aus der Umformung des Gliedes $r^{\text{to}}$ von
\[
\cos\varphi^{2m-1} . \cos\varphi
\]
geht nämlich hervor, dass sowohl dessen bereits gefundener erster Teil
\[
\frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos 2r\varphi,
\]

\SourceLeaf{48}
als auch der zweite Teil des vorhergehenden Gliedes $(r-1)^{\text{ti}}$,
\[
= \frac{1}{2^{2m-1}}\,{}^{2m-1}\mathfrak{B}^{(m+r-1)}\cos 2r\varphi,
\]
mit $\cos 2r\varphi$ multipliziert sind. Die übrigen Glieder ergeben kleinere oder größere Vielfache. Fasst man also diese Glieder zusammen, so erhält man in der neuen Reihe für $\cos\varphi^{2m}$ das allgemeine Glied $r^{\text{tus}}$. Wegen
\[
{}^{2m-1}\mathfrak{B}^{(m+r)} + {}^{2m-1}\mathfrak{B}^{(m+r-1)} = {}^{2m}\mathfrak{B}^{(m+r)},
\]
nimmt es die Form an
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \cos 2r\varphi.
\]

\par\noindent Dieser Ausdruck stimmt mit dem unten für die geraden Potenzen angenommenen Gesetz vollständig überein. Daraus folgt, dass dieses Gesetz für eine gerade Potenz gilt, sobald es für die nächstniedrigere ungerade Potenz bewiesen ist.

4. Nun multipliziere man die eben für $\cos\varphi^{2m}$ hergeleitete Reihe
\[
\cos\varphi^{2m} = \frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\cos 2\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+2)}\cos 4\varphi + .\,.\,.
\]
\[
{} + \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi + .\,.\,.
\]
mit $\cos\varphi$. Auf der einen Seite erhält man so $\cos\varphi^{2m+1}$, auf der anderen in jedem Glied außer dem Anfangsglied ein Produkt zweier Kosinus, das wie zuvor in zwei Teile zu zerlegen ist. So liefert das erste Glied
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\cos 2\varphi\cos\varphi
\]
die Teile
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\frac{1}{2}\cos\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+1)}\frac{1}{2}\cos 3\varphi.
\]

\par\noindent Addiert man seinen ersten Teil zu dem einzigen Teil, den das Anfangsglied liefert,
\[
\frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2}\cos\varphi,
\]
so erhält man das Anfangsglied der neuen Reihe
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+1)}\cos\varphi.
\]

\par\noindent\SourceLeaf{49}%
\hspace*{\parindent}Das allgemeine Glied $r^{\text{tus}}$
\[
= \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi\cos\varphi,
\]
\par\noindent ergibt, in Teile zerlegt,
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \frac{1}{2}\cos(2r-1)\varphi
+ \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)} . \frac{1}{2}\cos(2r+1)\varphi.
\]

\par\noindent Hier treten also nur ungerade Vielfache auf, von denen je zwei benachbarte aus jedem Glied der gegebenen Reihe entstehen. Sucht man daher das Glied $(r-1)^{\text{tum}}$ der neuen Reihe, das offenbar mit $\cos(2r-1)\varphi$ multipliziert ist, so nimmt man aus dem Glied $(r-1)^{\text{to}}$ der entwickelten Reihe den zweiten Teil
\[
= \frac{1}{2^{2m}}\,{}^{2m}\mathfrak{B}^{(m+r-1)}\cos(2r-1)\varphi,
\]
und aus dem Glied $r^{\text{to}}$ den ersten Teil
\[
\frac{1}{2^{2m}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos(2r-1)\varphi
\]
und erhält durch Addition
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+r)}\cos(2r-1)\varphi.
\]

\par\noindent So nimmt für $\cos\varphi^{2m+1}$ das allgemeine Glied $(r-1)^{\text{tus}}$ die hier vorgeschlagene Form an. Oder man erhält, wenn man lieber für $r$ den Ausdruck $r+1$ einsetzt, das Glied
$r^{\text{tus}}$
\[
\frac{1}{2^{2m}}\,{}^{2m+1}\mathfrak{B}^{(m+1+r)}\cos(2r+1)\varphi.
\]

\par\noindent Es ist nun klar, dass dieses Gesetz, das für $\cos\varphi^{2m+1}$ das Glied $r^{\text{tum}}$ darstellt, mit dem für $\cos\varphi^{2m-1}$ angenommenen Gesetz für das Glied $r^{\text{to}}$
\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)\varphi,
\]
so übereinstimmt, dass sich das erstere unmittelbar ergibt, sobald man im letzteren $m$ durch $m+1$ ersetzt.

\par\noindent\hspace*{\parindent}Da dieses unbegrenzte Fortschreiten durch den Beweis gesichert ist, liegt auf der Hand, dass das Gesetz sowohl für gerade als auch für ungerade Potenzen von $\cos\varphi$ allgemein gilt.

5. Obwohl es nicht zu der vorliegenden Untersuchung gehört, sei hier bemerkt, dass sich aus dem Gesetz, das die Potenzen des Kosinus durch Vielfache des gegebenen Winkels darstellt, unmittelbar ein entsprechendes Gesetz für die Potenzen des Sinus ergibt. Dazu braucht man nur zu beachten, dass
$\cos(90^{0}-\varphi) = \sin\varphi$.

\par\noindent\SourceLeaf{50}%
\hspace*{\parindent}Da $\cos\varphi^{2m-1}$ eine Reihe mit dem Anfangsglied
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\cos\varphi
\]
ist, erhält man durch Einsetzen von $90^{0}-\varphi$ anstelle von $\varphi$ für $\sin\varphi^{2m-1}$ das Anfangsglied
\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\sin\varphi
\]
und allgemein durch dieselbe Einsetzung für $\sin\varphi^{2m-1}$ das Glied $r^{\text{tus}}$
\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\cos(2r+1)(90^{0}-\varphi).
\]
Nun gilt
\[
\begin{aligned}
\cos(2r+1)(90^{0}-\varphi) &= \cos\big((2r+1)90^{0} - (2r+1)\varphi\big)\\
&= \cos(2r+1)90^{0} . \cos(2r+1)\varphi\\&\quad + \sin(2r+1)90^{0} . \sin(2r+1)\varphi.
\end{aligned}
\]
und da
\[
\sin(2r+1)90^{0} = (-1)^r, \qquad \cos(2r+1)90^{0} = 0,
\]
wird diese Größe zu
\[
= (-1)^r\sin(2r+1)\varphi,
\]
und das allgemeine Glied von $\sin\varphi^{2m-1}$, nämlich $r^{\text{tus}}$, zu
\[
= \frac{(-1)^r}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+r)}\sin(2r+1)\varphi.
\]

Ersetzt man dagegen in der Reihe, die $\cos\varphi^{2m}$ darstellt, den Winkel $\varphi$ durch $90^{0}-\varphi$, so bleibt das Anfangsglied unverändert. Das allgemeine Glied $r^{\text{tus}}$, das
\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi,
\]
lautet, ändert sich so, dass es
\[
\begin{aligned}
\cos 2r(90^{0}-\varphi) &= \cos(2r\,90^{0} - 2r\varphi)\\
&= \cos 2r\,90^{0} . \cos 2r\varphi + \sin 2r\,90^{0} . \sin 2r\varphi
\end{aligned}
\]
enthält. Nun gilt
\[
\sin 2r\,90^{0} = 0, \qquad \cos 2r\,90^{0} = (-1)^r,
\]
und so geht jener Ausdruck in $(-1)^r\cos 2r\varphi$ über, und für $\sin\varphi^{2m}$ wird das Glied $r^{\text{tus}}$ zu
\[
\frac{(-1)^r}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+r)}\cos 2r\varphi.
\]

\par\noindent\SourceLeaf{51}%
\hspace*{\parindent}6. Nun können wir ohne weiteren Aufschub zum gesteckten Ziel übergehen. Man entwickle $(1+n\cos\varphi)^{\nu}$ nach dem binomischen Lehrsatz in eine Reihe nach Potenzen von $\cos\varphi$. Sodann löse man jedes Glied dieser Reihe in eine neue Reihe nach Kosinus von Vielfachen des gegebenen Winkels auf. Aus diesen Reihen wähle man die Glieder aus, die mit dem Kosinus desselben Winkels multipliziert sind, und fasse sie zu einem einzigen Glied zusammen. Kennt man das Gesetz der auf diese Weise entstehenden Glieder, so ist die ganze Aufgabe nahezu gelöst. In der Grundreihe

\[
\begin{aligned}
(1+n\cos\varphi)^{\nu} & = 1 + {}^{\nu}\mathfrak{B}^{(1} n\cos\varphi + {}^{\nu}\mathfrak{B}^{(2)} n^{2}\cos\varphi^{2} \\&\quad + {}^{\nu}\mathfrak{B}^{(3)} n^{3}\cos\varphi^{3} + .\,. + {}^{\nu}\mathfrak{B}^{(q)} n^{q}\cos\varphi^{q} + .\,.
\end{aligned}
\]

\noindent kommen der Reihe nach alle Potenzen von $\cos\varphi$ vor, die geraden wie die ungeraden. Aus den geraden entstehen bei der Entwicklung nur Kosinus gerader Vielfacher, aus den ungeraden nur solche ungerader Vielfacher. Geht es also um den Kosinus eines ungeraden Vielfachen, so muss man auf die ungeraden Potenzen zurückgreifen, geht es um den Kosinus eines geraden Vielfachen, auf die geraden.

A) Man erhält das Anfangsglied der gesuchten Reihe, indem man aus allen vorgegebenen Gliedern, deren Entwicklungen mit $\cos 0\varphi = 1$ beginnen, die Anfangsglieder in ihrer ursprünglichen Reihenfolge vereinigt. Nur gerade Potenzen von $\cos\varphi$ liefern bei der Entwicklung ein solches Anfangsglied. Jede von ihnen liefert einen hierher gehörigen Teil. Der Teil $h^{\text{ta}}$ geht also aus dem Glied $2h^{\text{to}}$ der Grundreihe hervor, das ${}^{\nu}\mathfrak{B}^{(2h)} n^{2h}\cos\varphi^{2h}$ ist. Das Anfangsglied von $\cos\varphi^{2h}$, das allein hierher gehört, ist

\[
= \frac{1}{2^{2h-1}} \frac{{}^{2h}\mathfrak{B}^{(h)}}{2} = \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)};
\]

\noindent und unter Hinzunahme des Koeffizienten von $\cos\varphi^{2h}$ erhält man damit den Teil $h^{\text{ta}}$ der mit $\cos 0\varphi = 1$ multiplizierten Reihe

\[
\frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h}.
\]

\noindent So ist das allgemeine Glied $h^{\text{tus}}$ der Reihe gefunden, die das Anfangsglied jener Reihe bildet, die man durch Entwicklung von $(1+n\cos\varphi)^{\nu}$ nach den Kosinus von Vielfachen des Winkels erhält. Dass ihr Anfangsglied $=1$ ist, liegt auf der Hand. Setzen wir nun

\[
(1+n\cos\varphi)^{\nu} = A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.,
\]

\noindent so ergibt sich

\[
A = 1 + \frac{1}{2^{2}} {}^{2}\mathfrak{B}^{(1)}  .  {}^{\nu}\mathfrak{B}^{(2)} n^{2} + \frac{1}{2^{4}} {}^{4}\mathfrak{B}^{(2)}  .  {}^{\nu}\mathfrak{B}^{(4)} n^{4} + .\,.\,. + \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h} + .\,.\,.
\]

\noindent oder

\[
A = 1 + \frac{1}{2^{2}}  .  \frac{2}{1} \frac{\nu.\nu-1}{1.2} n^{2} + \frac{1}{2^{4}}  .  \frac{4.3}{1.2}  .  \frac{\nu.\nu-1.\nu-2.\nu-3}{1.2.3.4} n^{4} + \text{etc.}
\]

\par\noindent\SourceLeaf{52}%
\hspace*{\parindent}B) Suchen wir nun allgemein das Gesetz für den Koeffizienten, den der Kosinus eines ungeraden Vielfachen, zum Beispiel $\cos(2q-1)\varphi$, erhält. Unter den Gliedern der Reihe $(1+n\cos\varphi)^{\nu}$, die nach Potenzen von $\cos\varphi$ fortschreitet, enthält das erste mit $\cos\varphi^{2q-1}$ bei der Entwicklung nach Kosinus von Vielfachen das gesuchte Vielfache in seinem $(q-1)^{\text{to}}$ Glied. Nach dem zuvor in $(2,\beta)$ dargelegten Gesetz hat nämlich die Entwicklung von $\cos\varphi^{2q-1}$ als $(q-1)^{\text{tus}}$ Glied

\[
= \frac{1}{2^{2q-2}} {}^{2q-1}\mathfrak{B}^{(2q-1)} \cos(2q-1)\varphi,
\]

\noindent oder, da ${}^{2q-1}\mathfrak{B}^{(2q-1)} = 1$ gilt,

\[
\frac{1}{2^{2q-2}} \cos(2q-1)\varphi..
\]

\noindent In der Grundreihe war aber das Glied, das $\cos\varphi^{2q-1}$ enthält, mit ${}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}$ multipliziert. Fügt man diesen Faktor hinzu, so erhält man den ersten Teil des zu $\cos(2q-1)\varphi$ gehörenden Koeffizienten oder das Anfangsglied der Reihe, die diesen Koeffizienten angibt

\[
= \frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}.
\]

\noindent Jede ungerade Potenz von $\cos\varphi$, deren Exponent größer als $2q-1$ ist, liefert nun, wenn man sie durch Kosinus von Vielfachen ausdrückt, ein mit $\cos(2q-1)$ multipliziertes Glied. Das $h^{\text{tus}}$ unter diesen entsteht aus der $h^{\text{ta}}$ ungeraden Potenz nach $\cos\varphi^{2q-1}$, deren Exponent also $2q+2h-1$ ist. Man nimmt aus der Größe

\[
{}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1} \cos\varphi^{2q+2h-1}
\]

\noindent nach Entwicklung in Kosinus von Vielfachen das $(q-1)^{\text{tus}}$ Glied. Dieses ergibt sich wie folgt (da nach dem bekannten Gesetz für $\cos\varphi^{2q+2h-1}$ das $(q-1)^{\text{tus}}$ Glied lautet

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)} \cos(2q-1)) 
\]

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1} \cos(2q-1)\varphi.
\]

\noindent Der Koeffizient dieser Größe ist also der $h^{\text{tus}}$ unter denen, die $\cos(2q-1)\varphi$ bei der aufeinanderfolgenden Entwicklung der Glieder der Grundreihe erhält. Fassen wir daher bei der Bildung der neuen Reihe die Summe dieser Teile, wie es zulässig ist, als einen einzigen Koeffizienten auf, so ist der Koeffizient von $\cos(2q-1)\varphi$ gleich einer Reihe mit dem Anfangsglied

\[
= \frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1}
\]

\par\noindent\SourceLeaf{53}%
und dem allgemeinen Glied $h^{\text{tus}}$

\[
= \frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1}.
\]

C) Auf dieselbe Weise findet man das Gesetz für den Koeffizienten zum Kosinus eines geraden Vielfachen, etwa zu $\cos 2q\varphi$. Denn der Kosinus eines solchen Vielfachen kommt nur in geraden Potenzen von $\cos\varphi$ vor, angefangen bei derjenigen mit dem Exponenten $2q$. Das Anfangsglied der Reihe für den Koeffizienten von $\cos 2q\varphi$ wird daher aus dem Glied der Grundreihe genommen, das $\cos\varphi^{2q}$ enthält, also aus ${}^{\nu}\mathfrak{B}^{(2q)} n^{2q}\cos\varphi^{2q}$, und zwar aus dessen $q^{\text{to}}$ Glied. Es ergibt sich also (da für $\cos\varphi^{2q}$ das $q^{\text{tus}}$ Glied lautet

\[
= \frac{1}{2^{2q-1}} {}^{2q}\mathfrak{B}^{(2q)} \cos 2q\varphi = \frac{1}{2^{2q-1}} \cos 2q\varphi) \qquad = \frac{1}{2^{2q-1}} {}^{\nu}\mathfrak{B}^{(2q)} n^{2q}.
\]

\noindent Allgemein ergibt sich aus dem $h^{\text{to}}$ geraden Glied der Grundreihe nach diesem ersten, also aus der Größe ${}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h} \cos\varphi^{2q+2h}$, der zu $\cos 2q\varphi$ gehörende $h^{\text{ta}}$ Teil des Koeffizienten. Entwickelt man nun $\cos\varphi^{2q+2h}$, so ist dessen $q^{\text{tus}}$ Glied

\[
= \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)} \cos 2q\varphi.
\]

\noindent So ergibt sich für den zu $\cos 2q\varphi$ gehörenden Koeffizienten als $h^{\text{tus}}$ Glied nach dem ersten

\[
= \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h}.
\]

D) Die gestellte Aufgabe ist damit tatsächlich gelöst. Für die aus $(1+n\cos\varphi)^{\nu}$ gewonnene Reihe, die nach der Ersetzung jeder Potenz durch eine Reihe von Kosinus von Vielfachen entsprechend geordnet wurde, ist das Anfangsglied ordnungsgemäß angegeben (vgl. A). Ebenso sind für beide Arten von Gliedern, die in der Reihe vorkommen können, das Anfangsglied und das allgemeine Glied des jeweiligen Koeffizienten ordnungsgemäß angegeben. Die einen enthalten den Kosinus eines ungeraden Vielfachen, $\cos(2q-1)\varphi$ (vgl. B), die anderen den Kosinus eines geraden Vielfachen, $\cos 2q\varphi$ (vgl. C). Diese Darstellung des gefundenen Gesetzes lässt sich aber durch die Beobachtung kürzen, dass für die Koeffizienten der Kosinus gerader Vielfacher genau dasselbe Gesetz gilt wie für die der Kosinus ungerader Vielfacher. Das sieht man wie folgt. Das Anfangsglied des zu $\cos(2q-1)\varphi$ gehörenden Koeffizienten war

\[
\frac{1}{2^{2q-2}} {}^{\nu}\mathfrak{B}^{(2q-1)} n^{2q-1},
\]

\noindent und das allgemeine Glied $h^{\text{tus}}$ war

\[
\frac{1}{2^{2q+2h-2}} {}^{2q+2h-1}\mathfrak{B}^{(2q+h-1)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h-1)} n^{2q+2h-1}.
\]

\par\noindent\SourceLeaf{54}%
Setzen wir in diesem Ausdruck $(2q-1) = r$, so ergibt sich durch diese Substitution der Koeffizient von $\cos r\varphi$ (bei ungeradem $r$) in einer Form mit dem Anfangsglied

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r},
\]

\noindent und dem $h^{\text{tus}}$ Glied

\[
= \frac{1}{2^{r+2h-1}} {}^{r+2h}\mathfrak{B}^{(r+h)}  .  {}^{\nu}\mathfrak{B}^{(r+2h)} n^{r+2h}.
\]

\noindent Ferner war das Anfangsglied des zu $\cos 2q\varphi$ gehörenden Koeffizienten

\[
\frac{1}{2^{2q-1}} {}^{\nu}\mathfrak{B}^{(2q)} n^{2q}, \qquad h^{\text{tus}} = \frac{1}{2^{2q+2h-1}} {}^{2q+2h}\mathfrak{B}^{(2q+h)}  .  {}^{\nu}\mathfrak{B}^{(2q+2h)} n^{2q+2h}.
\]

\noindent Setzen wir auf dieselbe Weise $2q = r$, so erhalten wir durch diese Substitution für den Koeffizienten von $\cos r\varphi$ (bei geradem $r$) einen Ausdruck mit dem Anfangsglied

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r},
\]

\noindent und dem allgemeinen Glied $h^{\text{tus}}$

\[
= \frac{1}{2^{r+2h-1}} {}^{r+2h}\mathfrak{B}^{(r+h)}  .  {}^{\nu}\mathfrak{B}^{(r+2h)} n^{r+2h}.
\]

\noindent Ob wir $r$ gerade oder ungerade wählen, die Ausdrücke, die wir für den Koeffizienten von $\cos r\varphi$ erhalten, sind identisch. Das zeigt, dass für alle Glieder von $(1+n\cos\varphi)^{\nu}$ ein und dasselbe Gesetz gilt, das wir daher in der folgenden Formel knapper angeben.

Unsere Größe $(1+n\cos\varphi)^{\nu}$ ist also gleich der Reihe

\[
A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.\,. + A^{(r)}\cos r\varphi + .\,.\,.
\]

\noindent mit folgendem Gesetz für die Koeffizienten. Der Anfangskoeffizient $A$ ist gleich einer Reihe mit dem Anfangsglied $=1$ und dem allgemeinen Glied $h^{\text{tus}}$

\[
= \frac{1}{2^{2h}} {}^{2h}\mathfrak{B}^{(h)}  .  {}^{\nu}\mathfrak{B}^{(2h)} n^{2h};
\]

\noindent Der beliebige $r^{\text{tus}}$ Koeffizient $A^{(r)}$ ist durch eine Reihe mit dem Anfangsglied

\[
= \frac{1}{2^{r-1}} {}^{\nu}\mathfrak{B}^{(r)} n^{r};
\]

\noindent und dem folgenden Koeffizienten des $h^{\text{ti}}$ Gliedes derselben Reihe gegeben

\[
= \frac{1}{2^{r+2h-1}} {}^{\nu}\mathfrak{B}^{(r+2h)}  .  {}^{r+2h}\mathfrak{B}^{(r+h)} n^{r+2h}.
\]

\par\noindent\SourceLeaf{55}%
\hspace*{\parindent}So scheint sich ein sehr verwickeltes Gesetz mittels der Binomialkoeffizienten sehr kurz ausdrücken zu lassen.
Denn wenn man diese Koeffizienten, wie es möglich ist, in Produkte entwickelt, kürzen sich zwar einige Faktoren des einen gegen Faktoren des anderen, doch wird der so entstehende Ausdruck viel länger als der frühere. Um das am Ergebnis zu prüfen, geben wir für den beliebigen $r^{\text{ti}}$ Koeffizienten das allgemeine Glied $h^{\text{tus}}$ auf diese Weise in möglichst kurzer Form an

\[
\frac{\nu.(\nu-1).\,.\,.(\nu-(r+2h-1))}{1.2^2.3^2.\,.\,. h^2} . \frac{1}{(h+1)(h+2).\,.\,.(h+r)}\frac{1}{2^{r+2h-1}}n^{r+2h}.
\]

\textls[120]{Anmerkung.}
Wer das allgemeine Gesetz aus den Reihen ableiten will, die \textsc{Euler}\HistoricalNote{*)}{*)}{\textsc{Euler}, a. a. O., Problem 36.} für einige Anfangskoeffizienten angegeben hat, wird eine solche Formel erhalten. Der Weg, den der berühmte Verfasser zur Untersuchung dieses Gesetzes angibt, scheint für die Gewinnung der bereits dargelegten Reihen zwar weniger direkt und weniger einfach, erscheint aber in anderer Hinsicht ausgezeichnet und keineswegs zu vernachlässigen.
Das ganze Verfahren besteht darin, für die Größe $(1+n\cos\varphi)^{\nu}$ die Reihe

\[
A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.
\]

\noindent anzusetzen und durch Differentiation das Rekursionsschema herzuleiten, das die Abhängigkeit ihrer Koeffizienten voneinander ausdrückt. Da es nur drei Glieder umfasst, liefert es jeden beliebigen Koeffizienten aus den beiden jeweils vorhergehenden. Liegen also die ersten beiden in endlicher Form vor, so lassen sich auch alle übrigen in endlicher Form angeben. Diese Beziehung zwischen den Koeffizienten lässt sich zwar aus den bereits gefundenen Reihen herleiten, doch ergibt sie sich leichter mit \textsc{Euler}s Verfahren.

\Needspace{8\baselineskip}
7. Wie zuvor sei

\[
(1+n\cos\varphi)^{\nu}=A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.+A^{(h)}\cos h\varphi+.\,.\,.
\]

\noindent Bildet man auf beiden Seiten die Differentiale der Logarithmen und kürzt $d\varphi$ heraus, so ergibt sich

\[
\frac{\nu n\sin\varphi}{1+n\cos\varphi}=\frac{A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+3A^{(3)}\sin3\varphi+.\,.\,.+hA^{(h)}\sin h\varphi+.\,.\,.}{A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.+A^{(h)}\cos h\varphi+.\,.\,.}
\]

$\alpha$) Beseitigt man auf beiden Seiten die Nenner durch Multiplikation, so erhält man auf der einen Seite

\[
\begin{aligned}
&\nu n\sin\varphi\bigl(A+A^{(1)}\cos\varphi+A^{(2)}\cos2\varphi+.\,.\,.\,.+A^{(h)}\cos h\varphi\\&\quad+A^{(h+1)}\cos(h+1)\varphi+A^{(h+2)}\cos(h+2)\varphi+.\,.\,.\,.\bigr).
\end{aligned}
\]

\par\noindent\SourceLeaf{56}%
Diese mit dem vorangestellten Faktor multiplizierte Reihe lässt sich mittels der bekannten Formel

\[
\sin\varphi\cos\lambda\varphi=\frac{1}{2}\sin(\lambda+1)\varphi-\frac{1}{2}\sin(\lambda-1)\varphi,
\]

\noindent in Glieder zerlegen, die nach Sinus von Vielfachen fortschreiten. Dabei zerfällt jedes Glied außer dem Anfangsglied und dem ersten in zwei Glieder. Das eine erhält das nächstkleinere, das andere das nächstgrößere Vielfache als dasjenige, dessen Kosinus im zu zerlegenden Glied vorkommt. So liefert zum Beispiel das Glied

\[
\nu n . \sin\varphi\,A^{(2)}\cos2\varphi
\]

\noindent die beiden Glieder

\[
-\nu\frac{nA^{(2)}}{2}\sin\varphi+\nu\frac{nA^{(2)}}{2}\sin3\varphi;
\]

\noindent Fügt man das erste davon dem aus dem Anfangsglied hervorgehenden $\nu nA\sin\varphi$ hinzu, so erhält man das Anfangsglied der entwickelten Reihe

\[
=\left(\nu nA-\nu\frac{nA^{(2)}}{2}\right)\sin\varphi.
\]

Frage ich allgemein nach dem Koeffizienten, den $\sin(h+1)\varphi$ in der entwickelten Reihe erhält, so können von den Gliedern der gegebenen Reihe nur $\nu nA^{(h)}\sin\varphi\cos h\varphi$ (der erste Teil seiner Entwicklung ist

\[
+\nu\frac{nA^{(h)}}{2}\sin(h+1)\varphi)
\]

\noindent und $\nu n.A^{(h+2)}\sin\varphi\cos(h+2)\varphi$ (der zweite Teil seiner Entwicklung ist

\[
-\nu\frac{nA^{(h+2)}}{2}\sin(h+1)\varphi),
\]

\noindent Glieder liefern, die das gesuchte Vielfache von $\varphi$ enthalten. Somit ist in dieser Reihe der vollständige Koeffizient von $\sin(h+1)\varphi$

\[
=\nu\frac{n.A^{(h)}}{2}-\nu\frac{nA^{(h+2)}}{2}.
\]

\Needspace{8\baselineskip}
$\beta$) Auf der anderen Seite erhält man dagegen

\[
(1+n\cos\varphi)\left(A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.+hA^{(h)}\sin h\varphi+.\,.\,.\,.\,.\right)
\]

\noindent Bei der Entwicklung dieses Ausdrucks entstehen zwei Reihen. Die eine ist

\[
A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.\,.+(h+1)A^{(h+1)}\sin(h+1)\varphi+.\,.\,.\,.
\]

\noindent und ergibt sich unmittelbar.

\par\noindent\SourceLeaf{57}%
\hspace*{\parindent}Die andere hingegen

\[
\begin{aligned}
&n\cos\varphi\bigl(A^{(1)}\sin\varphi+2A^{(2)}\sin2\varphi+.\,.\,.\\&\quad+hA^{(h)}\sin h\varphi+(h+1)A^{(h+1)}\sin(h+1)\varphi+.\,.\,.\bigr),
\end{aligned}
\]

\noindent enthält in jedem einzelnen Glied das Produkt aus $\cos\varphi$ und dem Sinus eines Vielfachen von $\varphi$. Um sie mit der vorigen zu einer einzigen Summe zu vereinigen, muss man sie mithilfe der bekannten Formel

\[
\cos\varphi\sin\lambda\varphi=\frac{1}{2}\sin(\lambda+1)\varphi+\frac{1}{2}\sin(\lambda-1)\varphi,
\]

\noindent umformen. So geht das Glied, das in ihr $\sin\varphi$ enthält, aus dem Glied

\[
n\cos\varphi.2A^{(2)}\sin2\varphi
\]

\noindent hervor und wird zu $n.A^{(2)}\sin\varphi$. Sucht man in ihr allgemein die Glieder, die $\sin(h+1)\varphi$ enthalten, so muss man das Glied

\[
hA^{(h)}\sin h\varphi.n\cos\varphi
\]

\noindent (und aus seiner Entwicklung den ersten Teil

\[
\frac{nhA^{(h)}}{2}\sin(h+1)\varphi)
\]

\noindent zusammen mit dem Glied

\[
(h+2)A^{(h+2)}\sin(h+2)\varphi.n\cos\varphi
\]

\noindent (und aus dessen Entwicklung den zweiten Teil

\[
\frac{n(h+2)A^{(h+2)}}{2}\sin(h+1)\varphi);
\]

\noindent nehmen. Damit erhält man als Koeffizienten von $\sin(h+1)\varphi$ in der gesuchten Reihe

\[
\frac{nhA^{(h)}}{2}+\frac{n(h+2)A^{(h+2)}}{2}.
\]

$\gamma$) Da nun die Reihe auf der einen Seite ($\alpha$) gleich den Reihen auf der anderen Seite ($\beta$) ist, müssen die entsprechenden Koeffizienten gleich sein, also hier diejenigen, die mit dem Sinus desselben Winkels multipliziert werden. So ist auf der einen Seite der Koeffizient von $\sin\varphi$

\[
=\nu nA-\nu\frac{nA^{(2)}}{2}
\]

\noindent auf der anderen Seite aber $A^{(1)}+nA^{(2)}$. Setzt man beide gleich, so erhält man

\[
\nu nA-\nu\frac{nA^{(2)}}{2}=A^{(1)}+nA^{(2)},\qquad\mbox{also}\qquad A^{(2)}=\frac{2(\nu nA-A^{(1)})}{(\nu+2)n}.
\]

\SourceLeaf{58}
\noindent Auch hier ist der Weg zum allgemeinen Fall schon gebahnt. Setzt man nämlich, wie es zulässig ist, die Ausdrücke gleich, die auf beiden Seiten mit $\sin(h+1)\varphi$ multipliziert sind, so ergibt sich

\[
\frac{\nu nA^{(h)}}{2}-\frac{\nu nA^{(h+2)}}{2}=(h+1)A^{(h+1)}+\frac{nhA^{(h)}}{2}+\frac{n(h+2)A^{(h+2)}}{2}.
\]

\noindent Löst man die Gleichung auf, so erhält man

\[
A^{(h+2)}=\frac{n(\nu-h)A^{(h)}-2(h+1)A^{(h+1)}}{n(\nu+h+2)},
\]

\noindent Diese allgemeine Formel enthält das Gesetz für jeden Koeffizienten der angesetzten Reihe, abgesehen von dem für $h=0$ erhaltenen $A^{(2)}$, der bereits durch eine gesonderte Untersuchung gefunden wurde. Sie liefert nämlich den jeweiligen Koeffizienten durch eine einfache Rechnung aus den beiden vorhergehenden. Zum Beispiel ergibt sich

\[
A^{(2)}=\frac{2(\nu nA-A^{(1)})}{n(\nu+2)};\qquad A^{(3)}=\frac{n(\nu-1)A^{(1)}-4A^{(2)}}{n(\nu+3)};
\]

\[
A^{(4)}=\frac{n(\nu-2)A^{(2)}-6A^{(3)}}{n(\nu+4)};\quad\mbox{etc.}
\]

$\delta$) Wenn aber $\nu$ eine negative Zahl ist, kann ein Nenner verschwinden und ein Koeffizient dadurch unbestimmt bleiben. Dann muss man auf die zuvor angegebenen unendlichen Reihen zurückgreifen. Dasselbe gilt für die beiden ersten Koeffizienten $A$ und $A^{(1)}$, die das Rekursionsschema bereits als bekannt voraussetzt. Mit einem besonderen Verfahren kann man jedoch $A^{(1)}$ durch $A$ ausdrücken. Es war nämlich

\[
A=1+.\,.\,.\,.+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}n^{2h}+.\,.\,.,
\]

\[
A^{(1)}={}^{\nu}\mathfrak{B}^{(1)}n+.\,.\,.+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h+1)}.{}^{2h+1}\mathfrak{B}^{(h+1)}n^{2h+1}+.\,.\,..
\]

\noindent Nehmen wir $2nA+A^{(1)}$, so ist das Anfangsglied dieser Reihe

\[
=({}^{\nu}\mathfrak{B}^{(1)}+2)n=(\nu+2)n,
\]

\noindent und das allgemeine Glied $h^{\text{tus}}$

\[
2n . \frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}n^{2h}+\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h+1)}.{}^{2h+1}\mathfrak{B}^{(h+1)}n^{2h+1},
\]

\noindent Da

\[
{}^{\nu}\mathfrak{B}^{(2h+1)}={}^{\nu}\mathfrak{B}^{(2h)} . \frac{\nu-2h}{2h+1}\qquad\mbox{und}\qquad {}^{2h+1}\mathfrak{B}^{(h+1)}={}^{2h}\mathfrak{B}^{(h)} . \frac{2h+1}{h+1},
\]

\noindent gilt, vereinfacht sich dieses Glied zu

\[
\frac{1}{2^{2h}}{}^{\nu}\mathfrak{B}^{(2h)}.{}^{2h}\mathfrak{B}^{(h)}\left(2+\frac{\nu-2h}{2h+1} . \frac{2h+1}{h+1}\right)n^{2h+1}
\]

\par\noindent\SourceLeaf{59}%
oder kürzer
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{\nu+2}{h+1}\,n^{2h+1}.
\]
Setzen wir ferner $n$ als veränderlich an und bilden $\int An\,\mathrm{d}n$. Das Anfangsglied ist $=\frac{1}{2}nn$, das allgemeine Glied $h^{\text{tus}}$ ist
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{1}{2h+2}\,n^{2h+2}.
\]
Multipliziert man diese neue Reihe mit
\[
\frac{2(\nu+2)}{n}
\]
so liefert sie das Anfangsglied $=(\nu+2)n$ und das allgemeine Glied $h^{\text{tum}}$
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,\frac{\nu+2}{h+1}\,n^{2h+1}.
\]
Da die Glieder auf beiden Seiten übereinstimmen, ergibt sich
\[
2n .  A + A^{(1)} = \frac{2 . (\nu+2)}{n}\int An\,\mathrm{d}n,
\]
wobei das Integral ohne additive Konstante genommen wird. Daraus folgt
\[
A^{(1)} = \frac{2 . (\nu+2)}{n}\int An\,\mathrm{d}n - 2n .  A.
\]
\noindent\hspace*{\parindent}Mit dieser Formel wird also $A^{(1)}$ auf das bereits gefundene $A$ zurückgeführt, und nur dieses bleibt noch aus der Entstehung der Reihe selbst herzuleiten, wie es zuvor geschehen ist.

8. Nachdem erreicht ist, was bei der allgemeinsten Fassung der Aufgabe zu erwarten war, wenden wir uns den Sonderfällen zu. Denn in diesen lassen sich die allgemeinen Formeln bisweilen vereinfachen. Ein Beispiel ist der Fall, dass $\nu$ eine positive ganze Zahl ist. Dann muss nämlich jede der zuvor für die Koeffizienten von $(1+n\cos\varphi)^{\nu}$ gefundenen Reihen abbrechen, da jede in ihrer Reihenfolge die zum Exponenten $\nu$ gehörenden Binomialkoeffizienten enthält. Damit wird der Ausdruck für jeden Koeffizienten endlich. Ebenso kann man, wenn $\nu$ eine negative ganze Zahl ist, zu endlichen Ausdrücken für die einzelnen Koeffizienten gelangen. Da die Formel hauptsächlich in diesem Fall verwendet wird, lohnt es sich, bei seiner Ausarbeitung etwas zu verweilen. Das dazu nötige Verfahren gliedert sich in zwei Teile. Zuerst sind für $\nu=-1$ endliche Ausdrücke für die Koeffizienten zu finden. Dann ist zu zeigen, wie man bei gegebenen Koeffizienten von $(1+n\cos\varphi)^{\nu}$ die Koeffizienten der um einen Grad niedrigeren Potenz

\SourceLeaf{60}
$(1+n\cos\varphi)^{\nu-1}$ herleiten kann. So lässt sich von $(1+n\cos\varphi)^{-1}$ zu höheren negativen Potenzen übergehen, wobei man für die einzelnen Koeffizienten keine unendlichen Reihen benötigt.

$\alpha$) Um das für $\nu=-1$ geltende Gesetz des Anfangskoeffizienten $A$ zu untersuchen, setzen wir im allgemeinen Ausdruck für sein $h^{\text{ti}}$ Glied $\nu=-1$ ein. Wegen
\[
{}^{-1}\mathfrak{B}^{(2h)} = 1, \qquad \text{jenes Glied} \qquad = \frac{1}{2^{2h}}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h}.
\]
Es ist aber
\[
\frac{1}{2^{2h}}\,{}^{2h}\mathfrak{B}^{(h)} = \frac{1}{2^{2h}}\,\frac{2h.(2h-1).\,.\,.\,.(h+1)}{1.2.\,.\,.\,. h}
\]
\[
= \frac{1}{2^{2h}} . \frac{2h.(2h-1).\,.\,.\,. 1}{1.2.\,.\,.\,.\,. h} . \frac{1}{h.(h-1).\,.\,. 1}
\]
\[
= \frac{1}{2^{2h}}\,\frac{(2h-1)(2h-3).\,.\,.\,. 1}{1.2.\,.\,. h} . \frac{2h.(2h-2).\,.\,. 2}{h.(h-1).\,.\,.\,.\,. 1}
\]
\[
= \frac{1}{2^{h}} . \frac{(2h-1)(2h-3).\,.\,. 1}{1.2.\,.\,.\,. h},
\]
und durch diese Umformungen wird jenes $h^{\text{tus}}$ Glied zu
\[
= \frac{1}{2^{h}}\,\frac{(2h-1).(2h-3).\,.\,. 1}{1.2.\,.\,.\,. h} .  n^{2h}.
\]
Da dieser Ausdruck offenbar in der Reihenentwicklung der Größe $(1-nn)^{-\frac{1}{2}}$ das $h^{\text{tus}}$ Glied ist, ergibt sich für $A$ selbst im Fall $\nu=-1$
\[
= (1-nn)^{-\frac{1}{2}}
\]
\par\noindent\hspace*{\parindent}$\beta$) Der erste Koeffizient nach dem Anfangskoeffizienten, $A^{(1)}$, wird durch die zuvor bewiesene Beziehung (7, $\delta$) bestimmt
\[
A^{(1)} = \frac{2.(\nu+2)}{n}\int An\,\mathrm{d}n - 2n.A,
\]
die hier wegen $\nu=-1$ übergeht in
\[
A^{(1)} = \frac{2}{n}\int An\,\mathrm{d}n - 2nA = \frac{2}{n}\int(1-nn)^{-\frac{1}{2}}n\,\mathrm{d}n - 2n(1-nn)^{-\frac{1}{2}}.
\]
Führt man die Integration so aus, dass das Integral mit $n$ verschwindet, so erhält man
\[
A^{(1)} = -\frac{2}{n}(1-nn)^{\frac{1}{2}} + \frac{2}{n} - 2n(1-nn)^{-\frac{1}{2}},
\]
oder kürzer
\[
A^{(1)} = \frac{2}{n}\bigl(1-(1-nn)^{-\frac{1}{2}}\bigr).
\]

\SourceLeaf{61}
$\gamma$) Sind diese Koeffizienten bekannt, so lassen sich die endlichen Ausdrücke für die übrigen leicht mit dem zuvor gefundenen Rekursionsschema herleiten. Dieses lautete
\[
A^{(h+2)} = \frac{n(\nu-h)A^{(h)} - 2(h+1)A^{(h+1)}}{n(\nu+h+2)}
\]
also hier wegen $\nu=-1$
\[
A^{(h+2)} = \frac{-n(h+1)A^{(h)} - 2(h+1)A^{(h+1)}}{n(h+1)}
\]
oder
\[
A^{(h+2)} = -\Bigl(A^{(h)} + \frac{2}{n}A^{(h+1)}\Bigr).
\]
Führt man die Rechnungen nach diesem Schema aus, so stößt man auf ein sehr einfaches Gesetz\HistoricalNote{*)}{*)}{Der Ausdruck für dieses Gesetz bei \textsc{Euler}, a. a. O., \S\,275 ist falsch, vielleicht aufgrund eines Setzfehlers.}, nämlich
\[
A^{(h)} = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h}.
\]
Um es zu beweisen, nehmen wir an, es gelte für die Koeffizienten bis zum $h^{\text{tum}}$ Koeffizienten. Nach dem Rekursionsschema erhält man
\[
\begin{aligned}
A^{(h+1)} & = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\\&\quad + (-1)^{h+1}\,\frac{2}{n}\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h}
\end{aligned}
\]
oder, wenn man den gemeinsamen Faktor ausklammert,
\[
(-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\left\{1-\frac{2}{n}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)\right\}.
\]
Der in geschweiften Klammern stehende Faktor ist
\[
\begin{aligned}
&= \frac{nn-2+2\BareRoot{(1-nn)}}{nn}\\&= -\frac{(1-nn)-2\BareRoot{(1-nn)}+1}{nn}\\&= -\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{2},
\end{aligned}
\]
Setzt man ihn ein, so ergibt sich
\[
\begin{aligned}
A^{(h+1)} & = (-1)^h\,\frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h-1}\\&\quad .  -\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{2}\\&= (-1)^{h+1} . \frac{2}{\BareRoot{(1-nn)}}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h+1},
\end{aligned}
\]
woraus die allgemeine Gültigkeit des Gesetzes ersichtlich ist.

\SourceLeaf{62}
Der erste Teil der gestellten Aufgabe ist erledigt, da die Koeffizienten von $(1+n\cos\varphi)^{-1}$ durch eine endliche Formel bestimmt sind. Im verbleibenden zweiten Teil ist zu untersuchen, wie man von den gegebenen Koeffizienten einer beliebigen Potenz zu den gesuchten Koeffizienten der nächstniedrigeren Potenz gelangt.

$\delta$) Am einfachsten nimmt man die Ausdrücke für den Anfangskoeffizienten und den allgemeinen Koeffizienten der unbestimmten Reihe für $(1+n\cos\varphi)^{\nu}$, ersetzt $\nu$ durch $\nu-1$ und leitet dann die Beziehung der so erhaltenen Koeffizienten zu den vorherigen her.

I. Nach (6) war das Anfangsglied des in eine Reihe entwickelten Anfangskoeffizienten $A$ gleich $1$ und wird also von der Ersetzung nicht berührt. Das allgemeine Glied mit Index $h^{\text{tus}}$ war
\[
= \frac{1}{2^{2h}}\,{}^{\nu}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,n^{2h},
\]
und geht durch Einsetzen von $\nu-1$ anstelle von $\nu$ über in
\[
\frac{1}{2^{2h}}\,{}^{\nu-1}\mathfrak{B}^{(2h)} .  {}^{2h}\mathfrak{B}^{(h)}\,n^{2h}.
\]
Der zweite Ausdruck entsteht also offenbar aus dem ersten durch Multiplikation mit
\[
\frac{\nu-2h}{\nu} = 1-\frac{2h}{\nu}
\]
Das allgemeine Glied von $A$ mit Index $h^{\text{tum}}$ mit $\frac{2h}{\nu}$ zu multiplizieren ist gleichbedeutend damit, es nach $n$ zu differenzieren, durch $\nu\,\mathrm{d}n$ zu dividieren und mit $n$ zu multiplizieren. Bezeichnen wir also mit $B$ das Anfangsglied von $(1+n\cos\varphi)^{\nu-1}$, so gilt allgemein
\[
B = A - \frac{n\,{}^{*}\!\mathrm{d}A}{\nu\,\mathrm{d}n}.
\]
\par\noindent\hspace*{\parindent}II. Für $(1+n\cos\varphi)^{\nu}$ lautete das Anfangsglied des unbestimmten Koeffizienten $A^{(r)}$
\[
\frac{1}{2^{r-1}}\,{}^{\nu}\mathfrak{B}^{(r)}\,n^{r},
\]
Bezeichnen wir mit $B^{(r)}$ den zu $(1+n\cos\varphi)^{\nu-1}$ gehörigen Koeffizienten, der aus dem vorherigen durch Einsetzen von $\nu-1$ anstelle von $\nu$ entsteht, so lautet sein Anfangsglied
\[
\frac{1}{2^{r-1}}\,{}^{\nu-1}\mathfrak{B}^{(r)}\,n^{r}.
\]
Dieses Glied entsteht nun durch Multiplikation des vorherigen mit $\frac{\nu-r}{\nu}$ oder, was dasselbe ist,

\SourceLeaf{63}
mit $\left(1-\dfrac{r}{\nu}\right)$. Die Multiplikation mit $\dfrac{r}{\nu}$ kann man dadurch ausführen, dass
man das vorherige Glied nach $n$ differenziert, erneut mit $n$ multipliziert und durch $\nu\,\mathrm{d}n$ dividiert.
Damit ergibt sich die folgende Beziehung für das Anfangsglied von $B^{(r)}$
\[
= A^{(r)}\text{ term. init.} - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}\text{ term. init.}}{\nu\,\mathrm{d}n}.
\]
Genau dieselbe Beziehung gilt für die allgemeinen Glieder. Für den Koeffizienten
$A^{(r)}$ lautet das Glied mit Index $h^{\mathrm{tus}}$
\[
= \frac{1}{2^{r+2h-1}}\,{}^{r+2h}\mathfrak{B}^{(r+h)} . {}^{\nu}\mathfrak{B}^{(r+2h)}\,n^{r+2h}.
\]
Ändert man also $\nu$ in $\nu-1$, so erhält man für $B^{(r)}$ das Glied mit Index $h^{\mathrm{tus}}$
\[
= \frac{1}{2^{r+2h-1}}\,{}^{r+2h}\mathfrak{B}^{(r+h)} . {}^{\nu-1}\mathfrak{B}^{(r+2h)}\,n^{r+2h},
\]
das aus dem vorherigen Ausdruck durch bloßes Hinzufügen des Faktors
\[
\frac{\nu-(r+2h)}{\nu} = 1 - \frac{r+2h}{\nu}
\]
unmittelbar hervorgeht. Das Glied von
$A^{(r)}$ mit Index $h^{\mathrm{tum}}$ mit $\dfrac{r+2h}{\nu}$ zu multiplizieren ist gleichbedeutend damit, es nach
$n$ zu differenzieren, durch $\nu\,\mathrm{d}n$ zu dividieren und erneut mit $n$ zu multiplizieren. Damit erhalten wir
\[
B^{(r)}\text{ term. }h = A^{(r)}\text{ term. }h - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}\text{ term. }h}{\nu\,\mathrm{d}n},
\]
und da diese Beziehung ausnahmslos für alle Glieder gilt, ergibt sich die Gleichung
\[
B^{(r)} = A^{(r)} - \frac{n\,{}^{*}\!\mathrm{d}A^{(r)}}{\nu\,\mathrm{d}n}.
\]
\par\noindent\hspace*{\parindent}$\varepsilon$) Durch diese Rekursionsformel wird also $(1+n\cos\varphi)^{\nu-1}$ auf $(1+n\cos\varphi)^{\nu}$
so zurückgeführt, dass sich die Koeffizienten des ersten Ausdrucks durch Differentiation sehr leicht
aus den im zweiten Ausdruck vorkommenden ableiten lassen. Da uns die Koeffizienten von $(1+n\cos\varphi)^{-1}$
in endlicher Form vorliegen, können wir schrittweise zu negativen Exponenten größeren Betrags übergehen
und somit ganzzahlige negative Potenzen allgemein durch endliche Koeffizienten darstellen.

Die zuvor für diese Koeffizienten gefundenen unendlichen Reihen sind dennoch von Nutzen.
Sie kommen zur Anwendung, sobald $\nu$ eine gebrochene Zahl ist. In diesem Fall darf man nach dem in diesen
Untersuchungen besonders gewichtigen Urteil \textsc{Euler}s in keiner Weise erwarten, endliche Formeln

\SourceLeaf{64}
zu erhalten. Dann muss $n$ ein echter Bruch sein. Andernfalls
divergieren alle Reihen und sind völlig unbrauchbar.

9. Bisher haben wir uns auf die Reihenentwicklung von $(1+n\cos\varphi)^{\nu}$ beschränkt und die Integration
des vorgelegten Ausdrucks $\mathrm{d}\varphi\,(1+n\cos\varphi)^{\nu}$ beiseitegelassen. Sobald die Reihe selbst gefunden ist,
bereitet die Integration keine Mühe. Denn wenn
\[
(1+n\cos\varphi)^{\nu} = A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + .\,.\,.\,. + A^{(r)}\cos r\varphi + .\,.\,.\,.
\]
so ergibt sich
\[
\int \mathrm{d}\varphi\,(1+n\cos\varphi)^{\nu} = A\varphi + A^{(1)}\sin\varphi + \tfrac{1}{2}A^{(2)}\sin 2\varphi + .\,.\,. + \frac{1}{r}A^{(r)}\sin r\varphi + .\,.\,.\,.,
\]
Die Koeffizienten dieser Reihe sind aus dem Vorhergehenden bekannt.

10. \textsc{Euler} fügte am Ende von Kapitel VI die Integration des Ausdrucks
\[
\mathrm{d}\varphi\,\log(1+n\cos\varphi),
\]
hinzu. Wie beim vorigen Ausdruck geht er so vor, dass er zunächst mit einem besonderen Kunstgriff $\log(1+n\cos\varphi)$ in eine Reihe
nach Kosinus von Winkelvielfachen entwickelt. Tatsächlich
ist diese Reihe bereits als Spezialfall in derjenigen enthalten, die wir für $(1+n\cos\varphi)^{\nu}$ gefunden haben.
Dazu brauchen wir den bekannten Satz, dass
\[
\log(1+x) = \frac{(1+x)^{0}-1}{0},
\]
und dementsprechend
\[
\log(1+n\cos\varphi) = \frac{(1+n\cos\varphi)^{0}-1}{0}.
\]
\par\noindent\hspace*{\parindent}Im allgemeinen Ausdruck für $(1+n\cos\varphi)^{\nu}$ ziehen wir also vom Anfangskoeffizienten die Einheit ab.
Dann setzen wir in ihm und in allen übrigen $\nu=0$ und dividieren jeden durch $0$ selbst.

$\alpha$) Für $A$, den Anfangskoeffizienten der Reihe zu $(1+n\cos\varphi)^{\nu}$,
lautet nach Abzug seines Anfangsglieds ($=1$) das allgemeine Glied mit Index $h^{\mathrm{tus}}$
\[
= \frac{1}{2^{2h}} . {}^{2h}\mathfrak{B}^{(h)} . {}^{\nu}\mathfrak{B}^{(2h)}\,n^{2h}.
\]
Setzt man darin $\nu=0$, so ergibt sich
\[
\frac{1}{2^{2h}} . \frac{0.(-1).(-2).\,.(-2h+1)}{1.2.\,.\,.\,. 2h} . {}^{2h}\mathfrak{B}^{(h)}\,n^{2h},
\]

\par\noindent\SourceLeaf{65}%
Dividiert man diesen Ausdruck durch $0$, so bleibt
\[
\frac{1}{2^{2h}}(-1)^{2h-1}\frac{1.2.\,.\,.\,.(2h-1)}{1.2.\,.\,.\,. 2h}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h} = (-1)^{2h-1}\frac{1}{2^{2h}} . \frac{1}{2h}\,{}^{2h}\mathfrak{B}^{(h)}\,n^{2h}
\]
\[
= \frac{1}{2^{2h}}(-1)^{2h-1} . \frac{(2h-1)(2h-2).\,.\,.(h+1)}{1.2.\,.\,. h}\,n^{2h}
\]
\[
= \frac{1}{2^{h}}(-1)^{2h-1}\frac{1.3.5.\,.\,.(2h-1)}{1.2.3.\,.\,.\,. h.}\,\frac{n^{2h}}{2h}
\]
oder, da $(-1)^{2h-1}$ für jeden Wert von $h$ negativ ist,
\[
= -\frac{1}{2^{h}}\frac{1.3.5.\,.\,.(2h-1)}{1.2.3.\,.\,. h}\,\frac{n^{2h}}{2h}.
\]
Differenziert man diesen Ausdruck nach $n$ und lässt $\mathrm{d}n$ weg, so ergibt sich
\[
-\frac{1}{2^{h}}\frac{1.3.5.\,.(2h-1)}{1.2.3.\,.\,. h}\,n^{2h-1},
\]
Dies ist offenbar das Glied der Größe
\[
\frac{-(1-nn)^{-\frac{1}{2}}}{n}
\]
mit Index $h^{\mathrm{tus}}$. Da also das Anfangsglied
$\dfrac{-1}{n}$ jener Reihe hier fehlt, ist sie nach Abzug dieses Glieds unserer Formel gleich. Schreibt man demnach den
Anfangskoeffizienten von $\log(1+n\cos\varphi)$ in der Form $=C$, so erhält man
\[
\frac{n\,{}^{*}\!\mathrm{d}C}{\mathrm{d}n} = -(1-nn)^{-\frac{1}{2}}+1.
\]
Schreibt man die Gleichung in der Form
\[
{}^{n}\mathrm{d}C = \frac{\mathrm{d}n}{n}\bigl(1-(1-nn)^{-\frac{1}{2}}\bigr),
\]
so ergibt die Integration
\[
C = \log n - \log\frac{1-(1-nn)^{\frac{1}{2}}}{n} + \mathrm{const};
\]
Da der Ausdruck für $n=0$ verschwinden muss, ist die Konstante $=\log\tfrac{1}{2}$. Daher
\[
C = \log\left(\frac{nn}{(1-\sqrt{1-nn})2}\right),
\]
oder, wenn man es vorzieht,
\[
C = -\log\left(\frac{2(1-\sqrt{1-nn})}{nn}\right).
\]

\SourceLeaf{66}
$\beta$) Der auf den Anfangskoeffizienten folgende Koeffizient, den wir $C^{(1)}$ nennen wollen, lässt sich aus der zuvor
angegebenen Rekursionsformel bestimmen. Es gilt
\[
C^{(1)} .  n = -2\int nn\,\mathrm{d}C + nn,
\]
Einsetzen und Ausrechnen ergibt
\[
C^{(1)}n = 2\bigl(1-(1-nn)^{\frac{1}{2}}\bigr),
\]
und somit
\[
C^{(1)} = 2\,\frac{1-\BareRoot{(1-nn)}}{n}.
\]
\par\noindent\hspace*{\parindent}$\gamma$) Die übrigen Koeffizienten lassen sich aus der zuvor hergeleiteten Rekursionsformel durch eine einzige allgemeine
Formel bestimmen. Entwickelt man $\log(1+n\cos\varphi)$ in eine Reihe und bezeichnet den indizierten
Koeffizienten durch $h^{\mathrm{tus}} = C^{(h)}$, so erhält man für ihn
\[
= (-1)^{h+1}\,\frac{2}{h}\left(\frac{1-\sqrt{1-nn}}{n}\right)^{h}.
\]
\par\noindent\hspace*{\parindent}Nehmen wir an, das Gesetz gelte für die ersten $h$ Koeffizienten. Dann ergibt sich aus der allgemeinen Rekursionsformel mit $\nu=0$ nach (7, $\gamma$)
\[
C^{(h+1)} = \frac{-n(h-1)C^{(h-1)}-2h.\,C^{(h)}}{n(h+1)}, 
\]
Setzt man die entsprechenden Werte ein, so ergibt sich
\[
C^{(h+1)} = -\frac{\begin{gathered}n.(h-1)(-1)^{h}\dfrac{2}{h-1}\left(\dfrac{1-\sqrt{1-nn}}{n}\right)^{h-1}\\{}+2h(-1)^{h+1}\dfrac{2}{h}\left(\dfrac{1-\BareRoot{1-nn}}{n}\right)^{h}\end{gathered}}{n.(h+1)},
\]
oder nach Ausklammern des gemeinsamen Faktors
\[
C^{(h+1)} = -\frac{(-1)^{h}2\left(\dfrac{1-\sqrt{1-nn}}{n}\right)^{h-1}}{n(h+1)}\left(n-\frac{2(1-\sqrt{1-nn})}{n}\right).
\]
Der in Klammern eingeschlossene Faktor ist
\[
= \frac{nn-2+2\sqrt{1-nn}}{n} = -\frac{(1-\BareRoot{(1-nn)})^{2}}{n}.
\]
Führt man die Multiplikation mit diesem Faktor aus, so ergibt sich
\[
C^{(h+1)} = (-1)^{h+2}\,\frac{2}{h+1}\left(\frac{1-\BareRoot{(1-nn)}}{n}\right)^{h+1},
\]
woraus die Allgemeingültigkeit des Gesetzes hervorgeht.

\SourceLeaf{67}
$\delta$) Setzt man also

\[
\left(\frac{1-\BareRoot{(1-nn)}}{n}\right) = a,
\]

\[
\begin{aligned}
\log(1+n\cos\varphi) & = -\log\frac{2a}{n} + \frac{2}{1}a\cos\varphi - \frac{2}{2}a^2\cos2\varphi +\\
&{} + \frac{2}{3}a^3\cos3\varphi + .\,.\,.\,. + (-1)^{h+1}\frac{2}{h}a^h\cos h\varphi + .\,.\,.\,.
\end{aligned}
\]

\textls[140]{Anmerkung.} Diese Formel ist für die Bestimmung der Logarithmen der trigonometrischen
Funktionen von größtem Nutzen.

Denn setzt man $n=1$, so wird $a=1$, und man erhält

\[
\log(1+\cos\varphi) = -\log 2 + \frac{2}{1}\cos\varphi - \frac{2}{2}\cos2\varphi + \frac{2}{3}\cos3\varphi - \frac{2}{4}\cos4\varphi + .\,.\,.,
\]

\noindent Diese Reihe liefert, da $1+\cos\varphi = 2\cos\frac{1}{2}\varphi^2$,
auch

\[
\log\cos\tfrac{1}{2}\varphi = -\log 2 + \cos\varphi - \tfrac{1}{2}\cos2\varphi + \tfrac{1}{3}\cos3\varphi - \tfrac{1}{4}\cos4\varphi + .\,.\,.
\]

\noindent und somit durch Einsetzen von $2\varphi$ anstelle von $\varphi$

\[
\log\cos\varphi = -\log 2 + \cos2\varphi - \tfrac{1}{2}\cos4\varphi + \tfrac{1}{3}\cos6\varphi - \tfrac{1}{4}\cos8\varphi + .\,.\,.\,.
\]

\noindent Ebenso erhält man, wenn man $n=-1$ setzt, sodass $a=-1$ wird,

\[
\log(1-\cos\varphi) = -\log 2 - \frac{2}{1}\cos\varphi - \frac{2}{2}\cos2\varphi - \frac{2}{3}\cos3\varphi - \frac{2}{4}\cos4\varphi - .\,.\,.\,.
\]

\noindent und somit, da $1-\cos\varphi = 2\sin\tfrac{1}{2}\varphi^2$,

\[
\log\sin\tfrac{1}{2}\varphi = -\log 2 - \cos\varphi - \tfrac{1}{2}\cos2\varphi - \tfrac{1}{3}\cos3\varphi - \tfrac{1}{4}\cos4\varphi - .\,.\,.\,.
\]

\noindent oder, indem man wie zuvor $2\varphi$ anstelle von $\varphi$ einsetzt,

\[
\log\sin\varphi = -\log 2 - \cos2\varphi - \tfrac{1}{2}\cos4\varphi - \tfrac{1}{3}\cos6\varphi - \tfrac{1}{4}\cos8\varphi - .\,.\,.\,.
\]

\noindent Hieraus folgt wegen $\log\operatorname{tang}\varphi = \log\sin\varphi - \log\cos\varphi$

\[
\log\operatorname{tang}\varphi = -2\left(\cos2\varphi + \tfrac{1}{3}\cos6\varphi + \tfrac{1}{5}\cos10\varphi + \tfrac{1}{7}\cos14\varphi + .\,.\,.\right)
\]

\noindent und auf demselben Weg erhält man die Logarithmen der übrigen trigonometrischen Funktionen, wenn auch durch
langsam konvergierende Reihen.

$\varepsilon$) Da

\[
\log(1+n\cos\varphi) = -\log\frac{2a}{n} + \frac{2}{1}a\cos\varphi - \frac{2}{2}a^2\cos2\varphi + \frac{2}{3}a^3\cos3\varphi - .\,.\,.\,.\,.,
\]

\noindent ist die Integration des Ausdrucks $\log(1+n\cos\varphi).\,d\varphi$ unmittelbar möglich und ergibt

\[
\int d\varphi\,\log(1+n\cos\varphi) = -\left(\log\frac{2a}{n}\right)\varphi + \frac{2}{1}a\sin\varphi - \frac{2}{4}a^2\sin2\varphi + \frac{2}{9}a^3\sin3\varphi - .\,.\,. 
\]

\SourceLeaf{68}
Damit ist die gestellte Aufgabe gelöst, soweit dies durch Reihen möglich war.

Der hochangesehene \textsc{Kl\"ugel} hat eine verwandte Untersuchung vorgelegt (über die Potenzialfunktion

\[
(1-2x\cos\varphi+xx)^{-m}
\]

\noindent in Commentat. Societatis huius Tom. XII). Die von ihm betrachtete Form
weicht zwar von derjenigen ab, die in dieser kleinen Abhandlung nach \textsc{Euler}s Vorbild untersucht wurde.
Es wäre jedoch leicht, die eine aus der anderen herzuleiten. Damit es nicht so aussieht,
als hätte ich bloß bereits Geleistetes wiederholt, möchte ich darauf hinweisen, dass ich die ganze Untersuchung
unternommen habe, um an einem Beispiel zu zeigen, dass die Behandlung unendlicher Reihen durch ihre allgemeinen Glieder
keine Schwierigkeiten bereitet und oft leichter als besondere Kunstgriffe zur Auffindung allgemeiner Gesetze führt.
Im Hauptteil dieser kleinen Abhandlung habe ich daher einen anderen Weg eingeschlagen
als die hochangesehenen \textsc{Euler} und \textsc{Kl\"ugel}. Im Übrigen habe ich versucht, alles auf allgemeine Ausdrücke zurückzuführen
und, wo immer möglich, mit einem Beweis zu versehen.

\textls[140]{Korollar.}

11. In der höheren Analysis kommen bekanntlich endliche wie unendliche Reihen vor, deren Glieder
auf den ersten Blick verschiedenen Gesetzen zu folgen scheinen. Das gilt insbesondere für Reihen, in
denen die Glieder mit geradem Index anders gebildet sind als die mit ungeradem.
Üblicherweise umschreibt man dann jede der beiden Arten durch ein eigenes Gesetz. Außer ihrer Weitschweifigkeit
haben derartige Definitionen etwas an sich, das der Natur und Leistungsfähigkeit der Analysis zuwiderläuft. Ihr Vorzug
besteht gerade darin, selbst höchst unterschiedliche Werte einer Größe, wenn solche vorkommen,
in einem einzigen allgemeinen Ausdruck zusammenzufassen und sie alle daraus herzuleiten.
Wenn also bei der Lösung einer geometrischen Aufgabe mehrere Werte ein und derselben Größe eine Lösung liefern,
so sind sie alle in der Gleichung enthalten, durch die wir die Beziehung der gegebenen Größen
zur gesuchten ausdrücken. Etwas Ähnliches lässt sich von den Ausdrücken verlangen, die die allgemeinen
Glieder von Reihen darstellen. Unterscheiden sich die geraden und
ungeraden Glieder, so muss die Formel für das allgemeine Glied, wenn sie vollständig sein soll,
für einen unbestimmten geraden Gliedindex die einen und für einen
ungeraden die anderen Werte liefern. Wie dies erreicht werden kann, habe ich bereits in der Einleitung
zu dieser kleinen Abhandlung dargelegt. Für $(-1)^m$ gilt nämlich bei geradem $m$ der Wert $=+1$, bei ungeradem der Wert $=-1$. Somit

\SourceLeaf{69}
\[
\begin{array}{rcccccc}
\dfrac{1-(-1)^m}{2}&\text{wenn }m&\text{gerade ist}&=0,&\text{wenn}&\text{ungerade}&=1\\[5pt]
\dfrac{1-(-1)^{m+1}}{2}&\text{—}&\text{—}&=1,&\text{—}&\text{—}&=0
\end{array}
\]

\noindent und so lässt sich das Gewünschte stets durch Hinzufügen eines solchen Faktors erreichen.

Die Abhandlung selbst bietet ein anschauliches Beispiel, auf das diese
Schreibweise hätte angewendet werden können. Soll nämlich eine Potenz eines
gegebenen Kosinus durch die Kosinus von Vielfachen des Winkels dargestellt
werden, so gilt bekanntlich in der Reihe für gerade Potenzen eine andere Regel
als für ungerade. Sehen wir also, wie sich dieser Unterschied unter eine einzige allgemeine Formel bringen lässt.

Für gerade Potenzen, z.\,B. $\cos\varphi^{2m}$, gilt, wie zuvor gezeigt wurde, folgende Regel.
Das Anfangsglied der nach den Kosinus gerader Vielfacher fortschreitenden Reihe
ist

\[
\frac{1}{2^{2m-1}}\frac{{}^{2m}\mathfrak{B}^{(m)}}{2};
\]

\noindent und das allgemeine Glied $h^{\text{tus}}$ ist

\[
= \frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+h)}\cos2h\varphi.
\]

Für die ungeraden Potenzen, deren Glieder nur ungerade Vielfache enthalten,
gilt folgende Regel. Das Anfangsglied der Reihe für $\cos\varphi^{2m-1}$ lautet

\[
= \frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m)}\cos\varphi,
\]

\noindent und das allgemeine Glied $h^{\text{tus}}$ lautet

\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+h)}\cos(2h+1)\varphi.
\]

Diesen Ausdrücken entsprechend ist das Anfangsglied der Reihe für
$\cos\varphi^r$ (wobei $r$ ebenso gut eine gerade wie eine ungerade Zahl sein kann)

\[
\left(1-\frac{1-(-1)^{r+1}}{4}\right)\frac{1}{2^{r-1}} . {}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)}\cos\frac{1-(-1^r}{2}\varphi.
\]

\noindent Ist nämlich $r=2m$, so ergibt sich

\[
\frac{1}{2^{r-1}} = \frac{1}{2^{2m-1}},
\]

\noindent und für den Index des Binomialkoeffizienten gilt

\[
\tfrac{1}{2}r+\frac{1-(-1)^r}{4} = m,\qquad {}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)}\cos\frac{1-(-1)^r}{2}\varphi = {}^{2m}\mathfrak{B}^{(m)},
\]

\noindent wie zuvor.

\SourceLeaf{70}
Sei $r=2m-1$. Dann ergibt sich

\[
\frac{1}{2^{r-1}} = \frac{1}{2^{2m-2}},
\]

\noindent und wegen

\[
\frac{1-(-1)^r}{4} = \frac{1-(-1)^{2m-1}}{4} = +\frac{1}{2},
\]

\[
{}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}\right)} = {}^{2m-1}\mathfrak{B}^{\left(\frac{1}{2}(2m-1)+\frac{1}{2}\right)} = {}^{2m-1}\mathfrak{B}^{(m)},
\]

\noindent schließlich

\[
\cos\frac{1-(-1)^r}{2}\varphi = \cos\frac{1-(-1)^{2m-1}}{2}\varphi = \cos\varphi.
\]

Schließlich ist der vorangestellte Faktor für ungerades $r$ $=1$,
für gerades $=1-\tfrac{2}{4}=\tfrac{1}{2}$, wie es sein muss.

Ebenso behaupte ich, dass für $\cos\varphi^r$ ein beliebiges Glied $h^{\text{tum}}$ lautet

\[
= \frac{1}{2^{r-1}}\,{}^{r}\mathfrak{B}^{\left(\frac{1}{2}r+\frac{1-(-1)^r}{4}+h\right)}\cos\left(2h+\frac{1-(-1)^r}{2}\right)\varphi.
\]

Ist nämlich $r$ gerade, $=2m$, so ergibt sich wegen

\[
\frac{1-(-1)^r}{2} = 0,
\]

\noindent der Ausdruck

\[
\frac{1}{2^{2m-1}}\,{}^{2m}\mathfrak{B}^{(m+h)}\cos2h\varphi;
\]

\noindent ist es ungerade, $=2m-1$, so gilt dann

\[
\frac{1-(-1)^{2m-1}}{2} = 1,
\]

\noindent und derselbe Ausdruck wird zu

\[
\frac{1}{2^{2m-2}}\,{}^{2m-1}\mathfrak{B}^{(m+h)}\cos(2h+1)\varphi,
\]

\noindent wie es sein muss.

Um die Schreibarbeit zu erleichtern, könnte man für die einfache Größe

\[
\frac{1-(-1)^r}{2}
\]

\noindent ein einziges Zeichen, z.\,B. $=a$, verwenden, wie es in der Analysis üblich
ist. In kürzerer Schreibweise erhielte man dann

\SourceLeaf{71}
\[
\cos\varphi^r=(1+a)\frac{1}{2^r}.{}^{r}\mathfrak{B}^{(\frac12(r+a))}\cos a\varphi+.\,.\,.+\frac{1}{2^{r-1}}\mathfrak{B}^{(\frac12(r+a)+h)}\cos(2h+a)\varphi+.\,.\,.,
\]

\noindent und so lassen sich zwei Reihen, die auf den ersten Blick völlig verschieden schienen, in einem einzigen, recht einfachen Ausdruck zusammenfassen.

\Needspace{10\baselineskip}\par\smallskip\hrulefill\smallskip\par

\begin{center}\textbf{BEMERKUNGEN.}\end{center}

Das Manuskript der vorliegenden »Dissertatiuncula« wurde 1893 von Herrn Prof. \textsc{Wilhelm Meyer} (Göttingen) in den Akten der Königlichen Gesellschaft der Wissenschaften zu Göttingen gefunden und von E. \textsc{Schering} mit einer Reihe erläuternder Bemerkungen in den »Göttinger Nachrichten« von 1893, Nr.\,15, veröffentlicht. In der Urschrift fehlen der Name des Verfassers und eine Angabe zu Ort und Zeit der Abfassung. Der Vergleich anderer Manuskripte von \textsc{Gauss} mit der vorliegenden Handschrift beseitigte jedoch jeden Zweifel, der sonst vielleicht an \textsc{Gauss}' Autorschaft bestehen könnte.

Inhaltlich ist zu bemerken, dass \textsc{Gauss} vermutlich schon zu der Zeit, als er das Collegium Carolinum in Braunschweig besuchte (1792 bis 1795), die Werke von \textsc{Lagrange} und \textsc{Euler} studierte. Im Nachlass finden sich verschiedene Auszüge aus Werken von \textsc{Lagrange} und \textsc{Euler}, die wahrscheinlich aus dieser Zeit stammen, darunter insbesondere Auszüge aus \textsc{Euler}s Institutiones calculi integralis, Teil I, Kapitel 6, an die die Dissertatiuncula unmittelbar anknüpft.

Ist damit auch inhaltlich \textsc{Gauss}' Verfasserschaft unzweifelhaft, so lässt sich die fast vollständige Abhängigkeit der ganzen Entwicklung von \textsc{Euler} gleichwohl nur mit der Annahme vereinbaren, dass die fragliche Untersuchung ganz zu Beginn der Göttinger Studienzeit von \textsc{Gauss} (Herbst 1795 bis 1798) oder sogar noch davor entstand. \textsc{Euler} löst nämlich die Aufgabe, $(1+n\cos\varphi)^\nu$ in die Reihe

\[
A + A^{(1)}\cos\varphi + A^{(2)}\cos 2\varphi + A^{(3)}\cos 3\varphi + .\,.\,.
\]

\noindent zu entwickeln, indem er nur $A$ und $A^{(1)}$ direkt angibt und für die weiteren Koeffizienten auf eine Rekursionsformel verweist, die sich durch einen naheliegenden Kunstgriff gewinnen lässt. Ohne diesen Kunstgriff gibt \textsc{Gauss} auch die höheren Koeffizienten $A^{(2)}$,\,.\,. durch direkte Betrachtung an, übernimmt im Übrigen aber alle Ansätze und Weiterentwicklungen \textsc{Euler}s.

Die Verweise auf \textsc{Kästner} sprechen dafür, dass die endgültige Abfassung der Dissertatiuncula in den Beginn der Göttinger Studienzeit fällt. Die gegen Ende von Nr.\,10 genannte Abhandlung \textsc{Klügel}s gehört zu den mathematischen Kommentationen der Göttinger Sozietät von 1793 und 94. Diese wurden als Gesamtband allerdings erst 1796 herausgegeben, doch waren \textsc{Gauss} die einzelnen Abhandlungen wahrscheinlich schon früher zugänglich.

Für die Annahme, dass die Dissertatiuncula spätestens Anfang 1796 entstand, spricht auch, dass sich in dem Ende März 1796 beginnenden wissenschaftlichen Tagebuch keine Notiz über diese Abhandlung findet.

\Needspace{10\baselineskip}
Die Entwicklung unter Nr.\,8, $\gamma$, erfordert noch eine besondere Bemerkung. Der Vorwurf eines Fehlers bei \textsc{Euler} ist unberechtigt. Vielmehr hat sich \textsc{Gauss} versehen, indem er bei der Berechnung der Gleichungen für $A^{(h)}$, $A^{(h+1)}$ auf der rechten Seite den Faktor $\frac{2}{\BareRoot{(1-nn)}}$ übersah. Indem \textsc{Schering} in der von ihm besorgten Ausgabe diesen Faktor hinzufügte, stellte er die Übereinstimmung mit \textsc{Euler} her. Der vorliegende Abdruck gibt ebenfalls die berichtigten Formeln.\hfill\textsc{Fricke}.

\par\smallskip\hrulefill\smallskip\par

\pdfbookmark[1]{Beweis eines Satzes von Euler über exakte Differentialausdrücke}{de01-div-72-0}\SourceLeaf{72}
\Needspace{14\baselineskip}\begin{center}\textbf{[BEWEIS EINES VON EULER AUFGESTELLTEN SATZES ÜBER EXAKTE DIFFERENTIALAUSDRÜCKE.]}\end{center}

\noindent\hspace*{\parindent}Nimmt man $dW = Vdx$ an, wobei $W$ eine Funktion von $x, y, p, q, r, s,$ bezeichnet, so gilt

\[
\begin{aligned}V ={}&\left(\frac{\partial W}{\partial x}\right) + p\left(\frac{\partial W}{\partial y}\right) + q\left(\frac{\partial W}{\partial p}\right) \\ &{}+ r\left(\frac{\partial W}{\partial q}\right) + s\left(\frac{\partial W}{\partial r}\right) + t\left(\frac{\partial W}{\partial s}\right).
\end{aligned}
\]

\par\noindent Daraus folgt

\[
N = \left(\frac{\partial V}{\partial y}\right) = \frac{d\left(\frac{\partial W}{\partial y}\right)}{dx},
\]
\[
P = \left(\frac{\partial V}{\partial p}\right) = \left(\frac{\partial W}{\partial y}\right) + \frac{d\left(\frac{\partial W}{\partial p}\right)}{dx},
\]
\[
Q = \left(\frac{\partial V}{\partial q}\right) = \left(\frac{\partial W}{\partial p}\right) + \frac{d\left(\frac{\partial W}{\partial q}\right)}{dx},
\]
\[
R = \left(\frac{\partial V}{\partial r}\right) = \left(\frac{\partial W}{\partial q}\right) + \frac{d\left(\frac{\partial W}{\partial r}\right)}{dx},
\]
\[
S = \left(\frac{\partial V}{\partial s}\right) = \left(\frac{\partial W}{\partial r}\right) + \frac{d\left(\frac{\partial W}{\partial s}\right)}{dx},
\]
\[
T = \left(\frac{\partial V}{\partial t}\right) = \left(\frac{\partial W}{\partial s}\right).
\]

\SourceLeaf{73}
Hieraus folgt unmittelbar

\[
S - \frac{dT}{dx} = \left(\frac{\partial W}{\partial r}\right),
\]
\[
R - \frac{dS}{dx} + \frac{d^2T}{dx^2} = \left(\frac{\partial W}{\partial q}\right),
\]
\[
Q - \frac{dR}{dx} + \frac{d^2S}{dx^2} - \frac{d^3T}{dx^3} = \left(\frac{\partial W}{\partial p}\right),
\]
\[
P - \frac{dQ}{dx} + \frac{d^2R}{dx^2} - \frac{d^3S}{dx^3} + \frac{d^4T}{dx^4} = \left(\frac{\partial W}{\partial y}\right),
\]
\[
N - \frac{dP}{dx} + \frac{d^2Q}{dx^2} - \text{etc.} = 0.
\]

Der umgekehrte Satz lässt sich aus denselben Grundsätzen leicht beweisen.

\noindent (Sept.\ 1800.)

\par\smallskip\hrulefill\smallskip\par

\Needspace{10\baselineskip}\noindent\hspace*{\parindent}Den Beweis des Satzes, dass die Bedingungsgleichung

\[
\left[N - \frac{dP}{dx} + \frac{d^2Q}{dx^2} - \frac{d^3R}{dx^3} + .\,.\,. = 0\right]
\]

\noindent gilt, wenn $Vdx$ ein vollständiges Differential ist, habe ich in meinem Exemplar von \textsc{Euler}s Integralrechnung [Band III, Seite 518] gegeben. Der Beweis des [umgekehrten] Satzes beruht auf folgenden Punkten.

Da der Ausdruck $N - \frac{dP}{dx} + \frac{ddQ}{dx^2} - \text{etc.}$ auf eine ganz bestimmte Weise aus der Natur der Funktion $V$ abgeleitet wird, bezeichnen wir ihn mit $fV$ und ebenso $P - \frac{dQ}{dx} + \frac{ddR}{dx^2} - \text{etc.}$ mit $f^{\prime}V$ usw.

Man setze $\int f^{\prime}V  .  dy = W^{0}$ und integriere dabei so, dass nur $y$ als veränderlich betrachtet wird. Das vollständige Differential sei $dW^{0} = V^{0}dx$. Dann gilt\HistoricalNote{*)}{*)}{Beide Schlüsse hängen mit dem Beweis an der angeführten Stelle in \textsc{Euler}s Integralrechnung zusammen. Setzt man $W^{0}$ anstelle von $W$, so folgt $f^{\prime}V^{0} = \dfrac{\partial W^{0}}{\partial y}$, also $= f^{\prime}V$, und $fV^{0} = 0$, also $= fV$.}

\[
\left.\begin{array}{l}
f^{\prime}V^{0} = f^{\prime}V \\
fV^{0} = fV
\end{array}\right\}
\text{ und daher }
\begin{array}{l}
f^{\prime}(V - V^{0}) = 0, \\
f(V - V^{0}) = 0.
\end{array}
\]

\noindent Da nun

\[
\frac{\partial(V - V^{0})}{\partial y} = f(V - V^{0}) + \frac{df^{\prime}(V - V^{0})}{dx}
\]

\noindent [gilt,. so gilt auch $\dfrac{\partial(V - V^{0})}{\partial y} = 0$] und $V - V^{0}$ enthält kein $y$.

\SourceLeaf{74}
\Needspace{8\baselineskip}
Man setze ferner

\[
\int f^{\prime\prime}(V - V^{0})\,dp = W^{\prime},
\]

\noindent wobei bei der Integration nur $p$ als veränderlich (d.\,h. $x, q, r$ usw. als konstant) betrachtet wird, und setze

\[
dW^{\prime} = V^{\prime}dx.
\]

\noindent Da $W^{\prime}$ kein $y$ enthält, gilt

\[
fV^{\prime} = 0, \qquad f^{\prime}V^{\prime} = 0, \qquad f^{\prime\prime}V^{\prime} = f^{\prime\prime}(V - V^{0}),
\]

\noindent und damit auch

\[
{}^{\prime}f(V - V^{0} - V^{\prime}) = 0, \qquad f^{\prime}(V - V^{0} - V^{\prime}) = 0, \qquad f^{\prime\prime}(V - V^{0} - V^{\prime}) = 0,
\]

\noindent und $V - V^{0} - V^{\prime}$ enthält weder $y$ noch $p$.

\Needspace{8\baselineskip}
Man setze ferner

\[
\int f^{\prime\prime\prime}(V - V^{0} - V^{\prime})\,dq = W^{\prime\prime} \qquad \text{und} \qquad dW^{\prime\prime} = V^{\prime\prime}dx,
\]

\noindent so gilt ebenso

\[
\begin{aligned}f(V - V^{0} - V^{\prime} - V^{\prime\prime}) &={} f^{\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime})\\ &={} f^{\prime\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime})\\ &={} f^{\prime\prime\prime}(V - V^{0} - V^{\prime} - V^{\prime\prime}) = 0,\end{aligned}
\]

\noindent und $V - V^{0} - V^{\prime} - V^{\prime\prime}$ enthält weder $y$ noch $p$ noch $q$, sondern nur $x, r, s$ usw.

Ebenso enthält

\[
V - V^{0} - V^{\prime} - V^{\prime\prime} - V^{\prime\prime\prime} \text{ nur } x, s, t,
\]
\[
V - V^{0} - V^{\prime} - V^{\prime\prime} - V^{\prime\prime\prime} - V^{\mathrm{IV}} \text{ nur } x, t,
\]
\[
V - V^{0} - V^{\prime} - .\,.\,. - V^{\mathrm{V}} \text{ nur } x.
\]

\noindent Es sei nun

\[
\int (V - V^{0} - V^{\prime} - .\,.\,. - V^{\mathrm{V}})\,dx = \Omega,
\]

\noindent dann gilt

\[
\int V dx = \Omega + W^{0} + W^{\prime} + W^{\prime\prime} + .\,. + W^{\mathrm{V}},
\]

\noindent was zu beweisen war.

\SourceLeaf{75}
\Needspace{10\baselineskip}\begin{center}
\textbf{BEMERKUNGEN ZU DEN BEIDEN VORSTEHENDEN FRAGMENTEN ÜBER EINEN EULERSCHEN SATZ.}
\end{center}

\noindent\hspace*{\parindent}Der hier von \textsc{Gauss} behandelte Satz von \textsc{Euler} besagt Folgendes: »Die Funktion
$V(x, y, p, q, r, s, .\,.\,.)$ von $x, y, p=\dfrac{dy}{dx}$, $q=\dfrac{dp}{dx}$, $r=\dfrac{dq}{dx}$, $s=\dfrac{dr}{dx}$, $.\,.\,.$
liefert genau unter der Bedingung
\[
N-\dfrac{dP}{dx}+\dfrac{d^2Q}{dx^2}-\dfrac{d^3R}{dx^3}+\dfrac{d^4S}{dx^4}-.\,.\,.=0
\]
ein exaktes Differential $Vdx$, wenn $N, P, Q, R, S, .\,.\,.$ für die partiellen Ableitungen
\[
\begin{aligned}N=\dfrac{\partial V}{\partial y},\quad P=\dfrac{\partial V}{\partial p},\quad Q=\dfrac{\partial V}{\partial q},\\ R=\dfrac{\partial V}{\partial r},\quad S=\dfrac{\partial V}{\partial s},\ .\,.\,.
\end{aligned}
\]
von $V$ stehen«. \textsc{Euler} hat diesen Satz und seine Umkehrung im dritten Teil
seiner »Institutiones calculi integralis«, und zwar in \S\,92 des Anhangs über Variationsrechnung,
ausgesprochen und aus den vorangehenden Entwicklungen der Variationsrechnung bewiesen.
\textsc{Gauss} hat den oben wiedergegebenen direkten Beweis des genannten Satzes an der betreffenden
Stelle seines Handexemplars von \textsc{Euler}s Institutiones calculi integralis aufgezeichnet.
Den im zweiten Fragment entwickelten Beweis der Umkehrung hat \textsc{Gauss} in sein
Exemplar von \textsc{Klügel}s Lexicon Bd.\,I geschrieben.

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

\clearpage
\pdfbookmark[1]{Vier Notizen über die Umkehrung von Potenzreihen}{de01-div-76-0}\SourceLeaf{76}
\Needspace{10\baselineskip}\begin{center}
\textbf{[VIER NOTIZEN ÜBER DIE INVERSION VON POTENZREIHEN.]}
\end{center}

\Needspace{10\baselineskip}\begin{center}
\textsc{Gauss} an \textsc{Olbers}, 12.\ Dezember 1813.
\end{center}

\noindent\hspace*{\parindent}.\,.\,.\,.\,.\,.\ Heute habe ich einen hübschen kleinen Fund gemacht, den ich Ihnen doch mitteilen
will. Es ist ein spezieller, sehr kurzer Beweis für die Umkehrformel der Reihen. Man kann sie zwar
als einen Einzelfall sehr leicht aus der allgemeinen \textsc{Lagrange}schen Umkehrformel
ableiten, aber es ist doch angenehm, sie unabhängig davon mit wenigen Federstrichen ableiten zu
können.

\noindent\hspace*{\parindent}Ich setze
\[
\begin{array}{l}
x+\alpha xx+\beta x^3+\gamma x^4+\text{etc.}=X,\\[4pt]
y+\alpha yy+\beta y^3+\gamma y^4+\text{etc.}=Y,\\[4pt]
\log\Bigl(1-\dfrac{x}{y}\Bigr)-\log\Bigl(1-\dfrac{X}{Y}\Bigr)=\Omega,\\[4pt]
Y^{-n}=y^{-n}\bigl(1+(n,1)y+(n,2)yy+(n,3)y^3+\text{etc.}\bigr).
\end{array}
\]

\noindent Zunächst hat man:
\[
\begin{array}{l}
\Omega=\dfrac{X}{Y}+\dfrac{X^2}{2Y^2}+\dfrac{X^3}{3Y^3}+\text{etc.}\\[6pt]
\hphantom{\Omega=}-\dfrac{x}{y}-\dfrac{x^2}{2y^2}-\dfrac{x^3}{3y^3}-\text{etc.}\\[6pt]
=\dfrac{X}{y}+(1,1)X+(1,2)Xy+.\,.\,.\,.\\[6pt]
\hphantom{=}+\dfrac{X^2}{2yy}+(2,1)\dfrac{X^2}{2y}+(2,2)\dfrac{X^2}{2}+(2,3)\dfrac{X^2y}{2}+.\,.\,.\,.\\[6pt]
\hphantom{=}+\dfrac{X^3}{3y^3}+(3,1)\dfrac{X^3}{3yy}+(3,2)\dfrac{X^3}{3y}+(3,3)\dfrac{X^3}{3}+(3,4)\dfrac{X^3y}{3}+.\,.\,.\,.\\[6pt]
.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[6pt]
.\,.\,.\,.\,.-\dfrac{x^3}{3y^3}-\dfrac{xx}{2yy}-\dfrac{x}{y}.
\end{array}
\]

\SourceLeaf{77}
\noindent\hspace*{\parindent}Zweitens hat man aber auch:
\[
\begin{aligned}\Omega &=-\log\Bigl(\dfrac{Y-X}{y-x} . \dfrac{y}{Y}\Bigr)\\ &=-\log\left\{\dfrac{1+\alpha(y+x)+\beta(yy+yx+xx)+\text{etc.}}{1+\alpha y+\beta yy+\gamma y^3+\text{etc.}}\right\}
\end{aligned}
\]
\[
=-\log\left\{1+\dfrac{\alpha x+\beta(yx+xx)+\gamma(yyx+yxx+x^3)+\text{etc.}}{1+\alpha y+\beta yy+\gamma y^3+\text{etc.}}\right\}.
\]

\noindent\hspace*{\parindent}Dieser zweite Ausdruck zeigt, dass $\Omega$ gar keine Potenzen von $y$ mit negativen Exponenten
enthält. Also muss
\[
\dfrac{X}{y}+(2,1)\dfrac{X^2}{2y}+(3,2)\dfrac{X^3}{3y}+\text{etc.}-\dfrac{x}{y}
\]
\noindent identisch $=0$ sein, oder
\[
x=X+\tfrac{1}{2}(2,1)X^2+\tfrac{1}{3}(3,2)X^3+\text{etc.},
\]
\noindent was die Reversionsformel ist.

Ebenso folgen hieraus die Koeffizienten der Reihen, die $x^2$, $x^3$ etc. oder jede positive ganzzahlige
Potenz von $x$ durch $X$ ausdrücken, und durch einfache Kunstgriffe kann man dies auch auf gebrochene
Exponenten ausdehnen. Für negative Exponenten müssten noch andere, etwas aufwendigere Überlegungen
\mbox{hinzukommen. .\,.\,.\,.\,.\,.\,.}

\Needspace{10\baselineskip}\begin{center}
\textbf{REVERSION DER REIHEN.}
\end{center}

\[
x-a^{\prime}xx-a^{\prime\prime}x^3-a^{\prime\prime\prime}x^4-a^{\mathrm{IV}}x^5-.\,.\,.\,.=y
\]
\[
\begin{aligned}x^m={}&\sum a^{\prime\lambda^{\prime}}a^{\prime\prime\lambda^{\prime\prime}}a^{\prime\prime\prime\lambda^{\prime\prime\prime}}.\,.\,. y^{m+\nu}\,\\
&\dfrac{m(\mu+\nu+m-1)(\mu+\nu+m-2)(\mu+\nu+m-3).\,.\,.(\nu+m+1)}
{1.2.3.\,.\,.\lambda^{\prime}.1.2.3.\,.\,.\lambda^{\prime\prime}.1.2.3.\,.\,.\lambda^{\prime\prime\prime}\,\text{etc.}}\,,
\end{aligned}
\]

\noindent wobei
\[
\begin{array}{l}
\mu=\lambda^{\prime}+\lambda^{\prime\prime}+\lambda^{\prime\prime\prime}+\text{etc.}\\[4pt]
\nu=\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}+\text{etc.}
\end{array}
\]

\noindent und $\lambda^{\prime}$, $\lambda^{\prime\prime}$, $\lambda^{\prime\prime\prime}$ etc. alle möglichen Kombinationen von Werten annehmen,
die weder gebrochen noch negativ sind.

\SourceLeaf{78}
\Needspace{10\baselineskip}\begin{center}
\textbf{DIE UMKEHRUNG DER REIHEN.}
\end{center}

\noindent\hspace*{\parindent}Es sei
\[
\begin{array}{l}
x+axx+bx^3+cx^4+\text{etc.}=y,\\[4pt]
u+axuu+bxxu^3+cx^3u^4+\text{etc.}=z,\\[4pt]
-\log\Bigl(1-\dfrac{xz}{y}\Bigr)=\Omega,\\[4pt]
\dfrac{1}{y}=\dfrac{1}{x}\bigl(1+(1,1)x+(1,2)xx+(1,3)x^3+\text{etc.}\bigr),\\[4pt]
\dfrac{1}{yy}=\dfrac{1}{xx}\bigl(1+(2,1)x+(2,2)xx+(2,3)x^3+\text{etc.}\bigr),\\[4pt]
\dfrac{1}{y^3}=\dfrac{1}{x^3}\bigl(1+(3,1)x+(3,2)xx+(3,3)x^3+\text{etc.}\bigr),\\[4pt]
\text{und\,so\,weiter,\ \ oder allgemein}\\[4pt]
y^{-m}=x^{-m}\bigl(1+(m,1)x+(m,2)xx+(m,3)x^3+\text{etc.}\bigr).
\end{array}
\]

\noindent Daraus ergibt sich
\[
\begin{array}{l}
\Omega=z+(1,1)xz+(1,2)xxz+(1,3)x^3z+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{2}zz+\tfrac{1}{2}(2,1)xzz+\tfrac{1}{2}(2,2)xxzz+\tfrac{1}{2}(2,3)x^3zz+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{3}z^3+\tfrac{1}{3}(3,1)xz^3+\tfrac{1}{3}(3,2)xxz^3+\tfrac{1}{3}(3,3)x^3z^3+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{4}z^4+\tfrac{1}{4}(4,1)xz^4+\tfrac{1}{4}(4,2)xxz^4+\tfrac{1}{4}(4,3)x^3z^4+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\text{etc.}
\end{array}
\]

Nehmen wir an, dass sich durch Einsetzen des Wertes von $z$ in diesen Ausdruck Folgendes ergibt
\[
\begin{array}{l}
\Omega=u+[1,1]xu+[1,2]xxu+[1,3]x^3u+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{2}uu+[2,1]xuu+[2,2]xxuu+[2,3]x^3uu+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{3}u^3+[3,1]xu^3+[3,2]xxu^3+[3,3]x^3u^3+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\tfrac{1}{4}u^4+[4,1]xu^4+[4,2]xxu^4+[4,3]x^3u^4+\text{etc.}\\[4pt]
\hphantom{\Omega=}+\text{etc.,}
\end{array}
\]
\noindent so gilt
\[
\begin{aligned}\text{I.}\quad &u+[2,1]xuu+[3,2]xxu^3+[4,3]x^3u^4+\text{etc.}=\\ &z+\tfrac{1}{2}(2,1)xzz+\tfrac{1}{3}(3,2)xxz^3+\tfrac{1}{4}(4,3)x^3z^4+\text{etc.,}
\end{aligned}
\]

\SourceLeaf{79}
\[
\begin{aligned}
\text{II.}\quad & \tfrac12 uu+[3,1]xu^3+[4,2]xxu^4+[5,3]x^3u^5+\text{etc.} = \\
& \tfrac12 zz+\tfrac13(3,1)xz^3+\tfrac14(4,2)xxz^4+\tfrac15(5,3)x^3z^5+\text{etc.,}\\[6pt]
\text{III.}\quad & \tfrac13 u^3+[4,1]xu^4+[5,2]xxu^5+[6,3]x^3u^6+\text{etc.} = \\
& \tfrac13 z^3+\tfrac14(4,1)xz^4+\tfrac15(5,2)xxz^5+\tfrac16(6,3)x^3z^6+\text{etc.,}\\[6pt]
\text{IV.}\quad & \tfrac14 u^4+[5,1]xu^5+[6,2]xxu^6+[7,3]x^3u^7+\text{etc.} = \\
& \tfrac14 z^4+\tfrac15(5,1)xz^5+\tfrac16(6,2)xxz^6+\tfrac17(7,3)x^3z^7+\text{etc.,}
\end{aligned}
\]

\noindent und\,so\,weiter.

Nun gilt aber auch

\[
\begin{aligned}\Omega ={}& -\log(1-u)\\ &-\log\left(1+\frac{\begin{gathered}axu+bx^2(u+uu)+cx^3(u+uu+u^3)\\ {}+dx^4(u+uu+u^3+u^4)+.\,.\,.\,.\end{gathered}}{1+ax+bxx+cx^3+dx^4+\text{etc.}}\right).
\end{aligned}
\]

Der erste Teil ergibt

\[
u+\tfrac12 uu+\tfrac13 u^3+\tfrac14 u^4+\text{etc.,}
\]

\noindent der andere ergibt nur Terme, die sowohl $u$ als auch $x$ als Faktoren enthalten, wobei der Exponent von $x$ gleich dem von $u$ oder größer ist. Daraus folgt:

\[
\begin{aligned}
& [2,1]=0,\\
& [3,1]=0,\quad [3,2]=0,\\
& [4,1]=0,\quad [4,2]=0,\quad [4,3]=0
\end{aligned}
\]

\noindent und\,so\,weiter.

Damit fallen auf den linken Seiten der Gleichungen I, II, III, IV etc. alle Terme nach dem ersten weg. Multipliziert man diese Gleichungen der Reihe nach mit $x$, $2xx$, $3x^3$, $4x^4$ und\,so\,weiter und setzt dann $u=1$, so erhält man

\[\text{I.}\quad x = y + \tfrac12(2,1)yy+\tfrac13(3,2)y^3+\tfrac14(4,3)y^4+\text{etc.,}\]

\[\text{II.}\quad xx = yy+\tfrac23(3,1)y^3+\tfrac24(4,2)y^4+\tfrac25(5,3)y^5+\text{etc.,}\]

\[\text{III.}\quad x^3 = y^3+\tfrac34(4,1)y^4+\tfrac35(5,2)y^5+\tfrac36(6,3)y^6+\text{etc.,}\]

\[\text{IV.}\quad x^4 = y^4+\tfrac45(5,1)y^5+\tfrac46(6,2)y^6+\tfrac47(7,3)y^7+\text{etc.}\]

\noindent und\,so\,weiter, oder allgemein

\[
\begin{aligned}x^m ={}&y^m + \frac{m}{m+1}(m+1,1)y^{m+1}+\frac{m}{m+2}(m+2,2)y^{m+2}\\ &{}+\frac{m}{m+3}(m+3,3)y^{m+3}+\text{etc.}
\end{aligned}
\]

\SourceLeaf{80}
\noindent oder

\[
\frac{x^m\,\text{Coeff.}\,y^n}{m} = \frac{y^{-n}\,\text{Coeff.}\,x^{-m}}{n}.
\]

1820 Jun. 22.

\Needspace{10\baselineskip}\begin{center}
ALLGEMEINE UMKEHRUNG DER REIHEN.
\end{center}

\noindent\hspace*{\parindent}Gegeben sei die Gleichung

\[
p^m = q^n+aq^{n+\nu}+bq^{n+2\nu}+cq^{n+3\nu}+\text{etc.} = Q.
\]

\noindent Gesucht ist die Darstellung von $q^\theta$ als Funktion von $p$.

Lösung: Man setze

\[
q^\nu = x,\qquad (1+ax+bxx+cx^3+\text{etc.})^{-\frac{\nu}{n}} = fx,\qquad p^{\frac{\nu m}{n}} = u,
\]

\noindent dann lautet die gegebene Gleichung $x = u\,.\,fx$, und gesucht ist

\[
q^\theta = x^{\frac{\theta}{\nu}} = u^{\frac{\theta}{\nu}}fx^{\frac{\theta}{\nu}}.
\]

Zunächst setze man

\[
x = t+u\,.\,fx,
\]

\noindent dann folgt aus \textsc{Lagranges} Lehrsatz

\[
\begin{aligned}fx^\lambda ={}& ft^\lambda + \frac{\lambda u}{\lambda+1}\frac{dft^{\lambda+1}}{dt} \\ &{}+ \frac{\lambda uu}{(\lambda+2)\,1.2}\frac{d^2ft^{\lambda+2}}{dt^2} \\ &{}+ \frac{\lambda u^3}{(\lambda+3)\,1.2.3}\frac{d^3ft^{\lambda+3}}{dt^3}+.\,.\,.,
\end{aligned}
\]

\noindent was sich, da nach dem Differenzieren $t=0$ gesetzt werden soll, auch so ausdrücken lässt:

\[
\begin{aligned}fx^\lambda ={}& [ft^\lambda]_{\text{Coeff}\,t^{0}}\\ &{}+ \frac{\lambda u}{\lambda+1}[ft^{\lambda+1}]_{\text{Coeff}\,t}\\ &{}+ \frac{\lambda uu}{\lambda+2}[ft^{\lambda+2}]_{\text{Coeff}\,tt}+\text{etc.}
\end{aligned}
\]

Hier kann anstelle von $t$ auch jeder andere Buchstabe, z.\,B. $q^\nu$, gesetzt werden. Daher gilt, da $fq^\nu = \left(\dfrac{Q}{q^n}\right)^{-\frac{\nu}{n}} = q^\nu Q^{-\frac{\nu}{n}}$,

\[
\begin{aligned}fx^\lambda ={}& \left[q^{\nu\lambda}Q^{-\frac{\lambda\nu}{n}}\right]_{\text{Coeff}\,q^{0}}\\ &{}+ \frac{\lambda u}{\lambda+1}\left[q^{\nu(\lambda+1)}Q^{-\frac{(\lambda+1)\nu}{n}}\right]_{\text{Coeff}\,q^\nu}\\ &{}+ \frac{\lambda uu}{\lambda+2}\left[q^{\nu(\lambda+2)}Q^{-\frac{(\lambda+2)\nu}{n}}\right]_{\text{Coeff}\,q^{2\nu}}+\text{etc.}
\end{aligned}
\]

\SourceLeaf{81}
\noindent oder auch

\[
\begin{aligned}fx^\lambda ={}& \left[Q^{-\frac{\lambda\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}\\ &{}+ \frac{\lambda u}{\lambda+1}\left[Q^{-\frac{(\lambda+1)\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}\\ &{}+ \frac{\lambda uu}{\lambda+2}\left[Q^{-\frac{(\lambda+2)\nu}{n}}\right]_{\text{Coeff}\,q^{-\nu\lambda}}+.\,.\,.\,..
\end{aligned}
\]

\noindent Setzt man demnach $\lambda = \dfrac{\theta}{\nu}$, so erhält man

\[
\begin{aligned}q^\theta ={}& u^{\frac{\theta}{\nu}}\left[Q^{-\frac{\theta}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+\nu} .  u^{\frac{\theta+\nu}{\nu}}\left[Q^{-\frac{\theta+\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+2\nu} .  u^{\frac{\theta+2\nu}{\nu}}\left[Q^{-\frac{\theta+2\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}+.\,.\,.\,.
\end{aligned}
\]

\noindent oder

\[
\begin{aligned}q^\theta ={}& p^{\frac{\theta m}{n}}\left[Q^{-\frac{\theta}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+\nu} .  p^{\frac{(\theta+\nu)m}{n}}\left[Q^{-\frac{\theta+\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}\\ &{}+ \frac{\theta}{\theta+2\nu} .  p^{\frac{(\theta+2\nu)m}{n}}\left[Q^{-\frac{\theta+2\nu}{n}}\right]_{\text{Coeff}\,q^{-\theta}}+.\,.\,.\,..
\end{aligned}
\]

\Needspace{7\baselineskip}Setzt man also $q^\theta = P$, so gilt

\[
[P]_{\text{Coeff}\,p^\mu} = \frac{\theta m}{\mu n}\left[Q^{-\frac{\mu}{m}}\right]_{\text{Coeff}\,q^{-\theta}}.
\]

\noindent Man kann dieses Ergebnis auch so ausdrücken: $\dfrac{dP}{dp}$ ist derjenige Term in der Entwicklung von

\[
\frac{m\theta\left(\dfrac{p^m}{Q}\right)^{\frac{\theta}{n}}q^\theta}{np\left(1-\left(\dfrac{p^m}{Q}\right)^{\frac{\nu}{n}}\right)}
\]

\noindent nach Potenzen von $q$, der kein $q$ enthält.

Daraus ergäbe sich folgende allgemeine Aufgabe. Die Beziehung zwischen $p$ und $q$ ist durch die Gleichung gegeben:

\[
P = Q,
\]

\noindent wobei $P$ eine Funktion von $p$ und $Q$ eine Funktion von $q$ von der Form

\[
q^n+aq^{n+\nu}+bq^{n+2\nu}+cq^{n+3\nu}+\text{etc.}
\]

\noindent ist. Gesucht ist die Darstellung von $fq$ durch eine Funktion von $p$.

\SourceLeaf{82}
\noindent\hspace*{\parindent}Sei $\mathfrak{P}$ die gesuchte Funktion, so gilt:

\[
\begin{aligned}\left(\frac{d\mathfrak{P}}{dP}\right) ={}& \text{konstanter Teil oder der von } q \text{ freie Teil in }\\ &\frac{q\,.\,f^{\prime}q\,.\,f\dfrac{P^{\frac1n}}{Q}}{nP\left(1-\left(\dfrac{P}{Q}\right)^{\frac{\nu}{n}}\right)}.
\end{aligned}
\]

\Needspace{28\baselineskip}\begin{center}
BEMERKUNGEN ZU DEN NOTIZEN ÜBER REIHENINVERSION.
\end{center}

\noindent\hspace*{\parindent}Die erste Notiz ist einem Brief an \textsc{Olbers} vom 12.\,Dec. 1813 entnommen. Der dort mit $(n,\nu)$ bezeichnete Entwicklungskoeffizient ergibt sich aus dem Multinomialsatz explizit in der Form:

\[
(n,\nu) = \sum_\lambda \frac{(n+\mu-1)(n+\mu-2).\,.\,.(n+1)n}{\lambda^{\prime}!\,\lambda^{\prime\prime}!\,\lambda^{\prime\prime\prime}!\,.\,.\,.\,.}\, a^{\prime\lambda^{\prime}}a^{\prime\prime\lambda^{\prime\prime}}a^{\prime\prime\prime\lambda^{\prime\prime\prime}}.\,.\,.,
\]

\noindent wenn man dabei $a^{\prime}=-\alpha$, $a^{\prime\prime}=-\beta$, $a^{\prime\prime\prime}=-\gamma$, .\,.\,. setzt. Die Summe erstreckt sich über alle Systeme nichtnegativer ganzer Zahlen $\lambda^{\prime}$, $\lambda^{\prime\prime}$, .\,.\,., die die Gleichung $\lambda^{\prime}+2\lambda^{\prime\prime}+3\lambda^{\prime\prime\prime}+.\,.\,.=\nu$ erfüllen, und es gilt $\mu=\lambda^{\prime}+\lambda^{\prime\prime}+\lambda^{\prime\prime\prime}+.\,.\,.$.

Die zweite Notiz, die \textsc{Gauss} in sein Exemplar von »\textsc{Hobert} und \textsc{Ideler}, trigonometrische Tafeln« (erste Seite des Umschlags) geschrieben hat, gibt die am Schluss der ersten Notiz angedeutete Verallgemeinerung explizit an. Die fragliche Inversionsformel lässt sich mithilfe des eben hergeleiteten Ausdrucks für $(n,\nu)$ leicht bestätigen.

In der dritten Notiz, die sich auf einem einzelnen Zettel findet und das Datum 1820 Jun.\,22 trägt, wird die Verallgemeinerung der ersten Notiz für beliebige Potenzen von $x$ mit einer geringfügig abgewandelten Methode ebenfalls explizit hergeleitet. Der Schluss von den beiden Darstellungen von $\Omega$ auf die Gleichungen I, II, .\,.\,. beruht auf einer Homogenitätsbetrachtung.

Die vierte Entwicklung stammt vermutlich aus dem Jahr 1816 und findet sich in einem Handbuch. Das Symbol $[Fx]_{\text{Coeff.}\,x^n}$ bezeichnet hier den Koeffizienten von $x^n$ in der Entwicklung von $F(x)$ nach Potenzen von $x$. \hfill\textsc{Fricke.}

\clearpage
\pdfbookmark[1]{Neuer Beweis des Satzes von Lagrange}{de01-div-83-0}\SourceLeaf{83}
\Needspace{10\baselineskip}\begin{center}
\textbf{NEUER BEWEIS DES LAGRANGESCHEN LEHRSATZES.}
\end{center}

\noindent\hspace*{\parindent}Der wichtige Lehrsatz des Herrn \textsc{de la Grange}, nach dem jede Funktion von
$x$ durch eine Reihe nach den Potenzen von $u$ dargestellt wird, wenn $x=t+uX$,
ist schon von seinem Entdecker auf scharfsinnige Weise bewiesen worden\HistoricalNote{*)}{*)}{Hist.\ de l'Ac.\ de Berlin T.\ XXIV, Année 1768 (Berlin 1770), p.\ 275. Die ganze Abhandlung findet man übersetzt im dritten Band, mit dem Hr.\ \textsc{Michelsen Eulers} Analysis des Unendlichen ergänzt hat. Auch hat jüngst Hr.\ D.\ \textsc{Murhard} versucht, diesen Beweis durch einen knappen Auszug in einem eigenen Programm bekannter zu machen.}.
Da dieser Beweis jedoch darauf beruht, dass $X$ die Gestalt
\begin{center}
$\displaystyle ax^2+bx^3+cx^4+.\,.\,.\,.$\HistoricalNote{**)}{**)}{Dasselbe gilt für die Umkehrungsformel, die Hr.\ \textsc{Eschenbach} unabhängig gefunden und Hr.\ M.\ \textsc{Rothe} bewiesen hat und die sich leicht mit dem Lehrsatz von \textsc{Lagrange} verbinden lässt.}
\end{center}
\noindent hat, und zudem recht weitschweifig ist, haben verschiedene Geometer versucht,
den Satz allein aus der Natur der Funktionen herzuleiten\HistoricalNote{***)}{***)}{\textsc{Lexell}, Comm.\ nov.\ Petr., T.\ XVI (1772), p.\ 230.\par
\textsc{Condorcet}, Miscell.\ Taurin., T.\ V (1770--73), Classe Math.\ p.\ 7.\par
\textsc{Cousin}, Astronomie physique, p.\ 15 (Paris 1787).\par
\textsc{Pfaff}, Archiv der r.\ u.\ a.\ M., 1.\ Band (1795), S.\ 81.}.
Von all diesen Bemühungen ist jedoch nur der Beweis von Herrn\ Prof.\ \textsc{Pfaff}
völlig streng. Die übrigen sind im Grunde bloße Induktion. Ich hoffe,
mancher Leser wird hier gerne einen weiteren, ebenfalls strengen Beweis
finden, der mit dem von Herrn\ Prof.\ \textsc{Pfaff} nichts gemein hat. Die
Hauptidee ist im Wesentlichen dieselbe wie bei \textsc{Cousin}, doch die
Ausführung scheint mir neu und einfach. Unterschiedliche Methoden tragen
immer dazu bei, eine Wahrheit besser zu beleuchten, und der vorliegende
Satz scheint bei uns bislang weniger bekannt zu sein, als er es verdient.

\Needspace{35\baselineskip}\SourceLeaf{84}

\begin{center}
I.
\end{center}

\noindent\hspace*{\parindent}Da für $u = 0$ die Gleichung $x = t$ gilt, folgt nach dem Lehrsatz von \textsc{Taylor}

\[
\varphi x = \varphi t + u \frac{d\varphi x}{du} + \frac{uu}{1.2}\frac{d^2\varphi x}{du^2}
+ \frac{u^3}{1.2.3}\frac{d^3\varphi x}{du^3} + \text{etc.},
\]

\Needspace{23\baselineskip}\noindent wobei die Werte der Größen $\dfrac{d\varphi x}{du}$, $\dfrac{d^2\varphi x}{du^2}$ usw.\ für
$u = 0$ einzusetzen sind. Allgemein gilt jedoch

\[
\frac{d\varphi x}{du} = X\frac{d\varphi x}{dt},
\]

\[
\frac{d^2\varphi x}{du^2} = \frac{dX^2 \frac{d\varphi x}{dt}}{dt},
\]

\[
\frac{d^3\varphi x}{du^3} = \frac{d^2X^3 \frac{d\varphi x}{dt}}{dt^2},
\]

\[
\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot,
\]

\noindent wie ich sogleich beweisen werde. Ferner sieht man leicht, dass für $u = 0$, d.\,h.\
$x = t$, diese Ausdrücke

\[
X\frac{d\varphi x}{dt},\quad \frac{dX^2 \frac{d\varphi x}{dt}}{dt},\quad
\text{etc.\ in}\quad X\frac{d\varphi x}{dx},\quad \frac{dX^2 \frac{d\varphi x}{dx}}{dx},\quad \text{etc.}
\]

\noindent übergehen, wobei dann $x = t$ einzusetzen ist. Daraus ergibt sich also

\[
\varphi x = \varphi t + uX\frac{d\varphi x}{dx} + \frac{uu}{1.2}\frac{dX^2 \frac{d\varphi x}{dx}}{dx}
+ \frac{u^3}{1.2.3}\frac{d^2X^3 \frac{d\varphi x}{dx}}{dx^2} + \cdot\,\cdot\,\cdot,
\]

\noindent wobei $x = t$ einzusetzen ist. Das ist die Formel des Herrn \textsc{de la Grange}.

\medskip

\Needspace{10\baselineskip}\begin{center}
II.
\end{center}

\noindent\hspace*{\parindent}Die hierbei verwendeten Umformungen beweise ich wie folgt:

\noindent\hspace*{\parindent}Ich differenziere die gegebene Gleichung $x = t + uX$ nach $t$ und nach $u$
und erhalte daraus

\[
\frac{dx}{dt} = 1 + u\frac{dX}{dt} = 1 + u\frac{dX}{dx}\frac{dx}{dt},
\]

\[
\frac{dx}{du} = X + u\frac{dX}{du} = X + u\frac{dX}{dx}\frac{dx}{du}.
\]

\Needspace{7\baselineskip}\SourceLeaf{85}

\noindent
Eliminiert man daraus $\dfrac{dX}{dx}$, so ergibt sich

\[
\frac{dx}{du} = X\frac{dx}{dt}.
\]

\noindent
Da nun

\[
\frac{d\varphi x}{dt} = \frac{d\varphi x}{dx}\frac{dx}{dt} \qquad \text{und} \qquad
\frac{d\varphi x}{du} = \frac{d\varphi x}{dx}\frac{dx}{du},
\]

\noindent
gilt:

\begin{equation}\tag{1}
\frac{d\varphi x}{du} = X\frac{d\varphi x}{dt},
\end{equation}

\noindent
folglich auch, wenn man $\varphi x$ durch $X$ ersetzt (was zulässig ist),

\begin{equation}\tag{2}
\frac{dX}{du} = X\frac{dX}{dt},
\end{equation}

\Needspace{12\baselineskip}\noindent
Differenziert man (1) erneut nach $t$ und $u$, so erhält man

\begin{equation}\tag{3}
\frac{d^2\varphi x}{dt\,du}=\frac{dX}{dt}\frac{d\varphi x}{dt}+X\frac{d^2\varphi x}{dt^2},
\end{equation}
\[
\frac{d^2\varphi x}{du^2}=\frac{dX}{du}\frac{d\varphi x}{dt}+X\frac{d^2\varphi x}{dt\,du},
\]

\noindent
Setzt man hier die gefundenen Werte von $\dfrac{d^2\varphi x}{dt\,du}$ und $\dfrac{dX}{du}$
ein, so ergibt sich

\[
\frac{d^2\varphi x}{du^2} = 2X\frac{dX}{dt}\frac{d\varphi x}{dt} + X^2\frac{d^2\varphi x}{dt^2}
\]

\noindent
oder

\begin{equation}\tag{4}
\frac{d^2\varphi x}{du^2} = \frac{dX^2 \frac{d\varphi x}{dt}}{dt}.
\end{equation}

\noindent
Differenziert man diese Gleichung wiederum nach $u$, so ergibt sich

\[
\frac{d^3\varphi x}{du^3} = \frac{d^2X^2 \frac{d\varphi x}{dt}}{dt\,du}.
\]

\noindent\hspace*{\parindent}Da es aber bekanntlich gleichgültig ist, ob man $X^2\dfrac{d\varphi x}{dt}$ erst nach
$t$ und dann nach $u$ differenziert oder in umgekehrter Reihenfolge, und

\[
\frac{dX^2 \frac{d\varphi x}{dt}}{du}\mathord{\cdot} = 2X\frac{dX}{du}\frac{d\varphi x}{dt} + X^2\frac{d^2\varphi x}{dt\,du}
\]

\noindent
oder, wenn man die Werte von $\dfrac{dX}{du}$, $\dfrac{d^2\varphi x}{dt\,du}$ aus
(2) und (3) einsetzt,

\Needspace{6\baselineskip}\SourceLeaf{86}

\[
= X^3\frac{d^2\varphi x}{dt\,du} + 3X^2\frac{dX}{dt}\frac{d\varphi x}{dt}
= \frac{dX^3 \frac{d\varphi x}{dt}}{dt},
\]

\noindent
so folgt

\begin{equation}\tag{5}
\frac{d^3\varphi x}{du^3} = \frac{d^2X^3 \frac{d\varphi x}{dt}}{dt^2}.
\end{equation}

\noindent\hspace*{\parindent}Ebenso findet man

\[
\frac{d^4\varphi x}{du^4} = \frac{d^3X^4 \frac{d\varphi x}{dt}}{dt^3} \quad \text{u.\,s.\,f.}
\]

\Needspace{9\baselineskip}\noindent\hspace*{\parindent}\textls{Allgemein aber} ergibt die Ableitung von $X^n\dfrac{d\varphi x}{dt}$ nach $u$ durch die
Substitutionen (3) und (4)

\begin{equation}\tag{6}
\frac{dX^n \frac{d\varphi x}{dt}}{du} = \frac{dX^{n+1} \frac{d\varphi x}{dt}}{dt}.
\end{equation}

\noindent
Gilt das Gesetz also bis zum Glied $n^{\text{te}}$, das heißt,

\[
\frac{d^n\varphi x}{du^n} = \frac{d^{n-1}X^n \frac{d\varphi x}{dt}}{dt^{n-1}},
\]

\noindent
so ergibt sich durch Differenzieren nach $u$

\[
\frac{d^{n+1}\varphi x}{du^{n+1}} = \frac{d\,d^{n-1}X^n\frac{d\varphi x}{dt}}{du . dt^{n-1}}
= \frac{d^{n-1}dX^n\frac{d\varphi x}{dt}}{dt^{n-1}du},
\]

\noindent
[also] nach (6)

\begin{equation}\tag{7}
\frac{d^{n+1}\varphi x}{du^{n+1}} = \frac{d^nX^{n+1} \frac{d\varphi x}{dt}}{dt^n},
\end{equation}

\noindent
d.\,h.\ [die Regel gilt] auch für das nächste Glied.

\noindent\hspace*{\parindent}Aus den Gleichungen (1), (4), (5) folgen also die obigen Umformungen für die ersten drei
Glieder, und aus (6) folgt ihre Gültigkeit für alle weiteren.

\medskip

\Needspace{10\baselineskip}\begin{center}
\textbf{BEMERKUNG ZUM AUFSATZ »NEUER BEWEIS DES LAGRANGESCHEN LEHRSATZES«.}
\end{center}

\noindent\hspace*{\parindent}Laut einer Notiz in dem auf S. 20 erwähnten Tagebuch hat \textsc{Gauss} am 27. Dezember 1796 einen
Beweis des Lehrsatzes von \textsc{Lagrange} gefunden. Der oben abgedruckte Aufsatz ist
zwar ohne Datumsangabe auf einem einzelnen Zettel aufgezeichnet. Es besteht
jedoch kein Zweifel, dass es sich hier um die Herleitung handelt, die \textsc{Gauss} Ende 1796 fand.
Die Veröffentlichung wurde damals nur durch verschiedene Zufälle verhindert
(vgl.\ \textsc{Sartorius von Waltershausen}, Gauss zum Gedächtniss, S. 22).

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

\clearpage
\pdfbookmark[1]{Herleitung von Lagranges Satz}{de01-div-87-0}\SourceLeaf{87}%

\begin{center}
\large LAGRANGES LEHRSATZ,\\ AUF MÖGLICHST KLARE WEISE HERGELEITET.
\end{center}

\Needspace{8\baselineskip}
\begin{center}\textls[90]{I. Spezieller Fall.}\end{center}

\noindent Grundgleichung: \quad $x = t + u x^{\lambda},$

\noindent Gesucht: \quad $x^n = t^n + T_1 u + T_2 uu + T_3 u^3 + \text{u.\,s.\,w.}$

\noindent Hier sind $T_1$, $T_2$, $T_3$ usw. Funktionen von $t$, die in $\Theta_1$, $\Theta_2$, $\Theta_3$ usw. übergehen mögen, wenn man anstelle von $n$ überall dort, wo es in ihnen vorkommt, $n+\lambda$ schreibt. Es gilt also offenbar:

\[ x^{n+\lambda} = t^{n+\lambda} + \Theta_1 u + \Theta_2 uu + \Theta_3 u^3 + \text{u.\,s.\,w.} \]

Allgemein gilt für eine beliebige Funktion $Fx$ von $x$

\[ \frac{dFx}{du} = x^{\lambda} \mathord{.} \frac{dFx}{dt}, \]

\noindent also

\[ \frac{dx^n}{du} = \frac{x^{\lambda} dx^n}{dt} = \frac{n}{n+\lambda} \frac{dx^{n+\lambda}}{dt} \]

\noindent und folglich:

\[\begin{aligned}
T_1 + 2 T_2 u + 3 T_3 uu + \text{u.\,s.\,w.}
&= \frac{n}{n+\lambda}\Bigl\{(n+\lambda)t^{n+\lambda-1}+\frac{d\Theta_1}{dt}u\\
&\quad+\frac{d\Theta_2}{dt}uu+\frac{d\Theta_3}{dt}u^3+\text{u.\,s.\,w.}\Bigr\}.
\end{aligned}\]

\noindent Es gilt also $T_1 = n t^{n+\lambda-1}$, und daraus ergibt sich, wenn man $n+\lambda$ anstelle von $n$ schreibt,

\[ \Theta_1 = (n+\lambda)\, t^{n+2\lambda-1}; \]

\SourceLeaf{88}%

\noindent sodann

\[ T_2 = \frac{1}{2}\mathord{.}\frac{n}{n+\lambda}\frac{d\Theta_1}{dt} = \frac{n(n+2\lambda-1)}{2}\, t^{n+2\lambda-2} \]

\noindent und daraus auf ähnliche Weise

\[ \Theta_2 = \frac{(n+\lambda)(n+3\lambda-1)}{2}\, t^{n+3\lambda-2}, \]
\[ T_3 = \frac{1}{3}\frac{n}{n+\lambda}\frac{d\Theta_2}{dt} = \frac{n(n+3\lambda-1)(n+3\lambda-2)}{2.3}\, t^{n+3\lambda-3}, \]
\[ \Theta_3 = \frac{(n+\lambda)(n+4\lambda-1)(n+4\lambda-2)}{2.3}\, t^{n+4\lambda-3}, \]
\[ T_4 = \frac{1}{4}\frac{n}{n+\lambda}\frac{d\Theta_3}{dt} = \frac{n(n+4\lambda-1)(n+4\lambda-2)(n+4\lambda-3)}{2.3.4}\, t^{n+4\lambda-4}, \]

\noindent wobei das Bildungsgesetz klar ist.

\Needspace{8\baselineskip}
\begin{center}\textls[90]{II. Allgemein.}\end{center}

\noindent Grundgleichung: \quad $x = t + u\,\psi x,$

\noindent Gesucht: \quad $fx = ft + T_1 u + T_2 uu + T_3 u^3 + \text{u.\,s.\,w.};$

\noindent $\psi x$ und $fx$ sind gegebene Funktionen von $x$, während $T_1$, $T_2$, $T_3$ usw. noch zu bestimmende Funktionen von $t$ sind. Ihre Bestimmung hängt von der Beschaffenheit der Funktionen $\psi x, fx$ ab. Die Ableitung $\dfrac{dfx}{dx}$ soll mit $Fx$ bezeichnet werden.

Sei nun $\varphi x$ eine andere Funktion von $x$ und $\Phi x = \dfrac{d\varphi x}{dx}$ ihre Ableitung. Somit kann man auch schreiben:

\[ \varphi x = \varphi t + \Theta_1 u + \Theta_2 uu + \Theta_3 u^3 + \text{u.\,s.\,w.}, \]

\noindent wobei $\Theta_1, \Theta_2, \Theta_3$ usw. ebenfalls Funktionen von $t$ sind, die von der Natur der Funktionen $\psi, \varphi$ ebenso abhängen wie $T_1, T_2, T_3$ usw. von $\psi, f$. Sollte sich zeigen, dass in der letzteren Abhängigkeit die Funktion $f$ selbst nicht vorkommt, sondern nur $F$, so gehen, da $\psi$ in beiden dieselbe Rolle spielt, $T_1, T_2, T_3$ usw. in $\Theta_1, \Theta_2, \Theta_3$ usw. über, wenn man im Ausdruck für die erstere Funktion überall dort, wo $Ft$ vorkommt, dafür $\Phi t$ einsetzt.

\SourceLeaf{89}%

Nehmen wir nun an, die Funktionen $fx$ und $\varphi x$ hängen so miteinander zusammen, dass

\[ \Phi x = \psi x \mathord{.} Fx \]

\noindent oder, was dasselbe ist, dass

\[ \varphi x = \int \psi x \mathord{.} \frac{dfx}{dx}\,dx, \]

\noindent und berücksichtigen wir, dass

\[ \frac{dfx}{du} = \psi x\,\frac{dfx}{dt}, \]

\noindent so ergibt sich

\[ \frac{dfx}{du} = \frac{d\varphi x}{dt}. \]

\noindent Mithin [folgt], da

\[ \frac{d\varphi t}{dt} = \Phi t = \psi t \mathord{.} Ft, \]

\[\begin{aligned}
T_1 + 2 T_2 u + 3 T_3 uu + \text{u.\,s.\,w.}
&= \psi t\mathord{.}Ft+\frac{d\Theta_1}{dt}u\\
&\quad+\frac{d\Theta_2}{dt}uu+\frac{d\Theta_3}{dt}u^3+\text{u.\,s.\,w.}
\end{aligned}\]

\noindent Demnach erhalten wir zunächst

\[ T_1 = \psi t \mathord{.} Ft. \]

\noindent Da nach der obigen Bemerkung $T_1$ in $\Theta_1$ übergehen muss, wenn man im Ausdruck für die erstere Funktion an die Stelle von $Ft$ nun $\Phi t$ setzt, d.\,h. $\psi t \mathord{.} Ft$, ergibt sich

\[ \Theta_1 = (\psi t)^2 \mathord{.} Ft. \]

\noindent Daraus ergibt sich weiter

\[ T_2 = \frac{1}{2}\,\frac{d(\psi t)^2 Ft}{dt}, \]

\noindent und dann wieder nach der obigen Bemerkung

\[ \Theta_2 = \frac{1}{2}\,\frac{d(\psi t)^3 Ft}{dt}. \]

\noindent Sodann

\[ T_3 = \frac{1}{2.3}\,\frac{dd(\psi t)^3 Ft}{dt^2}, \]
\[ \Theta_3 = \frac{1}{2.3}\,\frac{dd(\psi t)^4 Ft}{dt^2}, \]
\[ T_4 = \frac{1}{2.3.4}\,\frac{d^3(\psi t)^4 Ft}{dt^3}, \]

\begin{center}usw.\end{center}

\SourceLeaf{90}%

Als Endergebnis erhalten wir also

\[\begin{aligned}
fx={}&ft+\psi t\mathord{.}\frac{dft}{dt}\mathord{.}u
+\frac{1}{2}\frac{d(\psi t)^2\mathord{.}\frac{dft}{dt}}{dt}\mathord{.}uu\\
&+\frac{1}{2.3}\frac{dd(\psi t)^3\mathord{.}\frac{dft}{dt}}{dt^2}\mathord{.}u^3
+\frac{1}{2.3.4}\frac{d^3(\psi t)^4\frac{dft}{dt}}{dt^3}u^4+\text{u.\,s.\,w.},
\end{aligned}\]

\noindent Das ist der Lehrsatz von \textsc{Lagrange} in seiner ganzen Allgemeinheit.

1847 Mai 13.

\clearpage
\pdfbookmark[1]{Entwicklung in eine Kosinusreihe}{de01-div-91-0}\SourceLeaf{91}%

\begin{center}
\large ENTWICKLUNG VON $\dfrac{1}{(h-\cos\varphi)^{\frac{3}{2}}}$ IN DIE REIHE
\end{center}

\[
A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+2A^{(3)}\cos3\varphi+\text{etc.}
\]

Wir setzen

\[
h=\tfrac{1}{2}\Bigl(t+\frac{1}{t}\Bigr)\quad\text{oder}\quad t=h-\BareRoot{(hh-1)},
\]

\[
a=\frac{(1-tt)^2}{(2t)^{\frac{5}{2}}}=\frac{b}{\BareRoot{(1-tt)}},\qquad
b=\Bigl(\frac{1-tt}{2t}\Bigr)^{\frac{3}{2}},\qquad
c=\tfrac{1}{4}t,
\]

\[
a^{\prime}=\tfrac{1}{2}(a+b),\qquad b^{\prime}=\sqrt{ab},\qquad c^{\prime}=\Bigl(\frac{ac}{a^{\prime}}\Bigr)^{2},
\]

\[
a^{\prime\prime}=\tfrac{1}{2}(a^{\prime}+b^{\prime}),\qquad b^{\prime\prime}=\sqrt{a^{\prime}b^{\prime}},\qquad c^{\prime\prime}=\Bigl(\frac{a^{\prime}c^{\prime}}{a^{\prime\prime}}\Bigr)^{2},
\]

\[
a^{\prime\prime\prime}=\tfrac{1}{2}(a^{\prime\prime}+b^{\prime\prime}),\qquad b^{\prime\prime\prime}=\sqrt{a^{\prime\prime}b^{\prime\prime}},\qquad c^{\prime\prime\prime}=\Bigl(\frac{a^{\prime\prime}c^{\prime\prime}}{a^{\prime\prime\prime}}\Bigr)^{2}\quad\text{etc.}
\]

Man setze ferner

\[
u=2c\Bigl(1+2c^{\prime}\Bigl(1+2c^{\prime\prime}\Bigl(1+2c^{\prime\prime\prime}(1+\cdots\Bigr\},
\]

\noindent und $a^{(\infty)}$ sei der gemeinsame Grenzwert von $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ usw.\ und
$b,b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ usw. Dann gilt

\[
A^{(0)}=\frac{h-u}{a^{(\infty)}},\qquad A^{(1)}=\frac{1-hu}{a^{(\infty)}}.
\]

Wir setzen ferner

\[
\frac{A^{(1)}}{A^{(0)}}=B^{(0)},\qquad
\frac{A^{(2)}}{A^{(1)}}=B^{(1)},\qquad
\frac{A^{(3)}}{A^{(2)}}=B^{(2)}\quad\text{etc.;}
\]

\Needspace{10\baselineskip}
\SourceLeaf{92}%
\noindent Daraus folgen die Gleichungen
\[
\begin{aligned}
B^{(0)}&=\frac{\frac{3}{2}}{2h-\frac{1}{2}B^{(1)}},\qquad
B^{(1)}=\frac{\frac{5}{4}}{2h-\frac{3}{4}B^{(2)}},\\[6pt]
B^{(2)}&=\frac{\frac{7}{6}}{2h-\frac{5}{6}B^{(3)}},\qquad
B^{(3)}=\frac{\frac{9}{8}}{2h-\frac{7}{8}B^{(4)}}\quad\text{und\,so\,weiter}
\end{aligned}
\]

\Needspace{27\baselineskip}
Mit diesen Formeln lassen sich die Größen $B^{(0)}$, $B^{(1)}$,
$B^{(2)}$, $B^{(3)}$ und\,so\,weiter\ in umgekehrter Reihenfolge aus einer weiter vom
Anfang entfernten Größe ableiten, etwa aus der letzten, die man benötigt. Zu ihrer Bestimmung
dient die Formel

\[
B^{(k)}=\frac{2k+3}{2k+2}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{3}{(2k+2)(2k+4)}\,tt}{1-\cfrac{\dfrac{(2k+1)(2k+5)}{(2k+4)(2k+6)}\,tt}{1-\cfrac{\dfrac{1.5}{(2k+6)(2k+8)}\,tt}{1-\cfrac{\dfrac{(2k+3)(2k+7)}{(2k+8)(2k+10)}\,tt}{1-\cfrac{\dfrac{3.7}{(2k+10)(2k+12)}\,tt}{1-\text{etc.}}}}}}},
\]

\Needspace{27\baselineskip}
\noindent also zum\,Beispiel
\[
B^{(9)}=\tfrac{21}{20}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{3}{440}\,tt}{1-\cfrac{\dfrac{437}{528}\,tt}{1-\cfrac{\dfrac{5}{624}\,tt}{1-\cfrac{\dfrac{75}{104}\,tt}{1-\cfrac{\dfrac{1}{40}\,tt}{1-\cfrac{\dfrac{207}{320}\,tt}{1-\cfrac{\dfrac{45}{1088}\,tt}{1-\text{etc.}}}}}}}}}
\]
\[
B^{(11)}=\tfrac{25}{24}t\mathord{.}\cfrac{1}{1+\cfrac{\dfrac{1}{208}\,tt}{1-\cfrac{\dfrac{621}{728}\,tt}{1-\cfrac{\dfrac{1}{168}\,tt}{1-\cfrac{\dfrac{145}{192}\,tt}{1-\cfrac{\dfrac{21}{1088}\,tt}{1-\cfrac{\dfrac{93}{136}\,tt}{1-\cfrac{\dfrac{5}{152}\,tt}{1-\text{etc.}}}}}}}}}.
\]

\Needspace{12\baselineskip}
\SourceLeaf{93}%

\begin{center}
BEMERKUNGEN ZUR »ENTWICKLUNG VON $(h-\cos\varphi)^{-\frac{3}{2}}$
IN DIE REIHE $A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+\cdots$«.
\end{center}

Diese Entwicklung von $(h-\cos\varphi)^{-\frac{3}{2}}$ stammt vermutlich aus der Zeit um
1813. Ihr besonderes Interesse liegt in ihren vielfältigen Beziehungen zu anderen
Untersuchungen von \textsc{Gauss} begründet.

Für die beiden ersten Koeffizienten $A^{(0)}$, $A^{(1)}$ erhält man
zunächst die folgenden Integraldarstellungen.

\[
A^{(0)}=\int_{0}^{2\pi}\frac{d\varphi}{2\pi(h-\cos\varphi)^{\frac{3}{2}}},\qquad
A^{(1)}=\int_{0}^{2\pi}\frac{\cos\varphi\,d\varphi}{2\pi(h-\cos\varphi)^{\frac{3}{2}}}.
\]

\noindent Setzt man hier $\varphi=2T$ und $h-1=m^{2}$, $h+1=n^{2}$, so ergibt sich

\[
A^{(0)}=\int_{0}^{2\pi}\frac{dT}{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}},
\]

\[
A^{(1)}=\int_{0}^{2\pi}\frac{(\cos^{2}T-\sin^{2}T)\,dT}{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}.
\]

\noindent Die Berechnung von $A^{(0)}$ und $A^{(1)}$ aus $m$ und $n$ durch den
Algorithmus des arithmetisch-geometrischen Mittels hat \textsc{Gauss} in den Artikeln 16 ff.\
seiner Abhandlung »Determinatio attractionis etc.« (Gesammelte Werke III S.\,331 ff.)
durchgeführt. Die dort in Art.\,19 mit $P$ und $Q$ bezeichneten Integrale ergeben

\[
A^{(0)}=P+Q,\qquad A^{(1)}=P-Q.
\]

\Needspace{10\baselineskip}
\noindent Um die damaligen Bezeichnungen mit denen abzugleichen, die hier bei der Berechnung des
arithmetisch-geometrischen Mittels verwendet werden, geht man
von $m^{2}=h-1$, $n^{2}=h+1$ aus und erhält in Abhängigkeit von $t$

\[
m=\frac{1-t}{\sqrt{2t}},\qquad n=\frac{1+t}{\sqrt{2t}}.
\]

\noindent Die Zahlen $a$, $b$, aus denen hier das Mittel $a^{(\infty)}$ gebildet wird, sind
demnach

\[
a=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}m^{\prime},\qquad b=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}n^{\prime},
\]

\noindent und es gilt

\[
a^{(\infty)}=\Bigl(\frac{1-t^{2}}{2t}\Bigr)^{2}\mu,
\]

\noindent wobei $\mu$, wie in\,der\,genannten Abhandlung, das arithmetisch-geometrische Mittel von $m$ und $n$ ist.
Die am Ende von Art.\,17 der genannten Abhandlung angegebene Gleichung für $\nu$
lässt sich anhand der dort unmittelbar vorhergehenden Beziehungen so schreiben.

\[
\nu=2\frac{\lambda^{\prime}}{m^{\prime}}\Bigl(1+2\frac{\lambda^{\prime\prime}}{m^{\prime\prime}}\Bigl(1+2\frac{\lambda^{\prime\prime\prime}}{m^{\prime\prime\prime}}(1+\cdots\Bigr\}.
\]

\Needspace{8\baselineskip}
\SourceLeaf{94}%
\noindent Die Definitionsgleichung für $\lambda^{\prime}$ ergibt nach kurzer Umrechnung\hfill\\
zunächst \mbox{$\bigl(\frac{\lambda^{\prime}}{m^{\prime}}\bigr)^{2}=c^{2}$}. Hier sind

\[
\frac{\lambda^{\prime}}{m^{\prime}}=-c,\quad\text{jedoch weiter}\quad
\frac{\lambda^{\prime\prime}}{m^{\prime\prime}}=c^{\prime},\qquad \frac{\lambda^{\prime\prime\prime}}{m^{\prime\prime\prime}}=c^{\prime\prime},\ \ldots
\]

\noindent zu setzen, um die Formeln der vorliegenden Notiz zu erhalten. Folglich gelten die
Gleichungen.

\[
\nu=-u,\qquad P=\frac{(1+t)^{2}}{4t}\,\frac{1-u}{a^{(\infty)}},\qquad
Q=\frac{(1-t)^{2}}{4t}\,\frac{1+u}{a^{(\infty)}},
\]

\noindent wie aus den Schlussformeln in Art.\,19 in\,der\,genannten Abhandlung\ hervorgeht. Durch Addition und
Subtraktion dieser letzten beiden Formeln erhält man

\[
A^{(0)}=\frac{h-u}{a^{(\infty)}},\qquad A^{(1)}=\frac{1-hu}{a^{(\infty)}}.
\]

Zweitens fällt die hier gelöste Aufgabe,
$(h-\cos\varphi)^{-\frac{3}{2}}$ zu entwickeln, unter das allgemeine Problem, das in der Dissertatiuncula (S.\,35 ff.)
behandelt wird. Unter Nr.\,7 werden dort die dreigliedrigen Beziehungen von \textsc{Euler}
aufgestellt, mit denen man aus den beiden ersten Koeffizienten
$A^{(0)}$, $A^{(1)}$ nacheinander alle folgenden $A^{(2)}$,
$A^{(3)}$, $\ldots$\ berechnen kann. Für die Quotienten $B^{(k)}$ der
$A$ ergeben sich aus den Rekursionsformeln von \textsc{Euler} die hier von \textsc{Gauss} aufgestellten
Formeln für den Zusammenhang zwischen $B^{(k)}$ und $B^{(k+1)}$.

\Needspace{20\baselineskip}
Schließlich ist noch erwähnenswert, dass der für $B^{(k)}$ angegebene
Kettenbruch unmittelbar unter die allgemeine Formel [25] in Art.\,12 der »Disquisitiones
generales circa seriem infinitam etc.« (Gesammelte Werke III S.\,134) fällt, in der
der Quotient zweier hypergeometrischer Funktionen in einen Kettenbruch entwickelt wird.
In der dort erläuterten Notation würde die Formel für $B^{(k)}$
so lauten.

\[
B^{(k)}=\frac{k+\frac{3}{2}}{k+1}\,t\mathord{.} G\bigl(-\tfrac{1}{2},k-\tfrac{1}{2},k+1;t^{2}\bigr)
\]

\noindent oder auch:

\[
B^{(k)}=\frac{k+\frac{3}{2}}{k+1}\,t\mathord{.}
\frac{F\bigl(-\tfrac{1}{2},k+\tfrac{1}{2},k+2;t^{2}\bigr)}{F\bigl(-\tfrac{1}{2},k-\tfrac{1}{2},k+1;t^{2}\bigr)}.
\]

\begin{flushright}
\textsc{Fricke.}
\end{flushright}

\clearpage
\pdfbookmark[1]{Ein schönes Theorem der Wahrscheinlichkeitsrechnung}{de01-div-95-0}\SourceLeaf{95}%

\begin{center}
\large SCH\"ONES THEOREM DER WAHRSCHEINLICHKEITSRECHNUNG.
\end{center}

\noindent\hspace*{\parindent}Wenn [man setzt]:
\[
\int e^{itu}\varphi t\,dt = \psi u \mathord{.} \sqrt{2\pi},
\]
\noindent wobei das Integral von $t=-\infty$ bis $t=+\infty$ genommen wird, so gilt
\[
\int e^{-itu}\psi u\,du = \varphi t \mathord{.} \sqrt{2\pi},
\]
\noindent wobei das Integral ebenso genommen wird.

Die Begründung dieses Satzes ist in der folgenden Formel enthalten.
\[
\Sigma\,\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \frac{\omega}{2\pi}\Sigma\, e^{-ikt\omega}\int \varphi\theta\mathord{.} d\theta\mathord{.} e^{ik\theta\omega},
\]
\noindent Dabei setzt das Integralzeichen voraus, dass von $\theta=-\infty$ bis $\theta=+\infty$ integriert wird, und das $\Sigma$-Zeichen bezieht sich auf alle positiven und negativen ganzzahligen Werte von $k$. Man braucht darin nur $\omega$ unbegrenzt abnehmen zu lassen.

\Needspace{14\baselineskip}
\begin{center}
BEMERKUNGEN ZUM THEOREM DER WAHRSCHEINLICHKEITSRECHNUNG.
\end{center}

\noindent\hspace*{\parindent}Das vorliegende Theorem hat \textsc{Gauss} in den Einbanddeckel eines Buches mit dem Titel »Opuscula mathematica, 1799---1813« eingetragen. Eine genaue Angabe dazu, wann der Satz gefunden wurde, ist nicht überliefert.

Durch eine einfache Umrechnung kann man dem Theorem auch die folgende völlig gleichwertige Form geben.
\[
2\pi\varphi(t) = \int^{+\infty}_{-\infty}\!\left(du\int^{+\infty}_{-\infty}\!\cos u(t-x)\mathord{.}\varphi(x)\,dx\right).
\]

\SourceLeaf{96}%

\noindent Es handelt sich also um eines aus der Reihe jener Theoreme, die \textsc{Fourier} seit 1807 fand und 1822 in der »Théorie analytique de la chaleur« ausführlich veröffentlichte. Die von \textsc{Gauss} zum Beweis des Theorems angegebene Summenformel liefert für $\operatorname{lim.}\,\omega=0$ unmittelbar die Integralformel von \textsc{Fourier}. Dabei muss die Gleichung $\mathop{\mathrm{lim.}}\limits_{x=\pm\infty}\varphi(x)=0$ gelten. Diese Bedingung ist für die von \textsc{Gauss} in der Wahrscheinlichkeitsrechnung verwendete Funktion $\varphi(x)$ tatsächlich erfüllt (vgl. »Theoria combinationis observationum etc.« Art. 4, Gesammelte Werke IV S. 5).

\Needspace{17\baselineskip}
Was die Summenformel von \textsc{Gauss} selbst betrifft, so lässt sie sich zunächst durch Aufteilen des Integrals auf der rechten Seite in die folgende Form bringen.
\[
\sum^{+\infty}_{k=-\infty}\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \frac{\omega}{2\pi}\sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\sum^{+\infty}_{k=-\infty}\int^{\frac{2(k+1)\pi}{\omega}}_{\frac{2k\pi}{\omega}}\varphi(\theta)\mathord{.} e^{il\theta\omega}\,d\theta\right).
\]
\Needspace{15\baselineskip}
\noindent Führt man hier eine neue Integrationsvariable $x$ durch $\theta\omega = x+2k\pi$ ein und vertauscht auf der rechten Seite die Reihenfolge der Summationen, so erhält man die folgende neue Form der Summenformel.
\[
\sum^{\infty}_{k=-\infty}\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \sum^{+\infty}_{k=-\infty}\sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\frac{1}{2\pi}\int^{2\pi}_{0}\varphi\!\left(\frac{x+2k\pi}{\omega}\right)e^{ilx}\,dx\right).
\]
\Needspace{12\baselineskip}
\noindent Die Richtigkeit dieser Formel folgt unmittelbar aus der Reihe von \textsc{Fourier}.
\[
\varphi\!\left(t+\frac{2\pi k}{\omega}\right) = \sum^{+\infty}_{l=-\infty}\left(e^{-ilt\omega}\mathord{.}\frac{1}{2\pi}\int^{2\pi}_{0}\varphi\!\left(\frac{x+2k\pi}{\omega}\right)e^{ilx}\,dx\right).
\]

\begin{flushright}
\textsc{Fricke}.
\end{flushright}

\clearpage
\pdfbookmark[1]{Über das Wesen und die Definition der Funktionen}{de01-div-97-0}\SourceLeaf{97}%

\begin{center}
\large [\"UBER DAS WESEN UND DIE DEFINITION DER FUNKTIONEN.]
\end{center}

\begin{center}
\textsc{Gauss} an \textsc{Bessel}, 18. Dezember 1811.
\end{center}

\noindent\hspace*{\parindent}$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ Zunächst würde ich jemanden, der eine neue Funktion in die Analysis einführen will, um eine Erklärung bitten. Soll sie ausschließlich auf reelle Größen (reelle Werte des Funktionsarguments) angewandt werden, sodass er die imaginären Werte des Arguments gleichsam als bloßes Überbein ansieht --- oder stimmt er meinem Grundsatz zu, dass im Reich der Größen die imaginären $a+b\sqrt{-1}=a+bi$ die gleichen Rechte wie die reellen haben müssen? Um praktischen Nutzen geht es hier nicht. Die Analysis ist für mich eine eigenständige Wissenschaft, die durch die Zurücksetzung jener fingierten Größen außerordentlich an Schönheit und Vollständigkeit verlieren und sich ständig gezwungen sehen würde, sonst allgemein gültige Wahrheiten mit höchst lästigen Einschränkungen zu versehen. $\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ Was soll man sich nun unter $\int \varphi x\mathord{.} dx$ für $x=a+bi$ vorstellen? Will man von klaren Begriffen ausgehen, so muss man offenbar annehmen, dass $x$ durch unendlich kleine Zuwächse (jeder von der Form $a+\beta i$) von dem Wert, für den das Integral 0 sein soll, bis zu $x=a+bi$ übergeht und man dann alle $\varphi x\mathord{.} dx$ \textls{summiert}. Damit ist der Sinn vollständig festgelegt. Der Übergang kann jedoch auf unendlich viele Arten geschehen. So wie man sich das \textls{ganze Reich aller reellen Größen} durch eine unendliche Gerade vorstellen kann, so kann man sich das \textls{ganze Reich aller} Größen, reeller und

\SourceLeaf{98}%
imaginärer, durch eine unendliche Ebene veranschaulichen, in der jeder durch die Abszisse $=a$ und die Ordinate $=b$ bestimmte Punkt gleichsam die Größe $a+bi$ darstellt. Der stetige Übergang von einem Wert von $x$ zu einem anderen Wert $a+bi$ geschieht demnach entlang einer Linie und ist somit auf unendlich viele Arten möglich. Ich behaupte nun, dass das Integral $\int \varphi x\mathord{.} dx$ auf zwei verschiedenen Wegen immer denselben Wert erhält, wenn in dem von den beiden Weglinien eingeschlossenen Flächenbereich nirgends $\varphi x = \infty$ gilt. Das ist ein sehr schöner Lehrsatz\HistoricalNote{\textsuperscript{*})}{*)}{Genau genommen wird hierbei noch vorausgesetzt, dass $\varphi x$ selbst eine einwertige Funktion von $x$ ist oder dass man zumindest im gesamten Flächenbereich ein einziges System ihrer Werte ohne Unterbrechung der Stetigkeit zugrunde legt.}, dessen nicht besonders schwierigen Beweis ich bei passender Gelegenheit geben werde. Er hängt mit anderen schönen Wahrheiten über Reihenentwicklungen zusammen. Der Übergang zu jedem Punkt ist stets möglich, ohne je eine Stelle zu berühren, an der $\varphi x=\infty$ gilt. Ich verlange daher, dass man solche Punkte umgeht, an denen der ursprüngliche Grundbegriff von $\int \varphi x\mathord{.} dx$ offensichtlich seine Klarheit verliert und leicht zu Widersprüchen führt. Daraus wird zugleich klar, wie eine durch $\int \varphi x\mathord{.} dx$ erzeugte Funktion für denselben Wert von $x$ mehrere Werte haben kann. Beim Übergang dorthin kann man nämlich einen Punkt, an dem $\varphi x=\infty$ gilt, entweder gar nicht, einmal oder mehrmals umlaufen. Definiert man zum\,Beispiel $\log x$ durch $\int \frac{1}{x}\,dx$, beginnend bei $x=1$, so gelangt man zu $\log x$, ohne den Punkt $x=0$ einzuschließen oder indem man ihn einmal oder mehrmals umläuft. Jedes Mal kommt dann die Konstante $+2\pi i$ oder $-2\pi i$ hinzu. Damit sind die verschiedenen Logarithmen einer jeden Zahl ganz klar. Kann $\varphi x$ für keinen endlichen Wert von $x$ unendlich werden, so ist das Integral stets eine einwertige Funktion. Dies ist zum\,Beispiel für $\varphi x = \dfrac{e^x-1}{x}$ der Fall, sodass $\int \dfrac{e^x-1}{x}\,dx$ gewiss eine einwertige Funktion von $x$ ist. Ihr Wert wird durch die \textls{immer} konvergierende Reihe dargestellt, die also stets einen und nur \textls{einen} Sinn hat,
\[
x+\tfrac{1}{4}xx+\tfrac{1}{18}x^3+\tfrac{1}{96}x^4+\text{etc.}
\]
\noindent Ich wünschte, Herr \textsc{Soldner} hätte, da er eine neue Funktion%

\SourceLeaf{99}%
einführen wollte, lieber diese als seine Funktion li~$x = \int \frac{dx}{\log x}$ gewählt. Eine
einwertige Funktion ist stets als unvergleichlich klassischer und einfacher anzusehen als
eine mehrwertige, zumal $\log x$ selbst schon eine mehrwertige Funktion ist. $\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$

$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$ Im Übrigen glaube ich, dass die Ausdehnung der Untersuchungen auf imaginäre
Argumente zu höchst interessanten Ergebnissen führen wird. Aus den
oben genannten Gründen würde ich allerdings lieber die Funktion $\int \frac{e^x-1}{x}\,dx$ als
$\int \frac{dx}{\log x}$ wählen, weil ich vermute, dass erstere elegantere Ergebnisse liefern
wird. So möchte ich zum Beispiel sehr gern wissen, ob diese Funktion oder, was dasselbe ist,
die Reihe

\[
x + \tfrac14 xx + \tfrac{1}{18}x^3 + \text{etc.}
\]

\noindent für gewisse endliche Werte von $x$ der Form $a+bi$ wohl $0$ werden kann. Mit
Gewissheit kann ich es noch nicht behaupten, obwohl es mir sehr wahrscheinlich ist. Gibt es
solche Werte (dann gewiss unendlich viele), so sind dies sehr bemerkenswerte Größen,
und die ganze Reihe lässt sich in unendlich viele Faktoren der Form $(1+2ax+\beta xx)$ zerlegen.
---

$\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}$

\Needspace{14\baselineskip}
\begin{center}
BEMERKUNG.
\end{center}

\noindent\hspace*{\parindent}Diese grundsätzliche Erörterung der Theorie der Funktionen einer komplexen Variablen
stammt, wie aus dem Text hervorgeht, aus einem Brief an \textsc{Bessel} vom 18.\ Dezember 1811,
der bereits im »Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}«
(Leipzig, 1880) veröffentlicht wurde. Wahrscheinlich war die von
\textsc{Gauss} hier entwickelte Auffassung ihm schon lange vor der Abfassung dieses
Briefes vertraut. Eben aufgrund dieser Auffassung dürfte \textsc{Gauss} zum\,Beispiel\ die
vermutlich einer weit früheren Zeit angehörenden Untersuchungen in der zweiten Hälfte
von Art.\ 12 aus dem »Arithmetisch-geometrischen Mittel« (Gesammelte\ Werke III S.\ 378) angestellt
haben. \hfill \textsc{Fricke}.

\clearpage
\pdfbookmark[1]{Untersuchungen über die aus einem Integral entstehenden transzendenten Funktionen}{de01-div-100-0}\SourceLeaf{100}%

\begin{center}
\large UNTERSUCHUNGEN\\
ÜBER DIE TRANSZENDENTEN FUNKTIONEN, DIE AUS DEM\\
INTEGRAL $\displaystyle\int \frac{dx}{\BareRoot{(1+x^3)}}$ IHREN URSPRUNG HABEN.
\end{center}

\noindent\hspace*{\parindent}Man bezeichne den Wert des Integrals $\int \frac{dx}{\BareRoot{(1+x^3)}}$ von $x=-1$ bis zu
$x=z$ allgemein durch $\Pi z$; umgekehrt, wenn $\Pi z=y$, setze man $z=\boldsymbol{P}y$.
Dann ist $\boldsymbol{P}$ eine eindeutige und zwar periodische Funktion von $y$, welche
durch folgendes Schema veranschaulicht werden kann:

\begin{center}
\GaussFigure{g01-002}{
}
\end{center}

\noindent $y$ sind die Abszissen, $\boldsymbol{P}y$ die Ordinaten.

Den Wert von $\Pi z$, $z=0$ gesetzt, bezeichnen wir durch $\psi$ (näherungsweise
$=1{,}402186$). Dann ist $6\psi$ allgemein die Größe der Periode, d.\,i.
$\boldsymbol{P}\varphi=\boldsymbol{P}(\varphi+6k\psi)$, wenn $k$ irgendeine ganze Zahl
bedeutet.

\clearpage
\SourceLeaf{101}%

\[
\boldsymbol{P}(0)=-1,\qquad \boldsymbol{P}\varphi=\boldsymbol{P}(-\varphi),\qquad
\boldsymbol{P}\psi=0,\qquad \boldsymbol{P}(2\varphi)=2,\qquad \boldsymbol{P}(3\psi)=\infty,
\]
\[
\boldsymbol{P}(\varphi+3\psi)=\frac{2-\boldsymbol{P}(\varphi)}{1+\boldsymbol{P}(\varphi)},
\qquad \boldsymbol{P}(1\tfrac12\psi)=\sqrt{3}-1.
\]

\noindent Wenn
\[
\boldsymbol{P}\varphi=s,\qquad \boldsymbol{P}(\varphi+2\psi)=c,
\]
\noindent so ist
\[
s\,s\,c\,c=4s+4c,\qquad c=\frac{2(1+\sqrt{1+s^3})}{s\,s},
\]
\[
\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})=
\frac{2+s s^{\prime}(s+s^{\prime})-\tfrac12(c s s-2)(c^{\prime} s^{\prime} s^{\prime}-2)}{(s-s^{\prime})^2},
\]
\[
\boldsymbol{P}(3\psi+\varphi-\varphi^{\prime})=
\frac{2+s s^{\prime}(s+s^{\prime})+\tfrac12(c s s-2)(c^{\prime} s^{\prime} s^{\prime}-2)}{(s-s^{\prime})^2}.
\]

\Needspace{10\baselineskip}
Die vorigen Sätze gelten für die angezeigte Bedeutung unserer Begriffe. Allein lassen wir
$\Pi z$ den Wert des Integrals $\int \frac{dx}{\BareRoot{(1+x^3)}}$ von $x=-1$ bis $x=z-1$
bedeuten (welches veranschaulicht wird, wenn man die Abszissenlinie um 1 herunterrückt),
so wird:

\[
\boldsymbol{P}(0)=0,\quad \boldsymbol{P}\psi=1,\quad \boldsymbol{P}(2\psi)=3,\quad
\boldsymbol{P}(3\psi)=\infty,\quad \boldsymbol{P}(3\psi-\varphi)=\frac{3}{\boldsymbol{P}(\psi)},
\]
\[
\boldsymbol{P}(2\varphi)=
\frac{12\boldsymbol{P}\varphi\left(\boldsymbol{P}(\varphi)^2-3\boldsymbol{P}\varphi+3\right)}
{\left(\boldsymbol{P}(\varphi)^2-3\right)^2},
\]
\[
\boldsymbol{P}(\varphi+\varphi^{\prime})=
\frac{\begin{gathered}3(s+s^{\prime})s s^{\prime}-18 s s^{\prime}+9(s+s^{\prime})\\{}+6\sqrt{(s^3-3ss+3s)(s^{\prime3}-3s^{\prime}s^{\prime}+3s^{\prime})}\end{gathered}}{(ss^{\prime}-3)^2}.
\]

\Needspace{5\baselineskip}
\[
\Pi(1+z)=\psi+z-\frac14\cdot\frac12 z^4+\frac17\cdot\frac{1.3}{2.4}z^7
-\frac{1}{10}\cdot\frac{1.3.5}{2.4.6}z^{10}+\cdots,
\]
\[
\Pi(1+z)=3\psi-2\sqrt{z}\left(\frac1z-\frac17\cdot\frac12\frac{1}{z^4}
+\frac{1}{13}\cdot\frac{1.3}{2.4}\cdot\frac{1}{z^7}-\cdots\right),
\]
\[
\psi=1{,}4021822
\]
\[
\log\psi=0{,}1468045
\]
\[
\log\mathrm{hyp}\,\psi=0{,}3380399.
\]

\Needspace{14\baselineskip}
\SourceLeaf{102}%
\begin{center}
BEMERKUNGEN ZU DEN UNTERSUCHUNGEN ÜBER DIE AUS DEM INTEGRAL
$\displaystyle\int\frac{dx}{\BareRoot{(1+x^3)}}$ ENTSPRINGENDEN FUNKTIONEN.
\end{center}

\noindent\hspace*{\parindent}Zufolge einer Tagebuchnotiz hat \textsc{Gauss} die Inversion des hier behandelten
Integrals in die am Schluss gewonnene Potenzreihe bereits am 9.\ September 1796 durchgeführt.

Der entwickelte Ansatz steht zur \textsc{Weierstrass}’schen Theorie in entsprechender
Beziehung, wie die Untersuchung des lemniskatischen Integrals zur \textsc{Jacobi}schen
Theorie. Liefert letzteres Integral den sogenannten »harmonischen« Fall des elliptischen
Gebildes, so hat man es hier mit dem »aequianharmonischen« Fall zu tun.

Die \textsc{Gauss}’schen Angaben gehen sämtlich leicht aus dem Additionstheorem
für $\boldsymbol{P}(\varphi)$ hervor, d.\,i. aus der oben für
$\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})$ gegebenen Formel, welche, etwas anders geschrieben, so lautet:
\[
\boldsymbol{P}(3\psi+\varphi+\varphi^{\prime})=
\frac{\begin{gathered}\boldsymbol{P}(\varphi)\boldsymbol{P}(\varphi^{\prime})
(\boldsymbol{P}(\varphi)+\boldsymbol{P}(\varphi^{\prime}))\\{}
+2-2\sqrt{1+\boldsymbol{P}(\varphi)^3}\sqrt{1+\boldsymbol{P}(\varphi^{\prime})^3}\end{gathered}}
{(\boldsymbol{P}(\varphi)-\boldsymbol{P}(\varphi^{\prime}))^2},
\]
\noindent und welche \textsc{Gauss} zweifellos auf dem auch beim Lemniskatenintegral befolgten
Wege, d.\,i. vermöge des ursprünglichen \textsc{Euler}schen Gedankenganges gewonnen hat.
Übrigens kommt diese Formel unmittelbar auf das Additionstheorem der
\textsc{Weierstrass}’schen Funktion $\wp(u)$ für $g_2=0$, $g_3=-4$ zurück.

\Needspace{12\baselineskip}
Aus dem Additionstheorem ergeben sich leicht die Formeln:
\[
\boldsymbol{P}(2\varphi+3\psi)=\frac{\boldsymbol{P}(\varphi)(\boldsymbol{P}(\varphi)^3-8)}
{4(\boldsymbol{P}(\varphi)^3+1)},
\]
\[
\boldsymbol{P}(3\varphi)=\frac{\boldsymbol{P}(\varphi)^9-96\boldsymbol{P}(\varphi)^6+48\boldsymbol{P}(\varphi)^3+64}
{9\boldsymbol{P}(\varphi)^2(\boldsymbol{P}(\varphi)^3+4)^2}.
\]
\noindent Mit Hilfe dieser Gleichungen entwickelt man von $\boldsymbol{P}(0)=-1$,
$\boldsymbol{P}(\psi)=0$ aus ohne Mühe die weiteren \textsc{Gauss}’schen Angaben.\hfill\textsc{Fricke.}

\clearpage
\pdfbookmark[1]{Umkehrung des elliptischen Integrals erster Gattung}{de01-div-103-0}\SourceLeaf{103}%

\begin{center}
\large [INVERSION DES ELLIPTISCHEN INTEGRALS ERSTER GATTUNG.]
\end{center}

\bigskip

\noindent\hspace*{\parindent}Über die transzendente Funktion $\displaystyle\int\frac{dx}{\BareRoot{(1-xx)(1-\mu xx)}}=\varphi$, wobei wir \mbox{$x=f\varphi$} setzen.

Setzen wir $\log x = y$, so haben wir

\[ \frac{x\,dy}{d\varphi} = \BareRoot{(1-xx)(1-\mu xx)}, \]

\[ \frac{ddy}{d\varphi^2} = -\frac{dx}{x\,d\varphi}\cdot\frac{dy}{d\varphi} - \frac{x\,dx}{(1-xx)\,d\varphi}\cdot\frac{dy}{d\varphi} - \frac{\mu x\,dx}{(1-\mu xx)\,d\varphi}\cdot\frac{dy}{d\varphi}, \]

\[ \frac{ddy}{d\varphi^2} = -\frac{(1-xx)(1-\mu xx)}{xx} - (1-\mu xx) - \mu(1-xx), \]

\[ \frac{ddy}{d\varphi^2} = -\frac{1}{xx} + \mu xx. \]

\noindent Es sei

\[ \int\frac{d\varphi}{xx} = t, \qquad \int \mu xx\,d\varphi = u, \]

\noindent dann ist

\[ \frac{dy}{d\varphi} = u - t. \]

\noindent Ferner sei

\[ \int u\,d\varphi = v, \qquad \int t\,d\varphi = w, \]

\noindent dann ist

\[ y = v - w. \]

\noindent Wir setzen

\[ e^{-w} = P\varphi, \qquad e^{-v} = Q\varphi, \]

\[ PP^{\prime\prime} = P^{\prime}P^{\prime} - QQ, \qquad QQ^{\prime\prime} = Q^{\prime}Q^{\prime} - \mu PP. \]

\[ P = \varphi - \tfrac{1}{6}(1+\mu)\varphi^3 + \tfrac{1}{120}(1+4\mu+\mu\mu)\varphi^5 - \cdots, \]

\[\begin{aligned} Q &= 1+\ast-\tfrac{1}{12}\mu\varphi^4+\tfrac{1}{90}(\mu+\mu\mu)\varphi^6\\&\quad-\tfrac{1}{10080}(8\mu+17\mu\mu+8\mu^3)\varphi^8-\cdots.\end{aligned}\]

\bigskip

\Needspace{16\baselineskip}
\SourceLeaf{104}%

\begin{center}
BEMERKUNGEN ZUR INVERSION DES ELLIPTISCHEN INTEGRALS ERSTER GATTUNG.
\end{center}

\noindent\hspace*{\parindent}Diese Notiz, deren Entstehungszeit man vermutlich nach einer Tagebuchangabe vom 6.\ Mai 1800 »Theoriam quantitatum transcendentium $\int\frac{dx}{\BareRoot{(1-a xx)(1-\beta xx)}}$ ad summam universalitatem perduximus« wird festsetzen dürfen, gehört zu den interessantesten Entwicklungen, welche \textsc{Gauss} im Gebiete der elliptischen Funktionen angestellt hat. Im Hinblick auf Problemstellung und Bezeichnungsweise schließt sich dieselbe an die Untersuchungen »Elegantiores integralis $\int\frac{dx}{\BareRoot{(1-x^4)}}$ proprietates« (ges. Werke III p.\,404 ff.) an, welche der frühesten Periode der Beschäftigung mit den lemniskatischen Funktionen angehören. Andererseits hat sich \textsc{Gauss} 1799 mit der Inversion des allgemeinen Integrals erster Gattung $\int\frac{du}{\BareRoot{(1+\mu\mu\sin u^2)}}$ beschäftigt.

Sachlich wird die hier vorliegende Entwicklung durch den oben abgedruckten Brief von \textsc{Gauss} an \textsc{Bessel} in sehr interessanter Weise beleuchtet. \textsc{Gauss} betont daselbst wiederholt die Bedeutung der ganzen transzendenten Funktionen. Hier wird in eleganter Entwicklung die Funktion $f\varphi$, welche später von \textsc{Jacobi} mit $\sin\mathrm{am}\,\varphi$ bezeichnet wurde, als Quotient zweier Funktionen $P\varphi$ und $Q\varphi$ dargestellt, welche \textsc{Gauss} unzweifelhaft in ihrer Eigenschaft als \textls{ganze} transzendente Funktionen gekannt hat.

Es sei noch die Bemerkung gestattet, dass die Funktionen $P, Q$, welche \textsc{Gauss} hier einführt, keine anderen sind als diejenigen, welche späterhin \textsc{Weierstrass} in Anknüpfung an \textsc{Abel}s Arbeiten mit der Bezeichnung $\mathrm{Al}(\varphi)_1$ und $\mathrm{Al}(\varphi)_0$ belegte.

\hfill \textsc{Fricke}.

\bigskip

\clearpage
\pdfbookmark[1]{Ein höchst eleganter Satz}{de01-div-105-0}\SourceLeaf{105}%

\begin{center}
\large EIN HÖCHST ELEGANTES THEOREM.
\end{center}

\bigskip

\noindent\hspace*{\parindent}Es sei

\[ 1+\tfrac{1}{2}\cdot\tfrac{1}{2}xx+\tfrac{1}{2}\cdot\tfrac{1}{2}\cdot\tfrac{3}{4}\cdot\tfrac{3}{4}x^4+\tfrac{1}{2}\cdot\tfrac{1}{2}\cdot\tfrac{3}{4}\cdot\tfrac{3}{4}\cdot\tfrac{5}{6}\cdot\tfrac{5}{6}x^6+\text{etc.} = fx, \]

\[ \tfrac{1}{2}x+\tfrac{1}{2}\cdot\tfrac{3}{2}\cdot\tfrac{3}{4}x^3+\tfrac{1}{2}\cdot\tfrac{3}{2}\cdot\tfrac{3}{4}\cdot\tfrac{5}{4}\cdot\tfrac{5}{6}x^5+\text{etc.} = f^{\prime}x, \]

\noindent dann ist

\[ \sin\varphi\, f\sin\varphi\, f^{\prime}\cos\varphi + \cos\varphi\, f\cos\varphi\, f^{\prime}\sin\varphi = \frac{2}{\pi\sin\varphi\cos\varphi}. \]

\bigskip

\bigskip

\begin{center}
BEMERKUNGEN ZUM »THEOREMA ELEGANTISSIMUM«.
\end{center}

\noindent\hspace*{\parindent}Dieses Theorem hat \textsc{Gauss} auf die letzte Seite seines Handexemplars von »\textsc{Euler}, Methodus inveniendi curvas Maximi Minimive proprietate gaudentes« geschrieben. Der Satz fand hier Aufnahme wegen der eleganten Gestalt der Schlussformel, welche offenbar \textsc{Gauss} selbst frappierte. In der Sache handelt es sich um eine der einfachsten Differentialrelationen aus der Theorie des arithmetisch-geometrischen Mittels, wie sich mit Hilfe einiger weniger Formeln aus Art.\,13 und 14 des »Arithmetisch-geometrischen Mittels« (cf. ges. Werke III p.\,379 ff.) zeigen lässt. Es erweist sich nämlich $fx$ als die \textsc{Gauss}ische Reihe $F(\tfrac{1}{2},\tfrac{1}{2},1;x^2)$, so dass man auf Grund der beiden letzten Formeln p.\,381 l.\,c. setzen kann:

\[ x=\sin\varphi=\frac{b}{a}, \qquad \sqrt{1-x^2}=\cos\varphi=\frac{c}{a}, \]

\[ f\sin\varphi=\frac{a}{M( a,c)}, \qquad f\cos\varphi=\frac{a}{M( a,b)}. \]

\noindent Das hier aufgestellte Theorem kleidet sich daraufhin nach einer einfachen Zwischenrechnung in die Gestalt:

\[ \frac{b^2\mathord{.} d\log\dfrac{a}{M( a,b)}}{d\log\dfrac{c}{a}} - \frac{c^2\mathord{.} d\log\dfrac{a}{M( a,c)}}{d\log\dfrac{a}{b}} = \frac{2}{\pi}\,M( a,b)\,M( a,c), \]

\noindent eine Formel, die eine einfache Folge der ersten Gleichungen p.\,380 l.\,c. ist.

\hfill \textsc{Fricke}.

\bigskip

\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_german_02}
\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\GaussNewcommand{\thefootnote}{*)}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\StepDown}[2]{\raisebox{-#1em}{$\displaystyle #2$}}
\GaussNewcommand{\TriLetter}[1]{\tikz[baseline=-.55ex,x=1ex,y=1ex,line width=.35pt]{\draw (0,0)--(2.1,2.1)--(4.2,0)--cycle;\node[inner sep=0pt] at (2.1,.65) {$\scriptstyle #1$};}}
\GaussNewcommand{\Arc}[1]{\overset{\frown}{#1}}
\GaussNewcommand{\HistAngle}{\mathord{\tikz[baseline=-.3ex,x=1ex,y=1ex,line width=.35pt]{\draw (1.35,1.0)--(0,.5)--(1.35,0);\draw (.18,1.18) .. controls (.85,.95) and (.85,.05) .. (.18,-.18);}}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[1]{Weitere Fragmente über das Pentagramma mirificum}{de03-div-113-0}\SourceLeaf{113}

\begin{center}\textbf{[WEITERE FRAGMENTE ÜBER DAS PENTAGRAMMA MIRIFICUM.]}\end{center}

\begin{center}\rule{1.5cm}{.4pt}\end{center}

\begin{center}[9.]\end{center}

Die Exponenten der Verjüngung der Hauptachsen der zentralen Projektionsellipse sind

\[
\sqrt{\dfrac{G^{\prime}-1}{G^{\prime}}} = \dfrac{2G^{\prime}-1}{\sqrt{\alpha\beta\gamma\delta\varepsilon}} \quad \text{für die erste Achse } \dfrac{1}{\sqrt{G^{\prime}}},
\]
\[
\sqrt{\dfrac{G^{\prime\prime}-1}{G^{\prime\prime}}} = \dfrac{2G^{\prime\prime}-1}{\sqrt{\alpha\beta\gamma\delta\varepsilon}} \quad \text{für die zweite Achse } \dfrac{1}{\sqrt{G^{\prime\prime}}},
\]
oder weil

\[
GG^{\prime}G^{\prime\prime} = -\tfrac14 \alpha\beta\gamma\delta\varepsilon,
\]
\[
(G-1)(G^{\prime}-1)(G^{\prime\prime}-1) = -\tfrac14,
\]
\[
(2G-1)(2G^{\prime}-1)(2G^{\prime\prime}-1) = -\alpha\beta\gamma\delta\varepsilon
\]
[gilt], die Verjüngung der projizierten Achsen $= \dfrac{1}{1-2G}$.

Es ist vorteilhaft, neben den vorigen Größen $G$, $G^{\prime}$, $G^{\prime\prime}$ auch die Wurzeln der Gleichung

\[
\frac{u^3+u}{uu-1} = \sqrt{\alpha\beta\gamma\delta\varepsilon}
\]
einzuführen. Sind diese $\xi$, $\eta$, $\zeta$, so gilt

\[
\xi+\eta+\zeta = -\xi\eta\zeta = \sqrt{\alpha\beta\gamma\delta\varepsilon},
\]
\[
\xi\eta+\eta\zeta+\zeta\xi = 1,
\]

\SourceLeaf{114}
\[
G = \frac{\zeta\zeta}{\zeta\zeta-1} \quad \text{oder} \quad \zeta = \sqrt{\frac{G}{G-1}},
\]
\[
G^{\prime} = \frac{\xi\xi}{\xi\xi-1} \quad \text{oder} \quad \xi = \sqrt{\frac{G^{\prime}}{G^{\prime}-1}},
\]
\[
G^{\prime\prime} = \frac{\eta\eta}{\eta\eta-1} \quad \text{oder} \quad \eta = \sqrt{\frac{G^{\prime\prime}}{G^{\prime\prime}-1}}.
\]

\Needspace{8\baselineskip}Auf das innere Pentagon (das sphärische) beziehen sich die Koordinaten

\[
\frac{\dfrac{x}{\xi}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}}, \quad
\frac{\dfrac{y}{\eta}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}}, \quad
\frac{\dfrac{z}{\zeta}}{\sqrt{\dfrac{xx}{\xi\xi}+\dfrac{yy}{\eta\eta}+\dfrac{zz}{\zeta\zeta}}};
\]
für das nächste innere Pentagon ergäben sich

\[
\frac{\dfrac{x}{\xi\xi}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}, \quad
\frac{\dfrac{y}{\eta\eta}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}, \quad
\frac{\dfrac{z}{\zeta\zeta}}{\sqrt{\dfrac{xx}{\xi^4}+\dfrac{yy}{\eta^4}+\dfrac{zz}{\zeta^4}}}
\]
usf. Für das äußere Pentagon sind die Koordinaten hingegen

\[
\frac{\xi x}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}}, \quad
\frac{\eta y}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}}, \quad
\frac{\zeta z}{\sqrt{\xi\xi xx+\eta\eta yy+\zeta\zeta zz}},
\]
usf.

Für unser Beispiel, in dem $\alpha\beta\gamma\delta\varepsilon = 20$ ist, lauten die Zahlenwerte

\[
\xi = 3{,}9276268 \qquad \eta = 1{,}3735071 \qquad \zeta = -0{,}8289980.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\Needspace{12\baselineskip}\begin{center}[10.]\end{center}

$\lambda$, $\mu$ sind Verjüngungskoeffizienten (negative Brüche).

\[
\begin{aligned}
a,\; a\lambda,\; a\lambda\lambda,\; a\lambda^3,\; \ldots \\
b,\; b\mu,\; b\mu\mu,\; b\mu^3,\; \ldots
\end{aligned}
\Bigg\} \begin{gathered}\text{aufeinanderfolgende Hauptachsen}\\\text{der Projektionsellipsen.}\end{gathered}
\]

$a\xi+b\eta i$, $a\xi^{\prime}+b\eta^{\prime} i$ usw. sind die fünf Punkte des Polygons (in Sternform).

$\lambda$, $\mu$, $\nu$ sind Wurzeln der Gleichung

\[
\frac{\lambda\lambda+1}{\lambda^3-\lambda} = \frac{\mu\mu+1}{\mu^3-\mu} = \frac{\nu\nu+1}{\nu^3-\nu} = \sqrt{\alpha\beta\gamma\delta\varepsilon} = \frac{1}{\omega}.
\]

\SourceLeaf{115}

\[
\lambda+\mu+\nu=\lambda\mu\nu=\omega,
\]
\[
\lambda\mu+\mu\nu+\nu\lambda+1=0,
\]
\[
\lambda\lambda+\mu\mu+\nu\nu=\omega\omega+2.
\]
\[
\lambda=\operatorname{tang}\boldsymbol{L}, \qquad \mu=\operatorname{tang}\boldsymbol{M}, \qquad \nu=\operatorname{tang}\boldsymbol{N},
\]
\[
\boldsymbol{L}+\boldsymbol{M}+\boldsymbol{N}=0.
\]

In unserem Beispiel gilt
\[
\boldsymbol{L}=-14^{0}17^{\prime}4^{\prime\prime}, \qquad \boldsymbol{M}=-36^{0}3^{\prime}26^{\prime\prime}, \qquad \boldsymbol{N}=50^{0}20^{\prime}30^{\prime\prime}.
\]
\[
G^{\prime}=\frac{1}{1-\lambda\lambda}=\frac{\cos \boldsymbol{L}^{2}}{\cos 2\boldsymbol{L}},
\]
\[
G^{\prime\prime}=\frac{1}{1-\mu\mu}=\frac{\cos \boldsymbol{M}^{2}}{\cos 2\boldsymbol{M}},
\]
\[
G\phantom{^{\prime}}=\frac{1}{1-\nu\nu}=\frac{\cos \boldsymbol{N}^{2}}{\cos 2\boldsymbol{N}},
\]
\[
(1-\lambda\lambda)\xi\xi^{\prime}+(1-\mu\mu)\eta\eta^{\prime}+(1-\nu\nu)=0,
\]
\[
\left(\lambda+\frac{1}{\lambda}\right)\xi\xi^{\prime}+\left(\mu+\frac{1}{\mu}\right)\eta\eta^{\prime}+\left(\nu+\frac{1}{\nu}\right)=0,
\]
\[
\left(\lambda-\frac{1}{\lambda}\right)\xi\xi^{\prime\prime}+\left(\mu-\frac{1}{\mu}\right)\eta\eta^{\prime\prime}+\left(\nu-\frac{1}{\nu}\right)=0,
\]
\[
\frac{\lambda\lambda+1}{\lambda\lambda}\,\xi\xi^{\prime\prime}+\frac{\mu\mu+1}{\mu\mu}\,\eta\eta^{\prime\prime}+\frac{\nu\nu+1}{\nu\nu}=0,
\]
\[
\frac{\xi\xi^{\prime}}{\sin 2\boldsymbol{L}}+\frac{\eta\eta^{\prime}}{\sin 2\boldsymbol{M}}+\frac{1}{\sin 2\boldsymbol{N}}=0,
\]
\[
\frac{\xi\xi^{\prime\prime}}{\operatorname{tang} 2\boldsymbol{L}}+\frac{\eta\eta^{\prime\prime}}{\operatorname{tang} 2\boldsymbol{M}}+\frac{1}{\operatorname{tang} 2\boldsymbol{N}}=0.
\]

Die vier Punkte $\lambda\xi+\mu\eta i$, $\xi^{\prime}+\eta^{\prime}i$, $\xi^{\prime\prime}+\eta^{\prime\prime}i$, $\lambda\xi^{\prime\prime\prime}+\mu\eta^{\prime\prime\prime}i$ liegen auf einer Geraden, und dasselbe
gilt für vier andere Kombinationen aus jeweils vier anderen Punkten.

\[
\frac{\lambda\lambda+1}{\lambda}(\xi^{\prime\prime\prime}-\xi)\xi^{\prime\prime\prime\prime}=\frac{\mu\mu+1}{\mu}(\eta-\eta^{\prime\prime\prime})\eta^{\prime\prime\prime\prime},
\]
\[
\frac{\lambda\lambda+1}{\lambda\lambda}(\xi^{\prime}-\xi^{\prime\prime})\xi^{\prime\prime\prime\prime}=\frac{\mu\mu+1}{\mu\mu}(\eta^{\prime\prime}-\eta^{\prime})\eta^{\prime\prime\prime\prime}.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\SourceLeaf{116}

\clearpage\begin{center}[11.]\end{center}

\noindent\begin{minipage}[t]{.46\textwidth}
\vspace{0pt}
\[
\begin{gathered}
\beta+\varepsilon+\lambda=\boldsymbol{A}, \\
\gamma+\alpha+\lambda=\boldsymbol{B}, \\
\delta+\beta+\lambda=\boldsymbol{C}, \\
\varepsilon+\gamma+\lambda=\boldsymbol{D}, \\
\alpha+\delta+\lambda=\boldsymbol{E},
\end{gathered}
\]

\[
\begin{gathered}
\gamma+\delta+\lambda=\boldsymbol{A}^{\prime}, \\
\delta+\varepsilon+\lambda=\boldsymbol{B}^{\prime}, \\
\varepsilon+\alpha+\lambda=\boldsymbol{C}^{\prime}, \\
\alpha+\beta+\lambda=\boldsymbol{D}^{\prime}, \\
\beta+\gamma+\lambda=\boldsymbol{E}^{\prime},
\end{gathered}
\]

\end{minipage}\hfill\begin{minipage}[t]{.50\textwidth}
\vspace{0pt}
\begin{center}\resizebox{5.1cm}{!}{
\GaussFigure{g03-001}{\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\coordinate (A) at (177,347);
\coordinate (B) at (522,101);
\coordinate (C) at (894,390);
\coordinate (D) at (739,738);
\coordinate (E) at (232,706);
\draw (A) -- (B);
\draw (B) -- (C);
\draw (C) -- (D);
\draw (D) -- (E);
\draw (E) -- (A);
\draw (A) -- (C);
\draw (A) -- (D);
\draw (B) -- (E);
\draw (B) -- (D);
\draw (C) -- (E);
\node at (135,347) {$A$};
\node at (517,70) {$B$};
\node at (922,385) {$C$};
\node at (760,756) {$D$};
\node at (195,738) {$E$};
\node at (360,272) {$d$};
\node at (510,280) {$\beta$};
\node at (666,286) {$e$};
\node at (302,384) {$\alpha$};
\node at (706,424) {$\gamma$};
\node at (508,456) {$\lambda$};
\node at (248,493) {$c$};
\node at (356,566) {$\varepsilon$};
\node at (756,533) {$a$};
\node at (626,588) {$\delta$};
\node at (480,655) {$b$};
\end{tikzpicture}}
}\end{center}

\[
\begin{gathered}
c+d+\alpha=\mathfrak{A}, \\
d+e+\beta=\mathfrak{B}, \\
e+a+\gamma=\mathfrak{C}, \\
a+b+\delta=\mathfrak{D}, \\
b+c+\varepsilon=\mathfrak{E},
\end{gathered}
\]
\end{minipage}

\[
a+b+c+d+e=s,
\]
\[
\alpha+\beta+\gamma+\delta+\varepsilon=\sigma,
\]
\[
\boldsymbol{A}+\boldsymbol{B}+\boldsymbol{C}+\boldsymbol{D}+\boldsymbol{E}=\boldsymbol{S}=\boldsymbol{A}^{\prime}+\boldsymbol{B}^{\prime}+\boldsymbol{C}^{\prime}+\boldsymbol{D}^{\prime}+\boldsymbol{E}^{\prime},
\]
\[
\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\mathfrak{D}+\mathfrak{E}=\mathfrak{S},
\]
\[
\boldsymbol{S}=2\sigma+5\lambda=\boldsymbol{S}^{\prime},
\]
\[
\mathfrak{S}=\sigma+2s, \qquad \omega=s+\sigma+\lambda.
\]

Proportionalitäten:
\[
a\boldsymbol{A}=(e+\gamma)(b+\delta),
\]
\[
b\boldsymbol{B}=(a+\delta)(c+\varepsilon),
\]
\[
c\boldsymbol{C}=(b+\varepsilon)(d+\alpha),
\]
\[
d\boldsymbol{D}=(c+\alpha)(e+\beta),
\]
\[
e\boldsymbol{E}=(d+\beta)(a+\gamma),
\]

\SourceLeaf{117}
alle aus dem Prinzip, dass die Produkte der voneinander abgewandten (bloß
eine gemeinsame Spitze oder, noch knapper gesagt, keine gemeinsame Seite
habenden) Dreiecke, in die ein Viereck durch seine Diagonalen zerlegt wird, gleich sind.

Die allgemeine baryzentrische Gleichung zwischen vier Punkten, z.\,B. $(A)$, $(B)$, $(C)$,
$(D)$ lautet
\[
\TriLetter{A}\,(A)+\TriLetter{B}\,(B)+\TriLetter{C}\,(C)+\TriLetter{D}\,(D)=0,
\]
wobei $\TriLetter{A}$ das Dreieck $BCD$, $\TriLetter{B}$ das Dreieck $CDA$
usw. (mit Rücksicht auf [das] Vorzeichen) bezeichnet. Ergänzt man in unserem
Fall die obigen Bezeichnungen durch
\[
\boldsymbol{A}^{*}=\alpha+\gamma+\delta+a+\lambda, \quad \text{usw.}
\]
\[
\boldsymbol{A}^{*}=\omega-\mathfrak{B}-\mathfrak{E}, \quad \text{usw.},
\]
so hat die Gleichung zwischen vier Punkten die Form
\[
\mathfrak{C}(A)+\boldsymbol{D}^{*}(C)=\boldsymbol{A}^{*}(B)+\mathfrak{B}(D),
\]
wobei $(A)$ den betreffenden Eckpunkt des äußeren Pentagons bezeichnet. Gleichwertig dazu ist
\[
\begin{gathered}\mathfrak{C}(A)+(\omega-\mathfrak{E}-\mathfrak{C})(C)\\=(\omega-\mathfrak{B}-\mathfrak{E})(B)+\mathfrak{B}(D)\\=(\omega-\mathfrak{E})(e),\end{gathered}
\]
wobei $(e)$ den betreffenden Punkt des inneren Pentagons bezeichnet.

\begin{center}\rule{3cm}{.4pt}\end{center}

\begin{center}\resizebox{7cm}{!}{
\GaussFigure{g03-002}{\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\small}]
\coordinate (A) at (158,408);
\coordinate (B) at (673,96);
\coordinate (C) at (1039,413);
\coordinate (D) at (784,885);
\coordinate (E) at (258,787);
\draw (A) -- (B);
\draw (B) -- (C);
\draw (C) -- (D);
\draw (D) -- (E);
\draw (E) -- (A);
\draw (A) -- (C);
\draw (A) -- (D);
\draw (B) -- (E);
\draw (B) -- (D);
\draw (C) -- (E);
\node at (118,400) {$A$};
\node at (662,65) {$B$};
\node at (1071,403) {$C$};
\node at (803,916) {$D$};
\node at (213,814) {$E$};
\node at (415,330) {$\delta$};
\node at (604,339) {$\scriptstyle b-\delta-\varepsilon$};
\node at (797,337) {$\varepsilon$};
\node at (332,443) {$\scriptstyle a-\gamma-\delta$};
\node at (819,445) {$\scriptstyle c-\varepsilon-\alpha$};
\node at (565,522) {$\lambda$};
\node at (267,596) {$\gamma$};
\node at (414,666) {\scalebox{.86}[1]{$\scriptstyle e-\beta-\gamma$}};
\node at (491,747) {$\beta$};
\node at (636,681) {$\scriptstyle d-\alpha-\beta$};
\node at (834,612) {$\alpha$};
\end{tikzpicture}}
}\end{center}

\[
\boldsymbol{A}c\varepsilon+\boldsymbol{C}c(b-\varepsilon)=\boldsymbol{B}b(c-\varepsilon)+\boldsymbol{D}b\varepsilon,
\]
\[
\boldsymbol{B}d\alpha+\boldsymbol{D}d(c-\alpha)=\boldsymbol{C}c(d-\alpha)+\boldsymbol{E}c\alpha,
\]
\[
\boldsymbol{C}e\beta+\boldsymbol{E}e(d-\beta)=\boldsymbol{D}d(e-\beta)+\boldsymbol{A}d\beta,
\]
\[
\boldsymbol{D}a\gamma+\boldsymbol{A}a(e-\gamma)=\boldsymbol{E}e(a-\gamma)+\boldsymbol{B}e\gamma,
\]
\[
\boldsymbol{E}b\delta+\boldsymbol{B}b(a-\delta)=\boldsymbol{A}a(b-\delta)+\boldsymbol{C}a\delta,
\]

\SourceLeaf{118}

\[
\lambda\alpha=(c-\alpha)(d-\alpha)-(e+b-\beta-\gamma-\delta-\varepsilon)\alpha,
\]
\[
\lambda \beta=(d-\beta)(e-\beta)-(a+c-\gamma-\delta-\varepsilon-\alpha)\beta,
\]
\[
\lambda \gamma=(e-\gamma)(a-\gamma)-(b+d-\delta-\varepsilon-\alpha-\beta)\gamma,
\]
\[
\lambda \delta=(a-\delta)(b-\delta)-(c+e-\varepsilon-\alpha-\beta-\gamma)\delta,
\]
\[
\lambda \varepsilon=(b-\varepsilon)(c-\varepsilon)-(d+a-\alpha-\beta-\gamma-\delta)\varepsilon,
\]
oder in der folgenden Schreibweise
\[
\lambda(0)=(8+9)(1+2)-0(3+7)
\]
oder, wenn
\[
\alpha+\beta+\gamma+\delta+\varepsilon=\sigma, \qquad a+b+c+d+e=s
\]
gesetzt wird,
\[
cd=(s+\lambda-\sigma-a)\alpha,
\]
\[
de=(s+\lambda-\sigma-b)\beta,
\]
\[
ea=(s+\lambda-\sigma-c)\gamma,
\]
\[
ab=(s+\lambda-\sigma-d)\delta,
\]
\[
bc=(s+\lambda-\sigma-e)\varepsilon.
\]

Also [ergibt sich]
\[
\lambda=\omega-s+\frac{cd}{\omega-a}+\frac{de}{\omega-b}+\frac{ea}{\omega-c}+\frac{ab}{\omega-d}+\frac{bc}{\omega-e},
\]
\[
=\frac{acd}{\omega\omega-\omega a}+\frac{bde}{\omega\omega-\omega b}+\frac{cea}{\omega\omega-\omega c}+\frac{dab}{\omega\omega-\omega d}+\frac{ebc}{\omega\omega-\omega e}.
\]

Folglich gilt, wenn $ab+bc+cd+de+ea=\boldsymbol{S}$ und $a\alpha+b\beta+c\gamma+d\delta+e\varepsilon=\Sigma$ gesetzt werden,
\[
\boldsymbol{S}=\sigma(s+\lambda-\sigma)-\Sigma.
\]

Der Flächeninhalt des äußeren Polygons ist $=s+\lambda-\sigma=\omega$. Also
\[
\boldsymbol{S}=\sigma\omega-\Sigma.
\]

\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage\SourceLeaf{119}
\begin{center}\bfseries BEMERKUNGEN ZU DEN ELF\\PENTAGRAMM-FRAGMENTEN.\end{center}

Die zahlreichen Entwicklungen und Notizen über das »Pentagramma mirificum«, die sich in
\textsc{Gauss}' Nachlass gefunden haben, stammen aus sehr verschiedenen Zeiten und zeigen eine
vielfach wechselnde Bezeichnungsweise. Dem entsprechen die vielen verschiedenen
Standpunkte, von denen aus \textsc{Gauss} das Pentagramm betrachtete. Neben den acht in
Band III der Gesammelten Werke, S. 481 ff., veröffentlichten Fragmenten kommen in dieser Hinsicht noch
zwei Auffassungen in Betracht, die den drei oben abgedruckten Fragmenten
zugrunde liegen. Einige weitere unveröffentlichte Entwicklungen enthalten teils
Wiederholungen, teils ausführliche numerische Rechnungen zu dem von \textsc{Gauss} immer wieder
herangezogenen Beispiel mit $\alpha\beta\gamma\delta\varepsilon = 20$.

Um die Fragmente [9] bis [11] sachlich zu erläutern, muss man auf die
Fragmente [1] bis [8] zurückgreifen.

Als »Pentagramma mirificum« bezeichnet \textsc{Gauss} ein bereits von \textsc{Neper}\footnote{Da die
fraglichen Untersuchungen \textsc{Neper}s verhältnismäßig wenig bekannt sind, sei es erlaubt,
hier ein paar Bemerkungen darüber einzuschalten. Sie stehen in Liber II,
Caput IV
von \textsc{Neper}s »Mirifici Logarithmorum canonis descriptio« (Lugduni 1619) und
gipfeln in dem heute als »\textsc{Neper}sche Regel« bezeichneten Theorem. Sind $h$ die Hypotenuse,
$a, b$ die Katheten eines rechtwinkligen sphärischen Dreiecks und $\alpha, \beta$ die
den Seiten $a$ bzw. $b$ gegenüberliegenden Winkel, so sind mit $a, b, h, \alpha, \beta$ stets auch
\[
a^{\prime} = \frac{\pi}{2}-h, \qquad b^{\prime} = \frac{\pi}{2}-\beta, \qquad h^{\prime} = \frac{\pi}{2}-b, \qquad
\alpha^{\prime} = \frac{\pi}{2}-a, \qquad \beta^{\prime} = \alpha
\]
fünf Bestimmungsstücke eines rechtwinkligen sphärischen Dreiecks gegeben. Der Übergang
vom ersten zum zweiten Dreieck ist dabei eine Operation, die sich nach fünfmaliger Wiederholung
von selbst schließt, da man dann zu den ursprünglichen Bestimmungsstücken
$a, b, h, \alpha, \beta$ zurückkehrt. \textsc{Neper} selbst sagt von dieser Regel, sie gehe
ganz unmittelbar aus der Figur eines Fünfecks hervor, wie es auch \textsc{Gauss} in den hier behandelten
Fragmenten untersucht. Geben wir tatsächlich in der gleich im Text näher
beschriebenen Figur dem auf der Kugel gedachten Dreieck $P_1P_2Q_4$ die Bestimmungsstücke
$\Arc{P_1Q_4}=a$, $\Arc{P_2Q_4}=b$, $\Arc{P_1P_2}=h$ usw., so erhält gerade das
benachbarte rechtwinklige Dreieck $P_2P_3Q_5$ die zuvor mit $a^{\prime}, b^{\prime}, h^{\prime}, \alpha^{\prime},
\beta^{\prime}$ bezeichneten Bestimmungsstücke. Man kann daher ein einzelnes
rechtwinkliges sphärisches Dreieck als Ausgangspunkt nehmen und von ihm aus durch
Verlängern zweier Seiten um ihre Komplemente und so weiter zu den übrigen vier Dreiecken der
Figur und damit zum Pentagramm gelangen. ---} bei seinen Untersuchungen über das rechtwinklige sphärische Dreieck benutztes sphärisches
Fünfeck ohne einspringende Winkel, in dem jede Ecke der Pol der Gegenseite
ist und die fünf Diagonalen daher Quadranten der Kugel sind. Alle diese
offenbar selbstpolaren Fünfecke bilden ein zweifach unendliches Kontinuum. Die
beigefügte Figur zeigt in stereografischer Projektion ein Pentagramm
$P_1P_2P_3P_4P_5$.

\begin{center}
\GaussFigure{g03-003}{
}
\end{center}

Dieses wird von zwei weiteren, zwei- bzw. dreifach gewundenen Fünfecken begleitet,
$Q_1Q_3Q_5Q_2Q_4$ und $R_1R_4R_2R_5R_3$. Nach der Grundeigenschaft des Pentagramms sind
die Winkel dieser beiden Fünf\SourceLeaf{120}ecke durchweg rechte Winkel. Sind $s_k$ die Seitenlängen des Pentagramms $P_1\ldots P_5$ (bei
Kugelradius 1), so ergeben sich die Seiten der weiteren Fünfecke aus

\[
\Arc{P_kQ_{k+2}} = \frac{\pi}{2} - s_{k-2}, \qquad \Arc{P_kQ_{k-2}} = \frac{\pi}{2} - s_{k+2},
\]
\[
\Arc{Q_kR_{k+2}} = s_{k+1}, \qquad \Arc{Q_kR_{k-2}} = s_{k-1}.
\]

Unter den Pentagrammen befindet sich insbesondere ein reguläres. Es hat die Seitenlänge
$s = \operatorname{arc\,sin}\sqrt{\dfrac{-1+\sqrt{5}}{2}}$ und lässt sich aus dem sphärischen Dreieck mit den
Winkeln $\dfrac{2\pi}{5}, \dfrac{\pi}{2}, \dfrac{\pi}{4}$ durch Wiederholung um die Ecke des
ersten Winkels erzeugen.

Die soeben am allgemeinen Pentagramm aufgezeigten geometrischen Beziehungen lassen sich
mithilfe der Grundformeln des rechtwinkligen sphärischen Dreiecks als eine Reihe von
Gleichungen schreiben. Dies ist in den Fragmenten [1] und [3] ausgeführt. ---

Projiziert man das Pentagramm aus dem Kugelmittelpunkt auf eine Tangentialebene mit einem im
Pentagramm gelegenen Berührungspunkt $O$, so entsteht ein ebenes Fünfeck, in dem die fünf
Geraden $\overline{OP_k}$ die Höhen liefern. Das ebene Fünfeck hat somit die folgenden beiden
Eigenschaften, die es auch bestimmen.

1) Die fünf Höhen verlaufen alle durch denselben Punkt $O$.

2) Jede Höhe wird durch $O$ in zwei Stücke geteilt, deren Produkt für alle Höhen
gleich ist und dem Quadrat des Kugelradius entspricht.

\textsc{Gauss} verwendet nun die Projektionsebene zur Darstellung der komplexen Zahlen (vgl. Fragment [2])
und wählt insbesondere $O$ als Nullpunkt. Die weiteren Entwicklungen in Fragment [2]
haben folgenden Sinn. Auf fünf von $O$ ausgehenden Strahlen werden fünf
Punkte $p, p^{\prime}, \ldots, p^{\prime\prime\prime\prime}$ beliebig gewählt. Die von \textsc{Gauss} angegebene Verschiebung
dieser Punkte auf ihren jeweiligen Strahlen bis in die Lagen $q, q^{\prime}, \ldots, q^{\prime\prime\prime\prime}$ liefert
in den so erreichten Punkten die Ecken eines Pentagramms unserer Art. ---

Ist $M$ der Kugelmittelpunkt, so lässt sich durch die fünf zu den Pentagrammecken $P_k$
verlaufenden Strahlen $\overline{MP_k}$ ein eindeutig bestimmter Kegel zweiten Grades legen.
Dieser Kegel und insbesondere seine Trans\SourceLeaf{121}formation auf die Hauptachsen spielen in den weiteren Entwicklungen von \textsc{Gauss}
eine grundlegende Rolle. Die kubische Gleichung dieser Hauptachsentransformation, die
allein vom Produkt der fünf Tangenten der Pentagrammseiten abhängt, wird auch
numerisch in [5] behandelt. Will man die zahlreichen Beziehungen der
Fragmente [5] und [6] beweisen, so geht man am besten von den bekannten neueren
Grundformeln für die Hauptachsentransformation eines Kegels aus. In dem von \textsc{Gauss} zunächst
gewählten Koordinatensystem $x, y, z$ lassen sich aus diesen Grundformeln die Gleichungen
der genannten Fragmente fast ohne Rechnung ableiten. ---

Die Entwicklungen unter [7] und [8], die das Datum 1843 April 20 tragen, begründen die
Beziehung des Pentagramms zur Fünfteilung der elliptischen Funktionen.
Zweifellos hat \textsc{Gauss} diese Beziehung auf Anregung von \textsc{Jacobi}s Abhandlung »Über die
Anwendung der elliptischen Transcendenten auf ein bekanntes Problem der
Elementargeometrie«\footnote{\textsc{Crelle}s Journal, Bd. 3 (1828).} erkannt. \textsc{Jacobi} untersucht
dort Fünfecke, die jeweils einem Kreis eingeschrieben sind und zugleich einen zweiten Kreis
umschreiben, und zeigt ihre Beziehung zu den elliptischen Funktionen.

Um vom Pentagramm zum \textsc{Jacobi}schen Fünfeck überzugehen, projiziert man
das Pentagramm vom Kugelmittelpunkt auf diejenige Tangentialebene der Kugel, deren
Berührungspunkt der Schnittpunkt der Kugel mit der Kegelachse ist. Der Kegel wird von
dieser Projektionsebene in einer Ellipse geschnitten, der das projizierte Pentagramm
eingeschrieben ist. Die in der nebenstehenden Figur angedeutete affine Transformation liefert in
$P_1^{\prime}P_2^{\prime}\,..\,P_5^{\prime}$ ein \textsc{Jacobi}sches Fünfeck.

\begin{center}
\GaussFigure{g03-004}{\begin{tikzpicture}[x=.009cm,y=-.009cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\draw (41,480) .. controls (41,232) and (246,31) .. (499,31) .. controls (748,31) and (949,232) .. (949,480) .. controls (949,729) and (748,931) .. (499,931) .. controls (246,931) and (41,729) .. cycle;
\draw (41,480) .. controls (41,428.851) and (85.182,379.65) .. (130,355) .. controls (241.436,293.71) and (371.821,258) .. (499,258) .. controls (583.138,258) and (668.88,273.752) .. (747,305) .. controls (829.716,338.086) and (949,390.913) .. (949,480) .. controls (949,524.365) and (919.197,570.822) .. (882,595) .. controls (769.994,667.804) and (632.589,713) .. (499,713) .. controls (462.875,713) and (426.725,709.359) .. (391,704) .. controls (282.267,687.69) and (164.746,653.746) .. (87,576) .. controls (61.909,550.909) and (41,515.484) .. (41,480);
\draw (41,481)--(949,481);
\draw (498,481)--(746,108);
\draw (746,108)--(746,481);
\draw (498,481)--(130,218);
\draw (130,218)--(130,481);
\draw (498,481)--(87,674);
\draw (87,674)--(87,481);
\draw (498,481)--(391,919);
\draw (391,919)--(391,481);
\draw (498,481)--(882,714);
\draw (882,714)--(882,481);
\draw[line width=1.6pt] (747,305)--(130,355)--(87,576)--(391,704)--(882,595)--cycle;
\node at (772,78) {$P_1^{\prime}$};
\node at (175,213) {$P_2^{\prime}$};
\node at (133,691) {$P_3^{\prime}$};
\node at (389,956) {$P_4^{\prime}$};
\node at (911,727) {$P_5^{\prime}$};
\node at (787,284) {$P_1$};
\node at (156,386) {$P_2$};
\node at (123,551) {$P_3$};
\node at (418,665) {$P_4$};
\node at (827,581) {$P_5$};
\node at (544,457) {$O$};
\end{tikzpicture}}
\end{center}

Die Richtigkeit dieser Angaben zeigt sich an der Übereinstimmung der Formeln von \textsc{Gauss} in [7]
und [8] mit den von \textsc{Jacobi} an der zitierten Stelle entwickelten Gleichungen. Zum Beweis der
Beziehungen von \textsc{Gauss} kann man wie folgt vorgehen.

Benutzt man in der Projektionsebene die Hauptachsen der Ellipse als Achsen $x, y$ und setzt den
Kugelradius gleich 1, so liegt der Kugelmittelpunkt senkrecht zur Ebene unter $O$ in der
Entfernung 1. Die Grundeigenschaft des Pentagramms, dass nämlich
$\HistAngle P_{k-1}MP_{k+1} = \dfrac{\pi}{2}$ ist, liefert die fünf Gleichungen

\[
x_{k-1}x_{k+1} + y_{k-1}y_{k+1} + 1 = 0,\tag{1}
\]
\SourceLeaf{122}wobei $x_k, y_k$ die Koordinaten von $P_k$ sind. Jedes Paar $x_k, y_k$ kommt in zwei
Gleichungen vor, aus deren Auflösung man erhält

\[
x_k = \dfrac{y_{k+2}-y_{k-2}}{x_{k+2}y_{k-2}-x_{k-2}y_{k+2}}, \qquad
y_k = \dfrac{x_{k-2}-x_{k+2}}{x_{k+2}y_{k-2}-x_{k-2}y_{k+2}}.\tag{2}
\]

Ist nun, wie bei \textsc{Gauss}, $\varphi_k$ die exzentrische Anomalie von $P_k$, so sind die
Koordinaten von $P_k^{\prime}$ offenbar $\cos\varphi_k, \sin\varphi_k$, und für die
Koordinaten von $P_k$ erhält man

\[
x_k = \sqrt{\dfrac{-G}{G^{\prime}}}\cos\varphi_k, \qquad y_k = \sqrt{\dfrac{-G}{G^{\prime\prime}}}\sin\varphi_k,
\]

wobei $G, G^{\prime}$ und $G^{\prime\prime}$ im Sinne von \textsc{Gauss} gebraucht sind. Setzt man diese Werte in die
Gleichungen (2) ein, so erhält man die ersten unter [7] angegebenen Gleichungen von \textsc{Gauss}.

\[
\dfrac{\cos\frac{1}{2}(\varphi_{k+2}+\varphi_{k-2})}{\cos\frac{1}{2}(\varphi_{k+2}-\varphi_{k-2})}
= \dfrac{G}{G^{\prime}}\cos\varphi_k, \qquad
\dfrac{\sin\frac{1}{2}(\varphi_{k+2}+\varphi_{k-2})}{\cos\frac{1}{2}(\varphi_{k+2}-\varphi_{k-2})}
= \dfrac{G}{G^{\prime\prime}}\sin\varphi_k.
\]

Eliminiert man hier $\varphi_k$ und schreibt danach $k$ statt $k+2$, so folgt

\[
G^{\prime2}\cos^2\tfrac{1}{2}(\varphi_k+\varphi_{k+1}) + G^{\prime\prime2}\sin^2\tfrac{1}{2}(\varphi_k+\varphi_{k+1})
= G^2\cos^2\tfrac{1}{2}(\varphi_k-\varphi_{k+1}),
\]
\[
G^2\cos(\varphi_{k+1}-\varphi_k) + (G^{\prime\prime2}-G^{\prime2})\cos\varphi_{k+1}+\varphi_k) = G^{\prime2}+G^{\prime\prime2}-G^2.
\]

Durch Entwicklung der Kosinus und Einsetzen der Koordinaten der Punkte $P_k$ folgt weiter

\[
(G^2-G^{\prime2}+G^{\prime\prime2})G^{\prime}x_kx_{k+1} + (G^2+G^{\prime2}-G^{\prime\prime2})G^{\prime\prime}y_ky_{k+1} +
(-G^2+G^{\prime2}+G^{\prime\prime2})G = 0.\tag{3}
\]

Nun sind $G, G^{\prime}, G^{\prime\prime}$ Wurzeln der Gleichung

\[
G(2G-1)^2 = \alpha\beta\gamma\delta\varepsilon(G-1).
\]

Für das Absolutglied der letzten Gleichung ergibt sich demnach

\[
(G^2+G^{\prime2}+G^{\prime\prime2}-2G^2)G = \left(\dfrac{1+\alpha\beta\gamma\delta\varepsilon}{2} - 2G^2\right)G
= \dfrac{\alpha\beta\gamma\delta\varepsilon}{2}\cdot\dfrac{1}{2G-1},
\]

und man findet entsprechende Ausdrücke für die Koeffizienten der ersten beiden Glieder der
Gleichung (3), sodass sie übergeht in

\[
\dfrac{x_kx_{k+1}}{2G^{\prime}-1} + \dfrac{y_ky_{k+1}}{2G^{\prime\prime}-1} + \dfrac{1}{2G-1} = 0.\tag{4}
\]

Behandelt man diese Gleichung ebenso wie (1), so ergeben sich die weiteren in Fragment
[7] zusammengestellten Beziehungen.

Die vorstehenden Angaben über die Beziehung zwischen \textsc{Gauss} und \textsc{Jacobi} erscheinen in einem neuen
Licht, wenn man bemerkt, dass jedes gewöhnliche Fünfeck ohne
einspringende Winkel durch eine Kollineation in ein \textsc{Jacobi}sches Fünfeck und damit auch in ein \textsc{Gauss}sches
Pentagramm transformiert werden kann. Dem gegebenen Fünfeck lässt sich nämlich eine
bestimmte Ellipse einschreiben und ein ebenso bestimmter Kegelschnitt umschreiben.
Man braucht dieses Kegelschnittpaar nur durch eine Kollineation in ein Kreispaar zu überführen,
was mit den heute bekannten Methoden keine Schwierigkeiten bereitet.

Diese Bemerkung ist auch für die Entwicklungen in den Fragmenten [9] bis [11]
wichtig. \textsc{Gauss} konstruiert hier zunächst durch wiederholtes Ziehen der Diagonalen bzw.
Verlängern der Seiten eine nach beiden
\SourceLeaf{123}Seiten hin unendliche Kette von Fünfecken und erkennt, dass dieses Netz einander umschließender Fünfecke

\begin{center}
\GaussFigure{g03-005}{\begin{tikzpicture}[x=.01cm,y=-.01cm,line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\normalsize}]
\coordinate (Q5) at (392,534);
\coordinate (Q4) at (863,403);
\coordinate (Q3) at (1219,767);
\coordinate (Q2) at (859,1194);
\coordinate (Q1) at (413,887);
\coordinate (P2) at (668.717,611.962);
\coordinate (P1) at (861.668,666.325);
\coordinate (P5) at (860.89,820.317);
\coordinate (P4) at (619.971,856.186);
\coordinate (P3) at (542.909,747.276);
\draw (Q5)--(Q4);
\draw (Q4)--(Q3);
\draw (Q3)--(Q2);
\draw (Q2)--(Q1);
\draw (Q1)--(Q5);
\draw (Q5)--(Q3);
\draw (Q3)--(Q1);
\draw (Q1)--(Q4);
\draw (Q4)--(Q2);
\draw (Q2)--(Q5);
\draw (P2)--(P5);
\draw (P5)--(P3);
\draw (P3)--(P1);
\draw (P1)--(P4);
\draw (P4)--(P2);
\draw[line width=1.6pt] (P2)--(P1)--(P5)--(P4)--(P3)--cycle;
\draw[line width=1.6pt] (646.984,720.845)--(745.96,695.71)--(778.856,731.376)--(709.811,785.614)--(637.377,768.975)--cycle;
\node at (480,534) {$Q_5$};
\node at (895,490) {$Q_4$};
\node at (1155,800) {$Q_3$};
\node at (890,1110) {$Q_2$};
\node at (500,905) {$Q_1$};
\node at (700,602) {$P_2$};
\node at (900,650) {$P_1$};
\node at (902,844) {$P_5$};
\node at (672,880) {$P_4$};
\node at (538,783) {$P_3$};
\end{tikzpicture}}
\end{center}

durch die Kollineation

\[
x^{\prime} = \dfrac{2\,G-1}{2\,G^{\prime}-1}\,x, \qquad y^{\prime} = \dfrac{2\,G-1}{2\,G^{\prime\prime}-1}\,y\tag{5}
\]

in sich überführt wird. Zur Erläuterung dient die beigefügte Figur. \textsc{Gauss} hat selbst Zeichnungen dieser Art angefertigt, in denen die Fünfecknetze noch viel weiter fortgesetzt sind. Die auf der rechten Seite von (5) stehenden Koeffizienten sind die »Exponenten« oder »Coefficienten der Verjüngung«, die in [9] und [10] auftreten. Es liegt nahe, diesen Sachverhalt im Sinne der modernen Theorie der diskontinuierlichen Substitutionsgruppen aufzufassen. Der Nullpunkt $O$ erscheint dabei als der innere Grenzpunkt des Pentagrammnetzes und ist einer der drei Grenzpunkte der aus (5) hervorgehenden zyklischen Kollineationsgruppe.

Nach der vorangehenden Bemerkung liegt derselbe Sachverhalt bei jedem Fünfeck mit einspringenden Winkeln vor. Diese Verhältnisse sind in der neueren Literatur wohlbekannt.

Die Angaben von \textsc{Gauss} lassen sich folgendermaßen bestätigen. Das an $P_1P_2\,..\,P_5$ unmittelbar anschließende äußere Fünfeck $Q_1Q_2\,..\,Q_5$ ist dasselbe, das durch Projektion aus dem gleich bezeichneten sphärischen Fünfeck entsteht. Hat $Q_k$ die Koordinaten $x^{\prime}_k$, $y^{\prime}_k$, so gelten wegen $\HistAngle\,Q_kMP_{k+1} = \dfrac{\pi}{2}$ die fünf Gleichungen

\[
x^{\prime}_k x_{k+1} + y^{\prime}_k y_{k+1} + 1 = 0.
\]

Der Vergleich mit den fünf Gleichungen (4) lässt die Formeln (5) für alle Indizes $k$ als richtig erscheinen.

\SourceLeaf{124}
Dass \textsc{Gauss} den projektiven Charakter seiner zuletzt besprochenen Entwicklungen erkannt hat, macht insbesondere Fragment [11] wahrscheinlich. \textsc{Gauss} wendet hier die Grundsätze des baryzentrischen Kalküls von \textsc{Moebius} auf die Figur des geradlinigen Pentagramms an. Die Formeln von \textsc{Gauss} lassen sich im Sinne dieses Kalküls ohne Mühe verstehen. Dessen projektivem Charakter entsprechend geht man hier von einem beliebigen Fünfeck aus. Nach einem Brief an \textsc{Schumacher} vom 15. Mai 1843 hat \textsc{Gauss} erst am 14. Mai dieses Jahres das 1827 erschienene Werk von \textsc{Moebius} über den baryzentrischen Kalkül kennengelernt, vermutlich aus Anlass der Aufgabe, den Mittelpunkt eines durch fünf Punkte gegebenen Kegelschnitts durch Konstruktion zu finden. Für die speziellen Fünfecknetze, auf die sich die Formeln der Fragmente [5] bis [10] beziehen, wäre diese Aufgabe gleichbedeutend mit dem Problem, den inneren Grenzpunkt des einzelnen Netzes zu konstruieren. Die Entwicklungen der Fragmente [7] und [8] stammen aus dem April 1843, und die des Fragments [11] schließt sich wahrscheinlich unmittelbar an den 14. Mai 1843 an. Demnach darf man annehmen, dass die in [9] und [10] aufgenommenen Untersuchungen in den Wochen zwischen beiden Daten ausgeführt wurden.

\hfill\textsc{Fricke}.

\noindent\hrulefill\par

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Numerisches Rechnen}{de04-div-126-0}\hypertarget{de04-div-126-0}{}\zlabel{de04-div-126-0}\SourceLeaf{126}
\thispagestyle{empty}
\vspace*{.22\textheight}
\begin{center}
{\Large NUMERISCHES RECHNEN.}\par\bigskip
{\large NACHTRÄGE ZU BAND III.}
\end{center}
\clearpage
%
\pdfbookmark[1]{Anzeige von Leonellis logarithmischem Supplement}{de04-div-128-0}\SourceLeaf{128}
\begin{center}
\textbf{REZENSION.}
\end{center}

\medskip
\noindent\rule{\linewidth}{.3pt}

\noindent Allgemeine Literatur-Zeitung von 1808. Halle-Leipzig 1808. Nr.\,45. 12. Februar. S.\,353--358.

\noindent\rule{\linewidth}{.3pt}
\medskip

Dresden, in der Waltherschen Hofbuchhandlung: \textsc{Leonellis} \emph{logarithmische Supplemente, als ein Beitrag, Mängel der gewöhnlichen Logarithmentafeln zu ersetzen. Aus dem Französischen mit einigen Zusätzen von} \textsc{Gottfried Wilhelm Leonhardi}, \emph{Unterleutnant im kurfürstlich-sächsischen Feldartilleriekorps.} 1806. 88 S. im Oktavformat.

Diese kleine Schrift enthält zwei voneinander unabhängige Abhandlungen mit einem gemeinsamen Zweck. Beide sollen etwas leisten, was mit den gewöhnlichen Logarithmentafeln ohne weitere Hilfsmittel entweder weniger genau oder weniger bequem zu erreichen ist. Die erste soll dazu dienen, mithilfe einiger leicht einsetzbarer, hier mitgelieferter Hilfstafeln den Logarithmus jeder gegebenen Zahl ohne allzu große Mühe auf mehr Dezimalstellen zu berechnen, als die gewöhnlichen Tafeln erlauben. Die andere entwickelt die Idee einer besonderen Tafel, mit der die Logarithmen von Summen oder Differenzen zweier nur durch ihre Logarithmen gegebener Größen in einem einzigen Rechenschritt bestimmt werden können. Das soll bequemer sein als bei anderen Verfahren und nach dem Plan des Verfassers ebenfalls eine ungewöhnlich große Zahl von Dezimalstellen (14) liefern. Von dieser Tafel ist jedoch bisher nur eine Probe beigefügt. Da die numerische Arbeit mit Logarithmen und jede Erleichterung dabei für alle, die viel mit Zahlen rechnen, von großer Bedeutung sind, dürfte es sich lohnen, diesen Untersuchungen eine nicht
%
\SourceLeaf{129}%
bloß oberflächliche Aufmerksamkeit zu widmen, um besonders den praktischen Wert der zu erwartenden Vorteile beurteilen zu können.

Der Verfasser hatte seine Schrift dem französischen Nationalinstitut zur Beurteilung vorgelegt. Der Bericht, den \textsc{Delambre} darüber erstattet und den das Institut gebilligt hat, ist der Schrift selbst beigefügt. \textsc{Leonelli} war damit nicht ganz zufrieden und bringt in seinen ebenfalls beigefügten Gegenbemerkungen seine Verärgerung bisweilen sehr lebhaft zum Ausdruck. Wir werden auch auf \textsc{Delambres} Bericht und \textsc{Leonellis} Erwiderung eingehen müssen, da beide nun einen Teil des Buches selbst bilden.

Die in der \emph{ersten} Abteilung dargelegte Methode, den Logarithmus jeder vorgegebenen Größe $A$ zu berechnen, beruht auf dem Grundgedanken, diese Größe als Produkt der Form
\[
10^{\mu} a \left(1+\frac{1}{10} b\right)\left(1+\frac{1}{100} c\right)\left(1+\frac{1}{1000} d\right)\ldots
\]
darzustellen, wobei $a$, $b$, $c$, $d\ldots$ einfache ganze Zahlen bezeichnen. Erstens bilden die Logarithmen der einzelnen Faktoren eine abnehmende Folge. Man kann sich mit mehr oder weniger von ihnen begnügen, je nachdem, auf wie viele Dezimalstellen man den Logarithmus des Produkts benötigt. Zweitens kann man alle diese einzelnen Logarithmen in einer ein für alle Mal berechneten Tafel bereithalten. Eine solche Tafel liefert \textsc{Leonelli} hier zunächst für die briggischen Logarithmen auf 20 Dezimalstellen. Sie enthält zuerst die Logarithmen der ganzen Zahlen von 2 bis 9, dann die Logarithmen für alle $1+\frac{1}{10} b$, d.\,h. für 1,1; 1,2; 1,3 bis 1,9, danach für alle $1+\frac{1}{100} c$ usw. Außer den 8 ganzen Zahlen kommen also für jede Ordnung der gebrochenen Zahlen 9 Logarithmen hinzu. Weiter als bis zur 11$^{\mathrm{ten}}$ Ordnung muss die Tafel jedoch nicht ausgedehnt werden, da bei der zwölften die Logarithmen dieselben signifikanten Ziffern wie die der elften haben, und ebenso bei den folgenden. Auf diese Weise umfasst die Tafel nur 107 Logarithmen. Sie genügen, um den Logarithmus jedes Produkts der obigen Form auf 18 oder 19 Ziffern durch bloße Addition zu berechnen. Die 20$^{\mathrm{ste}}$ Stelle bleibt dabei offenbar immer unsicher. Für die hyperbolischen Logarithmen hat \textsc{Leonelli} eine ähnliche Tafel von gleichem Umfang beigefügt.

%
\SourceLeaf{130}
Man sieht leicht, wie sich jede Zahl $A$ in die obige Form bringen lässt. $\mu$ und $a$ ergeben sich sofort. Setzt man dann $A = 10^{\mu} a B$, so ist $b$ die Ziffer an der ersten Dezimalstelle von $B$. Setzt man ferner $B = \left(1+\frac{1}{10} b\right) C$, so ist $c$ die Ziffer an der zweiten Dezimalstelle von $C$ usw. Bei näherer Betrachtung zeigt sich, dass sich $\frac{1}{A}$ noch bequemer in die obige Form bringen lässt, ohne diesen Quotienten tatsächlich zu berechnen. Man setzt dazu nacheinander $10^{\mu} a A = B$, $\left(1+\frac{1}{10} b\right) B = C$ usw., sodass man $B$ aus $A$, $C$ aus $B$ usw. durch Multiplikation erhält, während bei der ersten Methode eine Division nötig ist. \textsc{Leonelli} hat die Rechnung bei beiden Methoden jedoch weiter verkürzt, indem er sie auf ein festes Verfahren zurückgeführt hat. Wer diese Tafeln häufig verwenden möchte, tut gut daran, sich damit vertraut zu machen. Nach einiger Übung wird es gewiss bald gelingen, die nötige Aufmerksamkeit ganz automatisch aufzubringen. Daher halten wir mit \textsc{Leonelli} den Einwand \textsc{Delambres} für voreilig, dass eine ermüdende Aufmerksamkeit nötig sei, wenn man nicht jedes Mal all die überflüssigen Nullen aufschreibt.

Man sieht leicht, dass man auf ähnliche Weise auch $A$ oder $\frac{1}{A}$ in die Form
\[
10^{\mu} a \left(1+\frac{1}{100} b\right)\left(1+\frac{1}{10000} c\right)\ldots
\]
bringen kann, wobei $a$, $b$, $c\ldots$ lauter ganze Zahlen unter 100 bezeichnen. In jedem einzelnen Fall braucht man dann nur halb so viele Glieder. Die Hilfstafel enthält zwar ebenfalls nur halb so viele Ordnungen, aber in jeder 99 Logarithmen, und muss deshalb fast fünfmal so umfangreich sein. \textsc{Leonelli} hat auch eine solche Hilfstafel beigefügt, allerdings nur für die briggischen Logarithmen und nur auf 15 Dezimalstellen. Sie enthält 485 Logarithmen. Es ist schade, dass nicht auch diese Tafel auf 20 Dezimalstellen berechnet ist.

Für die umgekehrte Aufgabe, zu einem gegebenen Logarithmus die Zahl zu finden, eignen sich \textsc{Leonellis} Tafeln ebenso gut. Zerlegt man den gegebenen Logarithmus in seine in den Tafeln enthaltenen Bestandteile, so erhält man die Folge der Faktoren der Zahl. Durch deren Multiplikation, für die sich leicht ein bequemes Verfahren finden lässt, erhält man die Zahl selbst.

%
\SourceLeaf{131}
Wo sieben oder zehn Dezimalstellen ausreichen, sind die gewöhnlichen oder die \textsc{Vlacq}schen, auch von \textsc{Vega} herausgegebenen Tafeln freilich bei Weitem bequemer als die \textsc{Leonelli}schen. Tatsächlich sind jene ausnahmslos selbst für die genauesten astronomischen oder sonstigen auf die physische Welt bezogenen Rechnungen genauer als nötig. Bei analytischen Rechnungen oder bei der erstmaligen Erstellung von Tafeln wünscht man jedoch öfter eine größere Genauigkeit. Sofern man nicht mehr als 13 oder 18 Ziffern verlangt, sind \textsc{Leonellis} Tafeln dafür unstreitig das Brauchbarste und Bequemste.

\textsc{Delambres} Bericht zufolge hat \textsc{Brigg} genau dieselbe Methode in seiner \emph{arithmetica logarithmica} dargestellt und eine ähnliche Hilfstafel auf 14 Dezimalstellen berechnet. Die französischen Geometer selbst haben jedoch nur ein Exemplar dieses seltenen Werkes auftreiben können, in dem gerade dieser Teil fehlte. Das Verdienst der eigenen Erfindung und der eigenen Berechnung bleibt \textsc{Leonelli} also ungeschmälert, und es ist gerecht, ihm besonders für die Berechnung den gebührenden Dank auszusprechen.

Den Zweck der zweiten Abhandlung haben wir oben bereits angegeben. Nun wollen wir sehen, wie \textsc{Leonelli} ihn erreichen will. Er schlägt eine Tafel mit drei Spalten vor. Der Kürze halber wollen wir die zusammengehörigen Einträge dieser drei Spalten mit $P$, $Q$, $R$ bezeichnen und auf \textsc{Leonellis} umständliche und unnötige Terminologie verzichten. Diese Größen sollen so voneinander abhängen, dass, wenn man die Zahl mit dem Logarithmus $P$ mit $x$ bezeichnet,
\[
Q = \log\left(1+\frac{1}{x}\right), \qquad R = \log(1+x)
\]
gilt. Daher ist stets $R = P+Q$. Ferner soll diese Tafel nicht nach $x$, sondern nach $P$ geordnet sein, also soll $P$ gleichmäßig von null bis ins Unendliche wachsen, oder vielmehr so lange, bis $Q$ als verschwindend angesehen werden kann. Der Gebrauch einer solchen Tafel ist leicht zu überblicken. Soll aus $\log a$ und $\log b$ der Logarithmus von $a+b$ bestimmt werden, so geht man unter der Voraussetzung, dass $a$ größer als $b$ ist, mit $\log a - \log b$ in die erste Spalte ein oder setzt diese Differenz $= P$. Dann gilt offenbar
\[
\log(a+b) = Q + \log a = R + \log b.
\]

%
\SourceLeaf{132}
Soll dagegen der Logarithmus der Differenz bestimmt werden, so findet man $\log a - \log b$ in der zweiten oder dritten Spalte, je nachdem, ob diese Differenz kleiner oder größer als $\log 2$ ist. Im ersten Fall, wenn man $\log a - \log b = Q$ setzt, ergibt sich $\log(a-b) = \log b - P = \log a - R$. Im zweiten Fall dagegen, wenn man $\log a - \log b = \log R$ setzt, ist der gesuchte Logarithmus
\[
= \log b + P = \log a - Q.
\]

Es ist sonderbar, dass \textsc{Leonelli} nicht gleich bemerkt hat, wie man den Logarithmus der Differenz auf diese Weise bestimmen kann, wenn die Differenz der Logarithmen kleiner als $\log 2$ ist. In der Schrift selbst gibt er für diesen Fall ein anderes, verwickelteres Verfahren an. Erst der Hinweis auf diesen Mangel im Bericht von \textsc{Delambre} hat ihn auf diese doch so naheliegende Art der Tabellennutzung gebracht. In seinen Bemerkungen zu diesem Bericht erklärt er sie sehr ausführlich.

Wir können \textsc{Leonellis} Gedanken, die logarithmischen Rechnungen durch eine solche Tafel zu erleichtern, insgesamt unsere Zustimmung nicht versagen und halten die tatsächliche Erstellung einer solchen Tafel für wünschenswert. Allem Übrigen, was \textsc{Leonelli} über diesen Gegenstand sagt, können wir jedoch nur wenig Wert beimessen. Seine Erläuterung des Gebrauchs ist für einen so elementaren Gegenstand unnötig weitschweifig. Etwas tiefer gehende Untersuchungen über das Gesetz, nach dem sich die Tafeln und die Differenzen entwickeln, findet man gar nicht, obwohl sie zur Bestimmung des nötigen Umfangs der Tafeln sehr wichtig wären. Es finden sich jedoch einige beiläufige, zum Teil recht verworren formulierte Äußerungen, aus denen man schließen kann, dass \textsc{Leonelli} solche Untersuchungen gar nicht oder ganz fehlerhaft angestellt hat. Dazu gehört z.\,B. die grundfalsche Behauptung, dass, wenn $P$ stets um die Differenz 0,0005 zunimmt und sich dem Wert 6 nähert, die ersten Differenzen von $Q$ nur noch eine oder zwei signifikante Ziffern haben sollen, wenn $Q$ mit 14 Dezimalstellen ausgedrückt wird. Eine einfache Rechnung zeigt, dass diese Differenzen bis dahin mindestens fünf signifikante Ziffern behalten. Noch weniger verschwinden sie, wenn $P$ den Wert 6 übersteigt, sondern erst für $P = 10,7$ werden sie bis auf eine Einheit in der vierzehnten Dezimalstelle abge\SourceLeaf{133}%
%
nommen haben. Bis dahin hätte die Tafel aber mehr als 21000 Einträge. Noch wichtiger ist, dass man die dritten Differenzen keineswegs überall als verschwindend betrachten darf, wie \textsc{Leonelli} meint, der es für ausreichend hält, nur die zweiten zu berücksichtigen. Zu diesem Irrtum scheint ihn die von ihm berechnete Probe vom Anfang der Tafel verleitet zu haben, wo die dritten Differenzen tatsächlich verschwinden. Eine einfache Rechnung zeigt jedoch, dass diese dritten Differenzen im weiteren Verlauf \emph{zunehmen} und durchaus erheblich werden können, wenn man 14 Dezimalstellen angeben und keine kleineren Differenzen bei $P$ als 0,0005 verwenden will. Für $x = 2+\BareRoot{3}$, oder für $P = 0,5719$, wo die dritten Differenzen ihr Maximum erreichen, finden wir unter den genannten Voraussetzungen ihren Wert $= 6377$ Einheiten in der vierzehnten Dezimalstelle. \textsc{Leonelli} käme also bei Weitem nicht mit weniger als 5000 Einträgen aus. Wenn die zweiten Differenzen überall genügen sollen, müsste die Tafel so umfangreich sein, dass ihre Berechnung die Mühe keineswegs lohnen würde. Aber wozu überhaupt vierzehn Dezimalstellen? Rechnungen, die eine solche Genauigkeit erfordern, kommen nur äußerst selten vor. Für einen so seltenen Fall eine doch nicht sehr erhebliche Arbeitsersparnis zu gewinnen, ist von geringem Wert. Bei alltäglichen Rechnungen hingegen, für die sieben Dezimalstellen völlig ausreichen, wäre selbst eine mäßige, aber häufig wiederkehrende Erleichterung der Arbeit durchaus wertvoll. Um auch die nötige Bequemlichkeit zu bieten, müsste die Tafel dann so angelegt sein, dass überall auch die zweiten Differenzen verschwinden. Mit etwas mehr als 15000 Einträgen ließe sich das leicht erreichen. Sie ergäben nur ein schmales Bändchen. Für eine weitere Ausführung ist hier jedoch nicht der Ort.

Ein weiteres Beispiel dafür, wie oberflächlich \textsc{Leonelli} seinen Gegenstand behandelt hat, ist die auf S.\,60 angegebene Formel. Sie soll für einen vorgegebenen Wert von $R$, der zwischen zwei Werten der Tafel liegt, den entsprechenden Wert von $Q$ unter Berücksichtigung der zweiten Differenzen liefern. Diese Formel, deren Herleitung den Übersetzer nach eigenem Eingeständnis so viel vergebliche Mühe gekostet hat, ist ganz falsch. Statt
\[
2\delta(r^{\prime}n - n) \quad \text{sollte nämlich stehen} \quad \frac{(D+d)\delta rn}{d}.
\]
%
\Needspace{17\baselineskip}
\SourceLeaf{134}
\noindent Im Übrigen bemerken wir noch, dass, wenn man die Zahlen der ersten Spalte als die doppelten Logarithmen von Tangenten auffasst, die Zahlen der zweiten und dritten Spalte die doppelten Komplemente der Logarithmen der zugehörigen Sinus und Kosinus sind. Mit den gewöhnlichen trigonometrischen Tafeln kann man den beabsichtigten Zweck daher auf genau dieselbe Weise erreichen wie mit den von \textsc{Leonelli} vorgeschlagenen. Die letztere Tafel erspart allerdings die Division und Multiplikation mit 2, die man mit mäßiger Rechenübung leicht im Kopf ausführt. Außerdem liefert sie bei gleicher Zahl von Dezimalstellen die doppelte Genauigkeit. Es ist sonderbar, dass \textsc{Delambre} diese auf der Beobachtung beruhende Art, die trigonometrischen Tafeln zum selben Zweck zu verwenden, nicht erwähnt, obwohl er eine andere, weit weniger bequeme anführt. \textsc{Leonelli} hat ganz recht, sich darüber zu beschweren, dass man ein solches Verfahren mit dem seinen auf eine Stufe stellen wollte.\par\medskip\begin{center}\rule{.24\linewidth}{.3pt}\end{center}

%

\clearpage\pdfbookmark[1]{Nachlass}{de04-div-135-0}\SourceLeaf{135}

\begin{center}
\textbf{NACHLASS.}
\end{center}

\begin{center}
[I.]
\end{center}

\begin{center}
\textbf{VORSCHRIFTEN, UM DEN LOGARITHMUS DES SINUS EINES
KLEINEN BOGENS ZU FINDEN.}
\end{center}

\[
\log\mathrm{hyp}\sin\varphi = \log\varphi - \tfrac{1}{6}\varphi\varphi - \tfrac{1}{180}\varphi^4 - \tfrac{1}{2835}\varphi^6 - \tfrac{1}{37800}\varphi^8 - \ldots
\]
\[
\log\mathrm{brigg}\sin n^{\prime\prime} = 4{,}6855748.668 + \log n^{\prime\prime} - An^{\prime\prime}n^{\prime\prime};
\]
\[
\log A\ \mathrm{proxime} = -\left\{\!
\!\right\}{,}7692172 + \tfrac{1}{5}n^{\prime\prime}n^{\prime\prime}\left\{A+\tfrac{17}{42}(A-A^{\prime})\right\}.
\]

Damit findet man den Logarithmus bis über $30^{0}$ auf die letzte Ziffer [7. Dezimalstelle] genau.

\[
\log\mathrm{hyp}\cos\varphi = -\tfrac{1}{2}\varphi\varphi - \tfrac{1}{12}\varphi^4 - \tfrac{1}{45}\varphi^6 - \ldots
\]
\[
\log\mathrm{brigg}\cos n^{\prime\prime} = -Bn^{\prime\prime}n^{\prime\prime};
\]
\[
\log B\ \mathrm{proxime}\ = -\left\{\!%
\!\right\}{,}4681872 + \tfrac{7}{10}n^{\prime\prime}n^{\prime\prime}\left\{C-\tfrac{599}{2058}(C-C^{\prime})\right\}. 
\]
%
\clearpage\SourceLeaf{136}
\begin{center}
[II.]

\medskip
\textbf{[INTERPOLATION DER KOTANGENTEN UND KOSEKANTEN KLEINER BÖGEN.]}
\end{center}

Zur Interpolation der Kotangenten und Kosekanten kleiner Bögen sind
folgende Formeln die brauchbarsten:

Wenn die Werte einander wie folgt zugeordnet sind
\begin{center}
\begin{tabular}{cc}
Bögen & Kotangenten (oder Kosekanten) \\
$a$ & $\theta$ \\
$x$ & $y$ \\
$a^{\prime}$ & $\theta^{\prime}$, \\
\end{tabular}
\end{center}
so gilt
\[
\begin{aligned}
\mathrm{I.}\quad x &= a+\frac{(\theta-y)a(a^{\prime}-a)}{(\theta-y)a+(y-\theta^{\prime})a^{\prime}}
=a+\frac{(\theta-y)(a^{\prime}-a)}{\theta-\theta^{\prime}+\dfrac{a^{\prime}-a}{a}(y-\theta^{\prime})}\\[5pt]
&=a^{\prime}-\frac{(y-\theta^{\prime})a^{\prime}(a^{\prime}-a)}{(\theta-y)a+(y-\theta^{\prime})a^{\prime}}
=a^{\prime}-\frac{(y-\theta^{\prime})(a^{\prime}-a)}{\theta-\theta^{\prime}+\dfrac{a^{\prime}-a}{a^{\prime}}(y-\theta)}.
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad y&=\frac{a^{\prime}\theta^{\prime}-a\theta}{a^{\prime}-a}+\frac{(\theta-\theta^{\prime})aa^{\prime}}{(a^{\prime}-a)x}
=\theta-\frac{(\theta-\theta^{\prime})(x-a)a^{\prime}}{(a^{\prime}-a)x}\\[5pt]
&=\theta^{\prime}+\frac{(\theta-\theta^{\prime})(a^{\prime}-x)a}{(a^{\prime}-a)x}\,.
\end{aligned}
\]

Beispiel zu II.\quad Man sucht $\mathrm{cotg}\,0{,}060335$.
\begin{center}\small
\begin{tabular}{r@{\;}r@{\quad}l@{\;}l}
$\theta=$ & $10{,}5259499$ &&\\
$\theta^{\prime}=$ & $10{,}5084181$ &&\\\cline{2-2}
$\theta-\theta^{\prime}=$ & $175318$ & $\log\; .\ .\ .\ .\ .\ .\ .$ & $8{,}2438265-10$\\
$x-a=$ & $0{,}000035$ & $\log\; .\ .\ .\ .\ .\ .\ .$ & $5{,}5440680-10$\\
\multicolumn{2}{r}{$[a^{\prime}=0{,}0604]$} & $\log\; .\ .\ .\ .\ .\ .\ .$ & $8{,}7810369-10$\\
&& $\mathrm{Compl.}\;\log x(a^{\prime}-a)\; .\ .$ & $5{,}2194307$\\\cline{3-4}
\multicolumn{4}{r}{$0{,}00614274\; .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\;7{,}7883621-10$}\\
&$10{,}5259499$&&\\\cline{2-2}
&$10{,}5198072$&&
\end{tabular}
\end{center}
%
\clearpage\SourceLeaf{137}
\begin{center}
[III.]

\medskip
\textbf{MUSTERRECHNUNG, UM AUS $A=p\cos P$, $B=p\sin P$\\
$p$ UND $P$ ZU FINDEN.}
\end{center}

\begin{center}\small
\begin{tabular}{l@{\;}l@{\qquad\hspace{.8em}}l}
$B\; .\ .\ .\ .\ .\ .$ & $9{,}56905\;69225\,n$ &\\
$A\; .\ .\ .\ .\ .\ .$ & $0{,}28523\;04177\,n$ &\\\cmidrule(r{1.4em}){1-2}
$\mathrm{tg}\,P\; .\ .\ .\ .\ .$ & $9{,}28382\;65048$ & $P=190^{0}\,52^{\prime}\,52^{\prime\prime}{,}913567$\\
$\mathrm{tg}\,P^*\; .\ .\ .\ .$ & $9{,}28379\;34121$ & $P^*=190\;52\;50$\\\cmidrule(r{1.4em}){1-2}
$\cos P^*\; .\ .\ .$ & $9{,}99212\;15841\,n$ &\\
& $-11792$ & $5{,}5197322\; .\ .\ .\ .\ .\;3\;30927$\\
$\cos P\; .\ .\ .\ .$ & $9{,}99212\;04049\,n$ & $\underline{9{,}9842419}\; .\ .\ .\ .\;\cos P\cos P^*$\\\cmidrule(r{1.4em}){1-2}
$p\; .\ .\ .\ .\ .\ .\ .$ & $0{,}29311\;00128$ & $5{,}5039741$
\end{tabular}
\end{center}

\begin{center}\small
\GaussNewcommand{\arraystretch}{1.35}
\begin{tabular}{r@{\;}l@{\;}l}
\multirow{2}{*}{$11792\Bigg\{$}&$9{,}2838100\; .\ .\ .\ .\;\BareRoot{(\mathrm{tg}\,P\mathrm{tg}\,P^*)}$&\\
&$\overline{4{,}7877841}$&\multirow{2}{*}{$\Bigg\}\;2^{\prime\prime}{,}913567.$}\\
$\left[-\log\frac{\mathrm{Mod.}}{206264{,}8}\right]=\mathrm{Const.}\; .\ .\ .$&$-4{,}3233592$&
\end{tabular}
\end{center}

\medskip
\begin{center}\textbf{BEMERKUNGEN.}\end{center}

Dass die Anzeige, S. 121--127, von \textsc{Gauss} herrührt, geht aus einem Briefe von
\textsc{Gauss} an \textsc{Olbers} vom 3. Dezember 1808 hervor. Darin heißt es:

\begin{quotation}\itshape
„So wünschte ich z. B. sehr, dass eine solche Tafel, wie sie \textup{\textsc{Leonelli}}
vorgeschlagen hat (meine Anzeige: Hallische L.Z. 1808 vom 12. Febr.), ausgeführt würde.
Für nur 5 Dezimalstellen habe ich selbst einmal einen Anfang gemacht. Bei solchen
Rechnungen, bei denen sehr viele Logarithmen von Summen oder Differenzen gesucht
werden (wie z. B. bei meiner Methode zur Berechnung der Störungen), würde eine
solche Tafel eine bedeutende Erleichterung geben«.
\end{quotation}

Die Notiz [I.] ist einem Handbuch entnommen. [II.] und [III.] finden sich auf Blättern,
die den Büchern der \textsc{Gauss}-Bibliothek: \textsc{Hobert} und \textsc{Ideler},
Trigonometrische Tafeln, und \textsc{Vega}, Thesaurus Logarithmorum, angeheftet sind.
\hfill \textsc{Börsch, Krüger}.

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\HistoricalNote}[3]{\begingroup\GaussNewcommand{\thefootnote}{#1}\footnotemark\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\providecommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Wahrscheinlichkeitsrechnung}{de05-div-138-0}\hypertarget{de05-div-138-0}{}\zlabel{de05-div-138-0}\SourceLeaf{138}
\thispagestyle{empty}
\vspace*{.27\textheight}
\begin{center}
{\Large WAHRSCHEINLICHKEITSRECHNUNG.}\par\bigskip
NACHTRÄGE ZU BAND IV.
\end{center}
\clearpage
%
\pdfbookmark[1]{Nachlass und Briefwechsel I}{de05-div-140-0}\SourceLeaf{140}
\begin{center}
NACHLASS UND BRIEFWECHSEL.
\end{center}

\begin{center}
[I.]
\end{center}

\begin{center}
[AUFGABE AUS DER WAHRSCHEINLICHKEITSRECHNUNG.]
\end{center}

\bigskip
\hrule
\bigskip

Es sei $\mu$ die Wahrscheinlichkeit eines bestimmten Erfolges $E$ aus einem
einfachen Versuch, mithin $1-\mu$ die Wahrscheinlichkeit des Ausbleibens dieses
Erfolges.

Die Wahrscheinlichkeit, dass unter $n$ voneinander unabhängigen Versuchen $k$
den Erfolg $E$ geben, ist

\[
\frac{n(n-1)(n-2)....(n-k+1)}{1.2.3....k}(1-\mu)^{n-k}\mu^k = \varphi k.
\]

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lllllcl}
Der & mittlere & Wert & von & $k$ & ist & $n\mu$, \\
» & » & » & » & $k(k-1)$ & » & $n(n-1)\mu\mu$, \\
» & » & » & » & $k(k-1)(k-2)$ & » & $n(n-1)(n-2)\mu^3$, \\
\multicolumn{7}{c}{und\,so\,weiter}\\
» & » & » & » & $(k-n\mu)^2$ & » & $n\mu(1-\mu)$. \\
\end{tabular}
\end{center}

\bigskip
\hrule
%
\clearpage
\pdfbookmark[1]{II. Aufgabe}{de05-div-141-0}\SourceLeaf{141}
\begin{center}
[II.]
\end{center}

\begin{center}
AUFGABE.
\end{center}

\bigskip
\hrule
\bigskip

Es sind $p$ Plätze vorhanden, auf welchen $m$ Gegenstände verteilt werden,
ganz nach Zufall, wobei angenommen wird, für jeden Gegenstand habe jeder
Platz gleiche Wahrscheinlichkeit.

Die Wahrscheinlichkeit, dass die Anzahl der so besetzten Plätze $= m-n$
sein werde, bezeichnen wir mit $(m,n)$ und setzen $\dfrac{1}{p}=x$.

Man hat dann:

\[
\begin{array}{l}
(2,0) = 1-x \\
(2,1) = x \\
(3,0) = (1-x)(1-2x) \\
(3,1) = 3x(1-x) \\
(3,2) = xx \\
(4,0) = (1-x)(1-2x)(1-3x) \\
(4,1) = 6x(1-x)(1-2x) \\
(4,2) = 7xx(1-x) \\
(4,3) = x^3 \\
(5,0) = (1-x)(1-2x)(1-3x)(1-4x) \\
(5,1) = 10x(1-x)(1-2x)(1-3x) \\
(5,2) = 25xx(1-x)(1-2x) \\
(5,3) = 15x^3(1-x) \\
(5,4) = x^4.
\end{array}
\]
\begin{center}
Koeffizienten für die folgenden Werte\\
von $m$:

\smallskip
\begin{tabular}{c||c|c|c|c|c}
$n$ & 5 & 6 & 7 & 8 & 9 \\ \hline\hline
0 & 1 & 1 & 1 & 1 & 1 \\ \hline
1 & 10 & 15 & 21 & 28 & 36 \\ \hline
2 & 25 & 65 & 140 & 266 & 462 \\ \hline
3 & 15 & 90 & 350 & 1050 & 2646 \\ \hline
4 & 1 & 31 & 301 & 1701 & 6951 \\ \hline
5 & & 1 & 63 & 966 & 7770 \\ \hline
6 & & & 1 & 127 & 3025 \\ \hline
7 & & & & 1 & 255 \\ \hline
8 & & & & & 1 \\
\end{tabular}

\end{center}
%
\clearpage
\SourceLeaf{142}
Es ist der mittlere Wert von $n$ [für $m=5$ und $6$]

\[
(5,1)+2(5,2)+3(5,3)+4(5,4)
\]
\[
= 10x-10xx+5x^3-x^4,
\]
\[
(6,1)+2(6,2)+3(6,3)+4(6,4)+5(6,5)
\]
\[
= 15x-20xx+15x^3-6x^4+x^5
\]

und allgemein

\[
(m,1)+2(m,2)+3(m,3)+\cdots = \frac{(1-x)^m-(1-mx)}{x}.
\]

Bezeichnet man die Zahlenkoeffizienten zum Beispiel von $(8,5)$ mit
$C^{8.5}$, so ist z.\,B. $3C^{8.5}+C^{8.6}=C^{9.6}$,
[und allgemein

\[
(m-n)C^{m.n}+C^{m.n+1}=C^{m+1.n+1}.
\]

Ferner ist] allgemein

\[
(m-n)x(m,n)+(1-(m-n-1)x)(m,n+1)=(m+1,n+1).
\]

Hieraus folgt leicht, wenn man

\[
(m,1)+2(m,2)+3(m,3)+4(m,4)+\cdots = S_m
\]

setzt, und sich erinnert, dass

\[
(m,0)+(m,1)+(m,2)+(m,3)+\cdots = 1
\]

ist,

\[
S_{m+1} = (1-x)S_m+mx,
\]

und daraus der oben angegebene Wert

\[
\frac{(1-x)^m-(1-mx)}{x}.
\]

\bigskip
\hrule
%
\clearpage
\pdfbookmark[1]{III. Zur Entdeckung der Methode der kleinsten Quadrate}{de05-div-143-0}\SourceLeaf{143}
\begin{center}
[III.]

{[ZUR GESCHICHTE DER ENTDECKUNG DER METHODE DER\\
KLEINSTEN QUADRATE.]}
\end{center}

\begin{center}
Allgemeine Geographische Ephemeriden. Herausgegeben von F.\ \textsc{von Zach}.\\
Vierter Band. 4. Stück. Oktober 1799. S.\,378. Weimar, 1799.
\end{center}

Erlauben Sie, dass ich einen im Juli-St.\ der A.\,G.\,E. bemerkten Druckfehler anzeige. S.\,xxxv der Einleitung, bei der Angabe des Bogens zwischen dem Panthéon und Évaux, muss statt 76545,74 stehen 76145,74. Die Summe ist richtig, und der Fehler kann auf kein anderes als dieses Stück fallen\HistoricalNote{*)}{*)}{Dieser Druckfehler hat seine Richtigkeit, und ist auch aus dem beigesetzten Dezimalgrad $2^{\SourceUncertain{0}{\circ,o}}\!,66868$ zu erkennen. v.\,Z.}. Ich entdeckte diesen Fehler, indem ich meine Methode, von der ich Ihnen eine Probe gegeben habe\HistoricalNote{**)}{**)}{Hiervon ein andermal. v.\,Z.}, anwandte, um bloß aus diesen vier gemessenen Stücken die Ellipse zu bestimmen, und $\frac{1}{150}$ Abplattung fand; nach Verbesserung jenes Fehlers fand ich $\frac{1}{187}$, und den ganzen Quadranten 2565006 Modulen (nämlich ohne Rücksicht auf den Grad in Peru). Der Unterschied von $\frac{1}{150}$ und $\frac{1}{187}$ ist in diesem Falle eben nicht erheblich, da die Endpunkte zu nahe liegen.

\bigskip
\noindent Braunschweig, den 24. Aug.\ 1799. \hfill C.\,F.\,\textsc{Gauss}.

%
\clearpage
\SourceLeaf{144}
\begin{center}
Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde. Herausgegeben von F.\ \textsc{von Zach}.\\
Erster Band. S.\,193. Gotha, 1800.
\end{center}

\begin{center}
\textls{Verbesserungen zum IV. Band der Allg.\ Geogr.\ Ephemer.}
\end{center}

\begin{center}
. . . . . . . . . .
\end{center}

Ebendaselbst S.\,378 Nr.\,3 Zeile 9 statt $\frac{1}{150}$ Abplattung muss es heißen $\frac{1}{50}$ Abplattung. Zeile 12 statt der Worte »\emph{Der Unterschied von $\frac{1}{150}$ und $\frac{1}{187}$ ist in diesem Falle eben nicht erheblich}« kann man zu mehrerer Verständlichkeit folgendes setzen »\emph{Der Unterschied von $\frac{1}{150}$, [welche Abplattung] die Französischen Grad-Messer (A.\,G.\,E. IV.\,B.\ S.\,XXXVII der Einleitung und S.\,42) und $\frac{1}{187}$, die ich gefunden habe, ist in diesem Falle eben nicht erheblich}«.

\bigskip
\begin{center}
[\textsc{Schumacher} \emph{an} \textsc{Gauss}. \emph{Altona, 30. November 1831.}]
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

\{Ich glaube Ihnen schon einmal gesagt zu haben, dass \textsc{Zach} in den Geographischen Ephemeriden (1799, Oktober.\ p.\,378) einen Brief von Ihnen hat abdrucken lassen, in dem Sie offenbar die Methode der kleinsten Quadrate erwähnen, die Sie also damals schon \textsc{Zach} mitgeteilt haben. Sie sprechen von der französischen Gradmessung:

\begin{quote}
»Ich entdeckte diesen Fehler, indem ich meine Methode, von der ich \textls{Ihnen eine Probe gegeben habe}, anwandte« und\,so\,weiter.
\end{quote}

\textsc{Zach} bemerkt dabei: »Hiervon ein andermal«, das andere Mal ist aber nie gekommen. Da Sie die Resultate Ihrer Rechnung geben, so scheint es mir, ist es leicht zu zeigen, dass diese durch die Methode der kleinsten Quadrate abgeleitet sind. \textsc{Zach} lebt zudem noch, und hat gewiss Ihren Brief aufgehoben. Finden Sie es nicht der Mühe wert, endlich die Sache einmal, selbst gegen die mir vor allen widerlichen \textls{höflichen} Zweifel der Franzosen, unwidersprechlich abzumachen?\}

\begin{center}
. . . . . . . . . . . . .
\end{center}
%
\clearpage
\SourceLeaf{145}
\begin{center}
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 3. Dezember 1831.
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

Die von Ihnen erwähnte Stelle in \textsc{Zachs} A.\,G.\,E. ist mir wohlbekannt. Die dort erwähnte Anwendung der M. der kl. Q. betrifft einen früher in derselben Zeitschrift abgedruckten Auszug aus \textsc{Ulugh Beighs} Zeitgleichungstafel, die zu manchen ganz kuriosen Ergebnissen geführt hatte. Diese Ergebnisse hatte ich \textsc{Zach} mit der Bemerkung mitgeteilt, dass ich dabei eine mir eigene, seit Jahren gebrauchte Methode benutzt habe, um Größen, die mit zufälligen Fehlern behaftet sind, auf willkürfreie und konsequente Weise zu kombinieren, ohne ihm jedoch das Wesen der Methode selbst mitzuteilen. Ich glaube, Ihnen schon einmal geschrieben zu haben, dass ich auf keinen Fall diese Stelle hervorheben werde, in der die Methode zum ersten Mal öffentlich angedeutet ist, und auch nicht wünsche, dass einer meiner Freunde es mit meiner Zustimmung tut. Das hieße \textls{anerkennen, als bedürfe} meine Angabe (Theoria Motus Corporum Coelestium), dass ich seit 1794 diese Methode vielfach gebraucht habe, einer Rechtfertigung, und dazu werde ich mich nie bereitfinden. Als \textsc{Olbers} bezeugte\HistoricalNote{[*)]}{[*)}{In seiner Abhandlung: Über den veränderlichen Stern im Halse des Schwans; v.\,\textsc{Lindenau} und \textsc{Bohnenberger}, Zeitschrift für Astronomie. Band II. Seite 192. September-Oktober 1816.]}, dass ich ihm 1802\HistoricalNote{[**)]}{[**)}{Sollte heißen »1803«.]} die ganze Methode mitgeteilt habe, war dies zwar gut gemeint. Hätte er mich aber vorher gefragt, so hätte ich es aufs Entschiedenste missbilligt.

\begin{center}
. . . . . . . . . . . . . . .
\end{center}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Braunschweig, 30. Juli 1806.
\end{center}

\begin{center}
. . . . . . . . . . .
\end{center}

Herr\ \textsc{von Zach} schreibt mir noch, dass Sie sich zur Besprechung von \textsc{Legendres} Werk über die Kometenbahnen erboten hätten. Mit Vergnügen werde ich Ihnen also das mir von Herrn\ \textsc{von Zach} zugeschickte Exemplar nach Bremen
%
\SourceLeaf{146}
senden, doch erlauben Sie wohl, dass ich es noch einige Wochen behalte. Beim ersten Durchblättern scheint es mir sehr viel Schönes zu enthalten. Vieles von dem, was ich in meiner Methode besonders in ihrer ersten Gestalt an Eigentümlichem hatte, finde ich auch in diesem Buch wieder. Es scheint mein Schicksal zu sein, fast in allen meinen theoretischen Arbeiten mit \textsc{Legendre} zu konkurrieren. So in der höheren Arithmetik, in den Untersuchungen über transzendente Funktionen, die mit der Rektifikation der Ellipse zusammenhängen, bei den ersten Grundlagen der Geometrie und nun wieder hier. So ist z.\,B.\ auch das von mir seit 1794 gebrauchte Prinzip, dass man, um mehrere Größen, die man nicht alle genau darstellen kann, möglichst gut darzustellen, die Summe der Quadrate zu einem Minimum machen muss, auch in \textsc{Legendres} Werk angewandt und recht wacker ausgeführt.

\begin{center}
. . . . . . . . . . . . .
\end{center}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 4. Oktober 1809.
\end{center}

. . . . . . . . . Erinnern Sie sich wohl noch, liebster Freund, dass ich bei meinem ersten Aufenthalt in Bremen 1803 mit Ihnen über das Prinzip gesprochen habe, das ich benutzte, um Beobachtungen so genau wie möglich darzustellen, dass nämlich bei gleichem Wert der Beobachtungen die Summe der Quadrate der Differenzen ein Kleinstes sein muss? Dass wir darüber 1804 in Rehburg gesprochen haben, davon sind mir noch alle Umstände gegenwärtig. Es liegt mir daran, dies zu wissen. Über den Grund der Frage ein andermal.

\begin{center}
. . . . . . . . . . . . . . .
\end{center}
%
\clearpage
\SourceLeaf{147}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 24. Januar 1812.
\end{center}

\noindent . . . . . . . . . . . Herr\ \textsc{Delambre} soll, wie ich höre, im französischen\ Moniteur in seiner Art eine sehr weitschweifige Chrie über die moindres carrés gegeben haben. Ich lese den Moniteur nicht, der auch nur in jährlichen Lieferungen hierher kommt. Vielleicht finden Sie einmal Gelegenheit, \textls{öffentlich} zu bezeugen, dass ich Ihnen schon bei unserer ersten persönlichen Begegnung im Jahr 1803 die Hauptpunkte davon dargelegt habe. Unter meinen Papieren finde ich, dass ich im Juni 1798, als ich jene Methode bereits \textls{lange} angewandt hatte, zuerst \textsc{Laplaces} Methode gesehen und ihre Unvereinbarkeit mit den Grundsätzen der Wahrscheinlichkeitsrechnung in einem kurzen Notizjournal\HistoricalNote{[*)]}{[*)}{In dem bereits auf Seite 20 erwähnten Tagebuch von \textsc{Gauss} findet sich aus dem Jahr 1798 die Notiz: »\emph{Calculus probabilitatis contra La Place defensus. Gott. Jun. 17}«.]} über meine mathematischen Beschäftigungen festgehalten habe. Im Herbst 1802 habe ich die \textsc{viii}\textsuperscript{ten} Ceres-Elemente in meinem astronomischen Entwurfsbuch eingetragen, nachdem ich sie nach der Methode der kleinsten Quadrate gefunden hatte. Die Papiere, in denen ich in früheren Jahren, z.\,B.\ im Frühjahr 1799, jene Methode auf \textsc{Ulugh Beighs} Zeitgleichungstafel angewandt habe, sind verloren gegangen. Das Einzige, worüber man sich wundern kann, ist, dass dieses Prinzip, das sich so leicht von selbst darbietet, dass man auf den Gedanken allein gar keinen besonderen Wert legen kann, nicht schon 50 oder 100 Jahre früher von anderen, z.\,B.\ von \textsc{Euler} oder \textsc{Lambert} oder \textsc{Halley} oder \textsc{Tobias Mayer}, angewandt worden ist. Doch es kann ja sehr wohl sein, dass z.\,B.\ letzterer so etwas angewandt hat, ohne es zu verkünden, so wie jeder Rechner sich notwendigerweise selbst eine Menge Vorteile und Methoden verschafft, die er nur gelegentlich mündlich weitergibt.

\noindent . . . . . . . . . . . . .

%
\clearpage
\SourceLeaf{148}
\begin{center}
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 6. Juli 1840.
\end{center}

\noindent . . . . . . . . . . .

Sie wissen, dass ich selbst auf das von mir seit 1794 gebrauchte Verfahren, dem später der Name Méthode des moindres quarrés gegeben wurde, niemals großen Wert gelegt habe. Verstehen Sie mich recht. Ich meine damit nicht den großen Nutzen, den das Verfahren bringt. Der ist klar genug, aber danach beurteile ich die Dinge nicht. Ich legte vielmehr deshalb oder insofern wenig Wert darauf, als mir der Gedanke von Anfang an so natürlich erschien und so außerordentlich nahe lag, dass ich nicht im Geringsten daran zweifelte, viele Menschen, die mit Zahlenrechnungen zu tun hatten, müssten von selbst auf einen solchen Kunstgriff gekommen sein und ihn gebraucht haben, ohne es deswegen der Mühe wert zu halten, um eine so natürliche Sache viel Aufhebens zu machen. Vor allem fiel mir \textsc{Tobias Mayer} ein, und ich erinnere mich sehr bestimmt, dass ich \textls{oft}, wenn ich mit anderen über meine Methode sprach (wie es z.\,B.\ während meiner Studienzeit 1795--1798 tatsächlich vielfach geschah), geäußert habe, ich wolle die allergrößte Wette eingehen, dass \textsc{Tobias Mayer} bei seinen Rechnungen dieselbe Methode schon gebraucht habe. Jetzt weiß ich aus jenen Papieren, dass ich jene Wette \textls{verloren} hätte. In der Tat enthalten sie Eliminationen, z.\,B.\ von 3 unbekannten Größen aus 4 oder 5 Gleichungen, doch so, wie der gewöhnlichste Rechner sie ausführen würde, ohne jede Spur irgendeiner feineren Kunst.

\noindent . . . . . . . . . . . .

%
\clearpage
\pdfbookmark[1]{IV. Kritische Bemerkungen zur Methode der kleinsten Quadrate}{de05-div-149-0}\SourceLeaf{149}
\begin{center}
[IV.]

{\large [KRITISCHE BEMERKUNGEN ZUR METHODE DER KLEINSTEN QUADRATE.]}
\end{center}

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 22. Februar 1819.
\end{center}

\noindent . . . . . . . . . . . Auch beschäftige ich mich gerade mit einer neuen Begründung der sogenannten Methode der kleinsten Quadrate. Meine erste Begründung setzt voraus, dass die Wahrscheinlichkeit des Beobachtungsfehlers $x$ durch $e^{-hhxx}$ dargestellt wird. Dann liefert jene Methode mit aller Strenge und in allen Fällen die wahrscheinlichsten Ergebnisse. Ist das Fehlergesetz unbekannt, so ist es \textls{unmöglich}, die wahrscheinlichsten Ergebnisse aus \textls{bereits gemachten} Beobachtungen anzugeben. \textsc{Laplace} hat die Sache von einer anderen Seite betrachtet und ein Prinzip gewählt, das ebenfalls zur\,Methode\,der\,kleinsten\ Quadrate führt\HistoricalNote{*)}{*)}{Und zwar unabhängig vom Fehlergesetz.}, wenn die Anzahl der Beobachtungen unendlich groß ist. Bei einer mäßigen Anzahl von Beobachtungen bleibt man dagegen völlig im Dunkeln, wenn das Fehlergesetz unbekannt ist. Selbst \textsc{Laplace} weiß für diesen Fall nichts Besseres zu sagen, als dass man auch hier die Methode\ der kleinsten\ Quadrate anwenden möge, weil sie ein bequemes Rechnen ermöglicht. Ich habe nun gefunden, dass man bei der Wahl eines etwas anderen Prinzips als desjenigen von \textsc{Laplace} (eines Prinzips, bei dem \textls{niemand} bestreiten kann, dass wir es mit mindestens ebenso viel Recht annehmen dürfen wie das von \textsc{Laplace}, und das meines Erachtens \textls{jeder Unvoreingenommene} für natürlicher erklären muss als das von \textsc{Laplace}), alle jene\space%
%
\SourceLeaf{150}Vorteile vereint erhält. Die\,Methode\,der\,kleinsten\ Quadrate erweist sich in allen Fällen und bei jedem Fehlergesetz als die absolut vorteilhafteste. Der Vergleich der Genauigkeit der Ergebnisse mit der der Beobachtungen, den ich in meiner Theoria auf das Fehlergesetz $e^{-hhxx}$ gegründet hatte, bleibt allgemein gültig. Zugleich hat man den Vorteil, dass sich alles durch sehr klare und einfache analytische Entwicklungen beweisen und lösen lässt. Das scheint beim Prinzip und bei der Behandlung von \textsc{Laplace} keineswegs der Fall zu sein. Insbesondere scheint die Verallgemeinerung seines Schlusses von 2 unbekannten Größen auf eine beliebige Anzahl noch nicht hinreichend einleuchtend zu sein.

\noindent . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 2. Februar 1825.
\end{center}

\noindent . . . . . . . . . . Die sogenannten wahrscheinlichen Fehler würde ich eigentlich ganz verwerfen, da sie von einer Hypothese abhängen. Man kann sie jedoch berechnen, indem man die mittleren Fehler mit 0,6744897 multipliziert.

\noindent . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 15. März 1827.
\end{center}

\noindent Ich bin Ihnen sehr verbunden, mein liebster Freund, dass Sie mir die drei Hefte des Philosophical Magazine freundlicherweise geschickt haben. Ich habe die Aufsätze von \textsc{Ivory} durchgesehen und müsste sagen, dass sie mich sehr befremden, wenn ich nicht bereits durch die Abhandlung in den Philosophical Transactions (1824), die ich in meinem letzten Brief erwähnte, darauf vorbereitet gewesen wäre. Ich habe Herrn I.\ seit Langem als scharfsinnigen Mathematiker mit großem Geschick im Rechnen geschätzt. Von \textls{diesem} Urteil gehe ich auch jetzt nicht ab. Im Hauptpunkt der erwähnten Abhandlung vermisse ich allerdings den logischen\space%
%
\SourceLeaf{151}Zusammenhang und erkenne darin nichts weiter als eine bloße Petitio principii. Sie werden mich richtig verstehen. Ich lege wenig Wert auf eine streng logische Formulierung, die in Schriften für Männer und Kenner oft nur Pedanterie wäre. Der streng logische Zusammenhang muss sich aber überall nachweisen lassen, wenn es verlangt wird. Das ist eine unerlässliche Bedingung eines guten Vortrags. Wenn ich einen Mathematiker sehr hoch schätze und in dieser Hinsicht etwas vermisse, denke ich immer zuerst, dass es \textls{nur} an der Darstellung liegt, und nehme nur ungern an, dass der Gedanke selbst leer ist. Bei den drei Aufsätzen von Herrn \textsc{Ivory} bin ich leider dazu gezwungen.

Die Abhandlung über die kleinsten Quadrate ist wirklich unter aller Kritik. Welche Verworrenheit, Unklarheit und welcher völlige Mangel an logischer Schlüssigkeit! Darüber könnte man noch hinwegsehen, wenn tatsächlich ein wirklicher Gedanke zugrunde läge. Das ist aber keineswegs der Fall. Wie ist es möglich, dass man uns das Geschwätz auf S. 163 und 164 als einen \textls{proof} that this principle leads \textls{necessarily} to the method of the least squares anpreist!

Tatsächlich folgt daraus keineswegs die \textls{Notwendigkeit} der Methode der kleinsten Quadrate. Man kann das Ganze\HistoricalNote{*)}{*)}{Natürlich mit Ausnahme der Folgerung, dass $\varepsilon\varepsilon+\varepsilon^{\prime}\varepsilon^{\prime}+\varepsilon^{\prime\prime}\varepsilon^{\prime\prime}+\cdots$ ein Minimum wird. Aber genau das soll ja bewiesen werden und kein \textls{Axiom} sein.} auf \textls{jede beliebige} andere Behandlung der gegebenen Gleichungen anwenden. Man könnte sie zum Beispiel, statt sie mit $a$, $a^{\prime}$, $a^{\prime\prime}$ zu multiplizieren, mit irgendeiner Potenz dieser Koeffizienten multiplizieren oder auch durch sie dividieren. Die Abhandlung scheint tatsächlich im Halbschlaf geschrieben worden zu sein. Sie ersparen es mir wohl, noch weitere einzelne Stellen herauszugreifen, die Ihnen sofort selbst auffallen werden, sofern Sie nicht von der vorgefassten Meinung ausgehen, dass irgendetwas daran ist.

Der andere Aufsatz über die Pendellängen scheint mir kaum besser. Die Einwände, die er gegen die Anwendung der Methode der kleinsten Quadrate erhebt, zeigen nur, dass ihr Geist Herrn I. völlig fremd ist. Ich finde, dass Herr \textsc{Sabine} diese Methode im Wesentlichen ganz richtig angewandt hat (— die Art der Anwendung ist allerdings nicht die zweckmäßigste, und unter uns gesagt hatte ich eigentlich auch \textsc{Sabine}, \textsc{Paucker} und \textsc{Muncke} in der neuen Ausgabe von \textsc{Gehler} bei meiner
%
\SourceLeaf{152}
Anmerkung in den A. N. Nr. 110, S. 230\HistoricalNote{[*)]}{[*)}{Vgl. Band VI, S. 457.]}, im Sinn —). Er hat jedoch den zu erwartenden mittleren Fehler der Ergebnisse nicht mitberechnet. Außerdem erweckt er durch einen Umstand, den Herr \textsc{Ivory} zu Recht kritisiert, den Anschein einer viel größeren Genauigkeit der Endergebnisse, als sie wirklich haben. Er stellt nämlich die verschiedenen Ergebnisse aus verschiedenen Kombinationen zusammen, wobei seine Beobachtungen in der Nähe des Äquators stets einen überwiegenden Einfluss behalten müssen. Tatsächlich ähnelt das in gewissem Maß, wenn auch bei Weitem nicht im gleichen Umfang, dem Vorgehen des verstorbenen \textsc{Ende}, der zuweilen Polhöhen nach der Methode von \textsc{Douwes} bestimmte. Dabei verband er immer \textls{dieselbe} Höhe um die Mittagszeit mit \textls{verschiedenen} weit davon entfernten Höhen und erhielt dann Ergebnisse, die innerhalb von $0^{\prime\prime},01$ übereinstimmten.

Auch diesen Aufsatz von \textsc{Ivory} kann man ebenso schwer Punkt für Punkt widerlegen, da ihm die logische Ordnung ebenso sehr fehlt. Ich finde darin nicht den geringsten Grund gegen die Zweckmäßigkeit der Methode der kleinsten Quadrate. Was soll man aber zu dem Verfahren sagen, das \textsc{Ivory} stattdessen anwenden will, indem er die kürzeste Pendellänge mit vielen in großer Breite kombiniert? Das ist eines verständigen Mathematikers ganz unwürdig und eigentlich das Verfahren von \textsc{Ende}\HistoricalNote{[**)]}{[**)}{Die vorstehende Kritik bezieht sich auf folgende Arbeiten von J. \textsc{Ivory}:
\par\hangindent1.5em 1. On the method of least squares. Phil. Mag. (Tilloch), \textsc{lxviii}, 1826, S. 161—165.
\par\hangindent1.5em 2. On the Ellipticity of the Earth, as deduced from Experiments made with the Pendulum. Phil. Mag. (Tilloch), \textsc{lxviii}, 1826, S. 3—10, 92—101, 241—245, 246—251, 321—326, 350—353.]}. . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} an \textsc{Encke}. Göttingen, 23. August 1831.\end{center}

. . . . . . . . . . . . . .

Mit Interesse habe ich Ihrem Brief entnommen, welchen Weg Sie eingeschlagen haben, um die Verwendung des arithmetischen Mittels zu rechtfertigen. Ich finde diesen Weg sehr überzeugend, sofern die Frage, was zu tun ist, ganz unabhängig von allen Überlegungen der\space%
%
\SourceLeaf{153}Wahrscheinlichkeitsrechnung beantwortet werden soll. Nur kann ich kaum einräumen, das, was man auf diese Weise erhält, den \textls{wahrscheinlichsten} Wert zu nennen. Die Aufgabe, den wahrscheinlichsten Wert zu finden, ist tatsächlich mathematisch ganz bestimmt. Ihrer Natur nach setzt sie jedoch die Kenntnis des Fehlergesetzes voraus und führt \textls{nur} in dem einzigen Fall zu den arithmetischen Mitteln, in dem das Gesetz durch die Form $e^{-kkxx}$ ausgedrückt wird. Allgemein gesprochen ist die Wahrscheinlichkeit des wahrscheinlichsten Werts ebenfalls nur unendlich klein. Wenn $a$ der wahrscheinlichste Wert einer \textls{stetigen} Gesamtheit ist, bedeutet dies im Grunde nur, dass

\Needspace{7\baselineskip}
\begin{quote}
die Wahrscheinlichkeit, dass der wahre Wert zwischen $a-\omega$ und $a+\omega$ liegt, größer ist als die Wahrscheinlichkeit, dass der wahre Wert zwischen irgendeinem anderen Paar gleich weit auseinanderliegender Grenzen liegt, sofern $\omega$ unendlich klein ist.
\end{quote}

Genau betrachtet ist aber gerade deshalb ein solcher wahrscheinlichster Wert praktisch nur von geringem Interesse, weit weniger als derjenige Wert, bei dem der zu befürchtende Irrtum im Durchschnitt am wenigsten schädlich ist. Daher habe ich, abgesehen von anderen, freilich ebenso wichtigen oder noch viel wichtigeren Gründen, dieses zweite Prinzip vorgezogen, das mit dem ersten keinesfalls verwechselt werden darf.

. . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} an \textsc{Bessel}. Göttingen, 28. Februar 1839.\end{center}

. . . . . . . . . . . . . . . .

Ihren Aufsatz in den Astronomischen Nachrichten darüber, wie sich das Wahrscheinlichkeitsgesetz für Beobachtungsfehler aus zusammengesetzten Quellen der Formel $e^{-\frac{xx}{hh}}$ annähert, habe ich mit großem Interesse gelesen. Offen gesagt galt dieses Interesse weniger der Sache selbst als Ihrer Darstellung. Mit der Sache bin ich seit vielen Jahren vertraut, doch bin ich selbst nie dazu gekommen, die Entwicklung vollständig auszuführen.

%
\SourceLeaf{154}
Dass ich die in der Theoria Motus Corporum Coelestium für die Methode der kleinsten Quadrate verwendete Metaphysik später aufgegeben habe, geschah vor allem auch aus einem Grund, den ich selbst öffentlich nicht erwähnt habe. Ich halte es in jeder Hinsicht für weniger wichtig, denjenigen Wert einer unbekannten Größe zu ermitteln, dessen Wahrscheinlichkeit am größten ist, da sie doch immer nur unendlich klein bleibt. Wichtiger ist derjenige Wert, mit dem man sich auf das am wenigsten nachteilige Spiel einlässt. Oder anders gesagt, wenn $fa$ die Wahrscheinlichkeit des Werts $a$ für die Unbekannte $x$ bezeichnet, kommt es weniger darauf an, dass $fa$ ein Maximum wird, als darauf, dass $\int fx \cdot F(x-a)\,dx$, erstreckt über alle möglichen Werte von $x$, ein Minimum wird. Dabei wählt man für $F$ eine Funktion, die immer positiv ist und bei größeren Argumenten in geeigneter Weise immer größer wird. Die Wahl des Quadrats ist rein willkürlich, und diese Willkür liegt in der Natur der Sache. Ohne die bekannten außerordentlich großen Vorteile der Wahl des Quadrats könnte man jede andere Funktion wählen, die diesen Bedingungen genügt. In ganz besonderen Fällen tut man dies auch. Ich weiß aber nicht, ob ich hinreichend klar ausgedrückt habe, was ich mit dieser Unterscheidung eigentlich meine, und bitte andernfalls um freundliche Nachsicht.

. . . . . . . . . . . . . . . .

\Needspace{6\baselineskip}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 25. November 1844.\end{center}

. . . . . . . . . . . .

Beim mündlichen Vortrag über die Methode der kleinsten Quadrate pflege ich genau den umgekehrten Weg von dem einzuschlagen, der für eine gedruckte Abhandlung sinnvoll ist. Ich lehre nämlich \textls{zuerst}, wie man sie anwendet, und gehe je nach den Umständen mehr oder weniger auf die feineren Kunstgriffe ein. Erst dann behandle ich, soweit noch Zeit dafür bleibt, die verschiedenen Begründungsarten,
%
\SourceLeaf{155}
deren Studium erst für denjenigen von lebhaftem Interesse sein kann, der
die Methoden bereits anzuwenden versteht. Ich pflege drei Begründungsarten
vorzutragen.

\begin{enumerate}
\item[1)] eine, die allein auf Zweckmäßigkeitsüberlegungen beruht und sich leicht und sehr
einleuchtend darlegen lässt,
\item[2)] die in der Th. M. C. C. gelehrte Art der Verbindung mit der
Wahrscheinlichkeitsrechnung,
\item[3)] die davon \textls{völlig verschiedene}, in der Theoria Combinationis
Observationum dargelegte Art der Verbindung mit der Wahrscheinlichkeitsrechnung.
Sie ist nach meiner Überzeugung die einzig
zulässige.
\end{enumerate}

Für jeden, dem diese Lehre noch ganz unbekannt ist, halte ich diese
Reihenfolge für die zweckmäßigste. Darstellungen anderer kenne ich aber
keine, die ich empfehlen könnte. Was aber No. 1) betrifft, so kann Herr
\textsc{Warensdorf} dies aus unzähligen Büchern lernen (soweit es um das A. B. C. der Sache
geht), und es ist ziemlich gleichgültig, welches er wählt, sofern er später die Gelegenheit nutzt,
für sich zu verbessern, was fast alle schlecht darstellen.
So betonen diese Bücher zum Beispiel nicht hinreichend,
dass man auch dann, wenn die beobachteten Größen bereits lineare
Funktionen der unbekannten Elemente sind (wie bei der Pendellänge
$x+y\sin\varphi^2$), nicht diese Elemente als Unbekannte der Aufgabe betrachten soll.
Vielmehr soll man die Korrekturen wählen, die an bereits bekannten
\textls{möglichst guten Näherungswerten} anzubringen sind, und so weiter.

. . . . . . . . . . . .
%
\clearpage
\pdfbookmark[1]{V. Kleinere Beiträge zur Methode der kleinsten Quadrate}{de05-div-156-0}\SourceLeaf{156}
\begin{center}
[V.]

{\large [KLEINERE BEITRÄGE\\
ZUR METHODE DER KLEINSTEN QUADRATE.]}
\end{center}

$A,\ B,\ B^{\prime},\ \ldots\ B^{(n-1)}$ seien lineare Funktionen von $x$ und anderen unbekannten Größen.
\[
\begin{array}{rl}
A&=\alpha x+\cdots\\
B&=\beta x+\cdots\\
B^{\prime}&=\beta^{\prime} x+\cdots\\
.&\hphantom{=} .\\[-.6em]
.&\hphantom{=} .\\
B^{(n-1)}&=\beta^{(n-1)}x+\cdots.
\end{array}
\]
\[
\Omega = (\lambda A)^2+(\mu B)^2+(\mu^{\prime} B^{\prime})^2+(\mu^{\prime\prime} B^{\prime\prime})^2+\cdots
\]
soll ein Minimum werden.

Man setze
\[
\frac{\alpha}{\beta}=l,\qquad \frac{\mu}{\lambda l}=\mathrm{tang}\,\varphi,\qquad
\frac{\mu\,\mathrm{tang}\,\varphi}{\lambda}=k,
\]
\[
A+kB=A^{\prime},\qquad A-lB=C,
\]
\[
\lambda\cos\varphi=\lambda^{\prime},\qquad \lambda\sin\varphi=\nu,
\]
Dann gilt
\[
(\lambda^{\prime} A^{\prime})^2+(\nu C)^2=(\lambda A)^2+(\mu B)^2,
\]
und $C$ ist von $x$ unabhängig.

Der Koeffizient von $x$ in $A^{\prime}$ wird $=\dfrac{\alpha}{\cos\varphi^2}$.

%
\SourceLeaf{157}
Fährt man auf dieselbe Weise fort, so erhält $\Omega$ die Gestalt
\[
\Omega = (\nu C)^2+(\nu^{\prime} C^{\prime})^2+(\nu^{\prime\prime} C^{\prime\prime})^2+\cdots+(\nu^{(n-1)} C^{(n-1)})^2+(\beta^{(n)} B^{(n)})^2,
\]
wobei alle $C$ von $x$ unabhängig sind.

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 14. April 1819.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . .
\end{center}

Ebenso ist mir Ihr Einwand gegen die richtige Formel für das Gewicht des Ergebnisses aus einer Kombination von 2 Bestimmungen mit den Gewichten $p$, $q$, nämlich $\dfrac{pq}{p+q}$, nicht recht verständlich, es sei denn, Sie haben meinen Brief nicht mit der Stelle bei \textsc{Littrow} verglichen. Allerdings setze ich voraus, dass die Teilergebnisse voneinander \textls{unabhängig} sind. Es kommt aber darauf an, von \emph{welcher Art} die Kombination ist. Im \emph{vorliegenden Fall} ist der Umstand, dass $\dfrac{pq}{p+q}$ stets $<p$ und $<q$ ist, nicht widersinnig. Das Gegenteil wäre widersinnig. Nehmen wir einen anderen ganz ähnlichen Fall. \textsc{Schumacher} beabsichtigt, einen Längengradbogen zu messen. Seine äußersten Punkte seien $A$ und $C$. Er kann sie, das heißt seine Raketen, nicht unmittelbar vergleichen und braucht daher einen Zwischenpunkt $B$. Vergleicht er zuerst $A$ mit $B$ 100-mal und danach $C$ mit $B$ ebenfalls 100-mal, so sind die Teildifferenzen der geografischen Länge $B-A$, $C-B$ in hohem und gleichem Maße zuverlässig. Ihr Gewicht wird durch $100=p$, $100=q$ angegeben. Der aus der Verbindung beider abgeleitete Unterschied zwischen den Orten $C$, $A$ wird aber offenbar weniger zuverlässig sein, als wenn er aus 100 unmittelbaren Vergleichen abgeleitet worden wäre. Um wie viel geringer das Gewicht des Ergebnisses aus dieser Kombination ist, kann nur die Wahrscheinlichkeitstheorie lehren. Sie ergibt, dass dieses \textls{erschlossene} Ergebnis nur so genau ist wie das Mittel aus 50 direkten Vergleichen. Nur wenn $q=\infty$, also $C-B$ absolut genau ist, wird das \textls{erschlossene} Ergebnis für $C-A$ ebenso genau wie das verwendete $B-A$, wie es auch aus der Natur der Sache folgt. \textsc{Littrows} falsche Formel würde für $q=\infty$ das absurde Ergebnis $4p$ ergeben. --- Ich vermute, dass \textsc{Littrow} dadurch irregeleitet wurde, dass der
%
\SourceLeaf{158}Bestimmung der Polhöhe aus $p$ unteren und $q$ oberen Kulminationen das Gewicht $\dfrac{4pq}{p+q}$ beigelegt wird, was auch ganz richtig ist. Die Polhöhe ist aber nicht die Summe, sondern nur die \textls{halbe} Summe der Zenitdistanzen bei oberer und unterer Kulmination. Der Fall ist also ganz verschieden. Allgemein lässt sich \textls{ohne viel Mühe} aus den Grundsätzen meiner Theoria und \textls{äußerst leicht} mit meiner neuen Begründung zeigen, dass, --- wenn eine Größe $w$ aus der Kombination der Größen $x,y,z$ etc. entsteht, sodass $w=\alpha x+\beta y+\gamma z+\text{etc.}$, und wenn ferner die Werte von $x,y,z$ etc. unabhängig voneinander so ermittelt sind, dass diesen Bestimmungen die jeweiligen Gewichte $p,q,r$ etc. beizulegen sind, --- der daraus hervorgehende Wert von $w$ eine Zuverlässigkeit hat, deren Gewicht durch $\frac{1}{\dfrac{\alpha\alpha}{p}+\dfrac{\beta\beta}{q}+\dfrac{\gamma\gamma}{r}+\text{etc.}} $ ausgedrückt wird.

(Das Gewicht ist übrigens immer dem Quadrat der Genauigkeit direkt oder dem Quadrat des sogenannten wahrscheinlichen Fehlers umgekehrt proportional. Das ist kein Lehrsatz, sondern bloß die \textls{Definition} des Wortes Gewicht.)

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 25. Februar 1825.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

P. S. Die Verteilung der Fehler in Gruppen, um die Summe der Quadrate zu finden, bewirkt \textls{jedes Mal}, dass die Summe zu klein wird und die Genauigkeit deshalb größer erscheint, als sie ist.

Die Fehler seien
\[
\begin{array}{lll}
a,\ a^{\prime},\ a^{\prime\prime}\ .\ .\ .\ .\ ., & \text{Anzahl}=\alpha, & \text{Mittel}=A, \\
b,\ b^{\prime},\ b^{\prime\prime}\ .\ .\ .\ .\ ., & \text{»}\ \ \beta, & \text{»}\ \ B, \\
c,\ c^{\prime},\ c^{\prime\prime}\ .\ .\ .\ .\ ., & \text{»}\ \ \gamma, & \text{»}\ \ C, \\
& \text{etc.,} &
\end{array}
\]
Dann gilt genau
\[
aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}\ldots=\alpha A^2+(a-A)^2+(a^{\prime}-A)^2+(a^{\prime\prime}-A)^2+\text{etc.}
\]
\[
bb+b^{\prime}b^{\prime}+b^{\prime\prime}b^{\prime\prime}\ldots=\beta B^2+(b-B)^2+(b^{\prime}-B)^2+(b^{\prime\prime}-B)^2+\text{etc.}
\]
\[
cc+c^{\prime}c^{\prime}+c^{\prime\prime}c^{\prime\prime}\ldots=\gamma C^2+(c-C)^2+(c^{\prime}-C)^2+(c^{\prime\prime}-C)^2+\text{etc.}
\]
\[
\text{etc.}
\]

%
\SourceLeaf{159}
Setzt man also $\alpha A^2+\beta B^2+\gamma C^2+\cdots$ als Summe an, so vernachlässigt man alle $(a-A)^2+(a^{\prime}-A)^2+\cdots$, $(b-B)^2+(b^{\prime}-B)^2+\cdots$, $\cdots$, die sämtlich positiv sind.

Der Beweis ist einfach. Es gilt nämlich
\[
\begin{aligned}
aa &= [A+(a-A)]^2 = AA+2A(a-A)+(a-A)^2\\
a^{\prime}a^{\prime} &= [A+(a^{\prime}-A)]^2 = AA+2A(a^{\prime}-A)+(a^{\prime}-A)^2\\
a^{\prime\prime}a^{\prime\prime} &= [A+(a^{\prime\prime}-A)]^2 = AA+2A(a^{\prime\prime}-A)+(a^{\prime\prime}-A)^2
\end{aligned}
\]
\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}
\[
\Sigma aa = \alpha AA+2A\Sigma(a-A)+\Sigma(a-A)^2
\]
oder, da $\Sigma(a-A)=\Sigma a-\alpha A=0,$
\[
\Sigma aa = \alpha AA+\Sigma(a-A)^2.
\]
\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 3. Mai 1827.
\end{center}

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

Für eine erfolgreiche Anwendung der Wahrscheinlichkeitsrechnung auf Beobachtungen ist umfassende \textls{Sach}kenntnis stets von höchster Wichtigkeit. Wo sie fehlt, ist es immer bedenklich, Beobachtungen wegen größerer Abweichungen auszuschließen, sofern ihre Zahl nicht sehr groß ist. Alle einzelnen Bestandteile des Beobachtungsfehlers, deren Vermeidung außerhalb unserer Möglichkeiten liegt, haben gewiss Grenzen, auch wenn wir sie nicht genau angeben können. In sehr vielen Fällen können wir mit Gewissheit sagen, dass ein aufgetretener großer Fehler außerhalb der Grenzen der Möglichkeit solcher Fehler liegt und ein außergewöhnliches Versehen begangen worden sein muss. Solche Fälle muss man natürlich ausschließen. Solange man sich aber vorstellen kann, dass der Fehler durch ein unglückliches Zusammentreffen der Bestandteile entstanden ist, soll man ihn nicht ausschließen. Gelegentlich kann es auch Fälle geben, bei denen zweifelhaft ist, ob sie zur ersten oder zur zweiten Klasse gehören. Dann mag man verfahren, wie man will,
%
\SourceLeaf{160}mache sich aber zur Regel, nichts zu verschweigen, damit andere auch anders rechnen können, wenn sie es wünschen. Die Zahlenwerte der Ergebnisse werden, wie man auch verfährt, gleich brauchbar sein. Man läuft aber Gefahr, ihre Zuverlässigkeit zu hoch anzugeben, wenn man zu schnell mit dem Ausschließen zur Hand ist. Entscheidungen dieser Art scheinen mir eher dem \textls{Handeln im Leben} ähnlich, wo mathematische Strenge und Gewissheit selten oder nie gegeben sind und man sich damit begnügen muss, nach bestem wohlüberlegtem Urteil zu verfahren.

\begin{center}
. . . . . . . . . . . . . . . . .
\end{center}

\Needspace{6\baselineskip}
\begin{center}
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 2. April 1840.
\end{center}

. . . . . . . . . . Zum wissenschaftlichen Inhalt Ihres Briefes will ich nur einige Worte zu den Bedenken sagen, die Sie sich unnötigerweise wegen der Verschiedenartigkeit von Winkel- und Längenmessungen machen.

Sind $q, q^{\prime}, q^{\prime\prime}, q^{\prime\prime\prime}$ etc. überhaupt durch Beobachtung gefundene Größen, gleichgültig, ob homogen oder heterogen, und bezeichnet man mit $dq, dq^{\prime}, dq^{\prime\prime}\ldots$ die Differenzen zwischen Beobachtung und Rechnung nach irgendeinem System von Elementen, so besagt das Prinzip der Methode der kleinsten Quadrate \textls{durchaus nicht}, dass
\[
dq^2+dq^{\prime2}+dq^{\prime\prime2}+\text{etc.}
\]
ein Minimum werden soll, sondern dass
$\left(\dfrac{dq}{m}\right)^2+\left(\dfrac{dq^{\prime}}{m^{\prime}}\right)^2+\left(\dfrac{dq^{\prime\prime}}{m^{\prime\prime}}\right)^2+$etc.
ein Minimum werden soll, wobei $m, m^{\prime}, m^{\prime\prime}\ldots$ die bei den einzelnen Daten jeweils zu erwartenden mittleren Fehler bezeichnen. Nur weil in der Praxis so überwiegend oft Fälle vorkommen, in denen $m=m^{\prime}=m^{\prime\prime}=m^{\prime\prime\prime}$ etc. gesetzt werden kann oder muss, lässt man sich dazu verleiten, die erste Aussage gelten zu lassen und zu vergessen, dass nur die zweite allgemein gültig ist.

Um dieses Prinzip anwenden zu können, muss man, wenn auch nicht genau, so doch einigermaßen näherungsweise, wenn auch nicht die Größen
%
\SourceLeaf{161}$m, m^{\prime}, m^{\prime\prime}, m^{\prime\prime\prime}$ etc. selbst, so doch ihr Verhältnis kennen (d. h. das Verhältnis der Zahlen, durch die sie ausgedrückt werden, wobei bei heterogenen Größen für jede eine beliebige Einheit zugrunde gelegt wird). Mit gesundem Menschenverstand wird man fast immer wenigstens eine Möglichkeit finden, sie einigermaßen abzuschätzen. Wo aber jede Kenntnis gänzlich fehlt, liegt es wahrhaftig nicht an der Methode selbst, dass sie ihre Dienste versagen muss. Auf \textls{Sachkenntnis} kann bei der Anwendung der Methode der kleinsten Quadrate niemals verzichtet werden. Es wird also jedes Mal von der \textls{Sachkenntnis} abhängen, inwieweit man bei \textls{Längenmessungen} den zu erwartenden mittleren Fehler für kleinere und größere Entfernungen gleich oder ungleich ansetzen soll und im letzteren Fall, wie man ihn von der Größe abhängig machen soll. Betrachten wir zum Beispiel kleine Entfernungen. Misst man etwa mit einer 3 Meter langen Messlatte, so hängt der Fehler, wenn die Entfernung selbst nur \textls{sehr wenige} Meter beträgt, ganz oder fast allein von der Teilung ab. Muss aber der Maßstab viele hundert Mal umgeschlagen werden, so kommt eine ganz andere Fehlerquelle ins Spiel.

\begin{center}
. . . . . . . . . . . .
\end{center}
%
\clearpage
\pdfbookmark[1]{VI. Eine Ausgleichsformel für Mortalitätstafeln}{de05-div-162-0}\SourceLeaf{162}
\begin{center}
[VI.]

{\large [EINE AUSGLEICHSFORMEL FÜR\\ STERBETAFELN.]}
\end{center}

Das reine Ergebnis der Erfahrungen über die Tontinen ist folgendes.

$a$ ist die Anzahl der zu Beginn des $3^{\text{ten}}$, $\dfrac{a}{x}$ die Anzahl der zu Beginn des $n^{\text{ten}}$ Jahres Lebenden.

\begin{center}
\begin{tabular}{cc|cc}
$n$ & $\log x$ & $n$ & $\log x$ \\
3 & 0 & 52 & 0,24220 \\
7 & 0,03547 & 57 & 0,28735 \\
12 & 0,06075 & 62 & 0,34577 \\
17 & 0,07687 & 67 & 0,42323 \\
22 & 0,09718 & 72 & 0,54021 \\
27 & 0,11871 & 77 & 0,72623 \\
32 & 0,14038 & 82 & 1,02073 \\
37 & 0,16404 & 87 & 1,43402 \\
42 & 0,18579 & 92 & 2,09812 \\
47 & 0,21004 & 97 & 3,17730 \\
\end{tabular}
\end{center}

$\log x$ wird durch die Formel zufriedenstellend dargestellt
\[
\log x = A+Bb^n-Cc^n,
\]
%
\SourceLeaf{163}wobei
\[
\begin{array}{rl}
A &= 0{,}48213\\
\log B &= 6{,}66231 - 10\\
\log C &= 9{,}67925 - 10\\
\log b &= 0{,}03909.7 \\
\log c &= -0{,}00422.25
\end{array}
\]

Der Wert von $A$ ergibt sich aus
\[
\begin{array}{r@{\quad}l|r@{\quad}l}
n=3 & 0{,}46347 & n=52 & 0{,}48081\\
7 & 0{,}48097 & 57 & 0{,}48409\\
12 & 0{,}48459 & 62 & 0{,}48527\\
17 & 0{,}47976 & 67 & 0{,}48097\\
22 & 0{,}47966 & 72 & 0{,}47736\\
27 & 0{,}48097 & 77 & 0{,}48150\\
32 & 0{,}48224 & 82 & 0{,}49766\\
37 & 0{,}48463 & 87 & 0{,}48097\\
42 & 0{,}48325 & 92 & 0{,}47698\\
47 & 0{,}48097 & 97 & 0{,}51417
\end{array}
\]

\Needspace{7\baselineskip}
\begin{center}
BEMERKUNGEN.
\end{center}

Die Aufgaben [I.] und [II.] sowie die erste Notiz unter [V.], S.\,149/150, sind ein und demselben Handbuch entnommen. [VI.] steht auf einem Blatt am Ende eines Buches der \textsc{Gauss}-Bibliothek, Essai sur les probabilités de la durée de la vie humaine. Par M. \textsc{Deparcieux}. Paris, 1746.

\hfill \textsc{Börsch}, \textsc{Krüger}.

\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_german_06}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_german_07}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_german_08}
\clearpage
\endgroup
\begingroup
\input{gauss_werke_08_german_09}
\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\GaussNewcommand{\BareRoot}[1]{\mathord{\surd}#1}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\HistoricalNote}[3]{\begingroup\GaussNewcommand{\thefootnote}{#1}\footnotemark\GaussNewcommand{\thefootnote}{#2}\footnotetext{#3}\endgroup}
\makeatletter
\long\def\@makefntext#1{\parindent1em\noindent\hb@xt@2.4em{\hss\@thefnmark\ }#1}
\makeatother
\GaussNewcommand{\EqualsOverGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\kern1pt\hbox{$>$}}}}
\providecommand{\CyrillicFont}{\fontencoding{OT2}\fontfamily{wncyr}\selectfont}
\GaussNewcommand{\gausscyr}[1]{{\CyrillicFont #1}}
\GaussNewcommand{\TripleParallel}{\mathrel{\rotatebox{-12}{$\vert$}\mkern-2mu\rotatebox{-12}{$\vert$}\mkern-2mu\rotatebox{-12}{$\vert$}}}
\GaussNewcommand{\FourRingCross}{\mathord{\tikz[baseline=-.12em,x=1em,y=1em,line width=.035em]{\draw (-.30,0)--(.30,0) (0,-.30)--(0,.30);\draw (-.40,0) circle (.10);\draw (.40,0) circle (.10);\draw (0,-.40) circle (.10);\draw (0,.40) circle (.10);}}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Theorie der krummen Flächen}{de10-div-370-0}\hypertarget{de10-div-370-0}{}\zlabel{de10-div-370-0}\SourceLeaf{370}%
\begin{center}
\vspace*{2in}
{\Large THEORIE DER KRUMMEN FLÄCHEN.\par}
\vspace{1cm}
NACHTRÄGE ZU BAND IV.
\end{center}
\clearpage
%
\pdfbookmark[1]{Regeln zur Bestimmung der Mittelpunkte von Krümmungskreisen}{de10-div-372-0}\SourceLeaf{372}%
\begin{center}
{\large NACHLASS UND BRIEFWECHSEL.\par}
\bigskip
ALLGEMEINSTE REGELN ZUR BESTIMMUNG DER MITTELPUNKTE VON KRÜMMUNGSKREISEN\\
IN JEDEM GEGEBENEN PUNKT EINER GEGEBENEN KURVE.
\end{center}

Die Lage eines beliebigen Punkts in einer gegebenen Ebene sei durch zwei Veränderliche $x,y$ bestimmt (etwa Abstände von gegebenen Punkten oder Geraden, Winkel usw.). Es seien
\[
P=0,\qquad P^{\prime}=0
\]
die Gleichungen zweier Kurven, wobei $P,P^{\prime}$ beliebige Funktionen von $x,y$ bezeichnen. Ferner gelte
\[
\begin{aligned}
dP&=p\,dx+q\,dy,&dP^{\prime}&=p^{\prime}\,dx+q^{\prime}\,dy,\\
d^2P&=r\,dx^2+2s\,dx\,dy+t\,dy^2,&d^2P^{\prime}&=r^{\prime}\,dx^2+2s^{\prime}\,dx\,dy+t^{\prime}\,dy^2.
\end{aligned}
\]
Dann haben die Kurven den durch
\[
x=\xi,\qquad y=\eta
\]
bestimmten Punkt gemeinsam, wenn für diese Werte gilt
\[
P=P^{\prime};
\]
und in diesem Punkt dieselbe Tangente, wenn außerdem gilt
\[
pq^{\prime}=p^{\prime}q;
\]
%
\SourceLeaf{373}%
und schließlich auch denselben Krümmungskreis, wenn zusätzlich gilt
\[
\frac{rqq-2spq+tpp}{r^{\prime}q^{\prime}q^{\prime}-2s^{\prime}p^{\prime}q^{\prime}+t^{\prime}p^{\prime}p^{\prime}}=\frac{p^3}{p^{\prime3}}=\frac{q^3}{q^{\prime3}}.
\]
Daraus lässt sich der Krümmungskreis leicht bestimmen, wenn man annimmt, dass eine der beiden Kurven ein Kreis ist.

Sind also $x,y$ orthogonale Koordinaten, so ist der Mittelpunkt des Krümmungskreises durch die Gleichungen bestimmt
\[
\begin{aligned}
x&=\xi+\frac{p(pp+qq)}{rqq-2spq+tpp}\\[5pt]
y&=\eta-\frac{q(pp+qq)}{rqq-2spq+tpp}.
\end{aligned}
\]
\needspace{7\baselineskip}
\begin{center}BEMERKUNG.\end{center}

Die vorstehende Notiz findet sich auf dem Umschlag des Werks \textit{Elementorum analyseos infinitorum Joanni Andreae Segneri Pars I.} Halle 1761 und stammt höchstwahrscheinlich aus dem Ende des achtzehnten Jahrhunderts.\par\nobreak\hfill\textsc{Stäckel.}\par
%
\clearpage
\pdfbookmark[1]{Die Oberfläche des Ellipsoids}{de10-div-374-0}\SourceLeaf{374}%
\begin{center}{\large [DIE OBERFLÄCHE DES ELLIPSOIDS.]\par}\end{center}
\begin{center}[1.]\end{center}

Wenn jeder Punkt einer Fläche durch denjenigen Punkt einer Kugelfläche mit Radius 1 dargestellt wird, dessen Radius parallel zur Normalen am ersten Punkt ist, und ein Element $d\sigma$ der Kugelfläche einem Element $ds$ der Fläche entspricht, dann gilt
\[
\frac{d\sigma}{ds}=\frac{\dfrac{ddz}{dx^2}\dfrac{ddz}{dy^2}-\left(\dfrac{ddz}{dx\,dy}\right)^2}{\left(1+\left(\dfrac{dz}{dx}\right)^2+\left(\dfrac{dz}{dy}\right)^2\right)^2}=\frac1{rr^{\prime}},
\]
wenn $r$ und $r^{\prime}$ die beiden äußersten Krümmungsradien sind.
\begin{center}[2.]\end{center}

Wenn $d\sigma$ den Bereich auf der Himmelskugel bezeichnet, der dem Element $ds$ der Oberfläche des Ellipsoids
\[
\left[\frac{xx}{aa}+\frac{yy}{bb}+\frac{zz}{cc}=1\right]
\]
entspricht, so gilt
\[
ds=aabbcc\left(\frac{xx}{a^4}+\frac{yy}{b^4}+\frac{zz}{c^4}\right)^2d\sigma.
\]
Sind hier $\xi,\eta,\zeta$ die Koordinaten des Punktes auf der Himmelskugel, so gilt
%
\SourceLeaf{375}%
\[
\begin{gathered}
\xi=\frac{rx}{aa},\qquad\eta=\frac{ry}{bb},\qquad\zeta=\frac{rz}{cc},\\[4pt]
rr=aa\xi\xi+bb\eta\eta+cc\zeta\zeta,
\end{gathered}
\]
also
\[
ds=\frac{aabbcc\,d\sigma}{{(aa\xi\xi+bb\eta\eta+cc\zeta\zeta}^{2}}.
\]
\needspace{14\baselineskip}

Soll die gesamte Oberfläche des Sphäroids bestimmt werden, so ist
\[
d\sigma=\cos\varphi\,.\,d\varphi\,.\,d\lambda
\]
zu setzen und die doppelte Integration von $\lambda=0$ bis $\lambda=360^{0}$ und von $\varphi=-90^{0}$ bis $\varphi=+90^{0}$ auszuführen. Die erste Integration ist einfach, und wenn man $\sin\varphi=x$ setzt, erhält man die gesamte Oberfläche
\[
=\int\frac{\pi aabbcc\,.(aa+bb-(aa+bb-2cc)xx)\,dx}{(aa-(aa-cc)xx)^{\frac32}\,.(bb-(bb-cc)xx)^{\frac32}}
\]
wobei von $x=-1$ bis $x=+1$ integriert wird.

Dieses Integral lässt sich leicht in den folgenden Ausdruck umformen (allgemein)
\[
\begin{aligned}
&\pi aabbcc\,\frac{\left(\dfrac1{aa}+\dfrac1{bb}-\dfrac1{cc}\right)x+\left(\dfrac{(aa-cc)(bb-cc)}{aabbcc}\right)x^3}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\\[7pt]
&\quad+\pi aabbcc\int\frac{\dfrac1{cc}-\dfrac{(aa-cc)(bb-cc)}{aabbcc}xx}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\,dx,
\end{aligned}
\]
also von $x=-1$ bis $x=+1$ in den folgenden Wert
\[
2\pi cc+2\pi\int\frac{aabb-(aa-cc)(bb-cc)xx}{\BareRoot{\{(aa-(aa-cc)xx)(bb-(bb-cc)xx)\}}}\,dx,
\]
wobei das Integral von $x=0$ bis $x=1$ genommen wird.
%
\SourceLeaf{376}%
\needspace{10\baselineskip}
\begin{center}BEMERKUNGEN.\end{center}

\textsc{Gauss} hat die vorstehende Notiz auf dem Einsatzblatt eines Sammelbandes niedergeschrieben, der einige seiner Abhandlungen aus den Jahren 1799 bis 1813 enthält.

Die Integration nach $\lambda$ beruht auf der bekannten Formel
\[
\int_0^\pi\frac{d\psi}{(u+v\cos\psi)^2}=\frac{\pi u}{(u+v)^{\frac32}(u-v)^{\frac32}};
\]
dabei ist
\[
\begin{aligned}
\psi&=2\lambda\\
u&=\tfrac12(a^2+b^2)\cos\varphi^2+c^2\sin\varphi^2\\
v&=\tfrac12(a^2+b^2)\cos\varphi^2
\end{aligned}
\]
zu setzen, was der Substitution
\[
\xi=\cos\varphi\cos\lambda,\qquad\eta=\cos\varphi\sin\lambda,\qquad\zeta=\sin\varphi
\]
entspricht.\par\nobreak\hfill\textsc{Stäckel.}\par
%
\clearpage
\pdfbookmark[1]{Konforme Abbildung. Krümmungsmaß}{de10-div-377-0}\SourceLeaf{377}%
\begin{center}\large [KONFORME ABBILDUNG. KRÜMMUNGSMASS.]\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 5. Juli 1816.\end{center}

\mbox{. . . . . . .} Das Programm mit der Preisfrage Ihrer Gesellschaft habe ich noch nicht zu Gesicht bekommen. Mit \textsc{Lindenau} habe ich auch über eine Preisfrage gesprochen, die in der neuen Zeitschrift mit einem Preis von 100 Dukaten gestellt werden soll. Mir war eine interessante Aufgabe eingefallen, nämlich:
\begin{quote}\small
\noindent »\textbf{allgemein} eine gegebene Fläche so auf eine andere (gegebene) zu\\
»projizieren (abzubilden), dass das Bild dem Original in den kleinsten\\
»Teilen ähnlich wird«.
\end{quote}

Ein besonderer Fall liegt vor, wenn die erste Fläche eine Kugel und die zweite eine Ebene ist. Hier sind die stereografische Projektion und die Mercator-Projektion spezielle Lösungen. Gesucht ist aber die \textls[120]{allgemeine} Lösung, die alle speziellen Lösungen umfasst, und zwar für jede Art von Flächen.

\textsc{Monge} und \textsc{Ponsot} sollen darüber bereits im Journal philomathique gearbeitet haben (wie \textsc{Burckhardt} an \textsc{Lindenau} geschrieben hat). Da ich aber nicht genau weiß, wo, habe ich noch nicht nachsehen können und weiß daher nicht, ob die Lösungen jener Herren meiner Idee ganz entsprechen und die Sache erschöpfen. Andernfalls schiene mir dies einmal eine geeignete Preisfrage für eine Gesellschaft zu sein. Bei der hiesigen bin ich nur alle 12 Jahre an der Reihe, eine Preisfrage zu stellen. \mbox{. . . . . . .}
%
\SourceLeaf{378}%
\needspace{8\baselineskip}
\begin{center}[2.]\end{center}

Die allgemeine Lösung der Aufgabe, eine krumme Fläche so auf eine Ebene abzubilden, dass die kleinsten Teile ähnlich bleiben, scheint die folgende zu sein.

Es sei $V=0$ die Gleichung der krummen Fläche und
\[
dV=p\,dx+q\,dy+r\,dz.
\]
Man integriere die Gleichung
\[
q\,dx-p\,dy+\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0,
\]
in Verbindung mit $V=0$. Das Integral sei
\[
W=\mathrm{Const.}
\]
Ebenso sei das Integral von
\[
q\,dx-p\,dy-\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0:
\]
\[
W^{\prime}=\mathrm{Const.}
\]
Dann lautet die vollständige Lösung
\[
\begin{aligned}
\xi+\BareRoot{-1}\,.\,\eta&=f(W)\\
\xi-\BareRoot{-1}\,.\,\eta&=f^{\prime}(W),
\end{aligned}
\]
wobei $f,f^{\prime}$ beliebige Funktionen bezeichnen. Oder vielmehr, die Integration von
\[
q\,dx-p\,dy+\BareRoot{-1}\,.\,\BareRoot{(pp+qq+rr)}\,.\,dz=0
\]
ergebe
\[
T+U\BareRoot{-1}=\mathrm{Const.},
\]
Dann gilt
\[
\xi\pm\BareRoot{-1}\,.\,\eta=\mathrm{funct.}\,(T\pm U\BareRoot{-1}).
\]

Sei das Integral von
\[
dx^2+dy^2+dz^2=0
\]
in Verbindung mit $V=0$
\[
T+U\BareRoot{-1}=\mathrm{Const.},
\]
so gilt das obige Ergebnis.
%
\SourceLeaf{379}%
\needspace{12\baselineskip}
\begin{center}[3.]\end{center}

Die allgemeinste Lösung der Aufgabe, alle Gestalten zu bestimmen, die eine gegebene krumme Fläche annehmen kann, beruht auf Folgendem. Es sei $P$ der Punkt der Himmelskugel, dem bei einer Gestalt die Normale auf der Oberfläche der Fläche entspricht, und $Q$ der Punkt, der demselben Flächenpunkt in einer anderen Gestalt entspricht. Ebenso entsprechen die Punkte $P^{\prime},P^{\prime\prime},P^{\prime\prime\prime}$ usw. für eine Gestalt den Punkten $Q^{\prime},Q^{\prime\prime},Q^{\prime\prime\prime}$ [usw.] für die andere. Die Lösung besteht dann darin, dass jede geschlossene Figur $PP^{\prime}P^{\prime\prime}P^{\prime\prime\prime}\, .\, .\, .$ auf der Kugeloberfläche denselben Flächeninhalt hat wie die entsprechende Figur $QQ^{\prime}Q^{\prime\prime}Q^{\prime\prime\prime}\, .\, .\, .$.

\textls[120]{Spätere Anmerkung.} Dieses schöne Theorem ist zwar vollkommen richtig, reicht aber für die Lösung nicht aus.

\needspace{8\baselineskip}
\begin{center}BEMERKUNGEN.\end{center}

Die Notizen [2] und [3] finden sich in dem Handbuch »Den astronomischen Wissenschaften gewidmet«, das \textsc{Gauss} im November 1801 begonnen hat. Sie stammen vermutlich ungefähr aus derselben Zeit wie der unter [1] abgedruckte Brief von \textsc{Gauss} an \textsc{Schumacher}.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\pdfbookmark[1]{Flächentreue Abbildung einer Ebene auf eine andere Ebene}{de10-div-380-0}\SourceLeaf{380}%
\begin{center}\large\bfseries [FLÄCHENTREUE ABBILDUNG EINER EBENE\\ AUF EINE ANDERE EBENE.]\end{center}

Aufgabe. Die Punkte in der Ebene sind so in eine zweite Ebene zu übertragen, dass jeder unendlich kleinen Figur in der einen Ebene eine Figur mit gleichem Flächeninhalt in der anderen entspricht.

Es seien die Koordinaten in der einen Ebene $x$ und $y$,\\
\hspace*{1.6em}die entsprechenden in der anderen $\xi$ und $\eta$.

\noindent Die \textls[120]{allgemeine} Lösung lautet dann wie folgt.

Es sei $u$ eine beliebige Funktion von $x$ und $\xi$. Man setze
\[
y=\frac{\partial u}{\partial x},\qquad \eta=-\frac{\partial u}{\partial\xi}.
\]

\indent Diese Lösung ist vollkommen richtig und allgemein und lässt sich leicht geometrisch veranschaulichen.

$u$ bezeichnet nämlich den Flächeninhalt des hier dargestellten Gebiets:
\begin{center}
\resizebox{7.2cm}{!}{%
\GaussFigure{g10-001}{
}%
}
\end{center}

Bei einer Kugeloberfläche braucht man nur Polarkoordinaten $(\theta,r)$ zu verwenden und $\theta,\ \cos r$ anstelle von $x,y$ einzusetzen. So lässt sich leicht eine Kugeloberfläche auf eine andere oder auf die Ebene abbilden usw.

\needspace{6\baselineskip}
\begin{center}BEMERKUNG.\end{center}

Die vorstehende Notiz steht in einem Handbuch und kann der Zeit von 1820 bis 1822 zugeordnet werden.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\pdfbookmark[1]{Stand meiner Untersuchung über die Umformung der Flächen}{de10-div-381-0}\SourceLeaf{381}%
\begin{center}\large\bfseries STAND MEINER UNTERSUCHUNG\\ ÜBER DIE UMFORMUNG DER FLÄCHEN.\end{center}
\begin{center}Dec. 13. 1822.\end{center}
\begin{center}[1.]\end{center}

[Es seien
\begin{description}
\item[$x,y,z$] die rechtwinkligen Koordinaten eines Punktes der Fläche,
\item[$A,B,C$] die Kosinus der Winkel, die die Normale der Fläche in diesem Punkt mit den Koordinatenachsen bildet. Dann gilt:]
\end{description}
\begin{equation}\tag*{[1]} A\,dx+B\,dy+C\,dz=0\end{equation}
\begin{equation}\tag*{[2]} AA+BB+CC=1.\end{equation}

[Die Koordinaten $x,y,z$ mögen durch zwei unabhängige Veränderliche $t,u$ ausgedrückt werden. Man setze:]
\begin{equation}\tag*{[3]}
\left\{\begin{array}{lll}
A^{\prime}=\dfrac{\partial A}{\partial t},&B^{\prime}=\dfrac{\partial B}{\partial t},&C^{\prime}=\dfrac{\partial C}{\partial t},\\[6pt]
A^{\prime\prime}=\dfrac{\partial A}{\partial u},&B^{\prime\prime}=\dfrac{\partial B}{\partial u},&C^{\prime\prime}=\dfrac{\partial C}{\partial u};
\end{array}\right.
\end{equation}
\begin{equation}\tag*{[4]}
\left\{\begin{array}{lll}
a=\dfrac{\partial x}{\partial t},&b=\dfrac{\partial y}{\partial t},&c=\dfrac{\partial z}{\partial t},\\[6pt]
\alpha=\dfrac{\partial x}{\partial u},&\beta=\dfrac{\partial y}{\partial u},&\gamma=\dfrac{\partial z}{\partial u};
\end{array}\right.
\end{equation}
%
\SourceLeaf{382}%
\begin{equation}\tag*{[5]}
\left\{\begin{array}{lll}
a^{\prime}=\dfrac{\partial\partial x}{\partial t^2},&b^{\prime}=\dfrac{\partial\partial y}{\partial t^2},&c^{\prime}=\dfrac{\partial\partial z}{\partial t^2},\\[6pt]
a^{\prime\prime}=\dfrac{\partial\partial x}{\partial t\partial u},&b^{\prime\prime}=\dfrac{\partial\partial y}{\partial t\partial u},&c^{\prime\prime}=\dfrac{\partial\partial z}{\partial t\partial u};\\[6pt]
[\alpha^{\prime}=\dfrac{\partial\partial x}{\partial u\partial t},&\beta^{\prime}=\dfrac{\partial\partial y}{\partial u\partial t},&\gamma^{\prime}=\dfrac{\partial\partial z}{\partial u\partial t},\\[6pt]
\alpha^{\prime\prime}=\dfrac{\partial\partial x}{\partial u^2},&\beta^{\prime\prime}=\dfrac{\partial\partial y}{\partial u^2},&\gamma^{\prime\prime}=\dfrac{\partial\partial z}{\partial u^2}.
\end{array}\right.
\end{equation}
\indent Dann ergibt sich aus den Relationen:]
\begin{equation}\tag*{[6]}
\left\{\begin{aligned}aA+bB+cC&=0\\ \alpha A+\beta B+\gamma C&=0,\end{aligned}\right.
\end{equation}
[dass]
\begin{equation}\tag*{[7]}
\left\{\begin{array}{ll}
\alpha=cB-bC&[a=\beta C-\gamma B]\\
\beta=aC-cA&[b=\gamma A-\alpha C]\\
\gamma=bA-aB&[c=\alpha B-\beta B]
\end{array}\right.
\end{equation}
[gilt, vorausgesetzt, man wählt die Veränderlichen $t$ und $u$ so, dass]
\begin{equation}\tag*{[8]}aa+bb+cc=\alpha\alpha+\beta\beta+\gamma\gamma=mm\end{equation}
\begin{equation}\tag*{[9]}[a\alpha+b\beta+c\gamma=0\end{equation}
wird.

Aus den Gleichungen 7 erhält man:]
\begin{equation}\tag*{[10]}
\left\{\begin{aligned}
a^{\prime\prime}&=cB^{\prime}-bC^{\prime}+Bc^{\prime}-Cb^{\prime}\\
b^{\prime\prime}&=aC^{\prime}-cA^{\prime}+Ca^{\prime}-Ac^{\prime}\\
c^{\prime\prime}&=bA^{\prime}-aB^{\prime}+Ab^{\prime}-Ba^{\prime}
\end{aligned}\right.
\end{equation}
[und umgekehrt gilt wegen der Gleichungen 2 und 6:]
\begin{equation}\tag*{[11]}
\left\{\begin{aligned}
a^{\prime}&=A(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Bc^{\prime\prime}+Cb^{\prime\prime}\\
b^{\prime}&=B(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Ca^{\prime\prime}+Ac^{\prime\prime}\\
c^{\prime}&=C(Aa^{\prime}+Bb^{\prime}+Cc^{\prime})-Ab^{\prime\prime}+Ba^{\prime\prime}.
\end{aligned}\right.
\end{equation}
\indent Hieraus erhält man ferner
\[
Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime}=-\alpha A^{\prime}-\beta B^{\prime}-\gamma C^{\prime},
\]
%
\SourceLeaf{383}%
\noindent und aus der Differentiation von
\[
aA+bB+cC=0
\]
folgt
\[
Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime}=-aA^{\prime\prime}-bB^{\prime\prime}-cC^{\prime\prime},
\]
also
\[
aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime}=\alpha A^{\prime}+\beta B^{\prime}+\gamma C^{\prime}
\]
oder
\[
0=a(A^{\prime\prime}+BC^{\prime}-CB^{\prime})+b(B^{\prime\prime}+CA^{\prime}-AC^{\prime})+c(C^{\prime\prime}+AB^{\prime}-BA^{\prime}),
\]
was zusammen mit
\[
0=aA+bB+cC
\]
leicht Folgendes ergibt:
\begin{equation}\tag*{[12]}
\left\{\begin{aligned}
na&=A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime}\\
nb&=B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime}\\
nc&=C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime},
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[13]}
\left\{\begin{aligned}
n\alpha&=A^{\prime\prime}+BC^{\prime}-CB^{\prime}\\
n\beta&=B^{\prime\prime}+CA^{\prime}-AC^{\prime}\\
n\gamma&=C^{\prime\prime}+AB^{\prime}-BA^{\prime},
\end{aligned}\right.
\end{equation}
wobei
{\small
\begin{equation}\tag*{[14]}
\begin{aligned}
mmnn={}&A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}\\
&+2A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+2B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+2C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime}).
\end{aligned}
\end{equation}
}
\indent Aus der Differentiation von $a\alpha+b\beta+c\gamma=0$ ergibt sich ferner:
\[
a\alpha^{\prime}+b\beta^{\prime}+c\gamma^{\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0
\]
oder
\[
aa^{\prime\prime}+bb^{\prime\prime}+cc^{\prime\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0
\]
oder
\[
mm^{\prime\prime}+\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime}=0.
\]
Dies zusammen mit
\[
\begin{aligned}
aa^{\prime}+bb^{\prime}+cc^{\prime}&=mm^{\prime}\\
Aa^{\prime}+Bb^{\prime}+Cc^{\prime}&=-aA^{\prime}-bB^{\prime}-cC^{\prime}
\end{aligned}
\]
%
\SourceLeaf{384}%
\noindent ergibt, wenn man der Reihe nach mit
\[
\alpha,\qquad a,\qquad mmA
\]
multipliziert und addiert:
\begin{equation}\tag*{[15]}
\left\{\begin{aligned}
a^{\prime}&=\frac{am^{\prime}-\alpha m^{\prime\prime}}{m}-A(aA^{\prime}+bB^{\prime}+cC^{\prime})\\
b^{\prime}&=\frac{bm^{\prime}-\beta m^{\prime\prime}}{m}-B(aA^{\prime}+bB^{\prime}+cC^{\prime})\\
c^{\prime}&=\frac{cm^{\prime}-\gamma m^{\prime\prime}}{m}-C(aA^{\prime}+bB^{\prime}+cC^{\prime}).
\end{aligned}\right.
\end{equation}
[Aus 6 und 8 folgt nämlich:
\[
\begin{aligned}
mmA&=b\gamma-c\beta\\
mmB&=c\alpha-a\gamma\\
mmC&=a\beta-b\alpha,
\end{aligned}
\]
und es gelten ferner die Identitäten:
\[
\begin{aligned}
m^4&=(b\gamma-c\beta)^2+mm(\alpha\alpha+aa)\\
0&=(b\gamma-c\beta)(c\alpha-a\gamma)+mm(\alpha\beta+ab)\\
0&=(b\gamma-c\beta)(a\beta-b\alpha)+mm(\alpha\gamma+ac).
\end{aligned}
\]
\indent Mithilfe der Gleichungen 15 erhält man ferner aus den Gleichungen 10:]
\begin{equation}\tag*{[16]}
\left\{\begin{aligned}
a^{\prime\prime}&=\frac{\alpha m^{\prime}+am^{\prime\prime}}{m}+cB^{\prime}-bC^{\prime}\\
b^{\prime\prime}&=\frac{\beta m^{\prime}+bm^{\prime\prime}}{m}+aC^{\prime}-cA^{\prime}\\
c^{\prime\prime}&=\frac{\gamma m^{\prime}+cm^{\prime\prime}}{m}+bA^{\prime}-aB^{\prime},
\end{aligned}\right.
\end{equation}
[und aus diesen Gleichungen folgt:]
\begin{equation}\tag*{[17]}
a^{\prime\prime}A^{\prime}+b^{\prime\prime}B^{\prime}+c^{\prime\prime}C^{\prime}=-\frac{\theta m^{\prime}}{m}+\frac{m^{\prime\prime}}{m}(aA^{\prime}+bB^{\prime}+cC^{\prime}),
\end{equation}
[wobei $\theta$ den Ausdruck
\[
-(\alpha A^{\prime}+\beta B^{\prime}+\gamma C^{\prime})=-(aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime})
\]
bezeichnet. In entsprechender Weise folgt aus den Gleichungen 15:]
\begin{equation}\tag*{[18]}
a^{\prime}A^{\prime\prime}+b^{\prime}B^{\prime\prime}+c^{\prime}C^{\prime\prime}=-\frac{\theta m^{\prime}}{m}-\frac{m^{\prime\prime}}{m}(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime}).
\end{equation}
%
\SourceLeaf{385}%
[Weiter ergibt sich aus den Gleichungen 16:]
\begin{equation}\tag*{[19]}
\left\{\begin{aligned}
Bc^{\prime\prime}-Cb^{\prime\prime}&=\frac{-am^{\prime}+\alpha m^{\prime\prime}}{m}\\
Ca^{\prime\prime}-Ac^{\prime\prime}&=\frac{-bm^{\prime}+\beta m^{\prime\prime}}{m}\\
Ab^{\prime\prime}-Ba^{\prime\prime}&=\frac{-cm^{\prime}+\gamma m^{\prime\prime}}{m}.
\end{aligned}\right.
\end{equation}
[Durch Vertauschung von $t$ und $u$ erhält man aus 15:
\[
\left\{\begin{aligned}
\alpha^{\prime\prime}&=\frac{\alpha m^{\prime\prime}-am^{\prime}}{m}-A(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
\beta^{\prime\prime}&=\frac{\beta m^{\prime\prime}-bm^{\prime}}{m}-B(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
\gamma^{\prime\prime}&=\frac{\gamma m^{\prime\prime}-cm^{\prime}}{m}-C(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})
\end{aligned}\right.
\]
und leitet hieraus leicht die Relationen ab:]
\begin{equation}\tag*{[20]}
\left\{\begin{aligned}
a^{\prime}+\alpha^{\prime\prime}&=-Ammn\\
b^{\prime}+\beta^{\prime\prime}&=-Bmmn\\
c^{\prime}+\gamma^{\prime\prime}&=-Cmmn.
\end{aligned}\right.
\end{equation}
[Setzt man nun in den Gleichungen 15 und 16 für $a,b,c$; $\alpha,\beta,\gamma$ die Werte aus den Gleichungen 12 und 13 ein, so erhält man:]
\begin{equation}\tag*{[21]}
\left\{\begin{aligned}
na^{\prime}&=\left(\frac{m^{\prime}}m-AA^{\prime}\right)(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})-AB^{\prime}(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})\\
&\quad-AC^{\prime}(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})-\frac{m^{\prime\prime}}m(A^{\prime\prime}+BC^{\prime}-CB^{\prime}),\\[4pt]
nb^{\prime}&=\left(\frac{m^{\prime}}m-BB^{\prime}\right)(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})-BC^{\prime}(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})\\
&\quad-BA^{\prime}(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})-\frac{m^{\prime\prime}}m(B^{\prime\prime}+CA^{\prime}-AC^{\prime}),\\[4pt]
nc^{\prime}&=\left(\frac{m^{\prime}}m-CC^{\prime}\right)(C^{\prime}+BA^{\prime\prime}-AB^{\prime\prime})-CA^{\prime}(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})\\
&\quad-CB^{\prime}(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})-\frac{m^{\prime\prime}}m(C^{\prime\prime}+AB^{\prime}-BA^{\prime})
\end{aligned}\right.
\end{equation}
[und]
\begin{equation}\tag*{[22]}
\left\{\begin{aligned}
na^{\prime\prime}&=\frac{m^{\prime}}m(A^{\prime\prime}+BC^{\prime}-CB^{\prime})+\frac{m^{\prime\prime}}m(A^{\prime}+CB^{\prime\prime}-BC^{\prime\prime})\\
&\quad-A(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})\\[4pt]
nb^{\prime\prime}&=\frac{m^{\prime}}m(B^{\prime\prime}+CA^{\prime}-AC^{\prime})+\frac{m^{\prime\prime}}m(B^{\prime}+AC^{\prime\prime}-CA^{\prime\prime})\\
&\quad-B(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})\\[4pt]
nc^{\prime\prime}&=\frac{m^{\prime}}m(C^{\prime\prime}+AB^{\prime}-BA^{\prime})+\frac{m^{\prime\prime}}m(C^{\prime}+BA^{\prime\prime}-AC^{\prime\prime})\\
&\quad-C(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime}),
\end{aligned}\right.
\end{equation}
%
\SourceLeaf{386}%
\noindent [sodass jetzt die zweiten Ableitungen der Koordinaten $x,y,z$ nach $t$ und $u$ allein durch $m,A,B,C$ und deren Ableitungen nach $t$ und $u$ ausgedrückt sind.]
\Needspace{16\baselineskip}\begin{center}[2.]\end{center}
\noindent\hspace*{1.2em} Die Formel
\[
\frac{\partial a^{\prime}}{\partial u}=\frac{\partial a^{\prime\prime}}{\partial t}
\]
ergibt die folgende Gleichung:
\[
\begin{aligned}
&a\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)+\frac{m^{\prime\prime}}m\left(a^{\prime}+\frac{\partial\partial x}{\partial u^2}\right)\\
&\quad+A^{\prime\prime}(aA^{\prime}+bB^{\prime}+cC^{\prime})+A(a^{\prime\prime}A^{\prime}+b^{\prime\prime}B^{\prime}+c^{\prime\prime}C^{\prime})+c^{\prime}B^{\prime}-b^{\prime}C^{\prime}\\
&\quad+A\left(a\frac{\partial\partial A}{\partial t\partial u}+b\frac{\partial\partial B}{\partial t\partial u}+c\frac{\partial\partial C}{\partial t\partial u}\right)\\
&\quad+c\frac{\partial\partial B}{\partial t^2}-b\frac{\partial\partial C}{\partial t^2}=0.
\end{aligned}
\]
Und ebenso [liefern uns die Formeln
\[
\begin{aligned}
\frac{\partial b^{\prime}}{\partial u}&=\frac{\partial b^{\prime\prime}}{\partial t}\\
\frac{\partial c^{\prime}}{\partial u}&=\frac{\partial c^{\prime\prime}}{\partial t}]
\end{aligned}
\]
zwei andere ganz ähnliche [Gleichungen]. Multipliziert man sie jeweils mit $\alpha,\beta,\gamma$ und addiert, so erhält man
\[
\begin{aligned}
&mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)\\
&\quad+(aA^{\prime}+bB^{\prime}+cC^{\prime})(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})+\Sigma\alpha(c^{\prime}B^{\prime}-b^{\prime}C^{\prime})\\
&\quad+\Sigma\alpha\left(c\frac{\partial\partial B}{\partial t^2}-b\frac{\partial\partial C}{\partial t^2}\right)=0.
\end{aligned}
\]
\par\indent Die letzten beiden Terme sind
\[
=\frac{\partial\Sigma\alpha(cB^{\prime}-bC^{\prime})}{\partial t}-\Sigma a^{\prime\prime}(cB^{\prime}-bC^{\prime}).
\]
Nun gilt aber [wegen 12]:
\begin{equation}\tag*{[23]}
\left\{\begin{aligned}
cB^{\prime}-bC^{\prime}&=A\theta\\
aC^{\prime}-cA^{\prime}&=B\theta\\
bA^{\prime}-aB^{\prime}&=C\theta,
\end{aligned}\right.
\end{equation}
[und hierin darf man, wiederum nach 12, setzen:]
%
\SourceLeaf{387}%
\[
\theta=-\frac{A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime}}{n},
\]
also [ist]
\[
\Sigma\alpha(cB^{\prime}-bC^{\prime})=0,
\]
folglich auch dessen Differential $=0$. Ferner
\[
\begin{aligned}
\Sigma a^{\prime\prime}(cB^{\prime}-bC^{\prime})&=\theta(Aa^{\prime\prime}+Bb^{\prime\prime}+Cc^{\prime\prime})\\
&=-\theta(aA^{\prime\prime}+bB^{\prime\prime}+cC^{\prime\prime})\\
&=+\theta\theta.
\end{aligned}
\]
\par\indent Wir erhalten folglich
\[
\begin{aligned}
mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)
&=-(aA^{\prime}+bB^{\prime}+cC^{\prime})(\alpha A^{\prime\prime}+\beta B^{\prime\prime}+\gamma C^{\prime\prime})\\
&\quad+\frac{(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})^2}{nn}.
\end{aligned}
\]
\par\indent Setzt man also
\[
A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})=\Delta,
\]
so wird
\[
\begin{aligned}
&mm\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right)\\
&\quad=-\frac{\begin{gathered}(A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+\Delta)(A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}+\Delta)\\[-2pt]{}-(A^{\prime}A^{\prime\prime}+B^{\prime}B^{\prime\prime}+C^{\prime}C^{\prime\prime})^2\end{gathered}}{nn},
\end{aligned}
\]
[oder]
\begin{equation}\tag*{[24]}
\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}=-\Delta.
\end{equation}
Wir bemerken noch, dass
\begin{equation}\tag*{$(\FourRingCross)$}
\left\{\begin{aligned}
B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime}&=A\Delta\\
C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime}&=B\Delta\\
A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime}&=C\Delta.
\end{aligned}\right.
\end{equation}
\par\indent Wir haben uns auch davon überzeugt, dass die Bedingungsgleichungen
\[
\frac{\partial a^{\prime}}{\partial u}=\frac{\partial\alpha^{\prime}}{\partial t},\quad\text{etc.}
\]
nichts weiter besagen als dieses Ergebnis [nämlich Gleichung 24].

[Die Gleichung 24 hat folgende geometrische Bedeutung. Wird das Flächenelement
\[
mm\,dt\,du
\]
%
\SourceLeaf{388}%
\noindent mithilfe paralleler Normalen auf die Kugel vom Radius 1 abgebildet und entspricht ihm dort ein Flächenelement der Größe
\[
A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})\,dt\,du=\Delta\,dt\,du,
\]
so ist das Krümmungsmaß der Fläche im Punkt $t,u$
\[
K=\frac{\Delta}{mm}.
\]
Gleichung 24 ergibt dann
\begin{equation}\tag*{[25]}
K=-\frac1{mm}\left(\frac{\partial\partial\log m}{\partial t^2}+\frac{\partial\partial\log m}{\partial u^2}\right),
\end{equation}
$K$ lässt sich also allein durch $m$ und dessen Ableitungen ausdrücken, oder \textls[120]{das Krümmungsmaß behält denselben Wert bei allen Umformungen der Fläche, die deren Linienelement}
\[
\BareRoot{\{mm(dt^2+du^2)\}}
\]
\textls[120]{unverändert lassen.}]
\Needspace{10\baselineskip}\begin{center}[3.]\end{center}
\noindent\hspace*{1.2em} Die Differentiation von $na$ und $n\alpha$ gibt:
\[
\begin{aligned}
na^{\prime\prime}+an^{\prime\prime}&=\frac{\partial\partial A}{\partial t\partial u}+C\frac{\partial\partial B}{\partial u^2}-B\frac{\partial\partial C}{\partial u^2}=A^{(3)}+CB^{(4)}-BC^{(4)}\\
na^{\prime\prime}+\alpha n^{\prime}&=\frac{\partial\partial A}{\partial t\partial u}+B\frac{\partial\partial C}{\partial t^2}-C\frac{\partial\partial B}{\partial t^2}=A^{(3)}+BC^{(2)}-CB^{(2)}.
\end{aligned}
\]
[Mithin ist]
\[
an^{\prime\prime}-\alpha n^{\prime}=C(B^{(2)}+B^{(4)})-B(C^{(2)}+C^{(4)}),
\]
[und ebenso:
\[
\begin{aligned}
bn^{\prime\prime}-\beta n^{\prime}&=A(C^{(2)}+C^{(4)})-C(A^{(2)}+A^{(4)})\\
cn^{\prime\prime}-\gamma n^{\prime}&=B(A^{(2)}+A^{(4)})-A(B^{(2)}+B^{(4)}).]
\end{aligned}
\]
Hieraus [folgt mithilfe von 7, 8 und 9]
\[
\begin{aligned}
mmn^{\prime\prime}&=\alpha(A^{(2)}+A^{(4)})+\beta(B^{(2)}+B^{(4)})+\gamma(C^{(2)}+C^{(4)})\\
mmn^{\prime}&=a(A^{(2)}+A^{(4)})+b(B^{(2)}+B^{(4)})+c(C^{(2)}+C^{(4)}).
\end{aligned}
\]
Nun ist ferner:
\[
mmn^{\prime}+mnm^{\prime}=aA^{(2)}+bB^{(2)}+cC^{(2)}+\alpha A^{(3)}+\beta B^{(3)}+\gamma C^{(3)}.
\]
%
\SourceLeaf{389}%
[Differenziert man nämlich beide Seiten der Identität
\[
\begin{aligned}
mmnn&=A^{\prime}A^{\prime}+B^{\prime}B^{\prime}+C^{\prime}C^{\prime}+A^{\prime\prime}A^{\prime\prime}+B^{\prime\prime}B^{\prime\prime}+C^{\prime\prime}C^{\prime\prime}\\
&\quad+2A(B^{\prime}C^{\prime\prime}-C^{\prime}B^{\prime\prime})+2B(C^{\prime}A^{\prime\prime}-A^{\prime}C^{\prime\prime})+2C(A^{\prime}B^{\prime\prime}-B^{\prime}A^{\prime\prime})
\end{aligned}
\]
nach $t$ und ordnet rechts nach $A^{(2)},B^{(2)},C^{(2)}$ und $A^{(3)},B^{(3)},C^{(3)}$, so werden die Koeffizienten nach den Gleichungen 12 und 13 der Reihe nach gleich $2na,2nb,2nc$ und $2n\alpha,2n\beta,2n\gamma$. Entsprechend ergibt sich durch Differentiation nach $u$:]
\[
mmn^{\prime\prime}+mnm^{\prime\prime}=aA^{(3)}+bB^{(3)}+cC^{(3)}+\alpha A^{(4)}+\beta B^{(4)}+\gamma C^{(4)},
\]
also [wird]
\begin{equation}\tag*{$(\odot)$}
\left\{\begin{aligned}
mnm^{\prime}&=\alpha A^{(3)}+\beta B^{(3)}+\gamma C^{(3)}-aA^{(4)}-bB^{(4)}-cC^{(4)}\\
mnm^{\prime\prime}&=-\alpha A^{(2)}-\beta B^{(2)}-\gamma C^{(2)}+aA^{(3)}+bB^{(3)}+cC^{(3)}.
\end{aligned}\right.
\end{equation}
\par\indent Außerdem ist zu bemerken, [dass sich durch Differentiation von 12 und 13 unter Verwendung der Gleichungen $\FourRingCross$ ergibt:]
\[
\begin{aligned}
na^{\prime}+an^{\prime}&=A^{(2)}-A\Delta+CB^{(3)}-BC^{(3)}\\
n\alpha^{\prime\prime}+\alpha n^{\prime\prime}&=A^{(4)}-A\Delta+BC^{(3)}-CB^{(3)},
\end{aligned}
\]
also
\[
n^{\prime}a+n^{\prime\prime}\alpha+n(\alpha^{\prime\prime}+a^{\prime})=A^{(2)}+A^{(4)}-2A\Delta,
\]
oder
\[
\begin{aligned}
A^{(2)}+A^{(4)}&=n^{\prime}a+n^{\prime\prime}\alpha+(2\Delta-mmnn)A\\
B^{(2)}+B^{(4)}&=n^{\prime}b+n^{\prime\prime}\beta+(2\Delta-mmnn)B\\
C^{(2)}+C^{(4)}&=n^{\prime}c+n^{\prime\prime}\gamma+(2\Delta-mmnn)C.
\end{aligned}
\]
\Needspace{10\baselineskip}\begin{center}[4.]\end{center}
\noindent\hspace*{1.2em} Für die [auf die Ebene] abwickelbare Fläche ergibt sich aus anderen Überlegungen, dass, wenn $Q,Q^{\prime}$ beliebige Funktionen von $q$ bezeichnen und aus der Auflösung [der] Gleichung
\[
qt+Qu=1
\]
%
\SourceLeaf{390}%
\noindent hervorgeht:
\[
Q^{\prime}=F(t,u)=P,
\]
$A,B$ und $C$ Funktionen von $P$ sein müssen.

[Aus der Gleichung $qt+Qu=1$ findet man durch Differentiation nach $t$ und $u$:
\[
\begin{aligned}
q+\left(t+\frac{dQ}{dq}u\right)q^{\prime}&=0\\
Q+\left(t+\frac{dQ}{dq}u\right)q^{\prime\prime}&=0\\
\left(2+\frac{ddQ}{dq^2}q^{\prime}u\right)q^{\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(2)}&=0\\
\frac{dQ}{dq}q^{\prime}+q^{\prime\prime}+\frac{ddQ}{dq^2}u q^{\prime}q^{\prime\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(3)}&=0\\
\left(2\frac{dQ}{dq}+\frac{ddQ}{dq^2}q^{\prime\prime}u\right)q^{\prime\prime}+\left(t+\frac{dQ}{dq}u\right)q^{(4)}&=0
\end{aligned}
\]
und hieraus folgen die Identitäten:
\[
q^{\prime\prime}q^{\prime\prime}q^{(2)}-2q^{\prime\prime}q^{\prime}q^{(3)}+q^{\prime}q^{\prime}q^{(4)}=0
\]
und
\[
P^{\prime\prime}P^{\prime\prime}P^{(2)}-2P^{\prime\prime}P^{\prime}P^{(3)}+P^{\prime}P^{\prime}P^{(4)}=0.]
\]
\par\indent Dies ergibt
\[
A^{\prime\prime}A^{\prime\prime}A^{(2)}-2A^{\prime}A^{\prime\prime}A^{(3)}+A^{\prime}A^{\prime}A^{(4)}=0;
\]
Doch ist noch nicht zu sehen, wie sich diese Gleichung allein mithilfe des Obigen aus $m=1$ ableiten ließe.
\Needspace{10\baselineskip}\begin{center}[5.]\end{center}
\noindent\hspace*{1.2em} 15. Dez. Dies ist nun geklärt, obwohl sich daraus für den Fall, dass $m$ nicht konstant ist, nichts gewinnen lässt.

Es wird nämlich [wenn $m=1$ ist]
\[
\BareRoot{\{(A^{\prime}dt+A^{\prime\prime}du)^2+(B^{\prime}dt+B^{\prime\prime}du)^2+(C^{\prime}dt+C^{\prime\prime}du)^2\}}
\]
ein Binom von der Form $p^{\prime}dt+p^{\prime\prime}du$ und ein vollständiges Differential, das wir $=dq$ setzen. Dies scheint am einfachsten aus $\Delta=0$ und $\FourRingCross$ zu folgen.
%
\par\SourceLeaf{391}%
Die zweiten Differentialquotienten von $q$ seien $p^{(2)},p^{(3)},p^{(4)}$. Unter dieser Voraussetzung sind $A,B,C$ Funktionen von $q$, und so setzen wir
\[
\frac{dA}{dq}=\mathfrak{A}^{\prime},\qquad\frac{d\mathfrak{A}^{\prime}}{dq}=\mathfrak{A}^{\prime\prime},\qquad\frac{dB}{dq}=\mathfrak{B}^{\prime},\quad\text{etc.}
\]
und haben
\[
\begin{gathered}
A^{\prime}=p^{\prime}\mathfrak{A}^{\prime},\qquad A^{\prime\prime}=p^{\prime\prime}\mathfrak{A}^{\prime},\qquad B^{\prime}=p^{\prime}\mathfrak{B}^{\prime},\quad\text{etc.}\\
\begin{aligned}
A^{(2)}&=p^{\prime}p^{\prime}\mathfrak{A}^{\prime\prime}+p^{(2)}\mathfrak{A}^{\prime}\\
A^{(3)}&=p^{\prime}p^{\prime\prime}\mathfrak{A}^{\prime\prime}+p^{(3)}\mathfrak{A}^{\prime}\\
A^{(4)}&=p^{\prime\prime}p^{\prime\prime}\mathfrak{A}^{\prime\prime}+p^{(4)}\mathfrak{A}^{\prime}.
\end{aligned}
\end{gathered}
\]
[Dadurch gehen die Gleichungen 12 und 13 in die folgenden über]
\[
\begin{aligned}
na&=p^{\prime}\mathfrak{A}^{\prime}+p^{\prime\prime}(C\mathfrak{B}^{\prime}-B\mathfrak{C}^{\prime})\\
nb&=p^{\prime}\mathfrak{B}^{\prime}+p^{\prime\prime}(A\mathfrak{C}^{\prime}-C\mathfrak{A}^{\prime})\\
nc&=p^{\prime}\mathfrak{C}^{\prime}+p^{\prime\prime}(B\mathfrak{A}^{\prime}-A\mathfrak{B}^{\prime})\\[4pt]
n\alpha&=p^{\prime\prime}\mathfrak{A}^{\prime}-p^{\prime}(C\mathfrak{B}^{\prime}-B\mathfrak{C}^{\prime})\\
n\beta&=p^{\prime\prime}\mathfrak{B}^{\prime}-p^{\prime}(A\mathfrak{C}^{\prime}-C\mathfrak{A}^{\prime})\\
n\gamma&=p^{\prime\prime}\mathfrak{C}^{\prime}-p^{\prime}(B\mathfrak{A}^{\prime}-A\mathfrak{B}^{\prime}).
\end{aligned}
\]
[Aus diesen Relationen folgt auch, da $m=1$ ist:]
\[
nn=p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime}.
\]
\par\indent Die obigen beiden Formeln $\odot$ geben jetzt [da $m^{\prime}=m^{\prime\prime}=0$ ist]:
\[
\begin{aligned}
0&=p^{\prime\prime}p^{(3)}-p^{\prime}p^{(4)}+p^{\prime\prime}(p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime})\Sigma A(\mathfrak{B}^{\prime}\mathfrak{C}^{\prime\prime}-\mathfrak{C}^{\prime}\mathfrak{B}^{\prime\prime})\\
0&=p^{\prime\prime}p^{(2)}-p^{\prime}p^{(3)}+p^{\prime}(p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime})\Sigma A(\mathfrak{B}^{\prime}\mathfrak{C}^{\prime\prime}-\mathfrak{C}^{\prime}\mathfrak{B}^{\prime\prime})
\end{aligned}
\]
und hieraus
\[
p^{\prime\prime}p^{\prime\prime}p^{(2)}-2p^{\prime\prime}p^{\prime}p^{(3)}+p^{\prime}p^{\prime}p^{(4)}=0
\]
und hieraus auch
\[
A^{\prime\prime}A^{\prime\prime}A^{(2)}-2A^{\prime\prime}A^{\prime}A^{(3)}+A^{\prime}A^{\prime}A^{(4)}=0
\]
etc.
%
\SourceLeaf{392}%
\Needspace{9\baselineskip}
\begin{center}\bfseries Bemerkungen.\end{center}
\noindent\hspace*{1.2em} Am 11. Dezember 1822 hatte \textsc{Gauss} als Antwort auf eine Preisfrage der Königlichen Societät der Wissenschaften in Copenhagen seine Abhandlung \textit{Allgemeine Auflösung der Aufgabe: die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird} (Bd. IV, S. 189 bis 216) an \textsc{Schumacher} geschickt. Die vorstehenden Aufzeichnungen vom 13. bis 15. Dezember 1822, die auf einem einzelnen Blatt stehen, zeigen, dass er ihr mit voller Absicht \textsc{Newtons} stolzes Motto »Ab his via sternitur ad maiora« mitgegeben hatte. Denn die Darstellung des Quadrats des Linienelements einer beliebigen Fläche in der Form
\[
mm(dt^2+du^2)
\]
hatte ihm den Zugang zur Lösung des Problems eröffnet, das Krümmungsmaß, dessen Unveränderlichkeit bei Biegungen er schon früh erkannt hatte (vgl. S. 372), durch die Koeffizienten des Linienelements, also hier durch $mm$, und deren Ableitungen auszudrücken. Damit war die Grundlage für die \textit{Disquisitiones generales circa superficies curvas} gewonnen.

Denselben Gegenstand behandelt eine Notiz in einem Handbuch, die vermutlich ungefähr aus derselben Zeit wie die bereits auf S. 373 abgedruckte Aufzeichnung stammt.

{\itshape »Wahrscheinlich findet folgendes höchst zierliche allgemeine Theorem statt:

Ist $n=e^\nu$, so wird
\[
\begin{aligned}
\frac{\partial\partial\nu}{\partial x^2}+\frac{\partial\partial\nu}{\partial y^2}
&=\frac{n\left(\frac{\partial\partial n}{\partial x^2}+\frac{\partial\partial n}{\partial y^2}\right)-\left\{\left(\frac{\partial n}{\partial x}\right)^2+\left(\frac{\partial n}{\partial y}\right)^2\right\}}{nn}\\
&=\frac1{rr^{\prime}nn}=\frac{d\Sigma}{dS.nn}=\frac{d\Sigma}{ds},
\end{aligned}
\]
wenn $r$ und $r^{\prime}$ die beiden äussersten Krümmungshalbmesser, die auf einander senkrecht,

\noindent [bedeuten und] wenn
\begin{center}
\begin{tabular}{ccccc}
$d\Sigma$&Raum&auf&der&Himmelskugel\\
$dS$&,,&,,&,,&krummen Fläche\\
$ds$&,,&\multicolumn{3}{l}{in der Ebene}
\end{tabular}
\end{center}
[und $ds=nn\,dS$ ist.]«\par}
\begin{flushright}\textsc{Stäckel.}\end{flushright}
%
\clearpage
\pdfbookmark[1]{Die Seitenkrümmung}{de10-div-393-0}\SourceLeaf{393}%
\begin{center}\bfseries [DIE SEITENKRÜMMUNG.]\end{center}
\begin{center}\bfseries [1.]\end{center}
\noindent\hspace*{1.2em}Die Bestimmenden [eines Punktes $x,y,z$] der Fläche [seien] $t,\theta$ [und die Differentiale der Koordinaten $x,y,z$]:
\begin{equation}\tag*{[1]}
\left\{\begin{aligned}
dx&=a\,dt+\alpha\,d\theta\\
dy&=b\,dt+\beta\,d\theta\\
dz&=c\,dt+\gamma\,d\theta
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[2]}
dx^2+dy^2+dz^2=P\,dt^2+2Q\,dt\,d\theta+R\,d\theta^2.
\end{equation}
[Bezeichnen ferner] $X,Y,Z$ [die] Richtungskosinus der Normalen, so gilt]
\begin{equation}\tag*{[3]}
\left\{\begin{aligned}
\sigma X&=b\gamma-c\beta\\
\sigma Y&=c\alpha-a\gamma\\
\sigma Z&=a\beta-b\alpha.
\end{aligned}\right.
\end{equation}

[Jetzt betrachte man eine Kurve auf der Fläche.] Es seien [also] $t$ und $\theta$ Funktionen von $u$. [Dann gelten für die Richtungskosinus
\[
\begin{array}{cl}
\xi,\ \eta,\ \zeta&\text{der Tangente}\\
\xi^{\prime},\ \eta^{\prime},\ \zeta^{\prime}&\text{der Hauptnormale}\\
\xi^{\prime\prime},\ \eta^{\prime\prime},\ \zeta^{\prime\prime}&\text{der Binormale}
\end{array}
\]
folgende Gleichungen. Erstens gilt:]
%
\SourceLeaf{394}%
\begin{equation}\tag*{[4]}
\left\{\begin{aligned}
\frac{dx}{du}&=s\xi\\
\frac{dy}{du}&=s\eta\\
\frac{dz}{du}&=s\zeta;
\end{aligned}\right.
\end{equation}
[dabei wird $s$ durch die Formel bestimmt:
\begin{equation}\tag*{[5]}
ss=P\left(\frac{dt}{du}\right)^2+2Q\frac{dt}{du}\frac{d\theta}{du}+R\left(\frac{d\theta}{du}\right)^2.
\end{equation}
Zweitens gilt:]
\begin{equation}\tag*{[6]}
\left\{\begin{aligned}
\frac{d\xi}{du}&=\tau\xi^{\prime}\\
\frac{d\eta}{du}&=\tau\eta^{\prime}\\
\frac{d\zeta}{du}&=\tau\zeta^{\prime};
\end{aligned}\right.
\end{equation}
[dabei wird $\tau$ durch die Formel bestimmt:
\begin{equation}\tag*{[7]}
\tau\tau=\left(\frac{d\xi}{du}\right)^2+\left(\frac{d\eta}{du}\right)^2+\left(\frac{d\zeta}{du}\right)^2.
\end{equation}
Drittens gilt:]
\begin{equation}\tag*{[8]}
\left\{\begin{aligned}
\eta\zeta^{\prime}-\zeta\eta^{\prime}&=\xi^{\prime\prime}\\
\zeta\xi^{\prime}-\xi\zeta^{\prime}&=\eta^{\prime\prime}\\
\xi\eta^{\prime}-\eta\xi^{\prime}&=\zeta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
\par Dann gilt:
\begin{equation}\tag*{[9]}
\left\{\begin{aligned}
X\xi+Y\eta+Z\zeta&=0\\
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}&=-\cos\psi\\
X\xi^{\prime\prime}+Y\eta^{\prime\prime}+Z\zeta^{\prime\prime}&=+\sin\psi.
\end{aligned}\right.
\end{equation}

[Mit diesen Bezeichnungen hat man]
\begin{center}
}

\end{center}
%
\Needspace{10\baselineskip}
\SourceLeaf{395}%

\begin{center}\bfseries [2.]\end{center}
\noindent\hspace*{1.2em}[Setzt man
\begin{equation}\tag*{[10]}
\left\{\begin{aligned}
\frac{dt}{du}&=t^{\prime},&\frac{d\theta}{du}&=\theta^{\prime},\\
\frac{ddt}{du^2}&=t^{\prime\prime},&\frac{dd\theta}{du^2}&=\theta^{\prime\prime},
\end{aligned}\right.\qquad \frac{ds}{du}=s^{\prime},
\end{equation}
\begin{equation}\tag*{[11]}
\left\{\begin{aligned}
da&=x^{(2)}dt+x^{(3)}d\theta,&d\alpha&=x^{(3)}dt+x^{(4)}d\theta,\\
db&=y^{(2)}dt+y^{(3)}d\theta,&d\beta&=y^{(3)}dt+y^{(4)}d\theta,\\
dc&=z^{(2)}dt+z^{(3)}d\theta,&d\gamma&=z^{(3)}dt+z^{(4)}d\theta,
\end{aligned}\right.
\end{equation}
so erhält man:]
\[
\begin{aligned}
s\xi&=at^{\prime}+\alpha\theta^{\prime}\\
s\eta&=bt^{\prime}+\beta\theta^{\prime}\\
s\zeta&=ct^{\prime}+\gamma\theta^{\prime},
\end{aligned}
\]
[und daraus erhält man durch Differentiation nach $u$:]
\begin{equation}\tag*{[12]}
\left\{\begin{aligned}
s^{\prime}\xi+\xi^{\prime}s\tau&=a^{\prime}t^{\prime}+\alpha^{\prime}\theta^{\prime}+at^{\prime\prime}+\alpha\theta^{\prime\prime}\\
s^{\prime}\eta+\eta^{\prime}s\tau&=b^{\prime}t^{\prime}+\beta^{\prime}\theta^{\prime}+bt^{\prime\prime}+\beta\theta^{\prime\prime}\\
s^{\prime}\zeta+\zeta^{\prime}s\tau&=c^{\prime}t^{\prime}+\gamma^{\prime}\theta^{\prime}+ct^{\prime\prime}+\gamma\theta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
[Multipliziert man diese Gleichungen der Reihe nach mit $X,Y,Z$ und addiert sie, so ergibt sich wegen der Identitäten
\[
\begin{aligned}
aX+bY+cZ&=0\\
\alpha X+\beta Y+\gamma Z&=0,
\end{aligned}
\]
die aus Gleichung 3 folgen:]
\begin{equation}\tag*{[13]}
\left\{\begin{aligned}
-\tau s\cos\psi&=t^{\prime}t^{\prime}(Xx^{(2)}+Yy^{(2)}+Zz^{(2)})\\
&\quad+2t^{\prime}\theta^{\prime}(Xx^{(3)}+Yy^{(3)}+Zz^{(3)})\\
&\quad+\theta^{\prime}\theta^{\prime}(Xx^{(4)}+Yy^{(4)}+Zz^{(4)}),
\end{aligned}\right.
\end{equation}
[und durch diese Gleichung ist die Normalkrümmung bestimmt.]
%
\Needspace{8\baselineskip}
\SourceLeaf{396}%

\begin{center}\bfseries [3.]\end{center}
\noindent\hspace*{1.2em}Für das Maß der Seitenkrümmung der Linie, auf der $\theta$ konstant ist, [stellen wir folgende Betrachtung an.

In diesem Fall sei $t=u$, also
\[
t^{\prime}=1,\qquad \theta^{\prime}=0.
\]
Nacheinander erhält man dann:]
\begin{equation}\tag*{[$5^{\prime}$]}
aa+bb+cc=ss,\qquad ss^{\prime}=aa^{\prime}+bb^{\prime}+cc^{\prime}
\end{equation}
\begin{equation}\tag*{[$4^{\prime}$]}
\left\{\begin{aligned}s\xi&=a\\s\eta&=b\\s\zeta&=c\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[$12^{\prime}$]}
\left\{\begin{aligned}
\tau s\xi^{\prime}+\xi s^{\prime}&=a^{\prime}\\
\tau s\eta^{\prime}+\eta s^{\prime}&=b^{\prime}\\
\tau s\zeta^{\prime}+\zeta s^{\prime}&=c^{\prime}
\end{aligned}\right.
\end{equation}
\begin{equation}\tag*{[$8^{\prime}$]}
\left\{\begin{aligned}
\eta c^{\prime}-\zeta b^{\prime}&=\tau s\xi^{\prime\prime}\\
\zeta a^{\prime}-\xi c^{\prime}&=\tau s\eta^{\prime\prime}\\
\xi b^{\prime}-\eta a^{\prime}&=\tau s\zeta^{\prime\prime}.
\end{aligned}\right.
\end{equation}
[Multipliziert man die letzten drei Gleichungen jeweils mit $\sigma sX,\ \sigma sY,\ \sigma sZ$ und addiert sie, so ergibt sich nach 9:
\[
\begin{aligned}
\sigma\tau ss\sin\psi=\sigma s\{&a^{\prime}(Y\zeta-Z\eta)+b^{\prime}(Z\xi-X\zeta)\\
&+c^{\prime}(X\eta-Y\xi)\}.
\end{aligned}
\]
Es gilt aber:
\[
\sigma s(Y\zeta-Z\eta)=(c\alpha-a\gamma)c-(a\beta-b\alpha)b,
\]
also]
\[
\sigma s(Y\zeta-Z\eta)=(aa+bb+cc)\alpha-a(a\alpha+b\beta+c\gamma)
\]
[oder
\[
=P\alpha-Qa.
\]
Daraus folgt:]
\[
\sigma s^3.\frac{\tau}{s}\sin\psi=P(\alpha a^{\prime}+\beta b^{\prime}+\gamma c^{\prime})-Q(aa^{\prime}+bb^{\prime}+cc^{\prime}).
\]
%
\SourceLeaf{397}%
\noindent [Zuvor wurde gesetzt:]
\[
\begin{aligned}
aa+bb+cc&=P\\
a\alpha+b\beta+c\gamma&=Q\\
\alpha\alpha+\beta\beta+\gamma\gamma&=R,
\end{aligned}
\]
[daraus folgt:]
\[
\frac{\partial Q}{\partial t}=a^{\prime}\alpha+b^{\prime}\beta+c^{\prime}\gamma+\tfrac12\frac{\partial P}{\partial\theta}.
\]

[Setzt man nun ein für alle Mal
\[
\begin{aligned}
\frac{\partial P}{\partial t}&=P^{\prime},&\frac{\partial P}{\partial\theta}&=P^{\prime\prime},\\
\frac{\partial Q}{\partial t}&=Q^{\prime},&\frac{\partial Q}{\partial\theta}&=Q^{\prime\prime},\\
\frac{\partial R}{\partial t}&=R^{\prime},&\frac{\partial R}{\partial\theta}&=R^{\prime\prime},
\end{aligned}
\]
so ergibt sich:
\[
\sigma s^3.\frac{\tau}{s}\sin\psi=P(Q^{\prime}-\tfrac12P^{\prime\prime})-\tfrac12QP^{\prime}.
\]
Nun ist
\[
\frac{\tau}{s}\sin\psi.s\,du=\tau\sin\psi\,du
\]
das Differential der Seitenkrümmung, also ergibt sich, dass]
\[
(P(Q^{\prime}-\tfrac12P^{\prime\prime})-\tfrac12QP^{\prime})dt
\]
gleich $\sigma ss$ mal dem Differential der Seitenkrümmung [ist. Es galt aber]
\[
\begin{aligned}
\sigma\sigma&=PR-QQ\\
ss&=P;
\end{aligned}
\]
[demnach erhält man schließlich die Formel:]
\begin{equation}\tag*{[14]}
\text{Diff. d. Seitenkr.}=\frac{(PQ^{\prime}-\tfrac12PP^{\prime\prime}-\tfrac12QP^{\prime})dt}{\BareRoot{(PR-QQ)}.P}.
\end{equation}
\Needspace{7\baselineskip}
\begin{center}\bfseries [4.]\end{center}
\noindent\hspace*{1.2em}Allgemein ist [das] Differential der Seitenkrümmung
\[
\begin{aligned}
df&=\tau\,du.\sin\psi\\
&=\tau\,du\{\xi^{\prime}(Y\zeta-Z\eta)+\eta^{\prime}(Z\xi-X\zeta)+\zeta^{\prime}(X\eta-Y\xi)\},
\end{aligned}
\]
%
\SourceLeaf{398}%
\noindent [also nach 12:]
\[
\begin{aligned}
s\frac{df}{du}={}&t^{\prime}\{a^{\prime}(Y\zeta-Z\eta)+b^{\prime}(Z\xi-X\zeta)+c^{\prime}(X\eta-Y\xi)\}\\
&+\theta^{\prime}\{\alpha^{\prime}(Y\zeta-Z\eta)+\beta^{\prime}(Z\xi-X\zeta)+\gamma^{\prime}(X\eta-Y\xi)\}\\
&+t^{\prime\prime}\{a(Y\zeta-Z\eta)+b(Z\xi-X\zeta)+c(X\eta-Y\xi)\}\\
&+\theta^{\prime\prime}\{\alpha(Y\eta-Z\eta)+\beta(Z\xi-X\zeta)+\gamma(X\eta-Y\xi)\}.
\end{aligned}
\]
[Setzt man]
\[
\frac{\partial\partial x}{\partial t^2}=a^{(2)},\quad
\frac{\partial\partial x}{\partial t\,\partial\theta}=a^{(3)},\quad
\left[\frac{\partial\partial x}{\partial\theta^2}=a^{(4)},\right]
\]
[so ergibt sich]
\[
\begin{aligned}
a^{\prime}&=a^{(2)}t^{\prime}+a^{(3)}\theta^{\prime}\\
\alpha^{\prime}&=a^{(3)}t^{\prime}+a^{(4)}\theta^{\prime}\\
&\text{etc.}
\end{aligned}
\]
[und wegen der Identität $\frac{\partial a}{\partial\theta}=\frac{\partial\alpha}{\partial t}$:]
\begin{equation}\tag*{[15]}
\left\{\begin{aligned}
aa^{\prime}&=\tfrac12\frac{\partial(aa)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(aa)}{\partial\theta}.\theta^{\prime}\\
a\alpha^{\prime}&=\tfrac12\frac{\partial(aa)}{\partial\theta}.t^{\prime}+\frac{\partial(a\alpha)}{\partial\theta}.\theta^{\prime}-\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.\theta^{\prime}\\
\alpha a^{\prime}&=-\tfrac12\frac{\partial(aa)}{\partial\theta}.t^{\prime}+\frac{\partial(a\alpha)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.\theta^{\prime}\\
\alpha\alpha^{\prime}&=\tfrac12\frac{\partial(\alpha\alpha)}{\partial t}.t^{\prime}+\tfrac12\frac{\partial(\alpha\alpha)}{\partial\theta}.\theta^{\prime}.
\end{aligned}\right.
\end{equation}
[Ferner galt]
\[
\begin{aligned}s\xi&=at^{\prime}+\alpha\theta^{\prime}\\s\eta&=bt^{\prime}+\beta\theta^{\prime}\\s\zeta&=ct^{\prime}+\gamma\theta^{\prime}\end{aligned}
\]
[und]
\[
\begin{aligned}
\sigma X&=b\gamma-c\beta\\
\sigma Y&=c\alpha-a\gamma\\
\sigma Z&=a\beta-b\alpha.
\end{aligned}
\]
[Somit gilt:]
\[
\begin{aligned}
s\sigma(Y\zeta-Z\eta)&=t^{\prime}(\alpha P-aQ)+\theta^{\prime}(\alpha Q-aR)\\
s\sigma(Z\xi-X\zeta)&=t^{\prime}(\beta P-bQ)+\theta^{\prime}(\beta Q-bR)\\
s\sigma(X\eta-Y\xi)&=t^{\prime}(\gamma P-cQ)+\theta^{\prime}(\gamma Q-cR)
\end{aligned}
\]
%
\SourceLeaf{399}%
\noindent [oder auch
\[
\begin{aligned}
s\sigma(Y\zeta-Z\eta)&=\alpha(t^{\prime}P+\theta^{\prime}Q)-a(t^{\prime}Q+\theta^{\prime}R)\\
s\sigma(Z\xi-X\zeta)&=\beta(t^{\prime}P+\theta^{\prime}Q)-b(t^{\prime}Q+\theta^{\prime}R)\\
s\sigma(X\eta-Y\xi)&=\gamma(t^{\prime}P+\theta^{\prime}Q)-c(t^{\prime}Q+\theta^{\prime}R).
\end{aligned}
\]
Setzt man diese Werte von $Y\zeta-Z\eta,\ Z\xi-X\zeta,\ X\eta-Y\xi$ in den Ausdruck für $s\frac{df}{du}$ ein, so erhält man mithilfe von 15:]
\[
\begin{aligned}
ss\sigma\frac{df}{du}={}&-(t^{\prime\prime}\theta^{\prime}-\theta^{\prime\prime}t^{\prime})(PR-QQ)\\
&+(Pt^{\prime}+Q\theta^{\prime})\{(-\tfrac12P^{\prime\prime}t^{\prime}+Q^{\prime}t^{\prime}+\tfrac12R^{\prime}\theta^{\prime})t^{\prime}\\
&\hspace{5em}+(\tfrac12R^{\prime}t^{\prime}+\tfrac12R^{\prime\prime}\theta^{\prime})\theta^{\prime}\}\\
&-(Qt^{\prime}+R\theta^{\prime})\{(\tfrac12P^{\prime}t^{\prime}+\tfrac12P^{\prime\prime}\theta^{\prime})t^{\prime}\\
&\hspace{5em}+(\tfrac12P^{\prime\prime}t^{\prime}+Q^{\prime\prime}\theta^{\prime}-\tfrac12R^{\prime}\theta^{\prime})\theta^{\prime}\}.
\end{aligned}
\]
[Somit ergibt sich schließlich für $\frac{df}{du}$ die Gleichung]
\begin{equation}\tag*{[16]}
\left\{\begin{aligned}
&(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.\frac{df}{du}\\
&\quad=(t^{\prime}\theta^{\prime\prime}-\theta^{\prime}t^{\prime\prime})(PR-QQ)\\
&\qquad+\tfrac12(Pt^{\prime}+Q\theta^{\prime})(-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime})\\
&\qquad-\tfrac12(Qt^{\prime}+R\theta^{\prime})(P^{\prime}t^{\prime}t^{\prime}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}),
\end{aligned}\right.
\end{equation}
[in der außer $t^{\prime}=\frac{dt}{du}$, $t^{\prime\prime}=\frac{ddt}{du^2}$, $\theta^{\prime}=\frac{d\theta}{du}$, $\theta^{\prime\prime}=\frac{dd\theta}{du^2}$ nur die Koeffizienten $P,Q,R$ von $ss$ und deren erste Ableitungen nach $t$ und $\theta$ vorkommen.]
\Needspace{9\baselineskip}
\begin{center}\bfseries [5.]\end{center}
\noindent\hspace*{1.2em}Um den Ausdruck $\left[\text{für }\frac{df}{du}\right]$ zu vereinfachen, führe man ein [den Winkel $\chi$, den die Tangente der Kurve mit der Tangente der Linie $\theta=\text{const.}$ im betrachteten Punkt der Fläche bildet. Dann gilt:]
\begin{equation}\tag*{[17]}
\left\{\begin{aligned}
\operatorname{tang}\chi&=\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{Pt^{\prime}+Q\theta^{\prime}}\\
\cos\chi&=\frac{Pt^{\prime}+Q\theta^{\prime}}{\BareRoot{P}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}\\
\sin\chi&=\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{\BareRoot{P}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}.
\end{aligned}\right.
\end{equation}
[Ferner sei $\omega$ der Winkel zwischen den Linien $t=\text{const.}$ und $\theta=\text{const.}$,
%
\SourceLeaf{400}%
\noindent also]
\begin{equation}\tag*{[18]}
\left\{\begin{aligned}
Q&=\BareRoot{PR}.\cos\omega\\
\BareRoot{(PR-QQ)}&=\BareRoot{PR}.\sin\omega\\
\operatorname{tg}\omega.d\omega&=\tfrac12\frac{dP}{P}-\frac{dQ}{Q}+\tfrac12\frac{dR}{R},
\end{aligned}\right.
\end{equation}
[und wenn]
\[
h=\BareRoot{(PR-QQ)}
\]
[gesetzt wird:]
\begin{equation}\tag*{[$18^{\prime}$]}
2d\omega.h=Q\left(\frac{dP}{P}-2\frac{dQ}{Q}+\frac{dR}{R}\right).
\end{equation}
[Schließlich gilt, da der Winkel zwischen der Kurventangente und der Linie $t=\text{const.}$ gleich $\omega-\chi$ ist:]
\begin{equation}\tag*{[19]}
\left\{\begin{aligned}
\sin(\omega-\chi)&=\frac{t^{\prime}\BareRoot{(PR-QQ)}}{\BareRoot{R}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}\\
\cos(\omega-\chi)&=\frac{Qt^{\prime}+R\theta^{\prime}}{\BareRoot{R}\BareRoot{(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})}}.
\end{aligned}\right.
\end{equation}
[Aus der Gleichung
\[
\frac{\sin\chi}{\sin(\omega-\chi)}=\frac{\theta^{\prime}}{t^{\prime}}.\frac{\BareRoot{R}}{\BareRoot{P}}
\]
erhält man durch logarithmische Differenziation nach $u$:]
\[
\begin{aligned}
\frac{\theta^{\prime\prime}}{\theta^{\prime}}-\frac{t^{\prime\prime}}{t^{\prime}}={}&\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&-\cot(\omega-\chi)\left(\frac{d\omega}{du}-\frac{d\chi}{du}\right)+\cot\chi.\frac{d\chi}{du}
\end{aligned}
\]
[oder]
\begin{equation}\tag*{[20]}
\begin{aligned}
\frac{\theta^{\prime\prime}}{\theta^{\prime}}-\frac{t^{\prime\prime}}{t^{\prime}}={}&\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&-\cot(\omega-\chi).\frac{d\omega}{du}+\frac{ss}{t^{\prime}\theta^{\prime}\BareRoot{(PR-QQ)}}.\frac{d\chi}{du}.
\end{aligned}
\end{equation}
[Nun ergibt sich mithilfe von 17, 19 und 20]
\[
\begin{aligned}
hss\frac{df}{du}={}&\tfrac12hht^{\prime}\theta^{\prime}\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)+hss\frac{d\chi}{du}\\
&+\tfrac12\cot\chi.\theta^{\prime}h\{-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime}\}\\
&-\tfrac12\cot(\omega-\chi).t^{\prime}h\{2\theta^{\prime}\frac{d\omega}{du}h+P^{\prime}t^{\prime}t^{\prime}\\
&\hspace{8em}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}\};
\end{aligned}
\]
[mithin wird:
\begin{equation}\tag*{[21]}
\left\{\begin{aligned}
\frac{df}{du}={}&\frac{d\chi}{du}+\tfrac12\frac{ht^{\prime}\theta^{\prime}}{ss}\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)\\
&+\tfrac12\cot\chi.\frac{\theta^{\prime}}{ss}\{-P^{\prime\prime}t^{\prime}t^{\prime}+2Q^{\prime}t^{\prime}t^{\prime}+2R^{\prime}t^{\prime}\theta^{\prime}+R^{\prime\prime}\theta^{\prime}\theta^{\prime}\}\\
&-\tfrac12\cot(\omega-\chi).\frac{t^{\prime}}{ss}\{2\theta^{\prime}\frac{d\omega}{du}h+P^{\prime}t^{\prime}t^{\prime}\\
&\hspace{8em}+2P^{\prime\prime}t^{\prime}\theta^{\prime}+2Q^{\prime\prime}\theta^{\prime}\theta^{\prime}-R^{\prime}\theta^{\prime}\theta^{\prime}\}.]
\end{aligned}\right.
\end{equation}
%
\SourceLeaf{401}%
\Needspace{10\baselineskip}
\begin{center}\bfseries [6.]\end{center}
\noindent\hspace*{1.2em}Ist $df$ das Differential der Seitenkrümmung, das dem Differential $du$ entspricht, so gilt in der Notation der Herleitung:
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.df\\
&\quad=2(PR-QQ)(t^{\prime}d\theta^{\prime}-\theta^{\prime}dt^{\prime})\\
&\qquad+t^{\prime3}(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})du\\
&\qquad+t^{\prime}t^{\prime}\theta^{\prime}(-RP^{\prime}+2QQ^{\prime}+2PR^{\prime}-3QP^{\prime\prime})du\\
&\qquad+t^{\prime}\theta^{\prime}\theta^{\prime}(3QR^{\prime}-2RP^{\prime\prime}-2QQ^{\prime\prime}+PR^{\prime\prime})du\\
&\qquad+\theta^{\prime3}(RR^{\prime}-2RQ^{\prime\prime}+QR^{\prime\prime})du.
\end{aligned}
\]
Berücksichtigt man nur das erste Glied der rechten Seite der Gleichung, so ist das Integral
\[
f=\operatorname{Arc\,tang}\frac{\theta^{\prime}\BareRoot{(PR-QQ)}}{Pt^{\prime}+Q\theta^{\prime}}+\text{const.}=\chi+\text{const.}
\]
Aus der vollständigen Differenziation von $\chi$ erhält man aber (weil
\[
2\BareRoot{b}(cc+aab).d\chi=2bc.da+ac.db-2ab.dc,
\]
\[
\operatorname{tang}\chi=\frac{a\BareRoot{b}}{c}\quad\text{gesetzt,)}
\]
[die Gleichung:
\[
\begin{aligned}
&2P(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}d\chi\\
&=2(PR-QQ)(Pt^{\prime}+Q\theta^{\prime})d\theta^{\prime}+\theta^{\prime}(Pt^{\prime}+Q\theta^{\prime})d(PR-QQ)\\
&\quad-2\theta^{\prime}(PR-QQ)d(Pt^{\prime}+Q\theta^{\prime})
\end{aligned}
\]
oder]
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}d\chi\\
&\quad=2(PR-QQ)(t^{\prime}d\theta^{\prime}-\theta^{\prime}dt^{\prime})\\
&\qquad+((2QQ-PR)t^{\prime}\theta^{\prime}+QR\theta^{\prime}\theta^{\prime}).\frac{dP}{P}\\
&\qquad-2(Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime}).dQ\\
&\qquad+(Pt^{\prime}\theta^{\prime}+Q\theta^{\prime}\theta^{\prime}).dR.
\end{aligned}
\]
%
\SourceLeaf{402}%
\noindent Setzen wir dies ein, so erhalten wir
\[
\begin{aligned}
&2(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\BareRoot{(PR-QQ)}.(df-d\chi)\\
&\quad=t^{\prime3}(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})du\\
&\qquad+t^{\prime}t^{\prime}\theta^{\prime}(PR^{\prime}-3QP^{\prime\prime}-\frac{2QQ}{P}P^{\prime}+4QQ^{\prime})du\\
&\qquad+t^{\prime}\theta^{\prime}\theta^{\prime}(2QR^{\prime}-\frac{2QQ}{P}P^{\prime\prime}-\frac{RQ}{P}P^{\prime}+2RQ^{\prime}-RP^{\prime\prime})du\\
&\qquad+\theta^{\prime3}\left(RR^{\prime}-\frac{QR}{P}P^{\prime\prime}\right)du.
\end{aligned}
\]
[Die rechte Seite ist aber identisch]
\[
\begin{aligned}
=(Pt^{\prime}t^{\prime}+2Qt^{\prime}\theta^{\prime}+R\theta^{\prime}\theta^{\prime})\{&\left(-\frac QP P^{\prime}+2Q^{\prime}-P^{\prime\prime}\right)t^{\prime}du\\
&+\left(R^{\prime}-\frac QP P^{\prime\prime}\right)\theta^{\prime}du\}.
\end{aligned}
\]

Wir haben also:
\begin{equation}\tag*{[22]}
\begin{aligned}
&2P\BareRoot{(PR-QQ)}(df-d\chi)\\
&\quad=\{(-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime})t^{\prime}+(PR^{\prime}-QP^{\prime\prime})\theta^{\prime}\}du\\
&\quad=-QdP+(2PQ^{\prime}t^{\prime}+PR^{\prime}\theta^{\prime})du-PP^{\prime\prime}t^{\prime}du,
\end{aligned}
\end{equation}
[wofür man auch schreiben kann:]
\begin{equation}\tag*{[23]}
\begin{aligned}
&2\BareRoot{(PR-QQ)}(df-d\chi)\\
&\quad=\frac{-QP^{\prime}+2PQ^{\prime}-PP^{\prime\prime}}{P}dt-\frac{-RR^{\prime}+2RQ^{\prime\prime}-QR^{\prime\prime}}{R}d\theta\\
&\qquad-Q\left(\frac{P^{\prime\prime}}{P}-2\frac{Q^{\prime}}{Q}+\frac{R^{\prime\prime}}{R}\right)d\theta.
\end{aligned}
\end{equation}
\Needspace{8\baselineskip}
\begin{center}\bfseries Bemerkungen.\end{center}
\noindent\hspace*{1.2em}In \S\ 13 der \textit{Disquisitiones generales circa superficies curvas} stellt \textsc{Gauss} die Veröffentlichung weiterer Untersuchungen über die »absoluten« Eigenschaften gekrümmter Flächen in Aussicht, die wie das Krümmungsmaß und die geodätischen Linien bei Biegungen der Flächen invariant sind. Die vorstehende Notiz ist als Vorarbeit hierzu aufzufassen. Sie stammt höchstwahrscheinlich aus der Zeit zwischen 1822 und 1825 und ist auf einzelne Zettel geschrieben, augenscheinlich in großer Eile. Das erklärt wohl, warum \textsc{Gauss} die »Bestimmenden der Fläche« bald $t,u$, bald $t,\theta$ nennt, während hier durchgängig $t,\theta$ gesetzt wurde. Ebenso erklärt es wohl, warum er die Buchstaben $\sigma$ und $\psi$, die in den Gleichungen 3 und 9 vorkommen, später auch für die Größen verwendet, die hier mit $\tau$ (Gleichung 6) und $\chi$ (Gleichung 17) bezeichnet wurden. Auch sonst
%
\SourceLeaf{403}%
finden sich zahlreiche Flüchtigkeiten, die verbessert werden mussten. Insbesondere fehlt in der Formel 20 das erste Glied $\tfrac12\left(\frac1P\frac{dP}{du}-\frac1R\frac{dR}{du}\right)$. Vielleicht liegt das daran, dass \textsc{Gauss}, wie eine ausgestrichene Stelle zeigt, ursprünglich die Variablen $t,\theta$ so gewählt hatte, dass
\[
\begin{aligned}
P&=aa+bb+cc=1\\
R&=\alpha\alpha+\beta\beta+\gamma\gamma=1
\end{aligned}
\]
gilt, sodass die Linien $t=\text{const.}$ und $\theta=\text{const.}$ geodätische Linien werden. In diesem Fall nimmt die Gleichung 21 die einfache Form an:
\[
\frac{df}{du}=\frac{d\chi}{du}+\frac{\theta^{\prime}t^{\prime}}{ss}\left\{\cot\chi.Q^{\prime}t^{\prime}-\cot(\omega-\chi)\left(\frac{d\omega}{du}h+Q^{\prime\prime}\theta^{\prime}\right)\right\}.
\]
\begin{flushright}\textsc{Stäckel.}\end{flushright}
%
\clearpage
\pdfbookmark[1]{Verallgemeinerung des Satzes von Legendre}{de10-div-404-0}\SourceLeaf{404}
\begin{center}\large [VERALLGEMEINERUNG DES SATZES VON LEGENDRE.]\end{center}
\begin{center}[I.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 9. Oktober 1825.\end{center}
\indent\mbox{. . . . . . . . . .} Ich habe in diesen Tagen mit Blick auf mein künftiges Werk über Höhere Geodäsie angefangen, einen (sehr) kleinen Teil des Stoffs über die krummen Flächen in Gedanken etwas zu ordnen. Ich komme aber zu der Überzeugung, dass mich die Eigenart meiner gesamten Behandlung zwingt, um des Zusammenhangs willen \textls{sehr weit auszuholen}. Ich muss sogar meine Auffassung von den Krümmungsradien bei \textls{ebenen} Kurven voranstellen. Daher bin ich fast unsicher geworden, ob es nicht ratsamer wäre, einen Teil dieser Lehren, der rein geometrisch (in analytischer Form) ist und Neues mit Bekanntem in neuer Form verbindet, zunächst gesondert auszuarbeiten, ihn vielleicht aus dem Werk herauszulösen und als eine oder zwei Abhandlungen in unsere Commentationen aufzunehmen. Vorerst kann ich die Form der Veröffentlichung aber offenlassen und damit fortfahren, alles zu Papier zu bringen. \mbox{. . .}
%
\par\Needspace{7\baselineskip}\SourceLeaf{405}
\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 30. Oktober 1825.\end{center}
\indent\mbox{. . . . . . . . . .} Über meine Bedenken zur Gliederung meines noch auszuarbeitenden Werks über Höhere Geodäsie habe ich mich in meinem Brief wohl nicht klar ausgedrückt. Es geht dabei nicht um die Frage, ob ich meine Auffassung von den Krümmungsradien aufnehmen soll. Es geht um die immer umfangreicher werdenden ganz allgemeinen Untersuchungen über die krummen Flächen, die auf ihnen gebildeten Figuren, die Natur der kürzesten und nicht kürzesten Linien und eine Menge anderer Gegenstände, die ich hier nicht anführen kann, weil die Begriffe noch nicht gebräuchlich sind und es nicht einmal Namen dafür gibt --- ob ich all dies aufnehmen soll, zumal ich täglich mehr Themen finde, auf die ich ebenfalls zurückgehen muss. Meines Wissens wurden sie bisher nicht unter dem Gesichtspunkt betrachtet, der für den Zusammenhang des Ganzen nötig ist. Dazu gehörte (als ein unbedeutendes Beispiel) sogar die Lehre von den Krümmungsradien in Plano.

Ich hätte auch die Lehre vom Flächeninhalt der Figuren im Allgemeinen nennen können, die ich ebenfalls seit 30 und mehr Jahren unter einem Gesichtspunkt betrachtet habe, den ich bisher für neu hielt. Das war zum Teil ein Irrtum. Erst vor Kurzem habe ich eine Abhandlung von \textsc{Meister} (meiner Meinung nach ein sehr genialer Kopf) im ersten Band der Novi Commentarii Gotting. kennengelernt, in der die Sache fast genauso betrachtet und sehr schön entwickelt wird.

Diese treffliche Abhandlung ist den Mathematikern aber fast ganz unbekannt. Es würde auch nicht ausreichen, mich auf sie zu beziehen, da sie nur die ersten Grundbegriffe enthält. Bei der analytischen Behandlung geometrischer Beziehungen hat man zwar längst Linien von positivem und negativem Wert gut verstanden und erkannt, dass dabei immer ausdrücklich oder stillschweigend ein gewisser Sinn (sens, Richtung) zugrunde liegt, in dem die Linien als wachsend angesehen werden usw. Wenn man aber Flächeninhalte (areas) durch Formeln ausdrückt, muss natürlich auch ein %
%
\SourceLeaf{406}%
negativer Wert eine eigene, davon verschiedene Bedeutung haben. Der Begriff der Area muss also so festgelegt werden, dass dies klar einleuchtet. Dann muss man aber noch einen Schritt weitergehen und Figuren betrachten, deren Umfang sich einmal oder mehrmals selbst schneidet, zum Beispiel
\begin{center}
\GaussFigure{g10-003}{
}
\quad usw.
\end{center}
\noindent Man gelangt dann zu einem Gesichtspunkt, unter dem zum Beispiel der Inhalt
\begin{center}\begin{tabular}{ll}
von 1: entweder &$a-b$ oder $b-a$\\
der von 2: &$a+2b$\\
der von 3: &$a-d$ oder $d-a$
\end{tabular}\end{center}
\noindent usw. ist.

All dies ergibt eine völlig folgerichtige Theorie, die bei der allgemeinen Behandlung solcher Gegenstände unerlässlich ist. Sie lässt sich auch auf krumme Flächen anwenden, bedarf aber noch mehrerer Änderungen oder zusätzlicher Bestimmungen, wenn die krumme Fläche geschlossen ist. Sie sehen, dass selbst dieses Kapitel schon sehr umfangreich ist. Dennoch muss dies und manches andere einbezogen werden, um zum Beispiel zu einer befriedigenden Darstellung der \textls{umfassendsten Verallgemeinerung} der Methode von \textsc{Legendre} (zur Berechnung der Kugeldreiecke) zu gelangen. Darin werden die Seiten proportional zu den Sinuswerten der um $\frac13$ des sphärischen Exzesses verminderten Winkel gesetzt. Diese Verallgemeinerung besitze ich, und sie ist als Teil der Höheren Geodäsie nötig.

Auch wenn mich die mathematische Seite einer Arbeit gewöhnlich am meisten interessiert, kann ich doch nicht leugnen, dass ich, um an einer so umfangreichen Arbeit Freude zu haben, am Ende ein schön geordnetes Ganzes entstehen sehen muss, das nicht durch ein allzu buntes Erscheinungsbild entstellt wird. Darin liegt der Grund für meine Bedenken, über die sich wohl erst dann gründlich urteilen lässt,
%
\SourceLeaf{407}%
wenn ich alle Materialien zu diesen Themen beisammenhabe. Das wird aber nicht so schnell gehen, teils wegen der Menge der Gegenstände, teils wegen der zunehmenden und immer wieder neu auftretenden Schwierigkeiten. Das Nachdenken darüber wird jetzt erneut durch einige Vorlesungen unterbrochen werden.
\par\Needspace{8\baselineskip}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 21. November 1825.\end{center}
\indent\mbox{. . . . . . .} Seit einiger Zeit nehme ich einen Teil der allgemeinen Untersuchungen über die krummen Flächen wieder auf, die die Grundlage meines geplanten Werks über Höhere Geodäsie bilden sollen. Das Thema ist ebenso reichhaltig wie schwierig und lässt mich gegenwärtig gar nicht zu anderen Arbeiten kommen. Leider sehe ich, dass ich dabei \textls{sehr weit} ausholen muss, da auch das Bekannte in einer anderen, den neuen Untersuchungen angepassten Form entwickelt werden muss. Man muss dem Baum bis in alle seine Wurzelfasern folgen, und manches davon kostet mich wochenlanges angestrengtes Nachdenken. Vieles davon gehört sogar in die Geometria situs, ein noch fast ganz unbearbeitetes Feld. Der Wunsch, den ich bei meinen Arbeiten immer hatte, ihnen eine solche Vollendung zu geben, ut nihil amplius desiderari possit, erschwert sie mir natürlich außerordentlich, ebenso wie die Notwendigkeit, sie wegen anderer, damit nicht zusammenhängender Dinge oft zu unterbrechen. Wenn ich den Kopf voll davon habe, können Sie sich kaum vorstellen, wie anstrengend es für mich manchmal ist, mich vormittags nach einer schlaflosen Nacht, wie ich sie leider jetzt oft habe, mit frischem Kopf in das hineinzuversetzen, was ich meinen Zuhörern vorzutragen habe, und anschließend sofort wieder mit frischer Kraft zu meinen Überlegungen zurückzufinden. Mitunter werde ich aber durch einen glücklichen neuen Fund belohnt. So habe ich zum Beispiel die Verallgemeinerung des \textsc{Legendre}schen Theorems, nach dem auf der Kugel die Seiten proxime proportional zu den Sinuswerten der
%
\SourceLeaf{408}%
um $\frac13$ des sphärischen Exzesses verminderten Winkel sind, jetzt in eine überaus elegante Form gebracht. Sie gilt für krumme Flächen \textls{jeder} Art (wobei die Verteilung \textls{ungleich} sein muss). Inhaltlich besaß ich diese Verallgemeinerung schon seit vielen Jahren, hatte sie aber noch nicht so weit entwickelt, dass ich sie anderen mitteilen konnte. \mbox{. . . . . . .}
\par\Needspace{15\baselineskip}
\begin{center}[II.]\end{center}
\begin{center}[1.]\end{center}
\begin{center}EINFACHSTER BEWEIS DES SATZES VON LEGENDRE ÜBER SPHÄRISCHE DREIECKE.\end{center}
\begin{center}\begin{tabular}{ll}
$3\omega$ & Sphärischer Exzess\\
$A+\omega,B+\omega,C+\omega$ & Winkel\\
$a,b,c$ & Seiten\\
\multicolumn{2}{c}{$A+B+C=180^{0}.$}
\end{tabular}\end{center}
\noindent\hspace*{1.2em}Dann gilt exakt
\[
\begin{aligned}
\sin\tfrac12 a^2&=\frac{\sin\tfrac32\omega.\sin(A-\tfrac12\omega)}{\sin(B+\omega).\sin(C+\omega)}\\
\cos\tfrac12 a^2&=\frac{\sin(B-\tfrac12\omega).\sin(C-\tfrac12\omega)}{\sin(B+\omega).\sin(C+\omega)}
\end{aligned}
\]
\[
\frac{\sin\frac12 a^6}{\cos\frac12 a^2}=\frac{\sin\frac32\omega^3.\sin(A+\omega)^2.\sin(A-\frac12\omega)^4}{\begin{gathered}\sin(A+\omega)^2.\sin(A-\frac12\omega).\sin(B+\omega)^2\\.\sin(B-\frac12\omega).\sin(C+\omega)^2.\sin(C-\frac12\omega)\end{gathered}}
\]
\[
\frac{\sin\frac12 a^3}{\cos\frac12 a}.\frac{\cos\frac12 b}{\sin\frac12 b^3}=\frac{\sin(A+\omega).\sin(A-\frac12\omega)^2}{\sin(B+\omega).\sin(B-\frac12\omega)^2}
\]
\[
\begin{aligned}
\frac ab=\frac{\sin A}{\sin B}\mkern6mu{}^3\mkern-4mu\BareRoot{\Biggl(}&\frac{a^3\cos\frac12 a}{8\sin\frac12 a^3}.\frac{8\sin\frac12 b^3}{b^3\cos\frac12 b}\\
&.\frac{\sin(A+\omega).\sin(A-\frac12\omega)^2}{\sin A^3}.\frac{\sin B^3}{\sin(B+\omega).\sin(B-\frac12\omega)^2}\Biggr)
\end{aligned}
\]
\noindent oder
\[
\log\frac{a\sin B}{b\sin A}=\frac{b^4-a^4}{180}+.\, .\, .+\frac{\omega\omega}{4}\left(\frac{1}{\sin B^2}-\frac{1}{\sin A^2}\right).
\]
\noindent Mit hinreichender Genauigkeit gilt außerdem
%
\SourceLeaf{409}%
\[
aa=\frac{4\sin\frac32\omega.\sin A^2}{\sin(A+\frac12\omega).\sin(B+\frac12\omega).\sin(C+\frac12\omega)}
\]
\[
\log\frac{a\sin B}{b\sin A}=\frac{(bb-aa)(4aa+4bb-5cc)}{720}
\]
\[
\begin{aligned}
\log\frac{3\omega}{\frac12 ab\sin C}&=\tfrac12\omega\{\operatorname{cotg}A+\operatorname{cotg}B+\operatorname{cotg}C\}\\
&=\tfrac12\omega\frac{1+\cos A\cos B\cos C}{\sin A\sin B\sin C}.
\end{aligned}
\]
\par\Needspace{9\baselineskip}\begin{center}[2.]\end{center}
\noindent\hspace*{1.2em}Die allgemeine Untersuchung der Dreiecke auf krummen Flächen hat zu folgendem wichtigen Ergebnis geführt.

Seien $\BareRoot{\frac1\alpha}$, $\BareRoot{\frac1\beta}$, $\BareRoot{\frac1\gamma}$ die Radien der Kugeln, die dieselbe Krümmung haben wie die krumme Fläche jeweils an den Punkten $A,B,C$. Dann gilt
\[
\begin{aligned}
\log\frac{b\sin C}{c\sin B}&=\tfrac1{24}(bb-cc)\alpha+\tfrac1{48}(-aa+3bb-3cc)\beta\\
&\quad+\tfrac1{48}(aa+3bb-3cc)\gamma\\
A+B+C&=180^{0}+\tfrac16(\alpha+\beta+\gamma)bc\sin A,
\end{aligned}
\]
\noindent und wenn man
\[
\begin{aligned}
dA&=\frac{bc\sin A}{24}(2\alpha+\beta+\gamma)\\
dB&=\frac{bc\sin A}{24}(\alpha+2\beta+\gamma)\\
dC&=\frac{bc\sin A}{24}(\alpha+\beta+2\gamma)
\end{aligned}
\]
\noindent setzt, so erhält man
\[
\frac{\sin(A-dA)}a=\frac{\sin(B-dB)}b=\frac{\sin(C-dC)}c.
\]
\indent Es ist nicht nötig zu erwähnen, dass hier $A,B,C$ die Winkel des sphäroidischen Dreiecks selbst bezeichnen.

So ergeben sich zum Beispiel in unserem größten Dreieck zwischen Hohe\-hagen---Brocken---Inselsberg die Winkelkorrekturen
\begin{center}\begin{tabular}{lrr}
Inselsberg & $-4\overset{\prime\prime}{,}95247$ & $4\overset{\prime\prime}{,}95119$\\
Hohehagen & $-4{,}95264$ & $4{,}95102$\\
Brocken & $-4{,}95273$ & $4{,}95093$\\
Summe & $-14{,}85784$ & $14{,}85314.$
\end{tabular}\end{center}
%
\par\SourceLeaf{410}\Needspace{10\baselineskip}\begin{center}[3.]\end{center}
\noindent\hspace*{1.2em}Die wichtigsten Schritte im Beweis der vorstehenden Sätze sind die folgenden.

Sei $r$ die Länge einer vom Punkt $A$ ausgehenden kürzesten Linie auf der krummen Fläche, $\theta$ der Winkel, den sie mit einer ähnlichen festen Linie bildet, $\BareRoot{\frac1f}$ der Radius der Kugel, die dieselbe Krümmung hat wie die krumme Fläche am Endpunkt von $r$, und $\rho d\theta$ das Linienelement zwischen zwei Punkten, denen $r,\theta$ und $r,\theta+d\theta$ zugeordnet sind. Somit sind sowohl $f$ als auch $\rho$ Funktionen von $r$ und $\theta$, und es gilt
\[
\frac{\partial\partial\rho}{\partial r^2}=-f\rho.
\]
\indent Sei $dt$ ein Element einer zweiten kürzesten Linie und $\zeta$ sein Winkel mit dem zugehörigen $r$. Dann gilt
\[
dr=dt.\cos\zeta,\quad\rho d\theta=dt.\sin\zeta,\quad d\zeta=-\frac{\partial\rho}{\partial r}.d\theta.
\]
\noindent Setzt man
\[
f=F+F^{\prime}r+F^{\prime\prime}rr+.\, .\, .,
\]
\noindent so ergibt sich
\[
\begin{aligned}
\rho={}&r+*-\tfrac16Fr^3-\tfrac1{12}F^{\prime}r^4-(\tfrac1{20}F^{\prime\prime}-\tfrac1{120}FF)r^5\\
&-(\tfrac1{30}F^{\prime\prime\prime}-\tfrac1{120}FF^{\prime})r^6+.\, .\, .\\
\rho={}&r+*-\tfrac1{12}(F+f)r^3+*+(\tfrac1{30}F^{\prime\prime}+\tfrac1{120}FF)r^5\\
&+(\tfrac1{20}F^{\prime\prime\prime}+\tfrac1{120}FF^{\prime})r^6+.\, .\, .
\end{aligned}
\]
\[
\begin{aligned}
d\log\sin\zeta&=-\frac{\partial\rho}{\partial r}\frac1\rho dr\\
&=-\frac{dr}r+rdr\Bigl\{\tfrac13F+\tfrac14F^{\prime}r+(\tfrac15F^{\prime\prime}+\tfrac1{45}FF)rr\\
&\qquad+(\tfrac16F^{\prime\prime\prime}+\tfrac1{36}FF^{\prime})r^3+.\, .\, .\Bigr\},
\end{aligned}
\]
\[
\begin{aligned}
d\log(r\sin\zeta)={}&\tfrac1{12}(F+3f)rdr-(\tfrac1{20}F^{\prime\prime}-\tfrac1{45}FF)r^3dr\\
&-(\tfrac1{12}F^{\prime\prime\prime}-\tfrac1{36}FF^{\prime})r^4dr+.\, .\, .
\end{aligned}
\]
\indent Man hat nun [in dem geodätischen Dreieck $ABC$] für $\theta=0$:
\[
\zeta=180^{0}-B,\quad r=c,\quad f=\beta,\quad F=\alpha,\quad t=0
\]
\noindent [und für] $\theta=A$:
\[
\zeta=C,\quad r=b,\quad f=\gamma,\quad t=a.
\]
\begin{center}
\GaussFigure{g10-006}{
}
\end{center}
\noindent\hspace*{1.2em}[Ferner ist] allgemein
%
\SourceLeaf{411}%
\[
rr=cc+tt-2tc\cos B,\quad[rdr=(t-c\cos B)dt]
\]
\noindent [und]
\[
f=\beta+\frac{t(\gamma-\beta)}a;
\]
\noindent [folglich erhält man durch Integration der Formel für $d\log(r\sin\zeta)$ nach $t$ von $0$ bis $a$:]
\[
\begin{aligned}
\log\frac{b\sin C}{c\sin B}&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac14(\gamma-\beta)\int\frac{tt-tc\cos B}a\,dt\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac1{24}(\gamma-\beta)(2aa-3ac\cos B)\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac18\beta(bb-cc)\\
&\quad+\tfrac1{48}(\gamma-\beta)(aa+3bb-3cc)\\
&=\tfrac1{24}\alpha(bb-cc)+\tfrac1{48}\beta(-aa+3bb-3cc)\\
&\quad+\tfrac1{48}\gamma(aa+3bb-3cc).
\end{aligned}
\]
\begin{flushright}W. Z. B. W.\end{flushright}
\par\Needspace{9\baselineskip}\begin{center}\textbf{Bemerkungen.}\end{center}
\noindent\hspace*{1.2em}Die Notiz [II] steht in einem Notizbuch kurz vor einer auf S. 444 abgedruckten Aufzeichnung mit dem Datum 1825. Dez. 4. Man darf daher annehmen, dass \textsc{Gauss} sie bei der Abfassung der unter [I] abgedruckten Briefe an \textsc{Olbers} und \textsc{Schumacher} niedergeschrieben hat. Den Inhalt des ersten Abschnitts der Notiz [II] hat \textsc{Gauss} im Jahr 1841 in \textsc{Crelle}s Journal veröffentlicht. Der Vollständigkeit halber wurde diese kleine, in den vierten Band der Werke nicht aufgenommene Abhandlung auch auf S. 451 bis 452 dieses Bandes abgedruckt.

In den \textit{Disquisitiones generales circa superficies curvas} § 28 sind die Winkelkorrekturen auf S. 402 wie folgt angegeben.
\begin{center}\begin{tabular}{lr}
Inselsberg & $4\overset{\prime\prime}{,}95131$\\
Hohehagen & $4{,}95113$\\
Brocken & $4{,}95104$\\
Summe & $14{,}85348$
\end{tabular}\end{center}
\noindent\hspace*{1.2em}Die Figur auf S. 403 wurde dem Text hinzugefügt.
\begin{flushright}Stäckel.\end{flushright}
%
\clearpage
\pdfbookmark[1]{Zur Transformation der Flächen}{de10-div-412-0}\SourceLeaf{412}
\begin{center}\large ZUR TRANSFORMATION DER FLÄCHEN.\end{center}
\noindent\hspace*{1.2em}Die Punkte einer an sich gegebenen Fläche, deren Form noch unbestimmt bleibt, werden durch $r$ und $\theta$ bestimmt. Dabei bezeichnet $r$ den Abstand von einem gegebenen Punkt, gemessen entlang einer kürzesten Linie, und $\theta$ den Winkel dieser kürzesten Linie mit einer festen anderen [kürzesten Linie], die ebenfalls durch diesen Punkt geht. Jede Linie, für die $\theta$ konstant ist, wird dann von jeder anderen, für die $r$ konstant ist, im rechten Winkel geschnitten. Setzt man ein Element der letzteren Linie $=md\theta$, so hängt $m$ nur von der Natur der Fläche ab, jedoch nicht von ihrer Form, und ist somit eine gegebene Funktion von $r$ und $\theta$.

Sobald man der Fläche eine bestimmte Form gegeben hat, gilt für eine Linie, auf der $\theta$ konstant ist, Folgendes.

Es seien $x,y,z$ unbestimmte Koordinaten eines Punkts dieser Linie. Ferner sei
\[
\begin{array}{lll}
\displaystyle\frac{\partial x}{\partial r}=\xi,&\displaystyle\frac{\partial y}{\partial r}=\eta,&\displaystyle\frac{\partial z}{\partial r}=\zeta,\\[6pt]
\displaystyle\frac{\partial\xi}{\partial r}=pX,&\displaystyle\frac{\partial\eta}{\partial r}=pY,&\displaystyle\frac{\partial\zeta}{\partial r}=pZ,
\end{array}
\]
\noindent wobei
\[
p=\BareRoot{\left(\frac{\partial\xi^2}{\partial r^2}+\frac{\partial\eta^2}{\partial r^2}+\frac{\partial\zeta^2}{\partial r^2}\right)},
\]
\noindent also ist $\dfrac1p$ der Krümmungsradius, und es gilt
\[
XX+YY+ZZ=1.
\]
%
\SourceLeaf{413}%
\noindent Dann geben $X,Y,Z$ die Richtung der Normalen zur Oberfläche an, und es gilt ferner
\begin{equation}\tag{1}
\begin{aligned}
\frac{\partial x}{\partial\theta}&=m(\eta Z-\zeta Y),&\frac{\partial y}{\partial\theta}&=m(\zeta X-\xi Z),\\
\frac{\partial z}{\partial\theta}&=m(\xi Y-\eta X).
\end{aligned}
\end{equation}
\indent Hieraus sieht man, dass die ganze Fläche eine bestimmte Lage erhält, sobald man einer einzigen Linie mit konstantem $\theta$ eine bestimmte Lage im Raum zugewiesen hat.

Differenziert man (1), so ergibt sich:
\begin{equation}\tag{2}
\left\{\begin{aligned}
\frac{\partial\xi}{\partial\theta}&=\frac{\partial m}{\partial r}(\eta Z-\zeta Y)+m\left(\eta\frac{\partial Z}{\partial r}-\zeta\frac{\partial Y}{\partial r}\right)\\
\frac{\partial\eta}{\partial\theta}&=\frac{\partial m}{\partial r}(\zeta X-\xi Z)+m\left(\zeta\frac{\partial X}{\partial r}-\xi\frac{\partial Z}{\partial r}\right)\\
\frac{\partial\zeta}{\partial\theta}&=\frac{\partial m}{\partial r}(\xi Y-\eta X)+m\left(\xi\frac{\partial Y}{\partial r}-\eta\frac{\partial X}{\partial r}\right)\\
\xi.\frac{\partial m}{\partial r}&=\frac{Y\partial\zeta-Z\partial\eta}{\partial\theta}\\
\eta.\frac{\partial m}{\partial r}&=\frac{Z\partial\xi-X\partial\zeta}{\partial\theta}\\
\zeta.\frac{\partial m}{\partial r}&=\frac{X\partial\eta-Y\partial\xi}{\partial\theta}\\
\frac{\partial m}{\partial r}&=\BareRoot{\Biggl\{}\frac{\partial\xi^2+\partial\eta^2+\partial\zeta^2}{\partial\theta^2}\\
&\quad-\left(X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta}\right)^2\Biggr\}.
\end{aligned}\right.
\end{equation}
\indent Erneutes Differenzieren ergibt, wenn man $\dfrac{\partial X}{\partial r}=X^{\prime}$, $\dfrac{\partial X^{\prime}}{\partial r}=X^{\prime\prime}$ usw. setzt:
\begin{equation}\tag{3}
\left\{\begin{aligned}
X.\frac{\partial p}{\partial\theta}+p.\frac{\partial X}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\eta Z-\zeta Y)\\
&\quad+2\frac{\partial m}{\partial r}(\eta Z^{\prime}-\zeta Y^{\prime})\\
&\quad+m(\eta Z^{\prime\prime}-\zeta Y^{\prime\prime})+mp(YZ^{\prime}-ZY^{\prime})\\
Y.\frac{\partial p}{\partial\theta}+p.\frac{\partial Y}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\zeta X-\xi Z)\\
&\quad+2\frac{\partial m}{\partial r}(\zeta X^{\prime}-\xi Z^{\prime})\\
&\quad+m(\zeta X^{\prime\prime}-\xi Z^{\prime\prime})+mp(ZX^{\prime}-XZ^{\prime})\\
Z.\frac{\partial p}{\partial\theta}+p.\frac{\partial Z}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}(\xi Y-\eta X)\\
&\quad+2\frac{\partial m}{\partial r}(\xi Y^{\prime}-\eta X^{\prime})\\
&\quad+m(\xi Y^{\prime\prime}-\eta X^{\prime\prime})+mp(XY^{\prime}-YX^{\prime}).
\end{aligned}\right.
\end{equation}
\indent Hieraus:
\[
\begin{aligned}
\xi.\frac{\partial X}{\partial\theta}+\eta.\frac{\partial Y}{\partial\theta}+\zeta.\frac{\partial Z}{\partial\theta}
&=m(\xi YZ^{\prime}+\eta ZX^{\prime}+\zeta XY^{\prime}\\
&\quad-\xi ZY^{\prime}-\eta XZ^{\prime}-\zeta YX^{\prime})
\end{aligned}
\]
\noindent [oder, da]
\[
\eta Z^{\prime}-\zeta Y^{\prime}=qX,\quad\zeta X^{\prime}-\xi Z^{\prime}=qY,\quad\xi Y^{\prime}-\eta X^{\prime}=qZ
\]
%
\SourceLeaf{414}%
\noindent [gilt:]
\begin{equation}\tag{4}
\xi.\frac{\partial X}{\partial\theta}+\eta.\frac{\partial Y}{\partial\theta}+\zeta.\frac{\partial Z}{\partial\theta}=-mq
\end{equation}
\noindent [und]
\begin{equation}\tag{5}
\begin{aligned}
(YZ^{\prime}-ZY^{\prime})\frac{\partial X}{\partial\theta}+(ZX^{\prime}-XZ^{\prime})\frac{\partial Y}{\partial\theta}&\\
+(XY^{\prime}-YX^{\prime})\frac{\partial Z}{\partial\theta}&=\frac{\partial\partial m}{\partial r^2}.
\end{aligned}
\end{equation}
\indent Die Bedeutung der Gleichung (4) lässt sich so veranschaulichen. Es sind $dr$ und $md\theta$ zwei aufeinander senkrechte Linienelemente auf der Fläche. Auf der Himmelskugel stellen $Q,Q^{\prime},Q^{\prime\prime}$ die Normalen in $P,P^{\prime},P^{\prime\prime}$ in dieser Reihenfolge dar. $QR^{\prime}$ stellt die Vertikalebene durch $PP^{\prime}$ dar, $QR^{\prime\prime}$ die Vertikalebene durch $PP^{\prime\prime}$. Dann bedeutet:
\begin{center}
\GaussFigure{g10-007}{
}
\end{center}
\noindent\hspace*{1.2em}Gleichung (5), dass für den Flächeninhalt gilt
\[
2QQ^{\prime}Q^{\prime\prime}=\frac{\partial\partial m}{m\partial r^2}PP^{\prime}.PP^{\prime\prime}.
\]
\par\Needspace{9\baselineskip}\begin{center}\textbf{BEMERKUNG.}\end{center}
\noindent\hspace*{1.2em}Die vorstehende Notiz findet sich in einem Handbuch. Sie stammt vermutlich aus dem Jahr 1825 und enthält Ergebnisse der Forschungen, die \textsc{Gauss} in den nachfolgend abgedruckten \textit{Neuen allgemeinen Untersuchungen über die krummen Flächen} ausführlich darzustellen begonnen hat.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\pdfbookmark[1]{Neue allgemeine Untersuchungen über die krummen Flächen [1825]}{de10-div-415-0}\SourceLeaf{415}%
\begin{center}\large NEUE ALLGEMEINE UNTERSUCHUNGEN\\[4pt] ÜBER\\[4pt] DIE KRUMMEN FLÄCHEN.\\[7pt] [1825.]\end{center}
\noindent\hspace*{1.2em}Zwar besteht der eigentliche Zweck dieses Werks in der Ausarbeitung neuer Lehrsätze über seinen Gegenstand. Doch werden wir anfangs auch das bereits Bekannte entwickeln, teils des Zusammenhangs und der Vollständigkeit wegen, teils weil sich unsere Art der Behandlung von der bisherigen unterscheidet. Aus denselben Gründen werden wir sogar zuerst einige Bemerkungen über Kurven in der Ebene vorausschicken.

\Needspace{5\baselineskip}
\begin{center}1.\end{center}
\noindent\hspace*{1.2em}Um die verschiedenen Richtungen gerader Linien in einer Ebene bequem miteinander vergleichen zu können, denke man sich in derselben Ebene um einen beliebigen Mittelpunkt einen Kreis mit dem Radius $1$ beschrieben. Die Lage des parallel zu einer vorgegebenen Linie gezogenen Radius dieses Kreises veranschaulicht dann die Lage jener Linie. Die Neigung zweier Geraden zueinander wird durch den Winkel der beiden darstellenden Radien oder durch den Bogen zwischen ihren Endpunkten gemessen. Wo eine genaue Bestimmung nötig ist, muss selbstverständlich bei jeder\space%
%
\SourceLeaf{416}%
Geraden auch angegeben werden, in welchem Sinn man sie sich als durchlaufen denkt. Ohne diese Unterscheidung würde die Richtung einer Geraden stets zwei entgegengesetzten Radien entsprechen.

\Needspace{5\baselineskip}
\begin{center}2.\end{center}
\noindent\hspace*{1.2em}Im Hilfskreis nimmt man einen beliebigen Radius als den ersten oder seinen Endpunkt auf dem Umfang als Anfangspunkt an und entscheidet, in welchem Sinn man die Bögen von dort aus positiv zählen will (von links nach rechts oder umgekehrt). In entgegengesetzter Richtung gelten die Bögen also als negativ. So wird jede Richtung einer Geraden in Grad etc. oder durch eine Zahl ausgedrückt, die sie in Teilen des Radius angibt.

Angaben, die sich um $360^{0}$ oder ein Vielfaches davon unterscheiden, beziehen sich also eigentlich auf dieselben Richtungen und können im Allgemeinen als gleichwertig betrachtet werden. Wird jedoch auch berücksichtigt, wie eine veränderliche Neigung entsteht, kann es nötig sein, solche Angaben sorgfältig zu unterscheiden.

Hat man sich z. B. entschieden, die Bögen von links nach rechts zu zählen, und entsprechen den beiden Geraden $l,l^{\prime}$ die Richtungen $L,L^{\prime}$, so ist $L^{\prime}-L$ die Neigung dieser Geraden zueinander. Man sieht leicht, dass, sofern $L^{\prime}-L$ zwischen $-180^{0}$ und $+180^{0}$ liegt, der positive oder negative Wert zugleich anzeigt, ob $l^{\prime}$ vom Schnittpunkt aus rechts oder links von $l$ liegt. Allgemein entscheidet dies das Vorzeichen von $\sin(L^{\prime}-L)$.

Es sei $aa^{\prime}$ ein Stück einer gekrümmten Linie, und den Tangenten in $a,a^{\prime}$ entsprächen jeweils die Richtungen $\alpha,\alpha^{\prime}$. Diese Buchstaben sollen die betreffenden Punkte des Hilfskreises bezeichnen, während ihre Bogenabstände vom Anfangspunkt mit $A,A^{\prime}$ bezeichnet werden. Die Größe des Kreisbogens $\alpha\alpha^{\prime}$ oder $A^{\prime}-A$ heißt die \textls[100]{Amplitudo} von $aa^{\prime}$.

Der Vergleich der Amplitudo des Bogens $aa^{\prime}$ mit seiner Länge führt uns zum Begriff der Krümmung. Es sei $l$ ein beliebiger Punkt des\space%
%
\SourceLeaf{417}%
Bogens $aa^{\prime}$, und bezogen auf diesen Punkt bezeichne $\lambda,\Lambda$ dasselbe wie $\alpha,A$ und $\alpha^{\prime},A^{\prime}$ in Bezug auf $a$ und $a^{\prime}$. Ist nun $\alpha\lambda$ oder $\Lambda-A$ dem Bogenstück $al$ proportional, so sagen wir, dass $aa^{\prime}$ auf seiner ganzen Länge gleichförmig gekrümmt ist, und nennen
\[
\frac{\Lambda-A}{al}
\]
das Krümmungsmaß oder kurz die Krümmung. Man sieht leicht, dass dies nur dann eintritt, wenn $aa^{\prime}$ wirklich ein Kreisbogen ist, und dass seine Krümmung dann nach unserer Definition $=\pm\dfrac1r$ ist, wenn $r$ den Radius bezeichnet. Fasst man $r$ stets als positiv auf, so gilt das obere oder untere Vorzeichen, je nachdem, ob der Mittelpunkt rechts oder links vom Bogen $aa^{\prime}$ liegt ($a$ als Anfangspunkt und $a^{\prime}$ als Endpunkt betrachtet und die Richtungen im Hilfskreis von links nach rechts gezählt). Ändert man eine dieser Bedingungen, so ändert sich das Vorzeichen. Ändert man zwei, so wird das ursprüngliche Vorzeichen wiederhergestellt.

Ist dagegen $\Lambda-A$ nicht proportional zu $al$, so nennen wir den Bogen ungleichförmig gekrümmt. Der Quotient
\[
\frac{\Lambda-A}{al}
\]
kann dann seine mittlere Krümmung heißen. Die Krümmung im eigentlichen Sinn setzt dagegen stets voraus, dass die Stelle bestimmt ist. Sie wird durch die mittlere Krümmung eines Elements an dieser Stelle definiert und ist also
\[
=\frac{d\Lambda}{dal}.
\]
Man sieht also, dass Bogen, Amplitudo und Krümmung in demselben Verhältnis zueinander stehen wie Zeit, Bewegung und Geschwindigkeit oder Volumen, Masse und Dichte. Der Kehrwert der Krümmung, nämlich
\[
\frac{dal}{d\Lambda}
\]
heißt der Krümmungsradius an der Stelle $l$. Unter den obigen Voraussetzungen heißt die Kurve an dieser Stelle nach rechts konkav und nach links konvex, wenn der Wert der Krümmung oder des Krümmungsradius positiv ist. Bei einem negativen Wert verhält es sich umgekehrt.
%
\par\SourceLeaf{418}%
\Needspace{5\baselineskip}
\begin{center}3.\end{center}
\noindent\hspace*{1.2em}Beziehen wir die Lage der Punkte in der Ebene auf zwei zueinander senkrechte Koordinatenachsen, denen die Richtungen $0$ und $90^{0}$ entsprechen, so stellt die erste Koordinate den in Richtung der ersten Achse gemessenen Abstand von der zweiten Achse dar, die zweite hingegen den in Richtung der zweiten Achse gemessenen Abstand von der ersten. Bezeichnen ferner $x,y$ die Koordinaten eines beliebigen Punkts der gekrümmten Linie, $s$ ihre Länge von einem beliebigen Anfangspunkt bis zu diesem Punkt, $\varphi$ die Richtung der Tangente an diesem Punkt und $r$ den Krümmungsradius, so gilt
\[
\begin{aligned}
dx&=\cos\varphi.ds\\
dy&=\sin\varphi.ds\\
r&=\frac{ds}{d\varphi}.
\end{aligned}
\]

Wird die Gestalt der gekrümmten Linie durch die Gleichung $V=0$ dargestellt, wobei $V$ eine Funktion von $x$ und $y$ ist, und setzt man
\[
dV=pdx+qdy,
\]
so gilt auf der gekrümmten Linie
\[
pdx+qdy=0
\]
und damit
\[
p\cos\varphi+q\sin\varphi=0,
\]
woraus folgt
\[
\operatorname{tang}\varphi=-\frac pq.
\]
Ferner gilt
\[
\cos\varphi.dp+\sin\varphi.dq-(p\sin\varphi-q\cos\varphi)d\varphi=0.
\]
Setzt man also nach einem bekannten Lehrsatz
\[
\begin{aligned}
dp&=Pdx+Qdy\\
dq&=Qdx+Rdy,
\end{aligned}
\]
%
\SourceLeaf{419}%
\noindent so gilt
\[
(P\cos\varphi^2+2Q\cos\varphi\sin\varphi+R\sin\varphi^2)ds=(p\sin\varphi-q\cos\varphi)d\varphi,
\]
also
\[
\frac1r=\frac{P\cos\varphi^2+2Q\cos\varphi\sin\varphi+R\sin\varphi^2}{p\sin\varphi-q\cos\varphi}
\]
oder, da
\[
\cos\varphi=\frac{\mp q}{\BareRoot{(pp+qq)}},\qquad\sin\varphi=\frac{\pm p}{\BareRoot{(pp+qq)}}:
\]
\[
\pm\frac1r=\frac{Pqq-2Qpq+Rpp}{(pp+qq)^{\frac32}}.
\]

\Needspace{5\baselineskip}
\begin{center}4.\end{center}
\noindent\hspace*{1.2em}Das zweideutige Vorzeichen in der letzten Formel mag zunächst auffallen, erweist sich aber bei näherer Betrachtung als völlig in Ordnung. Dieser Ausdruck hängt nämlich nur von den partiellen Differentialen von $V$ ab, und die Funktion $V$ stellt für sich nur die Gestalt der gekrümmten Linie dar, ohne anzugeben, in welchem Sinn man sie sich als durchlaufen denkt. Daher muss die Frage, ob die Kurve nach rechts oder nach links konvex ist, offenbleiben, bis dieser Sinn auf andere Weise bestimmt ist. Ebenso verhält es sich mit der Bestimmung von $\varphi$ durch seine Tangente, bei der für sich genommen eine Unbestimmtheit von $180^{0}$ bleibt. Der Sinn, in dem die Kurve durchlaufen wird, lässt sich auf verschiedene Arten angeben.

I. Durch das Vorzeichen der Änderung von $x$. Nimmt $x$ zu, so muss $\cos\varphi$ positiv sein. Daher gelten die oberen Vorzeichen, wenn $q$ einen negativen Wert hat, und die unteren, wenn $q$ einen positiven Wert hat. Nimmt $x$ ab, gilt das Umgekehrte.

II. Durch das Vorzeichen der Änderung von $y$. Nimmt $y$ zu, so erfordert ein positiver Wert von $p$ die oberen und ein negativer die unteren Vorzeichen. Umgekehrt verhält es sich bei abnehmendem $y$.

III. Durch das Vorzeichen des Werts, den die Funktion $V$ annimmt, wenn man die Kurve verlässt. Die Änderungen von $x,y$ beim Verlassen der Kurve senkrecht zur Tangente nach rechts, also in Richtung $\varphi+90^{0}$, seien $\delta x,\delta y$, bei der Länge der Normalen $=\delta\varrho$. Man hat dann\space%
%
\SourceLeaf{420}%
offenbar
\[
\begin{aligned}
\delta x&=\delta\varrho.\cos(\varphi+90^{0})\\
\delta y&=\delta\varrho.\sin(\varphi+90^{0})
\end{aligned}
\]
oder
\[
\begin{aligned}
\delta x&=-\delta\varrho.\sin\varphi\\
\delta y&=+\delta\varrho.\cos\varphi.
\end{aligned}
\]
Wenn $\delta\varrho$ unendlich klein ist, gilt
\[
\begin{aligned}
\delta V&=p\delta x+q\delta y\\
&=(-p\sin\varphi+q\cos\varphi)\delta\varrho\\
&=\mp\delta\varrho\BareRoot{(pp+qq)}
\end{aligned}
\]
und auf der Kurve selbst ist $V$ $=0$. Daher gelten die oberen Vorzeichen, wenn $V$ beim Durchgang durch die Kurve von links nach rechts vom Positiven ins Negative übergeht, und umgekehrt. Verbindet man dies mit dem, was am Ende des 2. Artikels gesagt wurde, so folgt, dass die Kurve immer nach der Seite konvex ist, auf der $V$ das Vorzeichen annimmt, das
\[
Pqq-2Qpq+Rpp
\]
hat.

Ist z. B. die Kurve ein Kreis und setzt man
\[
V=xx+yy-aa,
\]
so gilt
\[
\begin{gathered}
p=2x,\qquad q=2y,\\
P=2,\qquad Q=0,\qquad R=2,\\
Pqq-2Qpq+Rpp=8yy+8xx=8aa,\\
(pp+qq)^{\frac32}=8a^3,\\
r=\pm a
\end{gathered}
\]
und die Kurve ist nach der Seite konvex, auf der
\[
xx+yy>aa,
\]
wie es sein soll.
%
\par\SourceLeaf{421}%
\noindent\hspace*{1.2em}Beim Fortschreiten entlang der Kurve bleiben also die Seite, zu der sie konvex ist, oder die Vorzeichen in den obigen Formeln unverändert, solange
\[
\frac{\delta V}{\delta\varrho}
\]
sein Vorzeichen nicht ändert. Sofern $V$ eine stetige Funktion ist, kann ein solcher Vorzeichenwechsel erst nach einem Durchgang durch den Wert $0$ eintreten. Das setzt aber notwendig voraus, dass zugleich $p$ und $q=0$ werden. An einer solchen Stelle wird der Krümmungsradius unendlich groß, oder die Krümmung verschwindet. Da dann hier, im Allgemeinen gesprochen,
\[
-p\sin\varphi+q\cos\varphi
\]
sein Vorzeichen ändert, liegt hier ein Wendepunkt vor.

\Needspace{5\baselineskip}
\begin{center}5.\end{center}
\noindent\hspace*{1.2em}Der Fall, in dem die Natur der Kurve dadurch ausgedrückt wird, dass $y$ einer gegebenen Funktion von $x$ gleichgesetzt wird, nämlich $y=X$, ist im vorigen Fall enthalten, wenn man
\[
V=X-y
\]
setzt. Setzt man
\[
dX=X^{\prime}dx,\qquad dX^{\prime}=X^{\prime\prime}dx,
\]
so erhält man
\[
\begin{gathered}
p=X^{\prime},\qquad q=-1,\\
P=X^{\prime\prime},\qquad Q=0,\qquad R=0,
\end{gathered}
\]
also
\[
\pm\frac1r=\frac{X^{\prime\prime}}{(1+X^{\prime}X^{\prime})^{\frac32}}.
\]
Da $q$ hier negativ ist, gilt für zunehmendes $x$ das obere Vorzeichen. Man kann es hier also kurz so ausdrücken: Bei positivem $X^{\prime\prime}$ ist die Kurve zu der Seite konkav, auf der die $y$-Achse gegenüber der $x$-Achse liegt. Bei negativem $X^{\prime\prime}$ ist die Kurve zu dieser Seite konvex.
%
\Needspace{5\baselineskip}
\SourceLeaf{422}%
\begin{center}6.\end{center}
\noindent\hspace*{1.2em}Betrachtet man $x$ und $y$ als Funktionen von $s$, so nehmen die Formeln eine noch elegantere Gestalt an. Man setze
\[
\begin{aligned}
\frac{dx}{ds}&=x^{\prime},&\qquad \frac{dx^{\prime}}{ds}&=x^{\prime\prime},\\
\frac{dy}{ds}&=y^{\prime},&\frac{dy^{\prime}}{ds}&=y^{\prime\prime}.
\end{aligned}
\]
Dann gilt
\[
\begin{aligned}
x^{\prime}&=\cos\varphi,&\qquad y^{\prime}&=\sin\varphi,\\
x^{\prime\prime}&=-\frac{\sin\varphi}{r},&y^{\prime\prime}&=\frac{\cos\varphi}{r},
\end{aligned}
\]
oder
\[
y^{\prime}=-rx^{\prime\prime},\qquad x^{\prime}=ry^{\prime\prime}
\]
oder auch
\[
1=r(x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}),
\]
sodass
\[
x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}
\]
die Krümmung darstellt und
\[
\frac{1}{x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}}
\]
den Krümmungsradius.

\Needspace{5\baselineskip}
\begin{center}7.\end{center}
\noindent\hspace*{1.2em}Wir gehen jetzt zur Betrachtung der krummen Flächen über. Um die Richtungen gerader Linien im dreidimensionalen Raum zu veranschaulichen, denken wir uns um einen beliebigen Mittelpunkt eine Kugeloberfläche mit dem Radius $1$. Ein Punkt auf ihr stellt somit die Richtung aller geraden Linien dar, die parallel zu dem Radius sind, an dessen Endpunkt er liegt. So wie die Lagen aller Punkte im Raum durch ihre senkrechten Abstände $x,y,z$ von drei aufeinander senkrechten Ebenen bestimmt werden, so sollen die Richtungen der drei Hauptachsen, die auf diesen Hauptebenen senkrecht stehen, auf der Oberfläche der Hilfskugel\space%
%
\SourceLeaf{423}%
durch die $3$ Punkte $(1),(2),(3)$ bezeichnet werden, die also paarweise $90^{0}$ voneinander entfernt sind und zugleich den Sinn angeben sollen, in dem die Koordinaten als zunehmend betrachtet werden. Wir stellen hier einige bekannte Sätze zusammen, die wir fortwährend verwenden werden.

1) Der Winkel zwischen zwei sich schneidenden Geraden wird durch den Bogen [des Großkreises] zwischen den Punkten gemessen, die auf der Kugeloberfläche ihre Richtungen darstellen.

2) Die Lage jeder Ebene kann auf der Kugeloberfläche durch den Großkreis dargestellt werden, in dem die Kugel von einer zur ursprünglichen Ebene parallelen Ebene durch den Kugelmittelpunkt geschnitten wird.

3) Der Winkel zwischen zwei Ebenen ist gleich dem Winkel zwischen den Großkreisen, die ihre Lagen darstellen, und wird somit auch durch den Winkel zwischen den Polen der Großkreise gemessen.

4) Sind $x,y,z$ und $x^{\prime},y^{\prime},z^{\prime}$ die Koordinaten zweier Punkte, $r$ ihr Abstand voneinander und $L$ der Punkt der Kugeloberfläche, der die Richtung der Geraden vom ersten zum zweiten Punkt darstellt, so gilt
\[
\begin{aligned}
x^{\prime}&=x+r\cos(1)L\\
y^{\prime}&=y+r\cos(2)L\\
z^{\prime}&=z+r\cos(3)L.
\end{aligned}
\]
\par\noindent\hspace*{1.2em}5) Daraus folgt leicht, dass stets
\[
\cos(1)L^{2}+\cos(2)L^{2}+\cos(3)L^{2}=1
\]
[und] auch, wenn $L^{\prime}$ irgendein anderer Punkt der Kugeloberfläche ist,
\[
\cos(1)L.\cos(1)L^{\prime}+\cos(2)L.\cos(2)L^{\prime}+\cos(3)L.\cos(3)L^{\prime}=\cos LL^{\prime}.
\]

Wir fügen noch ein anderes Theorem hinzu, das unseres Wissens sonst nirgends vorkommt und öfter von Nutzen sein kann.

Es seien $L,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ vier Punkte der Kugeloberfläche und $A$ der Winkel, den $LL^{\prime\prime\prime}$ und $L^{\prime}L^{\prime\prime}$ an ihrem Schnittpunkt bilden. [Dann gilt]
\[
\cos LL^{\prime}.\cos L^{\prime\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime}.\cos L^{\prime}L^{\prime\prime\prime}=\sin LL^{\prime\prime\prime}.\sin L^{\prime}L^{\prime\prime}.\cos A.
\]
%
\par\SourceLeaf{424}%
\noindent\hspace*{1.2em}Der Beweis lässt sich leicht wie folgt führen. Es sei
\[
AL=t,\quad AL^{\prime}=t^{\prime},\quad AL^{\prime\prime}=t^{\prime\prime},\quad AL^{\prime\prime\prime}=t^{\prime\prime\prime};
\]
Dann gilt
\[
\begin{aligned}
\cos LL^{\prime}&=\cos t\cos t^{\prime}+\sin t\sin t^{\prime}\cos A\\
\cos L^{\prime\prime}L^{\prime\prime\prime}&=\cos t^{\prime\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime\prime}\sin t^{\prime\prime\prime}\cos A\\
\cos LL^{\prime\prime}&=\cos t\cos t^{\prime\prime}+\sin t\sin t^{\prime\prime}\cos A\\
\cos L^{\prime}L^{\prime\prime\prime}&=\cos t^{\prime}\cos t^{\prime\prime\prime}+\sin t^{\prime}\sin t^{\prime\prime\prime}\cos A.
\end{aligned}
\]
Also
\[
\begin{aligned}
&\cos LL^{\prime}\cos L^{\prime\prime}L^{\prime\prime\prime}-\cos LL^{\prime\prime}\cos L^{\prime}L^{\prime\prime\prime}\\
&=\cos A\{\cos t\cos t^{\prime}\sin t^{\prime\prime}\sin t^{\prime\prime\prime}+\cos t^{\prime\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime}\\
&\qquad\qquad-\cos t\cos t^{\prime\prime}\sin t^{\prime}\sin t^{\prime\prime\prime}-\cos t^{\prime}\cos t^{\prime\prime\prime}\sin t\sin t^{\prime\prime}\}\\
&=\cos A(\cos t\sin t^{\prime\prime\prime}-\cos t^{\prime\prime\prime}\sin t)(\cos t^{\prime}\sin t^{\prime\prime}-\cos t^{\prime\prime}\sin t^{\prime})\\
&=\cos A\sin(t^{\prime\prime\prime}-t)\sin(t^{\prime\prime}-t^{\prime})\\
&=\cos A\sin LL^{\prime\prime\prime}.\sin L^{\prime}L^{\prime\prime}.
\end{aligned}
\]

Da jeder der beiden Großkreise von $A$ aus in zwei entgegengesetzten Richtungen verläuft, bilden sich dort zwei Winkel, die einander zu $180^{0}$ ergänzen. Aus unserer Analyse sieht man jedoch, dass man die Schenkel wählen muss, die im Sinn von $L$ nach $L^{\prime\prime\prime}$ und von $L^{\prime}$ nach $L^{\prime\prime}$ verlaufen.

Statt des Winkels $A$ kann man auch den Abstand des Pols des Großkreises $LL^{\prime\prime\prime}$ vom Pol des Großkreises $L^{\prime}L^{\prime\prime}$ nehmen. Da jedoch jeder Großkreis zwei Pole hat, sieht man, dass man diejenigen verbinden muss, um welche die Großkreise von $L$ nach $L^{\prime\prime\prime}$ beziehungsweise von $L^{\prime}$ nach $L^{\prime\prime}$ im selben Sinn verlaufen.

Die Ausführung für den Sonderfall, in dem einer der Bögen $LL^{\prime\prime\prime}$ und $L^{\prime}L^{\prime\prime}$ oder beide $90^{0}$ groß sind, überlassen wir dem Leser.

6) Ein weiterer nützlicher Satz ergibt sich aus folgender Analyse. Es seien $L,L^{\prime},L^{\prime\prime}$ drei Punkte auf der Kugeloberfläche, und es gelte
\[
\begin{aligned}
\cos L(1)&=x,&\quad\cos L(2)&=y,&\quad\cos L(3)&=z,\\
\cos L^{\prime}(1)&=x^{\prime},&\cos L^{\prime}(2)&=y^{\prime},&\cos L^{\prime}(3)&=z^{\prime},\\
\cos L^{\prime\prime}(1)&=x^{\prime\prime},&\cos L^{\prime\prime}(2)&=y^{\prime\prime},&\cos L^{\prime\prime}(3)&=z^{\prime\prime}.
\end{aligned}
\]
%
\par\SourceLeaf{425}%
\noindent\hspace*{1.2em}Wir nehmen an, dass die Punkte so geordnet sind, dass sie das von ihnen eingeschlossene Dreieck im selben Sinn umlaufen wie die Punkte $(1),(2),(3)$. Ferner sei $\lambda$ derjenige Pol des Großkreises $L^{\prime}L^{\prime\prime}$, der auf derselben Seite liegt wie $L$. Aus unserem vorigen Lemma ergibt sich dann
\[
\begin{aligned}
y^{\prime}z^{\prime\prime}-z^{\prime}y^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(1)\\
z^{\prime}x^{\prime\prime}-x^{\prime}z^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(2)\\
x^{\prime}y^{\prime\prime}-y^{\prime}x^{\prime\prime}&=\sin L^{\prime}L^{\prime\prime}.\cos\lambda(3).
\end{aligned}
\]
Multipliziert man also diese Gleichungen mit $x,y,z$ und addiert die Produkte, so erhält man
\[
xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z=\sin L^{\prime}L^{\prime\prime}.\cos\lambda L,
\]
wofür man nach den bekannten Regeln der sphärischen Trigonometrie auch
\[
\begin{aligned}
&\sin L^{\prime}L^{\prime\prime}.\sin LL^{\prime\prime}.\sin L^{\prime}\\
&=\sin L^{\prime}L^{\prime\prime}.\sin LL^{\prime}.\sin L^{\prime\prime}\\
&=\sin L^{\prime}L^{\prime\prime}.\sin L^{\prime}L^{\prime\prime}.\sin L
\end{aligned}
\]
schreiben kann, wenn $L,L^{\prime},L^{\prime\prime}$ die drei Winkel des sphärischen Dreiecks $LL^{\prime}L^{\prime\prime}$ bezeichnen. Man überzeugt sich zugleich leicht, dass diese Größe der sechste Teil der Pyramide ist, die zwischen dem Kugelmittelpunkt und den Punkten $L,L^{\prime},L^{\prime\prime}$ gebildet wird (und zwar \textls[100]{positiv}, wenn usw.).

\Needspace{5\baselineskip}
\begin{center}8.\end{center}
\noindent\hspace*{1.2em}Die Natur einer krummen Fläche wird durch eine Gleichung zwischen den Koordinaten ihrer Punkte dargestellt, die wir als
\[
f(x,y,z)=0
\]
schreiben. Das vollständige Differential von $f(x,y,z)$ sei
\[
=Pdx+Qdy+Rdz,
\]
wobei $P,Q,R$ Funktionen von $x,y,z$ sind. Wir werden an der Fläche stets zwei Seiten unterscheiden, von denen wir die eine die obere und die andere die untere nennen wollen. Im Allgemeinen wird beim Durchgang durch\space%
%
\SourceLeaf{426}%
die Fläche der Wert von $V$ sein Vorzeichen ändern, sodass, solange die Stetigkeit gewahrt bleibt, auf der einen Seite die positiven und auf der anderen die negativen [Werte] auftreten.

Die Richtung der Normalen zur Fläche zu der Seite hin, die wir als obere betrachten, werde auf der Hilfskugel durch den Punkt $L$ bezeichnet, und es gelte
\[
\cos L(1)=X,\qquad\cos L(2)=Y,\qquad\cos L(3)=Z.
\]
Ferner sei $ds$ eine unendlich kleine Linie auf der Fläche, deren Richtung auf der Hilfskugel durch den Punkt $\lambda$ bezeichnet wird, und es gelte
\[
\cos\lambda(1)=\xi,\qquad\cos\lambda(2)=\eta,\qquad\cos\lambda(3)=\zeta.
\]
Dann haben wir
\[
dx=\xi ds,\qquad dy=\eta ds,\qquad dz=\zeta ds,
\]
also
\[
P\xi+Q\eta+R\zeta=0
\]
und, da $\lambda L=90^{0}$ gelten muss, auch
\[
X\xi+Y\eta+Z\zeta=0.
\]
Da $P,Q,R,X,Y,Z$ nur von der Stelle der Fläche abhängen, von der das Element ausgeht, und diese Gleichungen für jede Richtung des Elements in der Fläche gelten, sieht man leicht, dass $P,Q,R$ zu $X,Y,Z$ proportional sein müssen, also
\[
P=X\mu,\qquad Q=Y\mu,\qquad R=Z\mu,
\]
Da nun
\[
XX+YY+ZZ=1
\]
gilt, erhält man
\[
\mu=PX+QY+RZ
\]
und
\[
\mu\mu=PP+QQ+RR
\]
oder
\[
\mu=\pm\BareRoot{(PP+QQ+RR)}.
\]

Entfernt man sich von der Fläche in Richtung der Normalen um\space%
%
\SourceLeaf{427}%
das Element $\delta\varrho$, so erhält man
\[
\delta x=X\delta\varrho,\qquad\delta y=Y\delta\varrho,\qquad\delta z=Z\delta\varrho
\]
und
\[
\delta V=P\delta x+Q\delta y+R\delta z=\mu\delta\varrho.
\]
Man sieht also, wie das Vorzeichen von $\mu$ von der Vorzeichenänderung des Werts von $V$ beim Durchgang von der unteren zur oberen Seite abhängt.

\Needspace{5\baselineskip}
\begin{center}9.\end{center}
\noindent\hspace*{1.2em}Man schneide die krumme Fläche mit einer Ebene in dem Punkt, auf den sich unsere Bezeichnungen beziehen. So entsteht eine ebene Kurve, von der $ds\mathord{\hbox{
\GaussFigure{g10-009}{\begin{tikzpicture}[x=.1pt,y=-.1pt,baseline=-7pt]
\path[use as bounding box] (0,0) rectangle (17,101);
\path[fill=black] (14,69) -- (12,69) -- (12,70) -- (9,72) -- (9,74) -- (3,80) -- (2,82) -- (2,85) -- (0,87) -- (0,88) -- (2,90) -- (2,96) -- (3,97) -- (3,99) -- (5,100) -- (11,100) -- (14,97) -- (14,88) -- (13,87) -- (13,84) -- (14,83) -- (14,78) -- (16,76) -- (16,75) -- (14,73) -- cycle (6,3) -- (5,4) -- (5,12) -- (6,14) -- (9,14) -- (14,9) -- (14,6) -- (11,3) -- cycle;
\end{tikzpicture}}
}}$ ein Element sei, für das wir die obigen Bezeichnungen beibehalten. Als obere Seite der Ebene betrachten wir diejenige, auf der die Normale zur krummen Fläche liegt. Auf der Ebene errichten wir eine Normale, deren Richtung durch den Punkt $\mathfrak{L}$ der Hilfskugel bezeichnet werde. Beim Fortschreiten entlang der Kurve ändern also $\lambda$ und $L$ ihre Lage, während $\mathfrak{L}$ konstant bleibt und stets $\lambda L$ und $\lambda\mathfrak{L}=90^{0}$ gelten. $\lambda$ beschreibt daher den Großkreis, der $\mathfrak{L}$ als einen seiner Pole hat. Das Element dieses Großkreises ist
\[
=\frac{ds}{r}
\]
wenn $r$ den Krümmungsradius der Kurve bezeichnet. Bezeichnet man wiederum die Richtung eben dieses Elements auf der Hilfskugel mit $\lambda^{\prime}$, so liegt $\lambda^{\prime}$ offenbar auf demselben Großkreis und ist sowohl von $\lambda$ als auch von $\mathfrak{L}$ um $90^{0}$ entfernt. Setzt man nun noch
\[
\cos\lambda^{\prime}(1)=\xi^{\prime},\qquad\cos\lambda^{\prime}(2)=\eta^{\prime},\qquad\cos\lambda^{\prime}(3)=\zeta^{\prime},
\]
so gilt
\[
d\xi=\xi^{\prime}\frac{ds}{r},\qquad d\eta=\eta^{\prime}\frac{ds}{r},\qquad d\zeta=\zeta^{\prime}\frac{ds}{r}
\]
da $\xi,\eta,\zeta$ tatsächlich die Koordinaten des Punktes $\lambda$ relativ zum Kugelmittelpunkt sind.
%
\par\SourceLeaf{428}%
\noindent\hspace*{1.2em}Da man durch Elimination aus der Gleichung $f(x,y,z)=0$ die eine Koordinate $z$ als Funktion von $x$ und $y$ darstellen kann, nehmen wir der Einfachheit halber an, dies sei geschehen und
\[
z=F(x,y)
\]
sei gefunden worden. Man kann dann als Gleichung der Fläche unmittelbar
\[
z-F(x,y)=0
\]
setzen oder
\[
f(x,y,z)=z-F(x,y).
\]

Setzen wir also
\[
dF(x,y)=tdx+udy
\]
so erhalten wir
\[
P=-t,\qquad Q=-u,\qquad R=1,
\]
wobei $t,u$ nur Funktionen von $x$ und $y$ sind. Wir setzen ferner
\[
dt=Tdx+Udy,\qquad du=Udx+Vdy.
\]

Auf der ganzen Fläche gilt somit
\[
dz=tdx+udy
\]
und daher auf der Kurve
\[
\zeta=t\xi+u\eta.
\]
Durch Differenzieren und Einsetzen der obigen Werte für $d\xi,d\eta,d\zeta$ erhält man
\[
\begin{aligned}
(\zeta^{\prime}-t\xi^{\prime}-u\eta^{\prime})\frac{ds}{r}&=\xi dt+\eta du\\
&=(\xi\xi T+2\xi\eta U+\eta\eta V)ds
\end{aligned}
\]
oder
\[
\begin{aligned}
\frac1r&=\frac{\xi\xi T+2\xi\eta U+\eta\eta V}{-\xi^{\prime}t-\eta^{\prime}u+\zeta^{\prime}}\\
&=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}}\\
&=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{\cos L\lambda^{\prime}}.
\end{aligned}
\]
%
\Needspace{5\baselineskip}
\SourceLeaf{429}%
\begin{center}10.\end{center}
\noindent\hspace*{1.2em}Bevor wir den eben gefundenen Ausdruck weiter umformen, wollen wir einige Bemerkungen dazu machen.

Einer Normalen auf die Kurve in ihrer Ebene entsprechen zwei Richtungen auf der Kugeloberfläche, je nachdem, auf welche Seite der Kurve man sie zieht. Die Richtung, nach der die Kurve \textls[100]{konkav} ist, wird durch $\lambda^{\prime}$ bezeichnet, die andere durch den gegenüberliegenden Punkt der Kugeloberfläche. Diese beiden Punkte sind ebenso wie $L$ und $\mathfrak{L}$ von $\lambda$ um $90^{0}$ entfernt und liegen daher auf einem Großkreis. Da auch $\mathfrak{L}$ von $\lambda$ um $90^{0}$ entfernt ist, gilt $\mathfrak{L}L=90^{0}-L\lambda^{\prime}$ oder $=L\lambda^{\prime}-90^{0}$ und daher
\[
\cos L\lambda^{\prime}=\pm\sin\mathfrak{L}L,
\]
wobei $\sin\mathfrak{L}L$ notwendig positiv ist. Da wir in unserer Untersuchung $r$ als positiv betrachten, hat $\cos L\lambda^{\prime}$ dasselbe Vorzeichen wie
\[
Z(\xi\xi T+2\xi\eta U+\eta\eta V)
\]
und ein positiver Wert der letzteren Größe zeigt also an, dass $L\lambda^{\prime}$ kleiner als $90^{0}$ ist oder dass die Kurve nach der Seite hin konkav ist, auf der die Projektion der Flächennormalen in die Ebene liegt. Ein negativer Wert zeigt dagegen an, dass die Kurve nach dieser Seite hin konvex ist. Wir können daher auch allgemein
\[
\frac1r=\frac{Z(\xi\xi T+2\xi\eta U+\eta\eta V)}{\sin\mathfrak{L}L}
\]
setzen, wenn wir den Krümmungsradius im ersten Fall als positiv und im anderen als negativ betrachten wollen. $\mathfrak{L}L$ ist nun der Winkel, den unsere Schnittebene mit der Tangentialebene der gekrümmten Fläche bildet. Man sieht, dass in verschiedenen Schnittebenen durch denselben Punkt und dieselbe Tangente die Krümmungsradien proportional zum Sinus der Neigung sind. Wegen dieser einfachen Beziehung wollen wir uns fortan auf den Fall beschränken, in dem dieser Winkel ein rechter ist und die Schnittebene daher durch die Normale auf die gekrümmte\space%
%
\SourceLeaf{430}%
Fläche selbst gelegt wird. Für den Krümmungsradius haben wir also die einfache Formel
\[
\frac1r=Z(\xi\xi T+2\xi\eta U+\eta\eta V).
\]

\Needspace{5\baselineskip}
\begin{center}11.\end{center}
\noindent\hspace*{1.2em}Da sich durch diese Normale unendlich viele Ebenen legen lassen, kann der Krümmungsradius demnach unendlich viele verschiedene Werte annehmen. Hierbei sind $T,U,V,Z$ als konstant und $\xi,\eta,\zeta$ als veränderlich zu betrachten. Um Letztere von einer einzigen veränderlichen Größe abhängig zu machen, nehme man auf dem Großkreis, dessen Pol $L$ ist, zwei feste, um $90^{0}$ voneinander entfernte Punkte an, die $M,M^{\prime}$ heißen mögen. Ihre Koordinaten in Bezug auf den Mittelpunkt der Kugel seien $\alpha,\beta,\gamma$; $\alpha^{\prime},\beta^{\prime},\gamma^{\prime}$. Dann gilt
\[
\cos\lambda(1)=\cos\lambda M.\cos M(1)+\cos\lambda M^{\prime}.\cos M^{\prime}(1)+\cos\lambda L.\cos L(1).
\]
Setzt man nun
\[
\lambda M=\varphi,
\]
so gilt
\[
\cos\lambda M^{\prime}=\sin\varphi
\]
und die Formel wird zu
\[
\xi=\alpha\cos\varphi+\alpha^{\prime}\sin\varphi
\]
und ebenso
\[
\begin{aligned}
\eta&=\beta\cos\varphi+\beta^{\prime}\sin\varphi\\
\zeta&=\gamma\cos\varphi+\gamma^{\prime}\sin\varphi.
\end{aligned}
\]

Setzt man also
\[
\begin{aligned}
A&=(\alpha\alpha T+2\alpha\beta U+\beta\beta V)Z\\
B&=(\alpha\alpha^{\prime}T+(\alpha\beta^{\prime}+\alpha\beta^{\prime})U+\beta\beta^{\prime}V)Z\\
C&=(\alpha^{\prime}\alpha^{\prime}T+2\alpha^{\prime}\beta^{\prime}U+\beta^{\prime}\beta^{\prime}V)Z
\end{aligned}
\]
so gilt:
%
\SourceLeaf{431}%
\[
\begin{aligned}
\frac1r&=A\cos\varphi^{2}+2B\cos\varphi\sin\varphi+C\sin\varphi^{2}\\
&=\frac{A+C}{2}+\frac{A-C}{2}\cos2\varphi+B\sin2\varphi.
\end{aligned}
\]
Setzt man
\[
\begin{aligned}
\frac{A-C}{2}&=E\cos2\theta\\
B&=E\sin2\theta,
\end{aligned}
\]
wobei man annehmen kann, dass $E$ dasselbe Vorzeichen wie $\frac{A-C}{2}$ hat, so ergibt sich
\[
\frac1r=\tfrac12(A+C)+E\cos2(\varphi-\theta).
\]
Offenbar bezeichnet $\varphi$ den Winkel zwischen der Schnittebene und einer anderen Ebene, die durch die Normale und diejenige Tangente verläuft, der die Richtung $M$ entspricht. Also hat $\frac1r$ offenbar seinen größten (absoluten) Wert oder $r$ seinen kleinsten Wert, wenn $\varphi=\theta$ gilt. $\frac1r$ hat seinen kleinsten Wert, wenn $\varphi=\theta+90^{0}$ gilt. Die größte und die kleinste Krümmung treten also in zwei Ebenen auf, die sich im rechten Winkel schneiden. Die Extremwerte für $\frac1r$ sind folglich
\[
\tfrac12(A+C)\pm\BareRoot{\left\{\left(\frac{A-C}{2}\right)^{2}+BB\right\}},
\]
ihre Summe ist $=A+C$ und ihr Produkt $=AC-BB$, oder das Produkt der beiden extremen Krümmungsradien ist
\[
=\frac{1}{AC-BB}.
\]
Dieses Produkt ist von großer Bedeutung und verdient es, genauer untersucht zu werden. Aus den obigen Formeln erhalten wir nämlich
\[
AC-BB=(\alpha\beta^{\prime}-\beta\alpha^{\prime})^{2}(TV-UU)ZZ.
\]
Aus der dritten Formel in [Lehrsatz] $6$, Art. $7$, folgt jedoch leicht, dass
\[
\alpha\beta^{\prime}-\beta\alpha^{\prime}=\pm Z,
\]
also
\[
AC-BB=Z^{4}(TV-UU).
\]
Ferner gilt nach Art. $8$
%
\SourceLeaf{432}%
\[
\begin{aligned}
Z&=\pm\frac{R}{\BareRoot{(PP+QQ+RR)}}\\
&=\pm\frac{1}{\BareRoot{(1+tt+uu)}},
\end{aligned}
\]
also
\[
AC-BB=\frac{TV-UU}{(1+tt+uu)^{2}}.
\]

\textls[100]{Jedem} Punkt der gekrümmten Fläche entspricht durch die dort gezogene Normale und den zu ihr parallelen Radius der Hilfskugel ein bestimmter Punkt $L$ auf der Oberfläche der Hilfskugel. Entsprechend bilden die Punkte auf der Hilfskugel, die allen Punkten einer \textls[100]{Linie} auf der gekrümmten Fläche entsprechen, eine Linie, die dieser Linie entspricht. Ebenso entspricht jeder begrenzten Figur auf der gekrümmten Fläche eine begrenzte Figur auf der Hilfskugel. Der Flächeninhalt der letzteren soll als Maß für die Amplitude der ersteren gelten. Wir werden diesen Flächeninhalt entweder als Zahl betrachten, wobei das Quadrat des Radius der Hilfskugel die Einheit ist, oder ihn in Grad usw. ausdrücken, indem wir den Flächeninhalt der Halbkugel $=360^{0}$ setzen.

Der Vergleich des Flächeninhalts auf der gekrümmten Fläche mit der entsprechenden Amplitude führt zu dem Begriff, den wir das Krümmungsmaß der Fläche nennen. Ist jener dieser proportional, so heißt die Krümmung gleichförmig. Der Quotient, den man durch Division der Amplitude durch den Flächeninhalt erhält, heißt dann Krümmungsmaß. Dies ist der Fall, wenn die gekrümmte Fläche eine Kugel ist. Das Krümmungsmaß ist dann ein Bruch mit dem Zähler $1$ und dem Quadrat des Radius als Nenner.

Wir betrachten das Krümmungsmaß als positiv, wenn die Grenzen die Figuren auf der gekrümmten Fläche und auf der Hilfskugel im gleichen Sinn umlaufen, und als negativ, wenn sie die Figuren im entgegengesetzten Sinn umlaufen. Besteht jene Proportionalität nicht, so ist die Fläche ungleichförmig gekrümmt. An jeder Stelle ergibt sich ein besonderes Krümmungsmaß aus dem Vergleich der einander entsprechenden unendlich kleinen Teile auf der gekrümmten Fläche und auf der Hilfskugel. Es sei $d\sigma$ ein Flächenelement auf jener, $d\Sigma$ das entsprechende auf der Hilfskugel. Dann ist
\[
\frac{d\Sigma}{d\sigma}
\]
das Krümmungsmaß an dieser Stelle.
%
\par\SourceLeaf{433}%
\noindent\hspace*{1.2em}Um seinen Grenzwert zu bestimmen, projizieren wir zunächst beide Elemente auf die $x,y$-Ebene. Die Flächeninhalte der Projektionen sind $Zd\sigma$, $Zd\Sigma$. Das Vorzeichen von $Z$ gibt an, ob die Grenzen die Flächen und ihre Projektionen im gleichen oder im entgegengesetzten Sinn umlaufen. Man stelle sich die Figur als Dreieck vor, dessen Projektion auf die $x,y$-Ebene die Koordinaten
\[
x,y;\qquad x+dx,\ y+dy;\qquad x+\delta x,\ y+\delta y;
\]
hat. Dann wird sein doppelter Flächeninhalt
\[
2Zd\sigma=dx.\delta y-dy.\delta x
\]
sein. Die Projektion des entsprechenden Elements auf der Kugeloberfläche hat die Koordinaten
\[
\begin{array}{cc}
X,&Y,\\[4pt]
X+\dfrac{\partial X}{\partial x}.dx+\dfrac{\partial X}{\partial y}.dy,&Y+\dfrac{\partial Y}{\partial x}.dx+\dfrac{\partial Y}{\partial y}.dy,\\[6pt]
X+\dfrac{\partial X}{\partial x}.\delta x+\dfrac{\partial X}{\partial y}.\delta y,&Y+\dfrac{\partial Y}{\partial x}.\delta x+\dfrac{\partial Y}{\partial y}.\delta y.
\end{array}
\]
Daraus ergibt sich der doppelte Flächeninhalt des Elements,
\[
\begin{aligned}
2Zd\Sigma={}&\left(\frac{\partial X}{\partial x}.dx+\frac{\partial X}{\partial y}.dy\right)\left(\frac{\partial Y}{\partial x}.\delta x+\frac{\partial Y}{\partial y}.\delta y\right)\\
&-\left(\frac{\partial X}{\partial x}.\delta x+\frac{\partial X}{\partial y}.\delta y\right)\left(\frac{\partial Y}{\partial x}.dx+\frac{\partial Y}{\partial y}.dy\right)\\
={}&\left(\frac{\partial X}{\partial x}.\frac{\partial Y}{\partial y}-\frac{\partial X}{\partial y}.\frac{\partial Y}{\partial x}\right)(dx.\delta y-dy.\delta x).
\end{aligned}
\]
Das Krümmungsmaß ist also
\[
=\frac{\partial X}{\partial x}\frac{\partial Y}{\partial y}-\frac{\partial X}{\partial y}\frac{\partial Y}{\partial x}=\omega.
\]
Nun ergibt sich, da
\[
\begin{gathered}
X=-tZ,\qquad Y=-uZ,\\
(1+tt+uu)ZZ=1:
\end{gathered}
\]
\[
\begin{aligned}
dX&=-Z^{3}(1+uu)dt+Z^{3}tu.du\\
dY&=+Z^{3}tu.dt-Z^{3}(1+tt)du,
\end{aligned}
\]
%
\SourceLeaf{434}%
also
\[
\begin{aligned}
\frac{\partial X}{\partial x}&=Z^{3}\{-(1+uu)T+tuU\},&\quad\frac{\partial Y}{\partial x}&=Z^{3}\{tuT-(1+tt)U\},\\
\frac{\partial X}{\partial y}&=Z^{3}\{-(1+uu)U+tuV\},&\frac{\partial Y}{\partial y}&=Z^{3}\{tuU-(1+tt)V\}
\end{aligned}
\]
und
\[
\begin{aligned}
\omega&=Z^{6}(TV-UU)((1+tt)(1+uu)-ttuu)\\
&=Z^{6}(TV-UU)(1+tt+uu)\\
&=Z^{4}(TV-UU)\\
&=\frac{TV-UU}{(1+tt+uu)^{2}},
\end{aligned}
\]
genau derselbe Ausdruck, den wir am Schluss des vorigen Artikels gefunden haben. Man sieht also, dass
\begin{quote}
»das Krümmungsmass allemal durch den Bruch ausgedrückt wird, dessen Zähler $=1$, der Nenner das Product des grössten und kleinsten Krümmungshalbmessers in den durch die Normale gehenden Ebenen«.
\end{quote}

\Needspace{5\baselineskip}
\begin{center}12.\end{center}
\noindent\hspace*{1.2em}Wir wollen jetzt die Natur der kürzesten Linie auf der gekrümmten Fläche untersuchen. Die Natur einer gekrümmten Linie im Raum wird im Allgemeinen dadurch bestimmt, dass man die Koordinaten $x,y,z$ jedes Punkts als Funktionen einer einzigen veränderlichen Größe betrachtet, die wir $w$ nennen wollen. Die Länge der Kurve bis zu diesem Punkt, gemessen von einem beliebigen Anfangspunkt aus, ist dann
\[
=\int\BareRoot{\left\{\left(\frac{dx}{dw}\right)^{2}+\left(\frac{dy}{dw}\right)^{2}+\left(\frac{dz}{dw}\right)^{2}\right\}}.dw.
\]
Lässt man die Kurve ihre Lage um eine unendlich kleine Variation ändern, so ist die Variation der gesamten Länge
%
\SourceLeaf{435}%
\[
\begin{aligned}
={}&\int\frac{\dfrac{dx}{dw}.d\delta x+\dfrac{dy}{dw}.d\delta y+\dfrac{dz}{dw}.d\delta z}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
={}&\frac{\dfrac{dx}{dw}.\delta x+\dfrac{dy}{dw}.\delta y+\dfrac{dz}{dw}.\delta z}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&-\int\Biggl\{\delta x.d\frac{\dfrac{dx}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&\qquad+\delta y.d\frac{\dfrac{dy}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\\[5pt]
&\qquad+\delta z.d\frac{\dfrac{dz}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}\Biggr\}.
\end{aligned}
\]

Der Ausdruck unter dem Integralzeichen muss bekanntlich im Fall eines Minimums verschwinden. Soll die Kurve nun auf einer gegebenen gekrümmten Fläche liegen, deren Gleichung
\[
Pdx+Qdy+Rdz=0
\]
lautet, muss auch zwischen den Variationen $\delta x$, $\delta y$, $\delta z$ die Gleichung
\[
P\delta x+Q\delta y+R\delta z=0
\]
gelten. Daraus schließt man nach bekannten Prinzipien leicht, dass die Differenziale
\[
\begin{gathered}
d.\frac{\dfrac{dx}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}},\\[5pt]
d.\frac{\dfrac{dy}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}},\\[5pt]
d.\frac{\dfrac{dz}{dw}}{\BareRoot{\left\{\left(\dfrac{dx}{dw}\right)^{2}+\left(\dfrac{dy}{dw}\right)^{2}+\left(\dfrac{dz}{dw}\right)^{2}\right\}}}
\end{gathered}
\]
den Größen $P,Q,R$ der Reihe nach proportional sein müssen. Ist $ds$ ein Element der Kurve, $\lambda$ der Punkt auf der Hilfskugel, der die Richtung dieses Elements angibt, und $L$ der Punkt, der wie oben die Richtung der Normalen angibt, und sind $\xi,\eta,\zeta$; $X,Y,Z$ die Koordinaten der Punkte $\lambda,L$ in Bezug auf den Mittelpunkt der Hilfskugel, dann gilt:
\[
\begin{gathered}
dx=\xi ds,\qquad dy=\eta ds,\qquad dz=\zeta ds,\\
\xi\xi+\eta\eta+\zeta\zeta=1;
\end{gathered}
\]
Man sieht also, dass die obigen Differenziale $=d\xi$, $d\eta$, $d\zeta$ werden. Da $P,Q,R$ den Größen $X,Y,Z$ proportional sind, ist die kürzeste Linie dadurch gekennzeichnet, dass
\[
\frac{d\xi}{X}=\frac{d\eta}{Y}=\frac{d\zeta}{Z}.
\]
%
\SourceLeaf{436}%
\Needspace{7\baselineskip}\begin{center}13.\end{center}
\noindent\hspace*{1.2em}Jedem Punkt einer gekrümmten Linie auf der gekrümmten Fläche entsprechen in unserer Darstellung bereits zwei Punkte auf der Kugeloberfläche, nämlich der Punkt $\lambda$, der die Richtung des Linienelements angibt, und der Punkt $L$, der die Richtung der Normalen auf die Fläche angibt. Beide sind offenbar um $90^{0}$ voneinander entfernt. Bei unserer früheren Untersuchung (Art. $9$), in der [wir] vorausgesetzt hatten, dass die gekrümmte Linie in einer einzigen Ebene liegt, hatten wir noch \textls[100]{zwei} weitere Punkte auf der Kugeloberfläche, nämlich $\mathfrak{L}$, der die Richtung der Normalen auf die Ebene angab, und $\lambda^{\prime}$, der die Richtung der Normalen auf das Kurvenelement in der Ebene angab. Dabei war $\mathfrak{L}$ ein fester Punkt, und $\lambda$, $\lambda^{\prime}$ lagen stets auf einem einzigen Großkreis mit dem Pol $\mathfrak{L}$. Bei der Verallgemeinerung der Betrachtung wollen wir die Bezeichnungen $\mathfrak{L}$, $\lambda^{\prime}$ beibehalten, müssen ihre Bedeutung aber von einem allgemeineren Standpunkt aus auffassen. Beim Durchlaufen der Kurve $s$ beschreiben die Punkte $L,\lambda$ auf der Hilfskugel ebenfalls Kurven, die im Allgemeinen keine Großkreise mehr sind. Man ziehe parallel zum Element der zweiten Kurve einen Radius der Hilfskugel bis zum Punkt $\lambda^{\prime}$. Wir wählen stattdessen aber den gegenüberliegenden Punkt, wenn jener mehr als $90^{0}$ von $L$ entfernt ist. Im ersten Fall betrachten wir das Element bei $\lambda$ als positiv, im anderen als negativ. Schließlich sei $\mathfrak{L}$ der Punkt der Hilfskugel, der von $\lambda$ und $\lambda^{\prime}$ zugleich um $90^{0}$ entfernt ist, und zwar so, dass $\lambda,\lambda^{\prime},\mathfrak{L}$ in derselben Reihenfolge liegen wie $(1),(2),(3)$.

Die Koordinaten der vier Punkte auf der Hilfskugel in Bezug auf den Mittelpunkt sind
\[
\begin{array}{cccc}
L&X&Y&Z\\
\lambda&\xi&\eta&\zeta\\
\lambda^{\prime}&\xi^{\prime}&\eta^{\prime}&\zeta^{\prime}\\
\mathfrak{L}&\alpha&\beta&\gamma.
\end{array}
\]
Jeder dieser $4$ Punkte beschreibt also auf der Hilfskugel selbst eine Linie, deren Elemente wir mit $dL,d\lambda,d\lambda^{\prime},d\mathfrak{L}$ bezeichnen wollen. Somit gilt
%
\SourceLeaf{437}%
\[
\begin{aligned}
d\xi&=\xi^{\prime}d\lambda\\
d\eta&=\eta^{\prime}d\lambda\\
d\zeta&=\zeta^{\prime}d\lambda.
\end{aligned}
\]
In Analogie dazu nennen wir nun
\[
\frac{d\lambda}{ds}
\]
das Krümmungsmaß der gekrümmten Linie auf der gekrümmten Fläche und seinen Kehrwert
\[
\frac{ds}{d\lambda}
\]
den Krümmungsradius. Bezeichnen wir diesen mit $\varrho$, so gilt
\[
\begin{aligned}
\varrho d\xi&=\xi^{\prime}ds\\
\varrho d\eta&=\eta^{\prime}ds\\
\varrho d\zeta&=\zeta^{\prime}ds.
\end{aligned}
\]

Ist unsere Linie also eine kürzeste Linie, so müssen $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$ zu den Größen $X,Y,Z$ proportional sein. Da aber zugleich
\[
\xi^{\prime}\xi^{\prime}+\eta^{\prime}\eta^{\prime}+\zeta^{\prime}\zeta^{\prime}=XX+YY+ZZ=1,
\]
gilt, folgt
\[
\xi^{\prime}=\pm X,\qquad\eta^{\prime}=\pm Y,\qquad\zeta^{\prime}=\pm Z,
\]
und da ferner
\[
\begin{aligned}
\xi^{\prime}X+\eta^{\prime}Y+\zeta^{\prime}Z&=\cos\lambda^{\prime}L\\
&=\pm(XX+YY+ZZ)\\
&=\pm1
\end{aligned}
\]
gilt und wir den Punkt $\lambda^{\prime}$ stets so wählen, dass
\[
\lambda^{\prime}L<90^{0}
\]
gilt, muss für die kürzeste Linie
\[
\lambda^{\prime}L=0
\]
gelten oder $\lambda^{\prime}$ mit $L$ zusammenfallen. Also gilt
%
\SourceLeaf{438}%
\[
\begin{aligned}
\varrho d\xi&=Xds\\
\varrho d\eta&=Yds\\
\varrho d\zeta&=Zds
\end{aligned}
\]
und wir haben hier statt $4$ gekrümmter Linien auf der Oberfläche der Hilfskugel nur $3$ zu betrachten. Jedes Element der zweiten Linie ist also als im Großkreis $L\lambda$ liegend anzusehen, und der positive oder negative Wert von $\varrho$ bezieht sich auf die Konkavität oder Konvexität der Kurve in Richtung der Normalen.

\Needspace{5\baselineskip}
\begin{center}14.\end{center}
\noindent\hspace*{1.2em}Wir wollen nun den sphärischen Winkel auf der Hilfskugel untersuchen, den der Großkreis von $L$ nach $\lambda$ mit demjenigen bildet, der von $L$ zu einem der festen Punkte $(1),(2),(3)$, z.\,B. nach $(3)$, verläuft. Um dies genau festzulegen, messen wir von $L(3)$ nach $L\lambda$ in demjenigen Umlaufsinn, in dem $(1),(2)$ und $(3)$ liegen. Nennen wir $\varphi$ diesen Winkel, so gilt nach dem Satz in Art. $7$
\[
\sin L(3).\sin L\lambda.\sin\varphi=Y\xi-X\eta
\]
oder, da $L\lambda=90^{0}$ und
\[
\sin L(3)=\BareRoot{(XX+YY)}=\BareRoot{(1-ZZ)}:
\]
\[
\sin\varphi=\frac{Y\xi-X\eta}{\BareRoot{(XX+YY)}}.
\]
Ferner gilt
\[
\sin L(3).\sin L\lambda.\cos\varphi=\zeta
\]
oder
\[
\cos\varphi=\frac{\zeta}{\BareRoot{(XX+YY)}}
\]
und
\[
\operatorname{tang}\varphi=\frac{Y\xi-X\eta}{\zeta}=\frac{\zeta^{\prime}}{\zeta}.
\]
Man erhält also
\[
d\varphi=\frac{\zeta Yd\xi-\zeta Xd\eta-(Y\xi-X\eta)d\zeta+\xi\zeta dY-\eta\zeta dX}{(Y\xi-X\eta)^{2}+\zeta\zeta}.
\]
%
\SourceLeaf{439}%
Der Nenner dieses Ausdrucks ist
\[
\begin{aligned}
&=YY\xi\xi-2XY\xi\eta+XX\eta\eta+\zeta\zeta\\
&=-(X\xi+Y\eta)^{2}+(XX+YY)(\xi\xi+\eta\eta)+\zeta\zeta\\
&=-ZZ\zeta\zeta+(1-ZZ)(1-\zeta\zeta)+\zeta\zeta\\
&=1-ZZ
\end{aligned}
\]
oder
\[
d\varphi=\frac{\zeta Yd\xi-\zeta Xd\eta+(X\eta-Y\xi)d\zeta-\eta\zeta dX+\xi\zeta dY}{1-ZZ}.
\]

Die Identität lässt sich durch Ausmultiplizieren leicht überprüfen:
\[
\begin{aligned}
&\eta\zeta(XX+YY+ZZ)+YZ(\xi\xi+\eta\eta+\zeta\zeta)\\
&=(X\xi+Y\eta+Z\zeta)(Z\eta+Y\zeta)+(X\zeta-Z\xi)(X\eta-Y\xi)
\end{aligned}
\]
und ebenso
\[
\begin{aligned}
&\xi\zeta(XX+YY+ZZ)+XZ(\xi\xi+\eta\eta+\zeta\zeta)\\
&=(X\xi+Y\eta+Z\zeta)(X\zeta+Z\xi)+(Y\xi-X\eta)(Y\zeta-Z\eta).
\end{aligned}
\]
Wir haben demnach
\[
\begin{aligned}
\eta\zeta&=-YZ+(X\zeta-Z\xi)(X\eta-Y\xi)\\
\xi\zeta&=-XZ+(Y\xi-X\eta)(Y\zeta-Z\eta).
\end{aligned}
\]

Setzen wir dies ein, so erhalten wir
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)+\frac{\zeta Yd\xi-\zeta Xd\eta}{1-ZZ}\\
&+\frac{X\eta-Y\xi}{1-ZZ}\{d\zeta-(X\zeta-Z\xi)dX-(Y\zeta-Z\eta)dY\}.
\end{aligned}
\]

Nun ist
\[
\begin{aligned}
XdX+YdY+ZdZ&=0\\
\xi dX+\eta dY+\zeta dZ&=-Xd\xi-Yd\eta-Zd\zeta.
\end{aligned}
\]

Setzen wir dies ein, so erhalten wir anstelle des Ausdrucks in der Klammer
\[
d\zeta-Z(Xd\xi+Yd\eta+Zd\zeta).
\]
Daraus folgt
%
\SourceLeaf{440}%
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)\\
&+\frac{d\xi}{1-ZZ}\{\zeta Y-\eta XXZ+\xi XYZ\}\\
&-\frac{d\eta}{1-ZZ}\{\zeta X-\eta XYZ+\xi YYZ\}\\
&+d\zeta(\eta X-\xi Y).
\end{aligned}
\]
Da nun ferner
\[
\begin{aligned}
\eta XXZ-\xi XYZ&=\eta XXZ+\eta YYZ+\zeta ZYZ\\
&=\eta Z(1-ZZ)+\zeta YZZ\\
\eta XYZ-\xi YYZ&=-\xi XXZ-\zeta XZZ-\xi YYZ\\
&=-\xi Z(1-ZZ)-\zeta XZZ,
\end{aligned}
\]
so wird unser ganzer Ausdruck
\[
\begin{aligned}
d\varphi={}&\frac{Z}{1-ZZ}(YdX-XdY)\\
&+(\zeta Y-\eta Z)d\xi+(\xi Z-\zeta X)d\eta+(\eta X-\xi Y)d\zeta.
\end{aligned}
\]

\Needspace{5\baselineskip}
\begin{center}15.\end{center}
\noindent\hspace*{1.2em}Die gefundene Formel gilt allgemein, wie auch die gekrümmte Linie beschaffen ist. Ist diese aber eine kürzeste Linie, so heben sich die drei letzten Terme offensichtlich auf, und folglich gilt
\[
d\varphi=-\frac{Z}{1-ZZ}(XdY-YdX).
\]
Man sieht aber leicht, dass
\[
\frac{Z}{1-ZZ}(XdY-YdX)
\]
nichts anderes ist als der Flächeninhalt des Teils der Hilfskugeloberfläche, der vom Element der Linie $L$, von den beiden Großkreisen durch seine Endpunkte und $(3)$ und vom dadurch abgeschnittenen Element des Großkreises durch $(1)$ und $(2)$ begrenzt wird. Dieser Flächeninhalt gilt als positiv, wenn $L$ mit $(3)$ auf derselben Seite von $(1)(2)$ liegt und die Richtung von $P$ nach $P^{\prime}$ dieselbe ist wie von $(2)$ nach $(1)$, als negativ, wenn von einer dieser Bedingungen das Gegenteil gilt, und wieder als positiv, wenn von beiden das Gegenteil gilt. Mit anderen Worten ist er positiv, wenn man den
%
\SourceLeaf{441}%
Umfang der Figur $LL^{\prime}P^{\prime}P$ im selben Sinn durchläuft wie $(1)(2)(3)$, und negativ im entgegengesetzten Sinn.
\begin{center}
\GaussFigure{g10-010}{
}

\end{center}
\noindent\hspace*{1.2em}Man betrachte nun ein endliches Stück der Linie von $L$ nach $L^{\prime}$ und nenne $\varphi$, $\varphi^{\prime}$ die an den beiden Endpunkten geltenden Werte des Winkels. Dann gilt
\[
\varphi^{\prime}=\varphi+\operatorname{Area}LL^{\prime}P^{\prime}P,
\]
wobei das Vorzeichen des Flächeninhalts ebenso verstanden wird.

Man nehme nun weiter an, dass vom Anfangspunkt auf der gekrümmten Fläche unzählige andere kürzeste Linien ausgehen, und nenne den Winkel, den das erste Element einer beliebigen dieser Linien links herum mit dem ersten Element der ersten Linie bildet, $A$. Durch die zweiten Endpunkte dieser verschiedenen gekrümmten Linien ziehe man eine gekrümmte Linie, von der wir vorerst offenlassen, ob sie eine kürzeste Linie ist oder nicht. Setzen wir nun voraus, dass für eine beliebige dieser Linien das, was für die erste $\varphi$, $\varphi^{\prime}$ war, mit $\psi$, $\psi^{\prime}$ bezeichnet wird, so ist $\psi^{\prime}-\psi$ auf entsprechende Weise auf der Hilfskugel durch das Gebiet $LL^{\prime}P^{\prime}P$ darzustellen. Da offensichtlich $\psi=\varphi-A$ gilt, ist der Flächeninhalt
\[
\begin{aligned}
LL^{\prime}_1P^{\prime}_1P^{\prime}L^{\prime}L&=\psi^{\prime}-\psi-\varphi^{\prime}+\varphi\\
&=\psi^{\prime}-\varphi^{\prime}+A\\
&=LL^{\prime}_1L^{\prime}L+L^{\prime}L^{\prime}_1P^{\prime}_1P^{\prime}.
\end{aligned}
\]
\begin{center}
\GaussFigure{g10-013}{
}
\end{center}
\noindent\hspace*{1.2em}Ist nun die Grenzlinie ebenfalls eine kürzeste Linie und bildet sie, in Vorwärtsrichtung betrachtet, mit $LL^{\prime}$, $LL^{\prime}_1$ die Winkel $B$, $B_1$, und bezeichnet man für sie in den Punkten $L^{\prime}$, $L^{\prime}_1$ mit $\chi$, $\chi_1$ das, was $\varphi$ für $L$ in der Linie $LL^{\prime}$
%
\SourceLeaf{442}%
bezeichnete, so gilt
\[
\begin{aligned}
\chi_1&=\chi+\operatorname{Area}L^{\prime}L^{\prime}_1P^{\prime}_1P^{\prime}\\
\psi^{\prime}-\varphi^{\prime}+A&=LL^{\prime}_1L^{\prime}L+\chi_1-\chi;
\end{aligned}
\]
allein
\[
\begin{aligned}
\varphi^{\prime}&=\chi+B\\
\psi^{\prime}&=\chi_1+B_1,
\end{aligned}
\]
also
\[
B_1-B+A=LL^{\prime}_1L^{\prime}L.
\]
Die Winkel des Dreiecks $LL^{\prime}L^{\prime}_1$ sind offenbar
\[
A,\qquad 180^{0}-B,\qquad B_1,
\]
also ihre Summe
\[
180^{0}+LL^{\prime}_1L^{\prime}L.
\]

Die Form des Beweises wird einiger Abänderung und Erläuterung bedürfen, wenn der Punkt $(3)$ innerhalb des Dreiecks liegt. Allgemein schließen wir aber:
\begin{quote}
»Die Summe der drei Winkel eines Dreiecks, das auf einer beliebigen gekrümmten Fläche durch kürzeste Linien gebildet wird, ist gleich der Summe von $180^{0}$ und dem Flächeninhalt des Dreiecks auf der Hilfskugel, dessen Rand durch die Punkte $L$ gebildet wird, die den Punkten auf dem Rand des ersten Dreiecks entsprechen. Der genannte Flächeninhalt des Dreiecks ist als positiv oder negativ anzusehen, je nachdem, ob sein Rand im selben Sinn wie die Figur oder im entgegengesetzten Sinn durchlaufen wird«.
\end{quote}
\noindent\hspace*{1.2em}Hieraus folgt ferner leicht, dass die Summe aller Winkel eines Polygons mit $n$ Seiten, die auf der gekrümmten Fläche kürzeste Linien sind, [gleich] der Summe von $(n-2)180^{0}+$ Flächeninhalt des Polygons auf der Kugeloberfläche ist, usw.

\Needspace{5\baselineskip}
\begin{center}16.\end{center}
\noindent\hspace*{1.2em}Wenn sich eine gekrümmte Fläche vollständig auf die andere abwickeln lässt, behalten offenbar alle Linien auf der ersten Fläche bei der Übertragung auf die andere ihre Länge, ebenso wie die Winkel, die durch das
%
\SourceLeaf{443}%
Zusammentreffen zweier Linien gebildet werden. Offenbar bleiben daher auch Linien, die auf der einen Fläche kürzeste Linien waren, bei der Übertragung kürzeste Linien. Hieraus folgt leicht, dass, wenn einem beliebigen durch kürzeste Linien gebildeten Polygon auf der ersten Fläche die Figur der Zenite auf der Hilfskugel mit dem Flächeninhalt $=A$ entspricht und demselben Polygon bei seiner Übertragung durch Abwicklung auf die zweite Fläche eine Figur der Zenite auf der Hilfskugel mit dem Flächeninhalt $=A^{\prime}$ entspricht, stets
\[
A=A^{\prime}
\]
gilt. Obwohl dieser Beweis ursprünglich voraussetzt, dass die Figuren durch kürzeste Linien begrenzt sind, erkennt man leicht, dass er unabhängig von der Begrenzung allgemein gültig ist. Denn wenn der Lehrsatz von der Anzahl der Seiten unabhängig ist, kann man sich für jedes Polygon, dessen Seiten alle oder zum Teil keine kürzesten Linien sind, ein anderes mit unendlich vielen Seiten denken, die alle kürzeste Linien sind.

Ferner ist klar, dass jede Figur bei der Übertragung durch Abwicklung auch ihren Flächeninhalt behält.

Es ist nun hier von $4$ Figuren die Rede:
\begin{enumerate}
\item[1)] eine beliebige Figur auf der ersten Fläche,
\item[2)] die Figur auf der Hilfskugel, die den Zeniten der ersten Figur entspricht,
\item[3)] die Figur auf der zweiten Fläche, die durch Abwicklung von Nr. $1$ entsteht,
\item[4)] die Figur auf der Hilfskugel, die den Zeniten von Nr. $3$ entspricht.
\end{enumerate}
\noindent\hspace*{1.2em}Nach dem, was wir bewiesen haben, haben also $2$ und $4$ denselben Flächeninhalt, ebenso wie $1$ und $3$. Nimmt man nun diese Figuren als unendlich klein an, so ist der Quotient aus $2$ und $1$ das Krümmungsmaß an der Stelle der ersten gekrümmten Fläche und ebenso der Quotient aus $4$ und $3$ das Krümmungsmaß an der Stelle der zweiten. Daraus folgt der wichtige Lehrsatz, dass
\begin{quote}
»bei der Übertragung der Flächen durch Abwicklung das Krümmungsmaß an jeder Stelle unverändert bleibt«.
\end{quote}
\noindent Dasselbe gilt also für das Produkt des größten und des kleinsten Krümmungsradius.

Für die Ebene ist das Krümmungsmaß offenbar überall $=0$. Hieraus
%
\SourceLeaf{444}%
folgt der wichtige Lehrsatz, dass
\begin{quote}
»bei allen Flächen, die sich in eine Ebene abwickeln lassen, das Krümmungsmaß überall verschwindet«
\end{quote}
\noindent oder dass
\[
\left(\frac{\partial\partial z}{\partial x.\partial y}\right)^{2}-\left(\frac{\partial\partial z}{\partial x^{2}}\right)\left(\frac{\partial\partial z}{\partial y^{2}}\right)=0
\]
gilt. Dieses Kriterium wird sonst aus anderen Gründen hergeleitet, wenn auch, wie uns scheint, mit geringerer Deutlichkeit, als man wünschen würde. Es ist klar, dass bei allen solchen Flächen die Zenite sämtlicher Punkte kein Gebiet ausfüllen können und daher alle auf einer Linie liegen.

\Needspace{5\baselineskip}
\begin{center}17.\end{center}
\noindent\hspace*{1.2em}Von einem gegebenen Punkt auf einer krummen Fläche lassen wir unzählige kürzeste Linien auf dieser Fläche ausgehen. Sie sollen sich durch den Winkel unterscheiden, den ihr erstes Element mit dem ersten Element einer \textls[100]{bestimmten} kürzesten Linie bildet. Dieser Winkel soll $\theta$ heißen. Ferner sei $s$ die [vom gegebenen Punkt aus gemessene] Länge eines Stücks einer solchen kürzesten Linie, und deren Endpunkte sollen die Koordinaten $x,y,.z$ haben. Da $\theta$ und $s$ also zu einem ganz bestimmten Punkt der krummen Fläche gehören, kann man $x,y,z$ als Funktionen von $\theta$ und $s$ betrachten. Der Richtung des Elements von $s$ entspreche auf der Kugel der Punkt $\lambda$ mit den Koordinaten $\xi,\eta,\zeta$, sodass
\[
\xi=\frac{\partial x}{\partial s},\qquad\eta=\frac{\partial y}{\partial s},\qquad\zeta=\frac{\partial z}{\partial s}
\]
gilt.

Die Endpunkte aller kürzesten Linien derselben Länge $s$ entsprechen einer krummen Linie, deren Länge $t$ heißen mag. Offenbar kann man $t$ als Funktion von $s$ und $\theta$ betrachten. Entspricht der Richtung des Elements von $t$ auf der Kugel der Punkt $\lambda^{\prime}$ mit den Koordinaten $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$, so gilt
\[
\xi^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial x}{\partial\theta},\qquad\eta^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial y}{\partial\theta},\qquad\zeta^{\prime}.\frac{\partial t}{\partial\theta}=\frac{\partial z}{\partial\theta}
\]
Somit gilt
%
\SourceLeaf{445}%
\[
(\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime})\frac{\partial t}{\partial\theta}=\frac{\partial x}{\partial s}.\frac{\partial x}{\partial\theta}+\frac{\partial y}{\partial s}.\frac{\partial y}{\partial\theta}+\frac{\partial z}{\partial s}.\frac{\partial z}{\partial\theta},
\]
wobei wir diese Größe mit $u$ bezeichnen wollen. Sie ist also ihrerseits eine Funktion von $\theta$ und $s$.

Differenziert man nach $s$, so erhält man
\[
\begin{aligned}
\frac{\partial u}{\partial s}={}&\frac{\partial\partial x}{\partial s^{2}}.\frac{\partial x}{\partial\theta}+\frac{\partial\partial y}{\partial s^{2}}.\frac{\partial y}{\partial\theta}+\frac{\partial\partial z}{\partial s^{2}}.\frac{\partial z}{\partial\theta}\\
&+\tfrac12\frac{\partial\left\{\left(\frac{\partial x}{\partial s}\right)^{2}+\left(\frac{\partial y}{\partial s}\right)^{2}+\left(\frac{\partial z}{\partial s}\right)^{2}\right\}}{\partial\theta}\\
={}&\frac{\partial\partial x}{\partial s^{2}}.\frac{\partial x}{\partial\theta}+\frac{\partial\partial y}{\partial s^{2}}.\frac{\partial y}{\partial\theta}+\frac{\partial\partial z}{\partial s^{2}}.\frac{\partial z}{\partial\theta},
\end{aligned}
\]
weil
\[
\left(\frac{\partial x}{\partial s}\right)^{2}+\left(\frac{\partial y}{\partial s}\right)^{2}+\left(\frac{\partial z}{\partial s}\right)^{2}=1,
\]
also sein Differential $=0$ ist.

Da aber alle zu konstantem $\theta$ [gehörigen] Punkte auf einer kürzesten Linie liegen, gilt, wenn $L$ den Zenit des Punktes bezeichnet, dem $s,\theta$ entsprechen, und die Koordinaten von $L$ mit $X,Y,Z$ bezeichnet werden:
\[
\frac{\partial\partial x}{\partial s^{2}}=\frac{X}{p},\qquad\frac{\partial\partial y}{\partial s^{2}}=\frac{Y}{p},\qquad\frac{\partial\partial z}{\partial s^{2}}=\frac{Z}{p},
\]
wobei $p$ den Krümmungsradius bezeichnet. Also gilt
\[
p.\frac{\partial u}{\partial s}=X\frac{\partial x}{\partial\theta}+Y\frac{\partial y}{\partial\theta}+Z\frac{\partial z}{\partial\theta}=\frac{\partial t}{\partial\theta}(X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}).
\]
Nun ist aber
\[
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=\cos L\lambda^{\prime}=0,
\]
weil $\lambda^{\prime}$ offenbar auf dem Großkreis liegt, dessen Pol $L$ ist. Daher gilt
\[
\frac{\partial u}{\partial s}=0
\]
oder $u$ ist von $s$ unabhängig und daher nur eine Funktion von $\theta$. Für $s=0$ gilt aber offenbar $t=0$, $\frac{\partial t}{\partial\theta}=0$ und somit $u=0$. Daraus schließen wir, dass allgemein $u=0$ gilt oder
\[
\cos\lambda\lambda^{\prime}=0.
\]
Daraus folgt der schöne Lehrsatz:
%
\SourceLeaf{446}%
\begin{quote}
»Zieht man von einem Punkt der krummen Fläche aus lauter kürzeste Linien gleicher Länge, so bilden diese mit der Linie, die ihre Endpunkte verbindet, überall rechte Winkel«.
\end{quote}
\noindent\hspace*{1.2em}Ganz ähnlich lässt sich Folgendes beweisen. Auf der krummen Fläche sei eine beliebige krumme Linie gegeben. Gehen von jedem ihrer Punkte nach derselben Seite und im rechten Winkel zu ihr kürzeste Linien gleicher Länge aus, so schneiden diese die Linie, die ihre Endpunkte verbindet, überall im rechten Winkel. Man braucht in der vorigen Herleitung $\theta$ nur als die Länge auf der gegebenen krummen Linie von einem beliebigen Punkt aus zu verstehen. Die vorigen Rechnungen bleiben dann gültig, wobei sich der Wert $u=0$ für $s=0$ nun schon aus der Voraussetzung ergibt.

\Needspace{5\baselineskip}
\begin{center}18.\end{center}
\noindent\hspace*{1.2em}Die Größenverhältnisse bei diesen Konstruktionen verdienen es, ausführlicher hergeleitet zu werden. Schreibt man der Kürze halber $m$ für $\frac{\partial t}{\partial\theta}$, so gilt zunächst:
\begin{equation}
\frac{\partial x}{\partial s}=\xi,\qquad\frac{\partial y}{\partial s}=\eta,\qquad\frac{\partial z}{\partial s}=\zeta,\tag{1}
\end{equation}
\begin{equation}
\frac{\partial x}{\partial\theta}=m\xi^{\prime},\qquad\frac{\partial y}{\partial\theta}=m\eta^{\prime},\qquad\frac{\partial z}{\partial\theta}=m\zeta^{\prime},\tag{2}
\end{equation}
\begin{equation}\xi\xi+\eta\eta+\zeta\zeta=1\tag{3}\end{equation}
\begin{equation}\xi^{\prime}\xi^{\prime}+\eta^{\prime}\eta^{\prime}+\zeta^{\prime}\zeta^{\prime}=1\tag{4}\end{equation}
\begin{equation}\xi\xi^{\prime}+\eta\eta^{\prime}+\zeta\zeta^{\prime}=0.\tag{5}\end{equation}
Ferner gilt
\begin{equation}XX+YY+ZZ=1\tag{6}\end{equation}
\begin{equation}X\xi+Y\eta+Z\zeta=0\tag{7}\end{equation}
\begin{equation}X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=0\tag{8}\end{equation}
und
\begin{equation}
\left\{\begin{aligned}X&=\zeta\eta^{\prime}-\eta\zeta^{\prime}\\Y&=\xi\zeta^{\prime}-\zeta\xi^{\prime}\\Z&=\eta\xi^{\prime}-\xi\eta^{\prime}\end{aligned}\right.\tag*{[9]}
\end{equation}
%
\SourceLeaf{447}%
\begin{equation}
\left\{\begin{aligned}\xi^{\prime}&=\eta Z-\zeta Y\\\eta^{\prime}&=\zeta X-\xi Z\\\zeta^{\prime}&=\xi Y-\eta X\end{aligned}\right.\tag*{[10]}
\end{equation}
\begin{equation}
\left\{\begin{aligned}\xi&=Y\zeta^{\prime}-Z\eta^{\prime}\\\eta&=Z\xi^{\prime}-X\zeta^{\prime}\\\zeta&=X\eta^{\prime}-Y\xi^{\prime}.\end{aligned}\right.\tag*{[11]}
\end{equation}
\indent Ebenso sind $\frac{\partial\xi}{\partial s}$, $\frac{\partial\eta}{\partial s}$, $\frac{\partial\zeta}{\partial s}$ zu $X,Y,Z$ proportional. Setzen wir
\[
\frac{\partial\xi}{\partial s}=pX,\qquad\frac{\partial\eta}{\partial s}=pY,\qquad\frac{\partial\zeta}{\partial s}=pZ
\]
wobei $\frac1p$ den Krümmungsradius der Linie $s$ bezeichnet, so gilt:
\[
p=X\frac{\partial\xi}{\partial s}+Y\frac{\partial\eta}{\partial s}+Z\frac{\partial\zeta}{\partial s}.
\]
Durch Differenzieren von (7) nach $s$ erhält man daher
\[
-p=\xi\frac{\partial X}{\partial s}+\eta\frac{\partial Y}{\partial s}+\zeta\frac{\partial Z}{\partial s}.
\]

Es lässt sich leicht zeigen, dass auch $\frac{\partial\xi^{\prime}}{\partial s}$, $\frac{\partial\eta^{\prime}}{\partial s}$, $\frac{\partial\zeta^{\prime}}{\partial s}$ zu $X,Y,Z$ proportional sind. Tatsächlich sind die Werte jener Größen [nach 10] auch [gleich]
\[
\eta\frac{\partial Z}{\partial s}-\zeta\frac{\partial Y}{\partial s},\qquad\zeta\frac{\partial X}{\partial s}-\xi\frac{\partial Z}{\partial s},\qquad\xi\frac{\partial Y}{\partial s}-\eta\frac{\partial X}{\partial s},
\]
also
\[
\begin{aligned}
Y\frac{\partial\xi^{\prime}}{\partial s}-X\frac{\partial\eta^{\prime}}{\partial s}&=-\zeta\left(\frac{Y\partial Y}{\partial s}+\frac{X\partial X}{\partial s}\right)+\frac{\partial Z}{\partial s}(Y\eta+X\xi)\\
&=-\zeta\left(\frac{X\partial X+Y\partial Y+Z\partial Z}{\partial s}\right)+\frac{\partial Z}{\partial s}(X\xi+Y\eta+Z\zeta)\\
&=0,
\end{aligned}
\]
und ebenso die anderen. — Wir setzen demnach
\[
\frac{\partial\xi^{\prime}}{\partial s}=p^{\prime}X,\qquad\frac{\partial\eta^{\prime}}{\partial s}=p^{\prime}Y,\qquad\frac{\partial\zeta^{\prime}}{\partial s}=p^{\prime}Z,
\]
woraus sich ergibt
\[
p^{\prime}=\pm\BareRoot{.\left\{\left(\frac{\partial\xi}{\partial s}\right)^{2}+\left(\frac{\partial\eta}{\partial s}\right)^{2}+\left(\frac{\partial\zeta}{\partial s}\right)^{2}\right\}}
\]
und auch
%
\SourceLeaf{448}%
\[
p^{\prime}=X\frac{\partial\xi^{\prime}}{\partial s}+Y\frac{\partial\eta^{\prime}}{\partial s}+Z\frac{\partial\zeta^{\prime}}{\partial s}.
\]

Ferner [erhalten wir] durch Differenzieren von (8)
\[
-p^{\prime}=\xi^{\prime}\frac{\partial X}{\partial s}+\eta^{\prime}\frac{\partial Y}{\partial s}+\zeta^{\prime}\frac{\partial Z}{\partial s}.
\]
Wir können dafür aber noch zwei andere Ausdrücke finden. Es gilt nämlich
\[
\frac{\partial m\xi^{\prime}}{\partial s}=\frac{\partial\xi}{\partial\theta},
\]
also [wegen (8)]
\[
mp^{\prime}=X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta},
\]
[und daher nach (7)]
\[
-mp^{\prime}=\xi\frac{\partial X}{\partial\theta}+\eta\frac{\partial Y}{\partial\theta}+\zeta\frac{\partial Z}{\partial\theta}.
\]

Nach diesen Vorbereitungen bringen wir zunächst $m$ in die Form
\[
m=\xi^{\prime}\frac{\partial x}{\partial\theta}+\eta^{\prime}\frac{\partial y}{\partial\theta}+\zeta^{\prime}\frac{\partial z}{\partial\theta}
\]
und differenzieren nach $s$, woraus sich ergibt\HistoricalNote{*)}{*)}{Besser ist es, $mm$ zu differenzieren. [Tatsächlich gilt
\[
mm=\left(\frac{\partial x}{\partial\theta}\right)^{2}+\left(\frac{\partial y}{\partial\theta}\right)^{2}+\left(\frac{\partial z}{\partial\theta}\right)^{2},
\]
also
\[
\begin{aligned}
m\frac{\partial m}{\partial s}&=\frac{\partial x}{\partial\theta}\frac{\partial\partial x}{\partial\theta\partial s}+\frac{\partial y}{\partial\theta}\frac{\partial\partial y}{\partial\theta\partial s}+\frac{\partial z}{\partial\theta}\frac{\partial\partial z}{\partial\theta\partial s}\\
&=m\xi^{\prime}\frac{\partial\xi}{\partial\theta}+m\eta^{\prime}\frac{\partial\eta}{\partial\theta}+m\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}.\biggr]
\end{aligned}
\]}
\[
\begin{aligned}
\frac{\partial m}{\partial s}={}&\frac{\partial x}{\partial\theta}.\frac{\partial\xi^{\prime}}{\partial s}+\frac{\partial y}{\partial\theta}.\frac{\partial\eta^{\prime}}{\partial s}+\frac{\partial z}{\partial\theta}.\frac{\partial\zeta^{\prime}}{\partial s}\\
&+\xi^{\prime}\frac{\partial\partial x}{\partial s.\partial\theta}+\eta^{\prime}\frac{\partial\partial y}{\partial s.\partial\theta}+\zeta^{\prime}\frac{\partial\partial z}{\partial s.\partial\theta}\\
={}&mp^{\prime}(\xi^{\prime}X+\eta^{\prime}Y+\zeta^{\prime}Z)\\
&+\xi^{\prime}\frac{\partial\xi}{\partial\theta}+\eta^{\prime}\frac{\partial\eta}{\partial\theta}+\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}\\
={}&\xi^{\prime}\frac{\partial\xi}{\partial\theta}+\eta^{\prime}\frac{\partial\eta}{\partial\theta}+\zeta^{\prime}\frac{\partial\zeta}{\partial\theta}.
\end{aligned}
\]
%
\SourceLeaf{449}%
\par\indent Differenziert man erneut nach $s$ und beachtet, dass
\[
\frac{\partial\partial\xi}{\partial s\partial\theta}=\frac{\partial(pX)}{\partial\theta}\qquad\text{usw.}
\]
und dass
\[
X\xi^{\prime}+Y\eta^{\prime}+Z\zeta^{\prime}=0,
\]
so ergibt sich
\[
\begin{aligned}
\frac{\partial\partial m}{\partial s^{2}}={}&p\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)+p^{\prime}\left(X\frac{\partial\xi}{\partial\theta}+Y\frac{\partial\eta}{\partial\theta}+Z\frac{\partial\zeta}{\partial\theta}\right)\\
={}&p\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)+mp^{\prime}p^{\prime}\\
={}&-\left(\xi\frac{\partial X}{\partial s}+\eta\frac{\partial Y}{\partial s}+\zeta\frac{\partial Z}{\partial s}\right)\left(\xi^{\prime}\frac{\partial X}{\partial\theta}+\eta^{\prime}\frac{\partial Y}{\partial\theta}+\zeta^{\prime}\frac{\partial Z}{\partial\theta}\right)\\
&+\left(\xi^{\prime}\frac{\partial X}{\partial s}+\eta^{\prime}\frac{\partial Y}{\partial s}+\zeta^{\prime}\frac{\partial Z}{\partial s}\right)\left(\xi\frac{\partial X}{\partial\theta}+\eta\frac{\partial Y}{\partial\theta}+\zeta\frac{\partial Z}{\partial\theta}\right)\\
={}&\left(\frac{\partial Y}{\partial\theta}\frac{\partial Z}{\partial s}-\frac{\partial Y}{\partial s}\frac{\partial Z}{\partial\theta}\right)X+\left(\frac{\partial Z}{\partial\theta}\frac{\partial X}{\partial s}-\frac{\partial Z}{\partial s}\frac{\partial X}{\partial\theta}\right)Y\\
&+\left(\frac{\partial X}{\partial\theta}\frac{\partial Y}{\partial s}-\frac{\partial X}{\partial s}\frac{\partial Y}{\partial\theta}\right)Z.
\end{aligned}
\]

[Wird aber das zum Punkt $x,y,z$ gehörige Flächenelement
\[
mdsd\theta
\]
durch parallele Normalen auf die Hilfskugel mit dem Radius $1$ abgebildet, so entspricht ihm dort ein Flächenstück von der Größe
\[
\begin{aligned}
\Biggl\{&X\left(\frac{\partial Y}{\partial s}\frac{\partial Z}{\partial\theta}-\frac{\partial Y}{\partial\theta}\frac{\partial Z}{\partial s}\right)+Y\left(\frac{\partial Z}{\partial s}\frac{\partial X}{\partial\theta}-\frac{\partial Z}{\partial\theta}\frac{\partial X}{\partial s}\right)\\
&+Z\left(\frac{\partial X}{\partial s}\frac{\partial Y}{\partial\theta}-\frac{\partial X}{\partial\theta}\frac{\partial Y}{\partial s}\right)\Biggr\}dsd\theta;
\end{aligned}
\]
somit ist das Krümmungsmaß der Fläche im betrachteten Punkt gleich
\[
-\frac1m\frac{\partial\partial m}{\partial s^{2}}.\biggr]
\]
%
\SourceLeaf{450}%
\par\Needspace{9\baselineskip}\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{1.2em}Die auf S.\ 397 dieses Bandes wiedergegebenen Mitteilungen an \textsc{Olbers} vom 9.\ Oktober 1825 zeigen, dass \textsc{Gauss} zu dieser Zeit damit begonnen hat, die Untersuchungen zu Papier zu bringen, die den Gegenstand seiner \textit{Disquisitiones generales circa superficies curvas} von 1827 bilden. Das oben abgedruckte Fragment \textit{Neue allgemeine Untersuchungen über die krummen Flächen} unterscheidet sich von den \textit{Disquisitiones} im geringeren Umfang des Stoffes, in der Art der Behandlung und in der Anordnung der Sätze. Dort nimmt \textsc{Gauss} an, dass die rechtwinkligen Koordinaten $x,y,z$ eines Punktes der Fläche als Funktionen von zwei beliebigen unabhängigen Veränderlichen $p$ und $q$ dargestellt sind, während er hier die geodätischen Koordinaten $s$ und $\theta$ als neue Veränderliche wählt. Hier beweist er zuerst, dass sich die Summe der drei Winkel eines Dreiecks, das auf einer beliebigen krummen Fläche durch kürzeste Linien gebildet wird, von $180^{0}$ um den Flächeninhalt des Dreiecks unterscheidet, das ihm bei der Abbildung durch parallele Normalen auf der Hilfskugel mit dem Radius $1$ entspricht. Daraus leitet er durch einfache geometrische Betrachtungen das fundamentale Theorem her, dass »bei der Übertragung der Flächen durch Abwicklung das Krümmungsmaß an jeder Stelle unverändert bleibt«. Dort zeigt er dagegen zuerst in \S\ 12, dass sich das Krümmungsmaß allein durch die drei Größen $E,F,G$ und ihre Ableitungen nach $p$ und $q$ ausdrücken lässt, woraus der Satz über die Erhaltung des Krümmungsmaßes als Korollar folgt. Erst viel später, in \S\ 20, beweist er ganz unabhängig davon den Satz über die Winkelsumme eines geodätischen Dreiecks.
\begin{flushright}\textsc{Stäckel}.\end{flushright}
%
\clearpage
\pdfbookmark[1]{Abwicklungsfähige Flächen}{de10-div-451-0}\SourceLeaf{451}
\begin{center}\large [ABWICKLUNGSFÄHIGE FLÄCHEN.]\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{1.2em}1825, 4. Dezember.\quad Das Nachdenken über die Theorie der abwicklungsfähigen Flächen hat uns folgendes elegante analytische Theorem an die Hand gegeben.

Ist $z$ eine solche Funktion von $x,y$, dass
\[
\frac{\partial\partial z}{\partial x^2}.\frac{\partial\partial z}{\partial y^2}
=\left(\frac{\partial\partial z}{\partial x\partial y}\right)^2,
\]
\noindent so lassen sich statt $x,y$ zwei andere veränderliche Größen $t,u$ einführen, sodass $x,y,z$, als Funktionen von $t,u$ ausgedrückt, in Bezug auf $u$ lineare Funktionen sind. In der Tat kann man für $u$ jede beliebige lineare Funktion von $x,y,z$ wählen.

\Needspace{7\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, Juli 1828.\end{center}
\noindent\hspace*{1.2em}. . . . . Die Übersetzung des Artikels der Göttingischen Gelehrten Anzeigen über meine Abhandlung zu den krummen Flächen stammt, wie mir \textsc{Schumacher} sagte, von \textsc{Baily}. Er erzählte mir zugleich von dem Angriff des p.\ \textsc{Fayolles} und wünschte etwas, das \textsc{Baily} zur Erwiderung verwenden könne,
%
\SourceLeaf{452}%
zu erhalten. Ich sagte ihm, dass ein \textls[140]{Geometer} nur einen Hinweis brauche, um die Unzulänglichkeit von \textsc{Monges} angeblichem Beweis einzusehen. In der Tat besagt der Begriff einer in eine Ebene abwicklungsfähigen Fläche offenbar \textls[140]{nichts} weiter, als dass jedes Element der einen Fläche in Größe und Gestalt auf das entsprechende Element der anderen passt. Darin findet sich aber \textls[140]{noch gar nichts} über das Vorhandensein \textls[140]{gerader Linien}, die ganz in der ersten Fläche liegen und entlang deren sie allein gefaltet werden darf. Das Vorhandensein solcher gerader Linien ist in allen mir bekannten angeblichen Beweisen vor meinem eigenen bloß \mbox{erschlichen . . . . . . .}

%
\clearpage
\pdfbookmark[1]{Zur Theorie des Krümmungsmaßes}{de10-div-453-0}\SourceLeaf{453}
\begin{center}\large [ZUR THEORIE DES KRÜMMUNGSMASSES.]\end{center}
\noindent\hspace*{1.2em}Die Bedingungsgleichung dafür, dass
\[
pdx^2+2qdxdy+rdy^2
\]
\noindent das reine Produkt zweier vollständiger Differentiale sei, lautet:
\[
\begin{aligned}
0={}&2(qq-pr)\left(\frac{\partial\partial p}{\partial y^2}
-2\frac{\partial\partial q}{\partial x\partial y}
+\frac{\partial\partial r}{\partial x^2}\right)\\
&+p\left(\frac{\partial p}{\partial y}.\frac{\partial r}{\partial y}
-2\frac{\partial q}{\partial x}.\frac{\partial r}{\partial y}
+\frac{\partial r}{\partial x}.\frac{\partial r}{\partial x}\right)\\
&+q\left(\frac{\partial p}{\partial x}.\frac{\partial r}{\partial y}
-\frac{\partial p}{\partial y}.\frac{\partial r}{\partial x}
+4\frac{\partial q}{\partial x}.\frac{\partial q}{\partial y}\right.\\
&\qquad\left.-2\frac{\partial q}{\partial x}.\frac{\partial r}{\partial x}
-2\frac{\partial p}{\partial y}.\frac{\partial q}{\partial y}\right)\\
&+r\left(\frac{\partial p}{\partial x}.\frac{\partial r}{\partial x}
-2\frac{\partial p}{\partial x}.\frac{\partial q}{\partial y}
+\frac{\partial p}{\partial y}.\frac{\partial p}{\partial y}\right).
\end{aligned}
\]

\Needspace{9\baselineskip}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{1.2em}Nachdem \textsc{Gauss} den Ausdruck für das Krümmungsmaß einer Fläche zuerst unter der Voraussetzung, dass das Quadrat des Linienelements die Form
\[
dS^2=mm(dt^2+du^2)
\]
\noindent besitzt (S.\ 381 und 385 dieses Bandes), und darauf unter der Annahme geodätischer Koordinaten, für die es
\[
dS^2=ds^2+mmd\theta^2
\]
\noindent wird (S.\ 407 und 442 dieses Bandes), hergeleitet hatte, gelangte er, wie die vorstehende Notiz in einem Handbuch zeigt, zum Zähler des Ausdrucks für das Krümmungsmaß bei \textls[140]{beliebigen} Koordinaten durch die Überlegung, dass das Krümmungsmaß von Flächen verschwindet, die auf die Ebene abwickelbar sind. Die vollständige Formel für das Krümmungsmaß wird dann in demselben Handbuch auf dieselbe Weise wie in \S\ 11 der \textit{Disquisitiones generales circa superficies curvas} hergeleitet, sodass es nicht erforderlich schien, diese Rechnungen zu veröffentlichen. Unmittelbar danach folgt in derselben Handschrift und Tinte die auf Seite 447 bis 448 abgedruckte Notiz \textit{Allgemeinste Lösung des Problems der Abwicklung von Flächen.}
\begin{flushright}\textsc{Stäckel}.\end{flushright}

%
\clearpage
\pdfbookmark[1]{Allgemeinste Lösung des Problems der Abwicklung von Flächen}{de10-div-454-0}\SourceLeaf{454}
\begin{center}\large [ALLGEMEINSTE LÖSUNG\\DES PROBLEMS DER ABWICKLUNG VON FLÄCHEN.]\end{center}
\noindent\hspace*{1.2em}Die ganz allgemeine Lösung des Problems der Abwicklung von Flächen lautet:

1) Die Natur einer krummen Fläche wird dadurch bestimmt, dass $z$ als endliche Funktion von $x,y$ dargestellt wird. Die Differentiation ergebe
\[
dz=pdx+qdy.
\]

2) Man setze
\[
t=\frac{1}{\BareRoot{(pp+qq+1)}}
\]
\noindent und nehme an, dass die Differentiation einer beliebigen Funktion von $t,T$ den Ausdruck
\[
udt+UdT,
\]
\noindent ergibt, wobei $u,U$ gegebene Funktionen von $t$ und $T$ sein werden.

Durch Elimination werden also $T,U$ zu Funktionen von $t,u$ und, wenn
\[
\operatorname{tang}u=\frac{q}{p}
\]
\noindent gesetzt wird, zu Funktionen von $x$ und $y$.

3) Man setze nun
\[
\frac{Q}{P}=\operatorname{tang}U,\qquad
T\BareRoot{(1+PP+QQ)}=1,
\]
\noindent so werden $P,Q$ zu Funktionen von $x$ und $y$.

%
\SourceLeaf{455}
\par
4) Nun ist noch die Gleichung
\[
dZ=PdX+QdY
\]
\noindent zu integrieren, wozu noch
\[
dZ^2+dX^2+dY^2=dz^2+dx^2+dy^2
\]
\noindent zu setzen ist.

\Needspace{9\baselineskip}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{1.2em}Denkt man sich die Koordinaten zweier einander entsprechender Punkte $P$ und $P^{\prime}$ der aufeinander abwickelbaren Flächen $S$ und $S^{\prime}$ als Funktionen zweier unabhängig veränderlicher Variablen $p,q$ dargestellt, so wird das Quadrat des Linienelements dieser Flächen durch den quadratischen Differentialausdruck
\[
dx^2+dy^2+dz^2=dx^{\prime2}+dy^{\prime2}+dz^{\prime2}=Edp^2+2Fdpdq+Gdq^2
\]
\noindent dargestellt. Betrachtet man zugleich die beiden sphärischen Bilder dieser Flächen auf der Einheitskugel, bezeichnet mit $\xi,\eta,\zeta$ die Koordinaten des Bildes von $P$, mit $\xi^{\prime},\eta^{\prime},\zeta^{\prime}$ die entsprechenden Koordinaten des Bildes von $P^{\prime}$ und bestimmt die Quadrate der Linienelemente dieser Bilder aus den Gleichungen
\[
\begin{array}{ll}
\xi=\sqrt{1-\zeta^2}\cos u,&\eta=\sqrt{1-\zeta^2}\sin u,\\[4pt]
\xi^{\prime}=\sqrt{1-\zeta^{\prime2}}\cos u^{\prime},&\eta^{\prime}=\sqrt{1-\zeta^{\prime2}}\sin u^{\prime},
\end{array}
\]
\noindent so erhält man:
\[
\begin{aligned}
d\xi^2+d\eta^2+d\zeta^2&=\frac{d\zeta^2}{1-\zeta^2}+(1-\zeta^2)du^2\\[5pt]
d\xi^{\prime2}+d\eta^{\prime2}+d\zeta^{\prime2}&=\frac{d\zeta^{\prime2}}{1-\zeta^{\prime2}}+(1-\zeta^{\prime2})du^{\prime2}.
\end{aligned}
\]

\noindent Führt man die Größen $\zeta,\zeta^{\prime}$ als diejenigen Variablen ein, durch die die Lage der Punkte $P$ und $P^{\prime}$ auf $S$ und $S^{\prime}$ bestimmt wird, so folgen die drei nachstehenden Gleichungen:
\[
dx^2+dy^2+dz^2=dx^{\prime2}+dy^{\prime2}+dz^{\prime2}=Ed\zeta^2+2Fd\zeta d\zeta^{\prime}+Gd\zeta^{\prime2}
\]
\[
\begin{aligned}
d\xi^2+d\eta^2+d\zeta^2
&=\frac{d\zeta^2}{1-\zeta^2}+(1-\zeta^2)\left[\frac{\partial u}{\partial\zeta}d\zeta+\frac{\partial u}{\partial\zeta^{\prime}}d\zeta^{\prime}\right]^2\\
&=\mathfrak{E}d\zeta^2+2\mathfrak{F}d\zeta d\zeta^{\prime}+\mathfrak{G}d\zeta^{\prime2}
\end{aligned}
\]
\[
\begin{aligned}
d\xi^{\prime2}+d\eta^{\prime2}+d\zeta^{\prime2}
&=\frac{d\zeta^{\prime2}}{1-\zeta^{\prime2}}+(1-\zeta^{\prime2})\left[\frac{\partial u^{\prime}}{\partial\zeta}d\zeta+\frac{\partial u^{\prime}}{\partial\zeta^{\prime}}d\zeta^{\prime}\right]^2\\
&=\mathfrak{E}^{\prime}d\zeta^2+2\mathfrak{F}^{\prime}d\zeta d\zeta^{\prime}+\mathfrak{G}^{\prime}d\zeta^{\prime2}.
\end{aligned}
\]

\noindent Bezeichnet $k$ den Wert des Krümmungsmaßes im Punkt $P$ auf $S$ oder im Punkt $P^{\prime}$ auf $S^{\prime}$, so gelten ferner die Beziehungen:
\[
\mathfrak{E}\mathfrak{G}-\mathfrak{F}^2=k^2(EG-F^2)=\mathfrak{E}^{\prime}\mathfrak{G}^{\prime}-\mathfrak{F}^{\prime2},
\]

%
\SourceLeaf{456}%
\noindent die nach Einsetzen der mit $\mathfrak{E},\mathfrak{F},\mathfrak{G}$ und $\mathfrak{E}^{\prime},\mathfrak{F}^{\prime},\mathfrak{G}^{\prime}$ bezeichneten Werte zu folgender Gleichung führen:
\[
\left(\frac{\partial u}{\partial\zeta^{\prime}}\right)^2=\left(\frac{\partial u^{\prime}}{\partial\zeta}\right)^2.
\]

\noindent Demnach stellt der lineare Differentialausdruck
\[
ud\zeta\pm u^{\prime}d\zeta^{\prime}=d\varphi
\]
\noindent das totale Differential einer Funktion $\varphi$ der Variablen $\zeta,\zeta^{\prime}$ dar. Diese Eigenschaft kann jedoch für je zwei aufeinander abwickelbare Flächen $S$ und $S^{\prime}$ nur gelten, wenn das untere Vorzeichen gewählt wird. Bei entgegengesetzter Annahme müsste nämlich, wenn $S$ mit $S^{\prime}$ zusammenfällt, das Produkt $2ud\zeta$ für jede Fläche ein totales Differential sein. Das tritt nur bei abwickelbaren Flächen ein.

Die vorstehende Gleichung enthält den von \textsc{Gauss} in Nr.\ 2 gewählten Ausgangspunkt für die allgemeine Lösung des Deformationsproblems.

Diese Gleichung gilt für je zwei aufeinander abwickelbare Flächen $S$ und $S^{\prime}$, aber \textls[140]{nicht nur} für solche.

Wie \textsc{Gauss} sie für diese allgemeine Lösung nutzen wollte, lässt sich aus Nr.\ 4 der Notiz nicht unmittelbar erkennen. Diese Frage erfordert noch eingehende Untersuchungen der Eigenschaften der im jeweiligen Fall zu wählenden Funktion $\varphi$.
\begin{flushright}\textsc{Weingarten}.\end{flushright}

%
\clearpage
\pdfbookmark[1]{Einfachste Ableitung des Grundlehrsatzes betreffend die kürzesten Linien auf Rotationsflächen}{de10-div-457-0}\SourceLeaf{457}
\begin{center}\large EINFACHSTE ABLEITUNG DES\\GRUNDLEHRSATZES\end{center}
\begin{center}BETREFFEND\end{center}
\begin{center}\large DIE KÜRZESTEN LINIEN AUF ROTATIONSFLÄCHEN.\end{center}
\begin{center}\begin{tabular}{lp{.73\linewidth}}
$P,P^{\prime}$ & zwei Punkte auf einer solchen Fläche\\
$r$ & Länge der kürzesten Linie zwischen $P$ und $P^{\prime}$\\
$A,A^{\prime}$ & ihre Azimute in $P$ und $P^{\prime}$,\\
& das letztere von Ost nach West gezählt\\
$\varphi,\lambda;\ \varphi^{\prime},\lambda^{\prime}$ & Breite und Länge der Punkte $P,P^{\prime}$\\
$\rho,\rho^{\prime}$ & Radien der Parallelkreise durch $P$ und $P^{\prime}$\\
$R,R^{\prime}$ & Krümmungsradien der Meridiane in diesen Punkten.
\end{tabular}\end{center}
\noindent $r+dr,\ \varphi+d\varphi,\ \lambda+d\lambda,\ \varphi^{\prime}+d\varphi^{\prime},\ \lambda^{\prime}+d\lambda^{\prime}$ sind die Werte, in die $r,\varphi,\lambda,\varphi^{\prime},\lambda^{\prime}$ übergehen, wenn man anstelle von $P,P^{\prime}$ zwei andere, ihnen unendlich nahe Punkte einsetzt.

Man hat dann
\[
dr=R\cos A.d\varphi-R^{\prime}\cos A^{\prime}.d\varphi^{\prime}-\rho\sin A.d\lambda+\rho^{\prime}\sin A^{\prime}.d\lambda^{\prime}.
\]
\noindent Offenbar gilt aber $dr=0$, wenn
\[
d\varphi=0,\qquad d\varphi^{\prime}=0,\qquad d\lambda^{\prime}=d\lambda
\]
\noindent gesetzt wird. Also
\[
\rho\sin A=\rho^{\prime}\sin A^{\prime}.
\]
\begin{flushright}W. Z. B. W.\end{flushright}
\Needspace{7\baselineskip}
\begin{center}\textbf{BEMERKUNG.}\end{center}
\noindent\hspace*{1.2em}Die vorstehende Notiz, die sich in einem Handbuch befindet, stammt wahrscheinlich vom Anfang der vierziger Jahre.
\begin{flushright}\textsc{Stäckel}.\end{flushright}

%
\clearpage
\pdfbookmark[1]{Elementare Ableitung eines zuerst von Legendre aufgestellten Satzes der sphärischen Trigonometrie}{de10-div-458-0}\SourceLeaf{458}
\begin{center}Journal für die reine und angewandte Mathematik, herausgegeben von \textsc{Crelle}.\\
Bd. 22. S. 96.\quad Berlin 1841.\end{center}
\begin{center}\textit{Elementare Ableitung eines zuerst von} \textsc{Legendre} \textit{aufgestellten Satzes der sphärischen Trigonometrie.}\end{center}
\noindent\hspace*{1.2em}Sphärische Dreiecke mit kleinen Seiten darf man wie ebene Dreiecke behandeln, wenn man jeden sphärischen Winkel um ein Drittel des gesamten sphärischen Exzesses vermindert. Dass dies zulässig ist, lässt sich auf folgende Weise ganz elementar nachweisen.

Bezeichnet man den gesamten sphärischen Exzess eines sphärischen Dreiecks mit $3\omega$, die drei Seiten mit $a,b,c$ und die ihnen gegenüberliegenden sphärischen Winkel mit $A+\omega,B+\omega,C+\omega$, so erhalten zwei bekannte Formeln der sphärischen Trigonometrie folgende Gestalt:
\[
\begin{aligned}
\sin\tfrac12 a^2&=\frac{\sin\tfrac32\omega\sin(A-\tfrac12\omega)}{\sin(B+\omega)\sin(C+\omega)}\\[5pt]
\cos\tfrac12 a^2&=\frac{\sin(B-\tfrac12\omega)\sin(C-\tfrac12\omega)}{\sin(B+\omega)\sin(C+\omega)},
\end{aligned}
\]
\noindent Aus ihrer Verbindung folgt
\[
\frac{\sin\tfrac12 a^6}{\cos\tfrac12 a^2}
=\frac{\sin\tfrac32\omega^3\sin(A-\tfrac12\omega)^3}
{\sin(B+\omega)^2\sin(B-\tfrac12\omega)\sin(C+\omega)^2\sin(C-\tfrac12\omega)}.
\]
\noindent Auf gleiche Weise erhält man
\[
\frac{\sin\tfrac12 b^6}{\cos\tfrac12 b^2}
=\frac{\sin\tfrac32\omega^3\sin(B-\tfrac12\omega)^3}
{\sin(A+\omega)^2\sin(A-\tfrac12\omega)\sin(C+\omega)^2\sin(C-\tfrac12\omega)}.
\]

%
\SourceLeaf{459}
\noindent Dividiert man diese beiden Gleichungen durcheinander und zieht dann die Quadratwurzel, so ergibt sich
\[
\frac{\sin\tfrac12 a^3}{\cos\tfrac12 a}.\frac{\cos\tfrac12 b}{\sin\tfrac12 b^3}
=\frac{\sin(A+\omega)\sin(A-\tfrac12\omega)^2}{\sin(B+\omega)\sin(B-\tfrac12\omega)^2}.
\]
\noindent Man kann diese Gleichung auch in die Form bringen
\[
\frac ab=\frac{\sin A}{\sin B}.\mkern6mu{}^3\mkern-4mu\BareRoot{D},
\]
\Needspace{10\baselineskip}
\noindent wobei zur Abkürzung $D$ anstelle von
\[
\begin{aligned}
&\frac{a^3\cos\tfrac12 a}{8\sin\tfrac12 a^3}.\frac{8\sin\tfrac12 b^3}{b^3\cos\tfrac12 b}\, .\\[5pt]
&\quad\frac{\sin(A+\omega)\sin(A-\tfrac12\omega)^2}{\sin A^3}.\frac{\sin B^3}{\sin(B+\omega)\sin(B-\tfrac12\omega)^2}
\end{aligned}
\]
\noindent geschrieben ist.

Diese Formel ist streng richtig. Man sieht aber sofort, dass, wenn $a,b,c$ sehr klein sind und als Größen erster Ordnung betrachtet werden, jeder der vier Faktoren, aus denen $D$ zusammengesetzt ist, von der Einheit nur um Größen vierter Ordnung abweicht.

Nach allgemeineren Prinzipien ist dieser Gegenstand in meinen \textit{Disquisitiones generales circa superficies curvas.} behandelt und auf die Dreiecke ausgedehnt, die auf beliebigen krummen Flächen zwischen kürzesten Linien gebildet werden.

\clearpage
\endgroup
\begingroup
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}}
\providecommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\DittoPair}{,,}
\GaussNewcommand{\IndexHeading}[1]{\par\Needspace{6\baselineskip}\medskip\begin{center}\bfseries #1\end{center}}
\GaussNewcommand{\IndexSubheading}[1]{\par\Needspace{3\baselineskip}\noindent\textit{#1}\par\smallskip}
\def\IndexZero{0}\GaussNewcommand{\IndexLeft}[1]{\def\IndexValue{#1}\ifx\IndexValue\IndexZero\leftskip=0pt\else\setlength{\leftskip}{#1}\fi}
\GaussNewcommand{\IndexRow}[5]{\par\noindent\begin{minipage}{\linewidth}\raggedright\IndexLeft{#1}\hangindent=1em\noindent #2\nobreak\hspace{.4em}\hfill\mbox{#3\quad\makebox[2.5em][c]{#4}\makebox[2em][r]{#5}}\par\end{minipage}\par\smallskip}
\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\pdfbookmark[0]{Bemerkungen zum achten Band}{de11-div-460-0}\hypertarget{de11-div-460-0}{}\zlabel{de11-div-460-0}\SourceLeaf{460}
\begin{center}\Large\bfseries BEMERKUNGEN ZUM ACHTEN BAND.\end{center}

Der vorliegende achte Band von \textsc{Gauss}' Werken gibt Ergänzungen zu den drei ersten Bänden und zum vierten Band mit Ausnahme des geodätischen Teils. Er enthält die folgenden Beiträge.

Die Abteilungen \textit{Arithmetik, Analysis} und \textit{Numerisches Rechnen} enthalten eine Reihe einzelner Notizen und Aufsätze, die sich nachträglich in \textsc{Gauss}' Nachlass gefunden haben.

Die Abteilung \textit{Wahrscheinlichkeitsrechnung} enthält hauptsächlich eine Anzahl Belege über die Entdeckung der Methode der kleinsten Quadrate.

Die Abteilungen zur \textit{Geometrie} enthalten Notizen und Briefe, die sich auf die Grundlagen der Geometrie, die Geometria situs, Lehrsätze und Aufgaben aus der elementaren Geometrie, die Verwendung komplexer Größen für die Geometrie und die Theorie der krummen Flächen beziehen.

Die Bearbeitung der Abteilungen \textit{Arithmetik und Algebra} und \textit{Analysis und Funktionentheorie} rührt von Herrn \textsc{Fricke} in Braunschweig, die der Abteilungen \textit{Numerisches Rechnen} und \textit{Wahrscheinlichkeitsrechnung} von den Herren \textsc{Börsch} und \textsc{Krüger} in Potsdam und die der \textit{geometrischen} Abteilungen von Herrn \textsc{Stäckel} in Kiel her. Die Notiz \textit{Allgemeinste Auflösung des Problems der Abwickelung der Flächen} (Seite 447 bis 449) ist von Herrn \textsc{Weingarten} in Charlottenburg bearbeitet worden.

Die allgemeine Redaktion wurde von Herrn \textsc{Brendel} in Göttingen besorgt.

\textsc{Schering}, der dem vierten Band einen Ergänzungsband hinzuzufügen beabsichtigte, hat eine Reihe von Vorarbeiten hinterlassen, hauptsächlich Abschriften aus dem Nachlass und dem Briefwechsel, die bei der Herausgabe benutzt werden konnten.\hfill\mbox{\textsc{F. Klein.}}

\clearpage\pdfbookmark[0]{Berichtigungen und Zusätze}{de11-div-461-0}\hypertarget{de11-div-461-0}{}\zlabel{de11-div-461-0}\SourceLeaf{461}
\begin{center}\Large\bfseries BERICHTIGUNGEN UND ZUSÄTZE.\end{center}

\noindent Seite 20 in der Fußnote ist statt »Band 9« zu lesen: »Band X«.

\medskip
\noindent\begin{tabular}{@{}l@{\ }c@{\ }c@{\ }c@{\ }c@{\ }c@{\ }l@{\ }c@{\ }l@{}}
Seite 69&in&der&Überschrift&ist&vor&»12. December 1813«&einzufügen:&»Göttingen«.\\[.6em]
Seite 90&\DittoPair&\DittoPair&\DittoPair&\DittoPair&\DittoPair&»18. December 1811«&\DittoPair&»Göttingen«.
\end{tabular}

\begingroup\fontsize{10}{12}\selectfont
\clearpage\pdfbookmark[0]{Inhalt}{de11-div-462-0}\hypertarget{de11-div-462-0}{}\zlabel{de11-div-462-0}\SourceLeaf{462}
\begin{center}\Large\textls[200]{INHALT.}\par\medskip\large GAUSS WERKE BAND VIII. NACHTRÄGE ZU BAND I—IV.\end{center}
\IndexHeading{ARITHMETIK UND ALGEBRA.}
\IndexSubheading{Nachlass.}
\IndexRow{0}{Zwei Notizen über die Auflösung der Kongruenz $xx+yy+zz\equiv0\ (\mathrm{mod.}\,p)$}{.\,.\,.\,.\,.}{Seite}{3}
\IndexRow{0}{Notizen über kubische und biquadratische Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{5}
\IndexRow{0}{Zur Theorie der kubischen Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{15}
\IndexRow{0}{Fragmente zur Theorie der aus einer Kubikwurzel zu bildenden ganzen algebraischen Zahlen}{}{—}{21}
\IndexRow{0}{Beweis der Irrationalität der Tangenten rationaler Bögen in einer neuen Gestalt}{.\,.\,.\,.}{—}{27}
\IndexRow{0}{Notiz über die Lösung eines speziellen Systems linearer Gleichungen}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{30}
\IndexRow{0}{Mechanischer Satz über die Wurzeln einer ganzen Funktion $f(x)$ und ihrer Ableitung $f^{\prime}(x)$}{}{—}{32}
\IndexHeading{ANALYSIS UND FUNKTIONENTHEORIE.}
\IndexSubheading{Nachlass.}
\IndexRow{0}{De integratione formulae differentialis $(1+n\cos\varphi)^{\nu}d\varphi$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{35}
\IndexRow{0}{Beweis eines von \textsc{Euler} aufgestellten Satzes über exakte Differentialausdrücke}{.\,.\,.\,.\,.}{—}{65}
\IndexRow{0}{Vier Notizen über Inversion der Potenzreihen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{69}
\IndexRow{0}{Neuer Beweis des \textsc{Lagrange}schen Lehrsatzes}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\IndexRow{0}{\textsc{Lagranges} Lehrsatz, auf möglichst klare Weise hergeleitet}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{80}
\IndexRow{0}{Entwicklung von $\dfrac{1}{(h-\cos\varphi)^{\frac32}}$ in die Reihe $A^{(0)}+2A^{(1)}\cos\varphi+2A^{(2)}\cos2\varphi+\text{etc.}$}{.\,.\,.\,.}{—}{84}
\IndexRow{0}{Schönes Theorem der Wahrscheinlichkeitsrechnung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{88}
\IndexRow{0}{Über das Wesen und die Definition der Funktionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{90}
\IndexRow{0}{Untersuchungen über die transzendenten Funktionen, die aus dem Integral $\displaystyle\int\dfrac{dx}{\sqrt{1+x^3}}$ ihren Ursprung haben}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{93}
\IndexRow{0}{Inversion des elliptischen Integrals erster Gattung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{96}
\IndexRow{0}{Theorema elegantissimum [das arithmetisch-geometrische Mittel betreffend]}{.\,.\,.\,.\,.\,.}{—}{98}
\IndexRow{0}{Drei Fragmente über elliptische Modulfunktionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{99}
\IndexRow{0}{Weitere Fragmente über das Pentagramma mirificum}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{106}

\clearpage\SourceLeaf{463}
\IndexHeading{NUMERISCHES RECHNEN.}
\IndexSubheading{Anzeige.}
\IndexRow{0}{\textsc{Leonelli}, Logarithmische Supplemente}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{121}
\IndexSubheading{Nachlass.}
\IndexRow{0}{Vorschriften, um den Logarithmus des Sinus eines kleinen Bogens zu finden}{.\,.\,.\,.\,.}{—}{128}
\IndexRow{0}{Interpolation der Kotangenten und Kosekanten kleiner Bögen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\IndexRow{0}{Musterrechnung, um aus $A=p\cos P$, $B=p\sin P$ $p$ und $P$ zu finden}{.\,.\,.\,.\,.\,.\,.}{—}{130}
\IndexHeading{WAHRSCHEINLICHKEITSRECHNUNG.}
\IndexSubheading{Nachlass und Briefwechsel.}
\IndexRow{0}{Zwei Aufgaben aus der Wahrscheinlichkeitsrechnung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{133}
\IndexRow{0}{Zur Geschichte der Entdeckung der Methode der kleinsten Quadrate}{.\,.\,.\,.\,.\,.\,.\,.}{—}{136}
\IndexRow{0}{Kritische Bemerkungen zur Methode der kleinsten Quadrate}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{142}
\IndexRow{0}{Kleinere Beiträge zur Methode der kleinsten Quadrate}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{149}
\IndexRow{0}{Eine Ausgleichsformel für Sterbetafeln}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{155}
\IndexHeading{GRUNDLAGEN DER GEOMETRIE.}
\IndexSubheading{Anzeigen, Nachlass und Briefwechsel.}
\IndexRow{0}{Über die ersten Gründe der Geometrie\quad \textsc{Gauss} an \textsc{Bolyai} 1799 Dez. 16.}{.\,.\,.\,.\,.\,.}{—}{159}
\IndexRow{\widthof{Über die ersten Gründe der Geometrie\quad}}{\textsc{Gauss} an \textsc{Bolyai} 1804 Nov. 25.}{.\,.\,.\,.\,.\,.}{—}{160}
\IndexRow{0}{Einige Sätze, die ersten Gründe der Geometrie betreffend (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{163}
\IndexRow{0}{Zur Theorie der Parallellinien.\quad \textsc{Gauss} an \textsc{Olbers} 1806 Juli 30.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{165}
\IndexRow{\widthof{Zur Theorie der Parallellinien.\quad}}{Aus \textsc{Schumachers} Tagebuch 1808 Nov.}{.\,.\,.\,.\,.\,.}{—}{165}
\IndexRow{\widthof{Zur Theorie der Parallellinien.\quad}}{Ideen (\textit{Nachlass} 1813)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{166}
\IndexRow{0}{\textsc{Legendres} Theorie der Parallelen:\quad \textsc{Gerling} an \textsc{Gauss} 1816 März 11.}{.\,.\,.\,.\,.\,.\,.}{—}{167}
\IndexRow{\widthof{\textsc{Legendres} Theorie der Parallelen:\quad}}{\textsc{Gauss} an \textsc{Gerling} 1816 April 11.}{.\,.\,.\,.\,.\,.\,.}{—}{168}
\IndexRow{0}{\textsc{Schwab}, Commentatio in primum elementorum Euclidis librum; \textsc{Metternich}, Vollständige Theorie der Parallellinien (\textit{Anzeige} 1816 April 20.)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{170}
\IndexRow{0}{Die transzendente Trigonometrie.\quad \textsc{Wachter} an \textsc{Gauss} 1816 Dez. 12.}{.\,.\,.\,.\,.\,.\,.\,.}{—}{175}
\IndexRow{\widthof{Die transzendente Trigonometrie.\quad}}{\textsc{Gauss} an \textsc{Olbers} 1817 April 28.}{.\,.\,.\,.\,.\,.\,.\,.}{—}{177}
\IndexRow{0}{Astralgeometrie:\quad \textsc{Gerling} an \textsc{Gauss} 1818 Juli 23.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{178}
\IndexRow{\widthof{Astralgeometrie:\quad}}{\textsc{Gauss} an \textsc{Gerling} 1818 Aug. 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{179}
\IndexRow{\widthof{Astralgeometrie:\quad}}{\textsc{Gerling} an \textsc{Gauss} 1819 Jan. 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{179}
\IndexRow{\widthof{Astralgeometrie:\quad}}{\textsc{Gauss} an \textsc{Gerling} 1819 März 16.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{181}
\IndexRow{0}{\textsc{Müller}, Theorie der Parallelen (\textit{Anzeige} 1822 Okt. 28.)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{183}
\IndexRow{0}{Zur Parallelentheorie:\quad \textsc{Gauss} an \textsc{Taurinus} 1824 Nov. 8.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{186}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Olbers} 1827 Mai 3.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{188}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Schumacher} 1827 Okt. 11.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{189}
\IndexRow{0}{Über die Winkel des Dreiecks (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{190}
\IndexRow{0}{Zur Theorie der geraden Linie und der Ebene (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{193}
\IndexRow{0}{Über die ersten Gründe der Geometrie:\quad \textsc{Gauss} an \textsc{Bessel} 1829 Jan. 27.}{.\,.\,.\,.\,.\,.}{—}{200}
\IndexRow{\widthof{Über die ersten Gründe der Geometrie:\quad}}{\textsc{Bessel} an \textsc{Gauss} 1829 Feb. 10.}{.\,.\,.\,.\,.\,.}{—}{201}
\IndexRow{\widthof{Über die ersten Gründe der Geometrie:\quad}}{\textsc{Gauss} an \textsc{Bessel} 1830 April 9.}{.\,.\,.\,.\,.\,.\,.}{—}{201}
\IndexRow{0}{Zur Theorie der Parallellinien (\textit{Nachlass} 1831)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{202}

\clearpage\SourceLeaf{464}
\IndexRow{0}{Zur Parallelentheorie:\quad \textsc{Schumacher} an \textsc{Gauss} 1831 Mai 3.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{210}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Schumacher} 1831 Mai 17.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{212}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Schumacher} an \textsc{Gauss} 1831 Mai 25.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{213}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Schumacher} an \textsc{Gauss} 1831 Juni 29.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{214}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Schumacher} 1831 Juli 12.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{215}
\IndexRow{\widthof{Zur Parallelentheorie:\quad}}{\textsc{Schumacher} an \textsc{Gauss} 1831 Juli 19.}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{218}
\IndexRow{0}{\textsc{Johann Bolyais} Appendix:\quad \textsc{Gauss} an \textsc{Gerling} 1832 Febr. 14.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{220}
\IndexRow{\widthof{\textsc{Johann Bolyais} Appendix:\quad}}{\textsc{Gauss} an \textsc{W. von Bolyai} 1832 März 6.}{.\,.\,.\,.\,.\,.\,.}{—}{220}
\IndexRow{0}{Zur Astralgeometrie (\textit{Nachlass} 1832)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{226}
\IndexRow{0}{\textsc{Lübsens} Parallelentheorie:\quad \textsc{Schumacher} an \textsc{Gauss} 1835 Dez. 31.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{230}
\IndexRow{\widthof{\textsc{Lübsens} Parallelentheorie:\quad}}{\textsc{Gauss} an \textsc{Schumacher} 1836 Jan. 2.}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{230}
\IndexRow{0}{Volumenbestimmungen in der nichteuklidischen Geometrie (\textit{Brief} 1841 und \textit{Nachlass})}{.}{—}{232}
\IndexRow{0}{\textsc{Bolyai} und \textsc{Lobatschewsky} (\textit{Briefe} 1843—1846)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{234}
\IndexRow{0}{Kongruenz und Symmetrie (\textit{Briefe} 1813 und 1844—1846)}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{240}
\IndexRow{0}{Theorem aus der Sphärologie (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{250}
\IndexRow{0}{Die sphärische und die nichteuklidische Geometrie (\textit{Nachlass})}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{255}
\IndexRow{0}{Über die Summe der Außenwinkel eines Polygons:\quad \textsc{Gauss} an \textsc{Gerling} 1846 Okt. 2.}{.\,.\,.}{—}{266}
\IndexRow{0}{Metaphysik der Geometrie (\textit{Aus} \textsc{Sartorius von Waltershausen}, \textit{Gauss zum Gedächtniss})}{}{—}{267}
\IndexHeading{GEOMETRIA SITUS.}
\IndexSubheading{Nachlass.}
\IndexRow{0}{Zur Geometria situs}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{271}
\IndexRow{0}{Zur Geometrie der Lage, für zwei Raumdimensionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{282}
\IndexHeading{AUFGABEN UND LEHRSÄTZE DER ELEMENTAREN GEOMETRIE ANGEHÖRIG.}
\IndexSubheading{Nachlass und Briefwechsel.}
\IndexRow{0}{Zur sphärischen Trigonometrie}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{289}
\IndexRow{0}{Geometrischer Ort der Spitze des sphärischen Dreiecks auf gegebener Basis mit gegebenem Inhalt}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{292}
\IndexRow{0}{Zu \textsc{Möbius}' baryzentrischem Kalkül}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{295}
\IndexHeading{VERWENDUNG KOMPLEXER GRÖSSEN FÜR DIE GEOMETRIE.}
\IndexSubheading{Nachlass und Briefwechsel.}
\IndexRow{0}{Das Dreieck}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{303}
\IndexRow{0}{\textsc{Pothenots} Aufgabe und das Viereck}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{307}
\IndexRow{0}{Der Kreis}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{335}
\IndexRow{0}{Die Kegelschnitte}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{339}
\IndexRow{0}{Projektion des Würfels}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{345}
\IndexRow{0}{Geometrische Seite der ternären Formen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{348}
\IndexRow{0}{Die Kugel}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{351}
\IndexRow{0}{Mutationen des Raumes}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{357}

\clearpage\SourceLeaf{465}
\IndexHeading{THEORIE DER KRUMMEN FLÄCHEN.}
\IndexSubheading{Nachlass und Briefwechsel.}
\IndexRow{0}{Praecepta generalissima pro inveniendis centris circuli osculantis ad quodvis curvae datae punctum datum}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{365}
\IndexRow{0}{Die Oberfläche des Ellipsoids}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{367}
\IndexRow{0}{Konforme Abbildung. Krümmungsmaß}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{370}
\IndexRow{0}{Flächentreue Abbildung einer Ebene auf eine andere Ebene}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{373}
\IndexRow{0}{Stand meiner Untersuchung über die Umformung der Flächen 1822 Dez. 13.}{.\,.\,.\,.\,.}{—}{374}
\IndexRow{0}{Die Seitenkrümmung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{386}
\IndexRow{0}{Generalisierung des \textsc{Legendre}schen Theorems}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{397}
\IndexRow{0}{Zur Transformation der Flächen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{405}
\IndexRow{0}{Neue allgemeine Untersuchungen über die krummen Flächen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{408}
\IndexRow{0}{Abwicklungsfähige Flächen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{444}
\IndexRow{0}{Zur Theorie des Krümmungsmaßes}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{446}
\IndexRow{0}{Allgemeinste Auflösung des Problems der Abwicklung der Flächen}{.\,.\,.\,.\,.\,.\,.\,.}{—}{447}
\IndexRow{0}{Einfachste Ableitung des Grundlehrsatzes betreffend die kürzesten Linien auf Revolutionsflächen}{}{—}{450}
\IndexSubheading{Aufsatz.}
\IndexRow{0}{Elementare Ableitung eines zuerst von \textsc{Legendre} aufgestellten Satzes der sphärischen Trigonometrie}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{451}
\bigskip
\IndexRow{0}{\textit{Bemerkungen zum achten Band}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{453}
\IndexRow{0}{\textit{Berichtigungen und Zusätze}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{454}
\bigskip\begin{center}\small Göttingen, Druck der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).\end{center}

\clearpage\endgroup
\SourceLeaf{466}%

\clearpage\pdfbookmark[0]{Verlagsanzeige}{de11-div-467-0}\hypertarget{de11-div-467-0}{}\zlabel{de11-div-467-0}\SourceLeaf{467}
\begin{center}
{\Large\textls[140]{C. F. GAUSS WERKE}}\par\medskip
HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\par
ZU GÖTTINGEN.\par\medskip
IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.
\end{center}

\IndexHeading{A. AUSGABE AUF DRUCKPAPIER.}
\noindent\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}l@{\quad}r@{\quad}p{.84\linewidth}@{}}
Band&I.&DISQUISITIONES ARITHMETICAE. Zweiter Abdruck. 1870. Preis Mk. 20.—.\\[.3em]
&II.&HÖHERE ARITHMETIK. Zweiter Abdruck. 1876. Preis Mk. 20.—.\\[.3em]
&&Nachträge zum ersten Abdruck des zweiten Bandes. 1876. Preis Mk. 2.—.\\[.3em]
&III.&ANALYSIS. Zweiter Abdruck. 1876. Preis Mk. 20.—.\\[.3em]
&IV.&WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE. Zweiter Abdruck. 1880. Preis Mk. 25.—.\\[.3em]
&V.&MATHEMATISCHE PHYSIK. Zweiter Abdruck. 1877. Preis Mk. 25.—.\\[.3em]
&VI.&ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE. 1874. Preis Mk. 3\SourceUncertain{8}{3}.—.\\[.3em]
&VIII.&ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE. (Nachträge zu Band I—IV.) 1900. Preis Mk. 24.—.
\end{tabular}\end{adjustbox}

\medskip\noindent Die Bände VII, IX, X nebst einem Generalregister befinden sich in Vorbereitung.

\IndexHeading{B. AUSGABE AUF SCHREIBPAPIER.}
\noindent Band I—VI (nur vollständig abzugeben). Preis Mk. 180.—.\par
\noindent Band VIII. Preis Mk. 30.—.

\bigskip
Berichte über den Stand der Herausgabe von \textsc{Gauss}' Werken werden, von 1898 beginnend, alljährlich in den Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mittheilungen) veröffentlicht.

\bigskip\begin{center}
{\large\textls[200]{GÖTTINGEN}}\par\medskip
GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-BUCHDRUCKEREI\par\medskip
W. FR. KAESTNER.
\end{center}

\clearpage
\endgroup
\end{document}